\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Edmund Landau}
\newcommand{\DestPrefix}{Landau-1918-}
\newcommand{\PdfTitle}{Edmund Landau, Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale, 1918. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Landau's introduction to algebraic numbers and ideals, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\providecommand{\Alpha}{\mathrm{A}}
\providecommand{\Beta}{\mathrm{B}}
\providecommand{\Epsilon}{\mathrm{E}}
\providecommand{\Zeta}{\mathrm{Z}}
\providecommand{\Eta}{\mathrm{H}}

\newcommand{\FA}[1]{\AtKey{\Here-f-#1}}
\newcommand{\FR}[2]{\Go{\Here-f-#1}{#2}}
\AtBeginDocument{\setlength{\lineskip}{2.4pt}\setlength{\lineskiplimit}{1.6pt}}
\let\NoteText\footnotetext \renewcommand{\footnotetext}[1]{\NoteText{#1}\ignorespaces}
\makeatletter
\newcommand{\UnitLevelIs}[2]{\@namedef{UL@#1}{#2}}
\UnitLevelIs{1}{1}
\UnitLevelIs{2}{2}
\UnitLevelIs{3}{2}
\UnitLevelIs{4}{2}
\UnitLevelIs{5}{2}
\UnitLevelIs{6}{2}
\UnitLevelIs{7}{2}
\UnitLevelIs{8}{2}
\UnitLevelIs{9}{2}
\UnitLevelIs{10}{2}
\UnitLevelIs{11}{3}
\UnitLevelIs{12}{3}
\UnitLevelIs{13}{3}
\UnitLevelIs{14}{3}
\UnitLevelIs{15}{3}
\UnitLevelIs{16}{3}
\UnitLevelIs{17}{3}
\UnitLevelIs{18}{3}
\UnitLevelIs{19}{3}
\UnitLevelIs{20}{3}
\UnitLevelIs{21}{3}
\UnitLevelIs{22}{3}
\UnitLevelIs{23}{3}
\UnitLevelIs{24}{3}
\UnitLevelIs{25}{3}
\UnitLevelIs{26}{3}
\UnitLevelIs{27}{3}
\UnitLevelIs{28}{1}
\UnitLevelIs{29}{1}

\newif\ifAfterOpening
\newcommand{\KOpening}[5]{\par\ifAfterOpening\nobreak\vskip 11mm\nobreak\else\clearpage\vspace*{10mm}\fi\Drop{\Here-#1}{#2}{#5}%
 {\centering\color{Ink}\interlinepenalty=10000 {\large #3\par}\nobreak\vskip 9pt\nobreak{\LARGE #4\par}}\nobreak\vskip 9mm\nobreak\global\AfterOpeningtrue\@afterindentfalse\@afterheading}
\renewcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\ifAfterOpening\if@nobreak\else\global\AfterOpeningfalse\fi\fi 
 \ifAfterOpening\nobreak\vskip 4pt\nobreak\else\addvspace{26pt plus 4pt minus 3pt}\Needspace{13\baselineskip}\fi\fi\global\AfterOpeningfalse
 \marks\PaperMarks{#1}\nobreak
 \begingroup\edef\X{\endgroup\noexpand\Drop{\Here-#1}{\@nameuse{UL@#1}}}\X{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newcommand{\SecTitle}[2]{\par\nobreak\vskip 11pt\nobreak{\centering\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #1\enspace#2\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\FrontTitle}[1]{\par\nobreak\vskip 14pt\nobreak{\centering\normalfont\LARGE\color{Ink}\interlinepenalty=10000 #1\par}\nobreak\vskip 11pt\nobreak\@afterindentfalse\@afterheading}

\newif\ifRowAfterRow
\newcommand{\ORow}[4]{\par\ifRowAfterRow\nobreak\vskip 7pt\nobreak\else\@ifundefined{JoinRow@#2}{\vskip 0pt plus 1fil\penalty-300\vskip 13pt\Needspace{9\baselineskip}}{\nobreak\vskip 13pt}\fi\global\RowAfterRowtrue\noindent
 \hbox to\linewidth{\parbox[t]{\dimexpr\linewidth-2\PageCol-4mm\relax}{\raggedright\ifnum\pdfstrcmp{#1}{B}=0 \large\bfseries\else\normalsize\bfseries\fi\Go{\OrigCode-#2}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\vskip 1pt\Go{en-#2}{\mdseries\itshape\strut#4\strut}}\hfil\PagePair{#2}}\par\nobreak\vskip 3pt\nobreak\Rule\nobreak}
\renewcommand{\URow}[5]{\global\RowAfterRowfalse\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\fi{\normalfont\sffamily\scriptsize\color{Ink}\strut p.~#3\par}}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\makeatother
\edef\PlainAgain{\catcode`\noexpand\;=\the\catcode`\;\catcode`\noexpand\:=\the\catcode`\:\catcode`\noexpand\!=\the\catcode`\!\catcode`\noexpand\"=\the\catcode`\"\relax}
\catcode`\;=12 \catcode`\:=12 \catcode`\!=12 \catcode`\"=12
\usepackage{tikz}
\newcommand{\LEpic}[2]{\begin{tikzpicture}[x=#1cm,y=-#1cm,line width=.7pt,line cap=round,line join=round,font=\footnotesize,
  gestr/.style={line width=.6pt,dash pattern=on 3.2pt off 2.4pt},schraff/.style={line width=.5pt},lab/.style={inner sep=1.5pt},weiss/.style={inner sep=1pt,fill=white}]#2\end{tikzpicture}}
\newcommand{\LEfig}[1]{\csname LEfig#1\endcsname}
\expandafter\def\csname LEfig1\endcsname{\LEpic{.0108}{%
  \begin{scope}[even odd rule]\clip (318,470) rectangle (832,886) (318,573) rectangle (728,782);
    \foreach \k in {0,...,22} \draw[schraff] (339+41*\k,470) -- ++(-416,416);\end{scope}
  \draw (318,573) -- (728,573) -- (728,782) -- (318,782);
  \node[lab,below] at (477,575) {$t=2$}; \node[lab,above] at (468,780) {$t=-2$}; \node[lab,left] at (727,655) {$\sigma=2$};
  \fill (624,677.5) circle[radius=1.3pt]; \node[lab,left] at (621,677.5) {$0$};}}
\expandafter\def\csname LEfig2\endcsname{\LEpic{.0125}{%
  \begin{scope}\clip (823,505) rectangle (987,766); \foreach \k in {0,...,15} \draw[schraff] (838+29*\k,505) -- ++(-300,300);\end{scope}
  \draw (823,505) -- (823,766) -- (987,766) -- (987,505);
  \node[lab,left] at (823,649) {$\sigma=\sigma_1$}; \node[lab,right] at (987,649) {$\sigma=\sigma_2$}; \node[lab,below] at (905,768) {$t=t_0$};}}
\expandafter\def\csname LEfig3\endcsname{\LEpic{.0100}{%
  \draw (346,325) -- (346,689) -- (552,689) -- (552,325); \draw (346,383) -- (552,383);
  \node[lab,above] at (449,381) {$t=t_1$}; \node[lab,left] at (346,512) {$\sigma=\sigma_1$}; \node[lab,right] at (552,512) {$\sigma=\sigma_2$}; \node[lab,below] at (449,691) {$t=t_0$};}}
\expandafter\def\csname LEfig4\endcsname{\LEpic{.0100}{%
  \draw (367,316) -- (367,671) -- (568,671) -- (568,316); \draw (367,365) -- (568,365);
  \node[lab,above] at (467,363) {$t=T$}; \node[lab,left] at (367,494) {$\sigma=0$}; \node[lab,right] at (568,494) {$\sigma=1$}; \node[lab,below] at (467,673) {$t=0$};}}
\expandafter\def\csname LEfig5\endcsname{\LEpic{.0108}{\scriptsize%
  \draw (488,305) rectangle (741,686); \draw[gestr] (534,235) -- (534,835) (696,235) -- (696,835) (412,763) -- (812,763);
  \fill (615,305) circle[radius=2pt]; \node[lab,above] at (615,300) {$t=T$}; \node[lab,below] at (615,309) {$\frac12+Ti$};
  \node[lab,left] at (488,502) {$\sigma=1-a$}; \node[lab,right] at (534,502) {$\sigma=0$}; \node[lab,left] at (696,502) {$\sigma=1$}; \node[lab,right] at (741,502) {$\sigma=a$};
  \node[lab,above] at (615,684) {$t=q$}; \node[lab,below] at (615,765) {$t=0$};}}
\expandafter\def\csname LEfig6\endcsname{\LEpic{.0080}{%
  \begin{scope}\clip (623,612) .. controls (690,520) and (742,410) .. (765,250) -- (966,250) -- (966,612) -- cycle;
    \foreach \k in {0,...,16} \draw[schraff] (800+55*\k,250) -- ++(-400,400);\end{scope}
  \draw (765,250) .. controls (742,410) and (690,520) .. (623,612) -- (966,612);
  \draw[gestr] (484,252) -- (484,852) (814,250) -- (814,612) (814,668) -- (814,852) (381,799) -- (966,799);
  \node[lab,below] at (800,614) {$t=\lambda_{14}$}; \node[lab,left] at (484,728) {$\sigma=0$}; \node[lab,left] at (814,728) {$\sigma=1$}; \node[lab,below] at (660,801) {$t=0$};}}
\expandafter\def\csname LEfig7\endcsname{\LEpic{.0085}{%
  \draw[line width=.9pt] (588,208) .. controls (586,320) and (555,400) .. (496,463) -- (496,686) .. controls (555,749) and (586,829) .. (588,941); \draw[gestr] (609,208) -- (609,941);}}
\expandafter\def\csname LEfig8\endcsname{\LEpic{.0080}{%
  \draw (837,474) -- (408,474) -- (408,755) -- (837,755); \draw[gestr] (473,212) -- (473,1016);
  \node[lab,right] at (480,277) {$\sigma=1$}; \node[lab,above] at (673,472) {$t=\lambda_{19}$}; \node[lab,below] at (673,757) {$t=-\lambda_{19}$}; \node[lab,left] at (408,612) {$\sigma=\Theta$};}}
\expandafter\def\csname LEfig9\endcsname{\LEpic{.0085}{%
  \draw[line width=.9pt] (580,226) .. controls (577,338) and (548,418) .. (495,471) -- (495,689) .. controls (548,742) and (577,776) .. (580,888) -- (733,888) -- (733,226) -- cycle;}}
\expandafter\def\csname LEfig10\endcsname{\LEpic{.0115}{\scriptsize%
  \begin{scope}\clip (478,372) rectangle (912,522); \foreach \k in {0,...,24} \draw[schraff] (490+27*\k,372) -- ++(-160,160);\end{scope}
  \begin{scope}\clip (478,727) rectangle (912,880); \foreach \k in {0,...,24} \draw[schraff] (320+27*\k,727) -- ++(160,160);\end{scope}
  \draw (478,522) -- (912,522) -- (912,372) (478,727) -- (912,727) -- (912,880);
  \draw (550,522) -- (550,727) (653,522) -- (653,727) (754,522) -- (754,727) (857,522) -- (857,727);
  \draw[gestr] (485,625) -- (1085,625) (1010,375) -- (1010,890);
  \node[weiss,right] at (657,583) {$\sigma=\frac{-7}{2}$}; \node[weiss,right] at (758,583) {$\sigma=\frac{-5}{2}$}; \node[weiss,right] at (861,583) {$\sigma=\frac{-3}{2}$};
  \node[lab,anchor=base] at (905,362) {$\sigma=-1$}; \node[lab,anchor=base] at (1010,362) {$\sigma=0$};
  \node[lab,left] at (478,522) {$t=1$}; \node[lab,left] at (478,625) {$t=0$}; \node[lab,left] at (478,727) {$t=-1$};}}
\expandafter\def\csname LEfig11\endcsname{\LEpic{.0080}{%
  \draw (234,380) rectangle (751,585); \draw[gestr] (157,484) -- (833,484) (665,253) -- (665,717);
  \node[lab,above] at (484,378) {\textit{II}}; \node[lab,below] at (484,587) {\textit{IV}}; \node[lab,above left] at (234,484) {\textit{III}}; \node[lab,above right] at (751,484) {\textit{I}};}}
\expandafter\def\csname LEfig12\endcsname{\LEpic{.0084}{%
  \draw (732,163) arc[start angle=90,end angle=270,radius=.0084cm*235] -- cycle; \scriptsize \fill (732,398) circle[radius=2pt]; \node[lab,right] at (736,398) {$2$};
  \foreach \x in {520,574,602,628,654,680} \fill (\x,398) circle[radius=1.1pt];
  \node[lab,below] at (522,401) {$-n$}; \node[lab,below] at (602,401) {$-2$}; \node[lab,below] at (645,401) {$-1$}; \node[lab,below] at (684,401) {$0$};}}
\expandafter\def\csname LEfig13\endcsname{\LEpic{.0084}{%
  \draw (512,679) arc[start angle=-90,end angle=90,radius=.0084cm*232.5] -- cycle; \fill (512,446.5) circle[radius=2pt]; \node[lab,left] at (506,446) {$2$};}}
\expandafter\def\csname LEfig14\endcsname{\LEpic{.0090}{%
  \draw (333,330) rectangle (836,556); \fill (388,406) circle[radius=1.3pt] (612,406) circle[radius=1.3pt]; \node[lab,below] at (388,408) {$0$}; \node[lab,below] at (612,408) {$1$};
  \node[lab,above] at (584,328) {$t=\omega_2$}; \node[lab,below] at (584,558) {$t=-\omega_1$}; \node[lab,left] at (333,441) {$\sigma=-\frac14$}; \node[lab,right] at (836,441) {$\sigma=2$};}}
\PlainAgain
\makeatletter
\newcommand{\AltSigns}{\def\frac##1##2{##1/##2}\def\overline##1{##1 \ifnum\pdfstrcmp{\Here}{en}=0 bar\else quer\fi}\let\bar\overline
 \def\mathsf##1{##1}\let\mathfrak\mathsf \let\mathbf\mathsf \let\mathrm\mathsf \let\text\mathsf
 \def\alpha{α}\def\beta{β}\def\gamma{γ}\def\delta{δ}\def\varepsilon{ε}\def\zeta{ζ}\def\eta{η}\def\vartheta{ϑ}\def\varkappa{ϰ}\def\lambda{λ}\def\mu{μ}\def\xi{ξ}\def\varrho{ρ}\def\sigma{σ}\def\tau{τ}\def\varphi{φ}\def\psi{ψ}\def\omega{ω}%
 \def\Alpha{A}\def\Beta{B}\def\Gamma{Γ}\def\Delta{Δ}\def\Epsilon{E}\def\Eta{H}\def\Theta{Θ}\def\Xi{Ξ}\def\Phi{Φ}\def\Psi{Ψ}\def\Omega{Ω}%
 \def\leq{≤}\def\geq{≥}\def\equiv{≡}\def\cdot{·}\def\infty{∞}\def\pm{±}\def\dots{...}\let\ldots\dots \let\cdots\dots}
\newcommand{\Described}[2]{\begingroup\AltSigns\let\HyPsd@Warning\@gobble\pdfstringdef\Alt@{#1}\expandafter\endgroup\expandafter\Described@\expandafter{\Alt@}{#2}}
\newcommand{\Described@}[2]{\leavevmode\pdfliteral page{/Span<</Alt(#1)>>BDC}#2\pdfliteral page{EMC}}
\makeatother
\newcommand{\Figs}[1]{\par\begin{figure}[!htb]\centering#1\end{figure}}
\newcommand{\Fig}[2]{\hskip 5mm plus 1fil\begin{tabular}[b]{@{}c@{}}\AtKey{\Here-fig-#1}\Described{#2}{{\catcode`\;=12 \LEfig{#1}}}\\[5pt]\small \ifnum\pdfstrcmp{\Here}{en}=0 Figure\else Figur\fi~#1\end{tabular}\hskip 5mm plus 1fil\penalty0}

\UnitName{de}{1}{Vorwort}
\UnitName{de}{2}{Erster Teil, §~1}
\UnitName{de}{3}{Erster Teil, §~2}
\UnitName{de}{4}{Erster Teil, §~3}
\UnitName{de}{5}{Erster Teil, §~4}
\UnitName{de}{6}{Erster Teil, §~5}
\UnitName{de}{7}{Erster Teil, §~6}
\UnitName{de}{8}{Erster Teil, §~7}
\UnitName{de}{9}{Erster Teil, §~8}
\UnitName{de}{10}{Erster Teil, §~9}
\UnitName{de}{11}{Erstes Kapitel, §~10}
\UnitName{de}{12}{Erstes Kapitel, §~11}
\UnitName{de}{13}{Erstes Kapitel, §~12}
\UnitName{de}{14}{Erstes Kapitel, §~13}
\UnitName{de}{15}{Zweites Kapitel, §~14}
\UnitName{de}{16}{Zweites Kapitel, §~15}
\UnitName{de}{17}{Zweites Kapitel, §~16}
\UnitName{de}{18}{Zweites Kapitel, §~17}
\UnitName{de}{19}{Zweites Kapitel, §~18}
\UnitName{de}{20}{Drittes Kapitel, §~19}
\UnitName{de}{21}{Drittes Kapitel, §~20}
\UnitName{de}{22}{Viertes Kapitel, §~21}
\UnitName{de}{23}{Viertes Kapitel, §~22}
\UnitName{de}{24}{Viertes Kapitel, §~23}
\UnitName{de}{25}{Fünftes Kapitel, §~24}
\UnitName{de}{26}{Fünftes Kapitel, §~25}
\UnitName{de}{27}{Fünftes Kapitel, §~26}
\UnitName{de}{28}{Historische Bemerkungen}
\UnitName{de}{29}{Bemerkungen zu den Paragraphen}
\UnitName{en}{1}{Foreword}
\UnitName{en}{2}{Part One, §~1}
\UnitName{en}{3}{Part One, §~2}
\UnitName{en}{4}{Part One, §~3}
\UnitName{en}{5}{Part One, §~4}
\UnitName{en}{6}{Part One, §~5}
\UnitName{en}{7}{Part One, §~6}
\UnitName{en}{8}{Part One, §~7}
\UnitName{en}{9}{Part One, §~8}
\UnitName{en}{10}{Part One, §~9}
\UnitName{en}{11}{Chapter One, §~10}
\UnitName{en}{12}{Chapter One, §~11}
\UnitName{en}{13}{Chapter One, §~12}
\UnitName{en}{14}{Chapter One, §~13}
\UnitName{en}{15}{Chapter Two, §~14}
\UnitName{en}{16}{Chapter Two, §~15}
\UnitName{en}{17}{Chapter Two, §~16}
\UnitName{en}{18}{Chapter Two, §~17}
\UnitName{en}{19}{Chapter Two, §~18}
\UnitName{en}{20}{Chapter Three, §~19}
\UnitName{en}{21}{Chapter Three, §~20}
\UnitName{en}{22}{Chapter Four, §~21}
\UnitName{en}{23}{Chapter Four, §~22}
\UnitName{en}{24}{Chapter Four, §~23}
\UnitName{en}{25}{Chapter Five, §~24}
\UnitName{en}{26}{Chapter Five, §~25}
\UnitName{en}{27}{Chapter Five, §~26}
\UnitName{en}{28}{Historical remarks}
\UnitName{en}{29}{Remarks on the sections}

\begin{document}
\Drop{cover}{0}{Edmund Landau}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1918}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Edmund Landau}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}\raggedright Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale\par}
\vskip 5mm
\noindent{\Large\color{Ink}\raggedright Introduction to the Elementary and Analytic Theory of Algebraic Numbers and Ideals\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large A small book that grew out of lectures in Berlin and Göttingen. The first part takes the shortest way to Dedekind's main theorem: every ideal of an algebraic number field is a product of prime ideals in exactly one way. The second part begins with a theorem that was only months old when Landau wrote. Hecke had shown that Dedekind's zeta function can be continued over the whole plane and satisfies a functional equation. With its help Landau proves his prime ideal theorem of 1903 in a sharper form. Every step is written out, and the foreword lists the little that a reader has to know beforehand.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Leipzig and Berlin 1918}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-6}{The main theorem on ideals}\par\smallskip
\Go{en-1}{Landau's foreword}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{III--V}{Vorwort}{Foreword}
\ORow{B}{P1}{Erster Teil. Elementare Idealtheorie}{Part One. Elementary ideal theory}
\URow{2}{§~1}{1--3}{Von den Polynomen}{On polynomials}
\URow{3}{§~2}{3--9}{Von den algebraischen Zahlen}{On algebraic numbers}
\URow{4}{§~3}{9--17}{Von den algebraischen Zahlkörpern}{On algebraic number fields}
\URow{5}{§~4}{17--20}{Von den Idealen}{On ideals}
\URow{6}{§~5}{20--26}{Von den Primidealen}{On prime ideals}
\URow{7}{§~6}{26--33}{Von den Normen der Ideale}{On the norms of ideals}
\URow{8}{§~7}{34--40}{Hilfssätze über lineare Funktionen}{Lemmas on linear functions}
\URow{9}{§~8}{40--45}{Von der Einteilung der Ideale in Klassen}{On the division of ideals into classes}
\URow{10}{§~9}{46--54}{Von den Einheiten}{On units}
\ORow{B}{P2}{Zweiter Teil. Analytische Idealtheorie}{Part Two. Analytic ideal theory}
\ORow{P}{C1}{Erstes Kapitel. Fortsetzung der Dedekindschen Zetafunktion}{Chapter One. Continuation of the Dedekind zeta function}
\URow{11}{§~10}{55--58}{Einfachste Eigenschaften der Dedekindschen Zetafunktion}{Simplest properties of the Dedekind zeta function}
\URow{12}{§~11}{58--64}{Hilfssätze über Thetafunktionen}{Lemmas on theta functions}
\URow{13}{§~12}{64--66}{Die Heckesche Thetaformel}{Hecke's theta formula}
\URow{14}{§~13}{66--76}{Die Heckesche Funktionalgleichung für $\zeta(s;\,\mathfrak{K})$ und $\zeta(s)$}{Hecke's functional equation for $\zeta(s;\,\mathfrak{K})$ and $\zeta(s)$}
\ORow{P}{C2}{Zweites Kapitel. Von den Wurzeln der Zetafunktion im kritischen Streifen}{Chapter Two. On the roots of the zeta function in the critical strip}
\URow{15}{§~14}{76--84}{Hilfssätze aus der Funktionentheorie}{Lemmas from the theory of functions}
\URow{16}{§~15}{84--91}{Über die Ordinaten der Wurzeln von $\zeta(s)$ im kritischen Streifen}{On the ordinates of the roots of $\zeta(s)$ in the critical strip}
\URow{17}{§~16}{92--96}{Produktzerlegung der ganzen Funktion $(s - 1)\,\zeta(s)$}{Decomposition of the entire function $(s - 1)\,\zeta(s)$ into a product}
\URow{18}{§~17}{97--100}{Nochmals $N(T)$}{$N(T)$ once more}
\URow{19}{§~18}{101--103}{Nichtverschwinden von $\zeta(s)$ in einem Teile des kritischen Streifens}{Nonvanishing of $\zeta(s)$ in part of the critical strip}
\ORow{P}{C3}{Drittes Kapitel. Der Primidealsatz}{Chapter Three. The prime ideal theorem}
\URow{20}{§~19}{104--107}{Weitere Hilfssätze über die Zetafunktion}{Further lemmas on the zeta function}
\URow{21}{§~20}{107--112}{Beweis des Primidealsatzes}{Proof of the prime ideal theorem}
\ORow{P}{C4}{Viertes Kapitel. Verallgemeinerung der Riemann- von Mangoldtschen Primzahlformel}{Chapter Four. Generalization of the Riemann–von Mangoldt prime number formula}
\URow{22}{§~21}{112--114}{Weitere Hilfssätze über die Zetafunktion}{Further lemmas on the zeta function}
\URow{23}{§~22}{114--118}{Die Primidealformel}{The prime ideal formula}
\URow{24}{§~23}{118--120}{Von der Reihe $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$}{On the series $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$}
\ORow{P}{C5}{Fünftes Kapitel. Die Anzahl der Ideale mit Norm $\leq x$}{Chapter Five. The number of ideals with norm $\leq x$}
\URow{25}{§~24}{120--124}{Elementare Abschätzungen}{Elementary estimates}
\URow{26}{§~25}{124--131}{Hilfssätze über einige Integrale}{Lemmas on some integrals}
\URow{27}{§~26}{131--138}{Die Idealfunktion}{The ideal function}
\URow{28}{}{139--141}{Historische Bemerkungen}{Historical remarks}
\URow{29}{}{141--143}{Bemerkungen zu den einzelnen Paragraphen}{Remarks on the individual sections}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Vorwort}
\FrontTitle{\Pg{III}Vorwort.}

Dies Büchlein entstammt aus Vorlesungen, die ich oft in Berlin und Göttingen gehalten habe; es verfolgt einen doppelten Zweck.

Bekanntlich ist die Zahlentheorie trotz ihrer Einfachheit und Schönheit bei den meisten Mathematikern wenig beliebt. Ihr schönster Teil, die Theorie der \Example{4}algebraischen Zahlen, ist überdies nur wenigen bekannt; und doch liegt schon von der Hand des Begründers, Richard Dedekinds, seit fast einem halben Jahrhundert eine vollständige und in klassischer Korrektheit durchgeführte Darstellung des Gebietes vor. Hier und in den anderen Lehrbüchern ist der Stoff so umfangreich, daß sie dem Forscher viel geleistet, aber leider wenig neue Schüler diesem herrlichen Gegenstand gewonnen haben. Darum setze ich mir im ersten Teil des Büchleins nur das eine Ziel, bis zu Dedekinds Hauptsatz hinan und ein kleines Stück weiter zu führen. Diesen Hauptsatz wird der Leser auf \Go{\Here-p-25}{S. 25} lernen: \emph{Jedes Ideal eines \Example{3}algebraischen Zahlkörpers ist eindeutig als Produkt von \Example{36}Primidealen darstellbar.} Nach seiner Entdeckung folgten einfachere Beweise dieses Satzes; aber eine lückenlose Darstellung des z. Z. kürzesten Beweises für Anfänger gab es bisher nicht. In meinem ersten Teile, der durch kein Zitat unterbrochen ist (am Schluß folgen historische Bemerkungen zum ganzen Buch), werde ich den Leser auf diesem kürzesten Wege mühelos zum Hauptsatz führen. Der Leser braucht nur folgendes zu kennen: Aus der elementaren Zahlentheorie den Satz von der eindeutigen Zerlegung der gewöhnlichen Zahlen in Primzahlen. Aus der elementaren Algebra den Fundamentalsatz von der Wurzelexistenz einer algebraischen Gleichung und den Hauptsatz über symmetrische Funktionen. Aus der Determinantentheorie die Grundeigenschaften der Determinanten und die folgenden zwei Sätze über $n$ lineare Gleichungen mit $n$ Unbekannten: 1. Wenn die Determinante der Koeffizienten der Unbekannten nicht verschwindet, haben die Gleichungen genau eine in bekannter Weise durch Determinantenquotienten darstellbare Lösung. 2. Wenn die Gleichungen homogen, die Koeffizienten rational sind und deren Determinante verschwindet, sind die Gleichungen stets in rationalen, nicht sämtlich verschwindenden Zahlen lösbar.

\Pg{IV}Soviel über den ersten Teil. Der Leser, der nur die Hauptsachen aus der klassischen Theorie lernen will, möge sogar mit \Go{\Here-6}{§ 5} oder § \Go{\Here-7}{6} aufhören. Von \Go{\Here-8}{§ 7} an werden übrigens die Elemente des \Example{32}Matrizenkalküls benutzt.

Der andere Zweck meines Buches besteht darin, endlich einmal die Grundtatsachen der analytischen Idealtheorie, insbesondere meinen „\Example{38}Primidealsatz“ vom Jahre 1903 zur Kenntnis eines größeren Kreises von Mathematikern zu bringen. Unter Kenntnis verstehe ich lückenloses Durchdenken der Beweiskette von Anfang bis zu Ende. Der Primidealsatz (\Go{\Here-p-111}{S. 111}) besagt in der Hauptsache: \emph{In jedem algebraischen Zahlkörper gibt es \Example{5}asymptotisch gleich viele Primideale.} Sein Beweis war lange gesucht worden. Auch heute kann man den Satz nicht wesentlich einfacher beweisen. Ich benutzte damals einen geometrischen, fast trivialen Hilfssatz von Weber über Gitterpunkte in der $n$ten Dimension, dessen Beweis mit arithmetischer Strenge darzustellen etwas langwierig wäre. Und doch hätte ich den Primidealsatz in diesem Buche auf meinem alten Wege bewiesen, wenn nicht erfreulicherweise vor einigen Monaten die bedeutende, der künftigen Entwickelung neue Wege weisende Entdeckung von Herrn Hecke (\Go{\Here-p-74}{S. 74}) gemacht worden wäre: \emph{Die \Example{9}Dedekindsche Zetafunktion ist in der ganzen Ebene \Example{14}fortsetzbar und genügt einer \Example{15}Funktionalgleichung.} Durch Verbindung des Heckeschen Satzes mit den Methoden der modernen Primzahltheorie ergibt sich sofort eine Fülle neuer Resultate.

Ich werde somit im zweiten Teile erst den Heckeschen Satz beweisen, dann meinen alten Primidealsatz in neu verschärfter Fassung und manche anderen neuen Gesetze. Insbesondere bewähren meine Methoden ihre Kraft bei Problemen der analytischen Idealtheorie, die mit der Verteilung der Primideale nichts zu tun haben; nicht nur brauche ich im gegenwärtigen Buch die seinerzeit von Weber aus seinem Hilfssatz gefolgerte asymptotische \Example{1}Abschätzung der Anzahl aller Ideale nicht; sondern nachträglich ergibt sich diese Abschätzung schärfer, als bisher bekannt war.

In diesem zweiten Teil setze ich nichts aus der Primzahltheorie oder sonstigen analytischen Zahlentheorie voraus, sondern --- außer den Vorkenntnissen des ersten Teils und diesem selbst --- nur die Elemente der Theorie der Funktionen einer komplexen Variablen. Umgekehrt lernt der Leser z. B. den „\Example{40}Primzahlsatz“ als Spezialfall des Primidealsatzes kennen und die Riemannsche Zetafunktion als Spezialfall der Dedekindschen Zetafunktion. Aus meinem \emph{Handbuch der Lehre von der Verteilung der Primzahlen} (Leipzig und Berlin, Teubner, 1909) zitiere ich nur Beweise neuerer Hilfssätze der reinen Funktionentheorie, welche unabhängig von seinem sonstigen Text lesbar sind.

\Pg{V}Es kann also jeder Student in den Anfangssemestern meinen ersten Teil und jeder Student in mittleren Semestern meinen zweiten Teil lesen, wenn er nur vorher die genannten algebraischen Grundlagen erworben hat und (für meinen zweiten Teil) etwa den Stoff einiger Abschnitte der beiden Göschen-Bändchen von Herrn Knopp über Funktionentheorie kennt.

Ich bin den Herren Privatdozent Dr. Bernays in Zürich, Dr. Kober in Beuthen, Prof. Dr. Lichtenstein in Berlin, Direktor Dr. Ziegel in Berlin und Frau Müller in Göttingen sehr dankbar dafür, daß sie mich bei der Korrektur unterstützt haben.

Göttingen, den 11. Juni 1917.

{\raggedleft Edmund Landau.\par}

\KOpening{P1}{1}{\Pg{1}Erster Teil.}{Elementare Idealtheorie.}{Erster Teil. Elementare Idealtheorie}

\setcounter{footnote}{0}\PaperStart{2}{§ 1. Von den Polynomen}
\SecTitle{§~1.}{Von den \Example{35}Polynomen.}

\AtKey{\Here-th-d-1}\textbf{Definition 1:} \emph{Unter Polynom werde in der Folge eine \Example{19}ganze rationale Funktion einer Variabeln $x$ mit rationalen Koeffizienten verstanden.}

\AtKey{\Here-th-d-2}\textbf{Definition 2:} \emph{Ist ein Polynom nicht identisch $0$, ist es also von der Gestalt}
\[f(x) = a_n x^n + a_{n-1} x^{n-1} + \cdots + a_0,\]
\emph{wo $a_n \gtrless 0$ ist, so heißt $n$ der Grad dieses Polynoms.}

\AtKey{\Here-th-t-1}\textbf{Satz 1:} \emph{Das Produkt eines Polynoms $n_1$ten Grades und eines Polynoms $n_2$ten Grades ist ein Polynom $(n_1 + n_2)$ten Grades.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-d-3}\textbf{Definition 3:} \emph{Sind $f(x)$ und $g(x)$ Polynome, davon $f(x)$ nicht identisch $0$, so heißt $g(x)$ durch $f(x)$ teilbar, wenn $g(x)$ gleich dem Produkt von $f(x)$ mit einer gewissen ganzen rationalen Funktion ist (die eo ipso rationale Koeffizienten hat). Bezeichnung:}
\[f(x) \mid g(x).\]

\AtKey{\Here-th-t-2}\textbf{Satz 2:} \emph{Aus $f(x) \mid g(x)$, $g(x) \mid f(x)$ folgt $f(x) = cg(x)$, wo $c$ eine rationale Zahl ist.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-1}{1} hat $f(x)$ denselben Grad wie $g(x)$.

\AtKey{\Here-th-t-3}\textbf{Satz 3:} \emph{Es seien $f(x)$ und $g(x)$ zwei Polynome, keines davon identisch $0$. Dann gibt es ein Polynom $h(x)$ derart, daß erstens}
\FA{0-1}\[h(x) \mid f(x), \quad h(x) \mid g(x) \tag{1}\]
\emph{ist; zweitens bei passender Wahl zweier Polynome $F(x)$, $G(x)$}
\FA{0-2}\[h(x) = F(x) f(x) + G(x) g(x). \tag{2}\]

\textbf{Beweis:} Unter allen nicht identisch verschwindenden Polynomen $h(x)$ der Gestalt \FR{0-2}{(2)} wähle ich eines kleinstmöglichen Grades. Ich behaupte, daß es \FR{0-1}{(1)} erfüllt. Denn wäre z. B. $f(x)$ nicht durch $h(x)$ teilbar, so wäre nach dem gewöhnlichen Divisionsverfahren
\[f(x) = q(x) h(x) + r(x),\]
\Pg{2}wo $q(x)$ und $r(x)$ Polynome sind und $r(x)$ kleineren Grad hat als $h(x)$; und es wäre
\[\begin{aligned} r(x) &= f(x) - q(x) h(x) = f(x) - q(x) (F(x) f(x) + G(x) g(x)) \\ &= F_1(x) f(x) + G_1(x) g(x). \end{aligned}\]

\AtKey{\Here-th-t-4}\textbf{Satz 4:} \emph{Es seien $f(x)$ und $g(x)$ zwei Polynome, keines davon identisch $0$. Dann gibt es genau ein Polynom $d(x)$ mit höchstem Koeffizienten $1$ derart, daß erstens}
\FA{0-3}\[d(x) \mid f(x), \quad d(x) \mid g(x) \tag{3}\]
\emph{ist; zweitens jedes $k(x)$, das}
\FA{0-4}\[k(x) \mid f(x), \quad k(x) \mid g(x) \tag{4}\]
\emph{erfüllt, auch der Bedingung}
\FA{0-5}\[k(x) \mid d(x) \tag{5}\]
\emph{genügt.}

\textbf{Beweis:} 1. Unter den $h(x)$, die den Satz \Go{\Here-th-t-3}{3} erfüllen, gibt es eines, $d(x)$, mit höchstem Koeffizienten $1$, da mit $h(x)$ auch $ch(x)$ für rationales $c \gtrless 0$ den Bedingungen des Satzes \Go{\Here-th-t-3}{3} genügt. Erstens geht dies $d(x)$ in $f(x)$ und $g(x)$ auf; zweitens folgt \FR{0-5}{(5)} aus \FR{0-4}{(4)} wegen
\FA{0-6}\[d(x) = F_2(x) f(x) + G_2(x) g(x). \tag{6}\]

2. Wenn zwei Polynome $d_1(x)$, $d_2(x)$ die Bedingungen des Satzes \Go{\Here-th-t-4}{4} erfüllen, so folgt wegen $d_1(x) \mid d_2(x)$, $d_2(x) \mid d_1(x)$ nach Satz \Go{\Here-th-t-2}{2}, daß sie sich nur um einen konstanten Faktor unterscheiden; und dieser ist $1$, da $d_1(x)$ und $d_2(x)$ den höchsten Koeffizienten $1$ haben.

\AtKey{\Here-th-d-4}\textbf{Definition 4:} \emph{Das $d(x)$ des Satzes \textup{\Go{\Here-th-t-4}{4}} heißt der \Example{22}größte gemeinsame Teiler von $f(x)$ und $g(x)$.}

\AtKey{\Here-th-d-5}\textbf{Definition 5:} \emph{Ist $d(x) = 1$, also jeder gemeinsame Teiler von $f(x)$ und $g(x)$ eine Konstante, so heißen $f(x)$ und $g(x)$ \Example{42}teilerfremd.}

\AtKey{\Here-th-t-5}\textbf{Satz 5:} \emph{Ein Polynom nullten Grades ist zu jedem nicht identisch verschwindenden Polynom teilerfremd.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-6}\textbf{Satz 6:} \emph{$f(x)$ und $g(x)$ seien zwei Polynome, keines davon identisch $0$. Dann und nur dann, wenn $f(x)$ und $g(x)$ teilerfremd sind, haben die Gleichungen $f(x) = 0$ und $g(x) = 0$ keine Wurzel gemeinsam.}

\textbf{Beweis:} 1. Aus $f(\xi) = 0$, $g(\xi) = 0$ folgt $d(\xi) = 0$ wegen \FR{0-6}{(6)}, so daß $d(x)$ nicht konstant $1$ ist.

2. Ist $d(x)$ nicht konstant $1$, also von positivem Grade, so hat $d(x) = 0$ nach dem Fundamentalsatz der Algebra eine Wurzel $\xi$, die dann wegen \FR{0-3}{(3)} auch den Gleichungen $f(x) = 0$, $g(x) = 0$ genügt.

\AtKey{\Here-th-d-6}\Pg{3}\textbf{Definition 6:} \emph{Ein Polynom $f(x)$, das nicht identisch $0$ ist, heißt reduzibel bzw. \Example{28}irreduzibel, wenn es eine bzw. keine Zerlegung}
\FA{0-7}\[f(x) = f_1(x) f_2(x) \tag{7}\]
\emph{in zwei Polynome positiven Grades gibt.}

\AtKey{\Here-th-t-7}\textbf{Satz 7:} \emph{Jedes Polynom des Grades $0$ oder $1$ ist irreduzibel.}

\textbf{Beweis:} Folgt aus Satz \Go{\Here-th-t-1}{1}.

\AtKey{\Here-th-t-8}\textbf{Satz 8:} \emph{Mit $f(x)$ ist auch $cf(x)$, wo $c \gtrless 0$ und rational ist, irreduzibel.}

\textbf{Beweis:} Aus $cf(x) = f_1(x) f_2(x)$ folgt $f(x) = \frac{1}{c} f_1(x) f_2(x) = f_3(x) f_2(x)$, wo mit $f_1$, $f_2$ auch $f_3$, $f_2$ positiven Grad haben.

\AtKey{\Here-th-t-9}\textbf{Satz 9:} \emph{Es sei $f(x)$ irreduzibel, $g(x)$ irgend ein Polynom. Es gebe eine Wurzel $\xi$ der Gleichung}
\FA{0-8}\[f(x) = 0, \tag{8}\]
\emph{so daß}
\FA{0-9}\[g(\xi) = 0 \tag{9}\]
\emph{ist. Dann ist}
\FA{0-10}\[f(x) \mid g(x), \tag{10}\]
\emph{also für jede Wurzel $\eta$ von \textup{\FR{0-8}{(8)}} auch}
\[g(\eta) = 0.\]

\textbf{Beweis:} 1. Wenn $g(x)$ identisch $0$ ist, ist \FR{0-10}{(10)} natürlich erfüllt.

2. Wenn $g(x)$ nicht identisch $0$ ist, werde der größte gemeinsame Teiler $d(x)$ von $f(x)$ und $g(x)$ betrachtet. Wegen $d(x) \mid f(x)$ und der Irreduzibilität von $f(x)$ ist $d(x) = 1$ oder $d(x) = cf(x)$; ersteres geht nicht wegen \FR{0-9}{(9)} und Satz \Go{\Here-th-t-6}{6}; also ist $d(x) = cf(x)$, $cf(x) \mid g(x)$, $f(x) \mid g(x)$.

\AtKey{\Here-th-t-10}\textbf{Satz 10:} \emph{Ein irreduzibles Polynom $f(x)$ hat mit keinem Polynom niedrigeren Grades $g(x)$ eine Wurzel gemeinsam.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-9}{9} wäre sonst $f(x) \mid g(x)$, was Satz \Go{\Here-th-t-1}{1} widerspricht.

\AtKey{\Here-th-t-11}\textbf{Satz 11:} \emph{Ein irreduzibles Polynom $f(x)$ hat keine mehrfache Wurzel.}

\textbf{Beweis:} Sonst hätte $f(x)$ mindestens den Grad $2$ und mit dem Polynom niedrigeren Grades $f'(x)$ eine Wurzel gemeinsam, gegen Satz \Go{\Here-th-t-10}{10}.

\setcounter{footnote}{0}\PaperStart{3}{§ 2. Von den algebraischen Zahlen}
\SecTitle{§~2.}{Von den algebraischen Zahlen.}

\AtKey{\Here-th-d-7}\textbf{Definition 7:} \emph{Eine komplexe Zahl $\vartheta$ heißt algebraische Zahl, wenn es mindestens ein nicht identisch verschwindendes Polynom $f(x)$ gibt, so daß}
\[f(\vartheta) = 0\]
\emph{ist.}

\AtKey{\Here-th-t-12}\textbf{Satz 12:} \emph{Jede algebraische Zahl $\vartheta$ genügt mindestens einer Gleichung}
\[g(\vartheta) = 0,\]
\Pg{4}\emph{wo $g(x)$ ein nicht identisch verschwindendes Polynom mit ganzzahligen Koeffizienten ist.}

\textbf{Beweis:} In dem $f(x)$ der Definition \Go{\Here-th-d-7}{7} sei, wenn nicht schon alle Koeffizienten ganz sind, $r$ der Hauptnenner der nicht verschwindenden Koeffizienten; dann hat man nur $rf(x) = g(x)$ zu setzen.

\AtKey{\Here-th-t-13}\textbf{Satz 13:} \emph{Jede rationale Zahl $a$ ist algebraisch.}

\textbf{Beweis:} Man nehme $f(x) = x - a$.

\AtKey{\Here-th-t-14}\textbf{Satz 14:} \emph{Jede algebraische Zahl $\vartheta$ genügt wenigstens einer Gleichung $f(x) = 0$, wo $f(x)$ irreduzibel ist.}

\textbf{Beweis:} Unter allen Polynomen, die für $x = \vartheta$ verschwinden, sei $f(x)$ eines von kleinstem Grad. Ich behaupte, daß dies $f(x)$ irreduzibel ist. Sonst folgte aus \FR{0-7}{(7)}, wo $f_1(x)$ und $f_2(x)$ kleineren Grad haben als $f(x)$, daß $f_1(\vartheta) = 0$ oder $f_2(\vartheta) = 0$ wäre.

\AtKey{\Here-th-t-15}\textbf{Satz 15:} \emph{Jede algebraische Zahl $\vartheta$ genügt genau einer Gleichung $f(x) = 0$, wo $f(x)$ irreduzibel ist und den höchsten Koeffizienten $1$ hat.}

\textbf{Beweis:} Aus Satz \Go{\Here-th-t-14}{14} und Satz \Go{\Here-th-t-8}{8} folgt die Existenz mindestens eines solchen $f(x)$. Wenn $f(x)$ und $F(x)$ diese Eigenschaft haben, ist nach Satz \Go{\Here-th-t-9}{9} sowohl $f(x) \mid F(x)$ als auch $F(x) \mid f(x)$, also $f(x) = F(x)$.

\AtKey{\Here-th-d-8}\textbf{Definition 8:} \emph{Ist $\vartheta$ eine algebraische Zahl, $f(x)$ das Polynom des Satzes \textup{\Go{\Here-th-t-15}{15}} und $n$ sein Grad, so sagt man: $\vartheta$ ist eine algebraische Zahl $n$ten Grades, und die nach Satz \textup{\Go{\Here-th-t-11}{11}} verschiedenen Wurzeln $\vartheta_1, \cdots, \vartheta_n$ von $f(x) = 0$ (deren eine $\vartheta$ ist) heißen die zu $\vartheta$ konjugierten algebraischen Zahlen.}

\AtKey{\Here-th-t-16}\textbf{Satz 16:} \emph{Die zu einer algebraischen Zahl $n$ten Grades $\vartheta$ konjugierten Zahlen sind auch algebraische Zahlen $n$ten Grades.}

\textbf{Beweis:} Sie gehören zu demselben irreduzibeln $f(x)$.

\AtKey{\Here-th-t-17}\textbf{Satz 17:} \emph{Wenn ein Polynom $g(x)$ für eine algebraische Zahl verschwindet, so verschwindet $g(x)$ für die konjugierten Zahlen.}

\textbf{Beweis:} Folgt aus Satz \Go{\Here-th-t-9}{9}.

\AtKey{\Here-th-d-9}\textbf{Definition 9:} \emph{$\vartheta$ heißt eine \Example{17}ganze algebraische Zahl, wenn es ein Polynom}
\[g(x) = x^m + b_{m-1} x^{m-1} + \cdots + b_0\]
\emph{mit höchstem Koeffizienten $1$ und ganzzahligen übrigen Koeffizienten gibt, so daß}
\[g(\vartheta) = 0\]
\emph{ist.}

\AtKey{\Here-th-t-18}\textbf{Satz 18:} \emph{Jede \Example{20}ganze rationale Zahl ist zugleich eine ganze algebraische Zahl; keine der übrigen rationalen Zahlen ist ganz algebraisch.}

\textbf{Beweis:} 1. Ist $a$ eine ganze rationale Zahl, so ist sie Wurzel von
\[g(x) = x - a = 0.\]

\Pg{5}2. Ist das rationale, von 0 verschiedene $\frac{q}{r}$ ($q$, $r$ ganz und teilerfremd) eine ganze algebraische Zahl, so folgt aus
\[\left(\frac{q}{r}\right)^m + b_{m-1}\left(\frac{q}{r}\right)^{m-1} + \cdots + b_0 = 0,\]
wo die $b$ ganze rationale Zahlen sind,
\[q^m + b_{m-1}rq^{m-1} + \cdots + b_0r^m = 0,\]
so daß $r$ in $q^m$ aufgeht. Daher ist $r = \pm 1$, $\frac{q}{r}$ ganz rational.

\AtKey{\Here-th-d-10}\textbf{Definition 10:} \emph{Von jetzt ab bedeutet ganze Zahl kurz den Begriff ganze algebraische Zahl; ganze rationale Zahl das übliche $0, \pm 1, \pm 2, \cdots$.}

\AtKey{\Here-th-t-19}\textbf{Satz 19:} \emph{Die zu einer ganzen Zahl konjugierten Zahlen sind ganz.}

\textbf{Beweis:} $\vartheta$ genüge der Gleichung
\[g(x) = x^m + b_{m-1}x^{m-1} + \cdots + b_0 = 0\]
mit ganzen rationalen $b$. Nach Satz \Go{\Here-th-t-17}{17} ist für die zu $\vartheta$ konjugierten Zahlen $g(x) = 0$.

\AtKey{\Here-th-t-20}\textbf{Satz 20:} \emph{Ist $\vartheta$ algebraisch, so gibt es ein ganzes rationales positives $r$ derart, daß $r\vartheta$ ganz ist.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-12}{12} ist bei passender Wahl von $m, c_m, \cdots, c_0$
\[c_m\vartheta^m + \cdots + c_0 = 0,\]
wo die $c$ ganz rational sind, aber $c_m \gtrless 0$ ist. Also ist
\[\begin{gathered} (c_m\vartheta)^m + c_{m-1}(c_m\vartheta)^{m-1} + c_{m-2}c_m(c_m\vartheta)^{m-2} + \cdots + c_0c_m^{m-1} = 0, \\ (|c_m|\vartheta)^m \pm c_{m-1}(|c_m|\vartheta)^{m-1} + \cdots \pm c_0c_m^{m-1} = 0, \end{gathered}\]
so daß $|c_m|\vartheta$ ganz ist.

\AtKey{\Here-th-t-21}\textbf{Satz 21:} \emph{1. $\vartheta$ sei eine komplexe Zahl. Es gebe ein ganzes rationales $k \geq 1$ und $k$ komplexe, nicht sämtlich verschwindende Zahlen $\xi_1, \cdots, \xi_k$, so daß}
\FA{0-11}\[\left\{\begin{array}{l} \vartheta\xi_1 = a_{11}\xi_1 + \cdots + a_{1k}\xi_k, \\ \dots \\ \vartheta\xi_k = a_{k1}\xi_1 + \cdots + a_{kk}\xi_k \end{array}\right. \tag{11}\]
\emph{ist, wo die $k^2$ Koeffizienten $a$ rational sind. Dann ist $\vartheta$ algebraisch und zwar von höchstens $k$tem Grade.}

\emph{2. Sind die $k^2$ Koeffizienten $a$ sogar ganz rational, so ist $\vartheta$ ganz.}

\textbf{Beweis:} Beide Behauptungen folgen daraus, daß das Gleichungssystem \FR{0-11}{(11)} als $k$ homogene lineare Gleichungen mit den nicht sämtlich \Pg{6}verschwindenden Unbekannten $\xi_1, \cdots, \xi_k$ angesehen werden kann. Aus \FR{0-11}{(11)} folgt ja deswegen
\[0 = \begin{vmatrix} \vartheta - a_{11}, & -a_{12}, & \cdots, & -a_{1k} \\ \dots & \dots & \dots & \dots \\ -a_{k1}, & -a_{k2}, & \cdots, & \vartheta - a_{kk} \end{vmatrix} = \vartheta^k + c_{k-1}\vartheta^{k-1} + \cdots + c_0\]
mit 1. rationalen $c$, 2. ganzen rationalen $c$.

\AtKey{\Here-th-t-22}\textbf{Satz 22:} \emph{$\alpha$ und $\beta$ seien algebraisch bzw. sogar ganz. Dann ist $\alpha + \beta$, $\alpha - \beta$ und $\alpha\beta$ algebraisch bzw. sogar ganz.}

\textbf{Beweis:} $\alpha$ und $\beta$ genügen nach Voraussetzung Gleichungen
\[\begin{gathered} \alpha^n + a_{n-1}\alpha^{n-1} + \cdots + a_0 = 0, \\ \beta^m + b_{m-1}\beta^{m-1} + \cdots + b_0 = 0, \end{gathered}\]
wo $n > 0$, $m > 0$ ist und die $a$, $b$ rational bzw. ganz rational sind. Ich setze $k = nm$ und in irgend einer Anordnung
\[\begin{gathered} \xi_1, \cdots, \xi_k = 1, \alpha, \cdots, \alpha^{n-1}; \beta, \alpha\beta, \cdots, \alpha^{n-1}\beta; \cdots; \beta^{m-1}, \\ \alpha\beta^{m-1}, \cdots, \alpha^{n-1}\beta^{m-1}, \end{gathered}\]
kurz
\[\xi = \alpha^N\beta^M, \qquad 0 \leq N < n, 0 \leq M < m.\]
Dann ist für jedes dieser $\xi$
\[\alpha\xi = \alpha^{N+1}\beta^M = \left\{\begin{array}{ll} \text{einem } \xi_j & \text{für } N < n - 1, \\ (-a_{n-1}\alpha^{n-1} - \cdots - a_0)\beta^M & \text{für } N = n - 1, \end{array}\right.\]
also jedenfalls
\FA{0-12}\[\alpha\xi = c_1\xi_1 + \cdots + c_k\xi_k, \tag{12}\]
wo die $c$ rational bzw. ganz rational sind. Ebenso
\FA{0-13}\[\beta\xi = d_1\xi_1 + \cdots + d_k\xi_k, \tag{13}\]
wo die $d$ rational bzw. ganz rational sind. Also
\[(\alpha \pm \beta)\xi = e_1\xi_1 + \cdots + e_k\xi_k,\]
wo die $e$ rational bzw. ganz rational sind. Dies gilt für jedes $\xi = \xi_1, \cdots, \xi_k$. Nach Satz \Go{\Here-th-t-21}{21} ist demnach, da eine der Zahlen $\xi$ gleich 1 ist, also nicht alle verschwinden, sowohl die Zahl $\vartheta = \alpha + \beta$ als auch die Zahl $\vartheta = \alpha - \beta$ algebraisch bzw. ganz.

Ferner folgt aus \FR{0-12}{(12)}
\[\alpha\beta\xi = c_1\beta\xi_1 + \cdots + c_k\beta\xi_k,\]
also nach \FR{0-13}{(13)}
\[\begin{aligned} \alpha\beta\xi &= c_1(d_{11}\xi_1 + \cdots + d_{1k}\xi_k) + \cdots + c_k(d_{k1}\xi_1 + \cdots + d_{kk}\xi_k) \\ &= f_1\xi_1 + \cdots + f_k\xi_k, \end{aligned}\]
\Pg{7}wo die $f$ rational bzw. ganz rational sind. Nach Satz \Go{\Here-th-t-21}{21} ist also $\alpha\beta$ algebraisch bzw. ganz.

\AtKey{\Here-th-t-23}\textbf{Satz 23:} \emph{Jede ganze rationale Funktion mehrerer ganzer Zahlen mit ganzen rationalen Koeffizienten ist eine ganze Zahl.}

\textbf{Beweis:} Folgt aus Satz \Go{\Here-th-t-22}{22}.

\AtKey{\Here-th-t-24}\textbf{Satz 24:} \emph{Ist $\vartheta$ ganz, so sind alle Koeffizienten des irreduzibeln $f(x)$ mit höchstem Koeffizienten 1, das $\vartheta$ nach Satz \Go{\Here-th-t-15}{15} zur Wurzel hat, ganz rational.}

\textbf{Beweis:} Jeder dieser Koeffizienten genügt als elementare symmetrische Funktion der zu $\vartheta$ konjugierten, nach Satz \Go{\Here-th-t-19}{19} ganzen Zahlen den Voraussetzungen von Satz \Go{\Here-th-t-23}{23}, ist also nach Satz \Go{\Here-th-t-23}{23} ganz, außerdem rational, also nach Satz \Go{\Here-th-t-18}{18} ganz rational.

\AtKey{\Here-th-t-25}\textbf{Satz 25:} \emph{Ist}
\[\mu^r + \alpha\mu^{r-1} + \beta\mu^{r-2} + \cdots + \varkappa\mu + \lambda = 0 \qquad (r > 0),\]
\emph{wo $\alpha, \beta, \ldots, \varkappa, \lambda$ ganz sind, so ist $\mu$ ganz.}

\textbf{Beweis:} $\alpha, \beta, \ldots, \lambda$ mögen den Gleichungen positiven Grades
\[\begin{gathered} \alpha^n + a_{n-1}\alpha^{n-1} + \cdots + a_0 = 0, \\ \beta^m + b_{m-1}\beta^{m-1} + \cdots + b_0 = 0, \\ \dots \\ \lambda^q + l_{q-1}\lambda^{q-1} + \cdots + l_0 = 0 \end{gathered}\]
mit ganzen rationalen $a, b, \ldots, l$ genügen. Ich setze $k = nm \ldots qr$ und in irgend einer Anordnung
\[\xi_1, \ldots, \xi_k = \alpha^N\beta^M \ldots \lambda^Q\mu^R, \quad 0 \leq N < n, 0 \leq M < m, \ldots, 0 \leq R < r,\]
so daß sicher 1 unter diesen Zahlen vorkommt. Dann ist für jedes dieser $\xi$
\[\mu\xi = \alpha^N\beta^M \ldots \lambda^Q\mu^{R+1},\]
also, falls $R < r - 1$ ist, $\mu\xi = \xi_j$; falls $R = r - 1$ ist,
\FA{0-14}\[\begin{aligned} \mu\xi &= \alpha^N\beta^M \ldots \lambda^Q(-\alpha\mu^{r-1} - \cdots - \lambda) \\ &= -\alpha^{N+1}\beta^M \ldots \lambda^Q\mu^{r-1} - \cdots - \alpha^N\beta^M \ldots \lambda^{Q+1}. \end{aligned} \tag{14}\]
Hierin ist
\[\alpha^{N+1}\beta^M \ldots \lambda^Q\mu^{r-1} = \left\{\begin{array}{ll} \xi_j & \text{für } N < n - 1, \\ (-a_{n-1}\alpha^{n-1} - \cdots - a_0)\beta^M \ldots \lambda^Q\mu^{r-1} & \text{für } N = n - 1, \end{array}\right.\]
also jedenfalls
\[\alpha^{N+1}\beta^M \ldots \lambda^Q\mu^{r-1} = c_1\xi_1 + \cdots + c_k\xi_k\]
mit ganzen rationalen $c$; ebenso ist jedes andere Glied der rechten Seite von \FR{0-14}{(14)} von dieser Gestalt. Also ist jedenfalls
\[\mu\xi = e_1\xi_1 + \cdots + e_k\xi_k\]
für jedes $\xi = \xi_1, \ldots, \xi_k$, also $\mu$ nach Satz \Go{\Here-th-t-21}{21} ganz.

\AtKey{\Here-th-t-26}\Pg{8}\textbf{Satz 26:} \emph{Sind $\delta_0, \ldots, \delta_r$ ganz, $\delta_r \neq 0$, $r \geq 1$, und ist $\mu$ eine Wurzel von}
\FA{0-15}\[f(x) = \delta_rx^r + \cdots + \delta_1x + \delta_0 = 0, \tag{15}\]
\emph{so ist $\delta_r\mu$ ganz (auch wenn $\mu$ nicht ganz ist).}

\textbf{Beweis:} Es ist
\[(\delta_r\mu)^r + \delta_{r-1}(\delta_r\mu)^{r-1} + \cdots + \delta_r^{r-2}\delta_1(\delta_r\mu)^1 + \delta_r^{r-1}\delta_0 = 0,\]
also $\delta_r\mu$ ganz nach Satz \Go{\Here-th-t-25}{25}.

\AtKey{\Here-th-t-27}\textbf{Satz 27:} \emph{Unter den Voraussetzungen von Satz \Go{\Here-th-t-26}{26} hat die ganze rationale Funktion $\frac{f(x)}{x - \mu}$ ganzzahlige Koeffizienten.}

\textbf{Beweis:} Für $r = 1$ ist die Behauptung wegen $f(x) = \delta_1(x - \mu)$ klar. Sie werde bis zu $r - 1$ als bewiesen angenommen. Die Funktion
\[f(x) - (x - \mu)\delta_rx^{r-1} = g(x)\]
hat nach Satz \Go{\Here-th-t-26}{26} ganzzahlige Koeffizienten, außerdem die Wurzel $\mu$. Ferner ist
\[g(x) = \varepsilon_{r-1}x^{r-1} + \cdots + \varepsilon_0.\]
Daher ist
\[g(x) = (x - \mu)h(x),\]
wo $h(x)$ ganzzahlige Koeffizienten hat, also
\[f(x) = (x - \mu)(\delta_rx^{r-1} + h(x)).\]

\AtKey{\Here-th-t-28}\textbf{Satz 28:} \emph{Sind $\mu_1, \cdots, \mu_R$ $(1 \leq R \leq r)$ beliebig gewählte Wurzeln von \FR{0-15}{(15)}, mehrfache höchstens in der betreffenden Vielfachheit, so ist $\delta_r\mu_1 \cdots \mu_R$ ganz.}

\textbf{Beweis:} Aus
\[f(x) = \delta_r(x - \mu_1) \cdots (x - \mu_R)(x - \mu_{R+1}) \cdots (x - \mu_r)\]
folgt durch sukzessive Anwendung des Satzes \Go{\Here-th-t-27}{27}, daß
\[\frac{f(x)}{x - \mu_r}, \frac{f(x)}{(x - \mu_{r-1})(x - \mu_r)}, \cdots, \frac{f(x)}{(x - \mu_{R+1}) \cdots (x - \mu_r)} = \delta_r(x - \mu_1) \cdots (x - \mu_R)\]
ganze Koeffizienten haben. Das konstante Glied der letzten Funktion ist aber $(-1)^R\delta_r\mu_1 \cdots \mu_R$.

\AtKey{\Here-th-d-11}\textbf{Definition 11:} \emph{$\alpha$ und $\beta$ seien ganz, $\alpha \neq 0$. Dann heißt $\beta$ teilbar durch $\alpha$, wenn $\frac{\beta}{\alpha}$ ganz ist\footnote{Dies enthält den Begriff Teilbarkeit für ganze rationale Zahlen, und die andersartige Bedeutung des Begriffs und Zeichens für Polynome wird nicht mehr vorkommen.}. Bezeichnung:}
\[\alpha \mid \beta.\]

\AtKey{\Here-th-t-29}\Pg{9}\textbf{Satz 29:} \emph{Aus $\alpha \mid \beta_1, \cdots, \alpha \mid \beta_m$ folgt für beliebige ganze $\lambda_1, \cdots, \lambda_m$}
\[\alpha \mid \beta_1\lambda_1 + \cdots + \beta_m\lambda_m.\]

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-23}{23} ist $\frac{\beta_1}{\alpha}\lambda_1 + \cdots + \frac{\beta_m}{\alpha}\lambda_m$ ganz.

\AtKey{\Here-th-t-30}\textbf{Satz 30:} \emph{Es seien in}
\[\begin{aligned} g(x) &= \alpha_l x^l + \cdots + \alpha_0 \qquad (\alpha_l \neq 0), \\ h(x) &= \beta_m x^m + \cdots + \beta_0 \qquad (\beta_m \neq 0) \end{aligned}\]
\emph{die $\alpha, \beta$ ganz, und es werde}
\[g(x)h(x) = \gamma_{l+m}x^{l+m} + \cdots + \gamma_0\]
\emph{gesetzt, wo also die $\gamma$ ganz sind. Wenn eine ganze Zahl $\nu$ alle $\gamma$ teilt, so ist für $0 \leq L \leq l$, $0 \leq M \leq m$}
\[\nu \mid \alpha_L\beta_M.\]

\textbf{Beweis:} Für $l = 0$ ist der Satz trivial, ebenso für $m = 0$. Es darf daher $l > 0$, $m > 0$ angenommen werden. Es sei, in Linearfaktoren zerlegt,
\[\begin{aligned} g(x) &= \alpha_l(x - \xi_1) \cdots (x - \xi_l), \\ h(x) &= \beta_m(x - \eta_1) \cdots (x - \eta_m), \end{aligned}\]
also
\[\frac{g(x)h(x)}{\nu} = \frac{\alpha_l\beta_m}{\nu}(x - \xi_1) \cdots (x - \eta_m).\]
Diese Funktion hat nach Voraussetzung ganzzahlige Koeffizienten; also ist nach Satz \Go{\Here-th-t-28}{28} jedes Produkt
\[\frac{\alpha_l\beta_m}{\nu}\xi'\xi'' \cdots \eta'\eta'' \cdots\]
ganz. Andererseits ist als elementare symmetrische Funktion
\[\alpha_L = \pm \alpha_l \sum \xi'\xi'' \cdots, \beta_M = \pm \beta_m \sum \eta'\eta'' \cdots,\footnotemark{}\]\footnotetext{Für $L = l$ oder $M = m$ bedeutet hier natürlich $\sum$ den Wert 1.}
also jedes
\[\frac{\alpha_L\beta_M}{\nu} = \sum \pm \frac{\alpha_l\beta_m}{\nu}\xi'\xi'' \cdots \eta'\eta'' \cdots\]
ganz, da jedes Glied rechts es ist.

\setcounter{footnote}{0}\PaperStart{4}{§ 3. Von den algebraischen Zahlkörpern}
\SecTitle{§~3.}{Von den algebraischen Zahlkörpern.}

\AtKey{\Here-th-d-12}\textbf{Definition 12:} \emph{$\vartheta$ sei eine algebraische Zahl. Dann nennt man die Gesamtheit der Zahlen $\alpha$ der Gestalt}
\FA{0-16}\[\alpha = \frac{f_1(\vartheta)}{f_2(\vartheta)}, \tag{16}\]
\Pg{10}\emph{wo $f_1(x)$, $f_2(x)$ Polynome sind und $f_2(\vartheta) \neq 0$ ist, den durch $\vartheta$ erzeugten algebraischen Zahlkörper, kurz Zahlkörper, noch kürzer Körper $P(\vartheta)$.}

\AtKey{\Here-th-t-31}\textbf{Satz 31:} \emph{Sind $\alpha_1$ und $\alpha_2$ Zahlen des Körpers, so gehört auch $\alpha_1 + \alpha_2$, $\alpha_1 - \alpha_2$, $\alpha_1\alpha_2$ und im Falle $\alpha_2 \neq 0$ auch $\frac{\alpha_1}{\alpha_2}$ dem Körper an.}

\textbf{Beweis:}
\[\begin{aligned} \frac{f_1(\vartheta)}{f_2(\vartheta)} \pm \frac{f_3(\vartheta)}{f_4(\vartheta)} &= \frac{f_1(\vartheta)f_4(\vartheta) \pm f_2(\vartheta)f_3(\vartheta)}{f_2(\vartheta)f_4(\vartheta)} \qquad (f_2(\vartheta) \neq 0, f_4(\vartheta) \neq 0), \\ \frac{f_1(\vartheta)}{f_2(\vartheta)} \cdot \frac{f_3(\vartheta)}{f_4(\vartheta)} &= \frac{f_1(\vartheta)f_3(\vartheta)}{f_2(\vartheta)f_4(\vartheta)} \qquad (f_2(\vartheta) \neq 0, f_4(\vartheta) \neq 0), \\ \frac{f_1(\vartheta)}{f_2(\vartheta)} : \frac{f_3(\vartheta)}{f_4(\vartheta)} &= \frac{f_1(\vartheta)f_4(\vartheta)}{f_2(\vartheta)f_3(\vartheta)} \qquad (f_2(\vartheta) \neq 0, f_3(\vartheta) \neq 0, f_4(\vartheta) \neq 0). \end{aligned}\]

\AtKey{\Here-th-t-32}\textbf{Satz 32:} \emph{Wenn $\vartheta$ den Grad $n$ hat, läßt sich jede Zahl $\alpha$ von $P(\vartheta)$ auf die Gestalt}
\[\alpha = r(\vartheta)\]
\emph{bringen, wo $r(x)$ identisch $0$ oder ein Polynom höchstens $(n - 1)$ten Grades ist. Und zwar gibt es genau ein solches $r(x)$.}

\emph{Mit anderen Worten: $\alpha$ ist mit rationalen $c$ in der Gestalt}
\[\alpha = c_0 + c_1\vartheta + \cdots + c_{n-1}\vartheta^{n-1}\]
\emph{darstellbar, und zwar nur auf eine Weise.}

\textbf{Beweis:} 1. Nach Definition ist $\alpha$ von der Gestalt \FR{0-16}{(16)}. Es sei $f(x)$ die nach Satz \Go{\Here-th-t-15}{15} zu $\vartheta$ gehörige irreduzible Funktion. Wegen $f_2(\vartheta) \neq 0$ sind $f(x)$ und $f_2(x)$ nach Satz \Go{\Here-th-t-6}{6} und \Go{\Here-th-t-9}{9} teilerfremd; also ist nach \FR{0-6}{(6)} bei passender Wahl zweier Polynome $F_2(x)$, $G_2(x)$
\[\begin{gathered} 1 = F_2(x)f(x) + G_2(x)f_2(x), \\ 1 = F_2(\vartheta)f(\vartheta) + G_2(\vartheta)f_2(\vartheta) = G_2(\vartheta)f_2(\vartheta), \\ \frac{1}{f_2(\vartheta)} = G_2(\vartheta), \\ \alpha = f_1(\vartheta)G_2(\vartheta) = F(\vartheta), \end{gathered}\]
wo $F(x)$ ein Polynom ist. $F(x)$ werde durch $f(x)$ dividiert:
\[F(x) = q(x)f(x) + r(x),\]
wo $r(x)$ identisch $0$ ist oder kleineren als $n$ten Grad hat. Dann ist
\[\alpha = q(\vartheta)f(\vartheta) + r(\vartheta) = r(\vartheta).\]

2. Diese Darstellung
\[\alpha = c_0 + c_1\vartheta + \cdots + c_{n-1}\vartheta^{n-1}\]
ist eindeutig; denn aus
\[\alpha = c_0 + c_1\vartheta + \cdots + c_{n-1}\vartheta^{n-1} = d_0 + d_1\vartheta + \cdots + d_{n-1}\vartheta^{n-1}\]
\Pg{11}(mit rationalen $c$, $d$) folgt
\[(c_0 - d_0) + \cdots + (c_{n-1} - d_{n-1})\vartheta^{n-1} = 0,\]
also nach Satz \Go{\Here-th-t-10}{10}
\[c_0 = d_0, \cdots, c_{n-1} = d_{n-1}.\]

\AtKey{\Here-th-t-33}\textbf{Satz 33:} \emph{$\vartheta$ habe den Grad $n$; $\alpha$ sei irgend eine Zahl von $P(\vartheta)$. Dann ist $\alpha$ algebraisch und zwar vom Grade $k$, wo $k$ ein Teiler von $n$ ist. Hierbei ist $k$ die Anzahl der verschiedenen unter den Zahlen}
\FA{0-17}\[r(\vartheta_1), \cdots, r(\vartheta_n), \tag{17}\]
\emph{wo $r(x)$ die Bedeutung aus Satz \Go{\Here-th-t-32}{32} hat, und $\vartheta_1, \cdots, \vartheta_n$ die zu $\vartheta$ konjugierten Zahlen sind. Ferner kommt jede der verschiedenen unter den Zahlen \FR{0-17}{(17)} in dieser Reihe gleich oft, also je $\frac{n}{k}$ mal vor. Endlich sind die verschiedenen der Zahlen \FR{0-17}{(17)} die zu $\alpha$ konjugierten Zahlen.}

\textbf{Beweis:} 1. Die Funktion
\[g(x) = \prod\limits_{m=1}^{n}(x - r(\vartheta_m))\]
hat nach dem Satze über symmetrische Funktionen rationale Koeffizienten. $\alpha$ ist Wurzel dieses Polynoms $g(x)$, also algebraische Zahl und zwar vom Grade $k \leq n$.

2. Es sei $h(x)$ die nach Satz \Go{\Here-th-t-15}{15} zu $\alpha$ gehörige irreduzible Funktion. Dann ist $h(x)$ vom Grade $k$ und
\FA{0-18}\[h(r(\vartheta)) = 0. \tag{18}\]
Das Polynom $h(r(x))$ verschwindet also nach Satz \Go{\Here-th-t-17}{17} für $x = \vartheta_1, \cdots, x = \vartheta_n$\Sic{1}

a) Wenn die Zahlen \FR{0-17}{(17)} verschieden sind, ist also $g(x) = h(x)$ $k = n$\Sic{2} und alles bewiesen.

b) Anderenfalls ist $g(x)$ nach Satz \Go{\Here-th-t-11}{11} reduzibel, $k < n$ und das Polynom $g(x)$ durch $h(x)$ teilbar. Es sei $(h(x))^q$ die höchste Potenz von $h(x)$, die in $g(x)$ aufgeht:
\[g(x) = (h(x))^q G(x).\]
Dann muß das Polynom $G(x)$ --- dessen höchster Koeffizient $1$ ist --- gleich $1$ sein; denn sonst hätte es eine Wurzel $\xi$, die der Gleichung $g(x) = 0$, also nach \FR{0-18}{(18)} der Gleichung $h(x) = 0$ genügte, so daß $G(x)$ nach Satz \Go{\Here-th-t-9}{9} durch $h(x)$, also $g(x)$ durch $(h(x))^{q+1}$ teilbar wäre. Aus
\[g(x) = (h(x))^q\]
folgt aber $n = qk$ und alles Behauptete.

\AtKey{\Here-th-t-34}\Pg{12}\textbf{Satz 34:} \emph{Ist $\alpha = R(\vartheta)$, wo $R(x)$ ein Polynom beliebigen Grades oder identisch $0$ ist, so ist, wenn $r(x)$ das Polynom des Satzes \Go{\Here-th-t-32}{32} ist,}
\[R(\vartheta_1) = r(\vartheta_1), \cdots, R(\vartheta_n) = r(\vartheta_n),\]
\emph{also die Gesamtheit der Zahlen}
\[R(\vartheta_1), \cdots, R(\vartheta_n)\]
\emph{einschließlich der Reihenfolge mit \FR{0-17}{(17)} identisch.}

\textbf{Beweis:} $f(x)$ sei die zu $\vartheta$ gehörige irreduzible Funktion, $g(x) = R(x) - r(x)$; aus $g(\vartheta) = 0$ folgt nach Satz \Go{\Here-th-t-9}{9}
\[g(\vartheta_1) = 0, \cdots, g(\vartheta_n) = 0.\]

\AtKey{\Here-th-t-35}\textbf{Satz 35:} \emph{Sind $\vartheta$ und $\Theta$ algebraische Zahlen und ist $P(\vartheta) = P(\Theta)$, so haben $\vartheta$ und $\Theta$ denselben Grad.}

\textbf{Beweis:} $\vartheta$ habe den Grad $n$, $\Theta$ den Grad $m$. Nach Satz \Go{\Here-th-t-33}{33} ist, weil $\Theta$ zu $P(\vartheta)$ gehört, $m \leq n$. Ebenso ist $n \leq m$, also $n = m$.

\AtKey{\Here-th-d-13}\textbf{Definition 13:} \emph{Grad eines algebraischen Zahlkörpers heißt der nach Satz \Go{\Here-th-t-35}{35} eindeutig bestimmte Grad $n$ jeder Zahl $\vartheta$, die den Körper erzeugt.}

\AtKey{\Here-th-t-36}\textbf{Satz 36:} \emph{Es gibt nur einen Körper ersten Grades, den Körper $P(1)$ der rationalen Zahlen.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-37}\textbf{Satz 37:} \emph{$\alpha$ sei eine Zahl eines algebraischen Körpers $n$ten Grades. Dann ist die Gesamtheit der Zahlen \FR{0-17}{(17)}, jede in ihrer Vielfachheit gezählt, unabhängig von dem $\vartheta$, das den Körper erzeugt.}

\textbf{Beweis:} Die Zahlen \FR{0-17}{(17)} sind ja nach Satz \Go{\Here-th-t-33}{33} die zu $\alpha$ konjugierten Zahlen, jede $\frac{n}{k}$ mal, wo $k$ der Grad von $\alpha$, $n$ der von $\vartheta$ ist, und $n$ ist nach Satz \Go{\Here-th-t-35}{35} von $\vartheta$ unabhängig.

\AtKey{\Here-th-d-14}\textbf{Definition 14:} \emph{$\alpha$ sei eine Zahl eines algebraischen Körpers $n$ten Grades. Dann nennt man $N(\alpha)$, kurz $N\alpha$ (\Example{33}Norm von $\alpha$) und $S(\alpha)$, kurz $S\alpha$ (Spur von $\alpha$) die nach Satz \Go{\Here-th-t-37}{37} nur von $\alpha$ und dem Körper abhängigen Zahlen}
\[\begin{aligned} N(\alpha) &= r(\vartheta_1) \cdot r(\vartheta_2) \cdots r(\vartheta_n), \\ S(\alpha) &= r(\vartheta_1) + r(\vartheta_2) + \cdots + r(\vartheta_n). \end{aligned}\]

\AtKey{\Here-th-t-38}\textbf{Satz 38:} \emph{$N(\alpha)$ und $S(\alpha)$ sind rational; ist $\alpha$ ganz, so sind $N(\alpha)$ und $S(\alpha)$ ganz rational.}

\textbf{Beweis:} $N(\alpha)$ ist gleich der $\frac{n}{k}$ ten Potenz des Produktes aller zu $\alpha$ konjugierten Zahlen, $S(\alpha)$ das $\frac{n}{k}$ fache ihrer Summe. Dies Produkt und diese Summe sind aber als elementare symmetrische Funktionen rational bzw. (für ganzes $\alpha$) ganz rational.

\AtKey{\Here-th-d-15}\Pg{13}\textbf{Definition 15:} \emph{$\alpha_1, \cdots, \alpha_n$ seien Zahlen des Körpers $n$ten Grades $P(\vartheta)$, $\alpha_k = r_k(\vartheta)$. Dann nennt man}
\[\Delta(\alpha_1, \cdots, \alpha_n) = \begin{vmatrix} r_1(\vartheta_1) & r_1(\vartheta_2) & \cdots & r_1(\vartheta_n) \\ r_2(\vartheta_1) & r_2(\vartheta_2) & \cdots & r_2(\vartheta_n) \\ \dots & \dots & \dots & \dots \\ r_n(\vartheta_1) & r_n(\vartheta_2) & \cdots & r_n(\vartheta_n) \end{vmatrix}^2 = |r_k(\vartheta_l)|^2\]
\emph{die Diskriminante der $n$ Zahlen.}

\AtKey{\Here-th-t-39}\textbf{Satz 39:} \emph{$\Delta(\alpha_1, \cdots, \alpha_n)$ ist unabhängig von der Reihenfolge der Zahlen $\alpha_1, \cdots, \alpha_n$ und unabhängig von der Reihenfolge der Zahlen $\vartheta_1, \cdots, \vartheta_n$. Ferner ist $\Delta(\alpha_1, \cdots, \alpha_n)$ von $\vartheta$ unabhängig. Endlich ist $\Delta(\alpha_1, \cdots, \alpha_n)$ rational und zwar, wenn $\alpha_1, \cdots, \alpha_n$ ganz sind, ganz rational.}

\textbf{Beweis:} 1. Eine Vertauschung der $\alpha_k$ vertauscht nur die Zeilen der Determinante $|r_k(\vartheta_l)|$, so daß das Quadrat $\Delta$ der Determinante ungeändert bleibt.

2. Eine Vertauschung der $\vartheta_l$ vertauscht nur die Spalten dieser Determinante, ändert also $\Delta$ nicht.

3. Nach dem Multiplikationstheorem der Determinanten (Zeile mal Zeile) ist
\FA{0-19}\[\Delta(\alpha_1, \cdots, \alpha_n) = |r_k(\vartheta_l)| \, |r_k(\vartheta_l)| = |\sum\limits_{m} r_k(\vartheta_m) r_l(\vartheta_m)| = |S(\alpha_k \alpha_l)|, \tag{19}\]
da ja $\alpha_k \alpha_l = r_k(\vartheta) r_l(\vartheta)$ ist und $r_k(x) r_l(x)$ für $\alpha_k \alpha_l$ ein $R(x)$ im Sinne des Satzes \Go{\Here-th-t-34}{34} ist. $S(\alpha_k \alpha_l)$ ist aber von $\vartheta$ unabhängig, also auch $\Delta$.

4. Nach Satz \Go{\Here-th-t-38}{38} ist $S(\alpha_k \alpha_l)$ rational und für ganze $\alpha$ ganz rational; $\Delta$ also desgleichen.

\AtKey{\Here-th-t-40}\textbf{Satz 40:} \emph{Es seien $\beta_1, \cdots, \beta_n$ beliebige $n$ Zahlen des Körpers, die $n^2$ Zahlen $c_{kl}$ $(k = 1, \cdots, n;\ l = 1, \cdots, n)$ rational, und es werde für $1 \leq k \leq n$}
\[\alpha_k = \sum\limits_{l} c_{kl} \beta_l\]
\emph{gesetzt. Dann ist}
\FA{0-20}\[\Delta(\alpha_1, \cdots, \alpha_n) = |c_{kl}|^2 \, \Delta(\beta_1, \cdots, \beta_n). \tag{20}\]

\textbf{Beweis:} Es sei im Sinne des Satzes \Go{\Here-th-t-32}{32} für $1 \leq l \leq n$
\[\beta_l = r_l(\vartheta),\]
also
\[\alpha_k = \sum\limits_{l} c_{kl} r_l(\vartheta) = q_k(\vartheta).\]
Dann ist nach dem Multiplikationstheorem
\[|q_k(\vartheta_l)| = |\sum\limits_{m} c_{km} r_m(\vartheta_l)| = |c_{kl}| \, |r_k(\vartheta_l)|,\]
woraus durch Quadrieren \FR{0-20}{(20)} entsteht.

\AtKey{\Here-th-t-41}\Pg{14}\textbf{Satz 41:} \emph{Wenn $\vartheta$ den Körper erzeugt, ist}
\[\Delta(1, \vartheta, \cdots, \vartheta^{n-1}) \neq 0.\]

\textbf{Beweis:} Bekanntlich ist im Falle $n > 1$ (sonst ist die Determinante gleich $1$)
\[\begin{vmatrix} 1 & 1 & \cdots & 1 \\ \vartheta_1 & \vartheta_2 & \cdots & \vartheta_n \\ \dots & \dots & \dots & \dots \\ \vartheta_1^{n-1} & \vartheta_2^{n-1} & \cdots & \vartheta_n^{n-1} \end{vmatrix} = \prod\limits_{1 \leq k < l \leq n} (\vartheta_l - \vartheta_k),\]
also $\neq 0$; andererseits ist $\Delta(1, \cdots, \vartheta^{n-1})$ das Quadrat dieser Determinante.

\AtKey{\Here-th-d-16}\textbf{Definition 16:} \emph{$q$ komplexe Zahlen $\xi_1, \cdots, \xi_q$ heißen linear unabhängig, wenn aus jeder Gleichung}
\[a_1 \xi_1 + \cdots + a_q \xi_q = 0\]
\emph{mit rationalen $a$}
\[a_1 = \cdots = a_q = 0\]
\emph{folgt.}

\AtKey{\Here-th-t-42}\textbf{Satz 42:} \emph{$\Delta(\alpha_1, \cdots, \alpha_n)$ ist dann und nur dann $\neq 0$, wenn $\alpha_1, \cdots, \alpha_n$ linear unabhängig sind. Ferner ist das Vorzeichen des $\Delta(\alpha_1, \cdots, \alpha_n)$ für alle Systeme linear unabhängiger $\alpha$ dasselbe, also durch den Körper bestimmt.}

\textbf{Beweis:} Setzt man nach Satz \Go{\Here-th-t-32}{32} für $1 \leq k \leq n$
\[\alpha_k = r_k(\vartheta) = \sum\limits_{l=1}^{n} c_{kl} \vartheta^{l-1}\]
an, wo die $c$ rational sind, so liefert Satz \Go{\Here-th-t-40}{40}
\[\Delta(\alpha_1, \cdots, \alpha_n) = |c_{kl}|^2 \, \Delta(1, \cdots, \vartheta^{n-1}).\]
$\Delta(\alpha_1, \cdots, \alpha_n)$ verschwindet also nach Satz \Go{\Here-th-t-41}{41} dann und nur dann, wenn $|c_{kl}| = 0$ ist, und hat für $|c_{kl}| \gtrless 0$ ein vom System $\alpha_1, \cdots, \alpha_n$ unabhängiges Vorzeichen.

Andererseits ist das Bestehen einer Gleichung
\[\sum\limits_{k=1}^{n} a_k \alpha_k = 0,\]
wo die $a$ rational sind, wegen
\[\sum\limits_{k=1}^{n} a_k \alpha_k = \sum\limits_{l=1}^{n} \vartheta^{l-1} \sum\limits_{k=1}^{n} c_{kl} a_k\]
\Pg{15}nach Satz \Go{\Here-th-t-10}{10} identisch mit dem Gleichungssystem
\[\sum\limits_{k=1}^{n} c_{kl} a_k = 0 \qquad (1 \leq l \leq n),\]
welches bekanntlich im Falle $|c_{kl}| = 0$ und nur in diesem Falle eine Lösung in rationalen, nicht sämtlich verschwindenden $a_k$ hat.

\AtKey{\Here-th-t-43}\textbf{Satz 43:} \emph{Wenn $\omega_1, \cdots, \omega_n$ linear unabhängige Zahlen des Körpers sind, so ist jede Zahl $\alpha$ des Körpers von der Gestalt}
\FA{0-21}\[\alpha = b_1 \omega_1 + \cdots + b_n \omega_n, \tag{21}\]
\emph{wo die $b$ rational sind, und zwar sind dann die $b$ eindeutig bestimmt.}

\textbf{Beweis:} 1. Die $n + 1$ Zahlen $\omega_1, \cdots, \omega_n, \alpha$ sind linear abhängig; denn je $n + 1$ Zahlen $\beta_1, \beta_2, \cdots, \beta_{n+1}$ des Körpers sind linear abhängig, weil das zu
\[\begin{gathered} \sum\limits_{k=1}^{n+1} c_k \beta_k = 0, \\ \beta_k = \sum\limits_{l=1}^{n} d_{kl} \vartheta^{l-1} \qquad (1 \leq k \leq n + 1) \end{gathered}\]
gehörige System
\[\sum\limits_{k=1}^{n+1} d_{kl} c_k = 0 \qquad (1 \leq l \leq n)\]
von $n$ linearen Gleichungen mit $n + 1$ Unbekannten eine Lösung in rationalen, nicht sämtlich verschwindenden $c_k$ besitzt. Aus
\[c_1 \omega_1 + \cdots + c_n \omega_n + c_{n+1} \alpha = 0\]
folgt aber \FR{0-21}{(21)}, da $c_{n+1} \gtrless 0$ ist (weil sonst $\omega_1, \cdots, \omega_n$ linear abhängig wären).

2. Die Eindeutigkeit folgt aus der Voraussetzung.

\AtKey{\Here-th-t-44}\textbf{Satz 44:} \emph{Es gibt im Körper ein System von $n$ linear unabhängigen ganzen Zahlen $\omega_1, \cdots, \omega_n$, so daß in der nach Satz \Go{\Here-th-t-43}{43} eindeutig vorhandenen Darstellung \FR{0-21}{(21)} jeder ganzen Zahl $\alpha$ des Körpers die $b$ ganz rational sind; d. h. so daß die Zahl $b_1 \omega_1 + \cdots + b_n \omega_n$ mit rationalen $b$ dann und nur dann ganz ist, wenn die $b$ ganz rational sind.}

\textbf{Beweis:} Für jedes System von $n$ linear unabhängigen ganzen Zahlen $\omega_1, \cdots, \omega_n$ des Körpers (ein solches gibt es nach Satz \Go{\Here-th-t-20}{20}) ist $|\Delta(\omega_1, \cdots, \omega_n)|$ nach Satz \Go{\Here-th-t-39}{39} und \Go{\Here-th-t-42}{42} eine positive ganze rationale Zahl. $\omega_1, \cdots, \omega_n$ seien so gewählt, daß dies positive $|\Delta(\omega_1, \cdots, \omega_n)|$ den kleinstmöglichen Wert hat. Ich behaupte, daß $\omega_1, \cdots, \omega_n$ den Bedingungen des Satzes genügen. Anderenfalls gäbe es eine ganze Zahl
\[\alpha = b_1 \omega_1 + \cdots + b_n \omega_n,\]
\Pg{16}in der die rationalen $b$ nicht alle ganz sind. Ohne Beschränkung der Allgemeinheit sei $b_1$ nicht ganz, also $b_1 = g + r$, wo $g$ ganz rational, $r$ rational und $0 < r < 1$ ist. Dann ist
\[\Omega = \alpha - g \omega_1 = r \omega_1 + b_2 \omega_2 + \cdots + b_n \omega_n\]
ganz. Die Diskriminante der $n$ Zahlen $\Omega, \omega_2, \cdots, \omega_n$ ist aber nach Satz \Go{\Here-th-t-40}{40}
\[\begin{vmatrix} r & b_2 & b_3 & \cdots & b_n \\ 0 & 1 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & 0 & \cdots & 1 \end{vmatrix}^2 \Delta(\omega_1, \cdots, \omega_n) = r^2 \, \Delta(\omega_1, \cdots, \omega_n);\]
es wäre also
\[0 < |\Delta(\Omega, \omega_2, \cdots, \omega_n)| < |\Delta(\omega_1, \omega_2, \cdots, \omega_n)|,\]
entgegen der Minimalfestsetzung.

\AtKey{\Here-th-d-17}\textbf{Definition 17:} \emph{Jedes System $\omega_1, \cdots, \omega_n$ des Satzes \Go{\Here-th-t-44}{44} heißt eine \Example{7}Basis des Körpers.}

\AtKey{\Here-th-t-45}\textbf{Satz 45:} \emph{Für jede Basis hat $\Delta(\omega_1, \cdots, \omega_n)$ denselben Wert.}

\textbf{Beweis:} Es seien $\omega_1, \cdots, \omega_n$ und $\Omega_1, \cdots, \Omega_n$ zwei Basen. Nach \FR{0-20}{(20)} und Satz \Go{\Here-th-t-42}{42} ist jede der ganzen rationalen Zahlen $\Delta(\omega_1, \cdots, \omega_n)$, $\Delta(\Omega_1, \cdots, \Omega_n)$ durch die andere teilbar und das Vorzeichen dasselbe.

\AtKey{\Here-th-d-18}\textbf{Definition 18:} \emph{Die nach Satz \Go{\Here-th-t-45}{45} nur vom Körper abhängige ganze rationale Zahl $\Delta = \Delta(\omega_1, \cdots, \omega_n)$ heißt die Diskriminante oder \Example{24}Grundzahl des Körpers.}

\AtKey{\Here-th-d-19}\textbf{Definition 19:} \emph{Eine ganze Zahl $\varepsilon$ des Körpers heißt \Example{11}Einheit, wenn $\frac{1}{\varepsilon}$ ganz ist.}

\AtKey{\Here-th-t-46}\textbf{Satz 46:} \emph{Eine ganze Zahl $\varepsilon$ des Körpers ist Einheit dann und nur dann, wenn $N(\varepsilon) = \pm 1$ ist.}

\textbf{Beweis:} 1. Aus $N(\varepsilon) = \pm 1$ folgt, wenn $\varepsilon^{(k)}$ die der Zahl in $P(\vartheta^{(k)})$ entsprechende Zahl ist,
\[\pm \varepsilon^{(1)} \cdots \varepsilon^{(n)} = 1.\]
Die linke Seite ist aber nach Satz \Go{\Here-th-t-19}{19} und \Go{\Here-th-t-33}{33} das Produkt von $\varepsilon$ mit einer ganzen Zahl. Also ist $\varepsilon$ Einheit.

2. Ist $\varepsilon$ Einheit, so ist
\[\varepsilon \alpha = 1,\]
wo $\alpha$ eine ganze Zahl des Körpers ist. Daraus folgt in $P(\vartheta^{(k)})$
\[\varepsilon^{(k)} \alpha^{(k)} = 1,\]
also durch Multiplikation über $k$
\[N(\varepsilon) \cdot N(\alpha) = 1.\]
$1$ ist hier in zwei ganze rationale Faktoren zerlegt. Also ist $N(\varepsilon) = \pm 1$.

\AtKey{\Here-th-t-47}\Pg{17}\textbf{Satz 47:} \emph{Ist $\varepsilon$ Einheit des Körpers, so ist es auch $\frac{1}{\varepsilon}$.}

\textbf{Beweis:} $\frac{1}{\varepsilon} \cdot \varepsilon = 1$.

\AtKey{\Here-th-t-48}\textbf{Satz 48:} \emph{Sind $\varepsilon$ und $\eta$ Einheiten des Körpers, so ist $\varepsilon\eta$ auch eine.}

\textbf{Beweis:} $\varepsilon\alpha = 1$, $\eta\beta = 1$, $\varepsilon\eta \cdot \alpha\beta = 1$.

\AtKey{\Here-th-t-49}\textbf{Satz 49:} \emph{Sind $\varepsilon_1, \cdots, \varepsilon_r$ Einheiten des Körpers, $a_1, \cdots, a_r$ ganz rational, so ist $\varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r}$ eine Einheit des Körpers.}

\textbf{Beweis:} Folgt aus Satz \Go{\Here-th-t-47}{47} und \Go{\Here-th-t-48}{48}.

\AtKey{\Here-th-d-20}\textbf{Definition 20:} \emph{Eine ganze, von $0$ verschiedene Zahl $\alpha$ des Körpers heißt zu $\beta$ assoziiert, wenn $\frac{\beta}{\alpha} = \varepsilon$ eine Einheit des Körpers ist. (Eo ipso ist dann $\beta$ ganz, zum Körper gehörig und $\neq 0$.)}

\AtKey{\Here-th-t-50}\textbf{Satz 50:} \emph{Jede ganze Zahl $\alpha \neq 0$ des Körpers ist sich selbst assoziiert.}

\textbf{Beweis:} $\alpha = \alpha \cdot 1$.

\AtKey{\Here-th-t-51}\textbf{Satz 51:} \emph{Ist $\alpha$ zu $\beta$ assoziiert, so ist $\beta$ zu $\alpha$ assoziiert.}

\textbf{Beweis:} $\frac{\beta}{\alpha} = \varepsilon$, $\frac{\alpha}{\beta} = \frac{1}{\varepsilon}$ und Satz \Go{\Here-th-t-47}{47}.

\AtKey{\Here-th-t-52}\textbf{Satz 52:} \emph{Sind $\alpha$, $\beta$ sowie $\beta$, $\gamma$ assoziiert, so sind $\alpha$, $\gamma$ assoziiert.}

\textbf{Beweis:} $\beta = \alpha\varepsilon$, $\gamma = \beta\eta$, $\gamma = \alpha\varepsilon\eta$ und Satz \Go{\Here-th-t-48}{48}.

\setcounter{footnote}{0}\PaperStart{5}{§ 4. Von den Idealen}
\SecTitle{§~4.}{Von den Idealen.}

\AtKey{\Here-th-d-21}\textbf{Definition 21:} \emph{Es sei von jetzt an ein Körper $n$ten Grades $P(\vartheta)$ fest gegeben. Wenn $\alpha_1, \cdots, \alpha_q$ feste ganze Zahlen des Körpers sind, die nicht sämtlich verschwinden ($q \geq 1$), heißt die Menge der Zahlen, welche auf mindestens eine Art in der Form}
\[\eta_1\alpha_1 + \cdots + \eta_q\alpha_q\]
\emph{darstellbar sind, wo die $\eta$ ganze Zahlen des Körpers sind, ein Ideal. Eo ipso sind alle Zahlen des Ideals ganze Zahlen des Körpers. Bezeichnung}\footnote{Eine Verwechslung (im Falle $q = 1$) mit der für reelle $y$ als größte ganze Zahl $\leq y$ definierten Funktion $[y]$ ist wohl nicht zu befürchten.}\emph{:}
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q].\]

\AtKey{\Here-th-t-53}\textbf{Satz 53:} \emph{Sind}
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\ \mathfrak{b} = [\beta_1, \cdots, \beta_r]\]
\emph{zwei Ideale, so ist}
\[\mathfrak{a} = \mathfrak{b}\]
\emph{dann und nur dann, wenn jedes}
\FA{0-22}\[\alpha_Q = \sum\limits_{R=1}^{r} \eta_{QR}\beta_R \tag{22}\]
\Pg{18}\emph{und jedes}
\[\beta_R = \sum\limits_{Q=1}^{q} \lambda_{RQ}\alpha_Q\]
\emph{mit ganzen $\eta$, $\lambda$ im Körper ist.}

\textbf{Beweis:} Aus \FR{0-22}{(22)} folgt
\[\sum\limits_{Q=1}^{q} \eta_Q\alpha_Q = \sum\limits_{R=1}^{r} \beta_R \sum\limits_{Q=1}^{q} \eta_Q\eta_{QR} = \sum\limits_{R=1}^{r} \lambda_R\beta_R\]
\emph{mit ganzen $\lambda$ und umgekehrt.}

\AtKey{\Here-th-t-54}\textbf{Satz 54:} \emph{Das Ideal $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$ ändert sich nicht, wenn in der eckigen Klammer die Elemente beliebig geordnet, wenn mehrfach auftretende Elemente nur einmal beibehalten und wenn Nullen weggelassen werden.}

\textbf{Beweis:} Folgt aus der Definition oder Satz \Go{\Here-th-t-53}{53}.

\AtKey{\Here-th-t-55}\textbf{Satz 55:} \emph{Sind $\alpha$ und $\beta$ Zahlen des Ideals $\mathfrak{a}$, so ist es auch $\alpha + \beta$ und $\alpha - \beta$.}

\textbf{Beweis:} $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$,
\[\begin{gathered} \alpha = \sum\limits_{Q} \eta_Q\alpha_Q,\ \beta = \sum\limits_{Q} \lambda_Q\alpha_Q, \\ \alpha \pm \beta = \sum\limits_{Q} (\eta_Q \pm \lambda_Q)\alpha_Q. \end{gathered}\]

\AtKey{\Here-th-t-56}\textbf{Satz 56:} \emph{Ist $\alpha$ eine Zahl des Ideals $\mathfrak{a}$, $\eta$ irgend eine ganze Zahl des Körpers, so ist $\eta\alpha$ Zahl des Ideals $\mathfrak{a}$.}

\textbf{Beweis:}
\[\begin{aligned} \alpha &= \sum\limits_{Q} \eta_Q\alpha_Q, \\ \eta\alpha &= \sum\limits_{Q} \eta\eta_Q\alpha_Q = \sum\limits_{Q} \lambda_Q\alpha_Q. \end{aligned}\]

\AtKey{\Here-th-d-22}\textbf{Definition 22:} \emph{Ein Ideal heißt \Example{25}Hauptideal, wenn es in der Form $[\alpha]$ geschrieben werden kann, d. h. aus den durch eine feste ganze Zahl $\neq 0$ teilbaren ganzen Zahlen des Körpers besteht.}

\AtKey{\Here-th-t-57}\textbf{Satz 57:} \emph{Zwei Hauptideale $[\alpha]$ und $[\beta]$ sind dann und nur dann gleich, wenn $\alpha$ und $\beta$ assoziiert sind.}

\textbf{Beweis:} 1. Aus $[\alpha] = [\beta]$ folgt, daß $\beta$ durch $\alpha$ teilbar und $\alpha$ durch $\beta$ teilbar ist: $\beta = \alpha\varepsilon$, $\alpha = \beta\eta$, $\beta = \beta\varepsilon\eta$, $1 = \varepsilon\eta$, $\varepsilon$ Einheit.

2. Aus $\beta = \alpha\varepsilon$, $\varepsilon$ Einheit, folgt, daß $\beta$ durch $\alpha$ teilbar, $\alpha$ durch $\beta$ teilbar, also $[\alpha] = [\beta]$ ist.

\AtKey{\Here-th-d-23}\textbf{Definition 23:} \emph{Das Hauptideal $[1]$, welches aus allen ganzen Zahlen des Körpers besteht, heißt Einheitsideal und werde mit $\mathfrak{o}$ bezeichnet.}

\AtKey{\Here-th-t-58}\textbf{Satz 58:} \emph{Es ist $[\alpha] = \mathfrak{o}$ dann und nur dann, wenn $\alpha$ Einheit ist.}

\Pg{19}\textbf{Beweis:} Nach Satz \Go{\Here-th-t-57}{57} hat $\alpha$ zu $1$ assoziiert, d. h. $\alpha = 1 \cdot \varepsilon = \varepsilon$ zu sein, wo $\varepsilon$ eine Einheit ist.

\AtKey{\Here-th-t-59}\textbf{Satz 59:} \emph{Es seien zwei Ideale}
\FA{0-23}\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\ \mathfrak{b} = [\beta_1, \cdots, \beta_r] \tag{23}\]
\emph{gegeben. Das Ideal}
\FA{0-24}\[[\alpha_1\beta_1, \cdots, \alpha_q\beta_1, \alpha_1\beta_2, \cdots, \alpha_q\beta_2, \cdots, \alpha_q\beta_r], \tag{24}\]
\emph{welches alle Zahlen der Gestalt}
\[\sum\limits_{Q=1}^{q} \sum\limits_{R=1}^{r} \eta_{QR}\alpha_Q\beta_R\]
\emph{umfaßt, ist von der Schreibweise \FR{0-23}{(23)} der Ideale $\mathfrak{a}$, $\mathfrak{b}$ unabhängig.}

\textbf{Beweis:} \FR{0-24}{(24)} ist ein Ideal, da nicht alle $\alpha_Q\beta_R$ verschwinden. Aus
\[[\alpha_1, \cdots, \alpha_q] = [\gamma_1, \cdots, \gamma_u],\ [\beta_1, \cdots, \beta_r] = [\delta_1, \cdots, \delta_v]\]
folgt
\[\alpha_Q\beta_R = \sum\limits_{U=1}^{u} \eta_U\gamma_U \cdot \sum\limits_{V=1}^{v} \lambda_V\delta_V = \sum\limits_{U=1}^{u} \sum\limits_{V=1}^{v} \mu_{UV}\gamma_U\delta_V\]
mit ganzen $\mu$, woraus aus Symmetriegründen nach Satz \Go{\Here-th-t-53}{53} die Behauptung
\[[\cdots, \alpha_Q\beta_R, \cdots] = [\cdots, \gamma_U\delta_V, \cdots]\]
folgt.

\AtKey{\Here-th-d-24}\textbf{Definition 24:} \emph{Das nach Satz \Go{\Here-th-t-59}{59} nur von $\mathfrak{a}$ und $\mathfrak{b}$ abhängige Ideal \FR{0-24}{(24)} heißt Produkt von $\mathfrak{a}$ mit $\mathfrak{b}$. Bezeichnung:}
\[\mathfrak{a} \cdot \mathfrak{b} \text{ \emph{oder} } \mathfrak{a}\mathfrak{b}.\]

\AtKey{\Here-th-t-60}\textbf{Satz 60:} $\mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}$.

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-61}\textbf{Satz 61:} $(\mathfrak{a}\mathfrak{b})\mathfrak{c} = \mathfrak{a}(\mathfrak{b}\mathfrak{c})$.

\textbf{Beweis:} Ist
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\ \mathfrak{b} = [\beta_1, \cdots, \beta_r],\ \mathfrak{c} = [\gamma_1, \cdots, \gamma_u],\]
so stellen offenbar beide Seiten der Behauptung das Ideal
\[[\cdots, \alpha_Q\beta_R\gamma_U, \cdots]\]
dar.

\AtKey{\Here-th-t-62}\textbf{Satz 62:} \emph{Das Produkt mehrerer Ideale $\mathfrak{a}_1, \mathfrak{a}_2, \cdots, \mathfrak{a}_m$ ist von der Reihenfolge der Faktoren und der sukzessiven Multiplikationen unabhängig. Bezeichnung:}
\[\mathfrak{a}_1\mathfrak{a}_2 \cdots \mathfrak{a}_m.\]

\textbf{Beweis:} Folgt aus Satz \Go{\Here-th-t-60}{60} und \Go{\Here-th-t-61}{61}.

\AtKey{\Here-th-d-25}\textbf{Definition 25:} \emph{Für positives ganzes rationales $m$ bedeute $\mathfrak{a}^m$ das Produkt $\mathfrak{a}\mathfrak{a} \cdots \mathfrak{a}$ von $m$ Faktoren. Ferner bedeute $\mathfrak{a}^0$ das Einheitsideal $\mathfrak{o}$.}

\AtKey{\Here-th-t-63}\Pg{20}\textbf{Satz 63:}
\[\begin{gathered} \mathfrak{a}^m\mathfrak{a}^l = \mathfrak{a}^{m+l}, \\ (\mathfrak{a}^m)^l = \mathfrak{a}^{ml}, \\ (\mathfrak{a}\mathfrak{b})^m = \mathfrak{a}^m\mathfrak{b}^m, \end{gathered}\]
\emph{wo $m \geq 0$, $l \geq 0$, $\mathfrak{a}$ und $\mathfrak{b}$ Ideale sind.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-d-26}\textbf{Definition 26:} \emph{Das Ideal $\mathfrak{b}$ ist durch das Ideal $\mathfrak{a}$ teilbar, $\mathfrak{a}$ teilt $\mathfrak{b}$, $\mathfrak{a}$ ist ein Teiler von $\mathfrak{b}$, wenn es mindestens ein Ideal $\mathfrak{c}$ gibt, so daß}
\[\mathfrak{b} = \mathfrak{a}\mathfrak{c}\]
\emph{ist. Bezeichnung:}
\[\mathfrak{a} \mid \mathfrak{b}.\]

\AtKey{\Here-th-t-64}\textbf{Satz 64:} \emph{Aus $\mathfrak{a} \mid \mathfrak{b}$, $\mathfrak{b} \mid \mathfrak{d}$ folgt $\mathfrak{a} \mid \mathfrak{d}$.}

\textbf{Beweis:} $\mathfrak{b} = \mathfrak{a}\mathfrak{c}$, $\mathfrak{d} = \mathfrak{b}\mathfrak{e}$, $\mathfrak{d} = \mathfrak{a} \cdot \mathfrak{c}\mathfrak{e}$.

\AtKey{\Here-th-t-65}\textbf{Satz 65:} \emph{Für jedes $\mathfrak{a}$ ist $\mathfrak{o} \mid \mathfrak{a}$ und $\mathfrak{a} \mid \mathfrak{a}$.}

\textbf{Beweis:} Für $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$ ist
\[\mathfrak{a}\mathfrak{o} = [\alpha_1, \cdots, \alpha_q][1] = [\alpha_1, \cdots, \alpha_q] = \mathfrak{a}.\]

\setcounter{footnote}{0}\PaperStart{6}{§ 5. Von den Primidealen}
\SecTitle{§~5.}{Von den Primidealen.}

\AtKey{\Here-th-d-27}\textbf{Definition 27:} \emph{Ein von $\mathfrak{o}$ verschiedenes Ideal, das nur durch $\mathfrak{o}$ und sich selbst teilbar ist, heißt Primideal.}\footnote{Ob es so etwas gibt, braucht im Moment nicht entschieden zu werden.}

\AtKey{\Here-th-d-28}\textbf{Definition 28:} \emph{Zwei Ideale heißen teilerfremd, wenn $\mathfrak{o}$ das einzige Ideal ist, durch das beide teilbar sind.}\footnotemark[\value{footnote}]

\AtKey{\Here-th-t-66}\textbf{Satz 66:} \emph{Ist $\mathfrak{p}$ ein Primideal, $\mathfrak{a}$ ein Ideal, so ist entweder $\mathfrak{p} \mid \mathfrak{a}$ oder $\mathfrak{p}$, $\mathfrak{a}$ sind teilerfremd.}

\textbf{Beweis:} $\mathfrak{p}$ und $\mathfrak{a}$ können als gemeinsame Teiler nur $\mathfrak{p}$ oder $\mathfrak{o}$ haben.

\AtKey{\Here-th-t-67}\textbf{Satz 67:} \emph{Eine positive ganze rationale Zahl $a$ gehört nur endlich vielen Idealen an.}

\textbf{Beweis:} $\omega_1, \cdots, \omega_n$ sei eine fest gewählte Basis des Körpers. Jede ganze Zahl des Körpers hat die Gestalt
\[\alpha = g_1\omega_1 + \cdots + g_n\omega_n,\]
wo die $g$ ganz rational sind. Wenn nun die $g$ durch $a$ dividiert werden,
\[g_m = q_m a + k_m, \quad 0 \leq k_m < a \qquad (1 \leq m \leq n),\]
wo die $q$, $k$ ganz rational sind, so ist
\[\alpha = \sum\limits_{m=1}^{n} (q_m a + k_m)\omega_m = a \sum\limits_{m=1}^{n} q_m\omega_m + \sum\limits_{m=1}^{n} k_m\omega_m = \gamma a + \beta,\]
\Pg{21}wo $\gamma$ ganz ist und $\beta = \sum\limits_{m=1}^{n} k_m \omega_m$ bei festem $a$ nur einem endlichen \Example{45}Wertevorrat angehört.

Wenn nun $a$ dem Ideal
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]\]
angehört, werde die obige Überlegung auf $\alpha = \alpha_1, \cdots, \alpha = \alpha_q$ angewendet:
\[\mathfrak{a} = [\gamma_1 a + \beta_1, \cdots, \gamma_q a + \beta_q].\]
Nach Satz \Go{\Here-th-t-53}{53} ist, da $a$ dem Ideal angehört,
\[\mathfrak{a} = [\gamma_1 a + \beta_1, \cdots, \gamma_q a + \beta_q, a] = [\beta_1, \cdots, \beta_q, a].\]
Wenn hierin nach Satz \Go{\Here-th-t-54}{54} die mehrfach auftretenden $\beta$ nur einmal geschrieben werden, so steht rechts (bei festem $a$) ein Ideal aus einem endlichen Idealvorrat, nach dem oben über $\beta$ Bemerkten.

\AtKey{\Here-th-t-68}\textbf{Satz 68:} \emph{Zu jedem Ideal $\mathfrak{a}$ gibt es ein Ideal $\mathfrak{b}$, so daß $\mathfrak{a}\mathfrak{b}$ ein Hauptideal ist und zwar ein solches $[a]$, wo $a$ eine positive ganze rationale Zahl ist.}

\textbf{Beweis:} Es werde $\mathfrak{a} = [\alpha_l, \alpha_{l-1}, \cdots, \alpha_0]$ geschrieben, wo $\alpha_l \neq 0$ ist. Diesem Ideal werde im Sinne des Satzes \Go{\Here-th-t-30}{30} die Funktion
\[g(x) = \alpha_l x^l + \cdots + \alpha_0\]
zugeordnet, und es werde eine ganze rationale Funktion $h(x)$ durch
\[g(x)h(x) = \prod\limits_{q=1}^{n} (r_l(\vartheta_q)x^l + \cdots + r_0(\vartheta_q))\]
definiert, wo die $\vartheta_q$ die zu $\vartheta$ konjugierten Zahlen sind und $\alpha_L = r_L(\vartheta)$ im Sinne des Satzes \Go{\Here-th-t-32}{32} ist. Die Koeffizienten von $g(x)h(x)$ sind rational nach dem Satz über symmetrische Funktionen; sie sind nach Satz \Go{\Here-th-t-23}{23} ganz, da die $r_L(\vartheta_q)$ nach Satz \Go{\Here-th-t-33}{33} zu $\alpha_L$ konjugiert, also nach Satz \Go{\Here-th-t-19}{19} ganz sind. Es ist also
\[g(x)h(x) = c_{l+m}x^{l+m} + \cdots + c_0\]
mit ganzen rationalen $c$. Demnach gehören nach dem Algorithmus der Division die Koeffizienten $\beta$ von
\[h(x) = \beta_m x^m + \cdots + \beta_0\]
zum Körper $P(\vartheta)$, und sie sind nach Satz \Go{\Here-th-t-23}{23} ganz, weil es die $r_L(\vartheta_q)$ sind. Hierbei ist $m = (n - 1)l$ und $\beta_m \neq 0$, weil die $r_l(\vartheta_q)$ zu $\alpha_l$ konjugiert, also nicht $0$ sind.

Ich verstehe nun unter $\mathfrak{b}$ das Ideal
\[\mathfrak{b} = [\beta_m, \cdots, \beta_0]\]
und behaupte
\[\mathfrak{a}\mathfrak{b} = [a],\]
\Pg{22}wo $a$ der positive größte gemeinsame Teiler der ganzen rationalen Zahlen $c_{l+m}, \cdots, c_0$ ist. Hierzu braucht nach Satz \Go{\Here-th-t-53}{53} nur gezeigt zu werden: Erstens
\[a = \sum\limits_{L=0}^{l} \sum\limits_{M=0}^{m} \eta_{LM} \alpha_L \beta_M,\]
zweitens
\[\alpha_L \beta_M = \lambda_{LM} a \qquad (0 \leq L \leq l, 0 \leq M \leq m)\]
mit ganzen $\eta$, $\lambda$ des Körpers.

Ersteres folgt daraus, daß bekanntlich
\[a = C_{l+m} c_{l+m} + \cdots + C_0 c_0\]
bei passender Wahl ganzer rationaler $C$ und
\[c_N = \sum\limits_{L+M=N} \alpha_L \beta_M\]
ist. Letzteres daraus, daß nach Satz \Go{\Here-th-t-30}{30}, auf $\nu = a$ angewendet, $a$ in allen $c$, also in allen $\alpha_L \beta_M$ aufgeht.

\AtKey{\Here-th-t-69}\textbf{Satz 69:} \emph{Ist $\mathfrak{a}$ ein Ideal und $\gamma \neq 0$ eine ganze Zahl des Körpers, so ist $[\gamma]\mathfrak{a}$ die Menge der ganzen Zahlen des Körpers, die durch $\gamma$ teilbar sind, und deren Quotient durch $\gamma$ dem Ideal $\mathfrak{a}$ angehört.}

\textbf{Beweis:} Aus $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$ folgt
\[[\gamma]\mathfrak{a} = [\gamma\alpha_1, \cdots, \gamma\alpha_q],\]
so daß die Zahlen von $[\gamma]\mathfrak{a}$ identisch mit den Zahlen
\[\eta_1 \gamma \alpha_1 + \cdots + \eta_q \gamma \alpha_q = \gamma(\eta_1 \alpha_1 + \cdots + \eta_q \alpha_q) = \gamma\alpha\]
sind, wo $\alpha$ zu $\mathfrak{a}$ gehört.

\AtKey{\Here-th-t-70}\textbf{Satz 70:} \emph{Aus $[\gamma]\mathfrak{a} = [\gamma]\mathfrak{b}$ folgt $\mathfrak{a} = \mathfrak{b}$.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-69}{69} sind die Zahlen des Ideals $[\gamma]\mathfrak{a}$ die $\gamma$fachen Zahlen von $\mathfrak{a}$, die des Ideals $[\gamma]\mathfrak{b}$ die $\gamma$fachen Zahlen von $\mathfrak{b}$.

\AtKey{\Here-th-t-71}\textbf{Satz 71:} \emph{Aus}
\FA{0-25}\[\mathfrak{a}\mathfrak{c} = \mathfrak{a}\mathfrak{d} \tag{25}\]
\emph{folgt}
\[\mathfrak{c} = \mathfrak{d}.\]

\emph{D. h. wenn $\mathfrak{e}$ durch $\mathfrak{a}$ teilbar ist, so gibt es genau ein $\mathfrak{f}$, so daß $\mathfrak{e} = \mathfrak{a}\mathfrak{f}$ ist.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-68}{68} werde $\mathfrak{b}$ so bestimmt, daß
\[\mathfrak{a}\mathfrak{b} = [a]\]
ist. Aus \FR{0-25}{(25)} folgt
\[\begin{gathered} \mathfrak{b}\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{a}\mathfrak{d}, \\ [a]\mathfrak{c} = [a]\mathfrak{d}, \end{gathered}\]
\Pg{23}also nach Satz \Go{\Here-th-t-70}{70}
\[\mathfrak{c} = \mathfrak{d}.\]

\AtKey{\Here-th-t-72}\textbf{Satz 72:} \emph{Wenn $\mathfrak{a} \mid \mathfrak{e}$ ist, so ist jede Zahl von $\mathfrak{e}$ eine Zahl von $\mathfrak{a}$.}

\textbf{Beweis:} Aus $\mathfrak{e} = \mathfrak{a}\mathfrak{c}$, $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$, $\mathfrak{c} = [\gamma_1, \cdots, \gamma_r]$ folgt, daß jede Zahl von $\mathfrak{e}$ die Form hat
\[\sum\limits_{Q, R} \eta_{QR} \alpha_Q \gamma_R = \sum\limits_{Q} \eta_Q \alpha_Q,\]
wo die $\eta_{QR}$ und die $\eta_Q$ ganz sind.

\AtKey{\Here-th-t-73}\textbf{Satz 73:} \emph{Wenn jede Zahl von $\mathfrak{e}$ eine Zahl von $\mathfrak{a}$ ist, so ist $\mathfrak{a} \mid \mathfrak{e}$.}

\textbf{Beweis:} $\mathfrak{b}$ werde nach Satz \Go{\Here-th-t-68}{68} so bestimmt, daß
\[\mathfrak{a}\mathfrak{b} = [a]\]
ist. Jede Zahl von $\mathfrak{e}\mathfrak{b}$ ist Zahl von $\mathfrak{a}\mathfrak{b}$, da wegen $\mathfrak{a} \mid \mathfrak{e}$ aus\Sic{3}
\[\begin{gathered} \mathfrak{a} = [\alpha_1, \cdots, \alpha_q], \mathfrak{b} = [\beta_1, \cdots, \beta_r], \mathfrak{e} = [\varepsilon_1, \cdots, \varepsilon_u] \\ \varepsilon_U \beta_R = \sum\limits_{Q} \eta_{UQ} \alpha_Q \cdot \beta_R \end{gathered}\]
folgt. Jede Zahl von $\mathfrak{e}\mathfrak{b}$ ist also durch $a$ teilbar. Wird
\[\mathfrak{e}\mathfrak{b} = [\delta_1, \cdots, \delta_v]\]
gesetzt, so ist jedes $\delta$ durch $a$ teilbar, also mit ganzen $\gamma_1, \cdots, \gamma_v$
\[\mathfrak{e}\mathfrak{b} = [a\gamma_1, \cdots, a\gamma_v] = [a][\gamma_1, \cdots, \gamma_v] = \mathfrak{a}[\gamma_1, \cdots, \gamma_v]\mathfrak{b},\]
also nach Satz \Go{\Here-th-t-71}{71}
\[\begin{gathered} \mathfrak{e} = \mathfrak{a}[\gamma_1, \cdots, \gamma_v], \\ \mathfrak{a} \mid \mathfrak{e}. \end{gathered}\]

\AtKey{\Here-th-t-74}\textbf{Satz 74:} \emph{Aus $\mathfrak{a} \mid \mathfrak{o}$ folgt $\mathfrak{a} = \mathfrak{o}$.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-72}{72} gehört jede Zahl von $\mathfrak{o}$, also jede ganze Zahl des Körpers, zu $\mathfrak{a}$.

\AtKey{\Here-th-t-75}\textbf{Satz 75:} \emph{Jedes Ideal $\mathfrak{a}$ hat nur endlich viele Teiler.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-68}{68} werde $\mathfrak{b}$ so gewählt, daß
\[\mathfrak{a}\mathfrak{b} = [a]\]
ist. Aus $\mathfrak{c} \mid \mathfrak{a}$ folgt $\mathfrak{c} \mid [a]$ nach Satz \Go{\Here-th-t-64}{64}; nach Satz \Go{\Here-th-t-72}{72} gehört also $a$ zu $\mathfrak{c}$; aus Satz \Go{\Here-th-t-67}{67} folgt also die Behauptung.

\AtKey{\Here-th-t-76}\textbf{Satz 76:} \emph{Ist $\mathfrak{a} = \mathfrak{c}\mathfrak{d}$ und $\mathfrak{d} \neq \mathfrak{o}$, so hat $\mathfrak{c}$ weniger Teiler als $\mathfrak{a}$.}

\textbf{Beweis:} Jeder Teiler von $\mathfrak{c}$ ist nach Satz \Go{\Here-th-t-64}{64} ein Teiler von $\mathfrak{a}$. Ferner ist $\mathfrak{a}$ selbst ein Teiler von $\mathfrak{a}$, aber nicht von $\mathfrak{c}$; denn aus $\mathfrak{a} \mid \mathfrak{c}$ würde folgen: $\mathfrak{c} = \mathfrak{a}\mathfrak{e} = \mathfrak{c} \cdot \mathfrak{d}\mathfrak{e}$, $\mathfrak{c} \cdot \mathfrak{o} = \mathfrak{c} \cdot \mathfrak{d}\mathfrak{e}$, $\mathfrak{o} = \mathfrak{d}\mathfrak{e}$, $\mathfrak{d} \mid \mathfrak{o}$, $\mathfrak{d} = \mathfrak{o}$.

\AtKey{\Here-th-t-77}\textbf{Satz 77:} \emph{Jedes Ideal $\mathfrak{a} \neq \mathfrak{o}$ ist durch ein Primideal teilbar. (Also gibt es wenigstens ein Primideal.)}

\Pg{24}\textbf{Beweis:} Unter allen Teilern von $\mathfrak{a}$, die $\neq \mathfrak{o}$ sind, sei $\mathfrak{c}$ einer mit der kleinsten Teilerzahl. Dann ist $\mathfrak{c}$ Primideal; denn sonst wäre $\mathfrak{c} = \mathfrak{d}\mathfrak{e}$, wo $\mathfrak{d} \neq \mathfrak{o}$, $\mathfrak{e} \neq \mathfrak{o}$ ist, also $\mathfrak{e}$ ein Teiler von $\mathfrak{a}$, der $\neq \mathfrak{o}$ wäre und nach Satz \Go{\Here-th-t-76}{76} weniger Teiler hätte als $\mathfrak{c}$.

\AtKey{\Here-th-t-78}\textbf{Satz 78:} \emph{Jedes Ideal $\mathfrak{a} \neq \mathfrak{o}$, das nicht selbst Primideal ist, ist als Produkt von zwei oder mehr Primidealen darstellbar.}

\textbf{Beweis:} $\mathfrak{a}$ habe $k$ Teiler, wo nach Voraussetzung $k \geq 3$ ist. Es sei bis zu $k - 1$ der Satz bewiesen. Nach Satz \Go{\Here-th-t-77}{77} ist $\mathfrak{a} = \mathfrak{p}\mathfrak{b}$, wo $\mathfrak{p}$ Primideal ist, und $\mathfrak{b} \neq \mathfrak{o}$ nach Satz \Go{\Here-th-t-76}{76} höchstens $k - 1$ Teiler hat. $\mathfrak{b}$ ist daher entweder Primideal oder Produkt von Primidealen; also ist $\mathfrak{a}$ Produkt von Primidealen.

\AtKey{\Here-th-t-79}\textbf{Satz 79:} \emph{Sind $\mathfrak{a}, \mathfrak{b}$ zwei Ideale, so gibt es ein und nur ein Ideal $\mathfrak{d}$, so daß erstens}
\FA{0-26}\[\mathfrak{d} \mid \mathfrak{a}, \mathfrak{d} \mid \mathfrak{b} \tag{26}\]
\emph{ist, zweitens aus}
\FA{0-27}\[\mathfrak{e} \mid \mathfrak{a}, \mathfrak{e} \mid \mathfrak{b} \tag{27}\]
\emph{folgt:}
\FA{0-28}\[\mathfrak{e} \mid \mathfrak{d}. \tag{28}\]

\textbf{Beweis:} 1. Es sei $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$, $\mathfrak{b} = [\beta_1, \cdots, \beta_r]$. Das Ideal
\FA{0-29}\[\mathfrak{d} = [\alpha_1, \cdots, \alpha_q, \beta_1, \cdots, \beta_r] \tag{29}\]
hat die gewünschten Eigenschaften. Denn erstens ist jede Zahl von $\mathfrak{a}$
\[\sum\limits_{Q=1}^{q} \eta_Q \alpha_Q = \sum\limits_{Q=1}^{q} \eta_Q \alpha_Q + \sum\limits_{R=1}^{r} 0 \cdot \beta_R,\]
also zu $\mathfrak{d}$ gehörig, ebenso jede Zahl von $\mathfrak{b}$; aus Satz \Go{\Here-th-t-73}{73} folgt daher \FR{0-26}{(26)}. Zweitens folgt aus \FR{0-27}{(27)}, daß jedes $\sum\limits_{Q=1}^{q} \eta_Q \alpha_Q$ zu $\mathfrak{e}$ gehört, ebenso jedes $\sum\limits_{R=1}^{r} \lambda_R \beta_R$, also nach Satz \Go{\Here-th-t-55}{55} jedes $\sum\limits_{Q=1}^{q} \eta_Q \alpha_Q + \sum\limits_{R=1}^{r} \lambda_R \beta_R$, d. h. jede Zahl von $\mathfrak{d}$; aus Satz \Go{\Here-th-t-73}{73} folgt daher \FR{0-28}{(28)}.

2. Daß nur ein $\mathfrak{d}$ den Bedingungen des Satzes genügt, folgt daraus, daß im Falle zweier $\mathfrak{d}_1, \mathfrak{d}_2$ aus $\mathfrak{d}_1 \mid \mathfrak{d}_2$, $\mathfrak{d}_2 \mid \mathfrak{d}_1$ folgt: $\mathfrak{d}_1 = \mathfrak{f}\mathfrak{d}_2$, $\mathfrak{d}_2 = \mathfrak{g}\mathfrak{d}_1$, $\mathfrak{d}_1 = \mathfrak{f}\mathfrak{g}\mathfrak{d}_1$, $\mathfrak{o} = \mathfrak{f}\mathfrak{g}$, $\mathfrak{f} = \mathfrak{o}$, $\mathfrak{d}_1 = \mathfrak{d}_2$.

\AtKey{\Here-th-d-29}\textbf{Definition 29:} \emph{Das $\mathfrak{d}$ des Satzes \Go{\Here-th-t-79}{79} heißt der größte gemeinsame Teiler von $\mathfrak{a}$ und $\mathfrak{b}$.}

\AtKey{\Here-th-t-80}\textbf{Satz 80:} \emph{Sind $\mathfrak{a}$ und $\mathfrak{b}$ teilerfremd (Definition \Go{\Here-th-d-28}{28}), so ist ihr größter gemeinsamer Teiler $\mathfrak{o}$ und umgekehrt.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-81}\Pg{25}\textbf{Satz 81:} \emph{$\mathfrak{p}$ sei ein Primideal. Es sei $\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$. Dann ist $\mathfrak{p} \mid \mathfrak{a}$ oder $\mathfrak{p} \mid \mathfrak{b}$ oder beides.}

\textbf{Beweis:} Es werde angenommen, daß $\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$ ist, aber $\mathfrak{p}$ nicht $\mathfrak{a}$ teilt, also nach Satz \Go{\Here-th-t-66}{66} zu $\mathfrak{a}$ teilerfremd ist. Dann wird $\mathfrak{p} \mid \mathfrak{b}$ behauptet. Nach \FR{0-29}{(29)} und Satz \Go{\Here-th-t-80}{80} ist,
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q], \mathfrak{p} = [\pi_1, \cdots, \pi_r]\]
gesetzt,
\[\mathfrak{o} = [\alpha_1, \cdots, \alpha_q, \pi_1, \cdots, \pi_r].\]
Also ist, da $1$ im Ideal $\mathfrak{o}$ vorkommt,
\[1 = \sum\limits_{Q=1}^{q} \eta_Q \alpha_Q + \sum\limits_{R=1}^{r} \lambda_R \pi_R = \alpha + \pi,\]
wo $\alpha$ zu $\mathfrak{a}$, $\pi$ zu $\mathfrak{p}$ gehört. Für jede Zahl $\beta$ von $\mathfrak{b} = [\beta_1, \cdots, \beta_u]$ ist also
\[\beta = \alpha\beta + \pi\beta.\]
$\alpha\beta$ gehört zu $\mathfrak{a}\mathfrak{b}$ (da jedes $\alpha_Q \beta_U$ zu $\mathfrak{a}\mathfrak{b}$ gehört), also wegen $\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$ zu $\mathfrak{p}$; $\pi\beta$ gehört nach Satz \Go{\Here-th-t-56}{56} zu $\mathfrak{p}$; $\beta$ gehört also nach Satz \Go{\Here-th-t-55}{55} zu $\mathfrak{p}$. Also ist $\mathfrak{p} \mid \mathfrak{b}$ nach Satz \Go{\Here-th-t-73}{73}.

\AtKey{\Here-th-t-82}\textbf{Satz 82:} \emph{$\mathfrak{p}$ sei ein Primideal. Es sei $\mathfrak{p} \mid \mathfrak{a}_1 \cdots \mathfrak{a}_m$. Dann teilt $\mathfrak{p}$ wenigstens eines der Ideale $\mathfrak{a}_1, \cdots, \mathfrak{a}_m$.}

\textbf{Beweis:} Klar nach Satz \Go{\Here-th-t-81}{81}.

\AtKey{\Here-th-t-83}\textbf{Satz 83:} \emph{$\mathfrak{p}$ sei ein Primideal, $\mathfrak{p}_1, \cdots, \mathfrak{p}_m$ auch. Es sei $\mathfrak{p} \mid \mathfrak{p}_1 \cdots \mathfrak{p}_m$. Dann ist $\mathfrak{p}$ gleich wenigstens einem der Primideale $\mathfrak{p}_1, \cdots, \mathfrak{p}_m$.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-82}{82} teilt $\mathfrak{p}$ ein $\mathfrak{p}_M$. $\mathfrak{p}_M$ hat nur die Teiler $\mathfrak{o}$ und $\mathfrak{p}_M$; $\mathfrak{p}$ ist nicht $\mathfrak{o}$, ist also gleich $\mathfrak{p}_M$.

\AtKey{\Here-th-t-84}\textbf{Satz 84 (Hauptsatz der Idealtheorie):} \emph{Jedes von $\mathfrak{o}$ verschiedene Ideal $\mathfrak{a}$ läßt sich, abgesehen von der Reihenfolge der Faktoren, nur auf eine Weise als Produkt von Primidealen darstellen.}

\textbf{Beweis:} Behauptet wird, daß aus
\FA{0-30}\[\mathfrak{p}_1 \cdots \mathfrak{p}_m = \mathfrak{q}_1 \cdots \mathfrak{q}_l, \tag{30}\]
wo $m \geq 1$, $l \geq 1$ ist, die $\mathfrak{p}$ und die $\mathfrak{q}$ Primideale sind, folgt: es ist $m = l$, und abgesehen von der Reihenfolge sind die $\mathfrak{p}$ gleich den $\mathfrak{q}$ (wobei identische Faktoren also auf beiden Seiten gleich oft auftreten müssen). Der gemeinsame Wert $\mathfrak{a}$ beider Seiten von \FR{0-30}{(30)} habe $k$ Teiler; dann ist $k \geq 2$. Für $k = 2$ ist $\mathfrak{a}$ Primideal, also $m = l = 1$, $\mathfrak{p}_1 = \mathfrak{q}_1$. Bis $k - 1$ sei alles schon bewiesen; dann folgt es bei $k \geq 3$ so: Nach Satz \Go{\Here-th-t-83}{83} ist $\mathfrak{q}_1$ gleich einem $\mathfrak{p}_M$. Wird $\mathfrak{b}$ durch $\mathfrak{a} = \mathfrak{p}_M \mathfrak{b} = \mathfrak{q}_1 \mathfrak{b}$ definiert, so hat $\mathfrak{b}$ nach Satz \Go{\Here-th-t-76}{76} höchstens $k - 1$ Teiler, und aus
\[\mathfrak{b} = \mathfrak{p}_1 \cdots \mathfrak{p}_{M-1} \mathfrak{p}_{M+1} \cdots \mathfrak{p}_m = \mathfrak{q}_2 \cdots \mathfrak{q}_l\]
\Pg{26}folgt erstens $m - 1 = l - 1$, also $m = l$; zweitens, daß abgesehen von der Reihenfolge $\mathfrak{p}_1, \cdots, \mathfrak{p}_{M-1}, \mathfrak{p}_{M+1}, \cdots, \mathfrak{p}_m$ gleich $\mathfrak{q}_2, \cdots, \mathfrak{q}_l$ sind, womit wegen $\mathfrak{p}_M = \mathfrak{q}_1$ alles bewiesen ist.

\AtKey{\Here-th-t-85}\textbf{Satz 85:} \emph{Jedes Ideal $\mathfrak{a} \neq \mathfrak{o}$ ist, abgesehen von der Reihenfolge der Primidealpotenzen, eindeutig von der Gestalt $\mathfrak{p}_1^{a_1} \mathfrak{p}_2^{a_2} \cdots \mathfrak{p}_r^{a_r}$, wo $r \geq 1$, die $\mathfrak{p}$ verschiedene Primideale, die $a$ positive ganze rationale Zahlen sind.}

\textbf{Beweis:} Folgt unmittelbar aus Satz \Go{\Here-th-t-78}{78} und \Go{\Here-th-t-84}{84}.

\setcounter{footnote}{0}\PaperStart{7}{§ 6. Von den Normen der Ideale}
\SecTitle{§~6.}{Von den Normen der Ideale.}

\AtKey{\Here-th-d-30}\textbf{Definition 30:} \emph{Eine Zahl $\alpha$ heißt durch das Ideal $\mathfrak{a}$ teilbar, wenn $\alpha$ eine Zahl des Ideals (also dann gewiß eine ganze Zahl des Körpers) ist, d. h. wenn entweder $\alpha = 0$ oder $\mathfrak{a} \mid [\alpha]$ ist. Bezeichnung:}
\[\mathfrak{a} \mid \alpha.\]

\AtKey{\Here-th-t-86}\textbf{Satz 86:} \emph{Ist $\mathfrak{a}$ ein Hauptideal $[\beta]$, so ist $\mathfrak{a} \mid \alpha$ dann und nur dann, wenn $\beta \mid \alpha$ im Sinne der Definition} \Go{\Here-th-d-11}{11} \emph{ist.}

\textbf{Beweis:} Wenn $\beta \mid \alpha$ ist, so ist $\alpha$ zu $[\beta]$ gehörig und umgekehrt.

\AtKey{\Here-th-d-31}\textbf{Definition 31:} \emph{Eine ganze Zahl $\mu$ des Körpers heißt der ganzen Zahl $\nu$ des Körpers kongruent modulo $\mathfrak{a}$, wenn}
\[\mathfrak{a} \mid \mu - \nu\]
\emph{ist. Bezeichnung:}
\[\mu \equiv \nu \pmod{\mathfrak{a}}.\]

\AtKey{\Here-th-t-87}\textbf{Satz 87:} $\mu \equiv \mu \pmod{\mathfrak{a}}$.

\textbf{Beweis:} $\mathfrak{a} \mid 0$.

\AtKey{\Here-th-t-88}\textbf{Satz 88:} \emph{Aus $\mu \equiv \nu \pmod{\mathfrak{a}}$ folgt $\nu \equiv \mu \pmod{\mathfrak{a}}$.}

\textbf{Beweis:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid (-1)(\mu - \nu)$, $\mathfrak{a} \mid \nu - \mu$.

\AtKey{\Here-th-t-89}\textbf{Satz 89:} \emph{Aus $\mu \equiv \nu \pmod{\mathfrak{a}}$, $\nu \equiv \varrho \pmod{\mathfrak{a}}$ folgt $\mu \equiv \varrho \pmod{\mathfrak{a}}$.}

\textbf{Beweis:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid \nu - \varrho$, $\mathfrak{a} \mid (\mu - \nu) + (\nu - \varrho)$, $\mathfrak{a} \mid \mu - \varrho$.

\AtKey{\Here-th-t-90}\textbf{Satz 90:} \emph{Aus $\mu \equiv \nu \pmod{\mathfrak{a}}$, $\mathfrak{c} \mid \mathfrak{a}$ folgt $\mu \equiv \nu \pmod{\mathfrak{c}}$.}

\textbf{Beweis:} $\mu - \nu$ gehört zu $\mathfrak{a}$, also a fortiori zu $\mathfrak{c}$.

\AtKey{\Here-th-t-91}\textbf{Satz 91:} \emph{Die Anzahl der Klassen kongruenter Zahlen, in die auf Grund der Sätze} \Go{\Here-th-t-87}{87}--\Go{\Here-th-t-89}{89} \emph{alle ganzen Zahlen des Körpers modulo eines Ideals $\mathfrak{a}$ zerfallen, ist endlich.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-68}{68} werde $\mathfrak{b}$ so bestimmt, daß $\mathfrak{a}\mathfrak{b} = [a]$ ist. Aus $\mu \equiv \nu \pmod{[a]}$ folgt $\mu \equiv \nu \pmod{\mathfrak{a}}$ nach Satz \Go{\Here-th-t-90}{90}. Die \Example{29}Klassenzahl $\;\mathrm{mod}\;[a]$ ist aber bereits endlich; denn beim Beweise von Satz \Go{\Here-th-t-67}{67} war in jetziger Ausdrucksweise konstatiert, daß $\;\mathrm{mod}\;[a]$ jede ganze Zahl des Körpers einer der $a^n$ Zahlen $\sum\limits_{m=1}^{n} k_m \omega_m$, $0 \leq k_m < a$, kongruent ist. Die Klassenzahl $\;\mathrm{mod}\;\mathfrak{a}$ ist also a fortiori endlich.

\AtKey{\Here-th-d-32}\Pg{27}\textbf{Definition 32:} \emph{Die nach Satz} \Go{\Here-th-t-91}{91} \emph{endliche Klassenzahl heißt Norm des Ideals $\mathfrak{a}$. Bezeichnung:}
\[N(\mathfrak{a}), \text{\emph{ kürzer }} N\mathfrak{a}.\]

\AtKey{\Here-th-t-92}\textbf{Satz 92:} \emph{Aus $\mu \equiv \nu \pmod{\mathfrak{a}}$, $\varrho \equiv \sigma \pmod{\mathfrak{a}}$ folgt}
\[\begin{gathered} \mu + \varrho \equiv \nu + \sigma \pmod{\mathfrak{a}}, \\ \mu - \varrho \equiv \nu - \sigma \pmod{\mathfrak{a}}. \end{gathered}\]

\textbf{Beweis:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid \varrho - \sigma$, $\mathfrak{a} \mid (\mu - \nu) \pm (\varrho - \sigma)$, $\mathfrak{a} \mid (\mu \pm \varrho) - (\nu \pm \sigma)$.

\AtKey{\Here-th-t-93}\textbf{Satz 93:} \emph{Aus $\mu \equiv \nu \pmod{\mathfrak{a}}$ folgt, wenn $\tau$ eine ganze Zahl des Körpers ist, $\mu\tau \equiv \nu\tau \pmod{\mathfrak{a}}$.}

\textbf{Beweis:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid (\mu - \nu)\tau$, $\mathfrak{a} \mid \mu\tau - \nu\tau$.

\AtKey{\Here-th-t-94}\textbf{Satz 94:} \emph{Aus $\mu \equiv \nu \pmod{\mathfrak{a}}$, $\varrho \equiv \sigma \pmod{\mathfrak{a}}$ folgt $\mu\varrho \equiv \nu\sigma \pmod{\mathfrak{a}}$.}

\textbf{Beweis:} Es ist nach dem vorigen Satz $\mu\varrho \equiv \nu\varrho$, $\nu\varrho \equiv \nu\sigma$, also $\mu\varrho \equiv \nu\sigma$ nach Satz \Go{\Here-th-t-89}{89}.

\AtKey{\Here-th-t-95}\textbf{Satz 95:} \emph{Es ist $N\mathfrak{a} = 1$ für $\mathfrak{a} = \mathfrak{o}$ und nur hierfür.}

\textbf{Beweis:} $N\mathfrak{a} = 1$ besagt, daß alle ganzen Zahlen des Körpers einander kongruent sind, also jede $\equiv 0$ ist, d. h. zu $\mathfrak{a}$ gehört.

\AtKey{\Here-th-t-96}\textbf{Satz 96:} \emph{$N(\mathfrak{a}\mathfrak{p}) = N\mathfrak{a} N\mathfrak{p}$, wenn $\mathfrak{p}$ ein Primideal ist.}

\textbf{Beweis:} Es ist $\mathfrak{a} \mid \mathfrak{a}\mathfrak{p}$, aber nicht $\mathfrak{a} = \mathfrak{a}\mathfrak{p}$. Es gibt also ein $\alpha$, so daß
\[\mathfrak{a} \mid \alpha,\]
aber $\alpha$ nicht durch $\mathfrak{a}\mathfrak{p}$ teilbar ist. Daher ist $\alpha \neq 0$, $\mathfrak{a} \mid [\alpha]$ und, $[\alpha] = \mathfrak{a}\mathfrak{b}$ gesetzt, $\mathfrak{b}$ zu $\mathfrak{p}$ teilerfremd (da sonst $\mathfrak{p} \mid \mathfrak{b}$, $\mathfrak{a}\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$, $\mathfrak{a}\mathfrak{p} \mid [\alpha]$, $\mathfrak{a}\mathfrak{p} \mid \alpha$ wäre).

Es sei
\[\Alpha_1, \cdots, \Alpha_{N\mathfrak{a}}; \Pi_1, \cdots, \Pi_{N\mathfrak{p}}\]
je ein Repräsentantensystem aller Klassen $\;\mathrm{mod}\;\mathfrak{a}$ und $\;\mathrm{mod}\;\mathfrak{p}$. Ich behaupte, die $N\mathfrak{a} N\mathfrak{p}$ Zahlen
\[\alpha\Pi_k + \Alpha_m, 1 \leq k \leq N\mathfrak{p}, 1 \leq m \leq N\mathfrak{a},\]
sind zu je zweien inkongruent modulo $\mathfrak{a}\mathfrak{p}$ (also gewiß verschieden), und jede ganze Zahl des Körpers ist einer von ihnen kongruent $\;\mathrm{mod}\;\mathfrak{a}\mathfrak{p}$. Damit wird bewiesen sein, daß es $\;\mathrm{mod}\;\mathfrak{a}\mathfrak{p}$ genau $N\mathfrak{a} N\mathfrak{p}$ Klassen gibt, wie im Satz behauptet.

1. Aus
\FA{0-31}\[\alpha\Pi_k + \Alpha_m \equiv \alpha\Pi_{k'} + \Alpha_{m'} \pmod{\mathfrak{a}\mathfrak{p}}, \tag{31}\]
wo die Indizes dem Intervalle $1, \cdots, N\mathfrak{p}$ bzw. $1, \cdots, N\mathfrak{a}$ angehören, folgt nach Satz \Go{\Here-th-t-90}{90}
\[\alpha\Pi_k + \Alpha_m \equiv \alpha\Pi_{k'} + \Alpha_{m'} \pmod{\mathfrak{a}},\]
also nach Satz \Go{\Here-th-t-92}{92}
\[\begin{gathered} \Alpha_m \equiv \Alpha_{m'} \pmod{\mathfrak{a}}, \\ m = m'. \end{gathered}\]
\Pg{28}\FR{0-31}{(31)} gibt nunmehr nach Satz \Go{\Here-th-t-92}{92}
\[\alpha\Pi_k \equiv \alpha\Pi_{k'} \pmod{\mathfrak{a}\mathfrak{p}};\]
demnach ist
\[\mathfrak{a}\mathfrak{p} \mid \alpha(\Pi_k - \Pi_{k'}).\]
Wäre $k \gtrless k'$, so wäre $\Pi_k - \Pi_{k'}$ nicht durch $\mathfrak{p}$ teilbar, also $[\Pi_k - \Pi_{k'}]$ zu $\mathfrak{p}$ teilerfremd; aus
\[\mathfrak{a}\mathfrak{p} \mid [\alpha][\Pi_k - \Pi_{k'}]\]
folgte also
\[\begin{gathered} \mathfrak{a}\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}[\Pi_k - \Pi_{k'}], \\ \mathfrak{p} \mid \mathfrak{b}[\Pi_k - \Pi_{k'}], \\ \mathfrak{p} \mid \mathfrak{b}, \end{gathered}\]
entgegen der Tatsache, daß $\mathfrak{b}$ zu $\mathfrak{p}$ teilerfremd ist.

2. $\omega$ sei eine beliebige ganze Zahl des Körpers. Dann ist für ein $m$
\[\omega = \Alpha_m + \alpha_1,\]
wo $\mathfrak{a} \mid \alpha_1$ ist. Weil $\mathfrak{b}$ zu $\mathfrak{p}$ teilerfremd ist, ist $\mathfrak{a}$ der größte gemeinsame Teiler von $\mathfrak{a}\mathfrak{b} = [\alpha]$ und $\mathfrak{a}\mathfrak{p}$. (Denn $\mathfrak{a}$ ist ein gemeinsamer Teiler, und der größte gemeinsame Teiler ist $\mathfrak{a}\mathfrak{c}$, wo $\mathfrak{a}\mathfrak{c}$ in $\mathfrak{a}\mathfrak{b}$ und $\mathfrak{a}\mathfrak{p}$, also $\mathfrak{c}$ in $\mathfrak{b}$ und $\mathfrak{p}$ aufgeht, also $\mathfrak{c} = \mathfrak{o}$ ist.) Daher ist nach \FR{0-29}{(29)}
\[\alpha_1 = \eta\alpha + \mu_1,\]
wo $\eta$ eine ganze Zahl des Körpers ist, und $\mu_1$ zu $\mathfrak{a}\mathfrak{p}$ gehört. Nun ist für ein $k$
\[\eta = \Pi_k + \pi_1, \mathfrak{p} \mid \pi_1,\]
also
\[\omega = \Alpha_m + \eta\alpha + \mu_1 = \Alpha_m + \Pi_k\alpha + \pi_1\alpha + \mu_1,\]
also, da $\pi_1\alpha$ zu $\mathfrak{a}\mathfrak{p}$ gehört,
\[\omega = \Alpha_m + \Pi_k\alpha + \mu_2, \mathfrak{a}\mathfrak{p} \mid \mu_2,\]
q. e. d.

\AtKey{\Here-th-t-97}\textbf{Satz 97:} $N(\mathfrak{a}\mathfrak{b}) = N\mathfrak{a} N\mathfrak{b}$.

\textbf{Beweis:} Für $\mathfrak{b} = \mathfrak{o}$ ist dies nach Satz \Go{\Here-th-t-95}{95} trivial, für ein Primideal $\mathfrak{b}$ durch Satz \Go{\Here-th-t-96}{96} bewiesen. $\mathfrak{b}$ sei also ein Produkt von $m > 1$ Primidealen, und der Satz sei in allen Fällen bewiesen, wo $\mathfrak{b}$ Produkt von $m - 1$ Primidealen ist. Aus $\mathfrak{b} = \mathfrak{p}\mathfrak{c}$, wo $\mathfrak{c}$ Produkt von $m - 1$ Primidealen ist, folgt
\[N(\mathfrak{a}\mathfrak{b}) = N(\mathfrak{a}\mathfrak{p} \cdot \mathfrak{c}) = N(\mathfrak{a}\mathfrak{p}) N\mathfrak{c} = N\mathfrak{a} \cdot N\mathfrak{p} \cdot N\mathfrak{c} = N\mathfrak{a} N(\mathfrak{p}\mathfrak{c}) = N\mathfrak{a} N\mathfrak{b}.\]

\AtKey{\Here-th-t-98}\textbf{Satz 98:} \emph{Für ganzes rationales $a > 0$ ist $N[a] = a^n$.}

\Pg{29}\textbf{Beweis:} Beim Beweise des Satzes \Go{\Here-th-t-67}{67} kam vor, daß jede ganze Zahl des Körpers $\;\mathrm{mod}\;[a]$ kongruent mindestens einer der $a^n$ Zahlen $\sum\limits_{m=1}^{n} k_m\omega_m$, $0 \leq k_m < a$ ist. Diese $a^n$ Zahlen sind aber inkongruent. Denn aus
\[\sum\limits_{m=1}^{n} k_m\omega_m \equiv \sum\limits_{m=1}^{n} k'_m\omega_m \pmod{[a]},\]
wo auch $0 \leq k'_m < a$ ist, folgt
\[\sum\limits_{m=1}^{n} (k_m - k'_m)\omega_m \equiv 0 \pmod{[a]};\]
also ist
\[\sum\limits_{m=1}^{n} \frac{k_m - k'_m}{a}\omega_m\]
ganz; da die $\omega$ eine Basis des Körpers bilden, sind also die $\frac{k_m - k'_m}{a}$ ganz, also $k_m = k'_m$ für $1 \leq m \leq n$.

\AtKey{\Here-th-t-99}\textbf{Satz 99:} \emph{$\mathfrak{a}$ sei ein Ideal oder auch nur irgend eine nicht allein aus der Zahl $0$ bestehende Menge von ganzen Zahlen des Körpers, welche die Eigenschaften hat: mit $\alpha$ und $\beta$ gehören $\alpha + \beta$ und $\alpha - \beta$ zur Menge, und mit $\alpha$ gehört $\eta\alpha$, wo $\eta$ irgend eine ganze Zahl des Körpers ist, zur Menge. Dann läßt sich in $\mathfrak{a}$ ein System von $n$ linear unabhängigen Zahlen $\alpha_1, \cdots, \alpha_n$ derart ausfindig machen, daß in der nach Satz \Go{\Here-th-t-43}{43} vorhandenen Darstellung}
\FA{0-32}\[\alpha = h_1\alpha_1 + \cdots + h_n\alpha_n \tag{32}\]
\emph{jeder Zahl des Körpers mit rationalen $h$, falls $\alpha$ zu $\mathfrak{a}$ gehört, die $h$ ganz sind; so daß also $\mathfrak{a}$ der Inbegriff der Zahlen \FR{0-32}{(32)} mit ganzen rationalen $h$ ist.}

\textbf{Beweis:} Es gibt in $\mathfrak{a}$ ein System von $n$ linear unabhängigen Zahlen; denn wenn $\alpha$ irgend eine Zahl $\neq 0$ von $\mathfrak{a}$ und $\eta_1, \ldots, \eta_n$ irgend ein System von $n$ linear unabhängigen ganzen Zahlen des Körpers ist, so ist $\alpha\eta_1, \alpha\eta_2, \cdots, \alpha\eta_n$ ein solches System. Unter allen Systemen von $n$ linear unabhängigen Zahlen $\alpha_1, \cdots, \alpha_n$ in $\mathfrak{a}$ wähle ich eines, wo $|\Delta(\alpha_1, \cdots, \alpha_n)|$ möglichst klein ist. Ich behaupte, diese Zahlen $\alpha_1, \cdots, \alpha_n$ genügen den Bedingungen des Satzes. Andernfalls gäbe es in $\mathfrak{a}$ eine Zahl
\[\alpha = h_1\alpha_1 + \cdots + h_n\alpha_n,\]
wo die $h$ rational, aber nicht alle ganz sind. Es sei etwa $h_1$ nicht ganz, also $h_1 = g + r$, wo $g$ ganz rational, $r$ rational und $0 < r < 1$ ist. Dann ist
\[\Alpha = \alpha - g\alpha_1 = r\alpha_1 + h_2\alpha_2 + \cdots + h_n\alpha_n\]
\Pg{30}zu $\mathfrak{a}$ gehörig. Nun ist nach Satz \Go{\Here-th-t-40}{40}
\[\Delta(\Alpha, \alpha_2, \cdots, \alpha_n) = \begin{vmatrix} r & h_2 & \cdots & h_n \\ 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots \\ 0 & 0 & \cdots & 1 \end{vmatrix}^2 \Delta(\alpha_1, \cdots, \alpha_n) = r^2\Delta(\alpha_1, \cdots, \alpha_n),\]
also
\[0 < |\Delta(\Alpha, \alpha_2, \cdots, \alpha_n)| < |\Delta(\alpha_1, \cdots, \alpha_n)|,\]
entgegen der Minimalfestsetzung.

\AtKey{\Here-th-t-100}\textbf{Satz 100:} \emph{Jede nicht allein aus der Zahl $0$ bestehende Menge $\mathfrak{a}$ von ganzen Zahlen des Körpers mit den in Satz \Go{\Here-th-t-99}{99} genannten Eigenschaften ist ein Ideal.}

\textbf{Beweis:} Werden $\alpha_1, \cdots, \alpha_n$ nach Satz \Go{\Here-th-t-99}{99} gewählt, so ist $\mathfrak{a}$ gleich dem Ideal
\[[\alpha_1, \cdots, \alpha_n];\]
denn nach jenem Satz hat jede Zahl von $\mathfrak{a}$ die Gestalt $h_1\alpha_1 + \cdots + h_n\alpha_n$ mit ganzen rationalen $h$, und $\eta_1\alpha_1 + \cdots + \eta_n\alpha_n$, wo die $\eta$ ganze Zahlen des Körpers sind, ist nach Definition der Menge eine Zahl von $\mathfrak{a}$.

\AtKey{\Here-th-d-33}\textbf{Definition 33:} \emph{$\mathfrak{a}$ sei ein Ideal. Jedes System $\alpha_1, \cdots, \alpha_n$ des Satzes \Go{\Here-th-t-99}{99} heißt eine \Example{6}Basis des Ideals $\mathfrak{a}$. Die Körperbasis aus Definition \Go{\Here-th-d-17}{17} ist also Basis des Einheitsideals.}

\AtKey{\Here-th-t-101}\textbf{Satz 101:} \emph{Für jede Basis $\alpha_1, \cdots, \alpha_n$ von $\mathfrak{a}$ hat $\Delta(\alpha_1, \cdots, \alpha_n)$ denselben Wert.}

\textbf{Beweis:} Sind $\alpha_1, \cdots, \alpha_n$ und $\Alpha_1, \cdots, \Alpha_n$ Basen, so ist nach \FR{0-20}{(20)} jede der Zahlen $\Delta(\alpha_1, \cdots, \alpha_n)$ und $\Delta(\Alpha_1, \cdots, \Alpha_n)$ durch die andere teilbar und das Vorzeichen dasselbe.

\AtKey{\Here-th-t-102}\textbf{Satz 102:} \emph{Ist $\omega_1, \cdots, \omega_n$ eine Körperbasis, so hat $\mathfrak{a}$ eine Basis der Gestalt:}
\[\begin{aligned} \alpha_1 &= a_{11}\omega_1, \\ \alpha_2 &= a_{21}\omega_1 + a_{22}\omega_2, \\ \dots &\dots \\ \alpha_n &= a_{n1}\omega_1 + a_{n2}\omega_2 + \cdots + a_{nn}\omega_n, \end{aligned}\]
\emph{wo die $a$ ganz rational, $a_{11}, a_{22}, \cdots, a_{nn} > 0$ sind.}

\textbf{Beweis:} Für jedes $m$ der Reihe $1 \leq m \leq n$ verstehe ich unter $a_{mm}$ die kleinste positive ganze rationale Zahl, so daß im Ideal $\mathfrak{a}$ eine Zahl
\[\alpha_m = a_{m1}\omega_1 + \cdots + a_{mm}\omega_m\]
vorkommt. (Das gibt es; denn im Ideal kommt der absolute Betrag der Norm jeder Zahl $\alpha$ desselben vor, als Multiplum von $\alpha$; also kommt dort eine positive ganze rationale Zahl $a$ vor, also die Zahl $a\omega_m$.) Dann bilden die $\alpha_m (1 \leq m \leq n)$ eine Basis.

\Pg{31}Denn erstens sind $\alpha_1, \cdots, \alpha_n$ linear unabhängig wegen
\FA{0-33}\[\Delta(\alpha_1, \cdots, \alpha_n) = \begin{vmatrix} a_{11} & 0 & \cdots & 0 \\ a_{21} & a_{22} & \cdots & 0 \\ \dots & \dots & \dots & \dots \\ a_{n1} & a_{n2} & \cdots & a_{nn} \end{vmatrix}^2 \Delta(\omega_1, \cdots, \omega_n) = (a_{11} \cdots a_{nn})^2\Delta(\omega_1, \cdots, \omega_n) \neq 0. \tag{33}\]
Zweitens sei $\alpha$ eine Zahl von $\mathfrak{a}$; dann ist
\[\alpha = b_1\omega_1 + \cdots + b_n\omega_n\]
mit ganzen rationalen $b$. Es werde $b_n$ durch $a_{nn}$ dividiert:
\[b_n = h_na_{nn} + r_n, \qquad 0 \leq r_n < a_{nn}.\]
Dann gehört
\[\alpha - h_n\alpha_n = b'_1\omega_1 + \cdots + b'_{n-1}\omega_{n-1} + r_n\omega_n\]
(wo die $b'$ ganz rational sind) zu $\mathfrak{a}$; nach Definition von $a_{nn}$ ist also $r_n = 0$,
\[\alpha - h_n\alpha_n = b'_1\omega_1 + \cdots + b'_{n-1}\omega_{n-1}.\]
Hierin ist ebenso $b'_{n-1}$ durch $a_{n-1,n-1}$ teilbar:
\[\begin{gathered} \alpha - h_n\alpha_n - h_{n-1}\alpha_{n-1} = b''_1\omega_1 + \cdots + b''_{n-2}\omega_{n-2}, \\ \dots \end{gathered}\]
usf. bis zu
\[\alpha - h_n\alpha_n - h_{n-1}\alpha_{n-1} - \cdots - h_1\alpha_1 = 0\]
mit ganzen rationalen $h$.

\AtKey{\Here-th-t-103}\textbf{Satz 103:} \emph{Die nach Satz \Go{\Here-th-t-101}{101} nur von $\mathfrak{a}$ abhängige Zahl $\Delta(\alpha_1, \cdots, \alpha_n)$ ist $(N\mathfrak{a})^2\Delta$, wo $\Delta$ die Grundzahl des Körpers ist.}

\textbf{Beweis:} Für die beim Beweise von Satz \Go{\Here-th-t-102}{102} vorkommende Basis ergibt sich nach \FR{0-33}{(33)}
\[\Delta(\alpha_1, \cdots, \alpha_n) = (a_{11} \cdots a_{nn})^2\Delta;\]
es genügt also,
\[a_{11} \cdots a_{nn} = N\mathfrak{a}\]
zu zeigen. Und hierfür genügt es zu zeigen, daß die $a_{11}a_{22} \cdots a_{nn}$ Zahlen
\[r_1\omega_1 + \cdots + r_n\omega_n, \qquad 0 \leq r_m < a_{mm} \text{ für } 1 \leq m \leq n,\]
inkongruent sind, aber alle Klassen $\;\mathrm{mod}\;\mathfrak{a}$ repräsentieren.

1. Aus
\[r_1\omega_1 + \cdots + r_n\omega_n \equiv r'_1\omega_1 + \cdots + r'_n\omega_n \pmod{\mathfrak{a}}\]
(wo auch $0 \leq r'_m < a_{mm}$) folgt
\[\begin{gathered} \sum\limits_{m=1}^{n} (r_m - r'_m)\omega_m \equiv 0 \pmod{\mathfrak{a}}, \\ \pm \sum\limits_{m=1}^{n-1} (r_m - r'_m)\omega_m + |r_n - r'_n|\omega_n \equiv 0 \pmod{\mathfrak{a}}, \end{gathered}\]
\Pg{32}also nach Definition von $a_{nn}$
\[r_n = r'_n,\]
hieraus ebenso weiter
\[r_{n-1} = r'_{n-1}, \cdots, r_1 = r'_1.\]

2. Jede ganze Zahl $\eta$ des Körpers hat die Gestalt
\[\eta = b_1\omega_1 + \cdots + b_n\omega_n,\]
mit ganzen rationalen $b$; wenn $b_n$ durch $a_{nn}$ dividiert wird,
\[b_n = h_na_{nn} + r_n, \qquad 0 \leq r_n < a_{nn},\]
so ist
\[\eta - h_n\alpha_n = b'_1\omega_1 + \cdots + b'_{n-1}\omega_{n-1} + r_n\omega_n,\]
usf. bis zu
\[\begin{gathered} \eta - h_n\alpha_n - \cdots - h_1\alpha_1 = r_1\omega_1 + \cdots + r_n\omega_n, \qquad 0 \leq r_m < a_{mm}, \\ \eta \equiv r_1\omega_1 + \cdots + r_n\omega_n \pmod{\mathfrak{a}}. \end{gathered}\]

\AtKey{\Here-th-t-104}\textbf{Satz 104:} \emph{Ist $\alpha_1, \cdots, \alpha_n$ eine Basis des Ideals $\mathfrak{a}$ und $\omega_1, \cdots, \omega_n$ eine Basis des Körpers, also}
\[\alpha_k = \sum\limits_{l=1}^{n} c_{kl}\omega_l, \qquad 1 \leq k \leq n,\]
\emph{so ist die Determinante}
\[|c_{kl}| = \pm N\mathfrak{a}.\]

\textbf{Beweis:} $\Delta(\alpha_1, \cdots, \alpha_n) = |c_{kl}|^2\Delta$ und Satz \Go{\Here-th-t-103}{103}.

\AtKey{\Here-th-t-105}\textbf{Satz 105:} \emph{Ist $\alpha \neq 0$ eine ganze Zahl des Körpers, so ist}
\[N[\alpha] = |N\alpha|,\]
\emph{wo $N\alpha$ die Bedeutung aus Definition \Go{\Here-th-d-14}{14} hat.}

\textbf{Beweis:} Ist $\omega_1, \cdots, \omega_n$ eine Basis des Körpers, so ist offenbar $\alpha\omega_1, \cdots, \alpha\omega_n$ eine Basis des Ideals $[\alpha]$, da dieses sich mit dem Wertevorrat $\alpha(h_1\omega_1 + \cdots + h_n\omega_n) = h_1\alpha\omega_1 + \cdots + h_n\alpha\omega_n$ (wo die $h$ ganz rational sind) deckt. Nun ist mit ganzen rationalen $c$
\FA{0-34}\[\alpha\omega_k = \sum\limits_{l} c_{kl}\omega_l; \tag{34}\]
hierin ist nach Satz \Go{\Here-th-t-104}{104}
\[|c_{kl}| = \pm N[\alpha].\]
Andererseits folgt aus \FR{0-34}{(34)}, wenn $\alpha^{(l)}$, $\omega_k^{(l)}$ die im Körper $P(\vartheta_l)$ aus $\alpha$, $\omega_k$ entstehenden Zahlen sind,
\[\alpha^{(l)}\omega_k^{(l)} = \sum\limits_{m} c_{km}\omega_m^{(l)},\]
also nach dem Multiplikationstheorem der Determinanten
\[|\alpha^{(l)}\omega_k^{(l)}| = |\sum\limits_{m} c_{km}\omega_m^{(l)}| = |c_{kl}|\,|\omega_k^{(l)}|;\]
\Pg{33}die linke Seite ist aber
\[\alpha^{(1)} \cdots \alpha^{(n)} | \omega_k^{(l)} | = N\alpha | \omega_k^{(l)} |;\]
wegen
\[| \omega_k^{(l)} | \neq 0\]
ist daher
\[\begin{gathered} N\alpha = | c_{kl} |, \\ | N\alpha | = | \pm N[\alpha] | = N[\alpha]. \end{gathered}\]

\AtKey{\Here-th-t-106}\textbf{Satz 106:} \emph{Jedes Primideal $\mathfrak{p}$ teilt genau eine Primzahl $p$. (Also gibt es unendlich viele Primideale.\footnote{Bekanntlich gibt es ja unendlich viele Primzahlen. Denn nach Annahme irgend welcher Primzahlen $p_1, p_2, \cdots, p_q$ ist die Zahl $p_1 p_2 \cdots p_q + 1$ durch keine derselben teilbar; sie enthält also eine von jenen verschiedene Primzahl.})}

\textbf{Beweis:} 1. Die kleinste positive ganze rationale durch $\mathfrak{p}$ teilbare Zahl $z$ ist Primzahl. Denn aus $z = 1$ würde $\mathfrak{p} \mid 1$, $\mathfrak{p} \mid \mathfrak{o}$ folgen; aus $z = z_1 z_2$, $z_1 > 1$, $z_2 > 1$ würde folgen $\mathfrak{p} \mid [z_1 z_2]$, $\mathfrak{p} \mid [z_1][z_2]$, also nach Satz \Go{\Here-th-t-81}{81} entweder $\mathfrak{p} \mid [z_1]$, $\mathfrak{p} \mid z_1$ oder $\mathfrak{p} \mid z_2$ oder beides. $\mathfrak{p}$ teilt also mindestens diese Primzahl $p$.

2. Jede ganze rationale Zahl $z$, in der $\mathfrak{p}$ aufgeht, ist durch dies $p$ teilbar; denn aus $z = qp + r$, $0 < r < p$ würde folgen, daß $z - qp = r$ in $\mathfrak{p}$ vorkommt, also $\mathfrak{p}$ die Zahl $r$ teilt. Also teilt $\mathfrak{p}$ nur eine Primzahl.

\AtKey{\Here-th-t-107}\textbf{Satz 107:} \emph{Wenn $\mathfrak{p}$ im Sinne des Satzes \Go{\Here-th-t-106}{106} zur Primzahl $p$ gehört, ist}
\[N\mathfrak{p} = p^f,\]
\emph{wo $f$ eine Zahl des Intervalles $1 \leq f \leq n$ ist.}

\textbf{Beweis:} Aus $\mathfrak{p} \mid p$ folgt $[p] = \mathfrak{p}\mathfrak{a}$, also nach Satz \Go{\Here-th-t-96}{96} oder \Go{\Here-th-t-97}{97}
\[N[p] = N\mathfrak{p} N\mathfrak{a};\]
nach Satz \Go{\Here-th-t-98}{98} oder \Go{\Here-th-t-105}{105} ist $N[p] = p^n$; $N\mathfrak{p}$ ist also ein von 1 verschiedener positiver ganzer rationaler Teiler von $p^n$.

\AtKey{\Here-th-d-34}\textbf{Definition 34:} \emph{Wenn $f$ die Zahl des Satzes \Go{\Here-th-t-107}{107} ist, heißt $\mathfrak{p}$ Primideal $f$ten Grades.}

\AtKey{\Here-th-t-108}\textbf{Satz 108:} \emph{Es gibt nur endlich viele Ideale fester Norm. D. h. die Lösungszahl von $N\mathfrak{a} = m$ ist eine von dem Körper und von $m$ abhängige ganze rationale Zahl $\geq 0$.}

\textbf{Beweis:} Ist $N\mathfrak{a} = m$ und $\beta_1, \cdots, \beta_m$ ein Repräsentantensystem der $m$ Klassen $\mathrm{mod}\;\mathfrak{a}$, so ist offenbar $\beta_1 + 1, \cdots, \beta_m + 1$ auch eines; daher ist nach Satz \Go{\Here-th-t-92}{92}
\[\begin{gathered} \beta_1 + \cdots + \beta_m \equiv (\beta_1 + 1) + \cdots + (\beta_m + 1) \pmod{\mathfrak{a}}, \\ 0 \equiv m \pmod{\mathfrak{a}}, \end{gathered}\]
so daß $\mathfrak{a}$ in $m$ aufgeht und nach Satz \Go{\Here-th-t-67}{67} bei festem $m$ nur endlich viele Werte hat.

\setcounter{footnote}{0}\PaperStart{8}{§ 7. Hilfssätze über lineare Funktionen}
\SecTitle{\Pg{34}§~7.}{Hilfssätze über lineare Funktionen.}

\AtKey{\Here-th-d-35}\textbf{Definition 35:} \emph{In diesem Paragraphen --- der nichts von algebraischen Zahlen, Körpern und Idealen enthält --- bedeute Form eine homogene lineare Funktion von $n$ Variabeln $u_l$, später $x_l$ $(1 \leq l \leq n)$ mit ganzen rationalen Koeffizienten. Es seien}
\FA{0-35}\[f_k = \sum\limits_{l=1}^{n} a_{kl} u_l \qquad (1 \leq k \leq n) \tag{35}\]
\emph{$n$ feste Formen und die Determinante}
\[D = | a_{kl} | > 0.\]
\emph{Dann heißt eine Form $\varphi$ einer Form $\psi$ kongruent nach dem Modulsystem $f_1, \cdots, f_n$, wenn bei passender Wahl ganzer rationaler $v_1, \cdots, v_n$}
\[\varphi - \psi = \sum\limits_{k=1}^{n} v_k f_k\]
\emph{ist. Bezeichnung:}
\[\varphi \equiv \psi \; (\mathrm{modd}\; f_k).\]

\AtKey{\Here-th-t-109}\textbf{Satz 109:} $\varphi \equiv \varphi$.

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-110}\textbf{Satz 110:} \emph{Aus $\varphi \equiv \psi$ folgt $\psi \equiv \varphi$.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-111}\textbf{Satz 111:} \emph{Aus $\varphi \equiv \psi$, $\psi \equiv \chi$ folgt $\varphi \equiv \chi$.}

\textbf{Beweis:} Klar.

\AtKey{\Here-th-t-112}\textbf{Satz 112:} \emph{Die Anzahl der Klassen, in die $(\mathrm{modd}\; f_k)$ alle Formen auf Grund der Sätze \Go{\Here-th-t-109}{109}--\Go{\Here-th-t-111}{111} zerfallen, ist endlich und zwar $= D$.}

\textbf{Beweis:} $m$ bedeute eine der Zahlen $1, \cdots, n$. Die Kongruenz
\FA{0-36}\[\sum\limits_{q=1}^{m} d_{mq} u_q \equiv 0 \tag{36}\]
ist für $d_{m1} = \cdots = d_{m,m-1} = 0$, $d_{mm} = D$ erfüllt. Denn, wenn $A_{kl}$ die Unterdeterminante von $a_{kl}$ in der Matrix $(a_{kl})$ ist, ist
\[\sum\limits_{k=1}^{n} A_{km} f_k = \sum\limits_{l=1}^{n} u_l \sum\limits_{k=1}^{n} A_{km} a_{kl} = D u_m.\]
Es bedeute nun $d_{mm}$ die kleinste positive ganze rationale Zahl, so daß \FR{0-36}{(36)} bei passender Wahl ganzer rationaler $d_{mq}$, $q < m$, erfüllt ist, und es werde
\FA{0-37}\[\sum\limits_{q=1}^{m} d_{mq} u_q = g_m, \qquad 1 \leq m \leq n, \tag{37}\]
gesetzt, so daß also u. a.
\FA{0-38}\[g_m \equiv 0 \tag{38}\]
ist.

\Pg{35}Ich behaupte zunächst, daß die $d_{11} d_{22} \cdots d_{nn}$ Formen
\[c_1 u_1 + \cdots + c_n u_n,\]
wo $0 \leq c_m < d_{mm}$ für $1 \leq m \leq n$ ist, alle Klassen und jede genau einmal repräsentieren, so daß die Klassenzahl endlich und $= d_{11} d_{22} \cdots d_{nn}$ ist.

1. Wären zwei dieser Formen kongruent:
\[\sum\limits_{l=1}^{n} c_l u_l \equiv \sum\limits_{l=1}^{n} c'_l u_l,\]
so folgte aus
\[\sum\limits_{l=1}^{n} (c_l - c'_l) u_l \equiv 0\]
zunächst, daß $c_n = c'_n$ ist; denn, wäre $c_n - c'_n > 0$, so wäre es $< d_{nn}$ gegen die Definition von $d_{nn}$; wäre $c_n - c'_n < 0$, so wäre durch vorherige Multiplikation mit $-1$ der Widerspruch da. Alsdann folgt aus
\[\sum\limits_{l=1}^{n-1} (c_l - c'_l) u_l \equiv 0\]
ebenso $c_{n-1} = c'_{n-1}$, usf. bis zu $c_1 = c'_1$.

2. Wenn $\psi = \sum\limits_{l=1}^{n} h_l u_l$ irgend eine Form ist, so werde $h_n$ durch $d_{nn}$ dividiert:
\[h_n = t_n d_{nn} + c_n, \qquad 0 \leq c_n < d_{nn}.\]
Dann ist
\[\psi - t_n g_n = \sum\limits_{l=1}^{n-1} h'_l u_l + c_n u_n.\]
Alsdann ebenso bei passender Wahl des ganzen rationalen $t_{n-1}$
\[\psi - t_n g_n - t_{n-1} g_{n-1} = \sum\limits_{l=1}^{n-2} h''_l u_l + c_{n-1} u_{n-1} + c_n u_n,\]
usf. bis zu
\FA{0-39}\[\begin{gathered} \psi - t_n g_n - \cdots - t_1 g_1 = c_1 u_1 + \cdots + c_n u_n, \\ 0 \leq c_m < d_{mm} \text{ für } 1 \leq m \leq n, \end{gathered} \tag{39}\]
und die linke Seite von \FR{0-39}{(39)} ist $\equiv \psi$.

Der Satz \Go{\Here-th-t-112}{112} wird also bewiesen sein, wenn noch
\[d_{11} d_{22} \cdots d_{nn} = D\]
gezeigt wird. Nun bedeutet \FR{0-38}{(38)} ein Gleichungssystem
\FA{0-40}\[g_k = \sum\limits_{l=1}^{n} v_{kl} f_l, \qquad 1 \leq k \leq n, \tag{40}\]
\Pg{36}wo die $v$ ganz rational sind; ferner ist wegen $f_k \equiv 0$ nach \FR{0-39}{(39)} mit ganzen rationalen $w$
\FA{0-41}\[f_k = \sum\limits_{l=1}^{n} w_{kl} g_l, \qquad 1 \leq k \leq n; \tag{41}\]
wird $d_{kl} = 0$ für $k < l$ gesetzt, so ist nach \FR{0-35}{(35)}, \FR{0-37}{(37)}, \FR{0-40}{(40)} und \FR{0-41}{(41)}, wenn die runden Klammern Matrizen bezeichnen, einerseits
\[(d_{kl}) = (v_{kl})(a_{kl}), \quad | d_{kl} | = | v_{kl} | | a_{kl} |,\]
andererseits
\[(a_{kl}) = (w_{kl})(d_{kl}), \quad | a_{kl} | = | w_{kl} | | d_{kl} |,\]
also
\[\begin{aligned} D = | a_{kl} | &= | w_{kl} | | v_{kl} | | a_{kl} | \neq 0, \\ 1 &= | w_{kl} | | v_{kl} |, \\ | v_{kl} | &= \pm 1, \\ d_{11} d_{22} \cdots d_{nn} &= | d_{kl} | = \pm | a_{kl} | = \pm D, \end{aligned}\]
wo das obere Zeichen gilt, da $d_{11}, \cdots, d_{nn}$ und $D$ positiv sind.

\AtKey{\Here-th-t-113}\textbf{Satz 113:} \emph{Es seien $n$ Formen}
\[y_k = \sum\limits_{l=1}^{n} b_{kl} x_l, \qquad 1 \leq k \leq n,\]
\emph{mit positiver Determinante $D$ gegeben. Dann gibt es $n$ ganze rationale, nicht sämtlich verschwindende Zahlen $x_1, \cdots, x_n$, so daß für alle $k$}
\[|y_k| \leq \sqrt[n]{D}\]
\emph{ist.}

\textbf{Beweis:} Ich wende den Satz \Go{\Here-th-t-112}{112} auf die $n$ Formen
\[f_k = \sum\limits_{l=1}^{n} b_{lk} u_l\]
an, deren Determinante auch $D$ ist. Dann ist $D$ die Klassenzahl $\mathrm{modd}\; f_k$. Wird nun $r$ gleich der größten ganzen rationalen Zahl $\leq \sqrt[n]{D}$ gesetzt, so daß
\[r^n \leq D < (r + 1)^n\]
ist, so müssen unter den $(r + 1)^n$ Formen
\[\sum\limits_{k=1}^{n} c_k u_k, \qquad 0 \leq c_k \leq r \text{ für } 1 \leq k \leq n,\]
zwei kongruente vorhanden sein. Ihre Differenz
\[\sum\limits_{k=1}^{n} y_k u_k\]
ist eine Form, deren Koeffizienten $y_k$ der Ungleichung $| y_k | \leq r \leq \sqrt[n]{D}$ \Pg{37}genügen, ohne sämtlich zu verschwinden. Die Differenz ist aber $\equiv 0$ (modd $f_k$); also ist bei passender Wahl ganzer rationaler $x_l$
\[\sum\limits_{k=1}^{n} y_k u_k = \sum\limits_{l=1}^{n} x_l f_l = \sum\limits_{l=1}^{n} x_l \sum\limits_{k=1}^{n} b_{kl} u_k,\]
d. h.
\[y_k = \sum\limits_{l=1}^{n} b_{kl} x_l,\]
und die $x_l$ verschwinden nicht alle, da es sonst alle $y_k$ täten.

\AtKey{\Here-th-t-114}\textbf{Satz 114:} \emph{Sind die $b_{kl}$ $(1 \leq k \leq n,\ 1 \leq l \leq n)$ beliebige reelle Zahlen mit der Determinante $D > 0$, so gibt es ganze rationale, nicht sämtlich verschwindende $x_l$, so daß die Zahlen}
\FA{0-42}\[y_k = \sum\limits_{l=1}^{n} b_{kl} x_l, \qquad 1 \leq k \leq n, \tag{42}\]
\emph{den Ungleichungen}
\[|y_k| \leq \sqrt[n]{D}\]
\emph{genügen.}

\textbf{Beweis:} 1. Die $b$ seien rational, $M$ der Hauptnenner der von 0 verschiedenen $b$. Dann liefert Satz \Go{\Here-th-t-113}{113}, auf die Formen
\[z_k = \sum\limits_{l=1}^{n} M b_{kl} x_l = M y_k,\]
deren Determinante $M^n D$ ist, angewendet, die Existenz eines vom Nullpunkt verschiedenen Gitterpunktes $(x_k)$ des $n$ dimensionalen Raumes (d. h. eines Systems ganzer rationaler Zahlen $x_1, \cdots, x_n$, die nicht alle verschwinden), so daß bei $1 \leq k \leq n$
\[|z_k| \leq \sqrt[n]{M^n D},\]
also
\[|y_k| \leq \sqrt[n]{D}\]
ist.

2. Die $b$ seien bloß reell vorausgesetzt. Dann werde jedes $b_{kl}$ als $\lim\limits_{h=\infty} b^{(h)}_{kl}$ einer Folge rationaler Zahlen $b^{(h)}_{kl}$ $(h = 1, 2, \cdots)$ dargestellt. Da, die Determinante
\[|b^{(h)}_{kl}| = D^{(h)}\]
gesetzt,
\FA{0-43}\[\lim\limits_{h=\infty} D^{(h)} = D \tag{43}\]
ist, ist von einer gewissen Stelle an
\FA{0-44}\[D^{(h)} > \frac{D}{2}, \tag{44}\]
\Pg{38}und die Folgen $b^{(h)}_{kl}$ dürfen so gewählt vorausgesetzt werden, daß \FR{0-44}{(44)} schon für alle $h \geq 1$ gilt. Wird
\FA{0-45}\[y^{(h)}_k = \sum\limits_{l=1}^{n} b^{(h)}_{kl} x^{(h)}_l \tag{45}\]
gesetzt, so gibt es nach 1. für jedes $h$ ein System ganzer rationaler, nicht sämtlich verschwindender $x^{(h)}_l$, so daß
\FA{0-46}\[|y^{(h)}_k| \leq \sqrt[n]{D^{(h)}} \tag{46}\]
ist. Wegen \FR{0-43}{(43)} sind alle $|y^{(h)}_k|$ gleichmäßig \Example{8}beschränkt; wegen $\lim\limits_{h=\infty} b^{(h)}_{kl} = b_{kl}$ sind alle Zahlen $|b^{(h)}_{kl}|$ gleichmäßig beschränkt. Es sei $A$ so gewählt, daß
\[|y^{(h)}_k| < A,\ |b^{(h)}_{kl}| < A\]
für alle $h$, $k$, $l$ gilt. Die Auflösung der Gleichungen \FR{0-45}{(45)} nach den $x^{(h)}_l$ liefert jedes $x^{(h)}_l$ als Quotienten zweier Determinanten $n$ter Ordnung, wo im Zähler jedes Element absolut $< A$, und wo der Nenner $D^{(h)} > \frac{D}{2}$ ist. Daher ist
\FA{0-47}\[|x^{(h)}_l| < \frac{n!\, A^n}{\frac{D}{2}}. \tag{47}\]
Die unendlich vielen Systeme $x^{(h)}_l$ $(h = 1, 2, \cdots)$ repräsentieren nach \FR{0-47}{(47)} nur endlich viele verschiedene; daher gibt es nach \FR{0-46}{(46)} ein System ganzer rationaler, nicht sämtlich verschwindender $x_l$, so daß für unendlich viele $h = h_1, h_2, \cdots, h_v, \cdots$ die durch
\FA{0-48}\[y^{(h_v)}_k = \sum\limits_{l=1}^{n} b^{(h_v)}_{kl} x_l \tag{48}\]
bestimmten $y^{(h_v)}_k$ den Ungleichungen
\[|y^{(h_v)}_k| \leq \sqrt[n]{D^{(h_v)}}\]
genügen. Beim Grenzübergang zu $v = \infty$ strebt die rechte Seite von \FR{0-48}{(48)} zu $\sum\limits_{l=1}^{n} b_{kl} x_l$; wird diese Zahl mit $y_k$ bezeichnet, so ist also
\[|y_k| = |\lim\limits_{v=\infty} y^{(h_v)}_k| \leq \lim\limits_{v=\infty} \sqrt[n]{D^{(h_v)}} = \sqrt[n]{D}.\]

\AtKey{\Here-th-t-115}\textbf{Satz 115:} \emph{Unter den Voraussetzungen des Satzes \Go{\Here-th-t-114}{114} gibt es, wenn $D_1, \cdots, D_n$ beliebige positive Zahlen mit dem Produkt $D$ sind, ganze rationale, nicht sämtlich verschwindende $x_l$, so daß die durch \FR{0-42}{(42)} definierten $y_k$ den Ungleichungen}
\FA{0-49}\[|y_k| \leq D_k \qquad (1 \leq k \leq n) \tag{49}\]
\emph{genügen.}

\Pg{39}\textbf{Beweis:} Wird
\[z_k = \sum\limits_{l=1}^{n} \frac{b_{kl}}{D_k} x_l = \frac{y_k}{D_k}\]
gesetzt, so gilt, weil die Determinante
\[\left|\frac{b_{kl}}{D_k}\right| = \frac{1}{D_1 \cdots D_n} |b_{kl}| = \frac{D}{D} = 1\]
ist, nach Satz \Go{\Here-th-t-114}{114} in einem passend wählbaren vom Nullpunkt verschiedenen Gitterpunkt des $x$-Raumes für $1 \leq k \leq n$
\[|z_k| \leq 1,\]
d. h. \FR{0-49}{(49)}.

\AtKey{\Here-th-t-116}\textbf{Satz 116:} \emph{Es seien $n$ homogene lineare Funktionen $z_1, \cdots, z_n$ von $x_1, \cdots, x_n$ mit komplexen Koeffizienten}
\[z_k = \sum\limits_{l=1}^{n} \gamma_{kl} x_l\]
\emph{gegeben; die Determinante $|\gamma_{kl}| = \Gamma$ sei von 0 verschieden. Es trete mit jeder nicht reellen Funktion $z_k$ auch die mit konjugiert komplexen Koeffizienten auf. Es seien $D_1, \cdots, D_n$ positive Zahlen, deren Produkt $= |\Gamma|$ ist; jedem Paar konjugiert komplexer $z_k$ möge dabei dasselbe $D_k$ entsprechen. Dann gibt es ein System ganzer rationaler, nicht sämtlich verschwindender $x_l$, so daß}
\FA{0-50}\[|z_k| \leq D_k \qquad (1 \leq k \leq n) \tag{50}\]
\emph{ist.}

\textbf{Beweis:} Die Numerierung darf so gewählt werden, daß erst die $r_1$ reellen $z$ und dann je hintereinander die $r_2$ Paare nicht reeller kommen $(r_1 \geq 0,\ r_2 \geq 0,\ r_1 + 2r_2 = n)$:
\[z_1, \cdots, z_{r_1}, Z_{r_1+1} + Z_{r_1+2}i, Z_{r_1+1} - Z_{r_1+2}i, \cdots, Z_{n-1} + Z_n i, Z_{n-1} - Z_n i,\]
wo $z_1, \cdots, z_{r_1}, Z_{r_1+1}, \cdots, Z_n$ homogene lineare Funktionen mit reellen Koeffizienten sind. Ich behaupte, daß die Determinante der $n$ reellen Funktionen $z_1, \cdots, z_{r_1}, \sqrt{2}\, Z_{r_1+1}, \cdots, \sqrt{2}\, Z_n$ nicht verschwindet, nämlich $= \pm |\Gamma|$ ist. Denn die zugehörige Matrix entsteht aus der Matrix $(\gamma_{kl})$, indem bei $r_2$ Zeilenpaaren $c_{kl} + d_{kl}i$, $c_{kl} - d_{kl}i$ durch $\sqrt{2}\, c_{kl}$, $\sqrt{2}\, d_{kl}$ ersetzt ist; kurz, wenn die Zeilen gemeint sind, $U$, $V$ durch $\frac{U+V}{\sqrt{2}}$, $\frac{U-V}{\sqrt{2}\, i}$. Nun bleibt sukzessive die Determinante $|\gamma_{kl}|$ ungeändert, wenn statt $U$, $V$ geschrieben wird: $U+V$, $V$; $U+V$, $V - \frac{U+V}{2}$; $U+V$, $-\frac{U-V}{2}$; sie \Pg{40}erhält also den Faktor $i$, wenn geschrieben wird: $\frac{U+V}{\sqrt{2}}$, $\frac{U-V}{\sqrt{2}\, i}$. Dies wird $r_2$ mal gemacht. Also ist die (reelle) Determinante von $z_1, \cdots, \sqrt{2}\, Z_n$
\[i^{r_2}\, \Gamma = \pm |\Gamma|.\]

Wird noch im Falle des Minuszeichens eine dieser reellen linearen Funktionen $y_k$ durch $-y_k$ ersetzt, so ergibt die Anwendung des Satzes \Go{\Here-th-t-115}{115} die Existenz eines vom Nullpunkt verschiedenen Gitterpunktes des $x$-Raumes, für den
\[\begin{gathered} |z_1| \leq D_1, \cdots, |z_{r_1}| \leq D_{r_1}, |Z_{r_1+1}| \leq \frac{D_{r_1+1}}{\sqrt{2}}, |Z_{r_1+2}| \leq \frac{D_{r_1+2}}{\sqrt{2}}, \cdots, \\ |Z_{n-1}| \leq \frac{D_{n-1}}{\sqrt{2}}, |Z_n| \leq \frac{D_n}{\sqrt{2}} \end{gathered}\]
ist, also
\[\begin{gathered} |z_{r_1+1}| = |z_{r_1+2}| = \sqrt{Z^2_{r_1+1} + Z^2_{r_1+2}} \leq \sqrt{\frac{D^2_{r_1+1}}{2} + \frac{D^2_{r_1+2}}{2}} = D_{r_1+1} = D_{r_1+2}, \\ |z_{n-1}| = |z_n| \leq D_{n-1} = D_n. \end{gathered}\]

\AtKey{\Here-th-t-117}\textbf{Satz 117:} \emph{Wenn die $z_k$ den Voraussetzungen des Satzes \Go{\Here-th-t-116}{116} genügen, gibt es ein System ganzer rationaler, nicht sämtlich verschwindender $x_l$, so daß}
\FA{0-51}\[|z_1 z_2 \cdots z_n| \leq |\Gamma| \tag{51}\]
\emph{ist.}

\textbf{Beweis:} Man wähle irgendwelche positive $D_k$ mit dem Produkte $|\Gamma|$, wobei nur konjugiert komplexen $z_k$ dasselbe $D_k$ entsprechen soll, und multipliziere die Relationen \FR{0-50}{(50)}.

\setcounter{footnote}{0}\PaperStart{9}{§ 8. Von der Einteilung der Ideale in Klassen}
\SecTitle{§~8.}{Von der \Example{13}Einteilung der Ideale in Klassen.}

\AtKey{\Here-th-t-118}\textbf{Satz 118:} \emph{In jedem Ideal gibt es eine Zahl $\alpha \neq 0$, für welche}
\[|N\alpha| \leq N\mathfrak{a} \sqrt{|\Delta|}\]
\emph{ist, wo $\Delta$ die Grundzahl des Körpers ist.}

\emph{Mit anderen Worten: Durch jedes Ideal $\mathfrak{a}$ ist ein gewisses Hauptideal $[\alpha] = \mathfrak{a}\mathfrak{b}$ teilbar, für das}
\[N\mathfrak{b} \leq \sqrt{|\Delta|}\]
\emph{ist.}

\textbf{Beweis:} Es sei $\alpha_1, \cdots, \alpha_n$ eine Basis des Ideals $\mathfrak{a}$, $\vartheta$ eine den Körper erzeugende Zahl, $\vartheta_1, \vartheta_2, \cdots, \vartheta_n$ die konjugierten, $\alpha^{(k)}_1, \cdots, \alpha^{(k)}_n$ die den Zahlen $\alpha_1, \cdots, \alpha_n$ in $P(\vartheta_k)$ entsprechenden Zahlen im Sinne des Satzes \Go{\Here-th-t-33}{33}. Es werde für $1 \leq k \leq n$ die homogene lineare Funktion
\[\alpha^{(k)}_1 x_1 + \cdots + \alpha^{(k)}_n x_n = z_k\]
\Pg{41}gesetzt. Die Determinante
\[|\alpha_l^{(k)}| = \Gamma\]
ist von Null verschieden wegen
\[\Gamma^2 = \Delta(\alpha_1, \cdots, \alpha_n).\]
Ferner tritt mit jedem nicht reellen $z_k$ die „konjugiert komplexe“\footnote{Ich setze diese Wendung von jetzt ab in Anführungszeichen, da in unserer Körpertheorie das Wort konjugiert auch eine andere, gleichzeitig verwandte Bedeutung hat.} Funktion auf; denn für reelles $\vartheta_k$ ist $z_k$ reell, und für nicht reelles $\vartheta_k$ ist, da die „konjugiert komplexe“ Zahl zu $\vartheta_k$ konjugiert (d. h. Wurzel derselben irreduziblen Gleichung), also ein $\vartheta_{k'}$ ist, $z_k$ zu $z_{k'}$ „konjugiert komplex“. Eo ipso ist alsdann $z_k$ nicht reell, da sonst $z_k$ und $z_{k'}$ gleich wären, also die Determinante $\Gamma = 0$ wäre.

Nach Satz \Go{\Here-th-t-117}{117} ist also die Ungleichung \FR{0-51}{(51)} durch einen vom Nullpunkt verschiedenen Gitterpunkt $(x_l)$ erfüllbar. Nach Satz \Go{\Here-th-t-103}{103} ist dort
\[\begin{gathered} |z_1 \cdots z_n| \leq |\Gamma| = \sqrt{|\Delta(\alpha_1, \cdots, \alpha_n)|} = N\mathfrak{a}\sqrt{|\Delta|}, \\ |N(\alpha_1 x_1 + \cdots + \alpha_n x_n)| \leq N\mathfrak{a}\sqrt{|\Delta|}, \end{gathered}\]
also, wenn die von 0 verschiedene Zahl des Ideals
\[\alpha_1 x_1 + \cdots + \alpha_n x_n = \alpha\]
gesetzt wird,
\[|N\alpha| \leq N\mathfrak{a}\sqrt{|\Delta|}.\]

\AtKey{\Here-th-d-36}\textbf{Definition 36:} \emph{Ein Ideal $\mathfrak{a}$ heißt einem Ideal $\mathfrak{b}$ äquivalent, wenn es zwei Hauptideale $[\alpha]$, $[\beta]$ gibt, so daß}
\[[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}\]
\emph{ist. Bezeichnung:}
\[\mathfrak{a} \sim \mathfrak{b}.\]

\AtKey{\Here-th-t-119}\textbf{Satz 119:} $\mathfrak{a} \sim \mathfrak{a}$.

\textbf{Beweis:} $[1]\mathfrak{a} = [1]\mathfrak{a}$.

\AtKey{\Here-th-t-120}\textbf{Satz 120:} \emph{Aus $\mathfrak{a} \sim \mathfrak{b}$ folgt $\mathfrak{b} \sim \mathfrak{a}$.}

\textbf{Beweis:} $[\beta]\mathfrak{b} = [\alpha]\mathfrak{a}$.

\AtKey{\Here-th-t-121}\textbf{Satz 121:} \emph{Aus $\mathfrak{a} \sim \mathfrak{b}$, $\mathfrak{b} \sim \mathfrak{c}$ folgt $\mathfrak{a} \sim \mathfrak{c}$.}

\textbf{Beweis:} $[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}$, $[\gamma]\mathfrak{b} = [\delta]\mathfrak{c}$, $[\alpha\gamma]\mathfrak{a} = [\beta\gamma]\mathfrak{b} = [\beta\delta]\mathfrak{c}$.

\AtKey{\Here-th-t-122}\textbf{Satz 122:} \emph{Alle Hauptideale sind äquivalent, und jedes einem Hauptideal äquivalente Ideal ist Hauptideal.}

\textbf{Beweis:} 1. Sind $[\alpha]$, $[\beta]$ irgend zwei Hauptideale, so ist $[\beta][\alpha] = [\alpha][\beta]$, also $[\alpha] \sim [\beta]$.

2. Ist $[\alpha] \sim \mathfrak{a}$, so ist $[\gamma][\alpha] = [\delta]\mathfrak{a}$ bei passender Wahl von $\gamma$ und $\delta$, also $[\alpha\gamma] = [\delta]\mathfrak{a}$, $[\delta] \mid [\alpha\gamma]$, $\delta \mid \alpha\gamma$, $\alpha\gamma = \beta\delta$ ($\beta$ ganz und $\neq 0$), $[\beta][\delta] = [\delta]\mathfrak{a}$, $\mathfrak{a} = [\beta]$.

\AtKey{\Here-th-t-123}\Pg{42}\textbf{Satz 123:} \emph{Aus $\mathfrak{a} \sim \mathfrak{b}$, $\mathfrak{c} \sim \mathfrak{d}$ folgt $\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{d}$.}

\textbf{Beweis:} $[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}$, $[\gamma]\mathfrak{c} = [\delta]\mathfrak{d}$, $[\alpha\gamma]\mathfrak{a}\mathfrak{c} = [\beta\delta]\mathfrak{b}\mathfrak{d}$.

\AtKey{\Here-th-t-124}\textbf{Satz 124:} \emph{Aus $\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{c}$ folgt $\mathfrak{a} \sim \mathfrak{b}$.}

\textbf{Beweis:} $[\alpha]\mathfrak{a}\mathfrak{c} = [\beta]\mathfrak{b}\mathfrak{c}$, $[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}$.

\AtKey{\Here-th-t-125}\textbf{Satz 125:} \emph{Die Anzahl der „\Example{27}Idealklassen des Körpers“, d. h. der Klassen, in die alle Ideale des Körpers auf Grund der Sätze \Go{\Here-th-t-119}{119} bis \Go{\Here-th-t-121}{121} zerfallen, ist endlich.}

\textbf{Beweis:} Es genügt zu zeigen, daß es in jeder Klasse ein Ideal mit
\FA{0-52}\[N\mathfrak{b} \leq \sqrt{|\Delta|} \tag{52}\]
gibt; denn diese Ungleichung wird nach Satz \Go{\Here-th-t-108}{108} nur durch endlich viele Ideale erfüllt. Es sei eine Idealklasse gegeben, $\mathfrak{c}$ ein beliebiges Ideal derselben, $\mathfrak{a}$ nach Satz \Go{\Here-th-t-68}{68} so gewählt, daß $\mathfrak{c}\mathfrak{a} \sim \mathfrak{o}$ ist, und Satz \Go{\Here-th-t-118}{118} auf $\mathfrak{a}$ angewendet. Dann habe ich ein Ideal $\mathfrak{b}$, so daß $\mathfrak{a}\mathfrak{b} \sim \mathfrak{o}$ ist, und \FR{0-52}{(52)} gilt; wegen $\mathfrak{c}\mathfrak{a} \sim \mathfrak{b}\mathfrak{a}$ ist $\mathfrak{b}$ nach Satz \Go{\Here-th-t-124}{124} der gegebenen Klasse angehörig.

\AtKey{\Here-th-d-37}\textbf{Definition 37:} \emph{Ist $\mathfrak{K}$ eine Idealklasse, so heißt die nach Satz \Go{\Here-th-t-68}{68}, \Go{\Here-th-t-123}{123} und \Go{\Here-th-t-124}{124} eindeutig bestimmte Klasse $\mathfrak{K}^{-1}$, so daß jedes Ideal von $\mathfrak{K}$ mal jedem Ideal von $\mathfrak{K}^{-1}$ ein Hauptideal ist, die zu $\mathfrak{K}$ inverse Klasse.}

\AtKey{\Here-th-t-126}\textbf{Satz 126:} $(\mathfrak{K}^{-1})^{-1} = \mathfrak{K}$.

\textbf{Beweis:} Klar.

\AtKey{\Here-th-d-38}\textbf{Definition 38:} \emph{Es sei $M$ ein System von $n$ linear unabhängigen Zahlen des Körpers $\alpha_1, \cdots, \alpha_n$. Dann nenne ich die wegen}
\FA{0-53}\[|S(\alpha_k \alpha_l)| = \Delta(\alpha_1, \cdots, \alpha_n) \neq 0 \tag{53}\]
\emph{(siehe \FR{0-19}{(19)}) eindeutig vorhandene, dem Körper angehörige Lösung $\Alpha_1, \cdots, \Alpha_n$ der linearen Gleichungen}
\FA{0-54}\[\alpha_k = \sum\limits_{m=1}^{n} S(\alpha_k \alpha_m) \Alpha_m, \qquad 1 \leq k \leq n, \tag{54}\]
\emph{das komplementäre System $M'$ zum gegebenen System $M$.}

\AtKey{\Here-th-t-127}\textbf{Satz 127:} \emph{$\Alpha_1, \cdots, \Alpha_n$ sind linear unabhängig.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-40}{40} ist
\[\Delta(\alpha_1, \cdots, \alpha_n) = |S(\alpha_k \alpha_l)|^2 \Delta(\Alpha_1, \cdots, \Alpha_n),\]
woraus nach \FR{0-53}{(53)}
\FA{0-55}\[1 = \Delta(\alpha_1, \cdots, \alpha_n) \Delta(\Alpha_1, \cdots, \Alpha_n), \tag{55}\]
\[\Delta(\Alpha_1, \cdots, \Alpha_n) \neq 0\]
folgt.

\AtKey{\Here-th-t-128}\textbf{Satz 128:} \emph{Wenn $\vartheta_1, \cdots, \vartheta_n$ die zu $\vartheta$ konjugierten Zahlen sind, und der obere Index dem Körper $P(\vartheta_l)$ bzw. $P(\vartheta_k)$ entspricht, ist (wenn $k$ die Zeile, $l$ die Spalte der Matrizen und $E = (e_{kl})$ die Einheitsmatrix bezeichnet)}
\[(\alpha_k^{(l)}) (\Alpha_l^{(k)}) = E,\]
\Pg{43}\emph{also, wenn $\vartheta = \vartheta_v$ ist, $M'$ die $v$te Zeile der zur Matrix $(\alpha_k^{(l)})$ mit der $v$ten Spalte $M$ inversen Matrix.}

\textbf{Beweis:} Nach \FR{0-54}{(54)} ist
\[\begin{gathered} \alpha_k^{(l)} = \sum\limits_{m} S(\alpha_k \alpha_m) \Alpha_m^{(l)}, \\ (\alpha_k^{(l)}) = (S(\alpha_k \alpha_l)) (\Alpha_k^{(l)}) = \left(\sum\limits_{m} \alpha_k^{(m)} \alpha_l^{(m)}\right) (\Alpha_k^{(l)}) = (\alpha_k^{(l)}) (\alpha_l^{(k)}) (\Alpha_k^{(l)}), \\ E = (\alpha_l^{(k)}) (\Alpha_k^{(l)}), \end{gathered}\]
\FA{0-56}\[E = (\Alpha_k^{(l)}) (\alpha_l^{(k)}), \tag{56}\]
also durch Vertauschung von Zeilen und Spalten
\[(\alpha_k^{(l)}) (\Alpha_l^{(k)}) = E.\]

\AtKey{\Here-th-t-129}\textbf{Satz 129:} \emph{Zum System $M'$ ist $M$ komplementär:}
\[(M')' = M.\]

\textbf{Beweis:} Nach \FR{0-56}{(56)} ist $M$ die $v$te Zeile der zu $(\Alpha_k^{(l)})$ inversen Matrix.

\AtKey{\Here-th-t-130}\textbf{Satz 130:} \emph{Ist $\eta$ eine Zahl $\neq 0$ des Körpers, so ist zu $\eta\alpha_1, \cdots, \eta\alpha_n$ das System $\frac{1}{\eta} \Alpha_1, \cdots, \frac{1}{\eta} \Alpha_n$ komplementär.}

\textbf{Beweis:}
\[(\eta^{(l)} \alpha_k^{(l)}) \left(\frac{1}{\eta^{(k)}} \Alpha_l^{(k)}\right) = \left(\sum\limits_{m} \eta^{(m)} \alpha_k^{(m)} \frac{1}{\eta^{(m)}} \Alpha_l^{(m)}\right) = \left(\sum\limits_{m} \alpha_k^{(m)} \Alpha_l^{(m)}\right) = (e_{kl})\]
und Satz \Go{\Here-th-t-128}{128}.

\AtKey{\Here-th-t-131}\textbf{Satz 131:} \emph{Es sei $\mathfrak{K}$ eine Idealklasse, $\mathfrak{a}$ ein Ideal dieser Klasse, $\alpha_1, \cdots, \alpha_n$ eine Basis $M$ von $\mathfrak{a}$. Es sei $\Alpha_1, \cdots, \Alpha_n$ das zu $M$ komplementäre System $M'$. Es sei $\gamma$ irgend eine (nach Satz \Go{\Here-th-t-20}{20} vorhandene) von 0 verschiedene Zahl des Körpers, so daß $\gamma\Alpha_1, \cdots, \gamma\Alpha_n$ ganz sind.}

\emph{Behauptet wird:} 1. \emph{$\gamma\Alpha_1, \cdots, \gamma\Alpha_n$ ist eine Basis eines Ideals $\mathfrak{b}$.}

2. \emph{Die Idealklasse $\mathfrak{K}'$, der $\mathfrak{b}$ angehört, ist unabhängig:}

a) \emph{von der Wahl von $\gamma$,}

b) \emph{von der Wahl der Basis $M$ des Ideals $\mathfrak{a}$,}

c) \emph{von der Wahl des Repräsentanten $\mathfrak{a}$ der Idealklasse $\mathfrak{K}$;}
\emph{so daß also $\mathfrak{K}'$ nur von $\mathfrak{K}$ abhängt.}

3. \emph{$(\mathfrak{K}')' = \mathfrak{K}$, so daß die Beziehung der Klasse $\mathfrak{K}'$ zur Klasse $\mathfrak{K}$ eine gegenseitige ist, und $\mathfrak{K}'$ mit $\mathfrak{K}$ sämtliche Idealklassen durchläuft.}

\textbf{Beweis:} 1. Nach Satz \Go{\Here-th-t-100}{100} genügt es zu zeigen, daß die Zahlen
\FA{0-57}\[h_1 \gamma \Alpha_1 + \cdots + h_n \gamma \Alpha_n, \tag{57}\]
wo die $h$ ganz rational sind, sich durch Addition und Subtraktion reproduzieren (dies ist trivial), und daß das Produkt jeder Zahl von \Pg{44}\FR{0-57}{(57)} mit jeder ganzen Zahl $\eta$ des Körpers wieder zur Menge \FR{0-57}{(57)} gehört. Denn dann ist ja der Wertevorrat \FR{0-57}{(57)} identisch mit dem Ideal $[\gamma\Alpha_1, \cdots, \gamma\Alpha_n] = \mathfrak{b}$.

Es braucht also nur gezeigt zu werden, daß das Produkt jedes
\FA{0-58}\[h_1 \Alpha_1 + \cdots + h_n \Alpha_n \tag{58}\]
mit $\eta$ für $\eta \neq 0$ wieder von der Form \FR{0-58}{(58)} ist, d. h. daß $\eta\Alpha_l$ für $1 \leq l \leq n$ von dieser Form ist.

Da $\mathfrak{a}$ ein Ideal ist, bestehen $n$ Gleichungen $(1 \leq k \leq n)$
\[\eta\alpha_k = \sum\limits_{m} x_{km} \alpha_m\]
mit ganzen rationalen $x_{km}$, und die Determinante $|x_{kl}|$ verschwindet nicht, da sonst $\eta\alpha_1, \cdots, \eta\alpha_n$, also $\alpha_1, \cdots, \alpha_n$ linear abhängig wären. Daraus folgt
\[\begin{gathered} \eta^{(l)} \alpha_k^{(l)} = \sum\limits_{m} x_{km} \alpha_m^{(l)}, \\ (\eta^{(l)} \alpha_k^{(l)}) = \left(\sum\limits_{m} x_{km} \alpha_m^{(l)}\right), \\ \left(\sum\limits_{m} \alpha_k^{(m)} e_{ml} \eta^{(l)}\right) = (x_{kl}) (\alpha_k^{(l)}), \\ (\alpha_k^{(l)}) (e_{kl} \eta^{(l)}) = (x_{kl}) (\alpha_k^{(l)}), \end{gathered}\]
also nach Satz \Go{\Here-th-t-128}{128}
\[\begin{gathered} (e_{kl} \eta^{(l)})^{-1} (\Alpha_l^{(k)}) = (\Alpha_l^{(k)}) (x_{kl})^{-1}, \\ (\Alpha_l^{(k)}) (x_{kl}) = (e_{kl} \eta^{(l)}) (\Alpha_l^{(k)}) = \left(\sum\limits_{m} e_{km} \eta^{(m)} \Alpha_l^{(m)}\right) = (\eta^{(k)} \Alpha_l^{(k)}), \\ \eta^{(k)} \Alpha_l^{(k)} = \sum\limits_{m} \Alpha_m^{(k)} x_{ml}, \\ \eta\Alpha_l = \sum\limits_{m} \Alpha_m x_{ml}, \end{gathered}\]
d. h. von der Form \FR{0-58}{(58)}.

2. a) Ist $[\gamma_1\Alpha_1, \cdots, \gamma_1\Alpha_n] = \mathfrak{b}_1$, $[\gamma_2\Alpha_1, \cdots, \gamma_2\Alpha_n] = \mathfrak{b}_2$, so werde eine positive ganze rationale Zahl $z$ so gewählt, daß $z\gamma_1$ und $z\gamma_2$ ganz sind. Dann ist
\[\begin{gathered} [z\gamma_2]\mathfrak{b}_1 = [z\gamma_1\gamma_2\Alpha_1, \cdots, z\gamma_1\gamma_2\Alpha_n] = [z\gamma_1]\mathfrak{b}_2, \\ \mathfrak{b}_1 \sim \mathfrak{b}_2. \end{gathered}\]
Die Klasse $\mathfrak{K}'$ ist also von $\gamma$ unabhängig.

b) Ist $\lambda_1, \cdots, \lambda_n$ eine andere Basis des Ideals $\mathfrak{a}$ und $\Lambda_1, \cdots, \Lambda_n$ das komplementäre System, so folgt aus
\[\lambda_k = \sum\limits_{m} y_{km} \alpha_m,\]
\Pg{45}wo die $y$ ganz rational sind,
\[\begin{gathered}(\lambda_k^{(l)}) = \left(\sum\limits_m y_{km}\alpha_m^{(l)}\right) = (y_{kl})\,(\alpha_k^{(l)}),\\ (\Lambda_l^{(k)}) = (A_l^{(k)})\,(y_{kl})^{-1},\\ (A_l^{(k)}) = (\Lambda_l^{(k)})\,(y_{kl}) = \left(\sum\limits_m \Lambda_m^{(k)} y_{ml}\right),\\ A_l = \sum\limits_m y_{ml}\Lambda_m.\end{gathered}\]
Jede Zahl der Form
\[h_1A_1 + \cdots + h_nA_n\]
(wo die $h$ ganz rational sind) ist also von der Gestalt
\[j_1\Lambda_1 + \cdots + j_n\Lambda_n\]
(wo die $j$ ganz rational sind) und --- aus Symmetriegründen --- umgekehrt. Wird also eine Zahl $\gamma_0 \neq 0$ im Körper so gewählt, daß die $\gamma_0A_l$ und $\gamma_0\Lambda_l$ ganz sind, so ist $[\gamma_0\Lambda_1, \cdots, \gamma_0\Lambda_n] = [\gamma_0A_1, \cdots, \gamma_0A_n] \sim \mathfrak{b}$. Die Klasse $\mathfrak{K}'$ ist also von der Basis $M$ unabhängig.

c) Ist $\mathfrak{a} \sim \mathfrak{j}$, also für gewisse zwei Hauptideale
\[[\alpha]\mathfrak{a} = [\iota]\mathfrak{j},\]
so folgt aus
\[[\alpha\alpha_1, \cdots, \alpha\alpha_n] = [\iota]\mathfrak{j},\]
daß die $\frac{\alpha\alpha_l}{\iota}$ ganz sind und
\[\mathfrak{j} = \left[\frac{\alpha}{\iota}\alpha_1, \cdots, \frac{\alpha}{\iota}\alpha_n\right]\]
ist. Wird $\frac{\alpha}{\iota} = \eta$ gesetzt, so bilden $\eta\alpha_1, \cdots, \eta\alpha_n$ eine Basis von $\mathfrak{j}$; es ist nach Satz \Go{\Here-th-t-130}{130} zu $\eta\alpha_1, \cdots, \eta\alpha_n$ komplementär das System $\frac{1}{\eta}A_1, \cdots, \frac{1}{\eta}A_n$, und es ist $\left[\gamma\eta \cdot \frac{1}{\eta}A_1, \cdots, \gamma\eta \cdot \frac{1}{\eta}A_n\right] = [\gamma A_1, \cdots, \gamma A_n] = \mathfrak{b}$. Die Klasse $\mathfrak{K}'$ ist also von $\mathfrak{a}$ unabhängig und hängt nur von $\mathfrak{K}$ ab.

3. In $\mathfrak{K}'$ wähle ich das Ideal $\mathfrak{b} = [\gamma A_1, \cdots, \gamma A_n]$. Zu seiner Basis ist nach Satz \Go{\Here-th-t-129}{129} und \Go{\Here-th-t-130}{130} das System $\frac{1}{\gamma}\alpha_1, \cdots, \frac{1}{\gamma}\alpha_n$ komplementär, und es ist $\left[\gamma \cdot \frac{1}{\gamma}\alpha_1, \cdots, \gamma \cdot \frac{1}{\gamma}\alpha_n\right] = [\alpha_1, \cdots, \alpha_n] = \mathfrak{a}$. Daher ist $(\mathfrak{K}')' = \mathfrak{K}$.

\setcounter{footnote}{0}\PaperStart{10}{§ 9. Von den Einheiten}
\SecTitle{\Pg{46}§~9.}{Von den Einheiten.}

\textbf{Bezeichnungen:} Für unseren Körper $P(\vartheta)$ vom $n$ten Grade seien $r_1$ der Zahlen $\vartheta_1, \cdots, \vartheta_n$ reell, $2r_2$ derselben nicht reell ($r_1 \geq 0$, $r_2 \geq 0$, $r_1 + 2r_2 = n$). Die Numerierung sei so gewählt, daß $\vartheta_1, \cdots, \vartheta_{r_1}$ reell sind, dann von jedem Paar „konjugiert komplexer“ $\vartheta_k$ eines folgt und dann das jeweils zweite in beliebiger Reihenfolge. Wie all das im Falle $r_1 = 0$ oder $r_2 = 0$ gemeint ist, ergibt sich von selbst. $\vartheta$ selbst ist also ein $\vartheta_v (1 \leq v \leq n)$. Es werde
\[r_1 + r_2 - 1 = r\]
gesetzt, so daß also $r = 0$ im Falle $n = 1$ und im Falle $n = 2$, $r_1 = 0$, $r_2 = 1$, sonst $r > 0$ ist. Ich setze $d_k = 1$ für $1 \leq k \leq r_1$, $d_k = 2$ für $r_1 + 1 \leq k \leq r_1 + r_2$, so daß $\sum\limits_{k=1}^{r+1} d_k = r_1 + 2r_2 = n$ ist. Es sei $\omega_1, \cdots, \omega_n$ eine Basis des Körpers; es seien $\omega_1^{(k)}, \cdots, \omega_n^{(k)}$ die in $P(\vartheta_k)$ entsprechenden Zahlen. Dann entspricht der beliebigen ganzen Zahl $\xi$ des Körpers
\[\xi = \omega_1x_1 + \cdots + \omega_nx_n\]
(wo die $x$ ganz rational sind) in $P(\vartheta_k)$ die Zahl
\[\xi^{(k)} = \omega_1^{(k)}x_1 + \cdots + \omega_n^{(k)}x_n,\]
so daß
\FA{0-59}\[\begin{gathered}N\xi = \prod\limits_{k=1}^{n} \xi^{(k)},\\ |N\xi| = \prod\limits_{k=1}^{n} |\xi^{(k)}| = \prod\limits_{k=1}^{r+1} |\xi^{(k)}|^{d_k}\end{gathered}\tag{59}\]
ist. Ist $\xi \neq 0$, so sind nach Satz \Go{\Here-th-t-33}{33} alle $\xi^{(k)} \neq 0$, so daß von $\log|\xi^{(k)}|$ gesprochen werden kann (im Sinne des reellen Wertes des Logarithmus).

\AtKey{\Here-th-t-132}\textbf{Satz 132:} \emph{$\xi$ ist dann und nur dann Einheit, wenn}
\[\sum\limits_{k=1}^{r+1} d_k \log|\xi^{(k)}| = 0\]
\emph{ist.}

\textbf{Beweis:} Folgt aus \FR{0-59}{(59)} und Satz \Go{\Here-th-t-46}{46}.

\AtKey{\Here-th-t-133}\textbf{Satz 133:} \emph{Es sei $r > 0$. Es seien $\gamma_1, \cdots, \gamma_r$ reelle, nicht sämtlich verschwindende Zahlen. Dann gibt es im Körper eine Einheit $\varepsilon$, für die}
\[\sum\limits_{k=1}^{r} \gamma_k \log|\varepsilon^{(k)}| \neq 0\]
\emph{ist.}

\Pg{47}\textbf{Beweis:} Man bestimme $r$ feste reelle $\lambda_1, \cdots, \lambda_r$ irgendwie so, daß
\FA{0-60}\[\sum\limits_{k=1}^{r} \gamma_k\lambda_k = 1\tag{60}\]
ist.

$\mu$ sei ein reeller Parameter, über den noch in verschiedener Weise verfügt werden wird. Man setze für $1 \leq k \leq r$
\FA{0-61}\[\Lambda_k = e^{\lambda_k\mu}.\tag{61}\]

Der Satz \Go{\Here-th-t-116}{116} wird nun angewendet: auf die homogenen linearen Funktionen $z_k = \omega_1^{(k)}x_1 + \cdots + \omega_n^{(k)}x_n$ (die für ganzzahlige $x_l$ die Zahlen $\xi^{(k)}$ liefern), bei denen das Quadrat der Determinante $\Gamma$ der Koeffizienten gleich der Grundzahl $\Delta$ des Körpers ist, und auf positive $D_1, \cdots, D_n$, die so bestimmt sind, daß ihr Produkt $\sqrt{|\Delta|}$ ist, daß
\FA{0-62}\[D_1 = \Lambda_1, \cdots, D_r = \Lambda_r\tag{62}\]
ist, und daß die folgenden $D_k$ so beschaffen sind, daß zwei „konjugiert-komplexen“ $\vartheta_k$ dasselbe $D_k$ entspricht; eine solche Wahl der $D_k$ ist möglich, da ja über $D_{r+1}$ noch nicht verfügt war. (Im Falle $r_1 = n$, d. h. $r = n - 1$ hat man $D_{r+1} = \frac{\sqrt{|\Delta|}}{D_1 \cdots D_r}$ zu setzen; im Falle $r_1 < n$ ist $D_{r+1}$ so zu wählen, daß $D_1 \cdots D_{r_1} D_{r_1+1}^2 \cdots D_r^2 D_{r+1}^2 = \sqrt{|\Delta|}$ ist und die übrigen $D_k$ entsprechend dem Werte beim „konjugiert komplexen“ $\vartheta_{k'}$.)

Nach Satz \Go{\Here-th-t-116}{116} gibt es eine von 0 verschiedene ganze Zahl $\xi$ des Körpers, so daß für $1 \leq k \leq n$
\FA{0-63}\[|\xi^{(k)}| \leq D_k\tag{63}\]
ist. Dies $\xi$ hängt von $\mu$ ab.

Aus \FR{0-63}{(63)} folgt zunächst durch Multiplikation
\FA{0-64}\[|N\xi| \leq \prod\limits_{k=1}^{n} D_k = \sqrt{|\Delta|}.\tag{64}\]

Ich will jetzt durch passende Wahl des $\mu$ unter anderem zeigen, daß unter jenen Zahlen $\xi = \xi(\mu)$ unendlich viele verschiedene sich befinden.

Für alle $k$ der Reihe $1 \leq k \leq r$ ist wegen
\[|N\xi| \geq 1,\]
wenn in $\prod'$ der Faktor $l = k$ fehlt,
\FA{0-65}\[|\xi^{(k)}| \geq \sideset{}{'}\prod\limits_{l=1}^{n} \frac{1}{|\xi^{(l)}|} \geq \sideset{}{'}\prod\limits_{l=1}^{n} \frac{1}{D_l} = \frac{D_k}{D_1 \cdots D_n} = \frac{\Lambda_k}{\sqrt{|\Delta|}};\tag{65}\]
\Pg{48}wird also die nur vom Körper abhängige Zahl
\[\log\sqrt{|\Delta|} = \beta\]
gesetzt, so ist nach \FR{0-61}{(61)}, \FR{0-62}{(62)}, \FR{0-63}{(63)} und \FR{0-65}{(65)}
\FA{0-66}\[\begin{gathered}\lambda_k\mu = \log\Lambda_k = \log D_k \geq \log|\xi^{(k)}| \geq \log\Lambda_k - \beta = \lambda_k\mu - \beta,\\ |\log|\xi^{(k)}| - \lambda_k\mu| \leq \beta.\end{gathered}\tag{66}\]

Wird nun zur Abkürzung
\[\sum\limits_{k=1}^{r} \gamma_k \log|\xi^{(k)}| = L(\xi)\]
gesetzt, so ist nach \FR{0-60}{(60)}
\[L(\xi) - \mu = \sum\limits_{k=1}^{r} \gamma_k(\log|\xi^{(k)}| - \lambda_k\mu),\]
also nach \FR{0-66}{(66)}
\FA{0-67}\[\begin{gathered}|L(\xi) - \mu| \leq \beta\sum\limits_{k=1}^{r} |\gamma_k|,\\ -B < L(\xi) - \mu < B,\end{gathered}\tag{67}\]
wo $B$ zwar vom Körper und den $\gamma$, aber nicht von $\mu$ abhängt. Nun werde sukzessive
\[\mu = 0, 2B, 4B, 6B, \cdots\]
gesetzt. Dadurch entsteht nach \FR{0-67}{(67)} jedesmal ein anderes $\xi$, da $L(\xi)$ bzw. im Innern der Intervalle $-B$ bis $B$, $B$ bis $3B$, $3B$ bis $5B, \cdots$ liegt. Wegen \FR{0-64}{(64)} sind nach Satz \Go{\Here-th-t-108}{108} unter den zugehörigen unendlich vielen Hauptidealen $[\xi]$ nur endlich viele verschiedene. Es gibt also nach Satz \Go{\Here-th-t-57}{57} zwei verschiedene, aber assoziierte $\xi_1$, $\xi_2$, so daß
\[L(\xi_1) \neq L(\xi_2)\]
ist. Die Einheit $\varepsilon = \frac{\xi_1}{\xi_2}$ erfüllt also wegen
\[L(\varepsilon) = \sum\limits_{k=1}^{r} \gamma_k \log\frac{|\xi_1^{(k)}|}{|\xi_2^{(k)}|} = L(\xi_1) - L(\xi_2)\]
die Bedingung
\FA{0-68}\[L(\varepsilon) \neq 0,\tag{68}\]
womit Satz \Go{\Here-th-t-133}{133} bewiesen ist.

\AtKey{\Here-th-t-134}\textbf{Satz 134:} \emph{Im Falle $r > 0$ enthält der Körper unendlich viele Einheiten.}

\textbf{Beweis:} $\varepsilon$ sei irgend eine durch Satz \Go{\Here-th-t-133}{133} gelieferte Einheit. Für ganzes rationales $a$ hat wegen \FR{0-68}{(68)}
\[L(\varepsilon^a) = aL(\varepsilon)\]
\Pg{49}jedesmal einen anderen Wert, weshalb alle $\varepsilon^a$ verschieden sind. (Mit anderen Worten: $\varepsilon$ ist keine \Example{12}Einheitswurzel.)

\AtKey{\Here-th-t-135}\textbf{Satz 135:} \emph{In einem algebraischen Körper gibt es nur endlich viele Einheitswurzeln (die natürlich alle Einheiten sind).}

\textbf{Beweis:} Jede ganze Zahl $\alpha$ des Körpers genügt nach Satz \Go{\Here-th-t-33}{33} einer irreduziblen Gleichung $m$ten Grades
\FA{0-69}\[g(x) = x^m + b_{m-1}x^{m-1} + \cdots + b_0 = 0 \tag{69}\]
mit $m \leq n$ und ganzen rationalen $b$. Ist $\alpha$ Einheitswurzel (nämlich etwa $\alpha^q = 1$), so sind auch die konjugierten Zahlen Einheitswurzeln (da sie auch Wurzeln von $x^q - 1 = 0$ sind). Daher ist, weil die $b$ die elementaren symmetrischen Funktionen der Wurzeln von \FR{0-69}{(69)} sind,
\[|b_0| \leq 1, |b_1| \leq \binom{m}{1}, |b_2| \leq \binom{m}{2}, \cdots, |b_{m-1}| \leq \binom{m}{m-1}.\]
Bei festem $n$ kommen also nur endlich viele Gleichungen \FR{0-69}{(69)} in Betracht.

\AtKey{\Here-th-t-136}\textbf{Satz 136:} \emph{Es sei $r > 0$. Dann gibt es im Körper $r$ Einheiten $\eta_1, \cdots, \eta_r$, so daß die Determinante}
\FA{0-70}\[\begin{vmatrix} \log|\eta_1^{(1)}| & \cdots & \log|\eta_r^{(1)}| \\ \dots & \dots & \dots \\ \log|\eta_1^{(r)}| & \cdots & \log|\eta_r^{(r)}| \end{vmatrix} \neq 0 \tag{70}\]
\emph{ist. (Eo ipso sind dann $\eta_1, \cdots, \eta_r$ verschieden.)}

\textbf{Beweis:} Auf Grund des Satzes \Go{\Here-th-t-133}{133} wähle man, von $\gamma_1 = 1, \gamma_2 = \cdots = \gamma_r = 0$ ausgehend, eine Einheit $\eta_1$ mit
\[\log|\eta_1^{(1)}| \neq 0;\]
hierauf, wenn $r > 1$ ist, von $\gamma_1 = -\log|\eta_1^{(2)}|, \gamma_2 = \log|\eta_1^{(1)}| \neq 0, \gamma_3 = \cdots = \gamma_r = 0$ ausgehend, eine Einheit $\eta_2$ mit
\[\begin{vmatrix} \log|\eta_1^{(1)}| & \log|\eta_2^{(1)}| \\ \log|\eta_1^{(2)}| & \log|\eta_2^{(2)}| \end{vmatrix} \neq 0,\]
usf. bis zu \FR{0-70}{(70)}, indem zuletzt $\gamma_1, \cdots, \gamma_r$ die Unterdeterminanten der letzten Spalte der Determinante in \FR{0-70}{(70)} bezeichnen, von denen die letzte nicht verschwindet.

\AtKey{\Here-th-t-137}\textbf{Satz 137:} \emph{Es bezeichne $w$ die nach Satz \Go{\Here-th-t-135}{135} endliche Anzahl der Einheitswurzeln im Körper. 1. Im Falle $r = 0$ enthält der Körper außer diesen $w$ Einheitswurzeln keine Einheiten. 2. Im Falle $r > 0$ gibt es ein System von $r$ Einheiten $\varepsilon_1, \cdots, \varepsilon_r$ derart, daß der Ausdruck}
\[\varrho\varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r},\]
\emph{wo unabhängig $\varrho$ alle $w$ Einheitswurzeln des Körpers durchläuft, und $a_1, \cdots, a_r$ unabhängig alle ganzen rationalen Zahlen durchlaufen, alle Einheiten $H$ des Körpers darstellt und jede nur einmal.}

\Pg{50}\textbf{Beweis:} 1. Es sei $r = 0$. Für den Körper der rationalen Zahlen ist alles klar, da $\pm 1$ die Einheiten sind. Es sei also $n = 2, r_1 = 0, r_2 = 1$, d. h. der Körper vom zweiten Grade und nicht reell. Zu beweisen ist, daß jede Einheit Einheitswurzel ist. Ist $\varepsilon$ eine von $\pm 1$ verschiedene Einheit, so ist $N(\varepsilon) = |\varepsilon|^2 = \pm 1$, also $|\varepsilon|^2 = 1, |\varepsilon| = 1, |S(\varepsilon)| < |\varepsilon| + |\varepsilon| = 2$; $\varepsilon$ genügt also einer der Gleichungen $x^2 + x + 1 = 0$, $x^2 + 1 = 0$, $x^2 - x + 1 = 0$, deren Wurzeln sämtlich Einheitswurzeln sind.

2. Es sei $r > 0$. Es bedeute $\eta_1, \cdots, \eta_r$ ein beliebiges System von Einheiten, das \FR{0-70}{(70)} erfüllt. $H$ sei eine beliebige Einheit des Körpers. Wegen \FR{0-70}{(70)} gibt es reelle Zahlen $\mu_1, \cdots, \mu_r$, so daß
\[\log|H^{(k)}| = \sum\limits_{l=1}^{r} \mu_l \log|\eta_l^{(k)}|, \qquad 1 \leq k \leq r,\]
ist. Wird $\mu_l = m_l + \tau_l$, $m_l$ ganz rational, $0 \leq \tau_l < 1$ gesetzt $(1 \leq l \leq r)$, d. h. $m_l$ gleich der größten ganzen rationalen Zahl $\leq \mu_l$, und
\[\sum\limits_{l=1}^{r} \tau_l \log|\eta_l^{(k)}| = \nu_k\]
gesetzt $(1 \leq k \leq r)$, so ist
\[|\nu_k| < \sum\limits_{l=1}^{r} \left|\log|\eta_l^{(k)}|\right| = \Omega_k,\]
also $|\nu_k|$ unterhalb einer von $H$ und $k$ freien Schranke $\Omega$ gelegen; ferner ist
\FA{0-71}\[\log|H^{(k)}| = \sum\limits_{l=1}^{r} m_l \log|\eta_l^{(k)}| + \nu_k. \tag{71}\]
Nun ist
\[E = \frac{H}{\eta_1^{m_1} \cdots \eta_r^{m_r}}\]
eine Einheit und nach \FR{0-71}{(71)} für $1 \leq k \leq r$
\[\log|E^{(k)}| = \nu_k.\]
Daher ist für $1 \leq k \leq r$
\[\left|\log|E^{(k)}|\right| < \Omega;\]
nach Satz \Go{\Here-th-t-132}{132} ist
\[\sum\limits_{k=1}^{r+1} d_k \log|E^{(k)}| = 0,\]
also
\[\begin{gathered} d_{r+1} \log|E^{(r+1)}| < \Omega \sum\limits_{k=1}^{r} d_k < n\Omega, \\ \log|E^{(r+1)}| < n\Omega. \end{gathered}\]
\Pg{51}Demnach ist für $1 \leq k \leq n$
\[\begin{gathered} \log|E^{(k)}| < n\Omega, \\ |E^{(k)}| < e^{n\Omega} = N, \end{gathered}\]
wo $N$ von $H$ und $k$ unabhängig ist.

Es genügen aber nur endlich viele ganze Zahlen $\alpha$ des Körpers der Bedingung
\[|\alpha^{(k)}| < N, \qquad 1 \leq k \leq n,\]
da die Funktion
\[\prod\limits_{k=1}^{n} (x - \alpha^{(k)}) = x^n + b_{n-1}x^{n-1} + \cdots + b_0\]
wegen der Ganzzahligkeit der rationalen $b$ nebst
\[|b_0| < N^n, |b_1| < \binom{n}{1} N^{n-1}, \cdots, |b_{n-1}| < \binom{n}{n-1} N\]
nur endlich-vieldeutig ist. Also gehört $E$ einem endlichen Wertevorrat an.

Es gibt also endlich viele verschiedene Einheiten $H_1, \cdots, H_u$, so daß jede Einheit von der Gestalt
\FA{0-72}\[H = H_v \eta_1^{m_1} \cdots \eta_r^{m_r} \qquad (1 \leq v \leq u) \tag{72}\]
ist. Für jedes $v$ sind $1, H_v, \cdots, H_v^u$ Einheiten; da dies $u + 1$ Zahlen sind (verschieden oder nicht), sind wegen \FR{0-72}{(72)} mindestens zwei darunter von der Gestalt
\[H_{v_0} \eta_1^{m_1'} \cdots \eta_r^{m_r'}, \quad H_{v_0} \eta_1^{m_1''} \cdots \eta_r^{m_r''}\]
mit demselben $v_0$. Der Quotient beider ist von der Gestalt $\eta_1^{q_1} \cdots \eta_r^{q_r}$. Folglich gibt es zu jedem $v$ ein ganzes rationales $j_v > 0$, so daß
\[H_v^{j_v} = \eta_1^{q_1} \cdots \eta_r^{q_r}\]
ist. Wird das kleinste gemeinsame Vielfache der $j_v$ $(1 \leq v \leq u)$ mit $j$ bezeichnet, so ist für jedes $v$
\FA{0-73}\[H_v^j = \eta_1^{w_1} \cdots \eta_r^{w_r}. \tag{73}\]

Für jede Einheit $H$ ist also nach \FR{0-72}{(72)} und \FR{0-73}{(73)}
\[H^j = \eta_1^{t_1} \cdots \eta_r^{t_r},\]
also
\FA{0-74}\[\log|H^{(k)}| = \frac{\sum\limits_{l=1}^{r} t_l \log|\eta_l^{(k)}|}{j} \qquad (1 \leq k \leq n). \tag{74}\]

Ich werde nun $r$ Einheiten $\varepsilon_1, \cdots, \varepsilon_r$ so finden, daß für jede Einheit $H$
\FA{0-75}\[\log|H^{(k)}| = \sum\limits_{m=1}^{r} a_m \log|\varepsilon_m^{(k)}| \qquad (1 \leq k \leq n) \tag{75}\]
mit ganzen rationalen $a_m$ ist.

\Pg{52}Es sei $\varepsilon_m$ für jedes $m$ der Reihe $1 \leq m \leq r$ so gewählt, daß für $1 \leq k \leq n$
\[\log|\varepsilon_m^{(k)}| = \frac{\sum\limits_{l=1}^{m} t_{ml} \log|\eta_l^{(k)}|}{j}\]
und hierin $t_{mm} > 0$ und möglichst klein ist. Ein solches $\varepsilon_m$ gibt es, da ja
\[\log|\eta_m^{(k)}| = \frac{j \log|\eta_m^{(k)}|}{j}\]
ist. Ich behaupte, daß diese $\varepsilon_m$ die Bedingung \FR{0-75}{(75)} erfüllen. Denn $H$ sei eine beliebige Einheit. In \FR{0-74}{(74)} ist $t_r$ durch $t_{rr}$ teilbar; denn $t_r = a_r t_{rr} + s_r$, $0 \leq s_r < t_{rr}$, gibt
\[\begin{gathered} \log\left|\left(\frac{H}{\varepsilon_r^{a_r}}\right)^{(k)}\right| = \frac{\sum\limits_{l=1}^{r-1} t_l' \log|\eta_l^{(k)}| + s_r \log|\eta_r^{(k)}|}{j}. \\ s_r = 0. \end{gathered}\]
In
\[\log\left|\left(\frac{H}{\varepsilon_r^{a_r}}\right)^{(k)}\right| = \frac{\sum\limits_{l=1}^{r-1} t_l' \log|\eta_l^{(k)}|}{j}\]
folgt ebenso weiter, daß $t_{r-1}' = a_{r-1}t_{r-1,r-1}$ ist, also
\[\log\left|\left(\frac{H}{\varepsilon_r^{a_r} \varepsilon_{r-1}^{a_{r-1}}}\right)^{(k)}\right| = \frac{\sum\limits_{l=1}^{r-2} t_l'' \log|\eta_l^{(k)}|}{j},\]
usf. bis zu
\FA{0-76}\[\log\left|\left(\frac{H}{\varepsilon_r^{a_r} \cdots \varepsilon_1^{a_1}}\right)^{(k)}\right| = 0, \tag{76}\]
\FA{0-75b}\[\log|H^{(k)}| = \sum\limits_{m=1}^{r} a_m \log|\varepsilon_m^{(k)}|. \tag{75}\]

Schließlich werde ich zeigen, daß diese $\varepsilon_1, \cdots, \varepsilon_r$ die Forderungen des Satzes \Go{\Here-th-t-137}{137} erfüllen. Wird für eine beliebige Einheit $H$ und die durch \FR{0-75b}{(75)} bestimmbaren $a_m$
\[\frac{H}{\varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r}} = \varrho\]
gesetzt, so ist nach \FR{0-75b}{(75)}, da \FR{0-76}{(76)} daraus folgt,
\[\log|\varrho^{(k)}| = 0 \qquad (1 \leq k \leq n).\]
Nach \FR{0-72}{(72)} und \FR{0-73}{(73)} ist
\[\varrho^j = \eta_1^{u_1} \cdots \eta_r^{u_r},\]
\Pg{53}also
\[\sum\limits_{m=1}^{r} u_m \log |\eta_m^{(k)}| = 0 \qquad (1 \leq k \leq r),\]
folglich nach \FR{0-70}{(70)}
\[\begin{gathered} u_1 = \cdots = u_r = 0, \\ \varrho^j = 1, \end{gathered}\]
$\varrho$ Einheitswurzel.

$\Eta$ hat also die Gestalt
\FA{0-77}\[\Eta = \varrho \varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r}, \tag{77}\]
wo $\varrho$ Einheitswurzel, die $a$ ganz rational sind.

Es ist nur noch zu zeigen, daß hierin die $a$ durch $\Eta$ eindeutig bestimmt sind; dann ist ja auch $\varrho$ eindeutig bestimmt, und die in \FR{0-77}{(77)} auftretenden $\varrho$ sind sämtliche Einheitswurzeln des Körpers, da ja jede Einheitswurzel $\varrho_0$ des Körpers $= \varrho_0 \varepsilon_1^0 \cdots \varepsilon_r^0$ ist, also rechts in \FR{0-77}{(77)} als $\varrho$ jede Einheitswurzel des Körpers vorkommt.

Aus
\[\varrho \varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r} = \varrho' \varepsilon_1^{a'_1} \cdots \varepsilon_r^{a'_r}\]
($\varrho$, $\varrho'$ Einheitswurzeln, $a$, $a'$ ganz rational) folgt für $1 \leq k \leq r$
\[\begin{gathered} \sum\limits_{m=1}^{r} a_m \log |\varepsilon_m^{(k)}| = \sum\limits_{m=1}^{r} a'_m \log |\varepsilon_m^{(k)}|, \\ \sum\limits_{m=1}^{r} (a_m - a'_m) \log |\varepsilon_m^{(k)}| = 0, \end{gathered}\]
so daß es genügt, für die Determinante
\FA{0-78}\[\left| \log |\varepsilon_m^{(k)}| \right| \neq 0 \tag{78}\]
zu zeigen. Aus
\[\begin{aligned} \eta_1 &= \varrho_1 \varepsilon_1^{a_{11}} \cdots \varepsilon_r^{a_{1r}}, \\ \dots & \dots \\ \eta_r &= \varrho_r \varepsilon_1^{a_{r1}} \cdots \varepsilon_r^{a_{rr}} \end{aligned}\]
folgt aber
\[\log |\eta_m^{(k)}| = \sum\limits_{l=1}^{r} a_{ml} \log |\varepsilon_l^{(k)}| \qquad (1 \leq k \leq r),\]
also für die Determinanten
\FA{0-79}\[\left| \log |\eta_m^{(k)}| \right| = |a_{mk}| \left| \log |\varepsilon_m^{(k)}| \right|, \tag{79}\]
so daß aus \FR{0-70}{(70)} wirklich \FR{0-78}{(78)} folgt.

\AtKey{\Here-th-d-39}\textbf{Definition 39:} \emph{Es sei $r > 0$. Jedes System $\varepsilon_1, \cdots, \varepsilon_r$ im Sinne des Satzes \Go{\Here-th-t-137}{137} heißt \Example{41}System von \Example{23}Grundeinheiten des Körpers.}

\AtKey{\Here-th-t-138}\Pg{54}\textbf{Satz 138:} \emph{Für jedes System von Grundeinheiten hat die Determinante}
\FA{0-80}\[\left| \log |\varepsilon_m^{(k)}| \right| \qquad \left(\begin{matrix} m = 1, \cdots, r \\ k = 1, \cdots, r \end{matrix}\right) \tag{80}\]
\emph{absolut genommen denselben Wert.}

\textbf{Beweis:} Es seien $\varepsilon_1, \cdots, \varepsilon_r$; $\Epsilon_1, \cdots, \Epsilon_r$ zwei Systeme von Grundeinheiten und \FR{0-78}{(78)} für das erste gültig. Nach den analog zu \FR{0-79}{(79)} abzuleitenden Relationen
\[\begin{aligned} \left| \log |\Epsilon_m^{(k)}| \right| &= g \left| \log |\varepsilon_m^{(k)}| \right|, \\ \left| \log |\varepsilon_m^{(k)}| \right| &= g' \left| \log |\Epsilon_m^{(k)}| \right|, \end{aligned}\]
wo $g$, $g'$ ganze rationale Zahlen sind, ist
\[\left| \log |\varepsilon_m^{(k)}| \right| = gg' \left| \log |\varepsilon_m^{(k)}| \right|,\]
also wegen \FR{0-78}{(78)}
\[\begin{gathered} gg' = 1, \\ g = \pm 1, \\ \left| \log |\Epsilon_m^{(k)}| \right| = \pm \left| \log |\varepsilon_m^{(k)}| \right|. \end{gathered}\]

\AtKey{\Here-th-t-139}\textbf{Satz 139:} \emph{Der absolute Wert $M$ der Determinante \FR{0-80}{(80)} für irgend ein System von Grundeinheiten ist auch von $\vartheta$ unabhängig, ist also eine nur vom Körper abhängige positive Zahl.}

\textbf{Beweis:} Ist $\Theta$ eine andere den Körper bestimmende Zahl, so ist $\Theta = \psi(\vartheta)$; nach Satz \Go{\Here-th-t-33}{33} und \Go{\Here-th-t-35}{35} sind die zu $\Theta$ konjugierten Zahlen $\Theta_1 = \psi(\vartheta_1), \cdots, \Theta_n = \psi(\vartheta_n)$. Aus $\varepsilon_m = g_m(\Theta) = g_m(\psi(\vartheta))$ folgt $g_m(\Theta_k) = g_m(\psi(\vartheta_k)) = \varepsilon_m^{(k)}$ im alten Sinne, so daß bereits $\varepsilon_m^{(k)}$ von $\vartheta$ unabhängig ist.

\KOpening{P2}{1}{\Pg{55}Zweiter Teil.}{Analytische Idealtheorie.}{Zweiter Teil. Analytische Idealtheorie}

\KOpening{C1}{2}{Erstes Kapitel.}{Fortsetzung der Dedekindschen Zetafunktion.}{Erstes Kapitel. Fortsetzung der Dedekindschen Zetafunktion}

\setcounter{footnote}{0}\PaperStart{11}{§ 10. Einfachste Eigenschaften der Dedekindschen Zetafunktion}
\SecTitle{§~10.}{Einfachste Eigenschaften der Dedekindschen Zetafunktion.}

\AtKey{\Here-th-t-140}\textbf{Satz 140:} \emph{Die über alle Primideale $\mathfrak{p}$ des Körpers erstreckte Reihe}
\FA{0-81}\[\sum\limits_{\mathfrak{p}} \frac{1}{N\mathfrak{p}^s} \tag{81}\]
\emph{konvergiert für $s > 1$.}

\textbf{Vorbemerkung:} $N\mathfrak{p}^s$ bedeutet $(N\mathfrak{p})^s$. Ich lasse die Klammer weg, da $N(\mathfrak{p}^s)$ für ganzes rationales $s \geq 0$ dasselbe bedeutet und sonst keinen Sinn hat; desgl. später bei komplexem $s$ und $N\mathfrak{a}^s$. Auf die Reihenfolge der Glieder in der Behauptung kommt es nicht an, da sie $> 0$ sind.

\textbf{Beweis:} Jedes Primideal $\mathfrak{p}$ geht in genau einer Primzahl $p$ auf, und nach Satz \Go{\Here-th-t-107}{107} ist dann $N\mathfrak{p} = p^f$, $1 \leq f \leq n$. In $p$ gehen höchstens $n$ verschiedene Primideale auf, da aus $[p] = \mathfrak{p}_1 \mathfrak{p}_2 \cdots \mathfrak{p}_q$ folgt:
\[\begin{gathered} p^n = N[p] = N\mathfrak{p}_1 \cdot N\mathfrak{p}_2 \cdots N\mathfrak{p}_q = p^{f_1} p^{f_2} \cdots p^{f_q}, \\ n = f_1 + \cdots + f_q \geq q. \end{gathered}\]
Die Teilsumme von \FR{0-81}{(81)}, die sich auf die zu $p$ gehörigen verschiedenen $\mathfrak{p}$ bezieht, ist daher
\[\leq \sum\limits_{Q=1}^{q} \frac{1}{p^{f_Q s}} \leq \frac{n}{p^s},\]
und bekanntlich konvergiert
\[\sum\limits_{p} \frac{1}{p^s},\]
da sogar
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
es tut.

\AtKey{\Here-th-t-141}\Pg{56}\textbf{Satz 141:} \emph{Es bedeute von nun an $y^s$ für $y > 0$ und komplexes $s = \sigma + ti$ die \Example{18}ganze Funktion $e^{s \log y}$ von $s$, in der $\log y$ den reellen Logarithmus bezeichnet.}

\emph{1. Dann konvergiert für $\sigma > 1$ das Produkt}
\FA{0-82}\[\prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} \tag{82}\]
\emph{gegen einen von der Anordnung der Faktoren unabhängigen, von $0$ verschiedenen Grenzwert.}

\emph{2. Ferner ist die über alle Ideale $\mathfrak{a}$ erstreckte Summe}
\FA{0-83}\[\sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^s} = \zeta(s) \tag{83}\]
\emph{für $\sigma > 1$ absolut konvergent.}

\emph{3. Endlich ist für $\sigma > 1$}
\FA{0-84}\[\prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} = \zeta(s), \tag{84}\]
\emph{so daß $\zeta(s)$ für $\sigma > 1$ nicht verschwindet.}

\textbf{Beweis:} 1. Die Konvergenz des beliebig geordneten Produktes gegen einen von $0$ verschiedenen Wert folgt daraus, daß bekanntlich jedes
\[\prod\limits_{m} \frac{1}{1 - u_m},\]
wo alle $|u_m| \leq \frac{1}{2}$ sind, und wo $\sum\limits_{m} |u_m|$ konvergiert, diese Eigenschaft hat. (In der Tat ist ja
\[\frac{1}{1 - u_m} = e^{u_m + \frac{1}{2} u_m^2 + \frac{1}{3} u_m^3 + \cdots}\]
und hierin der Exponent absolut genommen
\[\leq |u_m| + |u_m|^2 + |u_m|^3 + \cdots = \frac{|u_m|}{1 - |u_m|} \leq 2 |u_m|.)\]
Hier ist für $\sigma > 1$ jedes $\left| \frac{1}{N\mathfrak{p}^s} \right| = \frac{1}{N\mathfrak{p}^\sigma} < \frac{1}{2^1}$ und $\sum\limits_{\mathfrak{p}} \frac{1}{N\mathfrak{p}^\sigma}$ nach Satz \Go{\Here-th-t-140}{140} konvergent.

2. Ich ordne nun im Produkt \FR{0-82}{(82)} die $\mathfrak{p}$ nach wachsenden Normen, wobei die Reihenfolge der $\mathfrak{p}$ mit gleicher Norm unerheblich ist. Dann ist für $\sigma > 1$ und alle $x$, die größer sind als die kleinste Primidealnorm, nach Satz \Go{\Here-th-t-85}{85} und \Go{\Here-th-t-97}{97}
\[\prod\limits_{N\mathfrak{p} \leq x} \frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} = \prod\limits_{N\mathfrak{p} \leq x} \left( 1 + \frac{1}{N\mathfrak{p}^s} + \frac{1}{N\mathfrak{p}^{2s}} + \frac{1}{N\mathfrak{p}^{3s}} + \cdots \right) = \sideset{}{'}\sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^s},\]
\Pg{57}wo $\mathfrak{a}$ in $\Sigma'$ alle Ideale durchläuft, die durch kein Primideal mit Norm $> x$ teilbar sind. Zu diesen $\mathfrak{a}$ gehören aber alle Ideale, deren Norm selber $\leq x$ ist. Also ist für $\sigma > 1$
\FA{0-85}\[\prod\limits_{N\mathfrak{p}\leq x} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}} = \sum\limits_{N\mathfrak{a}\leq x} \frac{1}{N\mathfrak{a}^s} + \sideset{}{'}\sum\limits_{N\mathfrak{a}>x} \frac{1}{N\mathfrak{a}^s}. \tag{85}\]
Aus \FR{0-85}{(85)} folgt für $s > 1$
\[\sum\limits_{N\mathfrak{a}\leq x} \frac{1}{N\mathfrak{a}^s} < \prod\limits_{N\mathfrak{p}\leq x} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}} < \prod\limits_{\mathfrak{p}} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}}\]
(da alle Faktoren dieses Produktes $> 1$ sind). Also sind für $s > 1$ bei einer bestimmten Anordnung alle Partialsummen der Reihe \FR{0-83}{(83)}, welche positive Glieder hat, beschränkt. \FR{0-83}{(83)} konvergiert daher für $s > 1$, also auch für $\sigma > 1$ absolut wegen
\[\left|\frac{1}{N\mathfrak{a}^s}\right| = \frac{1}{N\mathfrak{a}^\sigma}.\]

3. Für $\sigma > 1$ folgt aus \FR{0-85}{(85)}
\[\left|\prod\limits_{N\mathfrak{p}\leq x} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}} - \sum\limits_{N\mathfrak{a}\leq x} \frac{1}{N\mathfrak{a}^s}\right| = \left|\sideset{}{'}\sum\limits_{N\mathfrak{a}>x} \frac{1}{N\mathfrak{a}^s}\right| \leq \sum\limits_{N\mathfrak{a}>x} \frac{1}{N\mathfrak{a}^\sigma},\]
wo die rechte Seite als Rest einer konvergenten Reihe für $x \to \infty$ gegen 0 strebt. Damit ist \FR{0-84}{(84)} bewiesen.

\AtKey{\Here-th-t-142}\textbf{Satz 142:} \emph{Es bezeichne $F(m)$ die Anzahl der Ideale des Körpers mit der Norm $m$, ferner für jede Idealklasse $F(m; \mathfrak{K})$ die Anzahl der Ideale der Klasse $\mathfrak{K}$ mit der Norm $m$, so daß also}
\[F(m) = \sum\limits_{\mathfrak{K}} F(m; \mathfrak{K})\]
\emph{ist. Dann sind die nach Satz} \Go{\Here-th-t-141}{141} \emph{in der Halbebene $\sigma > 1$ absolut konvergenten Reihen}
\[\sum\limits_{m=1}^{\infty} \frac{F(m)}{m^s} = \sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^s} = \zeta(s)\]
\emph{und}
\[\sum\limits_{m=1}^{\infty} \frac{F(m; \mathfrak{K})}{m^s} = \sum\limits_{\mathfrak{a} \text{\emph{ in }} \mathfrak{K}} \frac{1}{N\mathfrak{a}^s} = \zeta(s; \mathfrak{K})\]
\emph{für $\sigma > 1 + \delta$, $\delta > 0$, \Example{21}gleichmäßig konvergent, definieren also für $\sigma > 1$ reguläre analytische Funktionen.}

\Pg{58}\textbf{Beweis:}
\[\left.\begin{array}{c} \left|\dfrac{F(m)}{m^s}\right| \\ \left|\dfrac{F(m; \mathfrak{K})}{m^s}\right| \end{array}\right\} \leq \frac{F(m)}{m^{1+\delta}}.\]

\AtKey{\Here-th-t-143}\textbf{Satz 143:} \emph{Für $\sigma > 1$ ist, wenn $\mathfrak{a}$ irgend ein Ideal der zu $\mathfrak{K}$ inversen Klasse $\mathfrak{K}^{-1}$ (siehe Definition} \Go{\Here-th-d-37}{37}\emph{) ist,}
\[N\mathfrak{a}^{-s}\zeta(s; \mathfrak{K}) = \sideset{}{'}\sum\limits_{\xi} \frac{1}{|N\xi|^s},\]
\emph{wo $\xi$ von jeder Schar assoziierter Zahlen $\neq 0$ des Ideals $\mathfrak{a}$ eine durchläuft.}

\textbf{Beweis:} Es ist für $\sigma > 1$
\[\zeta(s; \mathfrak{K}) = \sum\limits_{\mathfrak{b} \text{ in } \mathfrak{K}} \frac{1}{N\mathfrak{b}^s}.\]
Ist $\mathfrak{b}$ ein Ideal in $\mathfrak{K}$, so ist $\mathfrak{a}\mathfrak{b}$ ein durch $\mathfrak{a}$ teilbares Hauptideal $[\xi]$, und jedes durch $\mathfrak{a}$ teilbare Hauptideal $[\xi]$ ist so beschaffen, daß in $[\xi] = \mathfrak{a}\mathfrak{b}$ der Faktor $\mathfrak{b}$ zur Klasse $\mathfrak{K}$ gehört. Wegen
\[|N\xi| = N[\xi] = N\mathfrak{a}N\mathfrak{b}\]
ist also
\[\zeta(s; \mathfrak{K}) = \sideset{}{'}\sum\limits_{\xi} \left(\frac{N\mathfrak{a}}{|N\xi|}\right)^s = N\mathfrak{a}^s \sideset{}{'}\sum\limits_{\xi} \frac{1}{|N\xi|^s}.\]

\setcounter{footnote}{0}\PaperStart{12}{§ 11. Hilfssätze über Thetafunktionen}
\SecTitle{§~11.}{Hilfssätze über \Example{44}Thetafunktionen.}

\AtKey{\Here-th-d-40}\textbf{Definition 40:} \emph{Es sei $(\alpha_{kl})$ für $1 \leq k \leq n$, $1 \leq l \leq n$ eine reelle symmetrische Matrix $(\alpha_{kl} = \alpha_{lk})$. Die zugehörige quadratische Form}
\[\begin{aligned} Q(x_1, \cdots, x_n) = \sum\limits_{k,l=1}^{n} \alpha_{kl}x_kx_l = \alpha_{11}x_1^2 &+ 2\alpha_{12}x_1x_2 + \cdots + 2\alpha_{1n}x_1x_n \\ &+ \alpha_{22}x_2^2 + \cdots + \alpha_{nn}x_n^2, \end{aligned}\]
\emph{kurz $Q(x_k)$, mit den $n$ reellen Variabeln $x_1, \cdots, x_n$ heißt definit-positiv, kurz definit, wenn stets $Q \geq 0$ und abgesehen von $x_1 = x_2 = \cdots = x_n = 0$ überall $Q > 0$ ist. Die Determinante}
\[|\alpha_{kl}| = D\]
\emph{heißt die \Example{10}Determinante der Form $Q$.}

\AtKey{\Here-th-t-144}\textbf{Satz 144:} 1. \emph{Eine definite Form $Q(x_1, \cdots, x_n)$ hat für $n > 1$ die Gestalt}
\FA{0-86}\[Q(x_1, \cdots, x_n) = \frac{1}{\alpha_{11}}(\alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n)^2 + R(x_2, \ldots, x_n), \tag{86}\]
\emph{wo $R$ eine definite Form der $n - 1$ Variabeln $x_2, \cdots, x_n$ ist.}

\Pg{59}2. \emph{Ist $D_1$ die Determinante von $R$, so ist}
\FA{0-87}\[D = \alpha_{11}D_1. \tag{87}\]

3. \emph{Für alle $n \geq 1$ ist $D > 0$.}

\textbf{Beweis:} Weil $Q$ definit ist, ist $\alpha_{11} > 0$; denn wäre $\alpha_{11} \leq 0$, so wäre $Q \leq 0$ für das Wertsystem $x_1 = 1, x_2 = \cdots = x_n = 0$. Im Falle $n = 1$ ist damit wegen $D = \alpha_{11}$ die (einzige) Behauptung $D > 0$ bewiesen. Es sei also jetzt $n > 1$.

1. Der Ausdruck
\[Q(x_1, \cdots, x_n) - \frac{1}{\alpha_{11}}\left(\alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n\right)^2\]
ist, wie die Betrachtung der Glieder mit $x_1^2$, $x_1x_2, \cdots, x_1x_n$ zeigt, von $x_1$ frei, also von der Gestalt
\[R(x_2, \cdots, x_n) = \sum\limits_{k,l=2}^{n} \beta_{kl}x_kx_l, \qquad \beta_{kl} = \beta_{lk},\]
wo übrigens
\FA{0-88}\[\beta_{kl} = \alpha_{kl} - \frac{\alpha_{1k}\alpha_{1l}}{\alpha_{11}} \tag{88}\]
ist. Wäre die quadratische Form $R$ von $x_2, \cdots, x_n$ nicht definit, so gäbe es ein Wertsystem nicht sämtlich verschwindender $x_2, \cdots, x_n$, so daß $R \leq 0$ wäre. Würde hierzu $x_1$ aus
\[\alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n = 0\]
bestimmt, so wäre $Q \leq 0$ in dem betreffenden Punkte $x_1, x_2, \cdots, x_n$, gegen die Annahme.

2. Wenn allgemein eine quadratische Form
\[T(y_1, \cdots, y_n) = \sum\limits_{k,l=1}^{n} \gamma_{kl}y_ky_l \qquad (\gamma_{kl} = \gamma_{lk})\]
durch die lineare Substitution
\[y_k = \sum\limits_{l=1}^{n} \mu_{kl}x_l \qquad (1 \leq k \leq n)\]
in
\[U(x_1, \cdots, x_n) = \sum\limits_{k,l} \eta_{kl}x_kx_l \qquad (\eta_{kl} = \eta_{lk})\]
übergeht, so gilt für die Matrizen ($k$ Zeile, $l$ Spalte)
\FA{0-89}\[(\eta_{kl}) = (\mu_{lk})(\gamma_{kl})(\mu_{kl}), \tag{89}\]
wie aus
\[T(y_1, \cdots, y_n) = \sum\limits_{q,r} \gamma_{qr}y_qy_r = \sum\limits_{q,r} \gamma_{qr} \sum\limits_{k} \mu_{qk}x_k \sum\limits_{l} \mu_{rl}x_l = \sum\limits_{k,l} x_kx_l \sum\limits_{q,r} \mu_{qk}\gamma_{qr}\mu_{rl}\]
(wo $\sum\limits_{q,r} \mu_{qk}\gamma_{qr}\mu_{rl} = \sum\limits_{q,r} \mu_{qk}\gamma_{rq}\mu_{rl} = \sum\limits_{q,r} \mu_{rk}\gamma_{qr}\mu_{ql} = \sum\limits_{q,r} \mu_{ql}\gamma_{qr}\mu_{rk}$ ist) folgt.

\Pg{60}Da nun hier die Form
\[T(y_1, \cdots, y_n) = \frac{1}{\alpha_{11}}y_1^2 + R(y_2, \cdots, y_n)\]
die Determinante
\[\begin{vmatrix} \frac{1}{\alpha_{11}} & 0 & \cdots & 0 \\ 0 & \beta_{22} & \cdots & \beta_{2n} \\ \dots & \dots & \dots & \dots \\ 0 & \beta_{n2} & \cdots & \beta_{nn} \end{vmatrix} = \frac{1}{\alpha_{11}}D_1\]
hat und durch die Substitution
\[y_1 = \alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n, y_2 = x_2, \cdots, y_n = x_n\]
in $Q(x_1, \cdots, x_n)$ übergeht, ist nach \FR{0-89}{(89)}, wenn gleich die Determinanten der Matrizen genommen werden,
\[D = \alpha_{11}\frac{1}{\alpha_{11}}D_1\alpha_{11} = \alpha_{11}D_1.\]

3. Ist die Behauptung $D > 0$ für $n - 1$ schon bewiesen, so ist $D_1 > 0$, also nach \FR{0-87}{(87)}
\[D > 0.\]

\AtKey{\Here-th-t-145}\textbf{Satz 145:} \emph{Wenn $Q(x_1, \cdots, x_n)$ definit ist und $(A_{kl})$ die zu $(\alpha_{kl})$ inverse, eo ipso auch symmetrische Matrix bezeichnet, ist die Form der Determinante $D' = \frac{1}{D}$}
\[Q'(x_1, \cdots, x_n) = \sum\limits_{k,l} A_{kl}x_kx_l\]
\emph{auch definit, und $Q'(y_1, \cdots, y_n)$ geht durch die Substitution}
\FA{0-90}\[y_k = \sum\limits_{l} \alpha_{kl}x_l \tag{90}\]
\emph{in $Q(x_1, \cdots, x_n)$ über.}

\textbf{Beweis:} Die zweite Behauptung folgt wegen
\[(\alpha_{lk})(A_{kl})(\alpha_{kl}) = (\alpha_{lk}) = (\alpha_{kl})\]
aus \FR{0-89}{(89)}. Daher ist abgesehen von $y_1 = \cdots = y_n = 0$ stets $Q'(y_1, \cdots, y_n) > 0$, da sich sonst aus \FR{0-90}{(90)} ein vom Nullpunkt verschiedener Punkt $(x_l)$ mit $Q(x_1, \cdots, x_n) \leq 0$ ergeben würde; also ist $Q'(x_1, \cdots, x_n)$ definit.

\AtKey{\Here-th-d-41}\textbf{Definition 41:} \emph{Die Form $Q'$ des Satzes} \Go{\Here-th-t-145}{145} \emph{heißt zu $Q$ invers.}

\AtKey{\Here-th-t-146}\textbf{Satz 146:} \emph{Zu $Q'$ ist $Q$ invers.}
\[(Q')' = Q.\]

\textbf{Beweis:} Zur Matrix $(A_{kl})$ ist $(\alpha_{kl})$ invers.

\AtKey{\Here-th-t-147}\Pg{61}\textbf{Satz 147:} \emph{Wenn $R(x_2, \cdots, x_n)$ für $n > 1$ dieselbe Bedeutung wie im Satz \Go{\Here-th-t-144}{144} hat, und $R'(x_2, \cdots, x_n)$ hierzu invers ist, ist}
\FA{0-91}\[Q'(x_1, \cdots, x_n) = \frac{1}{\alpha_{11}} x_1^2 + R'(x_2 - \frac{\alpha_{12}}{\alpha_{11}} x_1, \cdots, x_n - \frac{\alpha_{1n}}{\alpha_{11}} x_1). \tag{91}\]

\textbf{Beweis:} Führt man in
\[\frac{1}{\alpha_{11}} y_1^2 + R'(y_2 - \frac{\alpha_{12}}{\alpha_{11}} y_1, \cdots, y_n - \frac{\alpha_{1n}}{\alpha_{11}} y_1)\]
mittels \FR{0-90}{(90)} die $x_l$ ein, so geht diese Form wegen
\[y_k - \frac{\alpha_{1k}}{\alpha_{11}} y_1 = \sum\limits_{l=1}^{n} (\alpha_{kl} - \frac{\alpha_{1k}}{\alpha_{11}} \alpha_{1l}) x_l = \sum\limits_{l=2}^{n} (\alpha_{kl} - \frac{\alpha_{1k}}{\alpha_{11}} \alpha_{1l}) x_l = \sum\limits_{l=2}^{n} \beta_{kl} x_l \qquad (2 \leq k \leq n)\]
(siehe \FR{0-88}{(88)}) über in
\[\frac{1}{\alpha_{11}} (\alpha_{11} x_1 + \cdots + \alpha_{1n} x_n)^2 + R' \left( \sum\limits_{l=2}^{n} \beta_{2l} x_l, \cdots, \sum\limits_{l=2}^{n} \beta_{nl} x_l \right),\]
was nach Satz \Go{\Here-th-t-145}{145}
\[= \frac{1}{\alpha_{11}} (\alpha_{11} x_1 + \cdots + \alpha_{1n} x_n)^2 + R(x_2, \cdots, x_n) = Q(x_1, \cdots, x_n)\]
ist; nach Satz \Go{\Here-th-t-145}{145} ist also die rechte Seite von \FR{0-91}{(91)} die inverse Form zu $Q(x_1, \cdots, x_n)$.

\AtKey{\Here-th-t-148}\textbf{Satz 148:} \emph{Ist $Q$ definit, so gibt es eine nur von den $\alpha_{kl}$ abhängige positive Größe $\eta$, so daß stets}
\[Q(x_1, \cdots, x_n) \geq \eta (x_1^2 + \cdots + x_n^2)\]
\emph{ist.}

\textbf{Beweis:} Wird dieser (für $n = 1$ triviale) Satz im Falle $n > 1$ für $n - 1$ als bewiesen angenommen, so ist nach \FR{0-86}{(86)}
\[Q(x_1, \cdots, x_n) \geq R(x_2, \cdots, x_n) \geq \eta_1 (x_2^2 + \cdots + x_n^2) \geq \eta_1 x_n^2,\]
wo das positive $\eta_1$ nur von den $\alpha_{kl}$ abhängt. Da die Variable $x_n$ keinen Vorrang vor den anderen hat, gibt es ein nur von den $\alpha_{kl}$ abhängiges $\eta_2 > 0$, so daß für $1 \leq k \leq n$
\[Q(x_1, \cdots, x_n) \geq \eta_2 x_k^2\]
ist, also
\[Q(x_1, \cdots, x_n) \geq \frac{1}{n} (\eta_2 x_1^2 + \cdots + \eta_2 x_n^2) = \frac{\eta_2}{n} (x_1^2 + \cdots + x_n^2) = \eta (x_1^2 + \cdots + x_n^2).\]

\AtKey{\Here-th-t-149}\textbf{Satz 149:} \emph{Es sei $Q(x_1, \cdots, x_n)$ definit; es seien $\gamma_1, \cdots, \gamma_n, \delta_1, \cdots, \delta_n$ beliebige komplexe Konstanten. Dann ist die über alle Gitterpunkte des $n$dimensionalen Raumes erstreckte Reihe}
\[\sum\limits_{x_1, \cdots, x_n = -\infty}^{\infty} e^{-\pi Q(x_1 + \gamma_1, \cdots, x_n + \gamma_n) + 2\pi i (\delta_1 x_1 + \cdots + \delta_n x_n)} = \vartheta(\gamma, \delta; Q)\]
\emph{absolut konvergent.}

\Pg{62}\textbf{Beweis:} Es ist\footnote{Es bedeutet $\mathfrak{R}z$ den reellen Teil $u$ der komplexen Zahl $z = u + vi$.} $|e^z| = e^{\mathfrak{R}z}$; der Exponent des allgemeinen Gliedes der Reihe hat die Gestalt $-\pi Q(x_1, \cdots, x_n) + \varepsilon_1 x_1 + \cdots + \varepsilon_n x_n + \varepsilon$, wo $\varepsilon_1, \cdots, \varepsilon_n, \varepsilon$ nur von den $\alpha$, $\gamma$, $\delta$, nicht von den $x$ abhängen; sein reeller Teil $-\pi Q(x_1, \cdots, x_n) + \mathfrak{R}\varepsilon_1 \cdot x_1 + \cdots + \mathfrak{R}\varepsilon_n \cdot x_n + \mathfrak{R}\varepsilon$ ist nach Satz \Go{\Here-th-t-148}{148}
\[\leq -\pi \eta (x_1^2 + \cdots + x_n^2) + \mathfrak{R}\varepsilon_1 \cdot x_1 + \cdots + \mathfrak{R}\varepsilon_n \cdot x_n + \mathfrak{R}\varepsilon,\]
und die Reihe
\[\sum\limits_{x = -\infty}^{\infty} e^{-\pi \eta x^2 + \varrho x}\]
($\varrho$ reell) konvergiert, da für alle hinreichend großen $|x|$
\[-\pi \eta x^2 + \varrho x < -|x|\]
ist, und die geometrische Reihe $\sum\limits_{x=0}^{\infty} e^{-x}$ konvergiert.

\AtKey{\Here-th-t-150}\textbf{Satz 150:} \emph{Es ist}
\FA{0-92}\[\vartheta(0, \delta; Q) = \frac{1}{\sqrt{D}} \vartheta(\delta, 0; Q'), \tag{92}\]
\emph{wo $D$ die Determinante von $Q$, $Q'$ die inverse Form ist.}

\textbf{Vorbemerkung:} Ich brauche diesen Satz nur für $\delta_1 = \cdots = \delta_n = 0$; für den Induktionsbeweis ist aber die Einführung der $\delta$ nützlich.

\textbf{Beweis:} 1. Es sei $n = 1$. Ich knüpfe an die Formel
\FA{0-93}\[\sum\limits_{m = -\infty}^{\infty} e^{-m^2 \pi y - 2m\pi\alpha y} = \frac{1}{\sqrt{y}} e^{\pi \alpha^2 y} \sum\limits_{m = -\infty}^{\infty} e^{-m^2 \frac{\pi}{y} - 2m\pi i\alpha} \tag{93}\]
\FA{0-94}\[= \frac{1}{\sqrt{y}} \sum\limits_{m = -\infty}^{\infty} e^{\pi y \left(\alpha - \frac{mi}{y}\right)^2} \tag{94}\]
für $y > 0$, $\alpha \gtreqless 0$ an. Wegen des Beweises von \FR{0-93}{(93)} berufe ich mich auf S. 277--280 meines \emph{Handbuchs der Lehre von der Verteilung der Primzahlen}, wo ich hierfür nach Landsberg eine von dem sonstigen Inhalt dieses Buches völlig unabhängige Begründung angegeben habe.

\FR{0-93}{(93)}, d. h. \FR{0-94}{(94)} gilt infolgedessen auch für komplexes $\alpha$ und $y > 0$; denn bei festem $y > 0$ ist das allgemeine Glied beider Summen in \FR{0-93}{(93)} eine ganze Funktion von $\alpha$, und in jedem festen Kreise $|\alpha| < c$ der $\alpha$-Ebene sind beide Reihen in \FR{0-93}{(93)} gleichmäßig konvergent; denn für $|m| > M$, wo $M = M(y, c)$ von $\alpha$ frei ist, ist der reelle Teil des Exponenten links $< -|m|$, rechts desgleichen $< -|m|$.

\Pg{63}In \FR{0-94}{(94)} setze ich $y = \alpha_{11}$, $\alpha = -\frac{i}{\alpha_{11}} \delta_1$, $m = x_1$. Dann erhalte ich
\FA{0-95}\[\begin{aligned} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\pi \alpha_{11} x_1^2 + 2\pi i \delta_1 x_1} &= \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{\pi \alpha_{11} \left(-\frac{i}{\alpha_{11}} \delta_1 - \frac{x_1 i}{\alpha_{11}}\right)^2} \\ &= \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1)^2}, \end{aligned} \tag{95}\]
d. h. wegen $Q'(x_1) = \frac{1}{\alpha_{11}} x_1^2$ die Behauptung \FR{0-92}{(92)}.

2. Es sei $n > 1$. Für $n - 1$ nehme ich den Satz als bewiesen an. Ich summiere zunächst nach $x_1$, beachte, daß nach \FR{0-86}{(86)}
\[Q(0, x_2, \cdots, x_n) = \frac{1}{\alpha_{11}} (\alpha_{12} x_2 + \cdots + \alpha_{1n} x_n)^2 + R(x_2, \cdots, x_n)\]
ist, setze kurz
\[\alpha_{12} x_2 + \cdots + \alpha_{1n} x_n = L\]
und erhalte
\FA{0-96}\[\begin{aligned} \vartheta(0, \delta; Q) &= \sum\limits_{x_1, \cdots, x_n = -\infty}^{\infty} e^{-\pi Q(x_1, \cdots, x_n) + 2\pi i (\delta_1 x_1 + \cdots + \delta_n x_n)} \\ &= \sum\limits_{x_2, \cdots, x_n = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} L^2 - \pi R(x_2, \cdots, x_n) + 2\pi i (\delta_2 x_2 + \cdots + \delta_n x_n)} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\pi \alpha_{11} x_1^2 - 2\pi L x_1 + 2\pi i \delta_1 x_1}. \end{aligned} \tag{96}\]
Die innere Summe (wo $x_2, \cdots, x_n$ als Parameter gelten) ist eine Thetareihe $\vartheta(0, \delta_1 + Li; U)$, bezogen auf die Form $U = \alpha_{11} x_1^2$, also nach \FR{0-95}{(95)}
\[= \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1 + Li)^2}.\]
Setzt man dies in \FR{0-96}{(96)} ein, so ist die entstehende $n$fach unendliche Reihe absolut konvergent, da der reelle Teil der quadratischen Glieder im Exponenten
\[-\frac{\pi}{\alpha_{11}} L^2 - \pi R(x_2, \cdots, x_n) - \frac{\pi}{\alpha_{11}} x_1^2 + \frac{\pi}{\alpha_{11}} L^2 = -\pi \left( \frac{1}{\alpha_{11}} x_1^2 + R(x_2, \cdots, x_n) \right)\]
gleich $-1$ mal einer definiten Form der $n$ Variabeln ist. Ich darf also erst nach $x_2, \cdots, x_n$, dann nach $x_1$ summieren und erhalte
\[\vartheta(0, \delta; Q) = \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1)^2} \sum\limits_{x_2, \cdots, x_n = -\infty}^{\infty} e^{-\pi R(x_2, \cdots, x_n) + 2\pi i (\delta_2 x_2 + \cdots + \delta_n x_n) - \frac{2\pi i}{\alpha_{11}} (x_1 + \delta_1) L}.\]
Bei festem $x_1$ ist jetzt die innere $(n - 1)$fache Summe eine $\vartheta$-Reihe, bezogen auf die quadratische Form $R$, nämlich
\[\vartheta \left( 0, \delta_k - \frac{x_1 + \delta_1}{\alpha_{11}} \alpha_{1k}; R \right) \qquad (k = 2, \cdots, n);\]
\Pg{64}nach dem als bewiesen Angenommenen, und weil $R$ nach \FR{0-87}{(87)} die Determinante $\frac{D}{\alpha_{11}}$ hat, ist die innere Summe
\[= \frac{\sqrt{\alpha_{11}}}{\sqrt{D}} \sum\limits_{x_2, \cdots, x_n = -\infty}^{\infty} e^{-\pi R' \left( x_k + \delta_k - \frac{x_1 + \delta_1}{\alpha_{11}} \alpha_{1k} \right)}.\]

Um die Behauptung \FR{0-92}{(92)} zu beweisen, genügt es also, identisch in $x_1, \cdots, x_n$
\[-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1)^2 - \pi R' \left( x_k + \delta_k - \frac{x_1 + \delta_1}{\alpha_{11}} \alpha_{1k} \right) = -\pi Q'(x_k + \delta_k),\]
d. h. identisch in $x_1, \cdots, x_n$
\FA{0-97}\[\frac{1}{\alpha_{11}} x_1^2 + R' \left( x_k - \frac{x_1}{\alpha_{11}} \alpha_{1k} \right) = Q'(x_k) \tag{97}\]
zu verifizieren (wo $x_k$ links die Gesamtheit der Variabeln $x_2, \cdots, x_n$, rechts $x_1, \cdots, x_n$ bezeichnet). Und \FR{0-97}{(97)} ist nach Satz \Go{\Here-th-t-147}{147} wahr.

\setcounter{footnote}{0}\PaperStart{13}{§ 12. Die Heckesche Thetaformel}
\SecTitle{§~12.}{Die Heckesche \Example{43}Thetaformel.}

\AtKey{\Here-th-d-42}\textbf{Definition 42:} \emph{In unserem Körper sei $\alpha_1, \cdots, \alpha_n$ ein System von $n$ linear unabhängigen Zahlen. Es werde}
\[c = \frac{1}{\sqrt[n]{|\Delta(\alpha_1, \cdots, \alpha_n)|}}\]
\emph{gesetzt. Es seien (bei der aus \Go{\Here-10}{§ 9} geläufigen Bedeutung des $r$ und jener Anordnung der konjugierten $\vartheta_k$) $\tau_1, \cdots, \tau_{r+1}$ unabhängige positive Parameter und (im Falle $r + 1 < n$) jede der Variabeln $\tau_{r+2}, \cdots, \tau_n$ gleich dem betreffenden $\tau_k$ des „konjugiert komplexen“ $\vartheta_k$. Es werde}
\[\sum\limits_{x_1, \cdots, x_n = -\infty}^{\infty} e^{-\pi c \sum\limits_{k=1}^{n} \tau_k |\alpha_1^{(k)} x_1 + \cdots + \alpha_n^{(k)} x_n|^2} = \Theta(\tau; \alpha)\]
\emph{gesetzt; dies ist offenbar eine Thetareihe $\vartheta(0, 0; Q)$, bezogen auf die quadratische Form ($\bar{\eta}$ bedeute die zu $\eta$ „konjugiert komplexe“ Zahl)}
\[\sum\limits_{k=1}^{n} c \tau_k (\alpha_1^{(k)} x_1 + \cdots + \alpha_n^{(k)} x_n) (\overline{\alpha_1^{(k)}} x_1 + \cdots + \overline{\alpha_n^{(k)}} x_n) = Q(x_1, \cdots, x_n),\]
\emph{welche definit ist, da $Q \geq 0$ ist und aus $Q = 0$ folgt:}
\[\begin{gathered} \alpha_1^{(k)} x_1 + \cdots + \alpha_n^{(k)} x_n = 0 \qquad (1 \leq k \leq n), \\ x_1 = \cdots = x_n = 0. \end{gathered}\]

\AtKey{\Here-th-t-151}\Pg{65}\textbf{Satz 151:} \emph{Ist $q \gtrless 0$ rational, so ist}
\[\Theta(\tau;\, q\alpha) = \Theta(\tau;\, \alpha).\]

\textbf{Beweis:} Dem $c$ entspricht beim System $q\alpha_1, \cdots, q\alpha_n$
\[\frac{1}{\sqrt[n]{|\Delta(q\alpha_1, \cdots, q\alpha_n)|}} = \frac{1}{\sqrt[n]{q^{2n}\,|\Delta(\alpha_1, \cdots, \alpha_n)|}} = \frac{c}{q^2},\]
und es ist
\[\begin{aligned} \frac{c}{q^2}\,|(q\alpha_1)^{(k)}x_1 + \cdots + (q\alpha_n)^{(k)}x_n|^2 &= \frac{c}{q^2}\,|q\alpha_1^{(k)}x_1 + \cdots + q\alpha_n^{(k)}x_n|^2 \\ &= c\,|\alpha_1^{(k)}x_1 + \cdots + \alpha_n^{(k)}x_n|^2. \end{aligned}\]

\AtKey{\Here-th-t-152}\textbf{Satz 152:} \emph{Ist $\mathfrak{a}$ ein Ideal, $\alpha_1, \cdots, \alpha_n$ eine Basis von $\mathfrak{a}$, so ist $\Theta(\tau;\, \alpha)$ von der Basis des Ideals unabhängig.}

\textbf{Beweis:} Es ist hier
\[\Theta(\tau;\, \alpha) = \sum\limits_{\xi} e^{-\pi c \sum\limits_{k=1}^{n} \tau_k |\xi^{(k)}|^2},\]
wo über alle Zahlen $\xi$ des Ideals $\mathfrak{a}$ summiert wird, und $c$ ist nach Satz \Go{\Here-th-t-101}{101} von der Wahl der Basis unabhängig.

\AtKey{\Here-th-t-153}\textbf{Satz 153:} \emph{Ist $\alpha_1, \cdots, \alpha_n$ ein beliebiges System von $n$ linear unabhängigen Zahlen des Körpers und $\Alpha_1, \cdots, \Alpha_n$ das hierzu komplementäre System, ist also das bei der Definition von $\Theta(\tau;\, \Alpha)$ vorkommende}
\[c' = \frac{1}{\sqrt[n]{|\Delta(\Alpha_1, \cdots, \Alpha_n)|}} = \sqrt[n]{|\Delta(\alpha_1, \cdots, \alpha_n)|} = \frac{1}{c}\]
\emph{nach} \FR{0-55}{(55)}\emph{, so ist}
\FA{0-98}\[\Theta(\tau;\, \alpha) = \frac{1}{\sqrt{\tau_1 \tau_2 \cdots \tau_n}}\, \Theta\left(\frac{1}{\tau};\, \Alpha\right). \tag{98}\]

\textbf{Beweis:} Nach \FR{0-92}{(92)} ist
\FA{0-99}\[\Theta(\tau;\, \alpha) = \vartheta(0,\, 0;\, Q) = \frac{1}{\sqrt{D}}\,\vartheta(0,\, 0;\, Q'), \tag{99}\]
und ich werde $D$ und $Q'$ ausrechnen. Es ist
\[Q = \sum\limits_{k} c\tau_k \sum\limits_{l} \alpha_l^{(k)} x_l \sum\limits_{m} \overline{\alpha_m^{(k)}} x_m = \sum\limits_{l,m} \alpha_{lm} x_l x_m,\]
wo
\FA{0-100}\[\alpha_{lm} = \sum\limits_{k} c\tau_k \alpha_l^{(k)} \overline{\alpha_m^{(k)}} \tag{100}\]
ist. (Dies stimmt auch in Hinsicht auf die Wertepaare $l \gtrless m$; dazu ist zu verifizieren, daß die rechte Seite von \FR{0-100}{(100)} sich bei der Vertauschung von $l$ mit $m$ nicht ändert; dies folgt daraus, daß für zwei „konjugiert-komplexen“ $\vartheta_{k_1}$, $\vartheta_{k_2}$ entsprechende Indizes einerseits $\tau_{k_1} = \tau_{k_2}$, andererseits
\[\alpha_l^{(k_1)} \overline{\alpha_m^{(k_1)}} = \overline{\alpha_l^{(k_2)}} \alpha_m^{(k_2)} = \alpha_m^{(k_2)} \overline{\alpha_l^{(k_2)}}\]
ist.)

\Pg{66}Nach \FR{0-100}{(100)} ist
\FA{0-101}\[(\alpha_{lm})=(\sum\limits_{j,k}\alpha_l^{(j)}e_{jk}c\tau_j\overline{\alpha_m^{(k)}})=(\alpha_l^{(m)})\,(e_{lm}c\tau_l)\,(\overline{\alpha_m^{(l)}}),\tag{101}\]
also
\[\begin{gathered}(A_{lm})=(\alpha_{lm})^{-1}=(\overline{\alpha_m^{(l)}})^{-1}(e_{lm}c\tau\ )^{-1}\Sic{4}(\alpha_l^{(m)})^{-1}=(\overline{A_l^{(m)}})\left(e_{lm}\frac{1}{c\tau_l}\right)(A_m^{(l)})\\ =\left(\sum\limits_{j,k}\overline{A_l^{(j)}}e_{jk}\frac{1}{c\tau_j}A_m^{(k)}\right)=\left(\sum\limits_{k}\overline{A_l^{(k)}}\frac{1}{c\tau_k}A_m^{(k)}\right)=\left(\sum\limits_{k}\frac{1}{c\tau_k}A_m^{(k)}\overline{A_l^{(k)}}\right),\\ A_{lm}=A_{ml}=\sum\limits_{k}c'\frac{1}{\tau_k}A_l^{(k)}\overline{A_m^{(k)}},\end{gathered}\]
also nach \FR{0-100}{(100)}
\FA{0-102}\[Q'=\sum\limits_{k}c'\frac{1}{\tau_k}\left|\sum\limits_{l}A_l^{(k)}x_l\right|^2.\tag{102}\]

Ferner ist wegen \FR{0-101}{(101)}
\FA{0-103}\[\begin{aligned}D&=|\alpha_{lm}|=|\alpha_l^{(m)}|\cdot|e_{lm}c\tau_l|\cdot|\overline{\alpha_m^{(l)}}|=|\alpha_l^{(m)}|\cdot c^n\tau_1\cdots\tau_n\cdot|\overline{\alpha_l^{(m)}}|\\ &=c^n\tau_1\cdots\tau_n||\alpha_l^{(m)}||^2=\frac{1}{|\Delta(\alpha_1,\cdots,\alpha_n)|}\tau_1\cdots\tau_n|\Delta(\alpha_1,\cdots,\alpha_n)|=\tau_1\cdots\tau_n.\end{aligned}\tag{103}\]

Aus \FR{0-99}{(99)}, \FR{0-102}{(102)}, \FR{0-103}{(103)} folgt die Behauptung \FR{0-98}{(98)}.

\setcounter{footnote}{0}\PaperStart{14}{§ 13. Die Heckesche Funktionalgleichung für ζ(s;K) und ζ(s)}
\SecTitle{§~13.}{Die Heckesche Funktionalgleichung für $\zeta(s;\,\mathfrak{K})$ und $\zeta(s)$.}

\AtKey{\Here-th-t-154}\textbf{Satz 154:} 1. \emph{Für jede Idealklasse $\mathfrak{K}$ ist $\zeta(s;\,\mathfrak{K})$ in der ganzen Ebene regulär bis auf den Pol erster Ordnung $s=1$.}

\emph{2. Das Residuum $\lambda$ in diesem Pol ist von der Klasse $\mathfrak{K}$ unabhängig; es ist nämlich}
\[\lambda=\frac{2^n\pi^{r_2}M}{w\,d_{r+1}\sqrt{|\Delta|}},\]
\emph{wo $M$ und $w$ dieselbe Bedeutung wie im Satz \Go{\Here-th-t-139}{139} und \Go{\Here-th-t-137}{137} haben.}

\emph{3. Wird die nur vom Körper abhängige positive Zahl}
\[2^{-r_2}\pi^{-\frac{n}{2}}\sqrt{|\Delta|}=A\]
\emph{und}
\FA{0-104}\[A^s\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}(\Gamma(s))^{r_2}\,\zeta(s;\,\mathfrak{K})=\Phi(s;\,\mathfrak{K})\tag{104}\]
\emph{gesetzt, so ist $\Phi(s;\,\mathfrak{K})$ bis auf Pole erster Ordnung in $s=0$ und $s=1$ überall regulär und}
\FA{0-105}\[\Phi(s;\,\mathfrak{K})=\Phi(1-s,\,\widehat{\mathfrak{K}}),\tag{105}\]
\emph{wo $\widehat{\mathfrak{K}}=((\mathfrak{K}^{-1})')^{-1}$ ist; also hat, weil $\Phi(s;\,\widehat{\mathfrak{K}})$ nach der Definition \FR{0-104}{(104)} für $s>1$ positiv ist, mit Rücksicht auf die Pole erster Ordnung $0,\,-1,\,-2,\cdots$} \Pg{67}\emph{von $\Gamma(s)$ und $0,\,-2,\,-4,\cdots$ von $\Gamma\left(\frac{s}{2}\right)$ die Funktion $\zeta(s;\,\mathfrak{K})$ im Punkte $0$ eine \Example{34}Nullstelle $r_1+r_2-1=r$ter Ordnung (d. h. im Falle $r=0$ keine Nullstelle); in den Punkten $-2,\,-4,\,-6,\cdots$ je eine Nullstelle der Ordnung $r_1+r_2=r+1$; in den Punkten $-1,\,-3,\,-5,\cdots$ je eine Nullstelle $r_2$ter Ordnung (d. h. im Falle $r_2=0$ keine); sonst für $s<0$ keine Nullstelle.}

\emph{4. In jedem festen Streifen $\sigma_1\leq\sigma\leq\sigma_2$ ist für $t\geq 1$ die Funktion $|\Phi(s;\,\mathfrak{K})|$ beschränkt.}

\textbf{Beweis:} Für $s>0$ ist
\[\Gamma(s)=\int\limits_0^\infty e^{-v}v^{s-1}dv,\]
also für $s>0$, $q>0$
\[\Gamma(s)=\int\limits_0^\infty e^{-qy}(qy)^{s-1}q\,dy,\]
\FA{0-106}\[\frac{\Gamma(s)}{q^s}=\int\limits_0^\infty e^{-qy}y^{s-1}dy=\int\limits_{-\infty}^\infty e^{-qe^z}e^{sz}dz.\tag{106}\]

Es werde, wenn $\alpha_1,\cdots,\alpha_n$ eine Basis eines Ideals $\mathfrak{a}$ der Klasse $\mathfrak{K}^{-1}$ ist,
\FA{0-107}\[c=\frac{1}{\sqrt[n]{|\Delta(\alpha_1,\cdots,\alpha_n)|}}=\frac{1}{\sqrt[n]{N\mathfrak{a}^2|\Delta|}}\tag{107}\]
gesetzt. Dann folgt aus \FR{0-106}{(106)}, $q=2\pi cg^2$ gesetzt, für $s>0$, $g>0$
\FA{0-108}\[\frac{(2\pi c)^{-s}\,\Gamma(s)}{g^{2s}}=\int\limits_{-\infty}^\infty e^{-2\pi cg^2e^z}e^{sz}dz.\tag{108}\]
Ferner folgt aus \FR{0-106}{(106)}, $q=\pi cg^2$ gesetzt und $\frac{s}{2}$ statt $s$ geschrieben, für $s>0$, $g>0$
\FA{0-109}\[\frac{(\pi c)^{-\frac{s}{2}}\,\Gamma\left(\frac{s}{2}\right)}{g^s}=\int\limits_{-\infty}^\infty e^{-\pi cg^2e^z}e^{\frac{s}{2}z}dz.\tag{109}\]

Nun ist nach Satz \Go{\Here-th-t-143}{143} für $s>1$
\FA{0-110}\[N\mathfrak{a}^{-s}\zeta(s;\,\mathfrak{K})=\sideset{}{'}\sum\limits_{\xi}\frac{1}{|N\xi|^s},\tag{110}\]
wo in $\xi=\alpha_1x_1+\cdots+\alpha_nx_n$ die $x_l$ $(1\leq l\leq n)$ Gitterpunkte des $n$ dimensionalen Raumes durchlaufen, aber nicht den Nullpunkt, und von jeder Schar solcher, bei denen die $\xi$ assoziiert sind, genau einen. Dabei ist zu beachten, daß für jedes $\xi\neq 0$ des Ideals und jede Einheit $\Eta$ die Zahl $\Eta\xi$ auch dem Ideal angehört, so daß, wenn $\Eta$ alle Einheiten, $\xi$ alle Zahlen von $\sideset{}{'}\sum$ durchläuft, $\Eta\xi$ alle Zahlen des Ideals $\mathfrak{a}$ außer $0$ durchläuft.

\Pg{68}Es werde nun für $k=1,\cdots,r_1$ die Formel \FR{0-109}{(109)} mit $g=|\xi^{(k)}|$, für $k=r_1+1,\cdots,r+1$ die Formel \FR{0-108}{(108)} mit $g=|\xi^{(k)}|$ angewendet; das gibt für $s>0$, $1\leq k\leq r+1$
\FA{0-111}\[\frac{(d_k\pi c)^{-\frac{d_ks}{2}}\,\Gamma\left(\frac{d_ks}{2}\right)}{|\xi^{(k)}|^{d_ks}}=\int\limits_{-\infty}^\infty e^{-d_k\pi c|\xi^{(k)}|^2e^z}e^{\frac{d_ks}{2}z}dz.\tag{111}\]
Diese $r+1$ Identitäten \FR{0-111}{(111)} multipliziere ich für $s>0$ und beachte \FR{0-59}{(59)}; schreibt man $r+1$ Integrationsvariable $z_1,\cdots,z_{r+1}$, so entsteht, da alle Elemente positiv sind, ein $(r+1)$faches Integral über den Raum der $z_1,\cdots,z_{r+1}$; es ist nämlich
\[\frac{2^{-r_2s}(\pi c)^{-\frac{ns}{2}}\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}(\Gamma(s))^{r_2}}{|N\xi|^s}=\int\limits_{-\infty}^\infty\cdots\int\limits_{-\infty}^\infty e^{-\pi c\sum\limits_{k=1}^{r+1}d_k|\xi^{(k)}|^2e^{z_k}}e^{\frac{s}{2}\sum\limits_{k=1}^{r+1}d_kz_k}dz_1\cdots dz_{r+1}.\]

Dies summiere ich für $s>1$ über alle in \FR{0-110}{(110)} vorkommenden $\xi$. Da die Reihe rechts in \FR{0-110}{(110)} konvergiert, so konvergiert die entstehende Summe
\[\sideset{}{'}\sum\limits_{\xi}\int\limits_{-\infty}^\infty\cdots\int\limits_{-\infty}^\infty=\sideset{}{'}\sum\limits_{\xi}\sum\limits_{j_1,\cdots,j_{r+1}=-\infty}^\infty\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_{r+1}}^{j_{r+1}+1},\]
und dies ist
\[=\sum\limits_{j_1,\cdots,j_{r+1}}\sideset{}{'}\sum\limits_{\xi}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_{r+1}}^{j_{r+1}+1},\]
weil jeder Summand positiv ist. Ich behaupte nun, daß für jedes feste System $j_1,\cdots,j_{r+1}$ die Summation über $\xi$ mit der Integration über den Würfel des $z$-Raumes vertauscht werden kann; hierzu genügt es, die gleichmäßige Konvergenz von
\[\sideset{}{'}\sum\limits_{\xi}e^{-\pi c\sum\limits_{k=1}^{r+1}d_k|\xi^{(k)}|^2e^{z_k}}\]
in jenem Würfel festzustellen, und diese folgt daraus, daß für jedes $q>0$ die Reihe
\[\sideset{}{'}\sum\limits_{\xi}e^{-q\sum\limits_{k=1}^{r+1}|\xi^{(k)}|^2}\]
konvergiert. Der ganze Ausdruck verwandelt sich dadurch in
\[\sum\limits_{j_1,\cdots,j_{r+1}}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_{r+1}}^{j_{r+1}+1}\sideset{}{'}\sum\limits_{\xi},\]
\Pg{69}und dies ist gleich dem Integral von $\sideset{}{'}\sum\limits_{\xi}$ über den $z$-Raum, da ja $\sideset{}{'}\sum\limits_{\xi}$ positiv ist. Also ergibt sich
\FA{0-112}\[\begin{gathered}N\mathfrak{a}^{-s}\zeta(s;\,\mathfrak{K})\,2^{-r_2s}(\pi c)^{-\frac{ns}{2}}\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}(\Gamma(s))^{r_2}\\ =\int\limits_{-\infty}^\infty\cdots\int\limits_{-\infty}^\infty e^{\frac{s}{2}\sum\limits_{k=1}^{r+1}d_kz_k}\sideset{}{'}\sum\limits_{\xi}e^{-\pi c\sum\limits_{k=1}^{r+1}d_ke^{z_k}|\xi^{(k)}|^2}dz_1\cdots dz_{r+1};\end{gathered}\tag{112}\]
und zugleich hat sich der Integrand in \FR{0-112}{(112)} als stetige Funktion aller Variabeln $z$ herausgestellt.

Die linke Seite ist nach \FR{0-104}{(104)} und \FR{0-107}{(107)} gleich $\Phi(s;\,\mathfrak{K})$; denn es ist
\[N\mathfrak{a}^{-1}2^{-r_2}(\pi c)^{-\frac{n}{2}}=N\mathfrak{a}^{-1}2^{-r_2}\pi^{-\frac{n}{2}}N\mathfrak{a}|\Delta|^{\frac{1}{2}}=2^{-r_2}\pi^{-\frac{n}{2}}|\Delta|^{\frac{1}{2}}=A.\]

Ich verstehe im Falle $r+1<n$ unter $z_{k'}$ mit $r+1<k'\leq n$ den Wert $z_k$, wo $\vartheta_k$ zu $\vartheta_{k'}$ „konjugiert komplex“ ist; dann ist $\sideset{}{'}\sum$ in \FR{0-112}{(112)} jedenfalls (mag $r+1<n$ oder $r+1=n$ sein)
\[=\sideset{}{'}\sum\limits_{\xi}e^{-\pi c\sum\limits_{k=1}^{n}e^{z_k}|\xi^{(k)}|^2};\]
die entsprechende, über alle $\xi$ des Ideals $\mathfrak{a}$ erstreckte Reihe ist genau das $\Theta(e^z;\,\alpha)$ der Definition \Go{\Here-th-d-42}{42}.

Statt $z_1,\cdots,z_{r+1}$ führe ich nun, wenn $\varepsilon_1,\cdots,\varepsilon_r$ für $r>0$ ein System von Grundeinheiten ist, $r+1$ neue Variable $v,\,y_1,\cdots,y_r$ durch die lineare Substitution
\FA{0-113}\[\left\{\begin{aligned}z_1&=v+2\log|\varepsilon_1^{(1)}|\,y_1+\cdots+2\log|\varepsilon_r^{(1)}|\,y_r,\\ \dots&\dots\\ z_{r+1}&=v+2\log|\varepsilon_1^{(r+1)}|\,y_1+\cdots+2\log|\varepsilon_r^{(r+1)}|\,y_r\end{aligned}\right.\tag{113}\]
ein, deren Determinante (die Funktionaldeterminante bei der Integraltransformation) nicht verschwindet, nämlich den Wert hat
\FA{0-114}\[\begin{gathered}\begin{vmatrix}1&2\log|\varepsilon_1^{(1)}|&\cdots&2\log|\varepsilon_r^{(1)}|\\ \dots&\dots&\dots&\dots\\ 1&2\log|\varepsilon_1^{(r)}|&\cdots&2\log|\varepsilon_r^{(r)}|\\ 1&2\log|\varepsilon_1^{(r+1)}|&\cdots&2\log|\varepsilon_r^{(r+1)}|\end{vmatrix}=\begin{vmatrix}1&2\log|\varepsilon_1^{(1)}|&\cdots&2\log|\varepsilon_r^{(1)}|\\ \dots&\dots&\dots&\dots\\ 1&2\log|\varepsilon_1^{(r)}|&\cdots&2\log|\varepsilon_r^{(r)}|\\ \frac{n}{d_{r+1}}&0&\cdots&0\end{vmatrix}\\ =\pm\frac{n2^r}{d_{r+1}}M.\end{gathered}\tag{114}\]
(Ich habe zur letzten Zeile $\frac{d_1}{d_{r+1}}$ mal der ersten, $\cdots$, $\frac{d_r}{d_{r+1}}$ mal der $r$ten addiert und
\FA{0-115}\[\sum\limits_{k=1}^{r+1}d_k\log|\varepsilon_l^{(k)}|=\log|N\varepsilon_l|=0\tag{115}\]
sowie die Definition von $M$ in Satz \Go{\Here-th-t-139}{139} beachtet.)

\Pg{70}Für $r=0$ bedeutet die Transformation \FR{0-113}{(113)} einfach $z_1=v$, und, wenn $M$ für $r=0$ den Wert 1 bedeutet, hat die Determinante auch den Wert \FR{0-114}{(114)}.

Bei Ausführung der Transformation (in beiden Fällen $r>0$ und $r=0$) ist noch
\[\sum\limits_{k=1}^{r+1}d_kz_k=nv\]
(infolge von \FR{0-115}{(115)}) und die Gültigkeit von
\[z_k=v+\sum\limits_{l=1}^{r}2\log|\varepsilon_l^{(k)}|y_l\]
für $1\leq k\leq n$ zu beachten; wird
\[\frac{n2^r}{d_{r+1}}M=N\]
gesetzt, so entsteht, indem das neue $(r+1)$fache Integral mit positivem Integranden einfach auf den neuen $(r+1)$ dimensionalen Raum erstreckt wird,
\[\Phi(s;\mathfrak{K})=N\int\limits_{-\infty}^{\infty}\int\limits_{-\infty}^{\infty}\cdots\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2y_l}}dv\,dy_1\cdots dy_r.\]
(Im Falle $r=0$ bedeutet in dem alsdann einfachen Integral $\prod\limits_{l=1}^{r}$ den Wert 1.)

Im Falle $r>0$ werde ich beweisen, daß für jedes feste $v$ der Integrand über den $r$ dimensionalen $y$-Raum integriert werden kann, daß die entstehende Funktion von $v$ stetig ist und von $-\infty$ bis $\infty$ mit dem Ergebnis $\frac{\Phi}{N}$ integriert werden kann. Es ist nämlich bei festem $\omega>0$ und festem $j$
\[\begin{aligned}\Phi(s;\mathfrak{K})&\geq N\int\limits_{j-1}^{j}\int\limits_{-\omega}^{\omega}\cdots\int\limits_{-\omega}^{\omega}e^{\frac{nsv}{2}}\sideset{}{'}\sum\limits_{\xi}dv\,dy_1\cdots dy_r\\&\geq Ne^{\frac{ns(j-1)}{2}}\int\limits_{-\omega}^{\omega}\cdots\int\limits_{-\omega}^{\omega}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^j\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2y_l}}dy_1\cdots dy_r;\end{aligned}\]
daher ist
\[\sum\limits_{j_1,\cdots,j_r=-\infty}^{\infty}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_r}^{j_r+1}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}}dy_1\cdots dy_r\]
für alle $v$ konvergent und zwar gleichmäßig für $j\leq v\leq j+1$, also auch für alle $v$ stetig. Folglich ist bei festem $j$ \Pg{71}
\[\begin{aligned}{}&\int\limits_{j}^{j+1}e^{\frac{nsv}{2}}dv\sum\limits_{j_1,\cdots,j_r=-\infty}^{\infty}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_r}^{j_r+1}\sideset{}{'}\sum\limits_{\xi}dy_1\cdots dy_r\\&=\sum\limits_{j_1,\cdots,j_r=-\infty}^{\infty}\int\limits_{j}^{j+1}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_r}^{j_r+1}e^{\frac{nsv}{2}}\sideset{}{'}\sum\limits_{\xi}dv\,dy_1\cdots dy_r.\end{aligned}\]
Die Summe des letzten Ausdrucks über alle ganzen rationalen $j$ ist $\frac{1}{N}\Phi(s;\mathfrak{K})$; daher ist
\[\Phi(s;\mathfrak{K})=N\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\int\limits_{-\infty}^{\infty}\cdots\int\limits_{-\infty}^{\infty}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2y_l}}dy_1\cdots dy_r.\]
(Im Falle $r=0$ tritt an Stelle des $r$fachen inneren Integrals einfach $\sideset{}{'}\sum$.)

Nun ist im Falle $r>0$ das $r$fache innere Integral von der Gestalt
\[\int\limits_{-\infty}^{\infty}\cdots\int\limits_{-\infty}^{\infty}f(y_1,\cdots,y_r)dy_1\cdots dy_r=\sum\limits_{a_1,\cdots,a_r=-\infty}^{\infty}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}f(a_1+\eta_1,\cdots,a_r+\eta_r)d\eta_1\cdots d\eta_r;\]
hierin ist
\[f(a_1+\eta_1,\cdots,a_r+\eta_r)=\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}\left|\xi^{(k)}\prod\limits_{l=1}^{r}(\varepsilon_l^{(k)})^{a_l}\right|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2\eta_l}};\]
$\xi^{(k)}\prod\limits_{l=1}^{r}(\varepsilon_l^{(k)})^{a_l}$ ist $\left(\xi\prod\limits_{l=1}^{r}\varepsilon_l^{a_l}\right)^{(k)}$, und $\xi\varrho\prod\limits_{l=1}^{r}\varepsilon_l^{a_l}$ stellt nach Satz \Go{\Here-th-t-137}{137} und Definition \Go{\Here-th-d-39}{39}, wenn die $a$ unabhängig von $-\infty$ bis $+\infty$ laufen, $\varrho$ die $w$ Einheitswurzeln des Körpers und $\xi$ die in $\sideset{}{'}\sum$ vorkommenden Zahlen durchläuft, alle Zahlen $\neq 0$ des Ideals $\mathfrak{a}$ dar. Also ist, da $|\varrho^{(k)}|=1$ ist,
\[1+w\sum\limits_{a_1,\cdots,a_r}f(a_1+\eta_1,\cdots,a_r+\eta_r)=\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2\eta_l}},\]
über alle Zahlen $\xi$ des Ideals erstreckt, also nach Definition \Go{\Here-th-d-42}{42}
\[=\Theta\left(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha\right).\]
Für jeden festen Wert von $v$ besitzt also $\sum\limits_{a_1,\cdots,a_r}f(a_1+\eta_1,\cdots,a_r+\eta_r)$ im $\eta$-Würfel eine von den $\eta$ freie Majorante $\sum\limits_{\xi}e^{-q\sum\limits_{k=1}^{n}|\xi^{(k)}|^2}$, ist also eine stetige Funktion der $\eta$ und über den $\eta$-Würfel gliedweise integrierbar. \Pg{72}Daher ist
\[\Phi(s;\mathfrak{K})=\frac{N}{w}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)d\eta_1\cdots d\eta_r.\]

Ich behaupte, daß die Integration über $v$ mit der Integration über den $\eta$-Würfel vertauscht werden kann. Hierzu genügt es offenbar zu zeigen, daß
\[\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}(\Theta-1)\,dv\]
gleichmäßig im $\eta$-Würfel konvergiert und stetig ist. In der Tat sei $e^b$ größer als jede der $2rn$ Zahlen $|\varepsilon_l^{(k)}|$ und $\frac{1}{|\varepsilon_l^{(k)}|}$ gewählt; dann liegt $\Theta\left(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha\right)-1$ zwischen $\Theta(e^{v+rb};\alpha)-1$ und $\Theta(e^{v-rb};\alpha)-1$. Nach dem obigen ist
\[\begin{aligned}\Phi(s;\mathfrak{K})&>\frac{N}{w}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\,(\Theta(e^{v+rb};\alpha)-1)\\&=\frac{N}{w}e^{-\frac{ns\cdot 2rb}{2}}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\,(\Theta(e^{v-rb};\alpha)-1);\end{aligned}\]
also konvergiert
\[\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\]
gleichmäßig im $\eta$-Würfel und ist dort stetig (gleichwie, was wir später brauchen werden, das Teilintegral $\int\limits_{0}^{\infty}$). Der Ausdruck für $\Phi(s;\mathfrak{K})$ transformiert sich also in
\FA{0-116}\[\Phi(s;\mathfrak{K})=\frac{N}{w}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}d\eta_1\cdots d\eta_r\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv.\tag{116}\]
(Für $r=0$ ist damit
\[\Phi(s;\mathfrak{K})=\frac{N}{w}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}(\Theta(e^v;\alpha)-1)dv\]
gemeint.)

Wird das innere Integral $\int\limits_{-\infty}^{\infty}$ im Moment kurz $I$ genannt, so zerlege ich
\[I=\int\limits_{0}^{\infty}+\int\limits_{-\infty}^{0};\]
\Pg{73}hierin ist, $v$ durch $-v$ ersetzt,
\[\begin{aligned}\int\limits_{-\infty}^{0}&=\int\limits_{0}^{\infty}e^{-\frac{nsv}{2}}\left(\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\\&=\int\limits_{0}^{\infty}e^{-\frac{nsv}{2}}\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)\,dv-\frac{2}{ns}\end{aligned}\]
wegen $s>1$.

Nun ist nach Satz \Go{\Here-th-t-153}{153}
\[\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)=e^{\frac{nv}{2}}\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{-2\eta_l};\Alpha);\]
ich schreibe alsbald (nach Satz \Go{\Here-th-t-151}{151}) $q\Alpha$ statt $\Alpha$, wo $q$ rational und so gewählt ist, daß $q\Alpha_1,\cdots,q\Alpha_n$ ganz sind, also nach Satz \Go{\Here-th-t-131}{131} Basis eines Ideals $\mathfrak{b}$ der Klasse $(\mathfrak{K}^{-1})'$ sind; wegen $s>1$ ist
\[\begin{aligned}{}&\int\limits_{0}^{\infty}e^{-\frac{nsv}{2}}\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)\,dv\\&=\int\limits_{0}^{\infty}e^{\frac{n(1-s)v}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{-2\eta_l};q\Alpha)-1\right)dv-\frac{2}{n(1-s)},\\&I=-\frac{2}{ns}-\frac{2}{n(1-s)}+\int\limits_{0}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\\&\quad+\int\limits_{0}^{\infty}e^{\frac{n(1-s)v}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{-2\eta_l};q\Alpha)-1\right)dv.\end{aligned}\]
Da die beiden ersten Summanden in Bezug auf die $\eta$ konstant sind, kann jeder der vier Summanden einzeln nach den $\eta$ weiterintegriert werden; man erhält somit aus \FR{0-116}{(116)}, wenn im Integral des vierten Summanden nachträglich $\eta_l$ durch $-\eta_l$ ersetzt wird,
\FA{0-117}\[\left\{\begin{aligned}{}&\Phi(s;\mathfrak{K})=-\frac{2N}{nw}\left(\frac{1}{s}+\frac{1}{1-s}\right)\\&+\frac{N}{w}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}d\eta_1\cdots d\eta_r\int\limits_{0}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\\&+\frac{N}{w}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}d\eta_1\cdots d\eta_r\int\limits_{0}^{\infty}e^{\frac{n(1-s)v}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};q\Alpha)-1\right)dv.\end{aligned}\right.\tag{117}\]

\Pg{74}Nun ist leicht zu konstatieren, daß die Integralausdrücke in der zweiten und dritten Zeile von \FR{0-117}{(117)} für alle komplexen $s$ konvergieren, und zwar in jedem Streifen $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig; d. h.
\FA{0-118}\[\int\limits_{-\frac{1}{2}}^{\frac{1}{2}} \cdots \int\limits_{-\frac{1}{2}}^{\frac{1}{2}} d\eta_1 \cdots d\eta_r \int\limits_{0}^{\omega} \tag{118}\]
strebt für $\omega \to \infty$ gleichmäßig gegen einen Grenzwert; so daß (da \FR{0-118}{(118)} bei festem $\omega > 0$ offenbar eine ganze Funktion von $s$ ist) die Ausdrücke in der zweiten und dritten Zeile ganze Funktionen von $s$ sind. Aus Symmetriegründen (da die $q\Alpha$ auch Basis eines Ideals sind) brauchen diese Konvergenzbehauptungen nur für den Ausdruck in der zweiten Zeile bewiesen zu werden; dieser konvergiert aber, wie wir wissen, für $s > 1$, also a fortiori für $s \leq 1$, da dann
\[e^{\frac{nsv}{2}} \leq e^{\frac{nv}{2}} \qquad (v \geq 0)\]
ist; ferner ist für $\sigma_1 \leq \sigma \leq \sigma_2$
\FA{0-119}\[\left| e^{\frac{nsv}{2}} \right| \leq e^{\frac{n\sigma_2 v}{2}} \qquad (v \geq 0), \tag{119}\]
womit eine von $s$ freie Majorante sich ergeben hat.

Also ist $\Phi(s; \mathfrak{K})$ bis auf die Pole erster Ordnung $s = 0$ und $s = 1$ regulär. Aus \FR{0-117}{(117)} und \FR{0-119}{(119)} folgt auch sofort die vierte Behauptung des Satzes \Go{\Here-th-t-154}{154}. Ferner folgt aus \FR{0-117}{(117)} die Behauptung \FR{0-105}{(105)}; denn, da $\alpha_1, \cdots, \alpha_n$ abgesehen von dem rationalen Faktor $\frac{1}{q}$ das Komplementärsystem zu $q\Alpha_1, \cdots, q\Alpha_n$ ist, ist die rechte Seite der für $\Phi(s; \widehat{\mathfrak{K}})$ aufgeschriebenen, aus \FR{0-117}{(117)} entstehenden Gleichung, wenn $s$ durch $1 - s$ ersetzt wird, genau die Funktion $\Phi(s; \mathfrak{K})$.

Aus der Definition \FR{0-104}{(104)} folgt schließlich
\[\zeta(s; \mathfrak{K}) = A^{-s} \left(\Gamma\left(\frac{s}{2}\right)\right)^{-r_1} (\Gamma(s))^{-r_2} \, \Phi(s; \mathfrak{K});\]
da sich der Pol $s = 0$ weghebt, ist somit $\zeta(s; \mathfrak{K})$ überall regulär bis auf den Pol erster Ordnung $s = 1$ mit dem Residuum
\[A^{-1} (\Gamma(\tfrac{1}{2}))^{-r_1} \frac{2N}{nw} = 2^{r_2} \pi^{\frac{n}{2}} |\Delta|^{-\frac{1}{2}} \pi^{-\frac{r_1}{2}} \frac{2}{nw} \frac{n2^r}{d_{r+1}} M = \frac{2^n \pi^{r_2} M}{w d_{r+1} \sqrt{|\Delta|}} = \lambda.\]

\AtKey{\Here-th-t-155}\textbf{Satz 155:} \emph{1. $\zeta(s)$ ist regulär in der ganzen Ebene bis auf den Pol erster Ordnung $s = 1$ mit dem Residuum $h\lambda$, wo $h$ die Klassenzahl ist.}

\emph{2. Es ist}
\FA{0-120}\[A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \zeta(s) = A^{1-s} \left(\Gamma\left(\frac{1-s}{2}\right)\right)^{r_1} (\Gamma(1-s))^{r_2} \zeta(1-s). \tag{120}\]

\Pg{75}\emph{3. $\zeta(s)$ hat im Punkte $s = 0$ für $r = 0$ keine Nullstelle, für $r > 0$ eine Nullstelle $r$ter Ordnung; in den negativen geraden Zahlen eine Nullstelle $(r+1)$ter Ordnung; in den negativen ungeraden Zahlen für $r_2 = 0$ keine Nullstelle, für $r_2 > 0$ eine Nullstelle $r_2$ter Ordnung.}

\emph{4. Alle übrigen etwaigen Nullstellen von $\zeta(s)$ gehören dem Streifen $0 \leq \sigma \leq 1$ an.}

\emph{5. In jedem festen Streifen $\sigma_1 \leq \sigma \leq \sigma_2$ ist für $t \geq 1$ die Funktion}
\[\left| \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \, \zeta(s) \right|\]
\emph{beschränkt.}

\textbf{Beweis:} 1. Aus
\[\zeta(s) = \sum\limits_{\mathfrak{K}} \zeta(s; \mathfrak{K})\]
und den beiden ersten Behauptungen von Satz \Go{\Here-th-t-154}{154} folgt die erste Behauptung des Satzes \Go{\Here-th-t-155}{155}.

2. Aus \FR{0-104}{(104)} und \FR{0-105}{(105)} folgt durch Summation über alle Klassen $\mathfrak{K}$ die Behauptung \FR{0-120}{(120)}; denn $\widehat{\mathfrak{K}}$ durchläuft mit $\mathfrak{K}$ alle Klassen, weil dies $\mathfrak{K}^{-1}$, also $(\mathfrak{K}^{-1})'$, also $((\mathfrak{K}^{-1})')^{-1}$ tut.

3. Das behauptete Verhalten in $0, -1, -2, \cdots$ folgt aus \FR{0-120}{(120)}, weil die rechte Seite für $s = 0$ einen Pol erster Ordnung hat, für $s = -1, -2, \cdots$ regulär ist und nicht verschwindet.

4. Für $\sigma > 1$ verschwindet $\zeta(s)$ nach Satz \Go{\Here-th-t-141}{141} nicht. Nach \FR{0-120}{(120)} ist also jede der Halbebene $\sigma < 0$ angehörige Nullstelle der Zetafunktion Pol eines der $\Gamma$-Faktoren links.

5. Nach der vierten Behauptung von Satz \Go{\Here-th-t-154}{154} ergibt sich wegen
\[\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \zeta(s) = A^{-s} \sum\limits_{\mathfrak{K}} \Phi(s; \mathfrak{K})\]
die fünfte Behauptung des Satzes \Go{\Here-th-t-155}{155}.

\AtKey{\Here-th-t-156}\textbf{Satz 156:} \emph{Es ist}
\FA{0-121}\[\frac{\zeta(1-s; \widehat{\mathfrak{K}})}{\zeta(s; \mathfrak{K})} = \frac{\zeta(1-s)}{\zeta(s)} = \left(\frac{2}{(2\pi)^s}\right)^n |\Delta|^{s-\frac{1}{2}} \left(\cos \frac{\pi s}{2}\right)^{r_1+r_2} \left(\sin \frac{\pi s}{2}\right)^{r_2} (\Gamma(s))^n. \tag{121}\]

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-154}{154} und \Go{\Here-th-t-155}{155} ist
\[\frac{\zeta(1-s; \widehat{\mathfrak{K}})}{\zeta(s; \mathfrak{K})} = \frac{\zeta(1-s)}{\zeta(s)} = A^{2s-1} \left(\frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)}\right)^{r_1} \left(\frac{\Gamma(s)}{\Gamma(1-s)}\right)^{r_2};\]
nun ist nach bekannten Eigenschaften der \Example{16}Gammafunktion
\[\frac{\Gamma(s)}{\Gamma(1-s)} = \frac{(\Gamma(s))^2}{\Gamma(s) \, \Gamma(1-s)} = \frac{\sin \pi s}{\pi} (\Gamma(s))^2 = \frac{2}{\pi} \sin \frac{\pi s}{2} \cos \frac{\pi s}{2} (\Gamma(s))^2,\]
\Pg{76}
\[\begin{aligned} \frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)} &= \frac{\Gamma\left(\frac{s}{2}\right) \Gamma\left(\frac{1+s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right) \Gamma\left(\frac{1+s}{2}\right)} = \frac{\sin \pi \left(\frac{1-s}{2}\right)}{\pi} \, \Gamma\left(\frac{s}{2}\right) \Gamma\left(\frac{1+s}{2}\right) \\ &= \frac{1}{\pi} \cos \frac{\pi s}{2} \, 2^{1-s} \sqrt{\pi} \, \Gamma(s) = \frac{2^{1-s}}{\sqrt{\pi}} \cos \frac{\pi s}{2} \, \Gamma(s), \end{aligned}\]
also
\[\begin{aligned}{}& A^{2s-1} \left(\frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)}\right)^{r_1} \left(\frac{\Gamma(s)}{\Gamma(1-s)}\right)^{r_2} \\ &= 2^{-r_2(2s-1)} \pi^{-\frac{n}{2}(2s-1)} |\Delta|^{\frac{1}{2}(2s-1)} \frac{1}{\pi^{\frac{r_1}{2}+r_2}} 2^{r_1-r_1s+r_2} \left(\cos \frac{\pi s}{2}\right)^{r_1+r_2} \left(\sin \frac{\pi s}{2}\right)^{r_2} (\Gamma(s))^{r_1+2r_2} \\ &= \left(\frac{2}{(2\pi)^s}\right)^n |\Delta|^{s-\frac{1}{2}} \left(\cos \frac{\pi s}{2}\right)^{r_1+r_2} \left(\sin \frac{\pi s}{2}\right)^{r_2} (\Gamma(s))^n. \end{aligned}\]

\KOpening{C2}{2}{Zweites Kapitel.}{Von den Wurzeln der Zetafunktion im \Example{30}kritischen Streifen.}{Zweites Kapitel. Von den Wurzeln der Zetafunktion im kritischen Streifen}

\setcounter{footnote}{0}\PaperStart{15}{§ 14. Hilfssätze aus der Funktionentheorie}
\SecTitle{§~14.}{Hilfssätze aus der Funktionentheorie.}

\AtKey{\Here-th-d-43}\textbf{Definition 43:} \emph{Ist $f(x)$ eine komplexe, für alle hinreichend großen reellen $x$ definierte Funktion und $g(x)$ eine für alle hinreichend großen reellen $x$ positive Funktion, so verstehe ich unter}
\[f(x) = O(g(x)),\]
\emph{daß von einer Stelle an, d. h. für alle $x \geq \xi$,}
\[\frac{|f(x)|}{g(x)}\]
\emph{beschränkt ist; und unter}
\[f(x) = o(g(x)),\]
\emph{daß}
\[\lim\limits_{x=\infty} \frac{f(x)}{g(x)} = 0\]
\emph{ist. Beide Zeichen $O$, $o$ werden auch dann gebraucht, wenn $x$ nicht stetig, sondern durch die ganzzahligen Werte oder einen anderen, jedesmal erklärten Wertevorrat ins Unendliche läuft.}

\AtKey{\Here-th-t-157}\Pg{77}\textbf{Satz 157:} \emph{Für $s > 0$ ist (wenn alle Logarithmen den reellen Wert bezeichnen)}
\[\log \Gamma(s) = (s - \tfrac{1}{2}) \log s - s + c + \sum\limits_{m=0}^{\infty} \left((s + m + \tfrac{1}{2}) \log \frac{s+m+1}{s+m} - 1\right),\]
\emph{wo $c$ eine Konstante ist.}

\textbf{Beweis:} Es sei $s > 0$. Bekanntlich ist
\[\begin{gathered} \Gamma(s) = \lim\limits_{q=\infty} \frac{q^s q!}{s(s+1) \cdots (s+q)}, \\ \log \Gamma(s) = \lim\limits_{q=\infty} \left(-\sum\limits_{m=0}^{q} \log (s + m) + \log q! + s \log q\right). \end{gathered}\]

Andererseits ist für ganzes $q > 0$
\[\begin{aligned}{}& \sum\limits_{m=0}^{q} \left((s + m + \tfrac{1}{2}) \log \frac{s+m+1}{s+m} - 1\right) \\ &= \sum\limits_{m=0}^{q} (s + m + \tfrac{1}{2}) \, (\log (s + m + 1) - \log (s + m)) - q - 1 \\ &= \sum\limits_{m=0}^{q} \log (s + m) \, (-(s + m + \tfrac{1}{2}) + (s + m - 1 + \tfrac{1}{2})) \\ & - (s - \tfrac{1}{2}) \log s + (s + q + \tfrac{1}{2}) \log (s + q + 1) - q - 1 \\ &= -\sum\limits_{m=0}^{q} \log (s + m) - (s - \tfrac{1}{2}) \log s + (s + q + \tfrac{1}{2}) \log (s + q + 1) - q - 1, \end{aligned}\]
also, wenn sich die Abschätzung auf ganzzahlig wachsendes $q$ bezieht,
\FA{0-122}\[\begin{aligned}{}&= \log \Gamma(s) - \log q! - s \log q + o(1) - (s - \tfrac{1}{2}) \log s \\ &\qquad + (q + s + \tfrac{1}{2}) \left(\log q + \frac{s+1}{q} + O\left(\frac{1}{q^2}\right)\right) - q - 1 \\ &= \log \Gamma(s) - \log q! - s \log q + o(1) - (s - \tfrac{1}{2}) \log s \\ &\qquad + q \log q + (s + \tfrac{1}{2}) \log q + s + 1 - q - 1 \\ &= \log \Gamma(s) - (s - \tfrac{1}{2}) \log s + s - \log q! + q \log q - q + \tfrac{1}{2} \log q + o(1). \end{aligned} \tag{122}\]

Nun konvergiert
\FA{0-123}\[\sum\limits_{m=0}^{\infty} \left((s + m + \tfrac{1}{2}) \log \frac{s+m+1}{s+m} - 1\right); \tag{123}\]
\Pg{78}denn die rechte Seite der Potenzreihenentwicklung
\FA{0-124}\[(z+\tfrac{1}{2})\log\frac{z+1}{z}-1=(z+\tfrac{1}{2})\left(\frac{1}{z}-\frac{1}{2z^2}+\frac{1}{3z^3}-\cdots\right)-1=\frac{a_2}{z^2}+\frac{a_3}{z^3}+\cdots \tag{124}\]
konvergiert --- was später auch für komplexe $z$ gebraucht wird --- für $|z|>1$; ferner ist für $|z|>2$
\FA{0-125}\[\left|\frac{a_2}{z^2}+\frac{a_3}{z^3}+\cdots\right|\leq\frac{1}{|z|^2}\left(|a_2|+\frac{|a_3|}{2}+\frac{|a_4|}{4}+\cdots\right)=\frac{a}{|z|^2}, \tag{125}\]
wo $a$ eine \Example{2}absolute Konstante ist. Daher ist bei jedem $s>0$ für $m\geq 2$ das allgemeine Glied in \FR{0-123}{(123)} absolut genommen
\[\leq\frac{a}{(s+m)^2}<\frac{a}{m^2},\]
so daß \FR{0-123}{(123)} konvergiert. Nach \FR{0-122}{(122)} strebt also $\log q!-q\log q+q-\frac{1}{2}\log q$ für $q\to\infty$ gegen eine Konstante $c$, und Satz \Go{\Here-th-t-157}{157} ist bewiesen.

\AtKey{\Here-th-t-158}\textbf{Satz 158:} \emph{Es bezeichne $\log\Gamma(s)$ und $\log s$ den in der von $0$ bis $-\infty$ (längs der reellen Achse) aufgeschnittenen Ebene eindeutigen regulären Zweig, der für $s>0$ reell ist. Dann ist bei wachsendem $t$ in jedem Streifen $\sigma_1\leq\sigma\leq\sigma_2$ gleichmäßig}
\[G(s)=\log\Gamma(s)-((s-\tfrac{1}{2})\log s-s+c)=O\left(\frac{1}{t}\right),\]
\emph{d. h. bei passender Wahl eines $t_0(\sigma_1,\sigma_2)$ und eines $b=b(\sigma_1,\sigma_2)$ für $\sigma_1\leq\sigma\leq\sigma_2$, $t>t_0$}
\FA{0-126}\[|G(s)|<\frac{b}{t}. \tag{126}\]

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-157}{157} und \FR{0-124}{(124)} ist für $s>1$ (wegen $s+m>1$)
\FA{0-127}\[G(s)=\sum\limits_{m=0}^{\infty}\sum\limits_{k=2}^{\infty}\frac{a_k}{(s+m)^k}. \tag{127}\]
Ich behaupte, daß in dem zusammenhängenden Bereich der $s$-Ebene, wo mindestens eine der Ungleichungen $t>2$, $\sigma>2$, $t<-2$ gilt, die $\sum\limits_{m}$ rechts in \FR{0-127}{(127)}, deren allgemeines Glied wegen $|s+m|>1$ dort regulär ist, konvergiert und zwar in jedem beschränkten Teilgebiet gleichmäßig, so daß die rechte Seite von \FR{0-127}{(127)} in jenem Bereich regulär ist und $G(s)$ darstellt. In der Tat \Pg{79}folgt aus \FR{0-125}{(125)} für den Bereich wegen $|s+m|>2$
\FA{0-128}\[\left|\sum\limits_{k=2}^{\infty}\frac{a_k}{(s+m)^k}\right|\leq\frac{a}{|s+m|^2}, \tag{128}\]
also für jedes beschränkte Teilgebiet von einer Stelle an (die von $s$ unabhängig ist) $<\frac{2a}{m^2}$.
\Figs{\Fig{1}{Ein schraffierter Bereich umgibt oben, rechts und unten einen nach links offenen, unschraffierten Halbstreifen, dessen Ränder mit $t=2$ (oben), $\sigma=2$ (rechts) und $t=-2$ (unten) bezeichnet sind und in dem der Punkt $0$ markiert ist.}}

Aus \FR{0-128}{(128)} folgt weiter für $t>2$
\FA{0-129}\[|G(s)|\leq a\sum\limits_{m=0}^{\infty}\frac{1}{|s+m|^2}=a\sum\limits_{m=0}^{[t]}\frac{1}{(\sigma+m)^2+t^2}+a\sum\limits_{m=[t]+1}^{\infty}\frac{1}{(\sigma+m)^2+t^2}. \tag{129}\]
Es seien nun $\sigma_1$ und $\sigma_2>\sigma_1$ gegeben. Für\footnote{$\operatorname{Max.}(\alpha,\beta)$ (Maximum von $\alpha$ und $\beta$) bedeutet die größere der beiden Zahlen $\alpha,\beta$ bzw., wenn sie gleich sind, ihren gemeinsamen Wert. Entsprechend schreibe ich später $\operatorname{Min.}(\alpha,\beta)$ (Minimum von $\alpha$ und $\beta$).} $t>\operatorname{Max.}(2,2(1-\sigma_1))$, $\sigma_1\leq\sigma\leq\sigma_2$ ist in der letzten Summe von \FR{0-129}{(129)} $\sigma+m>\sigma_1+t>\frac{t}{2}+1$, also
\[\sum\limits_{m=[t]+1}^{\infty}\frac{1}{(\sigma+m)^2+t^2}<\sum\limits_{m=[t]+1}^{\infty}\frac{1}{(\sigma+m)^2}<\int\limits_{[t]}^{\infty}\frac{dm}{(\sigma+m)^2}=\int\limits_{\sigma+[t]}^{\infty}\frac{du}{u^2}\leq\int\limits_{\sigma_1+[t]}^{\infty}\frac{du}{u^2}<\int\limits_{\frac{t}{2}}^{\infty}\frac{du}{u^2}=\frac{2}{t};\]
ferner ist dort
\[\sum\limits_{m=0}^{[t]}\frac{1}{(\sigma+m)^2+t^2}<\sum\limits_{m=0}^{[t]}\frac{1}{t^2}=\frac{[t]+1}{t^2}<\frac{t+t}{t^2}=\frac{2}{t};\]
für $\sigma_1\leq\sigma\leq\sigma_2$, $t>\operatorname{Max.}(2,2(1-\sigma_1))=t_0$ ist daher
\[|G(s)|<\frac{4a}{t}.\]
Es ist also $b$ in \FR{0-126}{(126)} sogar eine absolute Konstante.

\AtKey{\Here-th-t-159}\textbf{Satz 159:} \emph{Wenn $\log\Gamma(s)$ die Bedeutung aus Satz \textup{\Go{\Here-th-t-158}{158}} hat, ist in jedem Streifen $\sigma_1\leq\sigma\leq\sigma_2$ gleichmäßig}
\FA{0-130}\[\log\Gamma(s)=-\frac{\pi}{2}t+\left(\sigma-\frac{1}{2}\right)\log t+ti(\log t-1)+\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)i+c+O\left(\frac{1}{t}\right). \tag{130}\]

\textbf{Beweis:} Für $t>0$ ist das in Satz \Go{\Here-th-t-158}{158} vorkommende
\[\begin{aligned}\log s=\log(ti)+\int\limits_{ti}^{\sigma+ti}\frac{dz}{z}&=\log t+\frac{\pi}{2}i+\int\limits_{0}^{\sigma}\frac{du}{u+ti}\\&=\log t+\frac{\pi}{2}i+\int\limits_{0}^{\sigma}\frac{du}{ti}+\int\limits_{0}^{\sigma}du\left(\frac{1}{u+ti}-\frac{1}{ti}\right)\\&=\log t+\frac{\pi}{2}i-\frac{\sigma}{t}i-\int\limits_{0}^{\sigma}\frac{u}{ti(u+ti)}\,du,\end{aligned}\]
\Pg{80}so daß wegen
\[\left|\int\limits_{0}^{\sigma}\frac{u}{ti(u+ti)}\,du\right|\leq\frac{1}{t^2}\int\limits_{0}^{|\sigma|}u\,du=\frac{\sigma^2}{2t^2}\]
für den Streifen $\sigma_1\leq\sigma\leq\sigma_2$ gleichmäßig aus Satz \Go{\Here-th-t-158}{158} folgt:
\[\begin{aligned}\log\Gamma(s)&=\left(\sigma-\frac{1}{2}+ti\right)\left(\log t+\frac{\pi}{2}i-\frac{\sigma}{t}i+O\left(\frac{1}{t^2}\right)\right)-\sigma-ti+c+O\left(\frac{1}{t}\right)\\&=\left(\sigma-\frac{1}{2}\right)\log t+ti\log t+\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)i-\frac{\pi}{2}t+O\left(\frac{1}{t}\right)+\sigma-\sigma-ti+c,\end{aligned}\]
d. i. die Behauptung.

\AtKey{\Here-th-t-160}\textbf{Satz 160:} \emph{Für $\sigma_1\leq\sigma\leq\sigma_2$ ist gleichmäßig}
\FA{0-131}\[\Gamma(s)=b(\sigma)e^{-\frac{\pi}{2}t}t^{\sigma-\frac{1}{2}}e^{ti(\log t-1)}\left(1+O\left(\frac{1}{t}\right)\right), \tag{131}\]
\emph{wo $|b(\sigma)|=e^c$, also absolut konstant ist.}

\textbf{Beweis:} Es ist
\[e^{O\left(\frac{1}{t}\right)}=1+O\left(\frac{1}{t}\right);\]
denn für $|z|<1$ ist
\[|e^z-1|\leq B|z|,\]
wo $B$ absolut konstant ist. Aus \FR{0-130}{(130)} folgt also \FR{0-131}{(131)} mit $b=e^{\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)i+c}$.

\AtKey{\Here-th-t-161}\textbf{Satz 161:} \emph{Für $\sigma_1\leq\sigma\leq\sigma_2$ ist gleichmäßig}
\[\lim\limits_{t=\infty}\frac{|\Gamma(s)|}{e^{-\frac{\pi}{2}t}t^{\sigma-\frac{1}{2}}}=e^c.\]

\textbf{Beweis:} Folgt unmittelbar aus Satz \Go{\Here-th-t-160}{160}.

\AtKey{\Here-th-t-162}\textbf{Satz 162:} \emph{Für $\sigma_1\leq\sigma\leq\sigma_2$ ist gleichmäßig}
\[\frac{1}{\Gamma(s)}=O(e^{2t}).\]

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-161}{161} ist für $t>t_1(\sigma_1,\sigma_2)$, wo $t_1>1$ gewählt sei,
\[\frac{|\Gamma(s)|}{e^{-\frac{\pi}{2}t}t^{\sigma-\frac{1}{2}}}>\frac{1}{2}e^c,\]
\[\left|\frac{1}{\Gamma(s)}\right|<2e^{-c}e^{\frac{\pi}{2}t}t^{\frac{1}{2}-\sigma}\leq 2e^{-c}e^{\frac{\pi}{2}t}t^{\frac{1}{2}-\sigma_1},\]
wo die rechte Seite von $s$ frei\Sic{5} und gleich $O(e^{2t})$ ist.

\AtKey{\Here-th-t-163}\textbf{Satz 163:} \emph{Für $\sigma_1\leq\sigma\leq\sigma_2$ ist gleichmäßig}\footnote{$\mathfrak{I}z$ bedeutet den Koeffizienten $v$ von $i$ in der komplexen Zahl $z=u+vi$.}
\[\mathfrak{I}\log\Gamma(s)=\mathfrak{I}\int\limits_{1}^{s}\frac{\Gamma'}{\Gamma}(z)dz=\operatorname{arc}\Gamma(s)=t\log t-t+O(1).\]

\Pg{81}\textbf{Beweis:} Aus \FR{0-130}{(130)} folgt gleichmäßig
\[\mathfrak{I}\log\Gamma(s)=t(\log t-1)+\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)+O\left(\frac{1}{t}\right),\]
und $\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)$ ist für $\sigma_1\leq\sigma\leq\sigma_2$ beschränkt.

\AtKey{\Here-th-t-164}\textbf{Satz 164:} \emph{Für $\sigma_1\leq\sigma\leq\sigma_2$ ist gleichmäßig}
\[\frac{\Gamma'}{\Gamma}(s)=O(\log t).\]

\textbf{Beweis:} Wegen
\[\Gamma(s+1)=s\Gamma(s),\]
\[\frac{\Gamma'}{\Gamma}(s+1)=\frac{1}{s}+\frac{\Gamma'}{\Gamma}(s)\]
darf $\sigma_1=1$, $\sigma_2=2$ angenommen werden. Aus
\[\frac{1}{\Gamma(s)}=e^{Cs}s\prod\limits_{m=1}^{\infty}\left(1+\frac{s}{m}\right)e^{-\frac{s}{m}},\]
\FA{0-132}\[\frac{\Gamma'}{\Gamma}(s)=-C-\frac{1}{s}-\sum\limits_{m=1}^{\infty}\left(\frac{\frac{1}{m}}{1+\frac{s}{m}}-\frac{1}{m}\right)=-C-\frac{1}{s}+s\sum\limits_{m=1}^{\infty}\frac{1}{m(s+m)} \tag{132}\]
folgt für $1\leq\sigma\leq 2$, $t\geq 2$
\[\begin{gathered}\left|\frac{\Gamma'}{\Gamma}(s)\right|<C+1+(2+t)\left(\sum\limits_{m=1}^{[t]}\frac{1}{mt}+\sum\limits_{m=[t]+1}^{\infty}\frac{1}{m(m+1)}\right)\\=C+1+(2+t)\left(\frac{1}{t}\sum\limits_{m=1}^{[t]}\frac{1}{m}+\frac{1}{[t]+1}\right)<C+1+2t\left(\frac{1}{t}(1+\log t)+\frac{1}{t}\right)\\=C+5+2\log t=O(\log t).\end{gathered}\]

\AtKey{\Here-th-t-165}\textbf{Satz 165:} \emph{Für $\sigma\geq 2$ ist}
\[\left|\frac{\Gamma'}{\Gamma}(s)\right|<c_1\log|s|,\]
\emph{wo $c_1$ eine absolute Konstante ist.}

\textbf{Beweis:} Für $\sigma\geq 2$ ist nach \FR{0-132}{(132)}
\[\begin{gathered}\left|\frac{\Gamma'}{\Gamma}(s)\right|\leq C+\frac{1}{2}+|s|\sum\limits_{m=1}^{\infty}\frac{1}{m|s+m|}<C+1+|s|\sum\limits_{m=1}^{[|s|]}\frac{1}{m|s|}+|s|\sum\limits_{m=[|s|]+1}^{\infty}\frac{1}{m(m+1)}\\\leq C+1+1+\log|s|+\frac{|s|}{[|s|]+1}<C+3+\log|s|<c_1\log|s|.\end{gathered}\]

\AtKey{\Here-th-t-166}\textbf{Satz 166:} \emph{Es werde der reziproke Wert der rechten Seite von \textup{\FR{0-121}{(121)}}}
\[\left(\frac{(2\pi)^s}{2}\right)^n|\Delta|^{\frac{1}{2}-s}\left(\cos\frac{\pi s}{2}\right)^{-(r_1+r_2)}\left(\sin\frac{\pi s}{2}\right)^{-r_2}\left(\Gamma(s)\right)^{-n}=f(s)\]
\Pg{82}\emph{gesetzt. Dann ist für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig}
\FA{0-133}\[f(s) = \Lambda_0 t^{n\left(\frac{1}{2}-\sigma\right)} e^{-nti(\log t-\Lambda)} \left(1 + O\left(\frac{1}{t}\right)\right), \tag{133}\]
\emph{wo das reelle $\Lambda$ nur von $n$, $\Delta$, $r_1$, $r_2$ (d. h. nur vom Körper), das komplexe, von $0$ verschiedene $\Lambda_0$ außerdem noch von $\sigma$ abhängt, aber $|\Lambda_0|$ für $\sigma_1 \leq \sigma \leq \sigma_2$ beschränkt ist, so daß aus} \FR{0-133}{(133)} \emph{a fortiori gleichmäßig}
\FA{0-134}\[f(s) = O\left(t^{n\left(\frac{1}{2}-\sigma\right)}\right) \tag{134}\]
\emph{folgt.}

\textbf{Beweis:} Aus
\[\begin{aligned} \cos\frac{\pi s}{2} &= \frac{1}{2}\left(e^{\frac{\pi s}{2}i} + e^{-\frac{\pi s}{2}i}\right) = \frac{1}{2}\left(e^{-\frac{\pi}{2}t+\frac{\pi}{2}\sigma i} + e^{\frac{\pi}{2}t-\frac{\pi}{2}\sigma i}\right) \\ &= \frac{1}{2} e^{\frac{\pi}{2}t-\frac{\pi}{2}\sigma i}\left(1 + e^{-\pi t+\pi\sigma i}\right) \end{aligned}\]
folgt (wie alles folgende für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig)
\FA{0-135}\[\cos\frac{\pi s}{2} = \frac{1}{2} e^{\frac{\pi}{2}t} e^{-\frac{\pi}{2}\sigma i}\left(1 + O\left(\frac{1}{t}\right)\right), \tag{135}\]
also
\FA{0-136}\[\begin{aligned} \sin\frac{\pi s}{2} &= -\cos\frac{\pi(1+s)}{2} = -\frac{1}{2} e^{\frac{\pi}{2}t} e^{-\frac{\pi}{2}(1+\sigma)i}\left(1 + O\left(\frac{1}{t}\right)\right) \\ &= \frac{i}{2} e^{\frac{\pi}{2}t} e^{-\frac{\pi}{2}\sigma i}\left(1 + O\left(\frac{1}{t}\right)\right). \end{aligned} \tag{136}\]

Aus \FR{0-131}{(131)}, \FR{0-135}{(135)}, \FR{0-136}{(136)} folgt wegen $\left(1 + O\left(\frac{1}{t}\right)\right)^{-1} = 1 + O\left(\frac{1}{t}\right)$ nebst $\left(1 + O\left(\frac{1}{t}\right)\right)\left(1 + O\left(\frac{1}{t}\right)\right) = 1 + O\left(\frac{1}{t}\right)$ für $f(s)$ die Abschätzung
\[\begin{aligned} f(s) = {}& 2^{-n} |\Delta|^{\frac{1}{2}} e^{(n\log 2\pi-\log|\Delta|)(\sigma+ti)} \left(\frac{1}{2}\right)^{-(r_1+r_2)} \left(\frac{i}{2}\right)^{-r_2} e^{-\frac{n\pi}{2}t} e^{\frac{n\pi}{2}\sigma i} \\ & \times (b(\sigma))^{-n} e^{\frac{n\pi}{2}t} t^{-n\left(\sigma-\frac{1}{2}\right)} e^{-nti(\log t-1)} \left(1 + O\left(\frac{1}{t}\right)\right); \end{aligned}\]
$f(s)$ ist also von der Gestalt der rechten Seite von \FR{0-133}{(133)} mit
\[\begin{gathered} \Lambda = \log 2\pi + 1 - \frac{1}{n}\log|\Delta|, \\ \Lambda_0 = 2^{-n} |\Delta|^{\frac{1}{2}} \left(\frac{(2\pi)^n}{|\Delta|}\right)^{\sigma} \frac{i^{-r_2}}{2^{-n}} e^{\frac{n\pi}{2}\sigma i} (b(\sigma))^{-n}, \\ |\Lambda_0| = |\Delta|^{\frac{1}{2}} \left(\frac{(2\pi)^n}{|\Delta|}\right)^{\sigma} e^{-cn}. \end{gathered}\]

\AtKey{\Here-th-t-167}\Pg{83}\textbf{Satz 167:} \emph{Es sei $G(s)$ für $|s - s_0| \leq R$ regulär, $\mu = |G(s_0)| \neq 0$. Es habe $G(s)$ im Kreise $|s - s_0| \leq \frac{R}{4}$ genau $v$ Nullstellen ($v \geq 0$), mehrfache --- wie stets in analogen Fällen --- in ihrer Vielfachheit gezählt. Es sei}
\[M = \underset{|s-s_0|=R}{\text{Max.}} |G(s)| = \underset{|s-s_0|\leq R}{\text{Max.}} |G(s)|.\]
\emph{Dann ist}
\[v \leq \log\frac{M}{\mu}.\]

\textbf{Beweis:} Für $v = 0$ ist wegen $\mu \leq M$ die Behauptung trivial. Es sei also $v > 0$, und $s_1, \cdots, s_v$ seien die Nullstellen im Kreise $|s - s_0| \leq \frac{R}{4}$. Die Funktion
\[\frac{G(s)}{(s-s_1)\cdots(s-s_v)} = g(s)\]
ist für $|s - s_0| \leq R$ regulär; auf dem Rande ist, wegen
\[\begin{gathered} \begin{aligned} |s - s_l| = |s - s_0 + s_0 - s_l| &\geq |s - s_0| - |s_l - s_0| = R - |s_l - s_0| \\ &\geq 3|s_l - s_0| \qquad (1 \leq l \leq v), \end{aligned} \\ |g(s)| \leq \frac{M}{3|s_1-s_0|\cdots 3|s_v-s_0|}, \end{gathered}\]
im Mittelpunkte
\[|g(s_0)| = \frac{\mu}{|s_1-s_0|\cdots|s_v-s_0|};\]
daher ist
\[\begin{gathered} \frac{\mu}{|s_1-s_0|\cdots|s_v-s_0|} \leq \frac{M}{3|s_1-s_0|\cdots 3|s_v-s_0|} = \frac{M}{3^v|s_1-s_0|\cdots|s_v-s_0|}, \\ e^v < 3^v \leq \frac{M}{\mu}, \\ v < \log\frac{M}{\mu}. \end{gathered}\]

\AtKey{\Here-th-t-168}\textbf{Satz 168:} \emph{Es sei $G(s)$ für $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$ (Gebiet $\mathfrak{G}$) regulär. Für $\sigma = \sigma_1$ und $\sigma = \sigma_2$ sei bei wachsendem $t$}
\[G(s) = O(1);\]
\emph{für $\sigma_1 \leq \sigma \leq \sigma_2$ sei gleichmäßig}
\[G(s) = O(e^{\gamma t}),\]
\emph{wo $\gamma$ von $\sigma$ und $t$ unabhängig ist. Dann ist auch im Innern von $\mathfrak{G}$ gleichmäßig}
\[G(s) = O(1).\]
\Figs{\Fig{2}{Ein schraffierter, nach oben offener Halbstreifen mit der linken Seite $\sigma=\sigma_1$, der rechten Seite $\sigma=\sigma_2$ und der unteren Seite $t=t_0$.}}

\Pg{84}\textbf{Beweis:} Nach Voraussetzung gibt es ein $B$, so daß auf dem ganzen Rande des Gebietes $\mathfrak{G}$
\[|G(s)| \leq B\]
ist; ich setze ferner $\text{Max. }(\sigma_1^2, \sigma_2^2) = b$.

Es sei $\varepsilon > 0$. Die Funktion
\[g(s) = e^{\varepsilon s^2} G(s)\]
ist in $\mathfrak{G}$ regulär; ebenda ist
\[|g(s)| = e^{\varepsilon(\sigma^2-t^2)} |G(s)| \leq e^{\varepsilon(b-t^2)} |G(s)|.\]
Auf dem Rande von $\mathfrak{G}$ ist also
\FA{0-137}\[|g(s)| \leq e^{\varepsilon b} B; \tag{137}\]
im Innern strebt wegen der gleichmäßigen Abschätzung
\[g(s) = O(e^{-\varepsilon t^2} e^{\gamma t}) = o(1)\]
$g(s)$ gleichmäßig gegen $0$. Jeder innere Punkt von $\mathfrak{G}$ kann also in ein Rechteck (dessen Begrenzungslinien $\sigma = \sigma_1$, $\sigma = \sigma_2$, $t = t_0$ und $t = t_1$ bei passender Wahl von $t_1$ sind) eingeschlossen werden, auf dessen Rand durchweg \FR{0-137}{(137)} gilt. Für jeden Punkt von $\mathfrak{G}$ gilt also \FR{0-137}{(137)}, also
\[|G(s)| = e^{\varepsilon(t^2-\sigma^2)} |g(s)| \leq e^{\varepsilon(t^2-\sigma^2+b)} B,\]
folglich, da $\varepsilon > 0$ beliebig war,
\[|G(s)| \leq B.\]
\Figs{\Fig{3}{Ein nach oben offener Halbstreifen mit der linken Seite $\sigma=\sigma_1$, der rechten Seite $\sigma=\sigma_2$ und der unteren Seite $t=t_0$; eine waagerechte Strecke $t=t_1$ nahe dem oberen Rande schneidet von ihm ein Rechteck ab.}}

\setcounter{footnote}{0}\PaperStart{16}{§ 15. Über die Ordinaten der Wurzeln von ζ(s) im kritischen Streifen}
\SecTitle{§~15.}{Über die Ordinaten der Wurzeln von $\zeta(s)$ im kritischen Streifen.}

\AtKey{\Here-th-t-169}\textbf{Satz 169:} \emph{In jeder Halbebene $\sigma \geq \sigma_1$ ist gleichmäßig}
\[\zeta(s; \mathfrak{K}) = O(t^Q)\]
\emph{und}
\[\zeta(s) = O(t^Q),\]
\emph{wo $Q$ von $\sigma_1$ abhängt. Insbesondere ist im Falle $\sigma_1 < 0$ die Zahl $Q = n(\frac{1}{2} - \sigma_1)$ wählbar.}

\textbf{Beweis:} Wegen
\[\zeta(s) = \sum\limits_{\mathfrak{K}} \zeta(s; \mathfrak{K})\]
genügt es, die Behauptung für $\zeta(s; \mathfrak{K})$ zu beweisen. Ohne Beschränkung der Allgemeinheit kann $\sigma_1 < 0$ angenommen werden (da man sonst nur den Streifen zu vergrößern hat), und die Behauptung braucht nur für den Streifen $\sigma_1 \leq \sigma \leq 2$ bewiesen zu werden, da $|\zeta(s; \mathfrak{K})|$ für $\sigma \geq 2$ sogar beschränkt ist.

\Pg{85}Für $\sigma = 2$ ist
\[|\zeta(s; \mathfrak{K})| \leq \zeta(2),\]
also
\FA{0-138}\[\zeta(s; \mathfrak{K}) = O(1). \tag{138}\]

Für $\sigma = \sigma_1$ ist nach Satz \Go{\Here-th-t-166}{166}, Formel \FR{0-134}{(134)}
\[\frac{\zeta(s; \mathfrak{K})}{\zeta(1-s; \widehat{\mathfrak{K}})} = f(s) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)}),\]
also, wegen
\[|\zeta(1 - s; \widehat{\mathfrak{K}})| \leq \zeta(1 - \sigma_1),\]
\FA{0-139}\[\zeta(s; \mathfrak{K}) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)}). \tag{139}\]

Für $\sigma_1 < \sigma < 2$ ist nach Satz \Go{\Here-th-t-154}{154}, 4. und \FR{0-104}{(104)} gleichmäßig
\[\zeta(s; \mathfrak{K}) = \frac{1}{\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}} \frac{1}{(\Gamma(s))^{r_2}} O(1),\]
also nach Satz \Go{\Here-th-t-162}{162} gleichmäßig
\FA{0-140}\[\zeta(s; \mathfrak{K}) = \left(O\left(e^{2\frac{t}{2}}\right)\right)^{r_1} (O(e^{2t}))^{r_2} O(1) = O(e^{(r_1+2r_2)t}) = O(e^{nt}). \tag{140}\]

Ich wende nun Satz \Go{\Here-th-t-168}{168} für $\sigma_1 \leq \sigma \leq \sigma_2 = 2$, $t \geq t_0 = 1$ auf die Funktion
\[G(s) = \frac{\zeta(s; \mathfrak{K})}{s^{n\left(\frac{1}{2}-\sigma_1\right)}}\]
an, wo $s^{n\left(\frac{1}{2}-\sigma_1\right)}$ den für $s > 0$ positiven, in der von $0$ bis $-\infty$ aufgeschnittenen Ebene regulären Zweig bezeichnet. Weil für $t \geq 1$
\[|s^{n\left(\frac{1}{2}-\sigma_1\right)}| = |s|^{n\left(\frac{1}{2}-\sigma_1\right)} \geq t^{n\left(\frac{1}{2}-\sigma_1\right)}\]
ist, ist für $\sigma = \sigma_1$ nach \FR{0-139}{(139)}
\[G(s) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)} t^{-n\left(\frac{1}{2}-\sigma_1\right)}) = O(1),\]
für $\sigma = \sigma_2$ nach \FR{0-138}{(138)}
\[G(s) = O(t^{-n\left(\frac{1}{2}-\sigma_1\right)}) = O(1),\]
für $\sigma_1 < \sigma < \sigma_2$ nach \FR{0-140}{(140)} gleichmäßig
\[G(s) = O(e^{nt} t^{-n\left(\frac{1}{2}-\sigma_1\right)}) = O(e^{nt}),\]
also nach Satz \Go{\Here-th-t-168}{168} für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig
\[\begin{gathered} G(s) = O(1), \\ |\zeta(s; \mathfrak{K})| = |\sigma + ti|^{n\left(\frac{1}{2}-\sigma_1\right)} O(1) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)}). \end{gathered}\]

\AtKey{\Here-th-t-170}\Pg{86}\textbf{Satz 170:} \emph{Für $\sigma > 1$ ist}
\[\frac{\zeta'}{\zeta}(s) = -\sum\limits_{\mathfrak{p}, m} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}},\]
\emph{wo in beliebiger Reihenfolge $\mathfrak{p}$ die Primideale, $m$ die positiven ganzen rationalen Zahlen durchläuft.}

\textbf{Beweis:} Für $|z| < 1$ ist
\[\frac{1}{1 - z} = e^{\sum\limits_{m=1}^{\infty} \frac{z^m}{m}};\]
also ist für $\sigma > 1$ und alle $\mathfrak{p}$
\[\frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} = e^{\sum\limits_{m} \frac{1}{m N\mathfrak{p}^{ms}}},\]
folglich nach \FR{0-84}{(84)}
\[\zeta(s) = e^{\sum\limits_{\mathfrak{p}, m} \frac{1}{m N\mathfrak{p}^{ms}}};\]
die Doppelreihe im Exponenten konvergiert absolut, außerdem für $\sigma > 1 + \delta$, $\delta > 0$ gleichmäßig, da
\[\sum\limits_{\mathfrak{p}, m} \frac{1}{N\mathfrak{p}^{m(1+\delta)}}\]
als Teilreihe von $\sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^{1+\delta}}$ konvergiert. Daher ist
\[\zeta'(s) = \zeta(s) \sum\limits_{\mathfrak{p}, m} \frac{-m \log N\mathfrak{p}}{m N\mathfrak{p}^{ms}} = -\zeta(s) \sum\limits_{\mathfrak{p}, m} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}.\]

\AtKey{\Here-th-t-171}\textbf{Satz 171:} \emph{Es bezeichne\footnote{Eine Verwechslung mit dem (nicht gleichzeitig auftretenden) Zeichen $N$ für die Norm ist nicht zu befürchten.} $N(T)$ für $T > 0$ die Anzahl der Nullstellen\footnote{Hierbei sind mehrfache Nullstellen, wie stets, in ihrer Vielfachheit zu zählen.} von $\zeta(s)$, welche dem Rechteck $0 \leq \sigma \leq 1$, $0 < t \leq T$ angehören (oder, was nach Satz \Go{\Here-th-t-155}{155} dasselbe ist, dem Horizontalstreifen $0 < t \leq T$). Dann ist bei wachsendem $T$}
\FA{0-141}\[N(T) = \frac{n}{2\pi} T \log T + \frac{\log |\Delta| - n - n \log 2\pi}{2\pi} T + O(\log T). \tag{141}\]
\Figs{\Fig{4}{Ein hochstehendes Rechteck, dessen senkrechte Seiten nach oben über die obere Seite hinaus verlängert sind; die linke Seite ist mit $\sigma = 0$, die rechte mit $\sigma = 1$, die untere mit $t = 0$, die obere mit $t = T$ bezeichnet.}}

\emph{Die Funktion $\zeta(s)$ hat also im Streifen $0 \leq \sigma \leq 1$ unendlich viele Wurzeln.}

\textbf{Beweis:} $N(T)$ deckt sich mit der Wurzelzahl der exkl. $s = 0$ und $s = 1$ in der ganzen Ebene regulären Funktion
\FA{0-142}\[\Phi(s) = A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \zeta(s) \tag{142}\]
\Pg{87}im gegebenen Rechteck, also, wenn $q > 0$ so gewählt ist, daß keine Ordinate einer Nullstelle zugleich $> 0$ und $\leq q$ ist, für $T > q$ mit der Wurzelzahl von $\Phi(s)$ im Rechteck $0 \leq \sigma \leq 1$, $q \leq t \leq T$.

Es genügt, \FR{0-141}{(141)} für so wachsendes $T$ zu beweisen, daß alle Wurzelordinaten übersprungen werden; denn, wenn für alle solchen $T > \tau$
\FA{0-143}\[|N(T) - A_1 T \log T - A_2 T| \leq \beta \log T \tag{143}\]
bewiesen ist, wo $\beta$, $A_1$ und $A_2$ von $T$ unabhängig sind, so folgt für ein $T_0 > \tau$, welches nicht „wurzelfrei“ ist, weil für alle hinreichend kleinen positiven $\delta$ erstens
\[N(T_0 + \delta) = N(T_0),\]
zweitens nach \FR{0-143}{(143)}
\[|N(T_0 + \delta) - A_1(T_0 + \delta) \log (T_0 + \delta) - A_2(T_0 + \delta)| \leq \beta \log (T_0 + \delta)\]
ist, wenn $\delta$ zu 0 strebt, \FR{0-143}{(143)} auch mit $T = T_0$.

Für „wurzelfreies“ $T > q$ ist $N(T)$, weil es auch die Wurzelzahl im Rechteck $1 - a \leq \sigma \leq a$, $q \leq t \leq T$ ist, wo $a$ vorläufig irgend eine Zahl $> 1$ ist, und weil der Rand dieses Rechtecks wurzelfrei ist, nach Cauchy durch die Formel gegeben
\[2\pi i N(T) = \int \frac{\Phi'}{\Phi}(s) ds,\]
erstreckt über den Rand des Rechtecks im positiven Sinn. Demnach ist
\FA{0-144}\[2\pi N(T) = \mathfrak{I} \int \frac{\Phi'}{\Phi}(s) ds. \tag{144}\]
\Figs{\Fig{5}{Ein hochstehendes Rechteck mit der linken Seite $\sigma = 1 - a$, der rechten Seite $\sigma = a$, der unteren Seite $t = q$ und der oberen Seite $t = T$, auf der der Punkt $\frac{1}{2} + Ti$ als dicker Punkt markiert ist; zwei gestrichelte senkrechte Geraden $\sigma = 0$ und $\sigma = 1$ gehen durch das Rechteck, eine gestrichelte waagerechte Gerade $t = 0$ liegt darunter.}}

Das Integral über die untere, von $T$ freie Rechtecksseite ist $O(1)$.

Der imaginäre Teil des Integrals über die rechte Seite ist gleich dem imaginären Teil des Integrals über die linke Seite. Es ist nämlich nach Satz \Go{\Here-th-t-155}{155}, 2.
\FA{0-145}\[\Phi(s) = \Phi(1 - s), \tag{145}\]
\[\Phi'(s) = -\Phi'(1 - s),\]
\FA{0-146}\[\frac{\Phi'}{\Phi}(s) = -\frac{\Phi'}{\Phi}(1 - s); \tag{146}\]
ferner ist $\Phi(s)$ nach \FR{0-142}{(142)} für $s > 1$ reell, so daß $\frac{\Phi'}{\Phi}(s)$ für konjugiert komplexe $s$ konjugiert komplexe Werte annimmt; daher ist wegen \FR{0-146}{(146)}
\[\begin{aligned} \mathfrak{I} \int\limits_{a+qi}^{a+Ti} \frac{\Phi'}{\Phi}(s) ds &= \int\limits_{q}^{T} \mathfrak{R} \frac{\Phi'}{\Phi}(a + ti) dt = -\int\limits_{q}^{T} \mathfrak{R} \frac{\Phi'}{\Phi}(1 - a - ti) dt \\ &= -\int\limits_{q}^{T} \mathfrak{R} \frac{\Phi'}{\Phi}(1 - a + ti) dt = -\mathfrak{I} \int\limits_{1-a+qi}^{1-a+Ti} \frac{\Phi'}{\Phi}(s) ds = \mathfrak{I} \int\limits_{1-a+Ti}^{1-a+qi} \frac{\Phi'}{\Phi}(s) ds. \end{aligned}\]

\Pg{88}Ferner ist das Integral über die beiden Hälften der oberen Rechtecksseite gleich; denn nach \FR{0-146}{(146)} ist
\[\begin{aligned} \mathfrak{I} \int\limits_{a+Ti}^{\frac{1}{2}+Ti} \frac{\Phi'}{\Phi}(s) ds &= \int\limits_{a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(\sigma + Ti) d\sigma = -\int\limits_{a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(1 - \sigma - Ti) d\sigma \\ &= \int\limits_{a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(1 - \sigma + Ti) d\sigma = -\int\limits_{1-a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(\sigma + Ti) d\sigma \\ &= \int\limits_{\frac{1}{2}}^{1-a} \mathfrak{I} \frac{\Phi'}{\Phi}(\sigma + Ti) d\sigma = \mathfrak{I} \int\limits_{\frac{1}{2}+Ti}^{1-a+Ti} \frac{\Phi'}{\Phi}(s) ds. \end{aligned}\]

Somit transformiert sich \FR{0-144}{(144)} einstweilen in
\FA{0-147}\[\pi N(T) = \mathfrak{I} \int\limits_{a+qi}^{\frac{1}{2}+Ti} \frac{\Phi'}{\Phi}(s) ds + O(1), \tag{147}\]
erstreckt erst aufwärts bis $a + Ti$, dann nach links.

Nach \FR{0-142}{(142)} ist nun
\[\frac{\Phi'}{\Phi}(s) = \log A + \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) + r_2 \frac{\Gamma'}{\Gamma}(s) + \frac{\zeta'}{\zeta}(s),\]
und die einzelnen Terme ergeben
\[\begin{gathered} \mathfrak{I} \int\limits_{a+qi}^{\frac{1}{2}+Ti} \log A ds = \mathfrak{I}((\tfrac{1}{2} - a + (T - q)i) \log A) = (T - q) \log A = T \log A + O(1); \\ \begin{aligned} \mathfrak{I}\left(r_2 \int\limits_{a+qi}^{\frac{1}{2}+Ti} \frac{\Gamma'}{\Gamma}(s) ds\right) &= r_2(\mathfrak{I} \log \Gamma(\tfrac{1}{2} + Ti) - \mathfrak{I} \log \Gamma(a + qi)) \\ &= r_2(T \log T - T) + O(1) \end{aligned} \end{gathered}\]
nach dem (nur für festes $\sigma = \frac{1}{2}$ verwerteten) Satz \Go{\Here-th-t-163}{163};
\[\begin{aligned} \mathfrak{I}\left(\frac{r_1}{2} \int\limits_{a+qi}^{\frac{1}{2}+Ti} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) ds\right) &= \frac{r_1}{2}\left(2 \mathfrak{I} \log \Gamma\left(\frac{1}{4} + \frac{T}{2} i\right) - 2 \mathfrak{I} \log \Gamma\left(\frac{a}{2} + \frac{q}{2} i\right)\right) \\ &= r_1\left(\frac{T}{2} \log \frac{T}{2} - \frac{T}{2}\right) + O(1), \end{aligned}\]
gleichfalls nach Satz \Go{\Here-th-t-163}{163}; ferner, weil $\frac{\zeta'}{\zeta}(s)$ nach Satz \Go{\Here-th-t-170}{170} eine für $\sigma = a$ absolut konvergente Reihe $\sum\limits_{m=2}^{\infty} \frac{c_m}{m^s}$ ist, \Pg{89}
\[\begin{gathered} \left| \mathfrak{I} \int\limits_{a+qi}^{a+Ti} \frac{\zeta'}{\zeta}(s) ds \right| = \left| \mathfrak{I} \int\limits_{a+qi}^{a+Ti} \sum\limits_{m=2}^{\infty} \frac{c_m}{m^s} ds \right| \\ = \left| -\mathfrak{I} \sum\limits_{m=2}^{\infty} \frac{c_m}{m^{a+Ti} \log m} + \mathfrak{I} \sum\limits_{m=2}^{\infty} \frac{c_m}{m^{a+qi} \log m} \right| \leq 2 \sum\limits_{m=2}^{\infty} \frac{|c_m|}{m^a \log m} = O(1). \end{gathered}\]

Demnach lehrt \FR{0-147}{(147)}
\[\begin{aligned} \pi N(T) = {} & T \log A + O(1) + \frac{r_1}{2} T \log T - \frac{r_1}{2} T \log 2 \\ & - \frac{r_1}{2} T + r_2 T \log T - r_2 T + \mathfrak{I} \int\limits_{a+Ti}^{\frac{1}{2}+Ti} \frac{\zeta'}{\zeta}(s) ds, \end{aligned}\]
also,
\[\mathfrak{I} \int\limits_{a+Ti}^{\frac{1}{2}+Ti} \frac{\zeta'}{\zeta}(s) ds = K(T)\]
gesetzt (alles für „wurzelfreies“ $T$),
\[N(T) = \frac{n}{2\pi} T \log T - \frac{n}{2\pi} T + \frac{\log A}{\pi} T - \frac{r_1 \log 2}{2\pi} T + O(1) + \frac{1}{\pi} K(T).\]
Hierin ist der Faktor von $T$
\[\begin{aligned}{}& \frac{1}{2\pi}(-n + 2 \log A - r_1 \log 2) \\ = {} & \frac{1}{2\pi}(-n - 2r_2 \log 2 - n \log \pi + \log |\Delta| - r_1 \log 2) \\ = {} & \frac{1}{2\pi}(\log |\Delta| - n - n \log 2\pi); \end{aligned}\]
daher ist, wenn $A_1$, $A_2$ die Konstanten in \FR{0-141}{(141)} sind,
\[N(T) = A_1 T \log T + A_2 T + O(1) + \frac{1}{\pi} K(T).\]

\FR{0-141}{(141)} wird also bewiesen sein, wenn es gelingt, für irgend ein $a > 1$ bei „wurzelfreiem“ $T$
\FA{0-148}\[K(T) = O(\log T) \tag{148}\]
festzustellen. Und zugleich merken wir uns für später, daß aus
\FA{0-149}\[\limsup\limits_{T=\infty} \frac{|K(T)|}{\log T} \leq \gamma \tag{149}\]
für „wurzelfrei“ wachsendes $T$ sich
\FA{0-150}\[\limsup\limits_{T=\infty} \frac{|N(T) - A_1 T \log T - A_2 T|}{\log T} \leq \frac{\gamma}{\pi} \tag{150}\]
\Pg{90}für „wurzelfrei“ wachsendes $T$, also (wegen der oben zu \FR{0-143}{(143)} gemachten Bemerkung) auch für stetig wachsendes $T$ ergibt.

Der Nachweis von \FR{0-148}{(148)} ist aber die Hauptschwierigkeit.

Die Zahl $a$ war bisher beliebig $> 1$; ich verfüge nun über $a$ so, daß
\FA{0-151}\[\zeta(a) < \frac{3}{2} \tag{151}\]
ist; das kann ich, weil für $a > 2$
\[\zeta(a) - 1 = \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^a} = \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^2} \cdot \frac{1}{m^{a-2}} \leq \frac{1}{2^{a-2}} \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^2}\]
ist, also für $a \to \infty$ gegen $0$ strebt. Aus \FR{0-151}{(151)} folgt
\FA{0-152}\[\mathfrak{R}\zeta(a + Ti) = 1 + \sum\limits_{m=2}^{\infty} \mathfrak{R}\,\frac{F(m)}{m^{a+Ti}} \geq 1 - \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^a} = 2 - \zeta(a) > \frac{1}{2}. \tag{152}\]

Ich nehme das „wurzelfreie“ $T$ alsbald $> 4a - 2$ an und wende Satz \Go{\Here-th-t-167}{167} an auf
\[G(s) = \frac{1}{2}(\zeta(s + Ti) + \zeta(s - Ti)),\ s_0 = a,\ R = 4a - 2.\]
$G(s)$ ist im Kreise $|s - a| \leq 4a - 2$ regulär, da dort $\mathfrak{I}(s + Ti) \geq T - (4a - 2) > 0$, $\mathfrak{I}(s - Ti) \leq -T + (4a - 2) < 0$ ist. Ferner ist nach \FR{0-152}{(152)}
\[\mu = |G(a)| = |\mathfrak{R}\zeta(a + Ti)| > \frac{1}{2}.\]
Außerdem ist $M$ höchstens gleich dem Maximum von $|\zeta(s)|$ in den beiden Kreisen um $a + Ti$ und $a - Ti$ mit dem Radius $4a - 2$, also, da aus Symmetriegründen nur der obere Kreis betrachtet zu werden braucht, wenn er zu einem Quadrate ergänzt wird, höchstens gleich dem Maximum von $|\zeta(s)|$ im Quadrate $-3a + 2 \leq \sigma \leq 5a - 2$, $T - 4a + 2 \leq t \leq T + 4a - 2$. Im Streifen $-3a + 2 \leq \sigma \leq 5a - 2$ ist aber nach Satz \Go{\Here-th-t-169}{169} für passendes $Q$
\[\zeta(s) = O(t^Q);\]
also ist
\[M = O((T + 4a - 2)^Q) = O(T^Q),\]
d. h. für $T > T_1$
\[M < T^{Q+1}.\]

Nach Satz \Go{\Here-th-t-167}{167} ist also für $T > T_1$ die Wurzelzahl $v$ von $G(s)$ im Kreise $|s - a| \leq \frac{R}{4} = a - \frac{1}{2}$ so beschaffen, daß
\[v \leq \log \frac{M}{\mu} < \log(2T^{Q+1}) = \log 2 + (Q + 1) \log T\]
ist; es ist daher
\[v = O(\log T).\]
\Pg{91}A fortiori gilt also für die Wurzelzahl $v_1$ auf der dem Kreise $|s - a| \leq a - \frac{1}{2}$ angehörigen reellen Strecke $\frac{1}{2} \leq s \leq a$
\[v_1 = O(\log T).\]

Auf dieser Strecke ist aber
\[G(s) = \mathfrak{R}\zeta(s + Ti).\]
Also verschwindet $\mathfrak{R}\zeta(s)$ auf dem Integrationswege $a + Ti$ bis $\frac{1}{2} + Ti$ in höchstens $v_1$ geometrisch verschiedenen Punkten. Daher ändert sich $\operatorname{arc} \zeta(s)$ auf dieser Strecke höchstens um $(v_1 + 1)\pi$; denn das Bild, welches $\zeta(s)$ von dieser Strecke entwirft, läßt sich in $v_1 + 1$ Stücke zerlegen, so daß jedes dieser Stücke (ohne den Nullpunkt zu treffen) ganz einer der beiden Halbebenen $\mathfrak{R}\zeta \geq 0$ oder $\mathfrak{R}\zeta \leq 0$ angehört, und somit sich auf jedem Stück $\operatorname{arc} \zeta(s)$ um höchstens $\pi$ ändert. Daher ist
\[|K(T)| = |\operatorname{arc} \zeta(\frac{1}{2} + Ti) - \operatorname{arc} \zeta(a + Ti)| \leq (v_1 + 1)\,\pi = O(\log T),\]
und \FR{0-148}{(148)}, also Satz \Go{\Here-th-t-171}{171} ist bewiesen.

\AtKey{\Here-th-t-172}\textbf{Satz 172:} \emph{Die über alle Wurzeln $\varrho$ von $\zeta(s)$ im Streifen $0 \leq \sigma \leq 1$ (exkl. der etwaigen Wurzel $s = 0$) erstreckte Summe}
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^{1+\delta}}\]
\emph{konvergiert für alle $\delta > 0$.}

\textbf{Beweis:} Dies braucht (da es jedenfalls nicht unendlich viele reelle Wurzeln zwischen $0$ und $1$ gibt) aus Symmetriegründen nur für die $\varrho$ der oberen Halbebene bewiesen zu werden. Wenn diese, nach wachsenden Ordinaten geordnet, $\varrho_1 = \beta_1 + \gamma_1 i, \cdots, \varrho_k = \beta_k + \gamma_k i, \cdots$ genannt werden (wobei die Reihenfolge der $\varrho$ mit gleicher Ordinate unerheblich ist), so folgt, weil nach Satz \Go{\Here-th-t-171}{171}
\[N(T) = O(T^{1+\frac{\delta}{2}})\]
ist, bei wachsendem $k$
\[\begin{gathered} k \leq N(\gamma_k) = O(\gamma_k^{1+\frac{\delta}{2}}), \\ \frac{1}{\gamma_k^{1+\frac{\delta}{2}}} = O\left(\frac{1}{k}\right), \\ \frac{1}{\gamma_k} = O\left(\frac{1}{k^{\frac{1}{1+\frac{\delta}{2}}}}\right), \\ \frac{1}{|\varrho_k|^{1+\delta}} \leq \frac{1}{\gamma_k^{1+\delta}} = O\left(\frac{1}{k^{\frac{1+\delta}{1+\frac{\delta}{2}}}}\right) = O\left(\frac{1}{k^{1+\frac{\delta}{2+\delta}}}\right), \end{gathered}\]
so daß die Summe über $k$ konvergiert.

\setcounter{footnote}{0}\PaperStart{17}{§ 16. Produktzerlegung der ganzen Funktion (s - 1)ζ(s)}
\SecTitle{\Pg{92}§~16.}{Produktzerlegung der ganzen Funktion $(s - 1)\,\zeta(s)$.}

\AtKey{\Here-th-t-173}\textbf{Satz 173:} \emph{Bei gegebenem $\delta > 0$ genügt die durch \FR{0-142}{(142)} definierte Funktion $\Phi(s)$ für alle hinreichend großen $|s|$, welches auch $\operatorname{arc} s$ sei, der Ungleichung}
\FA{0-153}\[|\Phi(s)| < e^{|s|^{1+\delta}}. \tag{153}\]

\textbf{Beweis:} Wegen
\FA{0-145b}\[\Phi(s) = \Phi(1 - s) \tag{145}\]
genügt es, \FR{0-153}{(153)} für alle hinreichend großen $|s|$ mit $\sigma \geq \frac{1}{2}$ zu zeigen; denn für $\sigma < \frac{1}{2}$ ist alsdann, wenn nur $|s|$ hinreichend groß ist,
\[|\Phi(s)| < e^{|1-s|^{1+\frac{\delta}{2}}} < e^{(|s|+|s|)^{1+\frac{\delta}{2}}} = e^{2^{1+\frac{\delta}{2}} |s|^{1+\frac{\delta}{2}}} < e^{|s|^{1+\delta}}.\]

Da $|\Phi(s)|$ nach Satz \Go{\Here-th-t-155}{155}, 5. für $\frac{1}{2} \leq \sigma \leq 2$, $t \geq 1$ beschränkt ist, brauche ich nur die Halbebene $\sigma \geq 2$ zu betrachten. In
\FA{0-142b}\[\Phi(s) = A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2}\, \zeta(s) \tag{142}\]
ist nun erstens für $\sigma \geq 2$
\[|A^s| = A^\sigma \leq (\text{Max.}(1, A))^\sigma \leq (\text{Max.}(1, A))^{|s|},\]
also, wenn obendrein $|s|$ hinreichend groß ist,
\[|A^s| < e^{|s|^{1+\frac{\delta}{2}}};\]
zweitens für $\sigma \geq 1$
\[\begin{gathered} |\Gamma(s)| = \left|\int\limits_0^\infty e^{-y} y^{s-1} dy\right| \leq \int\limits_0^\infty e^{-y} y^{\sigma-1} dy = \int\limits_0^1 e^{-y} y^{\sigma-1} dy + \int\limits_1^\infty e^{-y} y^{\sigma-1} dy \\ < \int\limits_0^1 e^{-y} dy + \int\limits_1^\infty e^{-y} y^{[\sigma]} dy < \int\limits_0^1 dy + \int\limits_0^\infty e^{-y} y^{[\sigma]} dy = 1 + [\sigma]! \leq 1 + [\sigma]^{[\sigma]} \\ \leq 1 + |s|^{|s|} = 1 + e^{|s| \log |s|}, \end{gathered}\]
also, wenn nur $|s|$ hinreichend groß ist,
\[|\Gamma(s)| < e^{|s|^{1+\frac{\delta}{2}}};\]
drittens nach dem eben Gefundenen für $\sigma \geq 2$
\[\left|\Gamma\left(\frac{s}{2}\right)\right| \leq 1 + e^{\left|\frac{s}{2}\right| \log \left|\frac{s}{2}\right|},\]
also bei hinreichend großem $|s|$
\[\left|\Gamma\left(\frac{s}{2}\right)\right| < e^{|s|^{1+\frac{\delta}{2}}};\]
\Pg{93}viertens für $\sigma \geq 2$
\[|\zeta(s)| \leq \zeta(2).\]

Für $\sigma \geq 2$, $|s| > \omega = \omega(\delta)$ ist also
\[|\Phi(s)| < e^{(1+r_1+r_2)\,|s|^{1+\frac{\delta}{2}}}\, \zeta(2) < e^{|s|^{1+\delta}}.\]

\AtKey{\Here-th-t-174}\textbf{Satz 174:} \emph{In der ganzen Funktion}
\[s(s - 1)\,\Phi(s) = \Psi(s),\]
\emph{welche nach \FR{0-145b}{(145)} der Funktionalgleichung}
\[\Psi(s) = \Psi(1 - s)\]
\emph{genügt, werde}
\[s = \frac{1}{2} + zi\]
\emph{gesetzt (wo $z$ eine komplexe Variable ist); in der entstehenden, wegen}
\[\Omega(z) = \Psi(\frac{1}{2} + zi) = \Psi(\frac{1}{2} - zi) = \Omega(-z)\]
\emph{geraden ganzen Funktion $\Omega(z)$ werde $z^2 = x$ gesetzt. Behauptet wird, daß}
\[\Omega(z) = G(x)\]
\emph{eine solche ganze Funktion von $x$ ist, daß bei gegebenem $\delta > 0$ für alle hinreichend großen $|x|$ (welches auch $\operatorname{arc} x$ sei)}
\[|G(x)| < e^{|x|^{\frac{1}{2}+\delta}}\]
\emph{ist.}

\textbf{Beweis:} Für alle hinreichend großen $|x|$ ist $|s| = |\frac{1}{2} + zi| \geq |z| - \frac{1}{2} = \sqrt{|x|} - \frac{1}{2}$ beliebig groß, also nach Satz \Go{\Here-th-t-173}{173}
\[|G(x)| < (\frac{1}{2} + \sqrt{|x|})(\frac{1}{2} + \sqrt{|x|})\, e^{\left(\frac{1}{2}+\sqrt{|x|}\right)^{1+\delta}} < e^{|x|^{\frac{1}{2}+\delta}}.\]

\AtKey{\Here-th-t-175}\textbf{Satz 175:} \emph{$G(x)$ ist keine ganze rationale Funktion.}

\textbf{Vorbemerkung:} Dies folgt schon aus Satz \Go{\Here-th-t-171}{171}, läßt sich aber leicht direkt beweisen.

\textbf{Beweis:} Sonst wäre $\Omega(z)$ eine ganze rationale Funktion von $z$, also $\Psi(s)$ eine ganze rationale Funktion von $s$, während für $s > 2$
\[\Psi(s) > 2 \cdot 1 \cdot \Phi(s) > 2A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2}\]
ist, also für unendlich wachsendes positives $s$ stärker als jede Potenz von $s$ unendlich wird; in der Tat ist für $s > 1$
\[\Gamma(s) > \int\limits_s^\infty e^{-u} u^{s-1} du > s^{s-1} \int\limits_s^\infty e^{-u} du = s^{s-1} e^{-s},\]
\Pg{94}also für $s > 2$
\[\begin{gathered} \Gamma\left(\frac{s}{2}\right) > \left(\frac{s}{2}\right)^{\frac{s}{2}-1} e^{-\frac{s}{2}}, \\ \Psi(s) > 2A^s \left(\frac{s}{2}\right)^{r_1\left(\frac{s}{2}-1\right)} e^{-\frac{r_1}{2}s} s^{r_2(s-1)} e^{-r_2 s} = e^{c_1 + c_2 \log s + c_3 s + \frac{n}{2} s \log s}, \end{gathered}\]
also für $s > s_0(k)$
\[\Psi(s) > e^{k \log s} = s^k.\]

\AtKey{\Here-th-t-176}\textbf{Satz 176:} \emph{Ist $g(x)$ eine ganze, nicht rationale Funktion, $g(0) \neq 0$ und stets}
\[|g(x)| < B e^{|x|^{\frac{3}{4}}},\]
\emph{so hat $g(x)$ unendlich viele Nullstellen $\xi_1, \xi_2, \cdots$, für welche}
\[\sum\limits_{k=1}^{\infty} \frac{1}{|\xi_k|}\]
\emph{konvergiert, und es ist überdies (bei beliebiger Anordnung der $\xi_k$)}
\[g(x) = g(0) \prod\limits_{k=1}^{\infty} \left(1 - \frac{x}{\xi_k}\right).\]

\textbf{Beweis:} Ein Beweis dieses klassischen Hadamardschen Satzes steht auf S. 299--310 meines \emph{Handbuchs}.

\AtKey{\Here-th-t-177}\textbf{Satz 177:} \emph{Die Funktion $G(x)$ des Satzes \Go{\Here-th-t-174}{174} hat unendlich viele Wurzeln. Die über die von $0$ verschiedenen Wurzeln $\xi_1, \xi_2, \cdots$ erstreckte Summe}
\FA{0-154}\[\sum\limits_{k=1}^{\infty} \frac{1}{|\xi_k|} \tag{154}\]
\emph{konvergiert, und es ist, wenn $l \geq 0$ die Ordnung der etwaigen Wurzel $0$ ist,}
\FA{0-155}\[G(x) = c_0 x^l \prod\limits_{k=1}^{\infty} \left(1 - \frac{x}{\xi_k}\right). \tag{155}\]

\textbf{Beweis:} Ich wende Satz \Go{\Here-th-t-176}{176} auf $g(x) = \frac{G(x)}{x^l}$ an. $g(x)$ ist nach Satz \Go{\Here-th-t-175}{175} nicht rational; nach Satz \Go{\Here-th-t-174}{174} mit $\delta = \frac{1}{4}$ ist für $|x| > \omega$
\[|G(x)| < e^{|x|^{\frac{3}{4}}},\]
also für $|x| > \text{Max.}\,(\omega, 1)$
\[|g(x)| < e^{|x|^{\frac{3}{4}}},\]
also für alle $x$ bei passender Wahl von $B$
\[|g(x)| < B e^{|x|^{\frac{3}{4}}}.\]

\AtKey{\Here-th-t-178}\Pg{95}\textbf{Satz 178:} \emph{Es ist, wenn $\varrho$ die von $0, -1, -2, \cdots$ verschiedenen Wurzeln von $\zeta(s)$ durchläuft (deren Existenz aus Satz \Go{\Here-th-t-171}{171} bekannt ist und durch Satz \Go{\Here-th-t-177}{177} nochmals bewiesen wurde),}
\FA{0-156}\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2} \tag{156}\]
\emph{konvergent (was auch aus Satz \Go{\Here-th-t-172}{172} bekannt ist) und bei beliebiger Anordnung der $\varrho$}
\FA{0-157}\[\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} (s-1) \zeta(s) = a e^{bs} s^{-1} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{157}\]
\emph{also wegen}
\[\frac{1}{\Gamma(s)} = e^{Cs} s \prod\limits_{m=1}^{\infty} \left(1 + \frac{s}{m}\right) e^{-\frac{s}{m}}\]
\emph{für die ganze Funktion $(s-1)\,\zeta(s)$ die Weierstraßsche Produktzerlegung}
\[\begin{aligned} (s-1)\,\zeta(s) &= a_1 e^{b_1 s} s^r \left(\prod\limits_{m=1}^{\infty} \left(1 + \frac{s}{2m}\right) e^{-\frac{s}{2m}}\right)^{r_1} \left(\prod\limits_{m=1}^{\infty} \left(1 + \frac{s}{m}\right) e^{-\frac{s}{m}}\right)^{r_2} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \\ &= a_1 e^{b_1 s} s^r \prod\limits_{\tau} \left(1 - \frac{s}{\tau}\right) e^{\frac{s}{\tau}}, \end{aligned}\]
\emph{wo $\tau$ in beliebiger Reihenfolge alle Wurzeln $\neq 0$ von $\zeta(s)$ durchläuft.}

\textbf{Beweis:} Je zwei $\varrho \neq \frac{1}{2}$ entsprechen einem $\xi = \xi_k$ des Satzes \Go{\Here-th-t-177}{177} mittels $\varrho = \frac{1}{2} \pm \sqrt{\xi_k}\, i$, einem mehrfachen $\xi_k$ natürlich Paare von $\varrho$ in gleicher Vielfachheit. Weil \FR{0-154}{(154)} konvergiert, konvergiert \FR{0-156}{(156)}. Das Produkt
\[\prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} = \psi(s)\]
konvergiert also unabhängig von der Reihenfolge der $\varrho$ und stellt eine ganze Funktion dar. Ich fasse hierin je zwei durch $\varrho' + \varrho'' = 1$ verbundene $\varrho \neq \frac{1}{2}$ zusammen. $\varrho = \frac{1}{2}$ hat die Vielfachheit $2l$, wo $l$ dieselbe Bedeutung wie im Satz \Go{\Here-th-t-177}{177} hat. Dann ist bei beliebiger Reihenfolge der $\varrho'$
\FA{0-158}\[\psi(s) = (1 - 2s)^{2l} e^{4ls} \prod\limits_{\varrho'} \left(1 - \frac{s}{\varrho'}\right) \left(1 - \frac{s}{\varrho''}\right) e^{s\left(\frac{1}{\varrho'} + \frac{1}{\varrho''}\right)}; \tag{158}\]
nun ist erstens
\[\sum\limits_{\varrho'} \left(\frac{1}{\varrho'} + \frac{1}{\varrho''}\right) = \sum\limits_{\varrho'} \left(\frac{1}{\varrho'} + \frac{1}{1 - \varrho'}\right) = \sum\limits_{\varrho'} \frac{1}{\varrho'(1 - \varrho')}\]
\Pg{96}absolut konvergent (weil \FR{0-156}{(156)} konvergiert); zweitens wegen $\varrho' + \varrho'' = 1$, $\varrho' \varrho'' = \frac{1}{4} + \xi_k$
\[\begin{aligned} \left(1 - \frac{s}{\varrho'}\right) \left(1 - \frac{s}{\varrho''}\right) &= 1 - \frac{s}{\frac{1}{4} + \xi_k} + \frac{s^2}{\frac{1}{4} + \xi_k} = \frac{1}{\frac{1}{4} + \xi_k} \left(\frac{1}{4} + \xi_k - s + s^2\right) \\ &= \frac{1}{\frac{1}{4} + \xi_k} \left(\xi_k + \left(s - \frac{1}{2}\right)^2\right) = \frac{1}{1 + \frac{1}{4\xi_k}} \left(1 + \frac{(s - \frac{1}{2})^2}{\xi_k}\right); \end{aligned}\]
drittens
\[\prod\limits_{k=1}^{\infty} \frac{1}{1 + \frac{1}{4\xi_k}}\]
gegen einen von $0$ verschiedenen Wert konvergent, weil $\sum\limits_{k=1}^{\infty} \frac{1}{4|\xi_k|}$ konvergiert; \FR{0-158}{(158)} ergibt also
\[\psi(s) = (1 - 2s)^{2l} e^{4ls} a_2 e^{b_2 s} \prod\limits_{k=1}^{\infty} \left(1 + \frac{(s - \frac{1}{2})^2}{\xi_k}\right).\]
Nun war
\FA{0-155b}\[G(x) = c_0 x^l \prod\limits_{k=1}^{\infty} \left(1 - \frac{x}{\xi_k}\right); \tag{155}\]
also ist die Funktion aus Satz \Go{\Here-th-t-174}{174}
\[\begin{gathered} \Psi(s) = G\left(-\left(s - \frac{1}{2}\right)^2\right) = c_0 (-1)^l \left(s - \frac{1}{2}\right)^{2l} \prod\limits_{k=1}^{\infty} \left(1 + \frac{(s - \frac{1}{2})^2}{\xi_k}\right) = a_3 e^{b_3 s} \psi(s), \\ \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} (s-1) \zeta(s) = (s-1) A^{-s} \Phi(s) = s^{-1} A^{-s} \Psi(s) = a e^{bs} s^{-1} \psi(s), \end{gathered}\]
was zu beweisen war.

\AtKey{\Here-th-t-179}\textbf{Satz 179:} \emph{In der ganzen Ebene ist}
\[\frac{\zeta'}{\zeta}(s) = b - \frac{1}{s-1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\]
\emph{(wo die Reihe, deren allgemeines Glied $\frac{s}{(s - \varrho)\varrho}$ ist, eo ipso absolut konvergiert, da \FR{0-156}{(156)} konvergiert).}

\textbf{Beweis:} Dies folgt durch logarithmisches Differentiieren von \FR{0-157}{(157)}, was beim Weierstraßschen Produkt $\prod\limits_{\varrho}$ bekanntlich faktorenweise geschehen kann.

\setcounter{footnote}{0}\PaperStart{18}{§ 17. Nochmals N(T)}
\SecTitle{\Pg{97}§~17.}{Nochmals $N(T)$.}

\AtKey{\Here-th-t-180}\textbf{Satz 180:} \emph{$N(T)$ habe die Bedeutung aus Satz \Go{\Here-th-t-171}{171}. Wenn $\alpha_1$, desgl. nachher $\alpha_2, \cdots$ eine absolute positive Konstante und $\lambda_1$, desgl. nachher $\lambda_2, \cdots$ eine nur vom Körper abhängige positive Konstante bezeichnet, so ist für $T \geq 2$ erstens}
\FA{0-159}\[N(T+1) - N(T-1) < \lambda_1 + n\alpha_1 \log T; \tag{159}\]
\emph{zweitens, wenn $\varrho$ in $\sideset{}{'}\sum$ nur alle Wurzeln $\beta + \gamma i$ mit $|T - \gamma| \geq 1$ durchläuft (also alle im kritischen Streifen, aus dem das Rechteck der Höhe $2$ mit der Mittellinie $t = T$ herausgenommen ist),}
\FA{0-160}\[\sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2} < \lambda_2 + n\alpha_2 \log T. \tag{160}\]

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-164}{164} (wenn er nur auf $\sigma = 2$ und $\sigma = 1$ angewendet wird) ist für $s = 2 + Ti$, $T \geq 2$
\[\left|\frac{\Gamma'}{\Gamma}(s)\right| < \alpha_3 \log T\]
und
\[\left|\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)\right| < \alpha_4 \log T;\]
ferner ist für $s = 2 + Ti$, $T \geq 2$ nach Satz \Go{\Here-th-t-170}{170}
\[\left|\frac{\zeta'}{\zeta}(s)\right| \leq -\frac{\zeta'}{\zeta}(2) = \lambda_3.\]
Dort ist ferner
\[\left|b - \frac{1}{s-1} - \frac{1}{s}\right| < |b| + 1 + 1 = \lambda_4,\]
mithin nach Satz \Go{\Here-th-t-179}{179}
\[\begin{gathered} \left|\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\right| < \lambda_3 + \lambda_4 + \frac{r_1}{2} \alpha_4 \log T + r_2 \alpha_3 \log T < \lambda_5 + n\alpha_5 \log T, \\ \sum\limits_{\varrho} \mathfrak{R}\left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) < \lambda_5 + n\alpha_5 \log T. \end{gathered}\]

Nun ist ebenda wegen $0 \leq \beta \leq 1$
\[\begin{aligned} \mathfrak{R}\left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= \mathfrak{R}\left(\frac{1}{2 + Ti - \beta - \gamma i} + \frac{1}{\beta + \gamma i}\right) = \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} + \frac{\beta}{\beta^2 + \gamma^2} \\ &\geq \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} \geq \frac{1}{4 + (T - \gamma)^2} \geq \frac{1}{4 + 4(T - \gamma)^2} = \frac{1}{4} \frac{1}{1 + (T - \gamma)^2}, \end{aligned}\]
also für $T \geq 2$
\FA{0-161}\[\sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} < 4\lambda_5 + 4n\alpha_5 \log T = \lambda_6 + n\alpha_6 \log T. \tag{161}\]

\Pg{98}1. In \FR{0-161}{(161)} gibt es $N(T+1)-N(T-1)$ Glieder mit $T-1<\gamma\leq T+1$. Für jedes derselben ist
\[\frac{1}{1+(T-\gamma)^2}\geq\frac{1}{1+1}=\frac{1}{2}.\]
Also ist
\[N(T+1)-N(T-1)<2(\lambda_6+n\alpha_6\log T)=\lambda_1+n\alpha_1\log T.\]

2. Für $|T-\gamma|\geq 1$ ist
\[\frac{1}{1+(T-\gamma)^2}\geq\frac{1}{(T-\gamma)^2+(T-\gamma)^2}=\frac{1}{2(T-\gamma)^2},\]
also
\[\sideset{}{'}\sum\limits_{\varrho}\frac{1}{(T-\gamma)^2}<2(\lambda_6+n\alpha_6\log T)=\lambda_2+n\alpha_2\log T.\]

\AtKey{\Here-th-t-181}\textbf{Satz 181:} \emph{Für $s=\sigma+Ti$, $-1\leq\sigma\leq 2$, $T\geq 2$ ist}
\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_7+n\alpha_7\log T,\]
\emph{wo $\sum'$ dieselbe Bedeutung wie im Satz} \Go{\Here-th-t-180}{180} \emph{hat.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-179}{179} ist
\[\frac{\zeta'}{\zeta}(s+3)=b-\frac{1}{s+2}-\frac{1}{s+3}-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{3}{2}+\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(3+s)+\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right);\]
nach Satz \Go{\Here-th-t-164}{164} ist für $-1\leq\sigma\leq 2$, $T\geq 2$
\[\left|\frac{\Gamma'}{\Gamma}(3+s)\right|<\alpha_8\log T\]
und
\[\left|\frac{\Gamma'}{\Gamma}\left(\frac{3}{2}+\frac{s}{2}\right)\right|<\alpha_9\log T,\]
also, wegen
\[\left|\frac{\zeta'}{\zeta}(s+3)\right|\leq-\frac{\zeta'}{\zeta}(2)=\lambda_3\]
nebst
\[\begin{gathered}\left|b-\frac{1}{s+2}-\frac{1}{s+3}\right|<|b|+1+1=\lambda_4,\\ \left|\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_5+n\alpha_{10}\log T.\end{gathered}\]

Die Anzahl der Glieder dieser Summe mit $|T-\gamma|<1$, d. h. $T-1<\gamma<T+1$, ist $\leq N(T+1)-N(T-1)$, also $<\lambda_1+n\alpha_1\log T$ nach \FR{0-159}{(159)}; jedes dieser Glieder mit $|T-\gamma|<1$ ist wegen $\mathfrak{R}(s+3-\varrho)=\sigma+3-\beta\geq-1+3-1=1$ und $\mathfrak{I}(\varrho)>T-1\geq 1$ absolut $<\frac{1}{1}+\frac{1}{1}=2$. Daher ist
\FA{0-162}\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_5+n\alpha_{10}\log T+2(\lambda_1+n\alpha_1\log T)=\lambda_8+n\alpha_{11}\log T.\tag{162}\]

\Pg{99}Nun ist
\[\begin{aligned}{}&\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)-\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right)\right|=\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}-\frac{1}{s+3-\varrho}\right)\right|\\ &\qquad=\left|\sideset{}{'}\sum\limits_{\varrho}\frac{3}{(s-\varrho)(s+3-\varrho)}\right|\leq\sideset{}{'}\sum\limits_{\varrho}\frac{3}{|(s-\varrho)(s+3-\varrho)|}\\ &\qquad\leq\sideset{}{'}\sum\limits_{\varrho}\frac{3}{|\mathfrak{I}(s-\varrho)||\mathfrak{I}(s+3-\varrho)|}=\sideset{}{'}\sum\limits_{\varrho}\frac{3}{|T-\gamma|^2},\end{aligned}\]
also nach \FR{0-160}{(160)}
\FA{0-163}\[<3(\lambda_2+n\alpha_2\log T)=\lambda_9+n\alpha_{12}\log T.\tag{163}\]

Aus \FR{0-162}{(162)} und \FR{0-163}{(163)} folgt schließlich
\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right|<(\lambda_8+\lambda_9)+n(\alpha_{11}+\alpha_{12})\log T=\lambda_7+n\alpha_7\log T.\]

\AtKey{\Here-th-t-182}\textbf{Satz 182:}
\[\limsup\limits_{T=\infty}\frac{\left|N(T)-\frac{n}{2\pi}T\log T-\frac{\log|\Delta|-n-n\log 2\pi}{2\pi}T\right|}{\log T}\leq n\alpha_{13}.\]

\textbf{Beweis:} Nach der oben über \FR{0-149}{(149)} und \FR{0-150}{(150)} gemachten Bemerkung genügt es, für „wurzelfrei“ wachsendes $T$
\FA{0-164}\[\limsup\limits_{T=\infty}\frac{\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{\zeta'}{\zeta}(s)\,ds\right|}{\log T}\leq n\alpha_{14}\tag{164}\]
zu beweisen.

Ich gehe von der Formel des Satzes \Go{\Here-th-t-179}{179} aus, in der ich noch $\sum\limits_{\varrho}$ in $\sideset{}{'}\sum\limits_{\varrho}+\sideset{}{''}\sum\limits_{\varrho}$ zerlege, wo also $\sideset{}{''}\sum\limits_{\varrho}$ sich auf die etwaigen $\varrho$ mit $|T-\gamma|<1$ bezieht:
\FA{0-165}\[\left\{\begin{aligned}{}&\frac{\zeta'}{\zeta}(s)=b-\frac{1}{s-1}-\frac{1}{s}-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(s)\\ &\qquad+\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)+\sideset{}{''}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right).\end{aligned}\right.\tag{165}\]

Auf dem Wege $2+Ti$ bis $\frac{1}{2}+Ti$ ist für $T\geq 2$ erstens
\[\left|b-\frac{1}{s-1}-\frac{1}{s}\right|<\lambda_{10},\]
\Pg{100}zweitens nach Satz \Go{\Here-th-t-164}{164}
\[\left|-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(s)\right|<n\alpha_{15}\log T,\]
drittens nach Satz \Go{\Here-th-t-181}{181}
\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_7+n\alpha_7\log T;\]
daher ist
\FA{0-166}\[\begin{aligned}{}&\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\left(b-\frac{1}{s-1}-\frac{1}{s}-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(s)+\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right)ds\right|\\ &\qquad<\frac{3}{2}(\lambda_{10}+n\alpha_{15}\log T+\lambda_7+n\alpha_7\log T)=\lambda_{11}+n\alpha_{16}\log T.\end{aligned}\tag{166}\]

Die Summe $\sideset{}{''}\sum\limits_{\varrho}$ hat nach \FR{0-159}{(159)} weniger als $\lambda_1+n\alpha_1\log T$ Glieder; für jedes ist
\[\begin{gathered}\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{s-\varrho}\right|<\pi,\\ \left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{\varrho}\right|\leq\frac{3}{2}\frac{1}{|\varrho|}<\frac{3}{2}\frac{1}{T-1}\leq\frac{3}{2};\end{gathered}\]
daher ist
\FA{0-167}\[\begin{aligned}{}&\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\sideset{}{''}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)ds\right|=\left|\sideset{}{''}\sum\limits_{\varrho}\left(\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{s-\varrho}+\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{\varrho}\right)\right|\\ &\qquad\leq\sideset{}{''}\sum\limits_{\varrho}\left(\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{s-\varrho}\right|+\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{\varrho}\right|\right)\\ &\qquad<\left(\pi+\frac{3}{2}\right)(\lambda_1+n\alpha_1\log T)=\lambda_{12}+n\alpha_{17}\log T.\end{aligned}\tag{167}\]

Aus \FR{0-165}{(165)}, \FR{0-166}{(166)} und \FR{0-167}{(167)} folgt für „wurzelfreies“ $T\geq 2$
\[\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{\zeta'}{\zeta}(s)ds\right|<(\lambda_{11}+\lambda_{12})+n(\alpha_{16}+\alpha_{17})\log T=\lambda_{13}+n\alpha_{18}\log T,\]
\FA{0-164b}\[\limsup\limits_{T=\infty}\frac{\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{\zeta'}{\zeta}(s)\,ds\right|}{\log T}\leq n\alpha_{14}.\tag{164}\]

\setcounter{footnote}{0}\PaperStart{19}{§ 18. Nichtverschwinden von ζ(s) in einem Teile des kritischen Streifens}
\SecTitle{\Pg{101}§~18.}{Nichtverschwinden von $\zeta(s)$ in einem Teile des kritischen Streifens.}

\AtKey{\Here-th-t-183}\textbf{Satz 183:} \emph{$\zeta(s)$ hat keine Nullstelle auf der Geraden $\sigma=1$; also zufolge der Funktionalgleichung auch keine auf der Geraden $\sigma=0$, abgesehen etwa von $s=0$.}

\textbf{Beweis:} Für $\sigma>1$ ist nach Satz \Go{\Here-th-t-170}{170}
\[-\frac{\zeta'}{\zeta}(s)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}.\]
Für $\sigma>1$, $t\gtreqless 0$ ist also
\[\begin{gathered}-\frac{\zeta'}{\zeta}(\sigma+ti)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m(\sigma+ti)}},\\ -\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+ti)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(mt\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}},\\ -\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+2ti)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(2mt\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}},\\ -\frac{\zeta'}{\zeta}(\sigma)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m\sigma}}.\end{gathered}\]

Für jedes reelle $\varphi$ ist
\FA{0-168}\[3+4\cos\varphi+\cos 2\varphi=3+4\cos\varphi+2\cos^2\varphi-1=2(1+\cos\varphi)^2\geq 0;\tag{168}\]
daher ist für $\sigma>1$, $t\gtreqless 0$
\FA{0-169}\[\begin{aligned}{}&-3\frac{\zeta'}{\zeta}(\sigma)-4\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+ti)-\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+2ti)\\ &\qquad=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\,(3+4\cos(mt\log N\mathfrak{p})+\cos(2mt\log N\mathfrak{p}))}{N\mathfrak{p}^{m\sigma}}\geq 0.\end{aligned}\tag{169}\]

Es sei nun ein $1+t_0i$, $t_0\gtrless 0$, Nullstelle und zwar $k$ter Ordnung ($k\geq 1$); das zugehörige $1+2t_0i$ sei Nullstelle $l$ter Ordnung ($l\geq 0$), d. h. im Falle $l=0$ nicht Nullstelle. Aus
\[\lim\limits_{s=1}(s-1)\frac{\zeta'}{\zeta}(s)=-1,\lim\limits_{s=1+t_0i}(s-(1+t_0i))\frac{\zeta'}{\zeta}(s)=k,\lim\limits_{s=1+2t_0i}(s-(1+2t_0i))\frac{\zeta'}{\zeta}(s)=l\]
folgt für $\sigma\to 1$ (von rechts)
\[\begin{gathered}(\sigma-1)\frac{\zeta'}{\zeta}(\sigma)\to-1,\ (\sigma-1)\frac{\zeta'}{\zeta}(\sigma+t_0i)\to k,\ (\sigma-1)\frac{\zeta'}{\zeta}(\sigma+2t_0i)\to l,\\ (\sigma-1)\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+t_0i)\to k,\ (\sigma-1)\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+2t_0i)\to l,\end{gathered}\]
\Pg{102}also nach \FR{0-169}{(169)}, wenn erst mit $\sigma-1$ multipliziert und dann zur Grenze übergegangen wird,
\[\begin{gathered} 3-4k-l\geq 0,\\ k\leq\frac{3-l}{4}\leq\frac{3}{4}, \end{gathered}\]
was mit $k\geq 1$ in Widerspruch steht.

\AtKey{\Here-th-t-184}\textbf{Satz 184:} \emph{Es gibt eine positive absolute Konstante $\alpha_{19}$ und ein nur vom Körper abhängiges positives $\lambda_{14}$ derart, daß für}
\[\begin{gathered} \sigma\geq 1-\frac{1}{n\alpha_{19}\log t},\ t\geq\lambda_{14}\\ \zeta(s)\neq 0 \end{gathered}\]
\emph{ist.}
\Figs{\Fig{6}{Drei gestrichelte Geraden, eine waagerechte mit der Bezeichnung $t=0$ und zwei senkrechte mit den Bezeichnungen $\sigma=0$ und $\sigma=1$; oben ein schraffiertes, nach oben und rechts offenes Gebiet, das unten von der waagerechten Geraden $t=\lambda_{14}$ und links von einer Kurve begrenzt wird, die sich von links her der Geraden $\sigma=1$ nähert.}}

\textbf{Beweis:} Für $1<\sigma<2$, $t\geq 2$ ist nach Satz \Go{\Here-th-t-179}{179} und Satz \Go{\Here-th-t-164}{164}
\[\begin{aligned} \mathfrak{R}\frac{\zeta'}{\zeta}(s)&>-\lambda_{15}-n\alpha_{20}\log t+\sum\limits_{\varrho}\mathfrak{R}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\\ -\mathfrak{R}\frac{\zeta'}{\zeta}(s)&<\lambda_{15}+n\alpha_{20}\log t-\sum\limits_{\varrho}\mathfrak{R}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right); \end{aligned}\]
wegen
\[\mathfrak{R}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)=\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}+\frac{\beta}{\beta^2+\gamma^2}>\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}\]
ist also
\FA{0-170}\[\begin{aligned} \sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(mt\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}}&=-\mathfrak{R}\frac{\zeta'}{\zeta}(s)\\ &<\lambda_{15}+n\alpha_{20}\log t-\sum\limits_{\varrho}\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}. \end{aligned}\tag{170}\]

Aus \FR{0-170}{(170)} folgt zunächst wegen $\sum\limits_{\varrho}>0$ für $1<\sigma<2$, $t\geq 2$
\FA{0-171}\[-\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+ti)<\lambda_{15}+n\alpha_{20}\log t.\tag{171}\]

Nun sei $\beta_0+\gamma_0 i$ irgend eine bestimmte Nullstelle mit $\gamma_0\geq 2$. Dann folgt wegen
\[\sum\limits_{\varrho}\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}>\frac{\sigma-\beta_0}{(\sigma-\beta_0)^2+(t-\gamma_0)^2}\]
aus \FR{0-170}{(170)}, wenn dort $t=\gamma_0$ eingesetzt wird, für $1<\sigma<2$
\FA{0-172}\[\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(m\gamma_0\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}}<\lambda_{15}+n\alpha_{20}\log\gamma_0-\frac{1}{\sigma-\beta_0}.\tag{172}\]
\Pg{103}Außerdem ist nach \FR{0-171}{(171)}, $t=2\gamma_0$ eingesetzt, für $1<\sigma<2$
\FA{0-173}\[\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(2m\gamma_0\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}}<\lambda_{15}+n\alpha_{20}\log(2\gamma_0)=\lambda_{16}+n\alpha_{20}\log\gamma_0;\tag{173}\]
ferner ist (weil $(s-1)\frac{\zeta'}{\zeta}(s)\to-1$ für $s\to 1$ ist) für $1<\sigma<2$
\FA{0-174}\[\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m\sigma}}<\lambda_{17}+\frac{1}{\sigma-1}.\tag{174}\]

Aus \FR{0-172}{(172)}, \FR{0-173}{(173)}, \FR{0-174}{(174)} folgt, wenn mit 4, 1, 3 multipliziert und addiert wird, wegen \FR{0-168}{(168)}
\[\begin{gathered} 0<4\lambda_{15}+4n\alpha_{20}\log\gamma_0-\frac{4}{\sigma-\beta_0}+\lambda_{16}+n\alpha_{20}\log\gamma_0+3\lambda_{17}+\frac{3}{\sigma-1}\\ =\lambda_{18}+n\alpha_{21}\log\gamma_0+\frac{3}{\sigma-1}-\frac{4}{\sigma-\beta_0},\\ \frac{1}{\sigma-\beta_0}<\lambda_{18}+n\alpha_{21}\log\gamma_0+\frac{3}{4}\,\frac{1}{\sigma-1}, \end{gathered}\]
also für $\gamma_0\geq\lambda_{14}$, $1<\sigma<2$ (indem etwa $\alpha_{22}=\alpha_{21}+1$ gesetzt wird)
\FA{0-175}\[\frac{1}{\sigma-\beta_0}<n\alpha_{22}\log\gamma_0+\frac{3}{4}\,\frac{1}{\sigma-1}.\tag{175}\]

Hierin darf $\alpha_{22}>1$, $\lambda_{14}>3$ angenommen werden (da sonst diese Konstanten nur zu vergrößern wären). Alsdann darf ich in \FR{0-175}{(175)}
\[\sigma=1+\frac{1}{5n\alpha_{22}\log\gamma_0}\]
einsetzen, da diese Zahl $>1$ und $<1+\frac{1}{5\cdot 1\cdot 1\cdot\log 3}<2$ ist:
\[\begin{gathered} \frac{1}{1-\beta_0+\frac{1}{5n\alpha_{22}\log\gamma_0}}<n\alpha_{22}\log\gamma_0+\frac{3}{4}\cdot 5n\alpha_{22}\log\gamma_0=\frac{19}{4}n\alpha_{22}\log\gamma_0,\\ \frac{4}{19}\,\frac{1}{n\alpha_{22}\log\gamma_0}<1-\beta_0+\frac{1}{5n\alpha_{22}\log\gamma_0},\\ \beta_0<1-\left(\frac{4}{19}-\frac{1}{5}\right)\frac{1}{n\alpha_{22}\log\gamma_0}=1-\frac{1}{95n\alpha_{22}\log\gamma_0}=1-\frac{1}{n\alpha_{19}\log\gamma_0}. \end{gathered}\]

Für $t\geq\lambda_{14}$, $\sigma\geq 1-\frac{1}{n\alpha_{19}\log t}$ ist also
\[\zeta(s)\neq 0.\]

\KOpening{C3}{2}{\Pg{104}Drittes Kapitel.}{Der Primidealsatz.}{Drittes Kapitel. Der Primidealsatz}

\setcounter{footnote}{0}\PaperStart{20}{§ 19. Weitere Hilfssätze über die Zetafunktion}
\SecTitle{§~19.}{Weitere Hilfssätze über die Zetafunktion.}

\AtKey{\Here-th-t-185}\textbf{Satz 185:} \emph{Ist $F(s)$ für $|s-s_0|\leq R$ regulär, $0<r<R$, $\mathfrak{A}=\operatorname*{Max.}\limits_{|s-s_0|\leq R}\mathfrak{R}F(s)$, so ist für $|s-s_0|\leq r$}
\[|F(s)|\leq 2|F(s_0)|\frac{R}{R-r}+2\mathfrak{A}\frac{r}{R-r}.\]

\textbf{Beweis:} Ist in den schon einmal zitierten Seiten 299--301 meines \emph{Handbuchs} enthalten.

\AtKey{\Here-th-t-186}\textbf{Satz 186:} \emph{Für}
\[\sigma\geq 1-\frac{1}{n\alpha_{23}\log t},\ t\geq\lambda_{19}>1\]
\emph{ist}
\[\left|\frac{\zeta'}{\zeta}(s)\right|<\lambda_{20}\log^3 t.\]

\textbf{Beweis:} Die für $\sigma>1$ durch
\[\sum\limits_{\mathfrak{p},m}\frac{1}{mN\mathfrak{p}^{ms}}\]
definierte Funktion
\[\Zeta(s)=\log\zeta(s)\]
ist nach Satz \Go{\Here-th-t-184}{184} im Gebiete
\[\sigma\geq 1-\frac{1}{n\alpha_{19}\log t},\ t\geq\lambda_{14}\]
regulär, wobei $\lambda_{14}>3$, $\alpha_{19}>1$ angenommen werden darf.

Für $t_0\geq\lambda_{19}$ gehört der Kreis mit dem Mittelpunkt $2+t_0i$ und dem Radius $1+\frac{1}{2n\alpha_{19}\log t_0}$ diesem Gebiet an; denn jeder Kreispunkt $s=\sigma+ti$ hat seine Ordinate
\[t\geq t_0-1-\frac{1}{2n\alpha_{19}\log t_0}>\lambda_{14}\]
für $t_0\geq\lambda_{21}$, und seine Abszisse
\[\sigma\geq 1-\frac{1}{2n\alpha_{19}\log t_0},\]
während
\[1-\frac{1}{n\alpha_{19}\log t}\leq 1-\frac{1}{n\alpha_{19}\log\left(t_0+1+\frac{1}{2n\alpha_{19}\log t_0}\right)},\]
\Pg{105}also wegen
\[\lim\limits_{t_0=\infty}\frac{\log\left(t_0+1+\frac{1}{2n\alpha_{19}\log t_0}\right)}{\log t_0}=1\]
für $t_0\geq\lambda_{22}$ kleiner als $1-\frac{1}{2n\alpha_{19}\log t_0}$ ist.

Ich wende nun Satz \Go{\Here-th-t-185}{185} für $t_0\geq\lambda_{19}$ an auf
\[F(s)=\Zeta(s),\ s_0=2+t_0i,\ R=1+\frac{1}{2n\alpha_{19}\log t_0},\ r=1+\frac{1}{3n\alpha_{19}\log t_0}.\]
Wegen
\[\begin{gathered} R<2,\\ |F(s_0)|\leq\Zeta(2)=\lambda_{23},\\ \mathfrak{A}\leq\log\operatorname*{Max.}\limits_{\substack{0\leq\sigma\leq 4\\ t_0-2\leq t\leq t_0+2}}|\zeta(s)|<\lambda_{24}\log t_0 \end{gathered}\]
(nach Satz \Go{\Here-th-t-169}{169}) ergibt Satz \Go{\Here-th-t-185}{185} für $|s-s_0|\leq r$
\[|F(s)|<2\lambda_{23}\frac{2}{\frac{1}{6n\alpha_{19}\log t_0}}+2\lambda_{24}\log t_0\frac{2}{\frac{1}{6n\alpha_{19}\log t_0}}<\lambda_{25}\log^2 t_0,\]
also für $|s-s_0|\leq 1+\frac{1}{4n\alpha_{19}\log t_0}$
\FA{0-176}\[\left|\frac{\zeta'}{\zeta}(s)\right|=|F'(s)|\leq\frac{\operatorname*{Max.}\limits_{|s-s_0|\leq r}|F(s)|}{\frac{1}{12n\alpha_{19}\log t_0}}<12n\alpha_{19}\log t_0\cdot\lambda_{25}\log^2 t_0=\lambda_{26}\log^3 t_0.\tag{176}\]
\FR{0-176}{(176)} gilt insbesondere auf dem Radius $1-\frac{1}{4n\alpha_{19}\log t_0}+t_0i$ bis $2+t_0i$ dieses Kreises für $t_0\geq\lambda_{19}$. Für $\sigma\geq 2$, $t_0\geq\lambda_{19}$ ist aber
\[\left|\frac{\zeta'}{\zeta}(s)\right|\leq-\frac{\zeta'}{\zeta}(2)=\lambda_{3};\]
für $\sigma\geq 1-\frac{1}{4n\alpha_{19}\log t}$, $t\geq\lambda_{19}$ ist also
\[\left|\frac{\zeta'}{\zeta}(s)\right|<\lambda_{20}\log^3 t,\]
womit Satz \Go{\Here-th-t-186}{186} bewiesen ist.

\AtKey{\Here-th-t-187}\textbf{Satz 187:} \emph{Für $y>0$ ist bei Integration über die Gerade $\sigma=2$}
\[\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^2}\,ds=\left\{\begin{array}{cl} 2\pi i\log y,&\text{\emph{falls }}y\geq 1;\\ 0\quad,&\text{\emph{falls }}0<y\leq 1. \end{array}\right.\]

\textbf{Beweis:} Vgl. S. 180--183 meines \emph{Handbuchs}.

\AtKey{\Here-th-t-188}\Pg{106}\textbf{Satz 188:} \emph{Es gibt eine positive absolute Konstante $\alpha$ und zwei vom Körper abhängige Konstanten $v > 1$, $k > 0$, so daß im Gebiete}
\FA{0-177}\FA{0-178}\FA{0-179}\[\left\{\begin{aligned} t \geq v,\ \sigma &\geq 1 - \frac{1}{n\alpha \log t}, \\ -v \leq t \leq v,\ \sigma &\geq 1 - \frac{1}{n\alpha \log v} = \Theta, \\ t \leq -v,\ \sigma &\geq 1 - \frac{1}{n\alpha \log(-t)}, \end{aligned}\right. \tag*{$\begin{gathered}(177)\\[8pt](178)\\[8pt](179)\end{gathered}$}\]
\emph{exkl. des Punktes $s = 1$, der Pol erster Ordnung mit dem Residuum $1$ ist, die für $\sigma > 1$ durch die Reihe}
\[\sum\limits_{\mathfrak{p}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^s} = K(s)\]
\emph{definierte Funktion $K(s)$ regulär ist und für \FR{0-177}{(177)} die Ungleichung}
\FA{0-180}\[|K(s)| < k \log^3 t \tag{180}\]
\emph{erfüllt.}
\Figs{\Fig{7}{Eine dick gezogene Kurve, die oben und unten gekrümmt verläuft und in der Mitte ein gerades senkrechtes Stück hat, links von einer senkrechten gestrichelten Geraden; ohne Buchstaben und Zahlen.}}

\textbf{Beweis:} Das $\lambda_{19}$ des Satzes \Go{\Here-th-t-186}{186} darf ich $> 3$ annehmen, das $\alpha_{23} > 2$. Ich setze $\alpha = \alpha_{23}$ und wähle $v \geq \lambda_{19}$ so, daß $\zeta(s)$ für $-\lambda_{19} \leq t \leq \lambda_{19}$, $\sigma \geq 1 - \frac{1}{n\alpha \log v} = \Theta$ von $0$ verschieden ist (was nach Satz \Go{\Here-th-t-183}{183} geht), also im Gebiete \FR{0-177}{(177)}, \FR{0-178}{(178)}, \FR{0-179}{(179)} nicht verschwindet. Jedenfalls ist dabei $\Theta > 1 - \frac{1}{1 \cdot 2 \log 3} > 1 - \frac{1}{2} = \frac{1}{2}$.

Für $\sigma > 1$ ist
\[K(s) = -\frac{\zeta'}{\zeta}(s) - \sum\limits_{\substack{\mathfrak{p}, m \\ m > 1}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}};\]
ferner ist
\[\sum\limits_{\substack{\mathfrak{p}, m \\ m > 1}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}\]
für $\sigma > \frac{1}{2}$ absolut konvergent, für $\sigma > \frac{1}{2} + \delta$, $\delta > 0$ gleichmäßig konvergent und dem absoluten Betrage nach beschränkt, also für $\sigma > \frac{1}{2}$ regulär, was alles aus der Konvergenz von
\[\sum\limits_{\substack{\mathfrak{p}, m \\ m > 1}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m\left(\frac{1}{2} + \delta\right)}} = \sum\limits_{\mathfrak{p}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{\frac{1}{2} + \delta}\left(N\mathfrak{p}^{\frac{1}{2} + \delta} - 1\right)}\]
folgt.
\Figs{\Fig{8}{Eine senkrechte gestrichelte Gerade mit der Bezeichnung $\sigma = 1$ und ein nach rechts offener Streifen, begrenzt links durch die senkrechte Strecke $\sigma = \Theta$, oben durch die waagerechte Gerade $t = \lambda_{19}$ und unten durch die waagerechte Gerade $t = -\lambda_{19}$.}}

$K(s)$ ist also im Gebiete \FR{0-177}{(177)}, \FR{0-178}{(178)}, \FR{0-179}{(179)} regulär bis auf den Pol \Pg{107}erster Ordnung $s = 1$ mit dem Residuum $1$; da ferner wegen $\Theta > \frac{1}{2}$ für $\sigma \geq \Theta$ nach dem Gesagten
\[\left| K(s) + \frac{\zeta'}{\zeta}(s) \right| < \lambda_{27}\]
ist, ist im Gebiete \FR{0-177}{(177)} nach Satz \Go{\Here-th-t-186}{186}
\[|K(s)| < \lambda_{20} \log^3 t + \lambda_{27} < k \log^3 t.\]

\setcounter{footnote}{0}\PaperStart{21}{§ 20. Beweis des Primidealsatzes}
\SecTitle{§~20.}{Beweis des Primidealsatzes.}

\AtKey{\Here-th-t-189}\textbf{Satz 189:} \emph{Für wachsendes $x$ ist}
\[P(x) = \sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} \log \frac{x}{N\mathfrak{p}} = x + O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right).\]

\textbf{Beweis:} Es sei $x > 1$. Das Integral
\[\int\limits_{2 - \infty i}^{2 + \infty i} \frac{x^s}{s^2} K(s) ds = \int\limits_{2 - \infty i}^{2 + \infty i} \frac{x^s}{s^2} \sum\limits_{\mathfrak{p}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^s} ds\]
konvergiert wegen
\[\left| \frac{x^s}{s^2} K(s) \right| \leq \frac{x^2}{4 + t^2} K(2).\]
Auch
\[\int\limits_{-\infty}^{\infty} \left| \frac{x^s}{s^2} \right| \sum\limits_{\mathfrak{p}} \left| \frac{\log N\mathfrak{p}}{N\mathfrak{p}^s} \right| dt \qquad (s = 2 + ti)\]
konvergiert, weil der Integrand $= \frac{x^2}{4 + t^2} K(2)$ ist. Daher kann Summation und Integration vertauscht werden:
\[\int\limits_{2 - \infty i}^{2 + \infty i} \frac{x^s}{s^2} K(s) ds = \sum\limits_{\mathfrak{p}} \log N\mathfrak{p} \int\limits_{2 - \infty i}^{2 + \infty i} \frac{\left(\frac{x}{N\mathfrak{p}}\right)^s}{s^2} ds,\]
und dies ist nach Satz \Go{\Here-th-t-187}{187}
\[= 2\pi i \sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} \log \frac{x}{N\mathfrak{p}} = 2\pi i P(x).\]

Es sei $\omega_1 < -v$, $\omega_2 > v$, wo $v$ die im Satz \Go{\Here-th-t-188}{188} angegebene Bedeutung hat. Ich wende den Cauchyschen Satz auf
\[\int \frac{x^s}{s^2} K(s) ds\]
\Pg{108}und den Weg an: von $2 + \omega_1 i$ geradlinig aufwärts bis $2 + \omega_2 i$, geradlinig nach links bis $1 - \frac{1}{n\alpha \log \omega_2} + \omega_2 i$, auf der Kurve des Satzes \Go{\Here-th-t-188}{188} (\Go{\Here-fig-7}{Figur 7}) über $\Theta + vi$, $\Theta - vi$ nach $1 - \frac{1}{n\alpha \log(-\omega_1)} + \omega_1 i$, geradlinig nach $2 + \omega_1 i$. Dann ist das Gesamtintegral $= 2\pi i x$, da $x$ das Residuum des Integranden im Pole $s = 1$ ist.

Nun lasse ich unabhängig $\omega_1$ nach $-\infty$, $\omega_2$ nach $\infty$ rücken. Die Integrale über die Horizontalstücke streben gegen $0$, da --- aus Symmetriegründen brauche ich nur vom oberen zu reden --- die Weglänge $< 2$ und der Integrand nach \FR{0-180}{(180)} absolut genommen
\[< \frac{x^2}{\omega_2^2} k \log^3(\omega_2)\]
ist. Also ergibt sich
\[2\pi i (P(x) - x) = \int \frac{x^s}{s^2} K(s) ds,\]
erstreckt von unten nach oben über die ganze Kurve des Satzes \Go{\Here-th-t-188}{188}.
\Figs{\Fig{9}{Ein geschlossener Weg aus einer senkrechten Strecke rechts, zwei waagerechten Strecken oben und unten und links der Kurve der Figur 7 mit zwei gekrümmten Stücken und einem geraden senkrechten Stück in der Mitte; ohne Buchstaben und Zahlen.}}

Es kommt also nur darauf an, dies Integral bei wachsendem $x$ als $O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right)$ zu erweisen. Aus Symmetriegründen und, weil für den geraden Teil der festen Länge $2v$ offenbar sogar
\[\int \frac{x^s}{s^2} K(s) ds = O(x^{\Theta})\]
ist, genügt es also,
\FA{0-181}\[\int\limits_{v}^{\infty} \left| \frac{x^s}{s^2} K(s) \right| \left| \frac{d\left(1 - \frac{1}{n\alpha \log t} + ti\right)}{dt} \right| dt = O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right) \tag{181}\]
zu beweisen. Der Integrand ist hier nach \FR{0-180}{(180)}
\[< \frac{x^{1 - \frac{1}{n\alpha \log t}}}{t^2} k \log^3 t \left| \frac{1}{n\alpha t \log^2 t} + i \right| < \lambda_{28} x \cdot x^{-\frac{1}{n\alpha \log t}} \frac{\log^3 t}{t^2},\]
und es ergibt sich, wenn $x$ so groß ist, daß $e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}} > v$ ist,
\[\int\limits_{v}^{\infty} x^{-\frac{1}{n\alpha \log t}} \frac{\log^3 t}{t^2} dt = \int\limits_{v}^{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}} + \int\limits_{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}}^{\infty}\]
\Pg{109}
\[\begin{aligned}{}&< x^{-\frac{1}{n\alpha \log\left(e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}\right)}} \int\limits_{v}^{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}} \frac{\log^3 t}{t^2} dt + \int\limits_{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}}^{\infty} \frac{\log^3 t}{t^2} dt \\ &< e^{-\frac{\log x}{n\alpha \frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}} \int\limits_{v}^{\infty} \frac{\log^3 t}{t^2} dt + \left\{ \frac{c_3 \log^3 t + c_2 \log^2 t + c_1 \log t + c_0}{t} \right\}_{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}}^{\infty} \\ &= O\left(e^{-\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}\right) + O\left(e^{-\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}} \log^{\frac{3}{2}} x\right) = O\left(e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right), \end{aligned}\]
also \FR{0-181}{(181)}.

\AtKey{\Here-th-t-190}\textbf{Satz 190:}
\[\vartheta(x) = \sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} = x + O\left(x e^{-\frac{\alpha_{25}}{\sqrt{n}} \sqrt{\log x}}\right).\]

\textbf{Beweis:} Es werde für $x > 1$ zur Abkürzung $e^{-\frac{\alpha_{24}}{2\sqrt{n}} \sqrt{\log x}} = \delta$ gesetzt. Nach Satz \Go{\Here-th-t-189}{189} ist, $x + \delta x$ für $x$ geschrieben, bei wachsendem $x$
\FA{0-182}\[\begin{aligned} P(x + \delta x) &= \sum\limits_{N\mathfrak{p} \leq x + \delta x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}} = x + \delta x + O\left((x + \delta x) e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log(x + \delta x)}}\right) \\ &= x + \delta x + O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right) = x + \delta x + O(\delta^2 x). \end{aligned} \tag{182}\]

Die Teilsumme
\[\sum\limits_{x < N\mathfrak{p} \leq x + \delta x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}}\]
hat nur $O(\delta x)$ Glieder, da jede Zahl höchstens $n$ mal als $N\mathfrak{p}$ darstellbar ist; jedes dieser Glieder ist
\[\leq \log(x + \delta x) \log \frac{x + \delta x}{x} = \log(1 + \delta) \log(x + \delta x) < \delta \log(2x) = O(\delta \log x);\]
es ist also
\[\sum\limits_{x < N\mathfrak{p} \leq x + \delta x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}} = O(\delta^2 x \log x),\]
also durch Subtraktion von \FR{0-182}{(182)}
\[\sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}} = x + \delta x + O(\delta^2 x \log x).\]

\Pg{110}Hiervon werde $P(x)$ nach der Formel des Satzes \Go{\Here-th-t-189}{189} subtrahiert:
\[\begin{aligned} \log(1+\delta)\vartheta(x) &= \sum\limits_{N\mathfrak{p}\leq x}\log N\mathfrak{p}\,\log\frac{x+\delta x}{x} \\ &= x+\delta x+O(\delta^2 x\log x)-x-O(\delta^2 x)=\delta x+O(\delta^2 x\log x), \\ \vartheta(x) &= \frac{\delta}{\log(1+\delta)}x+O\left(\frac{\delta^2}{\log(1+\delta)}x\log x\right)=\frac{\delta}{\log(1+\delta)}x+O(\delta x\log x). \end{aligned}\]
Wegen
\[\frac{\delta}{\log(1+\delta)}=1+O(\delta)\]
(bei wachsendem $x$) ist also
\[\begin{aligned} \vartheta(x) &= x+O(\delta x)+O(\delta x\log x)=x+O(\delta x\log x) \\ &= x+O\left(xe^{-\frac{\alpha_{24}}{2\sqrt{n}}\sqrt{\log x}}\log x\right)=x+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right). \end{aligned}\]

\AtKey{\Here-th-t-191}\textbf{Satz 191:} \emph{Für die Anzahl $\pi(x)$ der Primideale mit Norm $\leq x$ gilt}
\[\pi(x)=\sum\limits_{N\mathfrak{p}\leq x}1=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right).\]

\textbf{Beweis:} Wird
\[\vartheta(x)-x=\eta(x)\]
gesetzt, wo also nach Satz \Go{\Here-th-t-190}{190}
\[\eta(x)=O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right)\]
ist, so ergibt sich für $x>2$
\[\pi(x)=\sum\limits_{m=2}^{[x]}\frac{\vartheta(m)-\vartheta(m-1)}{\log m}=\sum\limits_{m=2}^{[x]}\frac{1}{\log m}+\sum\limits_{m=2}^{[x]}\frac{\eta(m)-\eta(m-1)}{\log m}.\]

Hierin ist, weil $\frac{1}{\log u}$ monoton abnimmt,
\[\sum\limits_{m=2}^{[x]}\frac{1}{\log m}=\int\limits_2^{[x]}\frac{du}{\log u}+O(1)=\int\limits_2^x\frac{du}{\log u}+O(1)\]
und andererseits
\[\begin{aligned}{}&\sum\limits_{m=2}^{[x]}\frac{\eta(m)-\eta(m-1)}{\log m}=\sum\limits_{m=2}^{[x]}\eta(m)\left(\frac{1}{\log m}-\frac{1}{\log(m+1)}\right)-\frac{\eta(1)}{\log 2}+\frac{\eta([x])}{\log([x]+1)} \\ &=O\sum\limits_{m=2}^{[x]}me^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log m}}\frac{\log\left(1+\frac{1}{m}\right)}{\log m\log(m+1)}+O(1)+O\left([x]e^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log[x]}}\right) \end{aligned}\]
\Pg{111}
\[\begin{aligned}{}&=O\sum\limits_{m=2}^{[x]}e^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log m}}+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right) \\ &=O\sum\limits_{m=2}^{\left[xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right]}1+O\sum\limits_{m=\left[xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right]+1}^{[x]}e^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right)}}+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right) \\ &=O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right)+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}}\right)=O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right), \end{aligned}\]
wegen
\[\begin{aligned} \sqrt{\log x-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}} &= \sqrt{\log x}\sqrt{1-\frac{\alpha_{25}}{\sqrt{n}}\frac{1}{\sqrt{\log x}}} \\ &= \sqrt{\log x}\left(1+O\left(\frac{1}{\sqrt{\log x}}\right)\right)=\sqrt{\log x}+O(1). \end{aligned}\]

Damit ist Satz \Go{\Here-th-t-191}{191} bewiesen.

\AtKey{\Here-th-t-192}\textbf{Satz 192:}
\[\pi(x)=\frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right),\]
\emph{also a fortiori}
\FA{0-183}\[\frac{\pi(x)}{\frac{x}{\log x}}\rightarrow 1. \tag{183}\]

\textbf{Beweis:} Erstens ist
\[xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}=O\left(\frac{x}{\log^2 x}\right),\]
zweitens
\[\begin{aligned} \int\limits_2^x\frac{du}{\log u} &= \left\{\frac{u}{\log u}+\int\frac{du}{\log^2 u}\right\}_2^x=\frac{x}{\log x}-\frac{2}{\log 2}+\int\limits_2^x\frac{du}{\log^2 u} \\ &= \frac{x}{\log x}+O(1)+O\int\limits_2^{\sqrt{x}}\frac{du}{\log^2 2}+O\int\limits_{\sqrt{x}}^x\frac{du}{\log^2(\sqrt{x})} \\ &= \frac{x}{\log x}+O(1)+O(\sqrt{x})+O\left(\frac{x}{\log^2 x}\right)=\frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right), \end{aligned}\]
so daß aus Satz \Go{\Here-th-t-191}{191} die Behauptung folgt.

\AtKey{\Here-th-t-193}\textbf{Satz 193:} \emph{Für zwei beliebige algebraische Körper gibt es asymptotisch gleich viele Primideale, indem für die zugehörigen Funktionen $\pi_1(x)$ und $\pi_2(x)$}
\[\frac{\pi_1(x)}{\pi_2(x)}\rightarrow 1\]
\emph{ist.}

\Pg{112}\textbf{Beweis:} Nach \FR{0-183}{(183)} ist
\[\frac{\pi_1(x)}{\frac{x}{\log x}}\rightarrow 1,\quad \frac{\pi_2(x)}{\frac{x}{\log x}}\rightarrow 1.\]

\KOpening{C4}{2}{Viertes Kapitel.}{Verallgemeinerung der Riemann- von Mangoldtschen \Example{39}Primzahlformel.}{Viertes Kapitel. Verallgemeinerung der Riemann- von Mangoldtschen Primzahlformel}

\setcounter{footnote}{0}\PaperStart{22}{§ 21. Weitere Hilfssätze über die Zetafunktion}
\SecTitle{§~21.}{Weitere Hilfssätze über die Zetafunktion.}

\AtKey{\Here-th-t-194}\textbf{Satz 194:} \emph{Es gibt eine nur vom Körper abhängige Konstante $\mu_1$, so daß sowohl für $\sigma\leq -1$, $|t|\geq 1$, als auch für $t\gtreqless 0$, $\sigma=-q$, wo $q=\frac{3}{2},\frac{5}{2},\frac{7}{2},\cdots$ ad inf. ist,}
\[\left|\frac{\zeta'}{\zeta}(s)\right|<\mu_1\log|s|\]
\emph{ist.}
\Figs{\Fig{10}{Zwei schraffierte, nach links offene Gebiete links von der Geraden $\sigma=-1$, das obere über $t=1$, das untere unter $t=-1$; dazwischen vier senkrechte Strecken, von denen drei mit $\sigma=\frac{-7}{2}$, $\sigma=\frac{-5}{2}$, $\sigma=\frac{-3}{2}$ bezeichnet sind und die am weitesten links stehende keine Bezeichnung hat; gestrichelt die waagerechte Gerade $t=0$ und die senkrechte Gerade $\sigma=0$.}}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-156}{156} ist, wenn $s$ durch $1-s$ ersetzt wird,
\[\begin{aligned}{}&\zeta(s)=\zeta(1-s)\left(\frac{2}{(2\pi)^{1-s}}\right)^n|\Delta|^{\frac{1}{2}-s} \\ &\times\left(\sin\frac{\pi s}{2}\right)^{r_1+r_2}\left(\cos\frac{\pi s}{2}\right)^{r_2}(\Gamma(1-s))^n, \end{aligned}\]
\FA{0-184}\[\left\{\begin{aligned}{}&\frac{\zeta'}{\zeta}(s)=-\frac{\zeta'}{\zeta}(1-s)+n\log 2\pi-\log|\Delta| \\ &+(r_1+r_2)\frac{\pi}{2}\operatorname{ctg}\frac{\pi s}{2}-r_2\frac{\pi}{2}\operatorname{tg}\frac{\pi s}{2}-n\frac{\Gamma'}{\Gamma}(1-s). \end{aligned}\right. \tag{184}\]
Im Gebiet der Voraussetzung ist wegen $\mathfrak{R}(1-s)=1-\sigma\geq 2$ nach Satz \Go{\Here-th-t-165}{165}
\[\left|\frac{\Gamma'}{\Gamma}(1-s)\right|<c_1\log|1-s|\leq c_1\log(1+|s|)<c_2\log|s|,\]
da ja $|s|\geq\sqrt{2}$ ist. Ferner ist dort wegen $\mathfrak{R}(1-s)\geq 2$
\[\left|-\frac{\zeta'}{\zeta}(1-s)+n\log 2\pi-\log|\Delta|\right|<\mu_2<\mu_3\log|s|,\]
wo $\mu_2,\cdots$ vom Körper abhängen.

$\operatorname{ctg}\frac{\pi s}{2}$ und $\operatorname{tg}\frac{\pi s}{2}$ sind im Gebiet beschränkt; denn 1. für $t\geq 1$ ist \Pg{113}
\FA{0-185}\[\begin{aligned} \left|\operatorname{ctg}\frac{\pi s}{2}\right|=\left|i\,\frac{e^{\pi si}+1}{e^{\pi si}-1}\right|=\left|\frac{e^{\pi i(\sigma+ti)}+1}{e^{\pi i(\sigma+ti)}-1}\right| &\leq\frac{e^{-\pi t}+1}{1-e^{-\pi t}}=\frac{e^{\pi t}+1}{e^{\pi t}-1} \\ &\leq\frac{e^{\pi}+1}{e^{\pi}-1}; \end{aligned} \tag{185}\]
für $t\leq -1$ gilt \FR{0-185}{(185)} also auch, und infolgedessen ist für $|t|\geq 1$
\[\left|\operatorname{tg}\frac{\pi s}{2}\right|=\left|\operatorname{ctg}\frac{\pi(1-s)}{2}\right|\leq\frac{e^{\pi}+1}{e^{\pi}-1};\]
2. auf den Geraden $\sigma=-q$ (die keinen Pol der beiden Funktionen $\operatorname{ctg}\frac{\pi s}{2}$ und $\operatorname{tg}\frac{\pi s}{2}$ enthalten) ist, soweit $-1<t<1$ ist, wegen der Periodizität von $\left|\operatorname{ctg}\frac{\pi s}{2}\right|$ und $\left|\operatorname{tg}\frac{\pi s}{2}\right|$ der Wert gleichmäßig beschränkt.

Aus \FR{0-184}{(184)} folgt also die Behauptung.

\AtKey{\Here-th-t-195}\textbf{Satz 195:} \emph{Es sei $T>0$, $y>0$. Dann ist}
\[\begin{gathered} \left.\begin{array}{r} \left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s}\,ds-2\pi i\right| \\ \left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s}\,ds\right| \end{array}\right\}\leq\frac{2}{T}\,\frac{y^2}{|\log y|}\left\{\begin{array}{l} \text{\emph{für }}y>1, \\ \text{\emph{für }}0<y<1, \end{array}\right. \\ \lim\limits_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s}\,ds=\pi i\qquad\text{\emph{für }}y=1. \end{gathered}\]

\textbf{Beweis:} Vgl. S. 342--346 meines \emph{Handbuchs}.

\AtKey{\Here-th-t-196}\textbf{Satz 196:} \emph{Es sei}
\[G(k)=\sum\limits_{N\mathfrak{p}^m=k}\log N\mathfrak{p},\]
\emph{so daß für $\sigma>1$}
\[-\frac{\zeta'}{\zeta}(s)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}=\sum\limits_{k=1}^{\infty}\frac{G(k)}{k^s}\]
\emph{ist, und es werde}
\[\Psi(x)=\left\{\begin{array}{ll} \sum\limits_{k<x}G(k) & \text{\emph{für nicht ganze }}x>0, \\ \sum\limits_{k<x}G(k)+\frac{1}{2}\,G(x) & \text{\emph{für ganze }}x>0 \end{array}\right.\]
\Pg{114}\emph{gesetzt, anders ausgedrückt:}
\[\Psi(x) = \left\{\begin{array}{ll} \sum\limits_{N\mathfrak{p}^m < x} \log N\mathfrak{p} & \text{\emph{für nicht ganze }} x > 0, \\ \lim\limits_{\delta = 0} \frac{\Psi(x - \delta) + \Psi(x + \delta)}{2} & \text{\emph{für ganze }} x > 0. \end{array}\right.\]
\emph{Dann ist für $x > 0$}
\[\lim\limits_{T = \infty} \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds = - 2\pi i \Psi(x).\]

\textbf{Beweis:} Es sei $T > 0$, $x > 0$. Wegen der gleichmäßigen Konvergenz unterwegs ist
\[- \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds = \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \sum\limits_{k = 1}^{\infty} \frac{G(k)}{k^s} ds = \sum\limits_{k = 1}^{\infty} G(k) \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{k}\right)^s}{s} ds,\]
also, wenn $\varepsilon(y) = 2, 1, 0$ für $y > 1$, $y = 1$, $0 < y < 1$ ist,
\FA{0-186}\[- \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds - 2\pi i \Psi(x) = \sum\limits_{k = 1}^{\infty} G(k) \left( \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{k}\right)^s}{s} ds - \pi i \varepsilon\left(\frac{x}{k}\right) \right). \tag{186}\]

Nun ist nach Satz \Go{\Here-th-t-195}{195}
\FA{0-187}\[\begin{aligned} \left| \sum\limits_{k \gtrless x} G(k) \left( \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{k}\right)^s}{s} ds - \pi i \varepsilon\left(\frac{x}{k}\right) \right) \right| &\leq \sum\limits_{k \gtrless x} G(k) \frac{2}{T} \frac{\left(\frac{x}{k}\right)^2}{\left| \log \frac{x}{k} \right|} \\ &= \frac{2x^2}{T} \sum\limits_{k \gtrless x} \frac{G(k)}{k^2 \left| \log \frac{x}{k} \right|}, \end{aligned} \tag{187}\]
was für $T \to \infty$ gegen $0$ strebt. Im Falle eines ganzen $x$ strebt das Glied $G(x) \left( \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{x}\right)^s}{s} ds - \pi i \right)$ nach Satz \Go{\Here-th-t-195}{195} auch gegen $0$. Die rechte Seite von \FR{0-186}{(186)} strebt also für $T \to \infty$ gegen $0$, womit der Satz bewiesen ist.

\setcounter{footnote}{0}\PaperStart{23}{§ 22. Die Primidealformel}
\SecTitle{§~22.}{Die \Example{37}Primidealformel.}

\AtKey{\Here-th-t-197}\textbf{Satz 197:} \emph{Für $x > 1$ ist}
\FA{0-188}\[\Psi(x) = x - (r \log x + a_0) - \frac{r_1}{2} \log\left(1 - \frac{1}{x^2}\right) - r_2 \log\left(1 - \frac{1}{x}\right) - \sum\limits_{\varrho} \frac{x^{\varrho}}{\varrho}, \tag{188}\]
\Pg{115}\emph{wo die $\varrho$ nach absolut wachsenden Ordinaten (sonst beliebig) geordnet sind; $a_0$ ist eine vom Körper abhängige Konstante.}

\textbf{Beweis:} $T > 0$ sei „wurzelfrei“. Ich wende den Cauchyschen Satz auf das Integral
\[\int \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \qquad (x > 1)\]
und das im positiven Sinne zu durchlaufende Rechteck mit den Ecken $2 \pm Ti$, $- q \pm Ti$ an, wo $q$ eine der Zahlen $\frac{3}{2}, \frac{5}{2}, \frac{7}{2}, \cdots$ ist. Der Rand des Rechtecks enthält keine singuläre Stelle des Integranden. Im Innern des Rechtecks liegen nach Satz \Go{\Here-th-t-155}{155}, 1., 3., 4. folgende Pole:
\Figs{\Fig{11}{Ein Rechteck, dessen rechte Seite mit I, obere Seite mit II, linke Seite mit III und untere Seite mit IV bezeichnet ist, mit einer gestrichelten waagerechten Achse durch die Mitte und einer gestrichelten senkrechten Achse nahe der rechten Seite.}}

1. $s = 1$, mit dem Residuum $- x$;

2. $s = 0$; im Falle $r = 0$ mit dem Residuum $\frac{\zeta'}{\zeta}(0)$ (was eventuell $0$ ist, so daß dann $s = 0$ regulär ist), im Falle $r > 0$ wegen
\[\frac{x^s}{s} \frac{\zeta'}{\zeta}(s) = \frac{1}{s} \left(1 + s \log x + \frac{s^2}{2!} \log^2 x + \cdots\right) \left(\frac{r}{s} + a_0 + a_1 s + \cdots\right)\]
mit dem Residuum $r \log x + a_0$;

3. die $\varrho$, für welche $|\mathfrak{I}\varrho| < T$ ist, mit dem Residuum $\frac{x^{\varrho}}{\varrho}$ (wobei über ein mehrfaches $\varrho$ auch hier in der Vielfachheit zu summieren ist);

4. die geraden negativen $m > - q$ mit dem Residuum $(r + 1) \frac{x^m}{m} = (r_1 + r_2) \frac{x^m}{m}$;

5. im Falle $r_2 > 0$ noch die ungeraden negativen $m > - q$ mit dem Residuum $r_2 \frac{x^m}{m}$.

Der Cauchysche Satz ergibt demnach jedenfalls
\FA{0-189}\[\left\{\begin{aligned} \int\limits_{\mathrm{I}} = 2\pi i \Bigg( &- x + r \log x + a_0 + \sum\limits_{|\mathfrak{I}\varrho| < T} \frac{x^{\varrho}}{\varrho} + r_2 \sum\limits_{l = 1}^{[q]} \frac{x^{-l}}{-l} \\ &+ r_1 \sum\limits_{l = 1}^{\left[\frac{q}{2}\right]} \frac{x^{-2l}}{-2l} \Bigg) - \int\limits_{\mathrm{II}} - \int\limits_{\mathrm{III}} - \int\limits_{\mathrm{IV}}, \end{aligned}\right. \tag{189}\]
wobei $\sum\limits_{l = 1}^{\left[\frac{q}{2}\right]}$ für $q = \frac{3}{2}$ Null bedeuten soll.

\Pg{116}Bei festem „wurzelfreien“ $T > 1$ lasse ich jetzt $q$ sprungweise ins Unendliche rücken. Nach Satz \Go{\Here-th-t-194}{194} ist
\[\left| \int\limits_{\mathrm{III}} \right| < 2T \frac{x^{-q}}{q} \mu_1 \log(q + T) \to 0.\]
$\int\limits_{\mathrm{II}}$ und $\int\limits_{\mathrm{IV}}$ haben einen Limes, indem sogar
\[\int\limits_{-\infty + Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds, \quad \int\limits_{-\infty - Ti}^{2 - Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds\]
konvergieren, weil nach Satz \Go{\Here-th-t-194}{194} unterwegs für $\sigma \leq - 1$
\FA{0-190}\[\left| \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) \right| < \frac{x^{\sigma}}{|s|} \mu_1 \log |s| \tag{190}\]
ist, $\frac{\log |s|}{|s|}$ für $|s| \geq \sqrt{2}$ beschränkt ist und $\int\limits_{-\infty}^{-1} x^{\sigma} d\sigma$ wegen $x > 1$ konvergiert.

\FR{0-189}{(189)} ergibt also, da
\[\begin{gathered} \sum\limits_{l = 1}^{\infty} \frac{x^{-l}}{-l} = \log\left(1 - \frac{1}{x}\right), \\ \sum\limits_{l = 1}^{\infty} \frac{x^{-2l}}{-2l} = \frac{1}{2} \log\left(1 - \frac{1}{x^2}\right) \end{gathered}\]
ist,
\FA{0-191}\[\left\{\begin{gathered} \int\limits_{\mathrm{I}} = 2\pi i \left( - x + r \log x + a_0 + \sum\limits_{|\mathfrak{I}\varrho| < T} \frac{x^{\varrho}}{\varrho} + r_2 \log\left(1 - \frac{1}{x}\right) + \frac{r_1}{2} \log\left(1 - \frac{1}{x^2}\right) \right) \\ - \int\limits_{2 + Ti}^{-\infty + Ti} - \int\limits_{-\infty - Ti}^{2 - Ti}. \end{gathered}\right. \tag{191}\]

Nun lasse ich $T$, „wurzelfrei“ wachsend, ins Unendliche rücken. Nach Satz \Go{\Here-th-t-196}{196} strebt $\int\limits_{\mathrm{I}}$ gegen $- 2\pi i \Psi(x)$. Der Satz \Go{\Here-th-t-197}{197} wird also bewiesen sein, wenn ich erstens für stetig wachsendes $T_0$
\FA{0-192}\[\sum\limits_{\mathfrak{I}\varrho = \pm T_0} \left| \frac{x^{\varrho}}{\varrho} \right| \to 0, \tag{192}\]
zweitens für „wurzelfrei“ wachsendes $T$
\FA{0-193}\[\int\limits_{-\infty + Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \to 0 \tag{193}\]
zeigen kann.

\Pg{117}\FR{0-192}{(192)} folgt daraus, daß die Anzahl der $\varrho$ mit der Ordinate $T_0 \geq 2$ nach Satz \Go{\Here-th-t-180}{180} kleiner als $\mu_4 \log T_0$ ist, also
\FA{0-194}\[\sum\limits_{\mathfrak{I}\varrho = \pm T_0} \left| \frac{x^{\varrho}}{\varrho} \right| < 2\mu_4 x \frac{\log T_0}{T_0} \tag{194}\]
ist, was für $T_0 \to \infty$ gegen $0$ strebt.

\FR{0-193}{(193)} wird so bewiesen. Nach \FR{0-190}{(190)} ist zunächst, da $\frac{\log y}{y}$ für $y \geq e$ abnimmt, für $T \geq e$
\FA{0-195}\[\left| \int\limits_{-\infty + Ti}^{-1 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \right| < \frac{\mu_1 \log T}{T} \int\limits_{-\infty}^{-1} x^{\sigma} d\sigma \to 0. \tag{195}\]
Es verbleibt für „wurzelfrei“ wachsendes $T$
\[\int\limits_{-1 + Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \to 0\]
zu zeigen; das ist die Hauptschwierigkeit.

Ich knüpfe wieder an \FR{0-165}{(165)} an:
\[\begin{gathered} \frac{\zeta'}{\zeta}(s) = b - \frac{1}{s - 1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \\ + \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right). \end{gathered}\]
Nach Satz \Go{\Here-th-t-164}{164} und Satz \Go{\Here-th-t-181}{181} ist unterwegs gleichmäßig für $T \geq 2$
\[\left| b - \frac{1}{s - 1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right| < \mu_5 \log T,\]
also
\FA{0-196}\[\begin{gathered} \left| \int\limits_{-1 + Ti}^{2 + Ti} \frac{x^s}{s} \left( b - \frac{1}{s - 1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right) ds \right| \\ < 3\mu_5 x^2 \frac{\log T}{T} \to 0. \end{gathered} \tag{196}\]

$\sideset{}{''}\sum\limits_{\varrho}$ hat nach Satz \Go{\Here-th-t-180}{180} höchstens $\mu_6 \log T$ Glieder; also ist
\FA{0-197}\[\left| \int\limits_{-1 + Ti}^{2 + Ti} \frac{x^s}{s} \sideset{}{''}\sum\limits_{\varrho} \frac{1}{\varrho} ds \right| < 3\mu_6 \log T \frac{x^2}{T} \frac{1}{T - 1} \to 0. \tag{197}\]
\Pg{118}Bei jedem der höchstens $\mu_6 \log T$ Integrale
\[\int\limits_{-1+Ti}^{2+Ti} \frac{x^s}{s}\, \frac{ds}{s-\varrho}, \quad |T-\mathfrak{I}\varrho|<1,\]
ersetze ich den Integrationsweg im Falle $\mathfrak{I}\varrho<T$ durch den Halbkreis nach oben, im Falle $\mathfrak{I}\varrho>T$ durch den Halbkreis nach unten; in jedem Falle ergibt sich, da unterwegs $|s-\varrho|>1$ ist,
\[\left|\int\limits_{-1+Ti}^{2+Ti} \frac{x^s}{s}\, \frac{ds}{s-\varrho}\right|<\frac{3}{2}\pi\frac{x^2}{T-\frac{3}{2}},\]
\FA{0-198}\[\left|\sideset{}{''}\sum\limits_{\varrho}\ \int\limits_{-1+Ti}^{2+Ti} \frac{x^s}{s}\, \frac{ds}{s-\varrho}\right|<\mu_6 \log T\,\frac{3}{2}\pi\frac{x^2}{T-\frac{3}{2}}\rightarrow 0, \tag{198}\]
womit alles bewiesen ist.

\setcounter{footnote}{0}\PaperStart{24}{§ 23. Von der Reihe Σ xϱ/ϱ}
\SecTitle{§~23.}{Von der Reihe $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$.}

\AtKey{\Here-th-t-198}\textbf{Satz 198:} \emph{Die Reihe}
\FA{0-199}\[R(x)=\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho} \tag{199}\]
\emph{(in der Anordnung des Satzes \Go{\Here-th-t-197}{197}) konvergiert für alle $x>0$.}

\textbf{Beweis:} 1. Für $x>1$ war es in \Go{\Here-23}{§ 22} bewiesen.

2. Für $x=1$ folgt es aus $\frac{1}{\varrho}+\frac{1}{1-\varrho}=\frac{1}{\varrho(1-\varrho)}$, da
\FA{0-200}\[\sum\limits_{\varrho}\frac{1}{|\varrho(1-\varrho)|} \tag{200}\]
konvergiert und nach Satz \Go{\Here-th-t-180}{180}
\[\lim_{T_0=\infty}\ \sum\limits_{\mathfrak{I}\varrho=\pm T_0}\left|\frac{1}{\varrho}\right|=0\]
ist.

3. Für $0<x<1$ folgt es aus
\FA{0-201}\[\frac{x^{\varrho}}{\varrho}=-\frac{x^{\varrho}}{1-\varrho}+\frac{x^{\varrho}}{\varrho(1-\varrho)}=-x\,\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{1-\varrho}+\frac{x^{\varrho}}{\varrho(1-\varrho)}; \tag{201}\]
denn nach 1. konvergiert
\FA{0-202}\[\sum\limits_{\varrho}\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{1-\varrho}, \tag{202}\]
\Pg{119}da $1-\varrho$ mit $\varrho$ alle Wurzeln des Streifens $0<\sigma<1$ durchläuft, gleichfalls nach absolut steigender Ordinate geordnet, und
\FA{0-203}\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho(1-\varrho)} \tag{203}\]
wegen der Konvergenz von \FR{0-200}{(200)} sogar absolut konvergiert.

\AtKey{\Here-th-t-199}\textbf{Satz 199:} \emph{Es sei $0<x_0<x_1$. 1. Wenn das Intervall $x_0\leq x\leq x_1$ mindestens ein $\xi=N\mathfrak{p}^m$, $\mathfrak{p}$ Primideal, $m\gtreqless 0$ ganz rational, enthält, ist die Reihe $R(x)$ für $x_0\leq x\leq x_1$ ungleichmäßig konvergent. 2. Anderenfalls ist sie dort gleichmäßig konvergent.}

\textbf{Beweis:} 1. Da die Glieder von $R(x)$ für $x>0$ stetig sind, so genügt es zum Nachweis der ersten Behauptung zu zeigen, daß der Summenwert in jedem Punkte $\xi=N\mathfrak{p}^m$ sowohl nach links als auch nach rechts unstetig ist.

a) Für $\xi>1$ folgt dies aus \FR{0-188}{(188)}, wo rechts alle Glieder außer $R(x)$ stetig sind, links $\Psi(x)$ sowohl nach links als auch nach rechts unstetig ist.

b) Für $\xi=1$ nach rechts folgt es daraus, daß in \FR{0-188}{(188)} für zu 1 abnehmendes $x$ der Bestandteil $-\frac{r_1}{2}\log\left(1-\frac{1}{x^2}\right)-r_2\log\left(1-\frac{1}{x}\right)$ über alle Grenzen wächst, während $\Psi(x)$ und $x-(r\log x+a_0)$ dort einem endlichen Limes zustreben.

c) Für $\xi<1$ und für $\xi=1$ nach links folgt es daraus, daß nach \FR{0-201}{(201)}
\[R(x)+xR\left(\frac{1}{x}\right)\]
im Punkte $\xi<1$ stetig, bzw. im Punkte $\xi=1$ nach links stetig ist (weil \FR{0-203}{(203)} für $0<x\leq 1$ wegen $|x^{\varrho}|\leq 1$ gleichmäßig konvergiert), und $R\left(\frac{1}{x}\right)$ im Punkte $\xi<1$ beiderseitig unstetig, im Punkte $\xi=1$ nach links unstetig ist.

2. Das Intervall $x_0\leq x\leq x_1$ sei jetzt frei von den $\xi$.

a) Wenn $1<x_0<x_1$ ist, so lehrt ein Blick auf die Formeln \FR{0-194}{(194)}, \FR{0-195}{(195)}, \FR{0-196}{(196)}, \FR{0-197}{(197)}, \FR{0-198}{(198)} des Beweises von Satz \Go{\Here-th-t-197}{197}, daß für $T_0\rightarrow\infty$
\[\sum\limits_{\mathfrak{I}\varrho=\pm T_0}\left|\frac{x^{\varrho}}{\varrho}\right|\]
gleichmäßig gegen 0 strebt, und daß die beiden rechts in \FR{0-191}{(191)} auftretenden Integrale bei „wurzelfrei“ ins Unendliche wachsendem $T$ gleichmäßig gegen 0 streben. (Dies beides würde auch im Falle 1. noch gelten.) Die gleichmäßige Konvergenz von \FR{0-199}{(199)} wird also bewiesen sein, wenn gezeigt wird, daß gleichmäßig
\[\lim_{T=\infty}\ \int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\,\frac{\zeta'}{\zeta}(s)\,ds=-2\pi i\,\Psi(x)\]
ist.

\Pg{120}Ich wähle $\delta>0$ so, daß auch das größere Intervall $x_0-\delta\leq x\leq x_1+\delta$ von den Punkten $\xi=N\mathfrak{p}^m$ frei ist. Nach \FR{0-186}{(186)} und \FR{0-187}{(187)} ist für $x_0\leq x\leq x_1$
\[\begin{aligned}{}&\left|-\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\,\frac{\zeta'}{\zeta}(s)\,ds-2\pi i\,\Psi(x)\right|\leq\frac{2x^2}{T}\sum\limits_{k\gtrless x}\frac{G(k)}{k^2\left|\log\frac{x}{k}\right|}\\&\leq\frac{2x_1^2}{T}\sum\limits_{k\leq x_0-\delta}\frac{G(k)}{k^2\log\frac{x_0}{x_0-\delta}}+\frac{2x_1^2}{T}\sum\limits_{k\geq x_1+\delta}\frac{G(k)}{k^2\log\frac{x_1+\delta}{x_1}},\end{aligned}\]
was von $x$ frei ist und für $T\rightarrow\infty$ gegen 0 strebt.

b) Wenn $0<x_0<x_1<1$ ist, folgt (weil die Strecke $\frac{1}{x_1}\leq x\leq\frac{1}{x_0}$ von den $\xi$ frei ist) die gleichmäßige Konvergenz aus \FR{0-201}{(201)}, da \FR{0-202}{(202)} nach a) und \FR{0-203}{(203)} wegen $|x^{\varrho}|\leq 1$ gleichmäßig konvergieren.

Satz \Go{\Here-th-t-199}{199} ist damit bewiesen. Diese Tatsache, daß
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
gerade in der Nähe der Primidealpotenznormen und sonst in der Nähe keiner Stelle $>0$ ungleichmäßig konvergiert, deutet auf einen arithmetischen Zusammenhang zwischen den komplexen Wurzeln der Zetafunktion und den Primidealen hin. Ich habe keine Ahnung, worin derselbe besteht.

\KOpening{C5}{2}{Fünftes Kapitel.}{Die Anzahl der Ideale mit Norm $\leq x$.}{Fünftes Kapitel. Die Anzahl der Ideale mit Norm ≤x}

\setcounter{footnote}{0}\PaperStart{25}{§ 24. Elementare Abschätzungen}
\SecTitle{§~24.}{Elementare Abschätzungen.}

\AtKey{\Here-th-t-200}\textbf{Satz 200:} \emph{Es sei $\mathfrak{a}$ ein Ideal, $x>0$, $G(x;\mathfrak{a})$ die Anzahl der durch $\mathfrak{a}$ teilbaren Hauptideale $\mathfrak{h}$ mit Norm $\leq x$, d. h. die Anzahl der Elemente eines vollständigen Systems von 0 verschiedener, nicht assoziierter Zahlen des Ideals $\mathfrak{a}$ mit Norm $\leq x$.}

\emph{1. Dann ist, wenn die Anordnung der konjugierten $\vartheta_k$ dieselbe ist wie im \Go{\Here-10}{§ 9}, und wenn $w$ und $r$ die dort angegebene Bedeutung haben, $w\,G(x;\mathfrak{a})$ identisch mit der Anzahl der Gitterpunkte des folgendermaßen begrenzten Bereiches $V(x)$.}

\emph{Es sei $\alpha_1,\cdots,\alpha_n$ eine Basis von $\mathfrak{a}$; $\xi^{(k)}$ bedeute (für beliebige reelle $x$) die Linearform}
\[\xi^{(k)}=\alpha_1^{(k)}x_1+\cdots+\alpha_n^{(k)}x_n,\]
\emph{wo $\alpha_l^{(k)}$ die $\alpha_l$ in $P(\vartheta_k)$ entsprechende Zahl ist.}

\Pg{121}\emph{Es sei $\varepsilon_1,\cdots,\varepsilon_r$ im Falle $r>0$ ein System von Grundeinheiten; für reelle $x_1,\cdots,x_n$, bei denen alle $\xi^{(k)}\neq 0$ sind, bezeichne $e_1,\cdots,e_r$ die wegen}\footnote{Die linke Seite von \FR{0-204}{(204)} bedeutet eine Determinante.}
\FA{0-204}\[\left|\log|\varepsilon_l^{(k)}|\right|\neq 0 \qquad (k=1,\cdots,r;\ l=1,\cdots,r) \tag{204}\]
\emph{eindeutig vorhandene Lösung der Gleichungen}
\FA{0-205}\[e_1\log|\varepsilon_1^{(k)}|+\cdots+e_r\log|\varepsilon_r^{(k)}|=\log|\xi^{(k)}|-\frac{1}{n}\log\prod\limits_{m=1}^{n}|\xi^{(m)}| \qquad (1\leq k\leq r). \tag{205}\]

\emph{Dann bedeutet $V(x)$ im Raume der $x_1,\cdots,x_n$ den Bereich}
\FA{0-206}\FA{0-207}\[\left\{\begin{aligned}{}&0<\prod\limits_{k=1}^{n}|\xi^{(k)}|\leq x,\\&0\leq e_l<1 \qquad (l=1,2,\cdots,r).\end{aligned}\right. \tag{206), (207}\]
\emph{Im Falle $r=0$ fällt \FR{0-207}{(207)} fort, und $V(x)$ bedeutet den Bereich \FR{0-206}{(206)}.}

\emph{2. Dieser Bereich $V(x)$ liegt im Endlichen, und es ist in allen Punkten des Bereiches für $1\leq l\leq n$}
\[|x_l|<cx^{\frac{1}{n}},\]
\emph{wo $c$ von $l$ und $x$ unabhängig ist; also ist, da der Spielraum jeder Koordinate kleiner als $2cx^{\frac{1}{n}}$ ist, bei wachsendem $x$ die Anzahl der Gitterpunkte jenes Bereiches $O(x)$, also}
\[G(x;\mathfrak{a})=O(x).\]

\textbf{Beweis:} 1. $\xi=\alpha_1x_1+\cdots+\alpha_nx_n$ stellt für ganze rationale $x_l$ alle Zahlen des Ideals und jede nur einmal dar. $\xi\neq 0$ nebst $|N\xi|\leq x$ besagt
\FA{0-206b}\[0<\prod\limits_{k=1}^{n}|\xi^{(k)}|\leq x. \tag{206}\]

a) Für $r=0$ ist, da je $w$ Zahlen assoziiert sind, nichts weiter zu beweisen.

b) Für $r>0$ sei
\[\Xi=\alpha_1X_1+\cdots+\alpha_nX_n\]
eine feste Zahl $\neq 0$ des Ideals, also $X_1,\cdots,X_n$ irgend ein von 0 verschiedener Gitterpunkt. Alle zu $\Xi$ assoziierten $\xi$ sind durch
\[\xi=\alpha_1x_1+\cdots+\alpha_nx_n=\Eta\,\Xi\]
gegeben, wo $\Eta$ eine beliebige Einheit ist. Nach Satz \Go{\Here-th-t-137}{137} ist
\[\xi=\varrho\,\varepsilon_1^{a_1}\cdots\varepsilon_r^{a_r}\,\Xi,\]
\Pg{122}wo $\varrho$ eine beliebige der $w$ Einheitswurzeln des Körpers ist, $a_1, \cdots, a_r$ alle ganzen rationalen Zahlen durchlaufen. Die erste Behauptung wird bewiesen sein, wenn ich zeige, daß genau für ein System $a_1, \cdots, a_r$ bei willkürlichem $\varrho$ das $\xi$, d. h. der Gitterpunkt $x_1, \cdots, x_n$ die Bedingungen \FR{0-207}{(207)} erfüllt.

In der Tat sei $E_1, \cdots, E_r$ die Lösung von \FR{0-205}{(205)} für $x_1 = X_1, \cdots, x_n = X_n$; d. h. es sei
\FA{0-208}\[\sum\limits_{l=1}^{r} E_l \log |\varepsilon_l^{(k)}| = \log |\Xi^{(k)}| - \frac{1}{n} \log \prod\limits_{m=1}^{n} |\Xi^{(m)}| \qquad (1 \leq k \leq r). \tag{208}\]
Wegen
\[\xi^{(k)} = \varrho^{(k)} (\varepsilon_1^{(k)})^{a_1} \cdots (\varepsilon_r^{(k)})^{a_r} \Xi^{(k)}\]
ist
\[\log |\xi^{(k)}| = \sum\limits_{l=1}^{r} a_l \log |\varepsilon_l^{(k)}| + \log |\Xi^{(k)}|;\]
ferner ist
\[\prod\limits_{m=1}^{n} |\xi^{(m)}| = |N\xi| = |N\Xi| = \prod\limits_{m=1}^{n} |\Xi^{(m)}|;\]
wird \FR{0-208}{(208)} von \FR{0-205}{(205)} subtrahiert, so entsteht daher
\[\sum\limits_{l=1}^{r} (e_l - E_l) \log |\varepsilon_l^{(k)}| = \sum\limits_{l=1}^{r} a_l \log |\varepsilon_l^{(k)}|,\]
also wegen \FR{0-204}{(204)}
\[e_l = E_l + a_l \qquad (1 \leq l \leq r),\]
so daß genau für ein ganzzahliges System $a_l$ mit willkürlichem $\varrho$ die Relationen \FR{0-207}{(207)} gelten.

2. Es sei zunächst $r > 0$. Für jeden Punkt $x_1, \cdots, x_n$ des Gebietes $V(x)$ ist, wenn zur Abkürzung $\prod\limits_{m=1}^{n} |\xi^{(m)}| = P(x_1, \cdots, x_n)$, kurz $P$ gesetzt wird, nach \FR{0-205}{(205)}, \FR{0-207}{(207)} für $1 \leq k \leq r$
\[\left| \log |\xi^{(k)}| - \frac{1}{n} \log P \right| < \sum\limits_{l=1}^{r} \left| \log |\varepsilon_l^{(k)}| \right| < c_1,\]
wo $c_1 > 0$ ist und von $x$, $x_1, \cdots, x_n$, $k$ unabhängig ist (desgl. $c_2, \cdots, c_7$ nachher). Also ist erstens für $1 \leq k \leq r$
\[\log |\xi^{(k)}| < c_1 + \frac{1}{n} \log P \leq c_1 + \frac{1}{n} \log x,\]
\FA{0-209}\[|\xi^{(k)}| < c_2 x^{\frac{1}{n}}, \tag{209}\]
\Pg{123}zweitens für $1 \leq k \leq r$
\[\log |\xi^{(k)}| > -c_1 + \frac{1}{n} \log P,\]
\FA{0-210}\[|\xi^{(k)}| > c_3 P^{\frac{1}{n}}. \tag{210}\]
Nun ist, wenn $d_1, \cdots, d_{r+1}$ die Bedeutung aus \Go{\Here-10}{§ 9} haben,
\[P = \prod\limits_{k=1}^{r+1} |\xi^{(k)}|^{d_k},\]
also nach \FR{0-210}{(210)}
\[|\xi^{(r+1)}|^{d_{r+1}} = \frac{P}{\prod\limits_{k=1}^{r} |\xi^{(k)}|^{d_k}} < \frac{P}{c_4 \prod\limits_{k=1}^{r} P^{\frac{d_k}{n}}} = c_5 P^{1 - \frac{1}{n} \sum\limits_{k=1}^{r} d_k} = c_5 P^{\frac{d_{r+1}}{n}},\]
\FA{0-211}\[|\xi^{(r+1)}| < c_6 P^{\frac{1}{n}} \leq c_6 x^{\frac{1}{n}}. \tag{211}\]

Für $r = 0$ ist \FR{0-211}{(211)} nach \FR{0-206b}{(206)} sofort klar, da dann $|\xi^{(1)}|^{d_1} \leq x$, $|\xi^{(1)}| \leq x^{\frac{1}{d_1}}$ ist und $d_1 = 1$ für $n = 1$, aber $d_1 = 2$ für $n = 2$, $r = 0$ ist.

Aus \FR{0-209}{(209)} und \FR{0-211}{(211)} (bzw. bei $r = 0$ aus \FR{0-211}{(211)} allein) folgt für $1 \leq k \leq n$
\[|\xi^{(k)}| < c_7 x^{\frac{1}{n}},\]
also, weil wegen
\[\Delta(\alpha_1, \cdots, \alpha_n) = |\alpha_l^{(k)}|^2 \neq 0\]
die $x_l$ $(l = 1, 2, \cdots, n)$ homogene lineare Funktionen der $\xi^{(k)}$ $(1 \leq k \leq n)$ sind, für $1 \leq l \leq n$
\[|x_l| < c x^{\frac{1}{n}}.\]

\AtKey{\Here-th-t-201}\textbf{Satz 201:} \emph{Die Anzahl $H(x; \mathfrak{K})$ der Ideale einer Klasse $\mathfrak{K}$ mit Norm $\leq x$ ist für $x > 0$ gleich $G(x N\mathfrak{a}; \mathfrak{a})$, wo $\mathfrak{a}$ ein beliebiges Ideal der inversen Klasse $\mathfrak{K}^{-1}$ ist; nach Satz \Go{\Here-th-t-200}{200} ist also bei wachsendem $x$}
\[H(x; \mathfrak{K}) = O(x).\]

\textbf{Beweis:} 1. Ist $\mathfrak{b}$ ein Ideal von $\mathfrak{K}$ mit Norm $\leq x$, so ist $\mathfrak{b}\mathfrak{a} = \mathfrak{h}$ ein durch $\mathfrak{a}$ teilbares Hauptideal und $N\mathfrak{h} = N\mathfrak{b}\, N\mathfrak{a} \leq x N\mathfrak{a}$.

2. Ist $\mathfrak{h}$ ein durch $\mathfrak{a}$ teilbares Hauptideal und $N\mathfrak{h} \leq x N\mathfrak{a}$, so ist in $\mathfrak{h} = \mathfrak{b}\mathfrak{a}$ das Ideal $\mathfrak{b}$ zur Klasse $\mathfrak{K}$ gehörig und $N\mathfrak{b} \leq x$.

\AtKey{\Here-th-t-202}\textbf{Satz 202:} \emph{Die Anzahl $H(x)$ aller Ideale des Körpers mit Norm $\leq x$ ist $O(x)$.}

\textbf{Beweis:} Folgt aus $H(x) = \sum\limits_{\mathfrak{K}} H(x; \mathfrak{K})$ und Satz \Go{\Here-th-t-201}{201}.

\AtKey{\Here-th-t-203}\Pg{124}\textbf{Satz 203:} \emph{Ist $F(m)$ (wie in Satz \Go{\Here-th-t-142}{142}) die Anzahl der Ideale mit der Norm $m$, so ist für $0 < \vartheta < 1$}
\[\sum\limits_{m=1}^{[x]} \frac{F(m)}{m^{\vartheta}} = O(x^{1-\vartheta}),\]
\emph{für $\vartheta > 1$}
\[\sum\limits_{m=[x]+1}^{\infty} \frac{F(m)}{m^{\vartheta}} = O(x^{1-\vartheta}).\]

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-202}{202} ist
\[H(x) = \sum\limits_{m=1}^{[x]} F(m) = O(x).\]

1. Für $0 < \vartheta < 1$ ist somit
\[\begin{aligned} \sum\limits_{m=1}^{[x]} \frac{F(m)}{m^{\vartheta}} &= \sum\limits_{m=1}^{[x]} \frac{H(m) - H(m-1)}{m^{\vartheta}} = \sum\limits_{m=1}^{[x]} H(m) \left( \frac{1}{m^{\vartheta}} - \frac{1}{(m+1)^{\vartheta}} \right) + \frac{H(x)}{([x]+1)^{\vartheta}} \\ &= O \sum\limits_{m=1}^{[x]} m \frac{1}{m^{\vartheta}} \left( 1 - \left( 1 + \frac{1}{m} \right)^{-\vartheta} \right) + O(x^{1-\vartheta}) = O \sum\limits_{m=1}^{[x]} m \frac{1}{m^{\vartheta}} \frac{1}{m} + O(x^{1-\vartheta}) \\ &= O \sum\limits_{m=1}^{[x]} \frac{1}{m^{\vartheta}} + O(x^{1-\vartheta}) = O \int\limits_{0}^{x} \frac{dm}{m^{\vartheta}} + O(x^{1-\vartheta}) = O(x^{1-\vartheta}). \end{aligned}\]

2. Für $\vartheta > 1$ ergibt sich
\[\begin{aligned} \sum\limits_{m=[x]+1}^{\infty} \frac{F(m)}{m^{\vartheta}} &= \sum\limits_{m=[x]+1}^{\infty} \frac{H(m) - H(m-1)}{m^{\vartheta}} = \sum\limits_{m=[x]+1}^{\infty} H(m) \left( \frac{1}{m^{\vartheta}} - \frac{1}{(m+1)^{\vartheta}} \right) - \frac{H(x)}{([x]+1)^{\vartheta}} \\ &\leq O \sum\limits_{m=[x]+1}^{\infty} m \frac{1}{m^{1+\vartheta}} = O \sum\limits_{m=[x]+1}^{\infty} \frac{1}{m^{\vartheta}} = O \int\limits_{[x]}^{\infty} \frac{dm}{m^{\vartheta}} = O([x]^{1-\vartheta}) = O(x^{1-\vartheta}). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{26}{§ 25. Hilfssätze über einige Integrale}
\SecTitle{§~25.}{Hilfssätze über einige Integrale.}

\AtKey{\Here-th-t-204}\textbf{Satz 204:} \emph{Es gibt eine absolute Konstante $c$ derart, daß für alle $U > 0$ und alle $\mu \gtreqless 0$}
\[\left| \int\limits_{0}^{U} u^{-\frac{1}{2}} e^{-ui(\log u - \mu)} du \right| < c\]
\emph{ist. Übrigens leistet dies $c = 26$.}

\Pg{125}\textbf{Beweis:} Wird $\mu = 1 + 2 \log \nu$ gesetzt, so ist für alle $U > 0$, $\nu > 0$
\[\left| \int\limits_{0}^{U} u^{-\frac{1}{2}} e^{-ui(\log u - 1 - 2 \log \nu)} du \right| < 26\]
zu beweisen.

I. Es sei $0 < \nu \leq 2$. Dann reicht es zweierlei zu beweisen:

1.
\[\left| \int\limits_{0}^{\omega_1} \right| \leq 8 \quad \text{für } 0 < \omega_1 \leq 16,\]

2.
\[\left| \int\limits_{16}^{\omega_2} \right| \leq 1 \quad \text{für } 16 < \omega_2.\]
(Denn $8 + 1 < 26$.)

ad 1.:
\[\left| \int\limits_{0}^{\omega_1} \right| \leq \int\limits_{0}^{16} u^{-\frac{1}{2}} du = 8.\]

ad 2.: Es ist
\FA{0-212}\[\begin{aligned} \int u^{-\frac{1}{2}} e^{-ui(\log u - 1 - 2 \log \nu)} du &= \int \frac{1}{-i\sqrt{u}\,(\log u - 2 \log \nu)} d(e^{-ui(\log u - 1 - 2 \log \nu)}) \\ &= -\frac{1}{i} \int \frac{d \cos (u(\log u - 1 - 2 \log \nu))}{\sqrt{u}\,(\log u - 2 \log \nu)} + \int \frac{d \sin (u(\log u - 1 - 2 \log \nu))}{\sqrt{u}\,(\log u - 2 \log \nu)}. \end{aligned} \tag{212}\]
Im Intervall $16 \leq u \leq \omega_2$ kommt der Nullpunkt $u = \nu^2 \leq 4$ des Nenners nicht vor; der Nenner ist vielmehr unterwegs positiv und wächst. Da er $\geq \sqrt{16}(\log 16 - 2 \log 2) = 8 \log 2 > 4$ ist, ist nach dem zweiten Mittelwertsatz mit Rücksicht auf
\[\left| \int\limits_{16}^{U_0} d \cos (u(\log u - 1 - 2 \log \nu)) \right| \leq 2, \left| \int\limits_{16}^{U_0} d \sin (u(\log u - 1 - 2 \log \nu)) \right| \leq 2\]
unser
\[\left| \int\limits_{16}^{\omega_2} \right| \leq \frac{1}{4} \cdot 2 + \frac{1}{4} \cdot 2 = 1.\]

II. Es sei $\nu > 2$, also $\nu^2 - \nu > 2$. Dann reicht es, viererlei zu beweisen:

1.
\[\left| \int\limits_{0}^{\omega_1} \right| < 3 \quad \text{für } 0 < \omega_1 \leq 2,\]

2.
\[\left| \int\limits_{2}^{\omega_2} \right| < 12 \quad \text{für } 2 < \omega_2 \leq \nu^2 - \nu,\]

\Pg{126}3.
\[\left|\int\limits_{\nu^2-\nu}^{\omega_3}\right|<3\quad\text{für }\nu^2-\nu<\omega_3\leq\nu^2+\nu,\]

4.
\[\left|\int\limits_{\nu^2+\nu}^{\omega_4}\right|<8\quad\text{für }\nu^2+\nu<\omega_4.\]
(Denn $3+12+3+8=26$.)

ad 1.:
\[\left|\int\limits_0^{\omega_1}\right|\leq\int\limits_0^2u^{-\frac{1}{2}}\,du=2\sqrt{2}<3.\]

ad 2.: Auf jedes der beiden Integrale in \FR{0-212}{(212)} ist, da der Nenner
\[\sqrt{u}\,(\log u-2\log\nu)\]
auf der Strecke $0<u<\nu^2$ negativ ist, für $u=\nu^2$ und $u\to 0$ den Wert $0$ hat und dazwischen ein Minimum für $u=\frac{\nu^2}{e^2}$ (die Wurzel von
\[0=\frac{d}{du}\bigl(\sqrt{u}\log u-2\sqrt{u}\log\nu\bigr)=\frac{\log u}{2\sqrt{u}}+\frac{1}{\sqrt{u}}-\frac{\log\nu}{\sqrt{u}}\Bigr)\]
annimmt, der zweite Mittelwertsatz zweimal oder einmal anzuwenden (je nachdem $\frac{\nu^2}{e^2}$ im Integrationsintervall liegt oder nicht). Im Punkte $u=2$ ist
\[\sqrt{u}\,(\log u-2\log\nu)<\sqrt{2}\,(\log 2-2\log 2)=-\sqrt{2}\log 2<-\sqrt{2}\cdot\frac{1}{2}=-\frac{1}{\sqrt{2}},\]
im Punkte $u=\nu^2-\nu$
\[\begin{aligned}\sqrt{u}\,(\log u-2\log\nu)=\sqrt{\nu^2-\nu}\log\frac{\nu^2-\nu}{\nu^2}&<\sqrt{\frac{\nu^2}{2}}\log\left(1-\frac{1}{\nu}\right)\\&<-\sqrt{\frac{\nu^2}{2}}\,\frac{1}{\nu}=-\frac{1}{\sqrt{2}};\end{aligned}\]
der Nenner ist also unterwegs $<-\frac{1}{\sqrt{2}}$, und es kommt heraus:
\[\left|\int\limits_2^{\omega_2}\right|\leq 2\cdot 2\cdot 2\cdot\frac{1}{\frac{1}{\sqrt{2}}}=8\sqrt{2}<12.\]

ad 3.:
\[\left|\int\limits_{\nu^2-\nu}^{\omega_3}\right|\leq\int\limits_{\nu^2-\nu}^{\nu^2+\nu}u^{-\frac{1}{2}}\,du<\frac{2\nu}{\sqrt{\nu^2-\nu}}<\frac{2\nu}{\sqrt{\frac{\nu^2}{2}}}=2\sqrt{2}<3.\]

ad 4.: Nach \FR{0-212}{(212)} ist, da der Nenner positiv ist, beständig wächst und für $u=\nu^2+\nu$ den Wert
\[\sqrt{\nu^2+\nu}\log\frac{\nu^2+\nu}{\nu^2}>\nu\log\left(1+\frac{1}{\nu}\right)>\nu\,\frac{1}{2\nu}=\frac{1}{2}\]
hat,
\[\left|\int\limits_{\nu^2+\nu}^{\omega_4}\right|<2\cdot 2\cdot\frac{1}{\frac{1}{2}}=8.\]

\AtKey{\Here-th-t-205}\Pg{127}\textbf{Satz 205:} \emph{Es sei der Körpergrad $n>1$. Ich betrachte, wenn $f(s)$ die Funktion aus Satz \Go{\Here-th-t-166}{166} und $w$ eine positive Variable\footnote{Eine Verwechslung mit der nicht mehr vorkommenden ganzen Zahl $w$ aus Satz \Go{\Here-th-t-137}{137} ist wohl nicht zu befürchten.} ist, die $n+2$ Integrale}
\[\begin{aligned}{}&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)\,\frac{w^{s+n}}{s(s+1)\cdots(s+n)}\,ds=L_0(w)=L(w),\\&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)\,\frac{w^{s+n-1}}{s(s+1)\cdots(s+n-1)}\,ds=L_1(w),\\&\dots\\&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)\,\frac{w^s}{s}\,ds=L_n(w),\\&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)w^{s-1}ds=L_{n+1}(w),\end{aligned}\]
\emph{deren jedes durch formales Differentiieren aus dem vorigen entsteht. Ich behaupte, daß diese Integrale absolut konvergent sind, ferner bei festem $w_0>0$ für $0<w\leq w_0$ gleichmäßig konvergent, so daß für $w>0$ jedes dieser Integrale stetig und vom zweiten an die Ableitung des vorigen, also für $0\leq k\leq n+1$}
\[L_k(w)=L^{(k)}(w)\]
\emph{ist.}

\textbf{Beweis:} Da jeder Pol von $f(s)$ eine positive ganze Zahl ist, ist jeder endliche Punkt des Integrationsweges regulär. Nach \FR{0-134}{(134)} ist für $\sigma=\frac{3}{2}$
\[f(s)=O\bigl(t^{n\left(\frac{1}{2}-\frac{3}{2}\right)}\bigr)=O(t^{-n})=O(t^{-2});\]
weil für $0<w\leq w_0$ und $l=n,\,n-1,\cdots,-1$
\[|w^{s+l}|=w^{\frac{3}{2}+l}\leq w_0^{\frac{3}{2}+l}\]
ist und der etwaige Nenner $s(s+1)\cdots(s+l)$ absolut $\geq\frac{3}{2}$ ist, so konvergieren die Integrale absolut und gleichmäßig.

\AtKey{\Here-th-t-206}\textbf{Satz 206:} \emph{Es ist}
\[L(w)=\int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i}f(s)\,\frac{w^{s+n}}{s(s+1)\cdots(s+n)}\,ds+2\pi iR(w),\]
\Pg{128}\emph{wo $R(w)$ das Residuum $w^{n+1}(A_r\log^r w+\cdots+A_0)$ des Integranden im Pol $(r+1)$ter Ordnung $s=1$ ist.}

\textbf{Beweis:} Ich wende den Cauchyschen Satz auf das Rechteck mit den Ecken $\frac{3}{2}-\omega_1i$, $\frac{3}{2}+\omega_2i$, $-\frac{1}{4}+\omega_2i$, $-\frac{1}{4}-\omega_1i$ an, wo $\omega_1>0$, $\omega_2>0$ ist. Darin liegt außer $s=1$ kein Pol, da $f(s)$ für $s=0$ verschwindet. Die Integrale über die Horizontalseiten streben für $\omega_1\to\infty$, $\omega_2\to\infty$ gegen $0$, weil z. B. oben die Weglänge fest (nämlich $\frac{7}{4}$) ist und nach \FR{0-134}{(134)} der Integrand (bei festem $w$) gleichmäßig
\[O\left(\omega_2^{n\left(\frac{1}{2}-\left(-\frac{1}{4}\right)\right)-n-1}\right)=O\left(\omega_2^{-\frac{n}{4}-1}\right)=O\left(\omega_2^{-\frac{3}{2}}\right)\]
ist.

\AtKey{\Here-th-t-207}\textbf{Satz 207:} \emph{Wird}
\FA{0-213}\[L(w)-2\pi iR(w)=K(w)\tag{213}\]
\emph{gesetzt, so ist für $0\leq k\leq n+1$ bei wachsendem $w$}
\FA{0-214}\[K^{(k)}(w)=O\left(w^{-\frac{1}{2}-\frac{1}{2n}+n-k\left(1-\frac{1}{n}\right)}\right).\tag{214}\]

\textbf{Beweis:} Ich wende für $\omega_1>0$, $\omega_2>0$ den Cauchyschen Satz auf
\[\int f(s)\,\frac{w^{s+n-k}}{s(s+1)\cdots(s+n-k)}\,ds\]
(wo im Falle $k=n+1$ der Nenner $1$ bedeutet) und das Rechteck mit den Ecken $\frac{3}{2}-\omega_1i$, $\frac{3}{2}+\omega_2i$, $-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+\omega_2i$, $-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}-\omega_1i$ an. Es ist
\[-1<-\frac{3}{4}\leq-\frac{1}{2}-\frac{1}{2n}\leq-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}\leq-\frac{1}{2}+\frac{n+\frac{1}{2}}{n}=\frac{1}{2}+\frac{1}{2n}\leq\frac{3}{4}<1.\]
Dem Gebiet gehört, da $f(0)=0$ ist, nur der Pol $s=1$ an. Das Residuum dort ist $R^{(k)}(w)$, da für einen hinreichend kleinen Kreis um $s=1$
\[\frac{d^k}{dw^k}\int f(s)\,\frac{w^{s+n}}{s\cdots(s+n)}\,ds=\int f(s)\,\frac{w^{s+n-k}}{s\cdots(s+n-k)}\,ds\]
ist.

Die Integrale über die Horizontalstücke streben für $\omega_1\to\infty$, $\omega_2\to\infty$ gegen $0$, da z. B. oben die Weglänge fest $\left(\text{nämlich }2-\frac{k-\frac{1}{2}}{n}\right)$ ist und nach \FR{0-134}{(134)} der Integrand (bei festem $w$) gleichmäßig
\[O\left(\omega_2^{n\left(\frac{1}{2}-\left(-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}\right)\right)-(n-k+1)}\right)=O\left(\omega_2^{-\frac{1}{2}}\right)\]
ist.

\Pg{129}Es ergibt sich also nach Satz \Go{\Here-th-t-205}{205}
\[K^{(k)}(w)=L^{(k)}(w)-2\pi iR^{(k)}(w)=\int\limits_{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}-\infty i}^{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+\infty i}f(s)\,\frac{w^{s+n-k}}{s\cdots(s+n-k)}\,ds.\]

Es genügt wegen $-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+n-k=-\frac{1}{2}-\frac{1}{2n}+n-k\left(1-\frac{1}{n}\right)$ und aus Symmetriegründen,
\[\int\limits_{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}}^{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+\infty i}f(s)\,\frac{w^{ti}}{s\cdots(s+n-k)}\,ds=O(1)\]
nachzuweisen. Unterwegs ist bei wachsendem $t$
\[\frac{1}{s\cdots(s+n-k)}=\frac{1}{i^{n-k+1}}\,\frac{1}{t^{n-k+1}}\left(1+O\left(\frac{1}{t}\right)\right),\]
ferner nach \FR{0-133}{(133)}
\[f(s)=\Lambda_0t^{n-k+\frac{1}{2}}\,e^{-nti(\log t-\Lambda)}\left(1+O\left(\frac{1}{t}\right)\right),\]
also
\[\begin{aligned}\frac{f(s)}{s\cdots(s+n-k)}&=\Lambda_1t^{-\frac{1}{2}}\,e^{-nti(\log t-\Lambda)}\left(1+O\left(\frac{1}{t}\right)\right)\\&=\Lambda_1t^{-\frac{1}{2}}\,e^{-nti(\log t-\Lambda)}+\eta(t),\end{aligned}\]
wo $\eta(t)$ für $t>0$ stetig und $O\left(t^{-\frac{3}{2}}\right)$ ist.

Wegen $|w^{ti}|=1$ ist das eo ipso absolut konvergente Integral
\[\int\limits_0^\infty w^{ti}\,\eta(t)\,dt=O(1).\]
Also reduziert sich ($\Lambda_1$ ist $\neq 0$) alles auf den Beweis von
\[\int\limits_0^\infty t^{-\frac{1}{2}}\,e^{-nti\left(\log t-\Lambda-\frac{1}{n}\log w\right)}\,dt=O(1).\]

Es ist für $\omega>0$ nach Satz \Go{\Here-th-t-204}{204}, was auch $w>0$ sei,
\[\begin{aligned}\left|\int\limits_0^\omega t^{-\frac{1}{2}}e^{-nti\left(\log t-\Lambda-\frac{1}{n}\log w\right)}\,dt\right|&=\left|\frac{1}{\sqrt{n}}\int\limits_0^{n\omega}u^{-\frac{1}{2}}e^{-ui\left(\log u-\log n-\Lambda-\frac{1}{n}\log w\right)}\,du\right|\\&<\frac{26}{\sqrt{n}},\end{aligned}\]
\Pg{130}also für alle $w > 0$
\[\left|\int\limits_0^\infty t^{-\frac{1}{2}} e^{-nti\left(\log t - \Lambda - \frac{1}{n}\log w\right)}\,dt\right| \leq \frac{26}{\sqrt{n}},\]
und Satz \Go{\Here-th-t-207}{207} ist bewiesen.

\AtKey{\Here-th-t-208}\textbf{Satz 208:} \emph{Es sei $w > 1$, $0 < v < w$, $\Delta_v K(w)$ die $n$te Differenz bei jeweiligem Fortschreiten um $v$:}
\FA{0-215}\[\begin{aligned} \Delta_v K(w) &= K(w + nv) - \binom{n}{1} K(w + (n-1)v) + \cdots + (-1)^n K(w) \\ &= \sum\limits_{l=0}^{n} (-1)^{n-l} \binom{n}{l} K(w + lv). \end{aligned} \tag{215}\]
\emph{Behauptet wird die Existenz einer von $v$ und $w$ unabhängigen Konstanten $\gamma_1$, so daß erstens}
\[|\Delta_v K(w)| < \gamma_1 w^{-\frac{1}{2} - \frac{1}{2n} + n},\]
\emph{zweitens}
\[|\Delta_v K(w)| < \gamma_1 v^n w^{\frac{1}{2} - \frac{1}{2n}}\]
\emph{ist.}

\textbf{Beweis:} Nach Satz \Go{\Here-th-t-207}{207} ist für $w > 1$
\FA{0-216}\[|K(w)| < \gamma_2 w^{-\frac{1}{2} - \frac{1}{2n} + n} \tag{216}\]
und
\FA{0-217}\[|K^{(n)}(w)| < \gamma_3 w^{\frac{1}{2} - \frac{1}{2n}}. \tag{217}\]

1. Nach \FR{0-215}{(215)} und \FR{0-216}{(216)} ist für $w > 1$, $0 < v < w$
\[\begin{gathered} |\Delta_v K(w)| < \gamma_2 \sum\limits_{l=0}^{n} \binom{n}{l} (w + lv)^{-\frac{1}{2} - \frac{1}{2n} + n} < \gamma_2 \sum\limits_{l=0}^{n} \binom{n}{l} (w + nw)^{-\frac{1}{2} - \frac{1}{2n} + n} \\ = \gamma_4 w^{-\frac{1}{2} - \frac{1}{2n} + n}. \end{gathered}\]

2. Wegen
\[\Delta_v K(w) = \int\limits_{w}^{w+v} dy_1 \int\limits_{y_1}^{y_1+v} dy_2 \cdots \int\limits_{y_{n-1}}^{y_{n-1}+v} K^{(n)}(y_n)\,dy_n\]
ist nach \FR{0-217}{(217)} für $w > 1$, $0 < v < w$
\[|\Delta_v K(w)| < \gamma_3 v^n (w + nw)^{\frac{1}{2} - \frac{1}{2n}} = \gamma_5 v^n w^{\frac{1}{2} - \frac{1}{2n}}.\]

\AtKey{\Here-th-t-209}\textbf{Satz 209:} \emph{Es ist}
\[\frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{y^{s+n}}{s \cdots (s+n)}\,ds = \left\{ \begin{array}{cl} \frac{1}{n!}(y-1)^n & \text{\emph{für }} y \geq 1, \\ 0 & \text{\emph{für }} 0 < y \leq 1. \end{array} \right.\]

\Pg{131}\textbf{Beweis:} 1. Für $y \geq 1$ wende ich mit $\omega > n + 2$ den Cauchyschen Satz auf
\[\int \frac{y^{s+n}}{s \cdots (s+n)}\,ds\]
und den Halbkreis über $2 - \omega i$ bis $2 + \omega i$ als Durchmesser nach links an. Die Residuensumme in $s = 0, -1, \cdots, -n$ ist
\[\sum\limits_{l=0}^{n} (-1)^l \frac{y^{-l+n}}{l!(n-l)!} = \frac{1}{n!} \sum\limits_{l=0}^{n} \binom{n}{l} (-1)^l y^{n-l} = \frac{1}{n!} (y-1)^n;\]
das Integral über den Halbkreis strebt für $\omega \to \infty$ gegen 0, da die Weglänge $\pi\omega$ und der Integrand absolut
\[\leq \frac{y^{2+n}}{(\omega-2)(\omega-3) \cdots (\omega-n-2)} = O\left(\frac{1}{\omega^{n+1}}\right) = o\left(\frac{1}{\omega}\right)\]
ist.
\Figs{\Fig{12}{Ein Halbkreis nach links über einem senkrechten Durchmesser, dessen Mittelpunkt als Punkt mit $2$ bezeichnet ist; links davon auf der waagerechten Mittellinie im Inneren sechs Punkte, von links nach rechts $-n$, nach einer Lücke zwei unbezeichnete, dann $-2$, $-1$, $0$.}}

2. Für $0 < y \leq 1$ nehme ich mit $\omega > 0$ als Integrationsweg den Halbkreis über $2 - \omega i$ bis $2 + \omega i$ nach rechts. Darin liegt kein Pol, und das Integral über den Halbkreis strebt für $\omega \to \infty$ gegen 0, da die Weglänge $\pi\omega$ und der Integrand absolut
\[\leq \frac{1}{\omega \cdot \omega \cdots \omega} = O\left(\frac{1}{\omega^{n+1}}\right) = o\left(\frac{1}{\omega}\right)\]
ist.
\Figs{\Fig{13}{Ein Halbkreis nach rechts über einem senkrechten Durchmesser, dessen Mittelpunkt als Punkt mit $2$ bezeichnet ist.}}

\setcounter{footnote}{0}\PaperStart{27}{§ 26. Die Idealfunktion}
\SecTitle{§~26.}{Die \Example{26}Idealfunktion.}

\AtKey{\Here-th-t-210}\textbf{Satz 210:} \emph{Für die Anzahl $H(x; \mathfrak{K})$ der Ideale einer Klasse mit Norm $\leq x$ (siehe Satz \Go{\Here-th-t-201}{201}) gilt, wenn $\lambda$ die Bedeutung aus Satz \Go{\Here-th-t-154}{154} hat,}
\FA{0-218}\[H(x; \mathfrak{K}) = \lambda x + O\left(x^{1 - \frac{2}{n+1}}\right); \tag{218}\]
\emph{also gilt für die Anzahl $H(x)$ aller Ideale des Körpers mit Norm $\leq x$ (siehe Satz \Go{\Here-th-t-202}{202})}
\FA{0-219}\[H(x) = h\lambda x + O\left(x^{1 - \frac{2}{n+1}}\right). \tag{219}\]

\textbf{Vorbemerkung:} Wenn auch \FR{0-219}{(219)} aus \FR{0-218}{(218)} folgt, so werde ich doch beide Formeln gleichzeitig beweisen, da für einen späteren Zweck der doppelte Ansatz erforderlich ist.

\textbf{Beweis:} $n$ darf $> 1$ angenommen werden, da für $n = 1$ die Behauptung wegen $H(x; \mathfrak{K}) = H(x) = x + O(1)$ trivial ist. Es sei $x > 0$. Aus den \Pg{132}für $\sigma > 1$ gültigen Formeln
\[\begin{gathered} \zeta(s; \mathfrak{K}) = \sum\limits_{m=1}^{\infty} \frac{F(m; \mathfrak{K})}{m^s}, \\ \zeta(s) = \sum\limits_{m=1}^{\infty} \frac{F(m)}{m^s} \end{gathered}\]
folgt, wenn
\[c_m = F(m; \mathfrak{K}) \text{ bzw. } F(m)\]
gesetzt wird, also\footnote{$\sum\limits_{m=1}^{0}$ bedeutet dabei 0.}
\[\begin{gathered} Q(x) = \sum\limits_{m=1}^{[x]} c_m = H(x; \mathfrak{K}) \text{ bzw. } H(x), \\ \Zeta(s) = \sum\limits_{m=1}^{\infty} \frac{c_m}{m^s} = \zeta(s; \mathfrak{K}) \text{ bzw. } \zeta(s) \end{gathered}\]
ist,
\[\begin{gathered} \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \Zeta(s)\,ds = \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \sum\limits_{m=1}^{\infty} \frac{c_m}{m^s}\,ds \\ = \sum\limits_{m=1}^{\infty} c_m m^n \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{\left(\frac{x}{m}\right)^{s+n}}{s \cdots (s+n)}\,ds, \end{gathered}\]
also nach Satz \Go{\Here-th-t-209}{209}
\[= \sum\limits_{m=1}^{[x]} c_m m^n \frac{1}{n!} \left(\frac{x}{m} - 1\right)^n = \frac{1}{n!} \sum\limits_{m=1}^{[x]} c_m (x-m)^n.\]

Andererseits ist
\FA{0-220}\[\begin{aligned}{}&\Omega(x) = \int\limits_0^x dy_1 \int\limits_0^{y_1} dy_2 \cdots \int\limits_0^{y_{n-1}} Q(y_n)\,dy_n \\ &= \int\limits_0^x dy_1 \int\limits_0^{y_1} dy_2 \cdots \int\limits_0^{y_{n-1}} \sum\limits_{m \leq y_n} c_m\,dy_n = \sum\limits_{m \leq x} c_m \int\limits_m^x dy_n \cdots \int\limits_{y_3}^x dy_2 \int\limits_{y_2}^x dy_1 \\ &= \sum\limits_{m \leq x} c_m \int\limits_m^x dy_n \cdots \int\limits_{y_3}^x (x - y_2)\,dy_2 = \sum\limits_{m \leq x} c_m \int\limits_m^x dy_n \cdots \int\limits_{y_4}^x \frac{(x - y_3)^2}{2!}\,dy_3 \\ &= \cdots = \sum\limits_{m \leq x} c_m \int\limits_m^x \frac{(x - y_n)^{n-1}}{(n-1)!}\,dy_n = \sum\limits_{m \leq x} c_m \frac{(x-m)^n}{n!}; \end{aligned} \tag{220}\]
\Pg{133}also ist
\[\Omega(x) = \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \Zeta(s)\,ds.\]

Nun wende ich für $\omega_1 > 0$, $\omega_2 > 0$ den Cauchyschen Satz auf das Rechteck mit den Ecken $2 - \omega_1 i$, $2 + \omega_2 i$, $-\frac{1}{4} + \omega_2 i$, $-\frac{1}{4} - \omega_1 i$ an. Darin liegt der Pol $s = 1$ mit dem Residuum $\frac{x^{n+1}}{(n+1)!} h_0$, wo $h_0 = \lambda$ bzw. $h\lambda$ ist, und für $r = 0$ der Pol $s = 0$ mit dem Residuum $\frac{x^n}{n!} \Zeta(0)$.
\Figs{\Fig{14}{Ein Rechteck, dessen Seiten oben mit $t=\omega_2$, unten mit $t=-\omega_1$, links mit $\sigma=-\frac{1}{4}$ und rechts mit $\sigma=2$ bezeichnet sind; im Innern zwei Punkte mit den Bezeichnungen $0$ und $1$.}}

Nun lasse ich $\omega_1$, $\omega_2$ unendlich werden (bei festem $x$). Die Integrale über die Horizontalseiten streben gegen 0, weil z. B. oben die Weglänge fest (nämlich $\frac{9}{4}$) ist und nach Satz \Go{\Here-th-t-169}{169} der Integrand gleichmäßig
\[O\left(\omega_2^{-n-1+n\left(\frac{1}{2} - \left(-\frac{1}{4}\right)\right)}\right) = O\left(\omega_2^{-\frac{n}{4}-1}\right) = O\left(\omega_2^{-\frac{3}{2}}\right)\]
ist. Also ergibt sich jedenfalls
\[\Upsilon(x) = \Omega(x) - \frac{x^{n+1}}{(n+1)!} h_0 - \frac{x^n}{n!} \Zeta(0) = \frac{1}{2\pi i} \int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \Zeta(s)\,ds.\]

Nach Satz \Go{\Here-th-t-156}{156} ist nun
\[\begin{aligned} \zeta(s; \mathfrak{K}) &= f(s)\,\zeta(1-s; \widehat{\mathfrak{K}}), \\ \zeta(s) \quad &= f(s)\,\zeta(1-s), \end{aligned}\]
also,
\[e_m = F(m; \widehat{\mathfrak{K}}) \text{ bzw. } F(m)\]
gesetzt, für $\sigma < 0$
\[\begin{gathered} \Zeta(s) = f(s) \sum\limits_{m=1}^{\infty} \frac{e_m}{m} m^s, \\ \Upsilon(x) = \frac{1}{2\pi i} \int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} f(s) \sum\limits_{m=1}^{\infty} \frac{e_m}{m} m^s\,ds. \end{gathered}\]

Jetzt ist Vertauschung von Summation und Integration gestattet; denn es ist
\[\sum\limits_{m=1}^{\infty} \left|\frac{e_m}{m} m^s\right| = \sum\limits_{m=1}^{\infty} \frac{e_m}{m^{\frac{5}{4}}}\]
\Pg{134}und nach \FR{0-134}{(134)}
\[\frac{x^{s+n}}{s\cdots(s+n)}f(s)=O\left(t^{-n-1+n\left(\frac{1}{2}+\frac{1}{4}\right)}\right)=O\left(t^{-\frac{n}{4}-1}\right)=O\left(t^{-\frac{3}{2}}\right);\]
ich erhalte
\FA{0-221}\[\begin{aligned}\Upsilon(x)&=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}\int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i}f(s)\frac{(mx)^{s+n}}{s\cdots(s+n)}ds\\&=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}K(mx)\end{aligned}\tag{221}\]
nach Satz \Go{\Here-th-t-206}{206} und \FR{0-213}{(213)}.

Nun nehme ich $x>1$ an und setze zur Abkürzung $z=x^{1-\frac{2}{n+1}}=x^{\frac{n-1}{n+1}}$. Ich setze ferner
\[\begin{aligned}\Delta_z\Upsilon(x)&=\Upsilon(x+nz)-\binom{n}{1}\Upsilon(x+(n-1)z)+\cdots+(-1)^n\Upsilon(x)\\&=\sum\limits_{l=0}^{n}(-1)^{n-l}\binom{n}{l}\Upsilon(x+lz);\end{aligned}\]
dann ist
\[\Delta_z\Upsilon(x)=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}\Delta_v K(w),\]
wenn $w=mx$, $v=mz$ gesetzt ist. Nach Satz \Go{\Here-th-t-208}{208} ist daher
\[\begin{aligned}\Delta_z\Upsilon(x)&=O\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}\operatorname{Min.}\left(m^{-\frac{1}{2}-\frac{1}{2n}+n}x^{-\frac{1}{2}-\frac{1}{2n}+n},m^n x^{\frac{n(n-1)}{n+1}}m^{\frac{1}{2}-\frac{1}{2n}}x^{\frac{1}{2}-\frac{1}{2n}}\right)\\&=O\left(x^{\frac{n(n-1)}{n+1}+\frac{1}{2}-\frac{1}{2n}}\sum\limits_{m=1}^{[z]}\frac{e_m}{m^{\frac{1}{2}+\frac{1}{2n}}}\right)+O\left(x^{-\frac{1}{2}-\frac{1}{2n}+n}\sum\limits_{m=[z]+1}^{\infty}\frac{e_m}{m^{\frac{3}{2}+\frac{1}{2n}}}\right),\end{aligned}\]
also wegen $0\leq e_m\leq F(m)$ nach Satz \Go{\Here-th-t-203}{203} (mit $\vartheta=\frac{1}{2}+\frac{1}{2n}<1$, $\vartheta=\frac{3}{2}+\frac{1}{2n}>1$)
\FA{0-222}\[\begin{aligned}\Delta_z\Upsilon(x)&=O\left(x^{\frac{n(n-1)}{n+1}+\frac{1}{2}-\frac{1}{2n}+\frac{n-1}{n+1}\left(\frac{1}{2}-\frac{1}{2n}\right)}\right)\\&\quad+O\left(x^{-\frac{1}{2}-\frac{1}{2n}+n+\frac{n-1}{n+1}\left(-\frac{1}{2}-\frac{1}{2n}\right)}\right)=O(x^{n-1})=O(z^{n+1}).\end{aligned}\tag{222}\]

Nun ist
\[\begin{aligned}\Delta_z x^n&=n!\,z^n,\\\Delta_z x^{n+1}&=(n+1)!\,xz^n+O(z^{n+1}).\end{aligned}\]
\Pg{135}Es ergibt sich also aus \FR{0-222}{(222)}
\FA{0-223}\[\begin{aligned}\Delta_z\Omega(x)&=\Delta_z\Upsilon(x)+\frac{h_0}{(n+1)!}\Delta_z(x^{n+1})+\frac{\Zeta(0)}{n!}\Delta_z(x^n)\\&=h_0xz^n+O(z^{n+1}).\end{aligned}\tag{223}\]

Nun ist wegen \FR{0-220}{(220)}
\[\Delta_z\Omega(x)=\int\limits_{x}^{x+z}dy_1\cdots\int\limits_{y_{n-1}}^{y_{n-1}+z}Q(y_n)dy_n,\]
also (wegen $c_m\geq 0$)
\FA{0-224}\[z^nQ(x)\leq\Delta_z\Omega(x)\leq z^nQ(x+nz).\tag{224}\]

Aus \FR{0-223}{(223)} und \FR{0-224}{(224)} folgt erstens
\FA{0-225}\[\begin{gathered}z^nQ(x)\leq h_0xz^n+O(z^{n+1}),\\Q(x)\leq h_0x+O(z)=h_0x+O\left(x^{\frac{n-1}{n+1}}\right),\end{gathered}\tag{225}\]
zweitens
\[Q\left(x+nx^{\frac{n-1}{n+1}}\right)\geq h_0x+O(z)=h_0x+O\left(x^{\frac{n-1}{n+1}}\right),\]
also, wenn $x+nx^{\frac{n-1}{n+1}}=y$ als neue Variable eingeführt wird, für wachsendes $y$, wegen $x=y-nx^{\frac{n-1}{n+1}}=y+O\left(y^{\frac{n-1}{n+1}}\right)$,
\FA{0-226}\[Q(y)\geq h_0y+O\left(y^{\frac{n-1}{n+1}}\right).\tag{226}\]

Aus \FR{0-225}{(225)} und \FR{0-226}{(226)} folgt schließlich
\[Q(x)=h_0x+O\left(x^{\frac{n-1}{n+1}}\right)=h_0x+O\left(x^{1-\frac{2}{n+1}}\right),\]
was zu beweisen war.

\AtKey{\Here-th-t-211}\textbf{Satz 211:} 1. \emph{Für kein $\vartheta<\frac{1}{2}-\frac{1}{2n}$ und keine Klasse ist}
\[H(x;\mathfrak{K})=\lambda x+O(x^{\vartheta}).\]

2. \emph{Für kein $\vartheta<\frac{1}{2}-\frac{1}{2n}$ ist}
\[H(x)=h\lambda x+O(x^{\vartheta}).\]

\textbf{Beweis:} Es sei $n>1$, da sonst die Behauptung trivial ist. Bei der Aussage 1. genügt es, die Behauptung für $\widehat{\mathfrak{K}}$ an Stelle von $\mathfrak{K}$ zu beweisen, weil ja $\widehat{\mathfrak{K}}$ auch eine beliebige Klasse darstellt.

\Pg{136}Zum Nachweis beider Behauptungen knüpfe ich an die Formel \FR{0-221}{(221)} an:
\[\Omega(x)-\frac{x^{n+1}}{(n+1)!}h_0-\frac{x^n}{n!}\Zeta(0)=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}K(mx),\]
wo $e_m=F(m;\widehat{\mathfrak{K}})$ bzw. $F(m)$ ist.

Es sei $m_0$ die kleinste Zahl, für die $c_{m_0}\neq 0$ ist. Dann ist $\Omega(x)$ an der Stelle $x=m_0$ nicht $n$mal differentiierbar, da für alle $x>0$ nach \FR{0-220}{(220)}
\[\Omega^{(n-1)}(x)=\int\limits_{0}^{x}Q(y)dy\]
ist, also
\[\Omega^{(n-1)}(x)=\left\{\begin{array}{ll}0&\text{für }0<x\leq m_0,\\c_{m_0}(x-m_0)&\text{für }m_0\leq x<m_0+1,\end{array}\right.\]
so daß $\Omega^{(n-1)}(x)$ an der Stelle $x=m_0$ die hintere Ableitung 0, die vordere Ableitung $c_{m_0}\neq 0$ hat.

Daher ist die Funktion
\[g(x)=\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}K(mx)\]
an der Stelle $x=m_0$ nicht $n$mal differentiierbar.

Nun ist für ganzes rationales $v>1$, $H(x;\widehat{\mathfrak{K}})$ bzw. $H(x)$ gleich $\widehat{Q}(x)$ gesetzt,
\[\begin{aligned}{}&\sum\limits_{m=1}^{v}\frac{e_m}{m^{n+1}}K(mx)=\sum\limits_{m=1}^{v}\frac{\widehat{Q}(m)-\widehat{Q}(m-1)}{m^{n+1}}K(mx)\\&=\sum\limits_{m=1}^{v-1}\widehat{Q}(m)\left(\frac{K(mx)}{m^{n+1}}-\frac{K((m+1)x)}{(m+1)^{n+1}}\right)+\widehat{Q}(v)\frac{K(vx)}{v^{n+1}},\end{aligned}\]
folglich, weil nach \FR{0-214}{(214)} (mit $k=0$) bei festem $x$ und ganzzahlig wachsendem $v$
\[K(vx)=O\left(v^{-\frac{1}{2}-\frac{1}{2n}+n}\right),\]
also
\[\widehat{Q}(v)\frac{K(vx)}{v^{n+1}}=O\left(v^{1-\frac{1}{2}-\frac{1}{2n}+n-n-1}\right)=O\left(v^{-\frac{1}{2}-\frac{1}{2n}}\right)\to 0\]
ist,
\[g(x)=\sum\limits_{m=1}^{\infty}\widehat{\mathrm{Q}}(m)\left(\frac{K(mx)}{m^{n+1}}-\frac{K((m+1)x)}{(m+1)^{n+1}}\right).\]
\Pg{137}Hierin ist, da $K'(w)$ für $w>0$ vorhanden und stetig ist,
\[\begin{aligned}{}&\widehat{Q}(m)\left(\frac{K(mx)}{m^{n+1}}-\frac{K((m+1)x)}{(m+1)^{n+1}}\right)=-\widehat{Q}(m)\int\limits_{m}^{m+1}\frac{d}{du}\left(\frac{K(ux)}{u^{n+1}}\right)du\\&=-\int\limits_{m}^{m+1}\widehat{Q}(u)\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du.\end{aligned}\]
Also ist
\[g(x)=-\int\limits_{1}^{\infty}\widehat{Q}(u)\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du;\]
denn dies Integral konvergiert, weil nach \FR{0-214}{(214)} (mit $k=0$ und $k=1$) bei festem $x$ für wachsendes $u$ der Integrand
\[\begin{gathered}O\left(u^{1-n-2-\frac{1}{2}-\frac{1}{2n}+n}\right)+O\left(u^{1-n-1-\frac{1}{2}-\frac{1}{2n}+n-1+\frac{1}{n}}\right)=O\left(u^{-\frac{3}{2}+\frac{1}{2n}}\right)\\=O\left(u^{-\frac{5}{4}}\right)\end{gathered}\]
ist.

Aus demselben Grunde konvergiert für $x>0$
\[\int\limits_{1}^{\infty}h_0u\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du=G(x).\]
Diese Funktion $G(x)$ ist $n$mal nach $x$ differentiierbar; denn es ist
\[G(x)=h_0x^n\int\limits_{x}^{\infty}y\left(-\frac{n+1}{y^{n+2}}K(y)+\frac{1}{y^{n+1}}K'(y)\right)dy,\]
und das hier vorkommende Integral hat die Ableitung
\[-x\left(-\frac{n+1}{x^{n+2}}K(x)+\frac{1}{x^{n+1}}K'(x)\right),\]
was nach Satz \Go{\Here-th-t-205}{205} und \FR{0-213}{(213)} noch $n$ weitere Male differentiierbar ist.

Daher ist die Funktion
\[-g(x)-G(x)=\int\limits_{1}^{\infty}(\widehat{Q}(u)-h_0u)\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du\]
an der Stelle $x=m_0$ nicht $n$mal differentiierbar.

Die Integrale
\FA{0-227}\[\int\limits_{1}^{\infty}(\widehat{Q}(u)-h_0u)\frac{d^l}{dx^l}\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du,\qquad 1\leq l\leq n,\tag{227}\]
\Pg{138}($K^{(l+1)}(u)$ ist für $u > 0$ nach Satz \Go{\Here-th-t-205}{205} und \FR{0-213}{(213)} stetig) können also nicht sämtlich auf der Strecke $\frac{m_0}{2} < x < 2m_0$ gleichmäßig konvergieren. Auf dieser Strecke ist nach Satz \Go{\Here-th-t-207}{207} gleichmäßig für wachsendes $u$
\[\begin{aligned}{}&\frac{d^l}{dx^l}\left(-\frac{n+1}{u^{n+2}}K(ux) + \frac{x}{u^{n+1}}K'(ux)\right) \\ &= -\frac{n+1-l}{u^{n+2-l}}K^{(l)}(ux) + \frac{x}{u^{n+1-l}}K^{(l+1)}(ux) \\ &= O\left(u^{-n-2+l-\frac{1}{2}-\frac{1}{2n}+n-l\left(1-\frac{1}{n}\right)}\right) + O\left(u^{-n-1+l-\frac{1}{2}-\frac{1}{2n}+n-(l+1)\left(1-\frac{1}{n}\right)}\right) \\ &= O\left(u^{-\frac{5}{2}+\frac{1}{2n}+\frac{l}{n}}\right) = O\left(u^{-\frac{5}{2}+\frac{1}{2n}+\frac{n}{n}}\right) = O\left(u^{-\frac{3}{2}+\frac{1}{2n}}\right). \end{aligned}\]

Wäre nun für ein $\varepsilon > 0$ gegen die Behauptung
\[\widehat{Q}(x) - h_0 x = O\left(x^{\frac{1}{2}-\frac{1}{2n}-\varepsilon}\right),\]
so wäre der Integrand in \FR{0-227}{(227)} gleichmäßig
\[O\left(u^{\frac{1}{2}-\frac{1}{2n}-\varepsilon-\frac{3}{2}+\frac{1}{2n}}\right) = O(u^{-1-\varepsilon}),\]
und die Integrale \FR{0-227}{(227)} würden doch gleichmäßig konvergieren.

\setcounter{footnote}{0}\PaperStart{28}{Historische Bemerkungen}
\FrontTitle{\Pg{139}Historische Bemerkungen.\footnote{Bei der folgenden Auseinandersetzung, die deshalb mit Absicht nicht als Einleitung voranstand, benutze ich zahlreiche Definitionen und Sätze des Textes.}}

Die Theorie der Ideale verdankt ihre Entstehung der folgenden Schwierigkeit bei der Zerlegung der ganzen Zahlen eines algebraischen Zahlkörpers in Faktoren.

Man nennt eine ganze Zahl $\alpha$ des Körpers, die weder 0 noch Einheit ist, unzerlegbar, wenn in jeder Gleichung $\alpha = \beta\gamma$, wo $\beta$ und $\gamma$ ganze Zahlen des Körpers sind, einer der Faktoren $\beta$ oder $\gamma$ Einheit ist. Alsdann besteht \textbf{nicht} allgemein der (für $P(1)$ mit der Tatsache der eindeutigen Zerlegbarkeit der ganzen rationalen Zahlen $> 1$ in Primfaktoren identische) Satz: „Für zwei Zerlegungen einer von 0 und den Einheiten verschiedenen ganzen Zahl des Körpers in unzerlegbare Faktoren ist die Anzahl der Faktoren dieselbe, und die Faktoren selbst sind bei passender Anordnung assoziiert“.

Folgendes Beispiel widerlegt den Satz. Wir betrachten den Körper $P(\vartheta)$, $\vartheta = i\sqrt{5}$. Er hat $1$, $\vartheta$ zur Basis. Denn jede seiner ganzen Zahlen hat die Form $a + b\vartheta$, wo $a$, $b$ rational sind; nun ist die konjugierte Zahl $a - b\vartheta$ ganz, also auch die Summe $2a$, ferner die Differenz $2b\vartheta$, also $(2b\vartheta)^2 = -5(2b)^2$, also $2b$. Jede ganze Zahl des Körpers hat also die Gestalt $\frac{A+B\vartheta}{2}$, wo $A$ und $B$ ganz rational sind. Weil $\frac{A-B\vartheta}{2}$ ganz ist, ist $\frac{A+B\vartheta}{2}\frac{A-B\vartheta}{2} = \frac{A^2+5B^2}{4}$ ganz; also sind $A$ und $B$ beide gerade, da sonst $A^2 + 5B^2$, durch 4 geteilt, den Rest 1 oder 2 läßt.

In den beiden Zerlegungen
\[21 = 3 \cdot 7 = (1 + 2\vartheta)(1 - 2\vartheta)\]
sind nun die vier Zahlen $3$, $7$, $1 + 2\vartheta$, $1 - 2\vartheta$ keine Einheiten, da ihre Normen 9, 49, 21, 21 sind; keine der Zahlen 3, 7 ist einer der Zahlen $1 + 2\vartheta$, $1 - 2\vartheta$ assoziiert, aus dem gleichen Grunde. Jede der vier Zahlen ist unzerlegbar. Denn aus $\alpha = \beta\gamma$, wo $\alpha$ eine der vier Zahlen ist, $\beta$ und $\gamma$ ganze Zahlen des Körpers, aber keine Einheiten sind, würde wegen $N\alpha = N\beta N\gamma$ folgen, daß $N\beta = \pm 3$ oder $\pm 7$ wäre. Und das geht nicht, weil $\beta = a + b\vartheta$ mit ganzen rationalen $a$, $b$, also $N\beta = a^2 + 5b^2$ ist.

\Pg{140}Nachdem Kummer für spezielle Körper, die sog. Kreisteilungskörper, durch Einführung sog. idealer Zahlen die Eindeutigkeit wiederhergestellt hatte, hat Dedekind die Schwierigkeit durch Einführung der Ideale für alle Körper überwunden. Im obigen Beispiel des Körpers $P(\vartheta)$, $\vartheta = i\sqrt{5}$, sieht die Zerlegung des Hauptideals $[21]$ in Primideale folgendermaßen aus:
\[\begin{gathered} [21] = \mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\mathfrak{p}_4,\ \mathfrak{p}_1 = [3,\ 1 + 2\vartheta],\ \mathfrak{p}_2 = [3,\ 1 - 2\vartheta],\ \mathfrak{p}_3 = [7,\ 1 + 2\vartheta], \\ \mathfrak{p}_4 = [7,\ 1 - 2\vartheta]. \end{gathered}\]
Denn erstens ist
\[\begin{aligned} \mathfrak{p}_1\mathfrak{p}_2 &= [9,\ 3 + 6\vartheta,\ 3 - 6\vartheta,\ 21] = [3]\,[3,\ 1 + 2\vartheta,\ 1 - 2\vartheta,\ 7] = [3], \\ \mathfrak{p}_3\mathfrak{p}_4 &= [49,\ 7 + 14\vartheta,\ 7 - 14\vartheta,\ 21] = [7]\,[7,\ 1 + 2\vartheta,\ 1 - 2\vartheta,\ 3] = [7], \\ \mathfrak{p}_1\mathfrak{p}_3 &= [21, 7(1+2\vartheta), 3(1+2\vartheta), (1+2\vartheta)^2] = [1+2\vartheta]\,[1-2\vartheta, 7, 3, 1+2\vartheta] \\ &= [1 + 2\vartheta], \\ \mathfrak{p}_2\mathfrak{p}_4 &= [21, 7(1-2\vartheta), 3(1-2\vartheta), (1-2\vartheta)^2] = [1-2\vartheta]\,[1+2\vartheta, 7, 3, 1-2\vartheta] \\ &= [1 - 2\vartheta]; \end{aligned}\]
zweitens ist keines der Ideale $\mathfrak{p}_1$, $\mathfrak{p}_2$, $\mathfrak{p}_3$, $\mathfrak{p}_4$ gleich $\mathfrak{o}$, weil sonst ein anderes gleich $[3]$ oder $[7]$ wäre, also 3 oder 7 in einer der Zahlen $1 \pm 2\vartheta$ aufginge; wegen $N\mathfrak{p}_1 N\mathfrak{p}_2 = N[3] = 9$, $N\mathfrak{p}_3 N\mathfrak{p}_4 = N[7] = 49$ ist also $N\mathfrak{p}_1 = N\mathfrak{p}_2 = 3$, $N\mathfrak{p}_3 = N\mathfrak{p}_4 = 7$, also jedes der vier Ideale $\mathfrak{p}_1$, $\mathfrak{p}_2$, $\mathfrak{p}_3$, $\mathfrak{p}_4$ Primideal. Von diesen vier Primidealen ist aber keines Hauptideal, da sonst die ganze Zahl 3 bzw. 7 im alten Sinne „zerlegbar“ wäre.

Der Beweis des Dedekindschen Hauptsatzes wurde von seinem Entdecker zuerst in der zweiten Auflage der von ihm herausgegebenen \emph{Vorlesungen Dirichlets über Zahlentheorie} (Braunschweig, Vieweg, 1871) geführt, in der dritten (1879) und vierten (1894) Auflage jedesmal in anderer Anordnung. Erst im Jahre 1882 publizierte Kronecker seine Theorie der algebraischen Größen, welche auf anderem Wege, ohne den Dedekindschen Idealbegriff und dafür durch Heranziehung der Funktionen von Unbestimmten, dasselbe Ziel erreicht. Beide Wege wurden von mehreren Autoren vereinfacht, und Herr Hensel hat dasselbe Ziel auf einem ganz anderen, dritten Wege erreicht. Ich will hier nur die Lehrbücher nennen, in denen der Hauptsatz für alle Körper bewiesen steht:

1. Weber, \emph{Lehrbuch der Algebra}, Bd. II (Braunschweig, Vieweg; 1. Aufl., 1896; 2. Aufl., 1899).

2. König, \emph{Einleitung in die allgemeine Theorie der algebraischen Größen} (Leipzig, Teubner, 1903).

3. Gazzaniga, \emph{Gli elementi della teoria dei numeri} (Verona und Padua, Drucker, 1903).

\Pg{141}4. Bachmann, \emph{Allgemeine Arithmetik der Zahlenkörper} (Leipzig, Teubner, 1905).

5. Hensel, \emph{Theorie der algebraischen Zahlen}, Bd. I (Leipzig und Berlin, Teubner, 1908).

6. Châtelet, \emph{Leçons sur la théorie des nombres. (Modules. Entiers algébriques. Réduction continuelle.)} (Paris, Gauthier-Villars, 1913).
Außerdem hat Herrn Hilberts Bericht \emph{Die Theorie der algebraischen Zahlkörper} [Jahresbericht der Deutschen Mathematiker-Vereinigung, Bd. IV (1897), S. 175--546], in dem die meisten Beweise ausgeführt sind, fast den Charakter eines Lehrbuchs.

\setcounter{footnote}{0}\PaperStart{29}{Bemerkungen zu den einzelnen Paragraphen}
\FrontTitle{Bemerkungen zu den einzelnen Paragraphen.}

Ich beweise zunächst in \Go{\Here-2}{§§ 1}--\Go{\Here-4}{3} (abgesehen von dem Ende des \Go{\Here-3}{§ 2}) die grundlegenden Sätze in üblicher Weise.

In \Go{\Here-5}{§§ 4}--\Go{\Here-6}{5} gebe ich für den Hauptsatz einen Beweis an, den man Herrn Hurwitz verdankt: \emph{Ueber die Theorie der Ideale} [Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1894, S. 291--298]. Die wichtigste Stütze dabei ist der am Schluß des \Go{\Here-3}{§ 2} vorkommende Kroneckersche Satz \Go{\Here-th-t-30}{30}; für den Satz \Go{\Here-th-t-27}{27}, aus dem er folgt, gebe ich einen neueren Beweis von Herrn Steinitz (publiziert in der Arbeit von Herrn E. Jacobsthal, \emph{Zur Theorie der Funktionale} [Journal für die reine und angewandte Mathematik, Bd. CXL (1911), S. 266--276]).

\Go{\Here-7}{§ 6} bringt klassische Dedekindsche Sätze in üblicher Weise.

\Go{\Here-8}{§ 7} gibt Hurwitzsche (\emph{Ueber \Example{31}lineare Formen mit ganzzahligen Variabeln} [Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1897, S. 139--145]) Beweise Minkowskischer Sätze über lineare Formen.

Der erste Teil des \Go{\Here-9}{§ 8} bis Satz \Go{\Here-th-t-126}{126} und der \Go{\Here-10}{§ 9} verlaufen nach Dedekinds klassischem Werk mit den durch jene Minkowskischen Sätze möglichen Kürzungen. Den Rest des \Go{\Here-9}{§ 8} brauche ich im zweiten Teil für den Beweis des Heckeschen Satzes. Jener Rest rührt auch von Dedekind her und steckt in seiner Abhandlung \emph{Über die Discriminanten endlicher Körper} [Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen, Bd. XXIX (1882), 56 S.].

Die Theorie der Einheiten in \Go{\Here-10}{§ 9} ist von Dirichlet; dessen Skizze wurde zuerst von Herrn Bachmann in seiner Breslauer Habilitationsschrift \emph{De unitatum complexarum theoria} (1864) ausgeführt.

\Go{\Here-11}{§ 10} ist eine ganz einfache Einführung in den zweiten Teil.

\Pg{142}\Go{\Here-12}{§ 11} beweist eine Meisselsche Transformationsformel der Thetafunktionen auf einem für den gegenwärtigen Zweck herauspräparierten direkten Wege, von dem kein Stück neu ist. Insbesondere der Ansatz \FR{0-96}{(96)} nebst Übergang vom Spezialfall $n = 1$ zum allgemeinen Fall steckt in der Spezialisierung $q = 1$ der Transformation $T_{III(q)}$ auf S. 86 von Krazer und Prym, \emph{Neue Grundlagen einer Theorie der allgemeinen Thetafunctionen} (Leipzig, Teubner, 1892).

\Go{\Here-13}{§§ 12}--\Go{\Here-14}{13} schließen sich der Abhandlung von Herrn Hecke an: \emph{Über die Zetafunktion beliebiger algebraischer Zahlkörper} [Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch physikalische Klasse, Jahrgang 1917, S. 77--89].

\Go{\Here-15}{§ 14} beweist zunächst nach Herrn Jensen (\emph{Gammafunktionens Theori i elementær Fremstilling}, I [Nyt Tidsskrift for Mathematik, Bd. II B (1891), S. 33--55]) asymptotische Sätze über die Gammafunktion. Satz \Go{\Here-th-t-167}{167} (über allgemeine analytische Funktionen) ist von Herrn Schou (\emph{Sur la théorie des fonctions entières} [Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. CXXV (1897), S. 763--764]) und genügt für meine Zwecke an Stelle des tieferen Jacobi-Jensenschen Satzes. Satz \Go{\Here-th-t-168}{168} ist von den Herren Phragmén und Lindelöf (\emph{Sur une extension d’un principe classique de l’Analyse et sur quelques propriétés des fonctions monogènes dans le voisinage d’un point singulier} [Acta Mathematica, Bd. XXXI (1908), S. 381--406]).

\Go{\Here-16}{§ 15} schließt sich dem Vorbild von Herrn Backlund (\emph{Sur les zéros de la fonction $\zeta(s)$ de Riemann} [Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. CLVIII (1914), S. 1979--1981]; \emph{Über die Nullstellen der Riemannschen Zetafunktion} [Inauguraldissertation, Helsingfors, 1916]) für den Körper der rationalen Zahlen an, d. h. dem Backlundschen Beweise der entsprechenden von Mangoldtschen Formel für $N(T)$ bei der Riemannschen Zetafunktion.

\Go{\Here-17}{§ 16} macht für die Dedekindsche Zetafunktion, was für die Riemannsche durch Herrn Hadamard bekannt war. Schon Herr Hecke wies hierauf hin.

\Go{\Here-18}{§ 17} behandelt --- da die Backlundsche Methode eine weniger scharfe Abschätzung der Konstante des Endergebnisses als Funktion des Körpergrades gibt --- nochmals das Problem des \Go{\Here-16}{§ 15} auf Grund meines älteren Beweises des von Mangoldtschen Satzes.

\Go{\Here-19}{§ 18} dehnt auf beliebige Körper die alten Beweise \emph{Hadamard- de la Vallée Poussin}scher Sätze über die Riemannsche Zetafunktion aus.

\Go{\Here-20}{§§ 19}--\Go{\Here-21}{20} verallgemeinern entsprechend meinen Beweis des Primzahlsatzes in der verschärften Fassung von Herrn de la Vallée Poussin;

\Go{\Here-22}{§§ 21}--\Go{\Here-23}{22} meinen Beweis der zuerst von Herrn von Mangoldt \Pg{143}bewiesenen genauen Formel für eine endliche, von den Primzahlen $\leq x$ abhängende Summe;

\Go{\Here-24}{§ 23} die zuerst von mir bewiesene gleichmäßige Konvergenz einer auf alle nicht trivialen Wurzeln von $\zeta(s)$ erstreckten Summe.

\Go{\Here-25}{§ 24} bringt eine klassische Dedekindsche Beziehung der Anzahl der Ideale des Körpers (oder einer Klasse) mit Norm $\leq x$ zur Anzahl der Gitterpunkte eines gewissen $n$ dimensionalen Bereiches.

\Go{\Here-26}{§§ 25}--\Go{\Here-27}{26} beweisen independent eine Tatsache, die ich kürzlich (\emph{Über die Heckesche Funktionalgleichung} [Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch physikalische Klasse, Jahrgang 1917, S. 102--111]) unter Benutzung eines früheren allgemeinen analytischen Satzes von mir (dessen Voraussetzungen allein 4 Seiten lang waren) bewiesen hatte. Es handelt sich um die Anzahl der Ideale des Körpers oder einer Klasse mit Norm $\leq x$. Der Webersche Satz, von dem ich im Vorwort sprach, ergab $h_0 x + O\left(x^{1-\frac{1}{n}}\right)$; ich beweise erstens $h_0 x + O\left(x^{1-\frac{2}{n+1}}\right)$, zweitens, daß der Exponent von $x$ im $O$-Glied nicht unter $\frac{1}{2} - \frac{1}{2n}$ verkleinert werden kann.

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Foreword}
\FrontTitle{\Pg{III}Foreword.}

This little book grew out of lectures I often gave in Berlin and Göttingen; it has two aims.

As everyone knows, number theory, for all its simplicity and beauty, is not much liked by most mathematicians. Its most beautiful part, the theory of \Example{4}algebraic numbers, is, besides, known only to a few; and yet for nearly half a century we have had from the founder himself, Richard Dedekind, a complete account of the subject carried through with classical correctness. There is so much material in his account and in the other textbooks that they have done a great deal for researchers, but unfortunately have won few new students for this splendid subject. So in the first part of this little book I set myself just one aim: to take the reader as far as Dedekind's main theorem and a little beyond. The reader will learn this main theorem on \Go{\Here-p-25}{p. 25}: \emph{Every ideal of an \Example{3}algebraic number field can be represented uniquely as a product of \Example{36}prime ideals.} Simpler proofs of the theorem followed its discovery; but until now there has been no account for beginners that gives, without a gap, the shortest proof now known. In my first part, which is not interrupted by a single citation (historical remarks on the whole book follow at the end), I will lead the reader effortlessly along this shortest route to the main theorem. The reader need know only the following: from elementary number theory, the theorem on the unique decomposition of ordinary numbers into primes. From elementary algebra, the fundamental theorem on the existence of a root of an algebraic equation and the main theorem on symmetric functions. From the theory of determinants, the basic properties of determinants and the following two theorems on $n$ linear equations in $n$ unknowns: 1. If the determinant of the coefficients of the unknowns does not vanish, the equations have exactly one solution, expressible in the familiar way by quotients of determinants. 2. If the equations are homogeneous, the coefficients are rational, and their determinant vanishes, the equations can always be solved in rational numbers not all zero.

\Pg{IV}So much for the first part. The reader who wants to learn only the main points of the classical theory may even stop after \Go{\Here-6}{§ 5} or § \Go{\Here-7}{6}. From \Go{\Here-8}{§ 7} on, by the way, the elements of the \Example{32}calculus of matrices are used.

The other aim of my book is at last to bring the basic facts of analytic ideal theory, in particular my “\Example{38}prime ideal theorem” of 1903, to the knowledge of a wider circle of mathematicians. By knowledge I mean thinking the chain of proof through, without a gap, from beginning to end. The prime ideal theorem (\Go{\Here-p-111}{p. 111}) says in essence: \emph{In every algebraic number field there are \Example{5}asymptotically equally many prime ideals.} Its proof had long been sought. Even today the theorem cannot be proved much more simply. At the time I used a geometric, almost trivial lemma of Weber's on lattice points in $n$ dimensions, whose proof would take some time to present with arithmetical rigor. And yet I would have proved the prime ideal theorem in this book by my old method had it not been for the welcome discovery made a few months ago by Mr. Hecke (\Go{\Here-p-74}{p. 74}), an important discovery that opens new paths for future work: \emph{The \Example{9}Dedekind zeta function can be \Example{14}continued throughout the plane and satisfies a \Example{15}functional equation.} Combining Hecke's theorem with the methods of modern prime number theory immediately yields a wealth of new results.

In the second part, then, I will first prove Hecke's theorem, then my old prime ideal theorem in a new, sharper form, and a number of other new laws. In particular, my methods show their strength on problems of analytic ideal theory that have nothing to do with the distribution of prime ideals; not only do I have no need in this book of the asymptotic \Example{1}estimate for the number of all ideals that Weber once deduced from his lemma, but afterward the estimate comes out sharper than was previously known.

In this second part I assume nothing from \Example{40}prime number theory or any other part of analytic number theory, but --- besides the prerequisites for the first part and the first part itself --- only the elements of the theory of functions of one complex variable. Conversely, the reader meets, for example, the “prime number theorem” as a special case of the prime ideal theorem, and the Riemann zeta function as a special case of the Dedekind zeta function. From my \emph{Handbuch der Lehre von der Verteilung der Primzahlen} (Leipzig and Berlin, Teubner, 1909) I cite only proofs of more recent lemmas in pure function theory that can be read independently of the rest of that book.

\Pg{V}Thus any student in their first few semesters can read my first part, and any student in the middle semesters my second part, provided they have already learned the algebraic material just mentioned and (for my second part) know, say, the material in a few sections of Mr. Knopp's two little Göschen volumes on function theory.

I am very grateful to Privatdozent Dr. Bernays in Zurich, Dr. Kober in Beuthen, Prof. Dr. Lichtenstein in Berlin, Director Dr. Ziegel in Berlin, and Mrs. Müller in Göttingen for helping me correct the proofs.

Göttingen, June 11, 1917.

{\raggedleft Edmund Landau.\par}

\KOpening{P1}{1}{\Pg{1}Part One.}{Elementary ideal theory.}{Part One. Elementary ideal theory}

\setcounter{footnote}{0}\PaperStart{2}{§ 1. On polynomials}
\SecTitle{§~1.}{On \Example{35}polynomials.}

\AtKey{\Here-th-d-1}\textbf{Definition 1:} \emph{In what follows, a polynomial means a \Example{19}rational integral function of one variable $x$ with rational coefficients.}

\AtKey{\Here-th-d-2}\textbf{Definition 2:} \emph{If a polynomial is not identically $0$, so that it is of the form}
\[f(x) = a_n x^n + a_{n-1} x^{n-1} + \cdots + a_0,\]
\emph{where $a_n \gtrless 0$, then $n$ is called the degree of this polynomial.}

\AtKey{\Here-th-t-1}\textbf{Theorem 1:} \emph{The product of a polynomial of degree $n_1$ and a polynomial of degree $n_2$ is a polynomial of degree $(n_1 + n_2)$.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-d-3}\textbf{Definition 3:} \emph{If $f(x)$ and $g(x)$ are polynomials, with $f(x)$ not identically $0$, then $g(x)$ is called divisible by $f(x)$ if $g(x)$ is the product of $f(x)$ and some rational integral function (which eo ipso has rational coefficients). Notation:}
\[f(x) \mid g(x).\]

\AtKey{\Here-th-t-2}\textbf{Theorem 2:} \emph{If $f(x) \mid g(x)$ and $g(x) \mid f(x)$, then $f(x) = cg(x)$, where $c$ is a rational number.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-1}{1}, $f(x)$ has the same degree as $g(x)$.

\AtKey{\Here-th-t-3}\textbf{Theorem 3:} \emph{Let $f(x)$ and $g(x)$ be two polynomials, neither identically $0$. Then there is a polynomial $h(x)$ such that, first,}
\FA{0-1}\[h(x) \mid f(x), \quad h(x) \mid g(x) \tag{1}\]
\emph{holds; second, for a suitable choice of two polynomials $F(x)$, $G(x)$,}
\FA{0-2}\[h(x) = F(x) f(x) + G(x) g(x). \tag{2}\]

\textbf{Proof:} Among all polynomials $h(x)$ of the form \FR{0-2}{(2)} that are not identically zero I choose one of least possible degree. I claim it satisfies \FR{0-1}{(1)}. For if, for example, $f(x)$ were not divisible by $h(x)$, then by ordinary division we would have
\[f(x) = q(x) h(x) + r(x),\]
\Pg{2}where $q(x)$ and $r(x)$ are polynomials and $r(x)$ has lower degree than $h(x)$; and we would have
\[\begin{aligned} r(x) &= f(x) - q(x) h(x) = f(x) - q(x) (F(x) f(x) + G(x) g(x)) \\ &= F_1(x) f(x) + G_1(x) g(x).\end{aligned}\]

\AtKey{\Here-th-t-4}\textbf{Theorem 4:} \emph{Let $f(x)$ and $g(x)$ be two polynomials, neither identically $0$. Then there is exactly one polynomial $d(x)$ with leading coefficient $1$ such that, first,}
\FA{0-3}\[d(x) \mid f(x), \quad d(x) \mid g(x) \tag{3}\]
\emph{holds; second, every $k(x)$ that satisfies}
\FA{0-4}\[k(x) \mid f(x), \quad k(x) \mid g(x) \tag{4}\]
\emph{also satisfies the condition}
\FA{0-5}\[k(x) \mid d(x). \tag{5}\]

\textbf{Proof:} 1. Among the $h(x)$ satisfying Theorem \Go{\Here-th-t-3}{3} there is one, $d(x)$, with leading coefficient $1$, since if $h(x)$ satisfies the conditions of Theorem \Go{\Here-th-t-3}{3}, so does $ch(x)$ for every rational $c \gtrless 0$. First, this $d(x)$ divides $f(x)$ and $g(x)$; second, \FR{0-5}{(5)} follows from \FR{0-4}{(4)} because
\FA{0-6}\[d(x) = F_2(x) f(x) + G_2(x) g(x). \tag{6}\]

2. If two polynomials $d_1(x)$, $d_2(x)$ satisfy the conditions of Theorem \Go{\Here-th-t-4}{4}, then since $d_1(x) \mid d_2(x)$, $d_2(x) \mid d_1(x)$, it follows by Theorem \Go{\Here-th-t-2}{2} that they differ only by a constant factor; and this is $1$, since $d_1(x)$ and $d_2(x)$ have leading coefficient $1$.

\AtKey{\Here-th-d-4}\textbf{Definition 4:} \emph{The $d(x)$ of Theorem \textup{\Go{\Here-th-t-4}{4}} is called the \Example{22}greatest common divisor of $f(x)$ and $g(x)$.}

\AtKey{\Here-th-d-5}\textbf{Definition 5:} \emph{If $d(x) = 1$, so that every common divisor of $f(x)$ and $g(x)$ is a constant, then $f(x)$ and $g(x)$ are called \Example{42}relatively prime.}

\AtKey{\Here-th-t-5}\textbf{Theorem 5:} \emph{A polynomial of degree zero is relatively prime to every polynomial that is not identically zero.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-6}\textbf{Theorem 6:} \emph{Let $f(x)$ and $g(x)$ be two polynomials, neither identically $0$. The equations $f(x) = 0$ and $g(x) = 0$ have no root in common if and only if $f(x)$ and $g(x)$ are relatively prime.}

\textbf{Proof:} 1. From $f(\xi) = 0$, $g(\xi) = 0$ it follows by \FR{0-6}{(6)} that $d(\xi) = 0$, so that $d(x)$ is not identically $1$.

2. If $d(x)$ is not identically $1$, and thus has positive degree, then by the fundamental theorem of algebra $d(x) = 0$ has a root $\xi$, which by \FR{0-3}{(3)} also satisfies the equations $f(x) = 0$, $g(x) = 0$.

\AtKey{\Here-th-d-6}\Pg{3}\textbf{Definition 6:} \emph{A polynomial $f(x)$ that is not identically $0$ is called reducible or \Example{28}irreducible according as there is or is not a decomposition}
\FA{0-7}\[f(x) = f_1(x) f_2(x) \tag{7}\]
\emph{into two polynomials of positive degree.}

\AtKey{\Here-th-t-7}\textbf{Theorem 7:} \emph{Every polynomial of degree $0$ or $1$ is irreducible.}

\textbf{Proof:} Follows from Theorem \Go{\Here-th-t-1}{1}.

\AtKey{\Here-th-t-8}\textbf{Theorem 8:} \emph{If $f(x)$ is irreducible, so is $cf(x)$ for rational $c \gtrless 0$.}

\textbf{Proof:} From $cf(x) = f_1(x) f_2(x)$ it follows that $f(x) = \frac{1}{c} f_1(x) f_2(x) = f_3(x) f_2(x)$, where $f_3$, $f_2$ have positive degree along with $f_1$, $f_2$.

\AtKey{\Here-th-t-9}\textbf{Theorem 9:} \emph{Let $f(x)$ be irreducible and $g(x)$ any polynomial. Suppose there is a root $\xi$ of the equation}
\FA{0-8}\[f(x) = 0 \tag{8}\]
\emph{such that}
\FA{0-9}\[g(\xi) = 0. \tag{9}\]
\emph{Then}
\FA{0-10}\[f(x) \mid g(x), \tag{10}\]
\emph{so for every root $\eta$ of \textup{\FR{0-8}{(8)}} we also have}
\[g(\eta) = 0.\]

\textbf{Proof:} 1. If $g(x)$ is identically $0$, then \FR{0-10}{(10)} of course holds.

2. If $g(x)$ is not identically $0$, consider the greatest common divisor $d(x)$ of $f(x)$ and $g(x)$. Since $d(x) \mid f(x)$ and $f(x)$ is irreducible, either $d(x) = 1$ or $d(x) = cf(x)$; the first is impossible by \FR{0-9}{(9)} and Theorem \Go{\Here-th-t-6}{6}; so $d(x) = cf(x)$, $cf(x) \mid g(x)$, $f(x) \mid g(x)$.

\AtKey{\Here-th-t-10}\textbf{Theorem 10:} \emph{An irreducible polynomial $f(x)$ has no root in common with any polynomial $g(x)$ of lower degree.}

\textbf{Proof:} Otherwise by Theorem \Go{\Here-th-t-9}{9} we would have $f(x) \mid g(x)$, contrary to Theorem \Go{\Here-th-t-1}{1}.

\AtKey{\Here-th-t-11}\textbf{Theorem 11:} \emph{An irreducible polynomial $f(x)$ has no multiple root.}

\textbf{Proof:} Otherwise $f(x)$ would have degree at least $2$ and would have a root in common with the polynomial $f'(x)$ of lower degree, contrary to Theorem \Go{\Here-th-t-10}{10}.

\setcounter{footnote}{0}\PaperStart{3}{§ 2. On algebraic numbers}
\SecTitle{§~2.}{On algebraic numbers.}

\AtKey{\Here-th-d-7}\textbf{Definition 7:} \emph{A complex number $\vartheta$ is called an algebraic number if there is at least one polynomial $f(x)$ that is not identically zero and for which}
\[f(\vartheta) = 0.\]

\AtKey{\Here-th-t-12}\textbf{Theorem 12:} \emph{Every algebraic number $\vartheta$ satisfies at least one equation}
\[g(\vartheta) = 0,\]
\Pg{4}\emph{where $g(x)$ is a polynomial with integer coefficients that is not identically zero.}

\textbf{Proof:} If the coefficients of the $f(x)$ in Definition \Go{\Here-th-d-7}{7} are not already all integers, let $r$ be the least common denominator of the nonzero coefficients; then we need only set $rf(x) = g(x)$.

\AtKey{\Here-th-t-13}\textbf{Theorem 13:} \emph{Every rational number $a$ is algebraic.}

\textbf{Proof:} Take $f(x) = x - a$.

\AtKey{\Here-th-t-14}\textbf{Theorem 14:} \emph{Every algebraic number $\vartheta$ satisfies at least one equation $f(x) = 0$, where $f(x)$ is irreducible.}

\textbf{Proof:} Among all polynomials that vanish for $x = \vartheta$, let $f(x)$ be one of least degree. I claim that this $f(x)$ is irreducible. Otherwise it would follow from \FR{0-7}{(7)}, where $f_1(x)$ and $f_2(x)$ have lower degree than $f(x)$, that $f_1(\vartheta) = 0$ or $f_2(\vartheta) = 0$.

\AtKey{\Here-th-t-15}\textbf{Theorem 15:} \emph{Every algebraic number $\vartheta$ satisfies exactly one equation $f(x) = 0$ in which $f(x)$ is irreducible and has leading coefficient $1$.}

\textbf{Proof:} By Theorems \Go{\Here-th-t-14}{14} and \Go{\Here-th-t-8}{8} there is at least one such $f(x)$. If $f(x)$ and $F(x)$ have this property, then by Theorem \Go{\Here-th-t-9}{9} both $f(x) \mid F(x)$ and $F(x) \mid f(x)$, so $f(x) = F(x)$.

\AtKey{\Here-th-d-8}\textbf{Definition 8:} \emph{If $\vartheta$ is an algebraic number, $f(x)$ the polynomial of Theorem \textup{\Go{\Here-th-t-15}{15}}, and $n$ its degree, we say: $\vartheta$ is an algebraic number of degree $n$, and the roots $\vartheta_1, \cdots, \vartheta_n$ of $f(x) = 0$ (one of which is $\vartheta$), distinct by Theorem \textup{\Go{\Here-th-t-11}{11}}, are called the algebraic numbers conjugate to $\vartheta$.}

\AtKey{\Here-th-t-16}\textbf{Theorem 16:} \emph{The numbers conjugate to an algebraic number $\vartheta$ of degree $n$ are also algebraic numbers of degree $n$.}

\textbf{Proof:} They belong to the same irreducible $f(x)$.

\AtKey{\Here-th-t-17}\textbf{Theorem 17:} \emph{If a polynomial $g(x)$ vanishes at an algebraic number, then $g(x)$ vanishes at the conjugate numbers.}

\textbf{Proof:} Follows from Theorem \Go{\Here-th-t-9}{9}.

\AtKey{\Here-th-d-9}\textbf{Definition 9:} \emph{$\vartheta$ is called an \Example{17}algebraic integer if there is a polynomial}
\[g(x) = x^m + b_{m-1} x^{m-1} + \cdots + b_0\]
\emph{with leading coefficient $1$ and all other coefficients integers, such that}
\[g(\vartheta) = 0.\]

\AtKey{\Here-th-t-18}\textbf{Theorem 18:} \emph{Every \Example{20}rational integer is also an algebraic integer; no other rational number is an algebraic integer.}

\textbf{Proof:} 1. If $a$ is a rational integer, it is a root of
\[g(x) = x - a = 0.\]

\Pg{5}2. If the nonzero rational number $\frac{q}{r}$ (with $q$, $r$ integers and relatively prime) is an algebraic integer, then from
\[\left(\frac{q}{r}\right)^m + b_{m-1}\left(\frac{q}{r}\right)^{m-1} + \cdots + b_0 = 0,\]
where the $b$ are rational integers, it follows that
\[q^m + b_{m-1}rq^{m-1} + \cdots + b_0r^m = 0,\]
so that $r$ divides $q^m$. Hence $r = \pm 1$, and $\frac{q}{r}$ is a rational integer.

\AtKey{\Here-th-d-10}\textbf{Definition 10:} \emph{From now on, integer is short for algebraic integer; rational integer means one of the usual $0, \pm 1, \pm 2, \cdots$.}

\AtKey{\Here-th-t-19}\textbf{Theorem 19:} \emph{The numbers conjugate to an integer are integers.}

\textbf{Proof:} Let $\vartheta$ satisfy the equation
\[g(x) = x^m + b_{m-1}x^{m-1} + \cdots + b_0 = 0\]
with rational integers $b$. By Theorem \Go{\Here-th-t-17}{17}, $g(x) = 0$ for the numbers conjugate to $\vartheta$.

\AtKey{\Here-th-t-20}\textbf{Theorem 20:} \emph{If $\vartheta$ is algebraic, there is a positive rational integer $r$ such that $r\vartheta$ is an integer.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-12}{12}, for a suitable choice of $m, c_m, \cdots, c_0$, we have
\[c_m\vartheta^m + \cdots + c_0 = 0,\]
where the $c$ are rational integers but $c_m \gtrless 0$. Hence
\[\begin{gathered} (c_m\vartheta)^m + c_{m-1}(c_m\vartheta)^{m-1} + c_{m-2}c_m(c_m\vartheta)^{m-2} + \cdots + c_0c_m^{m-1} = 0, \\ (|c_m|\vartheta)^m \pm c_{m-1}(|c_m|\vartheta)^{m-1} + \cdots \pm c_0c_m^{m-1} = 0,\end{gathered}\]
so that $|c_m|\vartheta$ is an integer.

\AtKey{\Here-th-t-21}\textbf{Theorem 21:} \emph{1. Let $\vartheta$ be a complex number. Suppose there is a rational integer $k \geq 1$ and there are $k$ complex numbers $\xi_1, \cdots, \xi_k$, not all zero, such that}
\FA{0-11}\[\left\{\begin{array}{l} \vartheta\xi_1 = a_{11}\xi_1 + \cdots + a_{1k}\xi_k, \\ \dots \\ \vartheta\xi_k = a_{k1}\xi_1 + \cdots + a_{kk}\xi_k,\end{array}\right. \tag{11}\]
\emph{where the $k^2$ coefficients $a$ are rational. Then $\vartheta$ is algebraic, of degree at most $k$.}

\emph{2. If the $k^2$ coefficients $a$ are in fact rational integers, then $\vartheta$ is an integer.}

\textbf{Proof:} Both assertions follow by treating \FR{0-11}{(11)} as $k$ homogeneous linear equations \Pg{6}in the unknowns $\xi_1, \cdots, \xi_k$, which are not all zero. For this reason \FR{0-11}{(11)} gives
\[0 = \begin{vmatrix} \vartheta - a_{11}, & -a_{12}, & \cdots, & -a_{1k} \\ \dots & \dots & \dots & \dots \\ -a_{k1}, & -a_{k2}, & \cdots, & \vartheta - a_{kk} \end{vmatrix} = \vartheta^k + c_{k-1}\vartheta^{k-1} + \cdots + c_0,\]
with 1. rational $c$, 2. rational integers $c$.

\AtKey{\Here-th-t-22}\textbf{Theorem 22:} \emph{Let $\alpha$ and $\beta$ be algebraic, or suppose in addition that both are integers. Then $\alpha + \beta$, $\alpha - \beta$, and $\alpha\beta$ are algebraic, and in the latter case are integers as well.}

\textbf{Proof:} By hypothesis $\alpha$ and $\beta$ satisfy equations
\[\begin{gathered} \alpha^n + a_{n-1}\alpha^{n-1} + \cdots + a_0 = 0, \\ \beta^m + b_{m-1}\beta^{m-1} + \cdots + b_0 = 0,\end{gathered}\]
where $n > 0$, $m > 0$ and the $a$, $b$ are rational or, in the integer case, rational integers. I set $k = nm$ and take, in any order,
\[\begin{gathered} \xi_1, \cdots, \xi_k = 1, \alpha, \cdots, \alpha^{n-1}; \beta, \alpha\beta, \cdots, \alpha^{n-1}\beta; \cdots; \beta^{m-1}, \\ \alpha\beta^{m-1}, \cdots, \alpha^{n-1}\beta^{m-1},\end{gathered}\]
or briefly
\[\xi = \alpha^N\beta^M, \qquad 0 \leq N < n, 0 \leq M < m.\]
Then for each of these $\xi$ we have
\[\alpha\xi = \alpha^{N+1}\beta^M = \left\{\begin{array}{ll} \text{some } \xi_j & \text{for } N < n - 1, \\ (-a_{n-1}\alpha^{n-1} - \cdots - a_0)\beta^M & \text{for } N = n - 1\end{array}\right.\]
and so in any case
\FA{0-12}\[\alpha\xi = c_1\xi_1 + \cdots + c_k\xi_k, \tag{12}\]
where the $c$ are rational or, in the integer case, rational integers. Likewise
\FA{0-13}\[\beta\xi = d_1\xi_1 + \cdots + d_k\xi_k, \tag{13}\]
where the $d$ are rational or, in the integer case, rational integers. Hence
\[(\alpha \pm \beta)\xi = e_1\xi_1 + \cdots + e_k\xi_k,\]
where the $e$ are rational or, in the integer case, rational integers. This holds for every $\xi = \xi_1, \cdots, \xi_k$. Thus by Theorem \Go{\Here-th-t-21}{21}, since one of the numbers $\xi$ is 1, so that they do not all vanish, both the number $\vartheta = \alpha + \beta$ and the number $\vartheta = \alpha - \beta$ are algebraic, or integers in the integer case.

Further, \FR{0-12}{(12)} gives
\[\alpha\beta\xi = c_1\beta\xi_1 + \cdots + c_k\beta\xi_k,\]
and hence by \FR{0-13}{(13)}
\[\begin{aligned} \alpha\beta\xi &= c_1(d_{11}\xi_1 + \cdots + d_{1k}\xi_k) + \cdots + c_k(d_{k1}\xi_1 + \cdots + d_{kk}\xi_k) \\ &= f_1\xi_1 + \cdots + f_k\xi_k,\end{aligned}\]
\Pg{7}where the $f$ are rational or, in the integer case, rational integers. So by Theorem \Go{\Here-th-t-21}{21}, $\alpha\beta$ is algebraic, or an integer in the integer case.

\AtKey{\Here-th-t-23}\textbf{Theorem 23:} \emph{Every rational integral function of several integers, with rational integer coefficients, is an integer.}

\textbf{Proof:} Follows from Theorem \Go{\Here-th-t-22}{22}.

\AtKey{\Here-th-t-24}\textbf{Theorem 24:} \emph{If $\vartheta$ is an integer, then all the coefficients of the irreducible $f(x)$ with leading coefficient 1 that has $\vartheta$ as a root by Theorem \Go{\Here-th-t-15}{15} are rational integers.}

\textbf{Proof:} Each of these coefficients, as an elementary symmetric function of the numbers conjugate to $\vartheta$, which are integers by Theorem \Go{\Here-th-t-19}{19}, satisfies the hypotheses of Theorem \Go{\Here-th-t-23}{23} and so is an integer by Theorem \Go{\Here-th-t-23}{23}. It is also rational, so by Theorem \Go{\Here-th-t-18}{18} it is a rational integer.

\AtKey{\Here-th-t-25}\textbf{Theorem 25:} \emph{If}
\[\mu^r + \alpha\mu^{r-1} + \beta\mu^{r-2} + \cdots + \varkappa\mu + \lambda = 0 \qquad (r > 0),\]
\emph{where $\alpha, \beta, \ldots, \varkappa, \lambda$ are integers, then $\mu$ is an integer.}

\textbf{Proof:} Let $\alpha, \beta, \ldots, \lambda$ satisfy the equations of positive degree
\[\begin{gathered} \alpha^n + a_{n-1}\alpha^{n-1} + \cdots + a_0 = 0, \\ \beta^m + b_{m-1}\beta^{m-1} + \cdots + b_0 = 0, \\ \dots \\ \lambda^q + l_{q-1}\lambda^{q-1} + \cdots + l_0 = 0\end{gathered}\]
with rational integers $a, b, \ldots, l$. I set $k = nm \ldots qr$ and take, in any order,
\[\xi_1, \ldots, \xi_k = \alpha^N\beta^M \ldots \lambda^Q\mu^R, \quad 0 \leq N < n, 0 \leq M < m, \ldots, 0 \leq R < r,\]
so that 1 certainly occurs among these numbers. Then for each of these $\xi$ we have
\[\mu\xi = \alpha^N\beta^M \ldots \lambda^Q\mu^{R+1},\]
so if $R < r - 1$, then $\mu\xi = \xi_j$; if $R = r - 1$, then
\FA{0-14}\[\begin{aligned} \mu\xi &= \alpha^N\beta^M \ldots \lambda^Q(-\alpha\mu^{r-1} - \cdots - \lambda) \\ &= -\alpha^{N+1}\beta^M \ldots \lambda^Q\mu^{r-1} - \cdots - \alpha^N\beta^M \ldots \lambda^{Q+1}.\end{aligned} \tag{14}\]
Here
\[\alpha^{N+1}\beta^M \ldots \lambda^Q\mu^{r-1} = \left\{\begin{array}{ll} \xi_j & \text{for } N < n - 1, \\ (-a_{n-1}\alpha^{n-1} - \cdots - a_0)\beta^M \ldots \lambda^Q\mu^{r-1} & \text{for } N = n - 1\end{array}\right.\]
and so in any case
\[\alpha^{N+1}\beta^M \ldots \lambda^Q\mu^{r-1} = c_1\xi_1 + \cdots + c_k\xi_k\]
with rational integers $c$; likewise every other term on the right side of \FR{0-14}{(14)} has this form. Hence in any case
\[\mu\xi = e_1\xi_1 + \cdots + e_k\xi_k\]
for every $\xi = \xi_1, \ldots, \xi_k$, so $\mu$ is an integer by Theorem \Go{\Here-th-t-21}{21}.

\AtKey{\Here-th-t-26}\Pg{8}\textbf{Theorem 26:} \emph{If $\delta_0, \ldots, \delta_r$ are integers, $\delta_r \neq 0$, $r \geq 1$, and $\mu$ is a root of}
\FA{0-15}\[f(x) = \delta_rx^r + \cdots + \delta_1x + \delta_0 = 0, \tag{15}\]
\emph{then $\delta_r\mu$ is an integer (even if $\mu$ is not an integer).}

\textbf{Proof:} We have
\[(\delta_r\mu)^r + \delta_{r-1}(\delta_r\mu)^{r-1} + \cdots + \delta_r^{r-2}\delta_1(\delta_r\mu)^1 + \delta_r^{r-1}\delta_0 = 0,\]
so $\delta_r\mu$ is an integer by Theorem \Go{\Here-th-t-25}{25}.

\AtKey{\Here-th-t-27}\textbf{Theorem 27:} \emph{Under the hypotheses of Theorem \Go{\Here-th-t-26}{26}, the rational integral function $\frac{f(x)}{x - \mu}$ has integer coefficients.}

\textbf{Proof:} For $r = 1$ the assertion is clear, since $f(x) = \delta_1(x - \mu)$. Assume it proved through $r - 1$. The function
\[f(x) - (x - \mu)\delta_rx^{r-1} = g(x)\]
has integer coefficients by Theorem \Go{\Here-th-t-26}{26}, and also has the root $\mu$. Further,
\[g(x) = \varepsilon_{r-1}x^{r-1} + \cdots + \varepsilon_0.\]
Hence
\[g(x) = (x - \mu)h(x),\]
where $h(x)$ has integer coefficients, so that
\[f(x) = (x - \mu)(\delta_rx^{r-1} + h(x)).\]

\AtKey{\Here-th-t-28}\textbf{Theorem 28:} \emph{If $\mu_1, \cdots, \mu_R$ $(1 \leq R \leq r)$ are arbitrarily chosen roots of \FR{0-15}{(15)}, no multiple root taken more often than its multiplicity, then $\delta_r\mu_1 \cdots \mu_R$ is an integer.}

\textbf{Proof:} From
\[f(x) = \delta_r(x - \mu_1) \cdots (x - \mu_R)(x - \mu_{R+1}) \cdots (x - \mu_r)\]
it follows by successive applications of Theorem \Go{\Here-th-t-27}{27} that
\[\frac{f(x)}{x - \mu_r}, \frac{f(x)}{(x - \mu_{r-1})(x - \mu_r)}, \cdots, \frac{f(x)}{(x - \mu_{R+1}) \cdots (x - \mu_r)} = \delta_r(x - \mu_1) \cdots (x - \mu_R)\]
have integer coefficients. But the constant term of the last function is $(-1)^R\delta_r\mu_1 \cdots \mu_R$.

\AtKey{\Here-th-d-11}\textbf{Definition 11:} \emph{Let $\alpha$ and $\beta$ be integers, with $\alpha \neq 0$. Then $\beta$ is called divisible by $\alpha$ if $\frac{\beta}{\alpha}$ is an integer\footnote{This includes the notion of divisibility for rational integers, and the different meaning of the notion and the symbol for polynomials will not occur again.}. Notation:}
\[\alpha \mid \beta.\]

\AtKey{\Here-th-t-29}\Pg{9}\textbf{Theorem 29:} \emph{From $\alpha \mid \beta_1, \cdots, \alpha \mid \beta_m$ it follows for arbitrary integers $\lambda_1, \cdots, \lambda_m$ that}
\[\alpha \mid \beta_1\lambda_1 + \cdots + \beta_m\lambda_m.\]

\textbf{Proof:} By Theorem \Go{\Here-th-t-23}{23}, $\frac{\beta_1}{\alpha}\lambda_1 + \cdots + \frac{\beta_m}{\alpha}\lambda_m$ is an integer.

\AtKey{\Here-th-t-30}\textbf{Theorem 30:} \emph{Let the $\alpha, \beta$ in}
\[\begin{aligned} g(x) &= \alpha_l x^l + \cdots + \alpha_0 \qquad (\alpha_l \neq 0), \\ h(x) &= \beta_m x^m + \cdots + \beta_0 \qquad (\beta_m \neq 0)\end{aligned}\]
\emph{be integers, and set}
\[g(x)h(x) = \gamma_{l+m}x^{l+m} + \cdots + \gamma_0,\]
\emph{so that the $\gamma$ are integers. If an integer $\nu$ divides all the $\gamma$, then for $0 \leq L \leq l$, $0 \leq M \leq m$ we have}
\[\nu \mid \alpha_L\beta_M.\]

\textbf{Proof:} For $l = 0$ the theorem is trivial, and likewise for $m = 0$. We may therefore assume $l > 0$, $m > 0$. Factoring into linear factors, we have
\[\begin{aligned} g(x) &= \alpha_l(x - \xi_1) \cdots (x - \xi_l), \\ h(x) &= \beta_m(x - \eta_1) \cdots (x - \eta_m),\end{aligned}\]
and so
\[\frac{g(x)h(x)}{\nu} = \frac{\alpha_l\beta_m}{\nu}(x - \xi_1) \cdots (x - \eta_m).\]
By hypothesis this function has integer coefficients; so by Theorem \Go{\Here-th-t-28}{28} every product
\[\frac{\alpha_l\beta_m}{\nu}\xi'\xi'' \cdots \eta'\eta'' \cdots\]
is an integer. On the other hand, the elementary symmetric functions give
\[\alpha_L = \pm \alpha_l \sum \xi'\xi'' \cdots, \beta_M = \pm \beta_m \sum \eta'\eta'' \cdots,\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{For $L = l$ or $M = m$, $\sum$ here of course means the value 1.} so each
\[\frac{\alpha_L\beta_M}{\nu} = \sum \pm \frac{\alpha_l\beta_m}{\nu}\xi'\xi'' \cdots \eta'\eta'' \cdots\]
is an integer, since every term on the right is one.

\setcounter{footnote}{0}\PaperStart{4}{§ 3. On algebraic number fields}
\SecTitle{§~3.}{On algebraic number fields.}

\AtKey{\Here-th-d-12}\textbf{Definition 12:} \emph{Let $\vartheta$ be an algebraic number. The set of all numbers $\alpha$ of the form}
\FA{0-16}\[\alpha = \frac{f_1(\vartheta)}{f_2(\vartheta)}, \tag{16}\]
\Pg{10}\emph{where $f_1(x)$, $f_2(x)$ are polynomials and $f_2(\vartheta) \neq 0$, is called the algebraic number field generated by $\vartheta$, or for short the number field, or shorter still the field $P(\vartheta)$.}

\AtKey{\Here-th-t-31}\textbf{Theorem 31:} \emph{If $\alpha_1$ and $\alpha_2$ are numbers of the field, then $\alpha_1 + \alpha_2$, $\alpha_1 - \alpha_2$, and $\alpha_1\alpha_2$ also belong to the field, and when $\alpha_2 \neq 0$, so does $\frac{\alpha_1}{\alpha_2}$.}

\textbf{Proof:}
\[\begin{aligned} \frac{f_1(\vartheta)}{f_2(\vartheta)} \pm \frac{f_3(\vartheta)}{f_4(\vartheta)} &= \frac{f_1(\vartheta)f_4(\vartheta) \pm f_2(\vartheta)f_3(\vartheta)}{f_2(\vartheta)f_4(\vartheta)} \qquad (f_2(\vartheta) \neq 0, f_4(\vartheta) \neq 0), \\ \frac{f_1(\vartheta)}{f_2(\vartheta)} \cdot \frac{f_3(\vartheta)}{f_4(\vartheta)} &= \frac{f_1(\vartheta)f_3(\vartheta)}{f_2(\vartheta)f_4(\vartheta)} \qquad (f_2(\vartheta) \neq 0, f_4(\vartheta) \neq 0), \\ \frac{f_1(\vartheta)}{f_2(\vartheta)} : \frac{f_3(\vartheta)}{f_4(\vartheta)} &= \frac{f_1(\vartheta)f_4(\vartheta)}{f_2(\vartheta)f_3(\vartheta)} \qquad (f_2(\vartheta) \neq 0, f_3(\vartheta) \neq 0, f_4(\vartheta) \neq 0).\end{aligned}\]

\AtKey{\Here-th-t-32}\textbf{Theorem 32:} \emph{If $\vartheta$ has degree $n$, then every number $\alpha$ of $P(\vartheta)$ can be put in the form}
\[\alpha = r(\vartheta),\]
\emph{where $r(x)$ is identically $0$ or is a polynomial of degree at most $(n - 1)$. And there is exactly one such $r(x)$.}

\emph{In other words: $\alpha$ can be represented in the form}
\[\alpha = c_0 + c_1\vartheta + \cdots + c_{n-1}\vartheta^{n-1}\]
\emph{with rational $c$, and in only one way.}

\textbf{Proof:} 1. By definition $\alpha$ is of the form \FR{0-16}{(16)}. Let $f(x)$ be the irreducible polynomial belonging to $\vartheta$ by Theorem \Go{\Here-th-t-15}{15}. Since $f_2(\vartheta) \neq 0$, $f(x)$ and $f_2(x)$ are relatively prime by Theorems \Go{\Here-th-t-6}{6} and \Go{\Here-th-t-9}{9}; so by \FR{0-6}{(6)}, for a suitable choice of two polynomials $F_2(x)$, $G_2(x)$, we have
\[\begin{gathered} 1 = F_2(x)f(x) + G_2(x)f_2(x), \\ 1 = F_2(\vartheta)f(\vartheta) + G_2(\vartheta)f_2(\vartheta) = G_2(\vartheta)f_2(\vartheta), \\ \frac{1}{f_2(\vartheta)} = G_2(\vartheta), \\ \alpha = f_1(\vartheta)G_2(\vartheta) = F(\vartheta),\end{gathered}\]
where $F(x)$ is a polynomial. Divide $F(x)$ by $f(x)$:
\[F(x) = q(x)f(x) + r(x),\]
where $r(x)$ is identically $0$ or has degree less than $n$. Then
\[\alpha = q(\vartheta)f(\vartheta) + r(\vartheta) = r(\vartheta).\]

2. This representation
\[\alpha = c_0 + c_1\vartheta + \cdots + c_{n-1}\vartheta^{n-1}\]
is unique; for from
\[\alpha = c_0 + c_1\vartheta + \cdots + c_{n-1}\vartheta^{n-1} = d_0 + d_1\vartheta + \cdots + d_{n-1}\vartheta^{n-1}\]
\Pg{11}(with rational $c$, $d$) it follows that
\[(c_0 - d_0) + \cdots + (c_{n-1} - d_{n-1})\vartheta^{n-1} = 0,\]
and hence by Theorem \Go{\Here-th-t-10}{10}
\[c_0 = d_0, \cdots, c_{n-1} = d_{n-1}.\]

\AtKey{\Here-th-t-33}\textbf{Theorem 33:} \emph{Let $\vartheta$ have degree $n$, and let $\alpha$ be any number of $P(\vartheta)$. Then $\alpha$ is algebraic of degree $k$, where $k$ is a divisor of $n$. Here $k$ is the number of distinct values among the numbers}
\FA{0-17}\[r(\vartheta_1), \cdots, r(\vartheta_n), \tag{17}\]
\emph{where $r(x)$ has the meaning given in Theorem \Go{\Here-th-t-32}{32} and $\vartheta_1, \cdots, \vartheta_n$ are the numbers conjugate to $\vartheta$. Further, each distinct value among the numbers \FR{0-17}{(17)} occurs equally often in the list, namely $\frac{n}{k}$ times. Finally, the distinct values among the numbers \FR{0-17}{(17)} are the numbers conjugate to $\alpha$.}

\textbf{Proof:} 1. The polynomial
\[g(x) = \prod\limits_{m=1}^{n}(x - r(\vartheta_m))\]
has rational coefficients by the theorem on symmetric functions. $\alpha$ is a root of this polynomial $g(x)$, so is an algebraic number of degree $k \leq n$.

2. Let $h(x)$ be the irreducible polynomial belonging to $\alpha$ by Theorem \Go{\Here-th-t-15}{15}. Then $h(x)$ has degree $k$ and
\FA{0-18}\[h(r(\vartheta)) = 0. \tag{18}\]
So by Theorem \Go{\Here-th-t-17}{17} the polynomial $h(r(x))$ vanishes for $x = \vartheta_1, \cdots, x = \vartheta_n$.\Sic{1}

a) If the numbers \FR{0-17}{(17)} are distinct, then $g(x) = h(x)$,\Sic{2} $k = n$, and the proof is complete.

b) Otherwise $g(x)$ is reducible by Theorem \Go{\Here-th-t-11}{11}, $k < n$, and the polynomial $g(x)$ is divisible by $h(x)$. Let $(h(x))^q$ be the highest power of $h(x)$ that divides $g(x)$:
\[g(x) = (h(x))^q G(x).\]
Then the polynomial $G(x)$ --- whose leading coefficient is $1$ --- must be $1$; for otherwise it would have a root $\xi$ satisfying $g(x) = 0$, and thus by \FR{0-18}{(18)} satisfying $h(x) = 0$, so that by Theorem \Go{\Here-th-t-9}{9} $G(x)$ would be divisible by $h(x)$, and hence $g(x)$ by $(h(x))^{q+1}$. But from
\[g(x) = (h(x))^q\]
it follows that $n = qk$, and the whole assertion follows.

\AtKey{\Here-th-t-34}\Pg{12}\textbf{Theorem 34:} \emph{If $\alpha = R(\vartheta)$, where $R(x)$ is a polynomial of arbitrary degree or is identically $0$, then, if $r(x)$ is the polynomial of Theorem \Go{\Here-th-t-32}{32},}
\[R(\vartheta_1) = r(\vartheta_1), \cdots, R(\vartheta_n) = r(\vartheta_n),\]
\emph{so the list of numbers}
\[R(\vartheta_1), \cdots, R(\vartheta_n)\]
\emph{is identical with \FR{0-17}{(17)}, including the order.}

\textbf{Proof:} Let $f(x)$ be the irreducible polynomial belonging to $\vartheta$, and $g(x) = R(x) - r(x)$; from $g(\vartheta) = 0$ it follows by Theorem \Go{\Here-th-t-9}{9} that
\[g(\vartheta_1) = 0, \cdots, g(\vartheta_n) = 0.\]

\AtKey{\Here-th-t-35}\textbf{Theorem 35:} \emph{If $\vartheta$ and $\Theta$ are algebraic numbers and $P(\vartheta) = P(\Theta)$, then $\vartheta$ and $\Theta$ have the same degree.}

\textbf{Proof:} Let $\vartheta$ have degree $n$ and $\Theta$ degree $m$. By Theorem \Go{\Here-th-t-33}{33}, since $\Theta$ belongs to $P(\vartheta)$, we have $m \leq n$. Likewise $n \leq m$, so $n = m$.

\AtKey{\Here-th-d-13}\textbf{Definition 13:} \emph{The degree of an algebraic number field is the degree $n$, uniquely determined by Theorem \Go{\Here-th-t-35}{35}, of any number $\vartheta$ that generates the field.}

\AtKey{\Here-th-t-36}\textbf{Theorem 36:} \emph{There is only one field of degree one, the field $P(1)$ of rational numbers.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-37}\textbf{Theorem 37:} \emph{Let $\alpha$ be a number of an algebraic field of degree $n$. Then the collection of numbers \FR{0-17}{(17)}, each counted with its multiplicity, is independent of the $\vartheta$ that generates the field.}

\textbf{Proof:} For by Theorem \Go{\Here-th-t-33}{33} the numbers \FR{0-17}{(17)} are the numbers conjugate to $\alpha$, each occurring $\frac{n}{k}$ times, where $k$ is the degree of $\alpha$ and $n$ that of $\vartheta$; and by Theorem \Go{\Here-th-t-35}{35}, $n$ is independent of $\vartheta$.

\AtKey{\Here-th-d-14}\textbf{Definition 14:} \emph{Let $\alpha$ be a number of an algebraic field of degree $n$. We write $N(\alpha)$, or $N\alpha$ for short (\Example{33}norm of $\alpha$), and $S(\alpha)$, or $S\alpha$ for short (trace of $\alpha$), for the numbers that by Theorem \Go{\Here-th-t-37}{37} depend only on $\alpha$ and the field:}
\[\begin{aligned} N(\alpha) &= r(\vartheta_1) \cdot r(\vartheta_2) \cdots r(\vartheta_n), \\ S(\alpha) &= r(\vartheta_1) + r(\vartheta_2) + \cdots + r(\vartheta_n).\end{aligned}\]

\AtKey{\Here-th-t-38}\textbf{Theorem 38:} \emph{$N(\alpha)$ and $S(\alpha)$ are rational; if $\alpha$ is an integer, then $N(\alpha)$ and $S(\alpha)$ are rational integers.}

\textbf{Proof:} $N(\alpha)$ is the $\frac{n}{k}$th power of the product of all the numbers conjugate to $\alpha$, and $S(\alpha)$ is $\frac{n}{k}$ times their sum. But this product and this sum, as elementary symmetric functions, are rational, or (when $\alpha$ is an integer) rational integers.

\AtKey{\Here-th-d-15}\Pg{13}\textbf{Definition 15:} \emph{Let $\alpha_1, \cdots, \alpha_n$ be numbers of the field $P(\vartheta)$ of degree $n$, with $\alpha_k = r_k(\vartheta)$. Then}
\[\Delta(\alpha_1, \cdots, \alpha_n) = \begin{vmatrix} r_1(\vartheta_1) & r_1(\vartheta_2) & \cdots & r_1(\vartheta_n) \\ r_2(\vartheta_1) & r_2(\vartheta_2) & \cdots & r_2(\vartheta_n) \\ \dots & \dots & \dots & \dots \\ r_n(\vartheta_1) & r_n(\vartheta_2) & \cdots & r_n(\vartheta_n) \end{vmatrix}^2 = |r_k(\vartheta_l)|^2\]
\emph{is called the discriminant of the $n$ numbers.}

\AtKey{\Here-th-t-39}\textbf{Theorem 39:} \emph{$\Delta(\alpha_1, \cdots, \alpha_n)$ is independent of the order of the numbers $\alpha_1, \cdots, \alpha_n$ and independent of the order of the numbers $\vartheta_1, \cdots, \vartheta_n$. Further, $\Delta(\alpha_1, \cdots, \alpha_n)$ is independent of $\vartheta$. Finally, $\Delta(\alpha_1, \cdots, \alpha_n)$ is rational, and if $\alpha_1, \cdots, \alpha_n$ are integers, it is a rational integer.}

\textbf{Proof:} 1. A permutation of the $\alpha_k$ merely permutes the rows of the determinant $|r_k(\vartheta_l)|$, so the square $\Delta$ of the determinant remains unchanged.

2. A permutation of the $\vartheta_l$ merely permutes the columns of this determinant, and so does not change $\Delta$.

3. By the multiplication theorem for determinants (row times row),
\FA{0-19}\[\Delta(\alpha_1, \cdots, \alpha_n) = |r_k(\vartheta_l)| \, |r_k(\vartheta_l)| = |\sum\limits_{m} r_k(\vartheta_m) r_l(\vartheta_m)| = |S(\alpha_k \alpha_l)|, \tag{19}\]
for $\alpha_k \alpha_l = r_k(\vartheta) r_l(\vartheta)$, and $r_k(x) r_l(x)$ is an $R(x)$ for $\alpha_k \alpha_l$ in the sense of Theorem \Go{\Here-th-t-34}{34}. But $S(\alpha_k \alpha_l)$ is independent of $\vartheta$, so $\Delta$ is too.

4. By Theorem \Go{\Here-th-t-38}{38}, $S(\alpha_k \alpha_l)$ is rational and, for integers $\alpha$, a rational integer; so the same holds for $\Delta$.

\AtKey{\Here-th-t-40}\textbf{Theorem 40:} \emph{Let $\beta_1, \cdots, \beta_n$ be any $n$ numbers of the field, let the $n^2$ numbers $c_{kl}$ $(k = 1, \cdots, n;\ l = 1, \cdots, n)$ be rational, and for $1 \leq k \leq n$ set}
\[\alpha_k = \sum\limits_{l} c_{kl} \beta_l.\]
\emph{Then}
\FA{0-20}\[\Delta(\alpha_1, \cdots, \alpha_n) = |c_{kl}|^2 \, \Delta(\beta_1, \cdots, \beta_n). \tag{20}\]

\textbf{Proof:} For $1 \leq l \leq n$ let
\[\beta_l = r_l(\vartheta)\]
in the sense of Theorem \Go{\Here-th-t-32}{32}, so that
\[\alpha_k = \sum\limits_{l} c_{kl} r_l(\vartheta) = q_k(\vartheta).\]
Then by the multiplication theorem
\[|q_k(\vartheta_l)| = |\sum\limits_{m} c_{km} r_m(\vartheta_l)| = |c_{kl}| \, |r_k(\vartheta_l)|,\]
which gives \FR{0-20}{(20)} on squaring.

\AtKey{\Here-th-t-41}\Pg{14}\textbf{Theorem 41:} \emph{If $\vartheta$ generates the field, then}
\[\Delta(1, \vartheta, \cdots, \vartheta^{n-1}) \neq 0.\]

\textbf{Proof:} As is well known, when $n > 1$ (otherwise the determinant is $1$), we have
\[\begin{vmatrix} 1 & 1 & \cdots & 1 \\ \vartheta_1 & \vartheta_2 & \cdots & \vartheta_n \\ \dots & \dots & \dots & \dots \\ \vartheta_1^{n-1} & \vartheta_2^{n-1} & \cdots & \vartheta_n^{n-1} \end{vmatrix} = \prod\limits_{1 \leq k < l \leq n} (\vartheta_l - \vartheta_k),\]
and hence it is $\neq 0$; on the other hand, $\Delta(1, \cdots, \vartheta^{n-1})$ is the square of this determinant.

\AtKey{\Here-th-d-16}\textbf{Definition 16:} \emph{$q$ complex numbers $\xi_1, \cdots, \xi_q$ are called linearly independent if every equation}
\[a_1 \xi_1 + \cdots + a_q \xi_q = 0\]
\emph{with rational $a$ implies}
\[a_1 = \cdots = a_q = 0.\]

\AtKey{\Here-th-t-42}\textbf{Theorem 42:} \emph{$\Delta(\alpha_1, \cdots, \alpha_n)$ is $\neq 0$ if and only if $\alpha_1, \cdots, \alpha_n$ are linearly independent. Further, the sign of $\Delta(\alpha_1, \cdots, \alpha_n)$ is the same for all systems of linearly independent $\alpha$, and is thus determined by the field.}

\textbf{Proof:} If, by Theorem \Go{\Here-th-t-32}{32}, for $1 \leq k \leq n$ we write
\[\alpha_k = r_k(\vartheta) = \sum\limits_{l=1}^{n} c_{kl} \vartheta^{l-1},\]
where the $c$ are rational, Theorem \Go{\Here-th-t-40}{40} gives
\[\Delta(\alpha_1, \cdots, \alpha_n) = |c_{kl}|^2 \, \Delta(1, \cdots, \vartheta^{n-1}).\]
So by Theorem \Go{\Here-th-t-41}{41}, $\Delta(\alpha_1, \cdots, \alpha_n)$ vanishes if and only if $|c_{kl}| = 0$, and for $|c_{kl}| \gtrless 0$ its sign is independent of the system $\alpha_1, \cdots, \alpha_n$.

On the other hand, an equation
\[\sum\limits_{k=1}^{n} a_k \alpha_k = 0\]
with rational $a$ holds, because of
\[\sum\limits_{k=1}^{n} a_k \alpha_k = \sum\limits_{l=1}^{n} \vartheta^{l-1} \sum\limits_{k=1}^{n} c_{kl} a_k\]
\Pg{15}and Theorem \Go{\Here-th-t-10}{10}, if and only if the system of equations
\[\sum\limits_{k=1}^{n} c_{kl} a_k = 0 \qquad (1 \leq l \leq n)\]
holds; and this system, as is well known, has a solution in rational $a_k$ not all zero when $|c_{kl}| = 0$, and only then.

\AtKey{\Here-th-t-43}\textbf{Theorem 43:} \emph{If $\omega_1, \cdots, \omega_n$ are linearly independent numbers of the field, then every number $\alpha$ of the field is of the form}
\FA{0-21}\[\alpha = b_1 \omega_1 + \cdots + b_n \omega_n, \tag{21}\]
\emph{where the $b$ are rational, and these $b$ are uniquely determined.}

\textbf{Proof:} 1. The $n + 1$ numbers $\omega_1, \cdots, \omega_n, \alpha$ are linearly dependent; for any $n + 1$ numbers $\beta_1, \beta_2, \cdots, \beta_{n+1}$ of the field are linearly dependent, because for
\[\begin{gathered} \sum\limits_{k=1}^{n+1} c_k \beta_k = 0, \\ \beta_k = \sum\limits_{l=1}^{n} d_{kl} \vartheta^{l-1} \qquad (1 \leq k \leq n + 1)\end{gathered}\]
the corresponding system
\[\sum\limits_{k=1}^{n+1} d_{kl} c_k = 0 \qquad (1 \leq l \leq n)\]
of $n$ linear equations in $n + 1$ unknowns has a solution in rational $c_k$ not all zero. But from
\[c_1 \omega_1 + \cdots + c_n \omega_n + c_{n+1} \alpha = 0\]
we get \FR{0-21}{(21)}, since $c_{n+1} \gtrless 0$ (for otherwise $\omega_1, \cdots, \omega_n$ would be linearly dependent).

2. Uniqueness follows from the hypothesis.

\AtKey{\Here-th-t-44}\textbf{Theorem 44:} \emph{There is a system of $n$ linearly independent integers $\omega_1, \cdots, \omega_n$ in the field such that, in the unique representation \FR{0-21}{(21)} given by Theorem \Go{\Here-th-t-43}{43} for every integer $\alpha$ of the field, the $b$ are rational integers; that is, such that the number $b_1 \omega_1 + \cdots + b_n \omega_n$ with rational $b$ is an integer if and only if the $b$ are rational integers.}

\textbf{Proof:} For every system of $n$ linearly independent integers $\omega_1, \cdots, \omega_n$ of the field (there is such a system by Theorem \Go{\Here-th-t-20}{20}), $|\Delta(\omega_1, \cdots, \omega_n)|$ is a positive rational integer by Theorems \Go{\Here-th-t-39}{39} and \Go{\Here-th-t-42}{42}. Choose $\omega_1, \cdots, \omega_n$ so that this positive $|\Delta(\omega_1, \cdots, \omega_n)|$ has the least possible value. I claim that $\omega_1, \cdots, \omega_n$ satisfy the conditions of the theorem. Otherwise there would be an integer
\[\alpha = b_1 \omega_1 + \cdots + b_n \omega_n\]
\Pg{16}in which the rational $b$ are not all integers. Without loss of generality, let $b_1$ not be an integer, so that $b_1 = g + r$, where $g$ is a rational integer, $r$ is rational, and $0 < r < 1$. Then
\[\Omega = \alpha - g \omega_1 = r \omega_1 + b_2 \omega_2 + \cdots + b_n \omega_n\]
is an integer. But the discriminant of the $n$ numbers $\Omega, \omega_2, \cdots, \omega_n$ is, by Theorem \Go{\Here-th-t-40}{40},
\[\begin{vmatrix} r & b_2 & b_3 & \cdots & b_n \\ 0 & 1 & 0 & \cdots & 0 \\ \dots & \dots & \dots & \dots & \dots \\ 0 & 0 & 0 & \cdots & 1 \end{vmatrix}^2 \Delta(\omega_1, \cdots, \omega_n) = r^2 \, \Delta(\omega_1, \cdots, \omega_n);\]
so we would have
\[0 < |\Delta(\Omega, \omega_2, \cdots, \omega_n)| < |\Delta(\omega_1, \omega_2, \cdots, \omega_n)|,\]
contrary to the choice of the minimum.

\AtKey{\Here-th-d-17}\textbf{Definition 17:} \emph{Every system $\omega_1, \cdots, \omega_n$ of Theorem \Go{\Here-th-t-44}{44} is called a \Example{7}basis of the field.}

\AtKey{\Here-th-t-45}\textbf{Theorem 45:} \emph{$\Delta(\omega_1, \cdots, \omega_n)$ has the same value for every basis.}

\textbf{Proof:} Let $\omega_1, \cdots, \omega_n$ and $\Omega_1, \cdots, \Omega_n$ be two bases. By \FR{0-20}{(20)} and Theorem \Go{\Here-th-t-42}{42}, each of the rational integers $\Delta(\omega_1, \cdots, \omega_n)$, $\Delta(\Omega_1, \cdots, \Omega_n)$ is divisible by the other, and they have the same sign.

\AtKey{\Here-th-d-18}\textbf{Definition 18:} \emph{The rational integer $\Delta = \Delta(\omega_1, \cdots, \omega_n)$, which by Theorem \Go{\Here-th-t-45}{45} depends only on the field, is called the discriminant or \Example{24}fundamental number of the field.}

\AtKey{\Here-th-d-19}\textbf{Definition 19:} \emph{An integer $\varepsilon$ of the field is called a \Example{11}unit if $\frac{1}{\varepsilon}$ is an integer.}

\AtKey{\Here-th-t-46}\textbf{Theorem 46:} \emph{An integer $\varepsilon$ of the field is a unit if and only if $N(\varepsilon) = \pm 1$.}

\textbf{Proof:} 1. From $N(\varepsilon) = \pm 1$ it follows, if $\varepsilon^{(k)}$ is the corresponding number in $P(\vartheta^{(k)})$, that
\[\pm \varepsilon^{(1)} \cdots \varepsilon^{(n)} = 1.\]
But by Theorems \Go{\Here-th-t-19}{19} and \Go{\Here-th-t-33}{33} the left side is the product of $\varepsilon$ and an integer. So $\varepsilon$ is a unit.

2. If $\varepsilon$ is a unit, then
\[\varepsilon \alpha = 1,\]
where $\alpha$ is an integer of the field. It follows in $P(\vartheta^{(k)})$ that
\[\varepsilon^{(k)} \alpha^{(k)} = 1,\]
and hence by multiplying over $k$ that
\[N(\varepsilon) \cdot N(\alpha) = 1.\]
Here $1$ has been factored into two rational integers. So $N(\varepsilon) = \pm 1$.

\AtKey{\Here-th-t-47}\Pg{17}\textbf{Theorem 47:} \emph{If $\varepsilon$ is a unit of the field, so is $\frac{1}{\varepsilon}$.}

\textbf{Proof:} $\frac{1}{\varepsilon} \cdot \varepsilon = 1$.

\AtKey{\Here-th-t-48}\textbf{Theorem 48:} \emph{If $\varepsilon$ and $\eta$ are units of the field, then $\varepsilon\eta$ is one too.}

\textbf{Proof:} $\varepsilon\alpha = 1$, $\eta\beta = 1$, $\varepsilon\eta \cdot \alpha\beta = 1$.

\AtKey{\Here-th-t-49}\textbf{Theorem 49:} \emph{If $\varepsilon_1, \cdots, \varepsilon_r$ are units of the field and $a_1, \cdots, a_r$ are rational integers, then $\varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r}$ is a unit of the field.}

\textbf{Proof:} Follows from Theorems \Go{\Here-th-t-47}{47} and \Go{\Here-th-t-48}{48}.

\AtKey{\Here-th-d-20}\textbf{Definition 20:} \emph{A nonzero integer $\alpha$ of the field is called an associate of $\beta$ if $\frac{\beta}{\alpha} = \varepsilon$ is a unit of the field. (Eo ipso $\beta$ is then an integer, belongs to the field, and is $\neq 0$.)}

\AtKey{\Here-th-t-50}\textbf{Theorem 50:} \emph{Every integer $\alpha \neq 0$ of the field is an associate of itself.}

\textbf{Proof:} $\alpha = \alpha \cdot 1$.

\AtKey{\Here-th-t-51}\textbf{Theorem 51:} \emph{If $\alpha$ is an associate of $\beta$, then $\beta$ is an associate of $\alpha$.}

\textbf{Proof:} $\frac{\beta}{\alpha} = \varepsilon$, $\frac{\alpha}{\beta} = \frac{1}{\varepsilon}$, and Theorem \Go{\Here-th-t-47}{47}.

\AtKey{\Here-th-t-52}\textbf{Theorem 52:} \emph{If $\alpha$, $\beta$ are associates and so are $\beta$, $\gamma$, then $\alpha$, $\gamma$ are associates.}

\textbf{Proof:} $\beta = \alpha\varepsilon$, $\gamma = \beta\eta$, $\gamma = \alpha\varepsilon\eta$, and Theorem \Go{\Here-th-t-48}{48}.

\setcounter{footnote}{0}\PaperStart{5}{§ 4. On ideals}
\SecTitle{§~4.}{On ideals.}

\AtKey{\Here-th-d-21}\textbf{Definition 21:} \emph{From now on let a field $P(\vartheta)$ of degree $n$ be fixed. If $\alpha_1, \cdots, \alpha_q$ are fixed integers of the field, not all zero ($q \geq 1$), the set of numbers expressible in at least one way in the form}
\[\eta_1\alpha_1 + \cdots + \eta_q\alpha_q,\]
\emph{where the $\eta$ are integers of the field, is called an ideal. Eo ipso all numbers of the ideal are integers of the field. Notation}\footnote{There is probably no danger (when $q = 1$) of confusion with the function $[y]$, defined for real $y$ as the greatest integer $\leq y$.}\emph{:}
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q].\]

\AtKey{\Here-th-t-53}\textbf{Theorem 53:} \emph{If}
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\ \mathfrak{b} = [\beta_1, \cdots, \beta_r]\]
\emph{are two ideals, then}
\[\mathfrak{a} = \mathfrak{b}\]
\emph{if and only if every}
\FA{0-22}\[\alpha_Q = \sum\limits_{R=1}^{r} \eta_{QR}\beta_R \tag{22}\]
\Pg{18}\emph{and every}
\[\beta_R = \sum\limits_{Q=1}^{q} \lambda_{RQ}\alpha_Q\]
\emph{holds with integers $\eta$, $\lambda$ in the field.}

\textbf{Proof:} From \FR{0-22}{(22)} it follows that
\[\sum\limits_{Q=1}^{q} \eta_Q\alpha_Q = \sum\limits_{R=1}^{r} \beta_R \sum\limits_{Q=1}^{q} \eta_Q\eta_{QR} = \sum\limits_{R=1}^{r} \lambda_R\beta_R\]
\emph{with integers $\lambda$, and conversely.}

\AtKey{\Here-th-t-54}\textbf{Theorem 54:} \emph{The ideal $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$ does not change if the entries in the square brackets are put in any order, if entries that occur more than once are kept just once, and if zeros are omitted.}

\textbf{Proof:} Follows from the definition or Theorem \Go{\Here-th-t-53}{53}.

\AtKey{\Here-th-t-55}\textbf{Theorem 55:} \emph{If $\alpha$ and $\beta$ are numbers of the ideal $\mathfrak{a}$, so are $\alpha + \beta$ and $\alpha - \beta$.}

\textbf{Proof:} $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$,
\[\begin{gathered} \alpha = \sum\limits_{Q} \eta_Q\alpha_Q,\ \beta = \sum\limits_{Q} \lambda_Q\alpha_Q, \\ \alpha \pm \beta = \sum\limits_{Q} (\eta_Q \pm \lambda_Q)\alpha_Q.\end{gathered}\]

\AtKey{\Here-th-t-56}\textbf{Theorem 56:} \emph{If $\alpha$ is a number of the ideal $\mathfrak{a}$ and $\eta$ any integer of the field, then $\eta\alpha$ is a number of the ideal $\mathfrak{a}$.}

\textbf{Proof:}
\[\begin{aligned} \alpha &= \sum\limits_{Q} \eta_Q\alpha_Q, \\ \eta\alpha &= \sum\limits_{Q} \eta\eta_Q\alpha_Q = \sum\limits_{Q} \lambda_Q\alpha_Q.\end{aligned}\]

\AtKey{\Here-th-d-22}\textbf{Definition 22:} \emph{An ideal is called a \Example{25}principal ideal if it can be written in the form $[\alpha]$, that is, if it consists of the integers of the field divisible by a fixed integer $\neq 0$.}

\AtKey{\Here-th-t-57}\textbf{Theorem 57:} \emph{Two principal ideals $[\alpha]$ and $[\beta]$ are equal if and only if $\alpha$ and $\beta$ are associates.}

\textbf{Proof:} 1. From $[\alpha] = [\beta]$ it follows that $\beta$ is divisible by $\alpha$ and $\alpha$ is divisible by $\beta$: $\beta = \alpha\varepsilon$, $\alpha = \beta\eta$, $\beta = \beta\varepsilon\eta$, $1 = \varepsilon\eta$, and $\varepsilon$ is a unit.

2. From $\beta = \alpha\varepsilon$, with $\varepsilon$ a unit, it follows that $\beta$ is divisible by $\alpha$, that $\alpha$ is divisible by $\beta$, and hence that $[\alpha] = [\beta]$.

\AtKey{\Here-th-d-23}\textbf{Definition 23:} \emph{The principal ideal $[1]$, which consists of all integers of the field, is called the unit ideal and is denoted by $\mathfrak{o}$.}

\AtKey{\Here-th-t-58}\textbf{Theorem 58:} \emph{$[\alpha] = \mathfrak{o}$ if and only if $\alpha$ is a unit.}

\Pg{19}\textbf{Proof:} By Theorem \Go{\Here-th-t-57}{57}, $\alpha$ must be an associate of $1$, that is, $\alpha = 1 \cdot \varepsilon = \varepsilon$, where $\varepsilon$ is a unit.

\AtKey{\Here-th-t-59}\textbf{Theorem 59:} \emph{Let two ideals}
\FA{0-23}\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\ \mathfrak{b} = [\beta_1, \cdots, \beta_r] \tag{23}\]
\emph{be given. The ideal}
\FA{0-24}\[[\alpha_1\beta_1, \cdots, \alpha_q\beta_1, \alpha_1\beta_2, \cdots, \alpha_q\beta_2, \cdots, \alpha_q\beta_r], \tag{24}\]
\emph{which comprises all numbers of the form}
\[\sum\limits_{Q=1}^{q} \sum\limits_{R=1}^{r} \eta_{QR}\alpha_Q\beta_R,\]
\emph{is independent of the way the ideals $\mathfrak{a}$, $\mathfrak{b}$ are written in \FR{0-23}{(23)}.}

\textbf{Proof:} \FR{0-24}{(24)} is an ideal, since not all the $\alpha_Q\beta_R$ vanish. From
\[[\alpha_1, \cdots, \alpha_q] = [\gamma_1, \cdots, \gamma_u],\ [\beta_1, \cdots, \beta_r] = [\delta_1, \cdots, \delta_v]\]
it follows that
\[\alpha_Q\beta_R = \sum\limits_{U=1}^{u} \eta_U\gamma_U \cdot \sum\limits_{V=1}^{v} \lambda_V\delta_V = \sum\limits_{U=1}^{u} \sum\limits_{V=1}^{v} \mu_{UV}\gamma_U\delta_V\]
with integers $\mu$. Hence for reasons of symmetry Theorem \Go{\Here-th-t-53}{53} gives the assertion
\[[\cdots, \alpha_Q\beta_R, \cdots] = [\cdots, \gamma_U\delta_V, \cdots].\]

\AtKey{\Here-th-d-24}\textbf{Definition 24:} \emph{The ideal \FR{0-24}{(24)}, which by Theorem \Go{\Here-th-t-59}{59} depends only on $\mathfrak{a}$ and $\mathfrak{b}$, is called the product of $\mathfrak{a}$ and $\mathfrak{b}$. Notation:}
\[\mathfrak{a} \cdot \mathfrak{b} \text{ \emph{or} } \mathfrak{a}\mathfrak{b}.\]

\AtKey{\Here-th-t-60}\textbf{Theorem 60:} $\mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}$.

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-61}\textbf{Theorem 61:} $(\mathfrak{a}\mathfrak{b})\mathfrak{c} = \mathfrak{a}(\mathfrak{b}\mathfrak{c})$.

\textbf{Proof:} If
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\ \mathfrak{b} = [\beta_1, \cdots, \beta_r],\ \mathfrak{c} = [\gamma_1, \cdots, \gamma_u],\]
then both sides of the assertion clearly represent the ideal
\[[\cdots, \alpha_Q\beta_R\gamma_U, \cdots].\]

\AtKey{\Here-th-t-62}\textbf{Theorem 62:} \emph{The product of several ideals $\mathfrak{a}_1, \mathfrak{a}_2, \cdots, \mathfrak{a}_m$ is independent of the order of the factors and of the order of the successive multiplications. Notation:}
\[\mathfrak{a}_1\mathfrak{a}_2 \cdots \mathfrak{a}_m.\]

\textbf{Proof:} Follows from Theorems \Go{\Here-th-t-60}{60} and \Go{\Here-th-t-61}{61}.

\AtKey{\Here-th-d-25}\textbf{Definition 25:} \emph{For a positive rational integer $m$, let $\mathfrak{a}^m$ denote the product $\mathfrak{a}\mathfrak{a} \cdots \mathfrak{a}$ of $m$ factors. Further, let $\mathfrak{a}^0$ denote the unit ideal $\mathfrak{o}$.}

\AtKey{\Here-th-t-63}\Pg{20}\textbf{Theorem 63:}
\[\begin{gathered} \mathfrak{a}^m\mathfrak{a}^l = \mathfrak{a}^{m+l}, \\ (\mathfrak{a}^m)^l = \mathfrak{a}^{ml}, \\ (\mathfrak{a}\mathfrak{b})^m = \mathfrak{a}^m\mathfrak{b}^m,\end{gathered}\]
\emph{where $m \geq 0$, $l \geq 0$, and $\mathfrak{a}$ and $\mathfrak{b}$ are ideals.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-d-26}\textbf{Definition 26:} \emph{The ideal $\mathfrak{b}$ is divisible by the ideal $\mathfrak{a}$, $\mathfrak{a}$ divides $\mathfrak{b}$, $\mathfrak{a}$ is a divisor of $\mathfrak{b}$, if there is at least one ideal $\mathfrak{c}$ such that}
\[\mathfrak{b} = \mathfrak{a}\mathfrak{c}.\]
\emph{Notation:}
\[\mathfrak{a} \mid \mathfrak{b}.\]

\AtKey{\Here-th-t-64}\textbf{Theorem 64:} \emph{From $\mathfrak{a} \mid \mathfrak{b}$ and $\mathfrak{b} \mid \mathfrak{d}$ it follows that $\mathfrak{a} \mid \mathfrak{d}$.}

\textbf{Proof:} $\mathfrak{b} = \mathfrak{a}\mathfrak{c}$, $\mathfrak{d} = \mathfrak{b}\mathfrak{e}$, $\mathfrak{d} = \mathfrak{a} \cdot \mathfrak{c}\mathfrak{e}$.

\AtKey{\Here-th-t-65}\textbf{Theorem 65:} \emph{For every $\mathfrak{a}$ we have $\mathfrak{o} \mid \mathfrak{a}$ and $\mathfrak{a} \mid \mathfrak{a}$.}

\textbf{Proof:} For $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$ we have
\[\mathfrak{a}\mathfrak{o} = [\alpha_1, \cdots, \alpha_q][1] = [\alpha_1, \cdots, \alpha_q] = \mathfrak{a}.\]

\setcounter{footnote}{0}\PaperStart{6}{§ 5. On prime ideals}
\SecTitle{§~5.}{On prime ideals.}

\AtKey{\Here-th-d-27}\textbf{Definition 27:} \emph{An ideal different from $\mathfrak{o}$ that is divisible only by $\mathfrak{o}$ and itself is called a prime ideal.}\footnote{Whether there is such a thing need not be decided just now.}

\AtKey{\Here-th-d-28}\textbf{Definition 28:} \emph{Two ideals are called relatively prime if $\mathfrak{o}$ is the only ideal by which both are divisible.}\footnotemark[\value{footnote}]

\AtKey{\Here-th-t-66}\textbf{Theorem 66:} \emph{If $\mathfrak{p}$ is a prime ideal and $\mathfrak{a}$ an ideal, then either $\mathfrak{p} \mid \mathfrak{a}$ or $\mathfrak{p}$, $\mathfrak{a}$ are relatively prime.}

\textbf{Proof:} $\mathfrak{p}$ and $\mathfrak{a}$ can have only $\mathfrak{p}$ or $\mathfrak{o}$ as common divisors.

\AtKey{\Here-th-t-67}\textbf{Theorem 67:} \emph{A positive rational integer $a$ belongs to only finitely many ideals.}

\textbf{Proof:} Let $\omega_1, \cdots, \omega_n$ be a fixed basis of the field. Every integer of the field has the form
\[\alpha = g_1\omega_1 + \cdots + g_n\omega_n,\]
where the $g$ are rational integers. If we now divide the $g$ by $a$,
\[g_m = q_m a + k_m, \quad 0 \leq k_m < a \qquad (1 \leq m \leq n),\]
where the $q$, $k$ are rational integers, then
\[\alpha = \sum\limits_{m=1}^{n} (q_m a + k_m)\omega_m = a \sum\limits_{m=1}^{n} q_m\omega_m + \sum\limits_{m=1}^{n} k_m\omega_m = \gamma a + \beta,\]
\Pg{21}where $\gamma$ is an integer and, for fixed $a$, $\beta = \sum\limits_{m=1}^{n} k_m \omega_m$ has only a finite \Example{45}range of values.

Now if $a$ belongs to the ideal
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q],\]
apply the preceding argument to $\alpha = \alpha_1, \cdots, \alpha = \alpha_q$:
\[\mathfrak{a} = [\gamma_1 a + \beta_1, \cdots, \gamma_q a + \beta_q].\]
By Theorem \Go{\Here-th-t-53}{53}, since $a$ belongs to the ideal,
\[\mathfrak{a} = [\gamma_1 a + \beta_1, \cdots, \gamma_q a + \beta_q, a] = [\beta_1, \cdots, \beta_q, a].\]
If, by Theorem \Go{\Here-th-t-54}{54}, we write any repeated $\beta$ here only once, then on the right, for fixed $a$, we have an ideal from a finite set of ideals, by what was said above about $\beta$.

\AtKey{\Here-th-t-68}\textbf{Theorem 68:} \emph{For every ideal $\mathfrak{a}$ there is an ideal $\mathfrak{b}$ such that $\mathfrak{a}\mathfrak{b}$ is a principal ideal, specifically one of the form $[a]$, where $a$ is a positive rational integer.}

\textbf{Proof:} Write $\mathfrak{a} = [\alpha_l, \alpha_{l-1}, \cdots, \alpha_0]$, where $\alpha_l \neq 0$. As in Theorem \Go{\Here-th-t-30}{30}, assign to this ideal the function
\[g(x) = \alpha_l x^l + \cdots + \alpha_0,\]
and define a rational integral function $h(x)$ by
\[g(x)h(x) = \prod\limits_{q=1}^{n} (r_l(\vartheta_q)x^l + \cdots + r_0(\vartheta_q)),\]
where the $\vartheta_q$ are the numbers conjugate to $\vartheta$ and $\alpha_L = r_L(\vartheta)$ in the sense of Theorem \Go{\Here-th-t-32}{32}. The coefficients of $g(x)h(x)$ are rational by the theorem on symmetric functions; by Theorem \Go{\Here-th-t-23}{23} they are integers, since by Theorem \Go{\Here-th-t-33}{33} the $r_L(\vartheta_q)$ are conjugate to $\alpha_L$, and thus are integers by Theorem \Go{\Here-th-t-19}{19}. So
\[g(x)h(x) = c_{l+m}x^{l+m} + \cdots + c_0\]
with rational integers $c$. Thus by the division algorithm the coefficients $\beta$ of
\[h(x) = \beta_m x^m + \cdots + \beta_0\]
belong to the field $P(\vartheta)$, and by Theorem \Go{\Here-th-t-23}{23} they are integers, since the $r_L(\vartheta_q)$ are. Here $m = (n - 1)l$ and $\beta_m \neq 0$, since the $r_l(\vartheta_q)$ are conjugate to $\alpha_l$ and so are not $0$.

I now take $\mathfrak{b}$ to mean the ideal
\[\mathfrak{b} = [\beta_m, \cdots, \beta_0]\]
and claim that
\[\mathfrak{a}\mathfrak{b} = [a],\]
\Pg{22}where $a$ is the positive greatest common divisor of the rational integers $c_{l+m}, \cdots, c_0$. By Theorem \Go{\Here-th-t-53}{53} we need only show: first,
\[a = \sum\limits_{L=0}^{l} \sum\limits_{M=0}^{m} \eta_{LM} \alpha_L \beta_M,\]
and second,
\[\alpha_L \beta_M = \lambda_{LM} a \qquad (0 \leq L \leq l, 0 \leq M \leq m),\]
with integers $\eta$, $\lambda$ of the field.

The first follows from the familiar fact that
\[a = C_{l+m} c_{l+m} + \cdots + C_0 c_0\]
for a suitable choice of rational integers $C$, and that
\[c_N = \sum\limits_{L+M=N} \alpha_L \beta_M.\]
The second follows because, by Theorem \Go{\Here-th-t-30}{30} applied to $\nu = a$, $a$ divides all the $c$ and so all the $\alpha_L \beta_M$.

\AtKey{\Here-th-t-69}\textbf{Theorem 69:} \emph{If $\mathfrak{a}$ is an ideal and $\gamma \neq 0$ is an integer of the field, then $[\gamma]\mathfrak{a}$ is the set of integers of the field that are divisible by $\gamma$ and whose quotient by $\gamma$ belongs to the ideal $\mathfrak{a}$.}

\textbf{Proof:} From $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$ it follows that
\[[\gamma]\mathfrak{a} = [\gamma\alpha_1, \cdots, \gamma\alpha_q],\]
so the numbers of $[\gamma]\mathfrak{a}$ are exactly the numbers
\[\eta_1 \gamma \alpha_1 + \cdots + \eta_q \gamma \alpha_q = \gamma(\eta_1 \alpha_1 + \cdots + \eta_q \alpha_q) = \gamma\alpha,\]
where $\alpha$ belongs to $\mathfrak{a}$.

\AtKey{\Here-th-t-70}\textbf{Theorem 70:} \emph{From $[\gamma]\mathfrak{a} = [\gamma]\mathfrak{b}$ it follows that $\mathfrak{a} = \mathfrak{b}$.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-69}{69} the numbers of the ideal $[\gamma]\mathfrak{a}$ are the numbers of $\mathfrak{a}$ multiplied by $\gamma$, and the numbers of the ideal $[\gamma]\mathfrak{b}$ are the numbers of $\mathfrak{b}$ multiplied by $\gamma$.

\AtKey{\Here-th-t-71}\textbf{Theorem 71:} \emph{From}
\FA{0-25}\[\mathfrak{a}\mathfrak{c} = \mathfrak{a}\mathfrak{d} \tag{25}\]
\emph{it follows that}
\[\mathfrak{c} = \mathfrak{d}.\]

\emph{That is, if $\mathfrak{e}$ is divisible by $\mathfrak{a}$, then there is exactly one $\mathfrak{f}$ such that $\mathfrak{e} = \mathfrak{a}\mathfrak{f}$.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-68}{68} choose $\mathfrak{b}$ so that
\[\mathfrak{a}\mathfrak{b} = [a].\]
From \FR{0-25}{(25)} it follows that
\[\begin{gathered} \mathfrak{b}\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{a}\mathfrak{d}, \\ [a]\mathfrak{c} = [a]\mathfrak{d},\end{gathered}\]
\Pg{23}and hence by Theorem \Go{\Here-th-t-70}{70}
\[\mathfrak{c} = \mathfrak{d}.\]

\AtKey{\Here-th-t-72}\textbf{Theorem 72:} \emph{If $\mathfrak{a} \mid \mathfrak{e}$, then every number of $\mathfrak{e}$ is a number of $\mathfrak{a}$.}

\textbf{Proof:} From $\mathfrak{e} = \mathfrak{a}\mathfrak{c}$, $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$, $\mathfrak{c} = [\gamma_1, \cdots, \gamma_r]$ it follows that every number of $\mathfrak{e}$ has the form
\[\sum\limits_{Q, R} \eta_{QR} \alpha_Q \gamma_R = \sum\limits_{Q} \eta_Q \alpha_Q,\]
where the $\eta_{QR}$ and the $\eta_Q$ are integers.

\AtKey{\Here-th-t-73}\textbf{Theorem 73:} \emph{If every number of $\mathfrak{e}$ is a number of $\mathfrak{a}$, then $\mathfrak{a} \mid \mathfrak{e}$.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-68}{68} choose $\mathfrak{b}$ so that
\[\mathfrak{a}\mathfrak{b} = [a].\]
Every number of $\mathfrak{e}\mathfrak{b}$ is a number of $\mathfrak{a}\mathfrak{b}$, for by hypothesis\Sic{3} this follows from
\[\begin{gathered} \mathfrak{a} = [\alpha_1, \cdots, \alpha_q], \mathfrak{b} = [\beta_1, \cdots, \beta_r], \mathfrak{e} = [\varepsilon_1, \cdots, \varepsilon_u] \\ \varepsilon_U \beta_R = \sum\limits_{Q} \eta_{UQ} \alpha_Q \cdot \beta_R.\end{gathered}\]
So every number of $\mathfrak{e}\mathfrak{b}$ is divisible by $a$. If we set
\[\mathfrak{e}\mathfrak{b} = [\delta_1, \cdots, \delta_v],\]
then every $\delta$ is divisible by $a$, so with integers $\gamma_1, \cdots, \gamma_v$ we have
\[\mathfrak{e}\mathfrak{b} = [a\gamma_1, \cdots, a\gamma_v] = [a][\gamma_1, \cdots, \gamma_v] = \mathfrak{a}[\gamma_1, \cdots, \gamma_v]\mathfrak{b},\]
and hence by Theorem \Go{\Here-th-t-71}{71}
\[\begin{gathered} \mathfrak{e} = \mathfrak{a}[\gamma_1, \cdots, \gamma_v], \\ \mathfrak{a} \mid \mathfrak{e}.\end{gathered}\]

\AtKey{\Here-th-t-74}\textbf{Theorem 74:} \emph{From $\mathfrak{a} \mid \mathfrak{o}$ it follows that $\mathfrak{a} = \mathfrak{o}$.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-72}{72} every number of $\mathfrak{o}$, and thus every integer of the field, belongs to $\mathfrak{a}$.

\AtKey{\Here-th-t-75}\textbf{Theorem 75:} \emph{Every ideal $\mathfrak{a}$ has only finitely many divisors.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-68}{68} choose $\mathfrak{b}$ so that
\[\mathfrak{a}\mathfrak{b} = [a].\]
From $\mathfrak{c} \mid \mathfrak{a}$ it follows by Theorem \Go{\Here-th-t-64}{64} that $\mathfrak{c} \mid [a]$; hence by Theorem \Go{\Here-th-t-72}{72} $a$ belongs to $\mathfrak{c}$; so the assertion follows from Theorem \Go{\Here-th-t-67}{67}.

\AtKey{\Here-th-t-76}\textbf{Theorem 76:} \emph{If $\mathfrak{a} = \mathfrak{c}\mathfrak{d}$ and $\mathfrak{d} \neq \mathfrak{o}$, then $\mathfrak{c}$ has fewer divisors than $\mathfrak{a}$.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-64}{64} every divisor of $\mathfrak{c}$ is a divisor of $\mathfrak{a}$. Further, $\mathfrak{a}$ itself is a divisor of $\mathfrak{a}$, but not of $\mathfrak{c}$; for from $\mathfrak{a} \mid \mathfrak{c}$ it would follow that $\mathfrak{c} = \mathfrak{a}\mathfrak{e} = \mathfrak{c} \cdot \mathfrak{d}\mathfrak{e}$, $\mathfrak{c} \cdot \mathfrak{o} = \mathfrak{c} \cdot \mathfrak{d}\mathfrak{e}$, $\mathfrak{o} = \mathfrak{d}\mathfrak{e}$, $\mathfrak{d} \mid \mathfrak{o}$, $\mathfrak{d} = \mathfrak{o}$.

\AtKey{\Here-th-t-77}\textbf{Theorem 77:} \emph{Every ideal $\mathfrak{a} \neq \mathfrak{o}$ is divisible by a prime ideal. (So there is at least one prime ideal.)}

\Pg{24}\textbf{Proof:} Among all divisors of $\mathfrak{a}$ that are $\neq \mathfrak{o}$, let $\mathfrak{c}$ be one with the least number of divisors. Then $\mathfrak{c}$ is a prime ideal; for otherwise we would have $\mathfrak{c} = \mathfrak{d}\mathfrak{e}$, where $\mathfrak{d} \neq \mathfrak{o}$, $\mathfrak{e} \neq \mathfrak{o}$, so that $\mathfrak{e}$ would be a divisor of $\mathfrak{a}$ that is $\neq \mathfrak{o}$ and, by Theorem \Go{\Here-th-t-76}{76}, would have fewer divisors than $\mathfrak{c}$.

\AtKey{\Here-th-t-78}\textbf{Theorem 78:} \emph{Every ideal $\mathfrak{a} \neq \mathfrak{o}$ that is not itself a prime ideal can be represented as a product of two or more prime ideals.}

\textbf{Proof:} Let $\mathfrak{a}$ have $k$ divisors, where $k \geq 3$ by hypothesis. Assume the theorem proved through $k - 1$. By Theorem \Go{\Here-th-t-77}{77}, $\mathfrak{a} = \mathfrak{p}\mathfrak{b}$, where $\mathfrak{p}$ is a prime ideal, and $\mathfrak{b} \neq \mathfrak{o}$ and has at most $k - 1$ divisors by Theorem \Go{\Here-th-t-76}{76}. Thus $\mathfrak{b}$ is either a prime ideal or a product of prime ideals; so $\mathfrak{a}$ is a product of prime ideals.

\AtKey{\Here-th-t-79}\textbf{Theorem 79:} \emph{If $\mathfrak{a}, \mathfrak{b}$ are two ideals, there is one and only one ideal $\mathfrak{d}$ such that, first,}
\FA{0-26}\[\mathfrak{d} \mid \mathfrak{a}, \mathfrak{d} \mid \mathfrak{b} \tag{26}\]
\emph{holds; second,}
\FA{0-27}\[\mathfrak{e} \mid \mathfrak{a}, \mathfrak{e} \mid \mathfrak{b} \tag{27}\]
\emph{implies}
\FA{0-28}\[\mathfrak{e} \mid \mathfrak{d}. \tag{28}\]

\textbf{Proof:} 1. Let $\mathfrak{a} = [\alpha_1, \cdots, \alpha_q]$, $\mathfrak{b} = [\beta_1, \cdots, \beta_r]$. The ideal
\FA{0-29}\[\mathfrak{d} = [\alpha_1, \cdots, \alpha_q, \beta_1, \cdots, \beta_r] \tag{29}\]
has the desired properties. For, first, every number of $\mathfrak{a}$ is
\[\sum\limits_{Q=1}^{q} \eta_Q \alpha_Q = \sum\limits_{Q=1}^{q} \eta_Q \alpha_Q + \sum\limits_{R=1}^{r} 0 \cdot \beta_R,\]
so belongs to $\mathfrak{d}$, and likewise every number of $\mathfrak{b}$; hence \FR{0-26}{(26)} follows by Theorem \Go{\Here-th-t-73}{73}. Second, from \FR{0-27}{(27)} it follows that every $\sum\limits_{Q=1}^{q} \eta_Q \alpha_Q$ belongs to $\mathfrak{e}$, and so does every $\sum\limits_{R=1}^{r} \lambda_R \beta_R$, so by Theorem \Go{\Here-th-t-55}{55} every $\sum\limits_{Q=1}^{q} \eta_Q \alpha_Q + \sum\limits_{R=1}^{r} \lambda_R \beta_R$, that is, every number of $\mathfrak{d}$, belongs to $\mathfrak{e}$; hence \FR{0-28}{(28)} follows by Theorem \Go{\Here-th-t-73}{73}.

2. There is only one $\mathfrak{d}$ satisfying the conditions of the theorem, since if there are two, $\mathfrak{d}_1, \mathfrak{d}_2$, then from $\mathfrak{d}_1 \mid \mathfrak{d}_2$, $\mathfrak{d}_2 \mid \mathfrak{d}_1$ it follows that $\mathfrak{d}_1 = \mathfrak{f}\mathfrak{d}_2$, $\mathfrak{d}_2 = \mathfrak{g}\mathfrak{d}_1$, $\mathfrak{d}_1 = \mathfrak{f}\mathfrak{g}\mathfrak{d}_1$, $\mathfrak{o} = \mathfrak{f}\mathfrak{g}$, $\mathfrak{f} = \mathfrak{o}$, $\mathfrak{d}_1 = \mathfrak{d}_2$.

\AtKey{\Here-th-d-29}\textbf{Definition 29:} \emph{The $\mathfrak{d}$ of Theorem \Go{\Here-th-t-79}{79} is called the greatest common divisor of $\mathfrak{a}$ and $\mathfrak{b}$.}

\AtKey{\Here-th-t-80}\textbf{Theorem 80:} \emph{If $\mathfrak{a}$ and $\mathfrak{b}$ are relatively prime (Definition \Go{\Here-th-d-28}{28}), their greatest common divisor is $\mathfrak{o}$, and conversely.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-81}\Pg{25}\textbf{Theorem 81:} \emph{Let $\mathfrak{p}$ be a prime ideal. Suppose $\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$. Then $\mathfrak{p} \mid \mathfrak{a}$ or $\mathfrak{p} \mid \mathfrak{b}$, or both.}

\textbf{Proof:} Suppose $\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$ but $\mathfrak{p}$ does not divide $\mathfrak{a}$, so that by Theorem \Go{\Here-th-t-66}{66} it is relatively prime to $\mathfrak{a}$. The claim is then that $\mathfrak{p} \mid \mathfrak{b}$. By \FR{0-29}{(29)} and Theorem \Go{\Here-th-t-80}{80}, if we write
\[\mathfrak{a} = [\alpha_1, \cdots, \alpha_q], \mathfrak{p} = [\pi_1, \cdots, \pi_r],\]
then
\[\mathfrak{o} = [\alpha_1, \cdots, \alpha_q, \pi_1, \cdots, \pi_r].\]
Hence, since $1$ occurs in the ideal $\mathfrak{o}$,
\[1 = \sum\limits_{Q=1}^{q} \eta_Q \alpha_Q + \sum\limits_{R=1}^{r} \lambda_R \pi_R = \alpha + \pi,\]
where $\alpha$ belongs to $\mathfrak{a}$ and $\pi$ to $\mathfrak{p}$. Thus for every number $\beta$ of $\mathfrak{b} = [\beta_1, \cdots, \beta_u]$ we have
\[\beta = \alpha\beta + \pi\beta.\]
$\alpha\beta$ belongs to $\mathfrak{a}\mathfrak{b}$ (since each $\alpha_Q \beta_U$ belongs to $\mathfrak{a}\mathfrak{b}$), and hence to $\mathfrak{p}$ because $\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$; $\pi\beta$ belongs to $\mathfrak{p}$ by Theorem \Go{\Here-th-t-56}{56}; so $\beta$ belongs to $\mathfrak{p}$ by Theorem \Go{\Here-th-t-55}{55}. Hence by Theorem \Go{\Here-th-t-73}{73}, $\mathfrak{p} \mid \mathfrak{b}$.

\AtKey{\Here-th-t-82}\textbf{Theorem 82:} \emph{Let $\mathfrak{p}$ be a prime ideal. Suppose $\mathfrak{p} \mid \mathfrak{a}_1 \cdots \mathfrak{a}_m$. Then $\mathfrak{p}$ divides at least one of the ideals $\mathfrak{a}_1, \cdots, \mathfrak{a}_m$.}

\textbf{Proof:} Clear from Theorem \Go{\Here-th-t-81}{81}.

\AtKey{\Here-th-t-83}\textbf{Theorem 83:} \emph{Let $\mathfrak{p}$ be a prime ideal, and $\mathfrak{p}_1, \cdots, \mathfrak{p}_m$ also be prime ideals. Suppose $\mathfrak{p} \mid \mathfrak{p}_1 \cdots \mathfrak{p}_m$. Then $\mathfrak{p}$ equals at least one of the prime ideals $\mathfrak{p}_1, \cdots, \mathfrak{p}_m$.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-82}{82}, $\mathfrak{p}$ divides some $\mathfrak{p}_M$. $\mathfrak{p}_M$ has only the divisors $\mathfrak{o}$ and $\mathfrak{p}_M$; $\mathfrak{p}$ is not $\mathfrak{o}$, so it equals $\mathfrak{p}_M$.

\AtKey{\Here-th-t-84}\textbf{Theorem 84 (Main Theorem of Ideal Theory):} \emph{Every ideal $\mathfrak{a}$ other than $\mathfrak{o}$ can be represented, apart from the order of the factors, in only one way as a product of prime ideals.}

\textbf{Proof:} The assertion is that if
\FA{0-30}\[\mathfrak{p}_1 \cdots \mathfrak{p}_m = \mathfrak{q}_1 \cdots \mathfrak{q}_l, \tag{30}\]
where $m \geq 1$, $l \geq 1$, and the $\mathfrak{p}$ and the $\mathfrak{q}$ are prime ideals, then $m = l$, and apart from the order the $\mathfrak{p}$ are the same as the $\mathfrak{q}$ (so that identical factors must occur equally often on the two sides). Let the common value $\mathfrak{a}$ of the two sides of \FR{0-30}{(30)} have $k$ divisors; then $k \geq 2$. For $k = 2$, $\mathfrak{a}$ is a prime ideal, so $m = l = 1$, $\mathfrak{p}_1 = \mathfrak{q}_1$. Assume everything already proved through $k - 1$; then for $k \geq 3$ the argument is this: By Theorem \Go{\Here-th-t-83}{83}, $\mathfrak{q}_1$ equals some $\mathfrak{p}_M$. If $\mathfrak{b}$ is defined by $\mathfrak{a} = \mathfrak{p}_M \mathfrak{b} = \mathfrak{q}_1 \mathfrak{b}$, then by Theorem \Go{\Here-th-t-76}{76} $\mathfrak{b}$ has at most $k - 1$ divisors, and from
\[\mathfrak{b} = \mathfrak{p}_1 \cdots \mathfrak{p}_{M-1} \mathfrak{p}_{M+1} \cdots \mathfrak{p}_m = \mathfrak{q}_2 \cdots \mathfrak{q}_l\]
\Pg{26}it follows, first, that $m - 1 = l - 1$, so $m = l$; second, that apart from the order $\mathfrak{p}_1, \cdots, \mathfrak{p}_{M-1}, \allowbreak\mathfrak{p}_{M+1}, \cdots, \mathfrak{p}_m$ are the same as $\mathfrak{q}_2, \cdots, \mathfrak{q}_l$. Since $\mathfrak{p}_M = \mathfrak{q}_1$, this proves everything.

\AtKey{\Here-th-t-85}\textbf{Theorem 85:} \emph{Every ideal $\mathfrak{a} \neq \mathfrak{o}$ is uniquely of the form $\mathfrak{p}_1^{a_1} \mathfrak{p}_2^{a_2} \cdots \mathfrak{p}_r^{a_r}$, apart from the order of the prime ideal powers, where $r \geq 1$, the $\mathfrak{p}$ are distinct prime ideals, and the $a$ are positive rational integers.}

\textbf{Proof:} Follows immediately from Theorems \Go{\Here-th-t-78}{78} and \Go{\Here-th-t-84}{84}.

\setcounter{footnote}{0}\PaperStart{7}{§ 6. On the norms of ideals}
\SecTitle{§~6.}{On the norms of ideals.}

\AtKey{\Here-th-d-30}\textbf{Definition 30:} \emph{A number $\alpha$ is called divisible by the ideal $\mathfrak{a}$ if $\alpha$ is a number of the ideal (and thus certainly an integer of the field), that is, if either $\alpha = 0$ or $\mathfrak{a} \mid [\alpha]$. Notation:}
\[\mathfrak{a} \mid \alpha.\]

\AtKey{\Here-th-t-86}\textbf{Theorem 86:} \emph{If $\mathfrak{a}$ is a principal ideal $[\beta]$, then $\mathfrak{a} \mid \alpha$ if and only if $\beta \mid \alpha$ holds in the sense of Definition} \Go{\Here-th-d-11}{11}\emph{.}

\textbf{Proof:} If $\beta \mid \alpha$, then $\alpha$ belongs to $[\beta]$, and conversely.

\AtKey{\Here-th-d-31}\textbf{Definition 31:} \emph{An integer $\mu$ of the field is called congruent to the integer $\nu$ of the field modulo $\mathfrak{a}$ if}
\[\mathfrak{a} \mid \mu - \nu.\]
\emph{Notation:}
\[\mu \equiv \nu \pmod{\mathfrak{a}}.\]

\AtKey{\Here-th-t-87}\textbf{Theorem 87:} $\mu \equiv \mu \pmod{\mathfrak{a}}$.

\textbf{Proof:} $\mathfrak{a} \mid 0$.

\AtKey{\Here-th-t-88}\textbf{Theorem 88:} \emph{From $\mu \equiv \nu \pmod{\mathfrak{a}}$ it follows that $\nu \equiv \mu \pmod{\mathfrak{a}}$.}

\textbf{Proof:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid (-1)(\mu - \nu)$, $\mathfrak{a} \mid \nu - \mu$.

\AtKey{\Here-th-t-89}\textbf{Theorem 89:} \emph{From $\mu \equiv \nu \pmod{\mathfrak{a}}$ and $\nu \equiv \varrho \pmod{\mathfrak{a}}$ it follows that $\mu \equiv \varrho \pmod{\mathfrak{a}}$.}

\textbf{Proof:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid \nu - \varrho$, $\mathfrak{a} \mid (\mu - \nu) + (\nu - \varrho)$, $\mathfrak{a} \mid \mu - \varrho$.

\AtKey{\Here-th-t-90}\textbf{Theorem 90:} \emph{From $\mu \equiv \nu \pmod{\mathfrak{a}}$ and $\mathfrak{c} \mid \mathfrak{a}$ it follows that $\mu \equiv \nu \pmod{\mathfrak{c}}$.}

\textbf{Proof:} $\mu - \nu$ belongs to $\mathfrak{a}$, hence a fortiori to $\mathfrak{c}$.

\AtKey{\Here-th-t-91}\textbf{Theorem 91:} \emph{The number of classes of congruent numbers into which all integers of the field fall modulo an ideal $\mathfrak{a}$, by Theorems} \Go{\Here-th-t-87}{87}--\Go{\Here-th-t-89}{89}\emph{, is finite.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-68}{68} choose $\mathfrak{b}$ so that $\mathfrak{a}\mathfrak{b} = [a]$. From $\mu \equiv \nu \pmod{[a]}$ it follows by Theorem \Go{\Here-th-t-90}{90} that $\mu \equiv \nu \pmod{\mathfrak{a}}$. But the \Example{29}class number $\;\mathrm{mod}\;[a]$ is already finite; for in the proof of Theorem \Go{\Here-th-t-67}{67} it was established, in our present terms, that $\;\mathrm{mod}\;[a]$ every integer of the field is congruent to one of the $a^n$ numbers $\sum\limits_{m=1}^{n} k_m \omega_m$, $0 \leq k_m < a$. Hence the class number $\;\mathrm{mod}\;\mathfrak{a}$ is a fortiori finite.

\AtKey{\Here-th-d-32}\Pg{27}\textbf{Definition 32:} \emph{The class number, finite by Theorem} \Go{\Here-th-t-91}{91}\emph{, is called the norm of the ideal $\mathfrak{a}$. Notation:}
\[N(\mathfrak{a}), \text{\emph{ for short }} N\mathfrak{a}.\]

\AtKey{\Here-th-t-92}\textbf{Theorem 92:} \emph{From $\mu \equiv \nu \pmod{\mathfrak{a}}$ and $\varrho \equiv \sigma \pmod{\mathfrak{a}}$ it follows that}
\[\begin{gathered} \mu + \varrho \equiv \nu + \sigma \pmod{\mathfrak{a}}, \\ \mu - \varrho \equiv \nu - \sigma \pmod{\mathfrak{a}}.\end{gathered}\]

\textbf{Proof:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid \varrho - \sigma$, $\mathfrak{a} \mid (\mu - \nu) \pm (\varrho - \sigma)$, $\mathfrak{a} \mid (\mu \pm \varrho) - (\nu \pm \sigma)$.

\AtKey{\Here-th-t-93}\textbf{Theorem 93:} \emph{From $\mu \equiv \nu \pmod{\mathfrak{a}}$ it follows, if $\tau$ is an integer of the field, that $\mu\tau \equiv \nu\tau \pmod{\mathfrak{a}}$.}

\textbf{Proof:} $\mathfrak{a} \mid \mu - \nu$, $\mathfrak{a} \mid (\mu - \nu)\tau$, $\mathfrak{a} \mid \mu\tau - \nu\tau$.

\AtKey{\Here-th-t-94}\textbf{Theorem 94:} \emph{From $\mu \equiv \nu \pmod{\mathfrak{a}}$ and $\varrho \equiv \sigma \pmod{\mathfrak{a}}$ it follows that $\mu\varrho \equiv \nu\sigma \pmod{\mathfrak{a}}$.}

\textbf{Proof:} By the preceding theorem we have $\mu\varrho \equiv \nu\varrho$, $\nu\varrho \equiv \nu\sigma$, so $\mu\varrho \equiv \nu\sigma$ by Theorem \Go{\Here-th-t-89}{89}.

\AtKey{\Here-th-t-95}\textbf{Theorem 95:} \emph{We have $N\mathfrak{a} = 1$ when $\mathfrak{a} = \mathfrak{o}$, and only then.}

\textbf{Proof:} To say $N\mathfrak{a} = 1$ is to say that all integers of the field are congruent to one another, so each is $\equiv 0$, that is, belongs to $\mathfrak{a}$.

\AtKey{\Here-th-t-96}\textbf{Theorem 96:} \emph{$N(\mathfrak{a}\mathfrak{p}) = N\mathfrak{a} N\mathfrak{p}$ if $\mathfrak{p}$ is a prime ideal.}

\textbf{Proof:} We have $\mathfrak{a} \mid \mathfrak{a}\mathfrak{p}$, but not $\mathfrak{a} = \mathfrak{a}\mathfrak{p}$. Hence there is an $\alpha$ such that
\[\mathfrak{a} \mid \alpha,\]
but $\alpha$ is not divisible by $\mathfrak{a}\mathfrak{p}$. Thus $\alpha \neq 0$, $\mathfrak{a} \mid [\alpha]$, and, if we set $[\alpha] = \mathfrak{a}\mathfrak{b}$, then $\mathfrak{b}$ is relatively prime to $\mathfrak{p}$ (since otherwise we would have $\mathfrak{p} \mid \mathfrak{b}$, $\mathfrak{a}\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}$, $\mathfrak{a}\mathfrak{p} \mid [\alpha]$, $\mathfrak{a}\mathfrak{p} \mid \alpha$).

Let
\[\Alpha_1, \cdots, \Alpha_{N\mathfrak{a}}; \Pi_1, \cdots, \Pi_{N\mathfrak{p}}\]
be systems of representatives of all classes $\;\mathrm{mod}\;\mathfrak{a}$ and $\;\mathrm{mod}\;\mathfrak{p}$, one for each. I claim that the $N\mathfrak{a} N\mathfrak{p}$ numbers
\[\alpha\Pi_k + \Alpha_m, 1 \leq k \leq N\mathfrak{p}, 1 \leq m \leq N\mathfrak{a}\]
are pairwise incongruent modulo $\mathfrak{a}\mathfrak{p}$ (and so certainly distinct), and that every integer of the field is congruent to one of them $\;\mathrm{mod}\;\mathfrak{a}\mathfrak{p}$. This will prove that there are exactly $N\mathfrak{a} N\mathfrak{p}$ classes $\;\mathrm{mod}\;\mathfrak{a}\mathfrak{p}$, as the theorem asserts.

1. From
\FA{0-31}\[\alpha\Pi_k + \Alpha_m \equiv \alpha\Pi_{k'} + \Alpha_{m'} \pmod{\mathfrak{a}\mathfrak{p}}, \tag{31}\]
where the indices lie in the ranges $1, \cdots, N\mathfrak{p}$ and $1, \cdots, N\mathfrak{a}$, respectively, it follows by Theorem \Go{\Here-th-t-90}{90} that
\[\alpha\Pi_k + \Alpha_m \equiv \alpha\Pi_{k'} + \Alpha_{m'} \pmod{\mathfrak{a}},\]
and hence by Theorem \Go{\Here-th-t-92}{92} that
\[\begin{gathered} \Alpha_m \equiv \Alpha_{m'} \pmod{\mathfrak{a}}, \\ m = m'.\end{gathered}\]
\Pg{28}By Theorem \Go{\Here-th-t-92}{92}, \FR{0-31}{(31)} now gives
\[\alpha\Pi_k \equiv \alpha\Pi_{k'} \pmod{\mathfrak{a}\mathfrak{p}};\]
thus
\[\mathfrak{a}\mathfrak{p} \mid \alpha(\Pi_k - \Pi_{k'}).\]
If $k \gtrless k'$, then $\Pi_k - \Pi_{k'}$ would not be divisible by $\mathfrak{p}$, so $[\Pi_k - \Pi_{k'}]$ would be relatively prime to $\mathfrak{p}$; it would therefore follow from
\[\mathfrak{a}\mathfrak{p} \mid [\alpha][\Pi_k - \Pi_{k'}]\]
that
\[\begin{gathered} \mathfrak{a}\mathfrak{p} \mid \mathfrak{a}\mathfrak{b}[\Pi_k - \Pi_{k'}], \\ \mathfrak{p} \mid \mathfrak{b}[\Pi_k - \Pi_{k'}], \\ \mathfrak{p} \mid \mathfrak{b},\end{gathered}\]
contrary to the fact that $\mathfrak{b}$ is relatively prime to $\mathfrak{p}$.

2. Let $\omega$ be an arbitrary integer of the field. Then for some $m$ we have
\[\omega = \Alpha_m + \alpha_1,\]
where $\mathfrak{a} \mid \alpha_1$. Since $\mathfrak{b}$ is relatively prime to $\mathfrak{p}$, $\mathfrak{a}$ is the greatest common divisor of $\mathfrak{a}\mathfrak{b} = [\alpha]$ and $\mathfrak{a}\mathfrak{p}$. (For $\mathfrak{a}$ is a common divisor, and the greatest common divisor is $\mathfrak{a}\mathfrak{c}$, where $\mathfrak{a}\mathfrak{c}$ divides $\mathfrak{a}\mathfrak{b}$ and $\mathfrak{a}\mathfrak{p}$, so $\mathfrak{c}$ divides $\mathfrak{b}$ and $\mathfrak{p}$, and so $\mathfrak{c} = \mathfrak{o}$.) Hence by \FR{0-29}{(29)},
\[\alpha_1 = \eta\alpha + \mu_1,\]
where $\eta$ is an integer of the field and $\mu_1$ belongs to $\mathfrak{a}\mathfrak{p}$. Now for some $k$ we have
\[\eta = \Pi_k + \pi_1, \mathfrak{p} \mid \pi_1,\]
so
\[\omega = \Alpha_m + \eta\alpha + \mu_1 = \Alpha_m + \Pi_k\alpha + \pi_1\alpha + \mu_1,\]
and so, since $\pi_1\alpha$ belongs to $\mathfrak{a}\mathfrak{p}$,
\[\omega = \Alpha_m + \Pi_k\alpha + \mu_2, \mathfrak{a}\mathfrak{p} \mid \mu_2,\]
q. e. d.

\AtKey{\Here-th-t-97}\textbf{Theorem 97:} $N(\mathfrak{a}\mathfrak{b}) = N\mathfrak{a} N\mathfrak{b}$.

\textbf{Proof:} For $\mathfrak{b} = \mathfrak{o}$ this is trivial by Theorem \Go{\Here-th-t-95}{95}, and for a prime ideal $\mathfrak{b}$ it has been proved in Theorem \Go{\Here-th-t-96}{96}. So let $\mathfrak{b}$ be a product of $m > 1$ prime ideals, and assume the theorem proved in all cases where $\mathfrak{b}$ is a product of $m - 1$ prime ideals. From $\mathfrak{b} = \mathfrak{p}\mathfrak{c}$, where $\mathfrak{c}$ is a product of $m - 1$ prime ideals, it follows that
\[N(\mathfrak{a}\mathfrak{b}) = N(\mathfrak{a}\mathfrak{p} \cdot \mathfrak{c}) = N(\mathfrak{a}\mathfrak{p}) N\mathfrak{c} = N\mathfrak{a} \cdot N\mathfrak{p} \cdot N\mathfrak{c} = N\mathfrak{a} N(\mathfrak{p}\mathfrak{c}) = N\mathfrak{a} N\mathfrak{b}.\]

\AtKey{\Here-th-t-98}\textbf{Theorem 98:} \emph{For a rational integer $a > 0$ we have $N[a] = a^n$.}

\Pg{29}\textbf{Proof:} In the proof of Theorem \Go{\Here-th-t-67}{67} we saw that every integer of the field is congruent $\;\mathrm{mod}\;[a]$ to at least one of the $a^n$ numbers $\sum\limits_{m=1}^{n} k_m\omega_m$, $0 \leq k_m < a$. But these $a^n$ numbers are incongruent. For from
\[\sum\limits_{m=1}^{n} k_m\omega_m \equiv \sum\limits_{m=1}^{n} k'_m\omega_m \pmod{[a]},\]
where also $0 \leq k'_m < a$, it follows that
\[\sum\limits_{m=1}^{n} (k_m - k'_m)\omega_m \equiv 0 \pmod{[a]};\]
so
\[\sum\limits_{m=1}^{n} \frac{k_m - k'_m}{a}\omega_m\]
is an integer. Since the $\omega$ form a basis of the field, the $\frac{k_m - k'_m}{a}$ are therefore integers, so $k_m = k'_m$ for $1 \leq m \leq n$.

\AtKey{\Here-th-t-99}\textbf{Theorem 99:} \emph{Let $\mathfrak{a}$ be an ideal, or merely any set of integers of the field not consisting of the number $0$ alone, with the following properties: along with $\alpha$ and $\beta$ the set contains $\alpha + \beta$ and $\alpha - \beta$, and along with $\alpha$ it contains $\eta\alpha$, where $\eta$ is any integer of the field. Then one can find in $\mathfrak{a}$ a system of $n$ linearly independent numbers $\alpha_1, \cdots, \alpha_n$ such that in the representation}
\FA{0-32}\[\alpha = h_1\alpha_1 + \cdots + h_n\alpha_n \tag{32}\]
\emph{of each number of the field with rational $h$, given by Theorem \Go{\Here-th-t-43}{43}, the $h$ are integers if $\alpha$ belongs to $\mathfrak{a}$; so that $\mathfrak{a}$ is the set of all numbers \FR{0-32}{(32)} with rational integers $h$.}

\textbf{Proof:} There is a system of $n$ linearly independent numbers in $\mathfrak{a}$; for if $\alpha$ is any number $\neq 0$ of $\mathfrak{a}$ and $\eta_1, \ldots, \eta_n$ any system of $n$ linearly independent integers of the field, then $\alpha\eta_1, \alpha\eta_2, \cdots, \alpha\eta_n$ is such a system. Among all systems of $n$ linearly independent numbers $\alpha_1, \cdots, \alpha_n$ in $\mathfrak{a}$ I choose one for which $|\Delta(\alpha_1, \cdots, \alpha_n)|$ is as small as possible. I claim that these numbers $\alpha_1, \cdots, \alpha_n$ satisfy the conditions of the theorem. Otherwise there would be a number
\[\alpha = h_1\alpha_1 + \cdots + h_n\alpha_n\]
in $\mathfrak{a}$ for which the $h$ are rational but not all integers. Suppose, say, that $h_1$ is not an integer, so that $h_1 = g + r$, where $g$ is a rational integer, $r$ is rational, and $0 < r < 1$. Then
\[\Alpha = \alpha - g\alpha_1 = r\alpha_1 + h_2\alpha_2 + \cdots + h_n\alpha_n\]
\Pg{30}belongs to $\mathfrak{a}$. Now by Theorem \Go{\Here-th-t-40}{40},
\[\Delta(\Alpha, \alpha_2, \cdots, \alpha_n) = \begin{vmatrix} r & h_2 & \cdots & h_n \\ 0 & 1 & \cdots & 0 \\ \dots & \dots & \dots & \dots \\ 0 & 0 & \cdots & 1 \end{vmatrix}^2 \Delta(\alpha_1, \cdots, \alpha_n) = r^2\Delta(\alpha_1, \cdots, \alpha_n),\]
so
\[0 < |\Delta(\Alpha, \alpha_2, \cdots, \alpha_n)| < |\Delta(\alpha_1, \cdots, \alpha_n)|,\]
contrary to the choice of the minimum.

\AtKey{\Here-th-t-100}\textbf{Theorem 100:} \emph{Every set $\mathfrak{a}$ of integers of the field that does not consist of the number $0$ alone and has the properties named in Theorem \Go{\Here-th-t-99}{99} is an ideal.}

\textbf{Proof:} If $\alpha_1, \cdots, \alpha_n$ are chosen as in Theorem \Go{\Here-th-t-99}{99}, then $\mathfrak{a}$ is equal to the ideal
\[[\alpha_1, \cdots, \alpha_n];\]
for by that theorem every number of $\mathfrak{a}$ has the form $h_1\alpha_1 + \cdots + h_n\alpha_n$ with rational integers $h$, and $\eta_1\alpha_1 + \cdots + \eta_n\alpha_n$, where the $\eta$ are integers of the field, is a number of $\mathfrak{a}$ by the definition of the set.

\AtKey{\Here-th-d-33}\textbf{Definition 33:} \emph{Let $\mathfrak{a}$ be an ideal. Every system $\alpha_1, \cdots, \alpha_n$ of Theorem \Go{\Here-th-t-99}{99} is called a \Example{6}basis of the ideal $\mathfrak{a}$. A basis of the field in Definition \Go{\Here-th-d-17}{17} is thus a basis of the unit ideal.}

\AtKey{\Here-th-t-101}\textbf{Theorem 101:} \emph{For every basis $\alpha_1, \cdots, \alpha_n$ of $\mathfrak{a}$, $\Delta(\alpha_1, \cdots, \alpha_n)$ has the same value.}

\textbf{Proof:} If $\alpha_1, \cdots, \alpha_n$ and $\Alpha_1, \cdots, \Alpha_n$ are bases, then by \FR{0-20}{(20)} each of the numbers $\Delta(\alpha_1, \cdots, \alpha_n)$ and $\Delta(\Alpha_1, \cdots, \Alpha_n)$ is divisible by the other, and they have the same sign.

\AtKey{\Here-th-t-102}\textbf{Theorem 102:} \emph{If $\omega_1, \cdots, \omega_n$ is a basis of the field, then $\mathfrak{a}$ has a basis of the form}
\[\begin{aligned} \alpha_1 &= a_{11}\omega_1, \\ \alpha_2 &= a_{21}\omega_1 + a_{22}\omega_2, \\ \dots &\dots \\ \alpha_n &= a_{n1}\omega_1 + a_{n2}\omega_2 + \cdots + a_{nn}\omega_n,\end{aligned}\]
\emph{where the $a$ are rational integers and $a_{11}, a_{22}, \cdots, a_{nn} > 0$.}

\textbf{Proof:} For each $m$ in the range $1 \leq m \leq n$, I take $a_{mm}$ to mean the least positive rational integer such that a number
\[\alpha_m = a_{m1}\omega_1 + \cdots + a_{mm}\omega_m\]
occurs in the ideal $\mathfrak{a}$. (There is one: for the absolute value of the norm of every number $\alpha$ of the ideal occurs in the ideal, as a multiple of $\alpha$; so there is a positive rational integer $a$ in it, and hence the number $a\omega_m$.) Then the $\alpha_m (1 \leq m \leq n)$ form a basis.

\Pg{31}For, first, $\alpha_1, \cdots, \alpha_n$ are linearly independent because
\FA{0-33}\[\Delta(\alpha_1, \cdots, \alpha_n) = \begin{vmatrix} a_{11} & 0 & \cdots & 0 \\ a_{21} & a_{22} & \cdots & 0 \\ \dots & \dots & \dots & \dots \\ a_{n1} & a_{n2} & \cdots & a_{nn} \end{vmatrix}^2 \Delta(\omega_1, \cdots, \omega_n) = (a_{11} \cdots a_{nn})^2\Delta(\omega_1, \cdots, \omega_n) \neq 0. \tag{33}\]
Second, let $\alpha$ be a number of $\mathfrak{a}$; then
\[\alpha = b_1\omega_1 + \cdots + b_n\omega_n\]
with rational integers $b$. Divide $b_n$ by $a_{nn}$:
\[b_n = h_na_{nn} + r_n, \qquad 0 \leq r_n < a_{nn}.\]
Then
\[\alpha - h_n\alpha_n = b'_1\omega_1 + \cdots + b'_{n-1}\omega_{n-1} + r_n\omega_n\]
(where the $b'$ are rational integers) belongs to $\mathfrak{a}$; so by the definition of $a_{nn}$, $r_n = 0$,
\[\alpha - h_n\alpha_n = b'_1\omega_1 + \cdots + b'_{n-1}\omega_{n-1}.\]
Here $b'_{n-1}$ is likewise divisible by $a_{n-1,n-1}$:
\[\begin{gathered} \alpha - h_n\alpha_n - h_{n-1}\alpha_{n-1} = b''_1\omega_1 + \cdots + b''_{n-2}\omega_{n-2}, \\ \dots,\end{gathered}\]
and so on down to
\[\alpha - h_n\alpha_n - h_{n-1}\alpha_{n-1} - \cdots - h_1\alpha_1 = 0\]
with rational integers $h$.

\AtKey{\Here-th-t-103}\textbf{Theorem 103:} \emph{The number $\Delta(\alpha_1, \cdots, \alpha_n)$, which by Theorem \Go{\Here-th-t-101}{101} depends only on $\mathfrak{a}$, is $(N\mathfrak{a})^2\Delta$, where $\Delta$ is the fundamental number of the field.}

\textbf{Proof:} For the basis used in the proof of Theorem \Go{\Here-th-t-102}{102}, \FR{0-33}{(33)} gives
\[\Delta(\alpha_1, \cdots, \alpha_n) = (a_{11} \cdots a_{nn})^2\Delta;\]
so it suffices to show that
\[a_{11} \cdots a_{nn} = N\mathfrak{a}.\]
For this it suffices to show that the $a_{11}a_{22} \cdots a_{nn}$ numbers
\[r_1\omega_1 + \cdots + r_n\omega_n, \qquad 0 \leq r_m < a_{mm} \text{ for } 1 \leq m \leq n\]
are incongruent but represent all classes $\;\mathrm{mod}\;\mathfrak{a}$.

1. From
\[r_1\omega_1 + \cdots + r_n\omega_n \equiv r'_1\omega_1 + \cdots + r'_n\omega_n \pmod{\mathfrak{a}}\]
(where also $0 \leq r'_m < a_{mm}$) it follows that
\[\begin{gathered} \sum\limits_{m=1}^{n} (r_m - r'_m)\omega_m \equiv 0 \pmod{\mathfrak{a}}, \\ \pm \sum\limits_{m=1}^{n-1} (r_m - r'_m)\omega_m + |r_n - r'_n|\omega_n \equiv 0 \pmod{\mathfrak{a}},\end{gathered}\]
\Pg{32}so by the definition of $a_{nn}$,
\[r_n = r'_n,\]
and from this, in the same way,
\[r_{n-1} = r'_{n-1}, \cdots, r_1 = r'_1.\]

2. Every integer $\eta$ of the field has the form
\[\eta = b_1\omega_1 + \cdots + b_n\omega_n\]
with rational integers $b$; if we divide $b_n$ by $a_{nn}$,
\[b_n = h_na_{nn} + r_n, \qquad 0 \leq r_n < a_{nn},\]
then
\[\eta - h_n\alpha_n = b'_1\omega_1 + \cdots + b'_{n-1}\omega_{n-1} + r_n\omega_n,\]
and so on down to
\[\begin{gathered} \eta - h_n\alpha_n - \cdots - h_1\alpha_1 = r_1\omega_1 + \cdots + r_n\omega_n, \qquad 0 \leq r_m < a_{mm}, \\ \eta \equiv r_1\omega_1 + \cdots + r_n\omega_n \pmod{\mathfrak{a}}.\end{gathered}\]

\AtKey{\Here-th-t-104}\textbf{Theorem 104:} \emph{If $\alpha_1, \cdots, \alpha_n$ is a basis of the ideal $\mathfrak{a}$ and $\omega_1, \cdots, \omega_n$ a basis of the field, so that}
\[\alpha_k = \sum\limits_{l=1}^{n} c_{kl}\omega_l, \qquad 1 \leq k \leq n,\]
\emph{then the determinant satisfies}
\[|c_{kl}| = \pm N\mathfrak{a}.\]

\textbf{Proof:} $\Delta(\alpha_1, \cdots, \alpha_n) = |c_{kl}|^2\Delta$ and Theorem \Go{\Here-th-t-103}{103}.

\AtKey{\Here-th-t-105}\textbf{Theorem 105:} \emph{If $\alpha \neq 0$ is an integer of the field, then}
\[N[\alpha] = |N\alpha|,\]
\emph{where $N\alpha$ has the meaning given in Definition \Go{\Here-th-d-14}{14}.}

\textbf{Proof:} If $\omega_1, \cdots, \omega_n$ is a basis of the field, then clearly $\alpha\omega_1, \cdots, \alpha\omega_n$ is a basis of the ideal $[\alpha]$, since this ideal is exactly the range of values of $\alpha(h_1\omega_1 + \cdots + h_n\omega_n) = h_1\alpha\omega_1 + \cdots + h_n\alpha\omega_n$ (where the $h$ are rational integers). Now with rational integers $c$ we have
\FA{0-34}\[\alpha\omega_k = \sum\limits_{l} c_{kl}\omega_l; \tag{34}\]
here by Theorem \Go{\Here-th-t-104}{104},
\[|c_{kl}| = \pm N[\alpha].\]
On the other hand, if $\alpha^{(l)}$, $\omega_k^{(l)}$ are the numbers in the field $P(\vartheta_l)$ arising from $\alpha$, $\omega_k$, then \FR{0-34}{(34)} gives
\[\alpha^{(l)}\omega_k^{(l)} = \sum\limits_{m} c_{km}\omega_m^{(l)},\]
and hence by the multiplication theorem for determinants
\[|\alpha^{(l)}\omega_k^{(l)}| = |\sum\limits_{m} c_{km}\omega_m^{(l)}| = |c_{kl}|\,|\omega_k^{(l)}|;\]
\Pg{33}but the left side is
\[\alpha^{(1)} \cdots \alpha^{(n)} | \omega_k^{(l)} | = N\alpha | \omega_k^{(l)} |.\]
Since
\[| \omega_k^{(l)} | \neq 0,\]
we therefore have
\[\begin{gathered} N\alpha = | c_{kl} |, \\ | N\alpha | = | \pm N[\alpha] | = N[\alpha].\end{gathered}\]

\AtKey{\Here-th-t-106}\textbf{Theorem 106:} \emph{Every prime ideal $\mathfrak{p}$ divides exactly one prime number $p$. (So there are infinitely many prime ideals.\footnote{There are, of course, infinitely many prime numbers. For, given any primes $p_1, p_2, \cdots, p_q$, the number $p_1 p_2 \cdots p_q + 1$ is divisible by none of them; so it has a prime factor different from those primes.})}

\textbf{Proof:} 1. The least positive rational integer $z$ divisible by $\mathfrak{p}$ is a prime number. For $z = 1$ would give $\mathfrak{p} \mid 1$, $\mathfrak{p} \mid \mathfrak{o}$; from $z = z_1 z_2$, $z_1 > 1$, $z_2 > 1$ it would follow that $\mathfrak{p} \mid [z_1 z_2]$, $\mathfrak{p} \mid [z_1][z_2]$, so by Theorem \Go{\Here-th-t-81}{81} either $\mathfrak{p} \mid [z_1]$, $\mathfrak{p} \mid z_1$ or $\mathfrak{p} \mid z_2$ or both. Thus $\mathfrak{p}$ divides at least this prime number $p$.

2. Every rational integer $z$ that $\mathfrak{p}$ divides is divisible by this $p$; for if $z = qp + r$, $0 < r < p$, it would follow that $z - qp = r$ occurs in $\mathfrak{p}$, so that $\mathfrak{p}$ divides the number $r$. Thus $\mathfrak{p}$ divides only one prime number.

\AtKey{\Here-th-t-107}\textbf{Theorem 107:} \emph{If $\mathfrak{p}$ belongs to the prime number $p$ in the sense of Theorem \Go{\Here-th-t-106}{106}, then}
\[N\mathfrak{p} = p^f,\]
\emph{where $f$ is a number in the interval $1 \leq f \leq n$.}

\textbf{Proof:} From $\mathfrak{p} \mid p$ it follows that $[p] = \mathfrak{p}\mathfrak{a}$, so by Theorem \Go{\Here-th-t-96}{96} or \Go{\Here-th-t-97}{97},
\[N[p] = N\mathfrak{p} N\mathfrak{a};\]
by Theorem \Go{\Here-th-t-98}{98} or \Go{\Here-th-t-105}{105}, $N[p] = p^n$; so $N\mathfrak{p}$ is a positive rational integer divisor of $p^n$ different from 1.

\AtKey{\Here-th-d-34}\textbf{Definition 34:} \emph{If $f$ is the number in Theorem \Go{\Here-th-t-107}{107}, then $\mathfrak{p}$ is called a prime ideal of degree $f$.}

\AtKey{\Here-th-t-108}\textbf{Theorem 108:} \emph{There are only finitely many ideals of a fixed norm. That is, the number of solutions of $N\mathfrak{a} = m$ is a rational integer $\geq 0$ depending on the field and on $m$.}

\textbf{Proof:} If $N\mathfrak{a} = m$ and $\beta_1, \cdots, \beta_m$ is a system of representatives of the $m$ classes $\mathrm{mod}\;\mathfrak{a}$, then clearly $\beta_1 + 1, \cdots, \beta_m + 1$ is another; hence by Theorem \Go{\Here-th-t-92}{92},
\[\begin{gathered} \beta_1 + \cdots + \beta_m \equiv (\beta_1 + 1) + \cdots + (\beta_m + 1) \pmod{\mathfrak{a}}, \\ 0 \equiv m \pmod{\mathfrak{a}},\end{gathered}\]
so that $\mathfrak{a}$ divides $m$ and by Theorem \Go{\Here-th-t-67}{67} takes only finitely many values for fixed $m$.

\setcounter{footnote}{0}\PaperStart{8}{§ 7. Lemmas on linear functions}
\SecTitle{\Pg{34}§~7.}{Lemmas on linear functions.}

\AtKey{\Here-th-d-35}\textbf{Definition 35:} \emph{In this section --- which contains nothing about algebraic numbers, fields, or ideals --- let a form mean a homogeneous linear function of $n$ variables $u_l$, later $x_l$ $(1 \leq l \leq n)$, with rational integer coefficients. Let}
\FA{0-35}\[f_k = \sum\limits_{l=1}^{n} a_{kl} u_l \qquad (1 \leq k \leq n) \tag{35}\]
\emph{be $n$ fixed forms, and let the determinant satisfy}
\[D = | a_{kl} | > 0.\]
\emph{Then a form $\varphi$ is called congruent to a form $\psi$ modulo the system $f_1, \cdots, f_n$ if, for a suitable choice of rational integers $v_1, \cdots, v_n$,}
\[\varphi - \psi = \sum\limits_{k=1}^{n} v_k f_k.\]
\emph{Notation:}
\[\varphi \equiv \psi \; (\mathrm{modd}\; f_k).\]

\AtKey{\Here-th-t-109}\textbf{Theorem 109:} $\varphi \equiv \varphi$.

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-110}\textbf{Theorem 110:} \emph{From $\varphi \equiv \psi$ it follows that $\psi \equiv \varphi$.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-111}\textbf{Theorem 111:} \emph{From $\varphi \equiv \psi$ and $\psi \equiv \chi$ it follows that $\varphi \equiv \chi$.}

\textbf{Proof:} Clear.

\AtKey{\Here-th-t-112}\textbf{Theorem 112:} \emph{The number of classes into which all forms fall $(\mathrm{modd}\; f_k)$ by Theorems \Go{\Here-th-t-109}{109}--\Go{\Here-th-t-111}{111} is finite, and in fact $= D$.}

\textbf{Proof:} Let $m$ be one of the numbers $1, \cdots, n$. The congruence
\FA{0-36}\[\sum\limits_{q=1}^{m} d_{mq} u_q \equiv 0 \tag{36}\]
holds for $d_{m1} = \cdots = d_{m,m-1} = 0$, $d_{mm} = D$. For if $A_{kl}$ is the cofactor of $a_{kl}$ in the matrix $(a_{kl})$, then
\[\sum\limits_{k=1}^{n} A_{km} f_k = \sum\limits_{l=1}^{n} u_l \sum\limits_{k=1}^{n} A_{km} a_{kl} = D u_m.\]
Now let $d_{mm}$ be the least positive rational integer such that \FR{0-36}{(36)} holds for a suitable choice of rational integers $d_{mq}$, $q < m$, and set
\FA{0-37}\[\sum\limits_{q=1}^{m} d_{mq} u_q = g_m, \qquad 1 \leq m \leq n, \tag{37}\]
so that in particular
\FA{0-38}\[g_m \equiv 0. \tag{38}\]

\Pg{35}I claim first that the $d_{11} d_{22} \cdots d_{nn}$ forms
\[c_1 u_1 + \cdots + c_n u_n,\]
where $0 \leq c_m < d_{mm}$ for $1 \leq m \leq n$, represent all the classes and each exactly once, so that the class number is finite and $= d_{11} d_{22} \cdots d_{nn}$.

1. If two of these forms were congruent,
\[\sum\limits_{l=1}^{n} c_l u_l \equiv \sum\limits_{l=1}^{n} c'_l u_l,\]
then from
\[\sum\limits_{l=1}^{n} (c_l - c'_l) u_l \equiv 0\]
it would follow first that $c_n = c'_n$; for if $c_n - c'_n > 0$, it would be $< d_{nn}$, contrary to the definition of $d_{nn}$; if $c_n - c'_n < 0$, multiplying first by $-1$ would give the contradiction. Then from
\[\sum\limits_{l=1}^{n-1} (c_l - c'_l) u_l \equiv 0\]
we get $c_{n-1} = c'_{n-1}$ in the same way, and so on down to $c_1 = c'_1$.

2. If $\psi = \sum\limits_{l=1}^{n} h_l u_l$ is any form, divide $h_n$ by $d_{nn}$:
\[h_n = t_n d_{nn} + c_n, \qquad 0 \leq c_n < d_{nn}.\]
Then
\[\psi - t_n g_n = \sum\limits_{l=1}^{n-1} h'_l u_l + c_n u_n.\]
Likewise, with a suitable choice of the rational integer $t_{n-1}$,
\[\psi - t_n g_n - t_{n-1} g_{n-1} = \sum\limits_{l=1}^{n-2} h''_l u_l + c_{n-1} u_{n-1} + c_n u_n,\]
and so on down to
\FA{0-39}\[\begin{gathered} \psi - t_n g_n - \cdots - t_1 g_1 = c_1 u_1 + \cdots + c_n u_n, \\ 0 \leq c_m < d_{mm} \text{ for } 1 \leq m \leq n,\end{gathered} \tag{39}\]
and the left side of \FR{0-39}{(39)} is $\equiv \psi$.

Theorem \Go{\Here-th-t-112}{112} will thus be proved once we have shown that
\[d_{11} d_{22} \cdots d_{nn} = D.\]
Now \FR{0-38}{(38)} means a system of equations
\FA{0-40}\[g_k = \sum\limits_{l=1}^{n} v_{kl} f_l, \qquad 1 \leq k \leq n, \tag{40}\]
\Pg{36}where the $v$ are rational integers; further, since $f_k \equiv 0$, by \FR{0-39}{(39)} we have, with rational integers $w$,
\FA{0-41}\[f_k = \sum\limits_{l=1}^{n} w_{kl} g_l, \qquad 1 \leq k \leq n. \tag{41}\]
If we set $d_{kl} = 0$ for $k < l$, then by \FR{0-35}{(35)}, \FR{0-37}{(37)}, \FR{0-40}{(40)}, and \FR{0-41}{(41)}, with round brackets denoting matrices, on the one hand
\[(d_{kl}) = (v_{kl})(a_{kl}), \quad | d_{kl} | = | v_{kl} | | a_{kl} |,\]
and on the other
\[(a_{kl}) = (w_{kl})(d_{kl}), \quad | a_{kl} | = | w_{kl} | | d_{kl} |,\]
so
\[\begin{aligned} D = | a_{kl} | &= | w_{kl} | | v_{kl} | | a_{kl} | \neq 0, \\ 1 &= | w_{kl} | | v_{kl} |, \\ | v_{kl} | &= \pm 1, \\ d_{11} d_{22} \cdots d_{nn} &= | d_{kl} | = \pm | a_{kl} | = \pm D,\end{aligned}\]
where the upper sign holds, since $d_{11}, \cdots, d_{nn}$ and $D$ are positive.

\AtKey{\Here-th-t-113}\textbf{Theorem 113:} \emph{Let $n$ forms}
\[y_k = \sum\limits_{l=1}^{n} b_{kl} x_l, \qquad 1 \leq k \leq n\]
\emph{with positive determinant $D$ be given. Then there are $n$ rational integers $x_1, \cdots, x_n$, not all zero, such that for all $k$}
\[|y_k| \leq \sqrt[n]{D}.\]

\textbf{Proof:} I apply Theorem \Go{\Here-th-t-112}{112} to the $n$ forms
\[f_k = \sum\limits_{l=1}^{n} b_{lk} u_l,\]
whose determinant is also $D$. Then $D$ is the class number $\mathrm{modd}\; f_k$. Now let $r$ be the greatest rational integer $\leq \sqrt[n]{D}$, so that
\[r^n \leq D < (r + 1)^n.\]
Among the $(r + 1)^n$ forms
\[\sum\limits_{k=1}^{n} c_k u_k, \qquad 0 \leq c_k \leq r \text{ for } 1 \leq k \leq n\]
there must then be two congruent ones. Their difference
\[\sum\limits_{k=1}^{n} y_k u_k\]
is a form whose coefficients $y_k$ satisfy the inequality $| y_k | \leq r \leq \sqrt[n]{D}$ \Pg{37}without all vanishing. But the difference is $\equiv 0$ (modd $f_k$); so with a suitable choice of rational integers $x_l$ we have
\[\sum\limits_{k=1}^{n} y_k u_k = \sum\limits_{l=1}^{n} x_l f_l = \sum\limits_{l=1}^{n} x_l \sum\limits_{k=1}^{n} b_{kl} u_k,\]
that is,
\[y_k = \sum\limits_{l=1}^{n} b_{kl} x_l,\]
and the $x_l$ do not all vanish, since otherwise all the $y_k$ would.

\AtKey{\Here-th-t-114}\textbf{Theorem 114:} \emph{If the $b_{kl}$ $(1 \leq k \leq n,\ 1 \leq l \leq n)$ are arbitrary real numbers with determinant $D > 0$, then there are rational integers $x_l$, not all zero, such that the numbers}
\FA{0-42}\[y_k = \sum\limits_{l=1}^{n} b_{kl} x_l, \qquad 1 \leq k \leq n \tag{42}\]
\emph{satisfy the inequalities}
\[|y_k| \leq \sqrt[n]{D}.\]

\textbf{Proof:} 1. Let the $b$ be rational and $M$ the least common denominator of the nonzero $b$. Then Theorem \Go{\Here-th-t-113}{113}, applied to the forms
\[z_k = \sum\limits_{l=1}^{n} M b_{kl} x_l = M y_k,\]
whose determinant is $M^n D$, gives a lattice point $(x_k)$ in $n$-dimensional space other than the origin (that is, a system of rational integers $x_1, \cdots, x_n$ that do not all vanish) such that for $1 \leq k \leq n$ we have
\[|z_k| \leq \sqrt[n]{M^n D},\]
and thus
\[|y_k| \leq \sqrt[n]{D}.\]

2. Now assume only that the $b$ are real. Represent each $b_{kl}$ as the limit $\lim\limits_{h=\infty} b^{(h)}_{kl}$ of a sequence of rational numbers $b^{(h)}_{kl}$ $(h = 1, 2, \cdots)$. If we set the determinant
\[|b^{(h)}_{kl}| = D^{(h)},\]
then
\FA{0-43}\[\lim\limits_{h=\infty} D^{(h)} = D, \tag{43}\]
so from a certain point on
\FA{0-44}\[D^{(h)} > \frac{D}{2}, \tag{44}\]
\Pg{38}and we may assume that the sequences $b^{(h)}_{kl}$ have been chosen so that \FR{0-44}{(44)} holds for all $h \geq 1$ from the start. If we set
\FA{0-45}\[y^{(h)}_k = \sum\limits_{l=1}^{n} b^{(h)}_{kl} x^{(h)}_l, \tag{45}\]
then by 1. for each $h$ there is a system of rational integers $x^{(h)}_l$, not all zero, such that
\FA{0-46}\[|y^{(h)}_k| \leq \sqrt[n]{D^{(h)}}. \tag{46}\]
By \FR{0-43}{(43)} all the $|y^{(h)}_k|$ are uniformly \Example{8}bounded; since $\lim\limits_{h=\infty} b^{(h)}_{kl} = b_{kl}$, all the numbers $|b^{(h)}_{kl}|$ are uniformly bounded. Choose $A$ so that
\[|y^{(h)}_k| < A,\ |b^{(h)}_{kl}| < A\]
for all $h$, $k$, $l$. Solving the equations \FR{0-45}{(45)} for the $x^{(h)}_l$ gives each $x^{(h)}_l$ as a quotient of two determinants of order $n$, with every entry in the numerator $< A$ in absolute value, and with denominator $D^{(h)} > \frac{D}{2}$. Hence
\FA{0-47}\[|x^{(h)}_l| < \frac{n!\, A^n}{\frac{D}{2}}. \tag{47}\]
By \FR{0-47}{(47)} the infinitely many systems $x^{(h)}_l$ $(h = 1, 2, \cdots)$ take only finitely many distinct values; hence by \FR{0-46}{(46)} there is a system of rational integers $x_l$, not all zero, such that for infinitely many $h = h_1, h_2, \cdots, h_v, \cdots$ the $y^{(h_v)}_k$ defined by
\FA{0-48}\[y^{(h_v)}_k = \sum\limits_{l=1}^{n} b^{(h_v)}_{kl} x_l \tag{48}\]
satisfy the inequalities
\[|y^{(h_v)}_k| \leq \sqrt[n]{D^{(h_v)}}.\]
On passing to the limit at $v = \infty$, the right side of \FR{0-48}{(48)} tends to $\sum\limits_{l=1}^{n} b_{kl} x_l$; denoting this number by $y_k$, we thus have
\[|y_k| = |\lim\limits_{v=\infty} y^{(h_v)}_k| \leq \lim\limits_{v=\infty} \sqrt[n]{D^{(h_v)}} = \sqrt[n]{D}.\]

\AtKey{\Here-th-t-115}\textbf{Theorem 115:} \emph{Under the hypotheses of Theorem \Go{\Here-th-t-114}{114}, if $D_1, \cdots, D_n$ are arbitrary positive numbers with product $D$, then there are rational integers $x_l$, not all zero, such that the $y_k$ defined by \FR{0-42}{(42)} satisfy the inequalities}
\FA{0-49}\[|y_k| \leq D_k \qquad (1 \leq k \leq n). \tag{49}\]

\Pg{39}\textbf{Proof:} Set
\[z_k = \sum\limits_{l=1}^{n} \frac{b_{kl}}{D_k} x_l = \frac{y_k}{D_k}.\]
Since the determinant satisfies
\[\left|\frac{b_{kl}}{D_k}\right| = \frac{1}{D_1 \cdots D_n} |b_{kl}| = \frac{D}{D} = 1,\]
Theorem \Go{\Here-th-t-114}{114} gives, at a suitably chosen lattice point of the $x$-space other than the origin, for $1 \leq k \leq n$,
\[|z_k| \leq 1,\]
that is, \FR{0-49}{(49)}.

\AtKey{\Here-th-t-116}\textbf{Theorem 116:} \emph{Let $n$ homogeneous linear functions $z_1, \cdots, z_n$ of $x_1, \cdots, x_n$ with complex coefficients}
\[z_k = \sum\limits_{l=1}^{n} \gamma_{kl} x_l\]
\emph{be given; let the determinant $|\gamma_{kl}| = \Gamma$ be different from 0. With each nonreal function $z_k$ let the function with complex conjugate coefficients also occur. Let $D_1, \cdots, D_n$ be positive numbers whose product is $= |\Gamma|$; let the same $D_k$ correspond to both members of each pair of complex conjugate $z_k$. Then there is a system of rational integers $x_l$, not all zero, such that}
\FA{0-50}\[|z_k| \leq D_k \qquad (1 \leq k \leq n). \tag{50}\]

\textbf{Proof:} The numbering can be chosen so that the $r_1$ real $z$ come first and then the $r_2$ pairs of nonreal ones, with the two members of each pair together $(r_1 \geq 0,\ r_2 \geq 0,\ r_1 + 2r_2 = n)$:
\[z_1, \cdots, z_{r_1}, Z_{r_1+1} + Z_{r_1+2}i, Z_{r_1+1} - Z_{r_1+2}i, \cdots, Z_{n-1} + Z_n i, Z_{n-1} - Z_n i,\]
where $z_1, \cdots, z_{r_1}, Z_{r_1+1}, \cdots, Z_n$ are homogeneous linear functions with real coefficients. I claim that the determinant of the $n$ real functions $z_1, \cdots, z_{r_1}, \sqrt{2}\, Z_{r_1+1}, \cdots, \sqrt{2}\, Z_n$ does not vanish, and is in fact $= \pm |\Gamma|$. For the corresponding matrix comes from the matrix $(\gamma_{kl})$ by replacing, in $r_2$ pairs of rows, $c_{kl} + d_{kl}i$, $c_{kl} - d_{kl}i$ by $\sqrt{2}\, c_{kl}$, $\sqrt{2}\, d_{kl}$; in short, if we name the rows, $U$, $V$ by $\frac{U+V}{\sqrt{2}}$, $\frac{U-V}{\sqrt{2}\, i}$. Now the determinant $|\gamma_{kl}|$ stays unchanged if, in place of $U$, $V$, we write in succession: $U+V$, $V$; $U+V$, $V - \frac{U+V}{2}$; $U+V$, $-\frac{U-V}{2}$; so \Pg{40}it acquires the factor $i$ when we write $\frac{U+V}{\sqrt{2}}$, $\frac{U-V}{\sqrt{2}\, i}$. This is done $r_2$ times. So the (real) determinant of $z_1, \cdots, \sqrt{2}\, Z_n$ is
\[i^{r_2}\, \Gamma = \pm |\Gamma|.\]

If in the case of the minus sign we then replace one of these real linear functions $y_k$ by $-y_k$, Theorem \Go{\Here-th-t-115}{115} gives a lattice point of the $x$-space other than the origin for which
\[\begin{gathered} |z_1| \leq D_1, \cdots, |z_{r_1}| \leq D_{r_1}, |Z_{r_1+1}| \leq \frac{D_{r_1+1}}{\sqrt{2}}, |Z_{r_1+2}| \leq \frac{D_{r_1+2}}{\sqrt{2}}, \cdots, \\ |Z_{n-1}| \leq \frac{D_{n-1}}{\sqrt{2}}, |Z_n| \leq \frac{D_n}{\sqrt{2}},\end{gathered}\]
and hence
\[\begin{gathered} |z_{r_1+1}| = |z_{r_1+2}| = \sqrt{Z^2_{r_1+1} + Z^2_{r_1+2}} \leq \sqrt{\frac{D^2_{r_1+1}}{2} + \frac{D^2_{r_1+2}}{2}} = D_{r_1+1} = D_{r_1+2}, \\ |z_{n-1}| = |z_n| \leq D_{n-1} = D_n.\end{gathered}\]

\AtKey{\Here-th-t-117}\textbf{Theorem 117:} \emph{If the $z_k$ satisfy the hypotheses of Theorem \Go{\Here-th-t-116}{116}, there is a system of rational integers $x_l$, not all zero, such that}
\FA{0-51}\[|z_1 z_2 \cdots z_n| \leq |\Gamma|. \tag{51}\]

\textbf{Proof:} Choose any positive $D_k$ with product $|\Gamma|$, subject only to assigning the same $D_k$ to complex conjugate $z_k$, and multiply the relations \FR{0-50}{(50)}.

\setcounter{footnote}{0}\PaperStart{9}{§ 8. On the division of ideals into classes}
\SecTitle{§~8.}{On the \Example{13}division of ideals into classes.}

\AtKey{\Here-th-t-118}\textbf{Theorem 118:} \emph{Every ideal contains a number $\alpha \neq 0$ for which}
\[|N\alpha| \leq N\mathfrak{a} \sqrt{|\Delta|},\]
\emph{where $\Delta$ is the fundamental number of the field.}

\emph{In other words: Every ideal $\mathfrak{a}$ divides some principal ideal $[\alpha] = \mathfrak{a}\mathfrak{b}$ for which}
\[N\mathfrak{b} \leq \sqrt{|\Delta|}.\]

\textbf{Proof:} Let $\alpha_1, \cdots, \alpha_n$ be a basis of the ideal $\mathfrak{a}$, let $\vartheta$ be a number that generates the field, let $\vartheta_1, \vartheta_2, \cdots, \vartheta_n$ be its conjugates, and let $\alpha^{(k)}_1, \cdots, \alpha^{(k)}_n$ be the numbers in $P(\vartheta_k)$ corresponding to $\alpha_1, \cdots, \alpha_n$ in the sense of Theorem \Go{\Here-th-t-33}{33}. For $1 \leq k \leq n$ define the homogeneous linear function
\[\alpha^{(k)}_1 x_1 + \cdots + \alpha^{(k)}_n x_n = z_k.\]
\Pg{41}The determinant
\[|\alpha_l^{(k)}| = \Gamma\]
is nonzero, since
\[\Gamma^2 = \Delta(\alpha_1, \cdots, \alpha_n).\]
Moreover, with each nonreal $z_k$ its “complex conjugate”\footnote{From now on I put this expression in quotation marks, since in our theory of fields the word conjugate also has another, related meaning.} function occurs; for if $\vartheta_k$ is real, $z_k$ is real, and if $\vartheta_k$ is nonreal, its “complex conjugate” is conjugate to $\vartheta_k$ (that is, a root of the same irreducible equation) and hence is some $\vartheta_{k'}$, so that $z_k$ and $z_{k'}$ are “complex conjugates.” Eo ipso $z_k$ is then nonreal, since otherwise $z_k$ and $z_{k'}$ would be equal, so that the determinant would be $\Gamma = 0$.

By Theorem \Go{\Here-th-t-117}{117}, then, inequality \FR{0-51}{(51)} can be satisfied at a lattice point $(x_l)$ other than the origin. By Theorem \Go{\Here-th-t-103}{103} we have at this point
\[\begin{gathered} |z_1 \cdots z_n| \leq |\Gamma| = \sqrt{|\Delta(\alpha_1, \cdots, \alpha_n)|} = N\mathfrak{a}\sqrt{|\Delta|}, \\ |N(\alpha_1 x_1 + \cdots + \alpha_n x_n)| \leq N\mathfrak{a}\sqrt{|\Delta|},\end{gathered}\]
so that, if for this nonzero number of the ideal we write
\[\alpha_1 x_1 + \cdots + \alpha_n x_n = \alpha,\]
we have
\[|N\alpha| \leq N\mathfrak{a}\sqrt{|\Delta|}.\]

\AtKey{\Here-th-d-36}\textbf{Definition 36:} \emph{An ideal $\mathfrak{a}$ is called equivalent to an ideal $\mathfrak{b}$ if there are two principal ideals $[\alpha]$, $[\beta]$ such that}
\[[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}.\]
\emph{Notation:}
\[\mathfrak{a} \sim \mathfrak{b}.\]

\AtKey{\Here-th-t-119}\textbf{Theorem 119:} $\mathfrak{a} \sim \mathfrak{a}$.

\textbf{Proof:} $[1]\mathfrak{a} = [1]\mathfrak{a}$.

\AtKey{\Here-th-t-120}\textbf{Theorem 120:} \emph{From $\mathfrak{a} \sim \mathfrak{b}$ it follows that $\mathfrak{b} \sim \mathfrak{a}$.}

\textbf{Proof:} $[\beta]\mathfrak{b} = [\alpha]\mathfrak{a}$.

\AtKey{\Here-th-t-121}\textbf{Theorem 121:} \emph{From $\mathfrak{a} \sim \mathfrak{b}$, $\mathfrak{b} \sim \mathfrak{c}$ it follows that $\mathfrak{a} \sim \mathfrak{c}$.}

\textbf{Proof:} $[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}$, $[\gamma]\mathfrak{b} = [\delta]\mathfrak{c}$, $[\alpha\gamma]\mathfrak{a} = [\beta\gamma]\mathfrak{b} = [\beta\delta]\mathfrak{c}$.

\AtKey{\Here-th-t-122}\textbf{Theorem 122:} \emph{All principal ideals are equivalent, and every ideal equivalent to a principal ideal is principal.}

\textbf{Proof:} 1. If $[\alpha]$, $[\beta]$ are any two principal ideals, then $[\beta][\alpha] = [\alpha][\beta]$, so $[\alpha] \sim [\beta]$.

2. If $[\alpha] \sim \mathfrak{a}$, then $[\gamma][\alpha] = [\delta]\mathfrak{a}$ for a suitable choice of $\gamma$ and $\delta$, so $[\alpha\gamma] = [\delta]\mathfrak{a}$, $[\delta] \mid [\alpha\gamma]$, $\delta \mid \alpha\gamma$, $\alpha\gamma = \beta\delta$ ($\beta$ an integer and $\neq 0$), $[\beta][\delta] = [\delta]\mathfrak{a}$, $\mathfrak{a} = [\beta]$.

\AtKey{\Here-th-t-123}\Pg{42}\textbf{Theorem 123:} \emph{From $\mathfrak{a} \sim \mathfrak{b}$, $\mathfrak{c} \sim \mathfrak{d}$ it follows that $\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{d}$.}

\textbf{Proof:} $[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}$, $[\gamma]\mathfrak{c} = [\delta]\mathfrak{d}$, $[\alpha\gamma]\mathfrak{a}\mathfrak{c} = [\beta\delta]\mathfrak{b}\mathfrak{d}$.

\AtKey{\Here-th-t-124}\textbf{Theorem 124:} \emph{From $\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{c}$ it follows that $\mathfrak{a} \sim \mathfrak{b}$.}

\textbf{Proof:} $[\alpha]\mathfrak{a}\mathfrak{c} = [\beta]\mathfrak{b}\mathfrak{c}$, $[\alpha]\mathfrak{a} = [\beta]\mathfrak{b}$.

\AtKey{\Here-th-t-125}\textbf{Theorem 125:} \emph{The number of “\Example{27}ideal classes of the field,” that is, of the classes into which all the ideals of the field fall by Theorems \Go{\Here-th-t-119}{119} through \Go{\Here-th-t-121}{121}, is finite.}

\textbf{Proof:} It suffices to show that in every class there is an ideal with
\FA{0-52}\[N\mathfrak{b} \leq \sqrt{|\Delta|}; \tag{52}\]
for by Theorem \Go{\Here-th-t-108}{108} only finitely many ideals satisfy this inequality. Let an ideal class be given and $\mathfrak{c}$ be any ideal in it, choose $\mathfrak{a}$ by Theorem \Go{\Here-th-t-68}{68} so that $\mathfrak{c}\mathfrak{a} \sim \mathfrak{o}$, and apply Theorem \Go{\Here-th-t-118}{118} to $\mathfrak{a}$. Then I have an ideal $\mathfrak{b}$ such that $\mathfrak{a}\mathfrak{b} \sim \mathfrak{o}$ and \FR{0-52}{(52)} holds; since $\mathfrak{c}\mathfrak{a} \sim \mathfrak{b}\mathfrak{a}$, by Theorem \Go{\Here-th-t-124}{124} $\mathfrak{b}$ belongs to the given class.

\AtKey{\Here-th-d-37}\textbf{Definition 37:} \emph{If $\mathfrak{K}$ is an ideal class, then the class $\mathfrak{K}^{-1}$, uniquely determined by Theorems \Go{\Here-th-t-68}{68}, \Go{\Here-th-t-123}{123}, and \Go{\Here-th-t-124}{124}, such that every ideal of $\mathfrak{K}$ times every ideal of $\mathfrak{K}^{-1}$ is a principal ideal, is called the inverse class to $\mathfrak{K}$.}

\AtKey{\Here-th-t-126}\textbf{Theorem 126:} $(\mathfrak{K}^{-1})^{-1} = \mathfrak{K}$.

\textbf{Proof:} Clear.

\AtKey{\Here-th-d-38}\textbf{Definition 38:} \emph{Let $M$ be a system of $n$ linearly independent numbers of the field, $\alpha_1, \cdots, \alpha_n$. Then, since}
\FA{0-53}\[|S(\alpha_k \alpha_l)| = \Delta(\alpha_1, \cdots, \alpha_n) \neq 0 \tag{53}\]
\emph{(see \FR{0-19}{(19)}), the linear equations}
\FA{0-54}\[\alpha_k = \sum\limits_{m=1}^{n} S(\alpha_k \alpha_m) \Alpha_m, \qquad 1 \leq k \leq n \tag{54}\]
\emph{have a unique solution $\Alpha_1, \cdots, \Alpha_n$ in the field, which I call the complementary system $M'$ to the given system $M$.}

\AtKey{\Here-th-t-127}\textbf{Theorem 127:} \emph{$\Alpha_1, \cdots, \Alpha_n$ are linearly independent.}

\textbf{Proof:} By Theorem \Go{\Here-th-t-40}{40},
\[\Delta(\alpha_1, \cdots, \alpha_n) = |S(\alpha_k \alpha_l)|^2 \Delta(\Alpha_1, \cdots, \Alpha_n),\]
whence by \FR{0-53}{(53)}
\FA{0-55}\[1 = \Delta(\alpha_1, \cdots, \alpha_n) \Delta(\Alpha_1, \cdots, \Alpha_n) \tag{55}\]
and
\[\Delta(\Alpha_1, \cdots, \Alpha_n) \neq 0\]
follow.

\AtKey{\Here-th-t-128}\textbf{Theorem 128:} \emph{If $\vartheta_1, \cdots, \vartheta_n$ are the conjugates of $\vartheta$, and the superscript corresponds to the field $P(\vartheta_l)$ or $P(\vartheta_k)$, as the case may be, then (with $k$ denoting the row, $l$ the column of the matrices, and $E = (e_{kl})$ the identity matrix)}
\[(\alpha_k^{(l)}) (\Alpha_l^{(k)}) = E,\]
\Pg{43}\emph{so that if $\vartheta = \vartheta_v$, then $M'$ is the $v$th row of the inverse of the matrix $(\alpha_k^{(l)})$ whose $v$th column is $M$.}

\textbf{Proof:} By \FR{0-54}{(54)},
\[\begin{gathered} \alpha_k^{(l)} = \sum\limits_{m} S(\alpha_k \alpha_m) \Alpha_m^{(l)}, \\ (\alpha_k^{(l)}) = (S(\alpha_k \alpha_l)) (\Alpha_k^{(l)}) = \left(\sum\limits_{m} \alpha_k^{(m)} \alpha_l^{(m)}\right) (\Alpha_k^{(l)}) = (\alpha_k^{(l)}) (\alpha_l^{(k)}) (\Alpha_k^{(l)}), \\ E = (\alpha_l^{(k)}) (\Alpha_k^{(l)})\end{gathered}\]
\FA{0-56}\[E = (\Alpha_k^{(l)}) (\alpha_l^{(k)}), \tag{56}\]
so on interchanging rows and columns,
\[(\alpha_k^{(l)}) (\Alpha_l^{(k)}) = E.\]

\AtKey{\Here-th-t-129}\textbf{Theorem 129:} \emph{$M$ is complementary to the system $M'$:}
\[(M')' = M.\]

\textbf{Proof:} By \FR{0-56}{(56)}, $M$ is the $v$th row of the inverse of $(\Alpha_k^{(l)})$.

\AtKey{\Here-th-t-130}\textbf{Theorem 130:} \emph{If $\eta$ is a number $\neq 0$ of the field, then the system $\frac{1}{\eta} \Alpha_1, \cdots, \frac{1}{\eta} \Alpha_n$ is complementary to $\eta\alpha_1, \cdots, \eta\alpha_n$.}

\textbf{Proof:}
\[(\eta^{(l)} \alpha_k^{(l)}) \left(\frac{1}{\eta^{(k)}} \Alpha_l^{(k)}\right) = \left(\sum\limits_{m} \eta^{(m)} \alpha_k^{(m)} \frac{1}{\eta^{(m)}} \Alpha_l^{(m)}\right) = \left(\sum\limits_{m} \alpha_k^{(m)} \Alpha_l^{(m)}\right) = (e_{kl})\]
and Theorem \Go{\Here-th-t-128}{128}.

\AtKey{\Here-th-t-131}\textbf{Theorem 131:} \emph{Let $\mathfrak{K}$ be an ideal class, $\mathfrak{a}$ an ideal in that class, and $\alpha_1, \cdots, \alpha_n$ a basis $M$ of $\mathfrak{a}$. Let $\Alpha_1, \cdots, \Alpha_n$ be the system $M'$ complementary to $M$. Let $\gamma$ be any nonzero number of the field (such a number exists by Theorem \Go{\Here-th-t-20}{20}) for which $\gamma\Alpha_1, \cdots, \gamma\Alpha_n$ are integers.}

\emph{The assertions are:} 1. \emph{$\gamma\Alpha_1, \cdots, \gamma\Alpha_n$ is a basis of an ideal $\mathfrak{b}$.}

2. \emph{The ideal class $\mathfrak{K}'$ to which $\mathfrak{b}$ belongs is independent of:}

a) \emph{the choice of $\gamma$,}

b) \emph{the choice of the basis $M$ of the ideal $\mathfrak{a}$,}

c) \emph{the choice of the representative $\mathfrak{a}$ of the ideal class $\mathfrak{K}$;} \emph{so that $\mathfrak{K}'$ depends only on $\mathfrak{K}$.}

3. \emph{$(\mathfrak{K}')' = \mathfrak{K}$, so that the relation of the class $\mathfrak{K}'$ to the class $\mathfrak{K}$ is mutual, and $\mathfrak{K}'$ runs through all the ideal classes as $\mathfrak{K}$ does.}

\textbf{Proof:} 1. By Theorem \Go{\Here-th-t-100}{100} it suffices to show that the numbers
\FA{0-57}\[h_1 \gamma \Alpha_1 + \cdots + h_n \gamma \Alpha_n, \tag{57}\]
where the $h$ are rational integers, are closed under addition and subtraction (this is trivial), and that the product of every \Pg{44}number in \FR{0-57}{(57)} by every integer $\eta$ of the field again belongs to the set \FR{0-57}{(57)}. For then the range of values \FR{0-57}{(57)} is exactly the ideal $[\gamma\Alpha_1, \cdots, \gamma\Alpha_n] = \mathfrak{b}$.

Thus we need only show that the product of each
\FA{0-58}\[h_1 \Alpha_1 + \cdots + h_n \Alpha_n \tag{58}\]
by $\eta$ is again of the form \FR{0-58}{(58)} for $\eta \neq 0$, that is, that $\eta\Alpha_l$ is of this form for $1 \leq l \leq n$.

Since $\mathfrak{a}$ is an ideal, there are $n$ equations $(1 \leq k \leq n)$
\[\eta\alpha_k = \sum\limits_{m} x_{km} \alpha_m\]
with rational integers $x_{km}$, and the determinant $|x_{kl}|$ does not vanish, for otherwise $\eta\alpha_1, \cdots, \eta\alpha_n$, and hence $\alpha_1, \cdots, \alpha_n$, would be linearly dependent. It follows that
\[\begin{gathered} \eta^{(l)} \alpha_k^{(l)} = \sum\limits_{m} x_{km} \alpha_m^{(l)}, \\ (\eta^{(l)} \alpha_k^{(l)}) = \left(\sum\limits_{m} x_{km} \alpha_m^{(l)}\right), \\ \left(\sum\limits_{m} \alpha_k^{(m)} e_{ml} \eta^{(l)}\right) = (x_{kl}) (\alpha_k^{(l)}), \\ (\alpha_k^{(l)}) (e_{kl} \eta^{(l)}) = (x_{kl}) (\alpha_k^{(l)}),\end{gathered}\]
so by Theorem \Go{\Here-th-t-128}{128}
\[\begin{gathered} (e_{kl} \eta^{(l)})^{-1} (\Alpha_l^{(k)}) = (\Alpha_l^{(k)}) (x_{kl})^{-1}, \\ (\Alpha_l^{(k)}) (x_{kl}) = (e_{kl} \eta^{(l)}) (\Alpha_l^{(k)}) = \left(\sum\limits_{m} e_{km} \eta^{(m)} \Alpha_l^{(m)}\right) = (\eta^{(k)} \Alpha_l^{(k)}), \\ \eta^{(k)} \Alpha_l^{(k)} = \sum\limits_{m} \Alpha_m^{(k)} x_{ml}, \\ \eta\Alpha_l = \sum\limits_{m} \Alpha_m x_{ml},\end{gathered}\]
which is of the form \FR{0-58}{(58)}.

2. a) If $[\gamma_1\Alpha_1, \cdots, \gamma_1\Alpha_n] = \mathfrak{b}_1$, $[\gamma_2\Alpha_1, \cdots, \gamma_2\Alpha_n] = \mathfrak{b}_2$, choose a positive rational integer $z$ so that $z\gamma_1$ and $z\gamma_2$ are integers. Then
\[\begin{gathered} [z\gamma_2]\mathfrak{b}_1 = [z\gamma_1\gamma_2\Alpha_1, \cdots, z\gamma_1\gamma_2\Alpha_n] = [z\gamma_1]\mathfrak{b}_2, \\ \mathfrak{b}_1 \sim \mathfrak{b}_2.\end{gathered}\]
The class $\mathfrak{K}'$ is thus independent of $\gamma$.

b) If $\lambda_1, \cdots, \lambda_n$ is another basis of the ideal $\mathfrak{a}$ and $\Lambda_1, \cdots, \Lambda_n$ the complementary system, it follows from
\[\lambda_k = \sum\limits_{m} y_{km} \alpha_m,\]
\Pg{45}where the $y$ are rational integers, that
\[\begin{gathered}(\lambda_k^{(l)}) = \left(\sum\limits_m y_{km}\alpha_m^{(l)}\right) = (y_{kl})\,(\alpha_k^{(l)}),\\ (\Lambda_l^{(k)}) = (A_l^{(k)})\,(y_{kl})^{-1},\\ (A_l^{(k)}) = (\Lambda_l^{(k)})\,(y_{kl}) = \left(\sum\limits_m \Lambda_m^{(k)} y_{ml}\right),\\ A_l = \sum\limits_m y_{ml}\Lambda_m.\end{gathered}\]
Every number of the form
\[h_1A_1 + \cdots + h_nA_n\]
(where the $h$ are rational integers) is therefore of the form
\[j_1\Lambda_1 + \cdots + j_n\Lambda_n\]
(where the $j$ are rational integers) and --- for reasons of symmetry --- conversely. Thus if a number $\gamma_0 \neq 0$ in the field is chosen so that the $\gamma_0A_l$ and $\gamma_0\Lambda_l$ are integers, then $[\gamma_0\Lambda_1, \cdots, \gamma_0\Lambda_n] = [\gamma_0A_1, \cdots, \gamma_0A_n] \sim \mathfrak{b}$. The class $\mathfrak{K}'$ is thus independent of the basis $M$.

c) If $\mathfrak{a} \sim \mathfrak{j}$, so that
\[[\alpha]\mathfrak{a} = [\iota]\mathfrak{j}\]
for two suitable principal ideals, it follows from
\[[\alpha\alpha_1, \cdots, \alpha\alpha_n] = [\iota]\mathfrak{j}\]
that the $\frac{\alpha\alpha_l}{\iota}$ are integers and that
\[\mathfrak{j} = \left[\frac{\alpha}{\iota}\alpha_1, \cdots, \frac{\alpha}{\iota}\alpha_n\right].\]
If we put $\frac{\alpha}{\iota} = \eta$, then $\eta\alpha_1, \cdots, \eta\alpha_n$ form a basis of $\mathfrak{j}$; by Theorem \Go{\Here-th-t-130}{130}, the system complementary to $\eta\alpha_1, \cdots, \eta\alpha_n$ is $\frac{1}{\eta}A_1, \cdots, \frac{1}{\eta}A_n$, and $\left[\gamma\eta \cdot \frac{1}{\eta}A_1, \cdots, \gamma\eta \cdot \frac{1}{\eta}A_n\right] = [\gamma A_1, \cdots, \gamma A_n] = \mathfrak{b}$. The class $\mathfrak{K}'$ is thus independent of $\mathfrak{a}$ and depends only on $\mathfrak{K}$.

3. In $\mathfrak{K}'$ I choose the ideal $\mathfrak{b} = [\gamma A_1, \cdots, \gamma A_n]$. By Theorems \Go{\Here-th-t-129}{129} and \Go{\Here-th-t-130}{130} the system $\frac{1}{\gamma}\alpha_1, \cdots, \frac{1}{\gamma}\alpha_n$ is complementary to its basis, and $\left[\gamma \cdot \frac{1}{\gamma}\alpha_1, \cdots, \gamma \cdot \frac{1}{\gamma}\alpha_n\right] = [\alpha_1, \cdots, \alpha_n] = \mathfrak{a}$. Hence $(\mathfrak{K}')' = \mathfrak{K}$.

\setcounter{footnote}{0}\PaperStart{10}{§ 9. On units}
\SecTitle{\Pg{46}§~9.}{On units.}

\textbf{Notation:} For our field $P(\vartheta)$ of degree $n$, let $r_1$ of the numbers $\vartheta_1, \cdots, \vartheta_n$ be real and $2r_2$ of them nonreal ($r_1 \geq 0$, $r_2 \geq 0$, $r_1 + 2r_2 = n$). Choose the numbering so that $\vartheta_1, \cdots, \vartheta_{r_1}$ are real, then comes one member of each pair of “complex conjugate” $\vartheta_k$, and then the other members of the pairs in any order. What all this means when $r_1 = 0$ or $r_2 = 0$ is clear. Thus $\vartheta$ itself is some $\vartheta_v (1 \leq v \leq n)$. Put
\[r_1 + r_2 - 1 = r,\]
so that $r = 0$ when $n = 1$ and when $n = 2$, $r_1 = 0$, $r_2 = 1$, and otherwise $r > 0$. I put $d_k = 1$ for $1 \leq k \leq r_1$, $d_k = 2$ for $r_1 + 1 \leq k \leq r_1 + r_2$, so that $\sum\limits_{k=1}^{r+1} d_k = r_1 + 2r_2 = n$. Let $\omega_1, \cdots, \omega_n$ be a basis of the field, and let $\omega_1^{(k)}, \cdots, \omega_n^{(k)}$ be the corresponding numbers in $P(\vartheta_k)$. Then to an arbitrary integer $\xi$ of the field,
\[\xi = \omega_1x_1 + \cdots + \omega_nx_n\]
(where the $x$ are rational integers), there corresponds in $P(\vartheta_k)$ the number
\[\xi^{(k)} = \omega_1^{(k)}x_1 + \cdots + \omega_n^{(k)}x_n,\]
so that
\FA{0-59}\[\begin{gathered}N\xi = \prod\limits_{k=1}^{n} \xi^{(k)},\\ |N\xi| = \prod\limits_{k=1}^{n} |\xi^{(k)}| = \prod\limits_{k=1}^{r+1} |\xi^{(k)}|^{d_k}.\end{gathered}\tag{59}\]
If $\xi \neq 0$, then by Theorem \Go{\Here-th-t-33}{33} all $\xi^{(k)} \neq 0$, so that we can speak of $\log|\xi^{(k)}|$ (meaning the real value of the logarithm).

\AtKey{\Here-th-t-132}\textbf{Theorem 132:} \emph{$\xi$ is a unit if and only if}
\[\sum\limits_{k=1}^{r+1} d_k \log|\xi^{(k)}| = 0.\]

\textbf{Proof:} Follows from \FR{0-59}{(59)} and Theorem \Go{\Here-th-t-46}{46}.

\AtKey{\Here-th-t-133}\textbf{Theorem 133:} \emph{Let $r > 0$. Let $\gamma_1, \cdots, \gamma_r$ be real numbers, not all zero. Then there is a unit $\varepsilon$ in the field for which}
\[\sum\limits_{k=1}^{r} \gamma_k \log|\varepsilon^{(k)}| \neq 0.\]

\Pg{47}\textbf{Proof:} Choose $r$ fixed real numbers $\lambda_1, \cdots, \lambda_r$ in any way so that
\FA{0-60}\[\sum\limits_{k=1}^{r} \gamma_k\lambda_k = 1.\tag{60}\]

Let $\mu$ be a real parameter, which will be chosen in various ways later. For $1 \leq k \leq r$ put
\FA{0-61}\[\Lambda_k = e^{\lambda_k\mu}.\tag{61}\]

We now apply Theorem \Go{\Here-th-t-116}{116} to the homogeneous linear functions $z_k = \omega_1^{(k)}x_1 + \cdots + \omega_n^{(k)}x_n$ (which give the numbers $\xi^{(k)}$ for integer $x_l$), for which the square of the determinant $\Gamma$ of the coefficients is the fundamental number $\Delta$ of the field, and to positive $D_1, \cdots, D_n$ chosen so that their product is $\sqrt{|\Delta|}$, so that
\FA{0-62}\[D_1 = \Lambda_1, \cdots, D_r = \Lambda_r,\tag{62}\]
and so that the remaining $D_k$ are such that the same $D_k$ corresponds to any two “complex conjugate” $\vartheta_k$; such a choice of the $D_k$ is possible, since $D_{r+1}$ has not yet been assigned. (If $r_1 = n$, that is, $r = n - 1$, we must put $D_{r+1} = \frac{\sqrt{|\Delta|}}{D_1 \cdots D_r}$; if $r_1 < n$, choose $D_{r+1}$ so that $D_1 \cdots D_{r_1} D_{r_1+1}^2 \cdots D_r^2 D_{r+1}^2 = \sqrt{|\Delta|}$, and choose the remaining $D_k$ according to the value at the “complex conjugate” $\vartheta_{k'}$.)

By Theorem \Go{\Here-th-t-116}{116} there is a nonzero integer $\xi$ of the field such that for $1 \leq k \leq n$
\FA{0-63}\[|\xi^{(k)}| \leq D_k.\tag{63}\]
This $\xi$ depends on $\mu$.

First, multiplying \FR{0-63}{(63)} gives
\FA{0-64}\[|N\xi| \leq \prod\limits_{k=1}^{n} D_k = \sqrt{|\Delta|}.\tag{64}\]

By a suitable choice of $\mu$ I will now show, among other things, that there are infinitely many distinct numbers among those $\xi = \xi(\mu)$.

For all $k$ in the range $1 \leq k \leq r$, since
\[|N\xi| \geq 1,\]
we have, with the factor $l = k$ omitted from $\prod'$,
\FA{0-65}\[|\xi^{(k)}| \geq \sideset{}{'}\prod\limits_{l=1}^{n} \frac{1}{|\xi^{(l)}|} \geq \sideset{}{'}\prod\limits_{l=1}^{n} \frac{1}{D_l} = \frac{D_k}{D_1 \cdots D_n} = \frac{\Lambda_k}{\sqrt{|\Delta|}};\tag{65}\]
\Pg{48}so if we put the number
\[\log\sqrt{|\Delta|} = \beta,\]
which depends only on the field, then by \FR{0-61}{(61)}, \FR{0-62}{(62)}, \FR{0-63}{(63)}, and \FR{0-65}{(65)},
\FA{0-66}\[\begin{gathered}\lambda_k\mu = \log\Lambda_k = \log D_k \geq \log|\xi^{(k)}| \geq \log\Lambda_k - \beta = \lambda_k\mu - \beta,\\ |\log|\xi^{(k)}| - \lambda_k\mu| \leq \beta.\end{gathered}\tag{66}\]

Now putting for short
\[\sum\limits_{k=1}^{r} \gamma_k \log|\xi^{(k)}| = L(\xi),\]
we have by \FR{0-60}{(60)}
\[L(\xi) - \mu = \sum\limits_{k=1}^{r} \gamma_k(\log|\xi^{(k)}| - \lambda_k\mu),\]
so by \FR{0-66}{(66)}
\FA{0-67}\[\begin{gathered}|L(\xi) - \mu| \leq \beta\sum\limits_{k=1}^{r} |\gamma_k|,\\ -B < L(\xi) - \mu < B,\end{gathered}\tag{67}\]
where $B$ depends on the field and the $\gamma$, but not on $\mu$. Now put in succession
\[\mu = 0, 2B, 4B, 6B, \cdots.\]
By \FR{0-67}{(67)} this gives a different $\xi$ each time, since $L(\xi)$ lies in the interior of the intervals from $-B$ to $B$, from $B$ to $3B$, from $3B$ to $5B$, and so on, in turn. By \FR{0-64}{(64)} and Theorem \Go{\Here-th-t-108}{108}, among the corresponding infinitely many principal ideals $[\xi]$ there are only finitely many distinct ones. By Theorem \Go{\Here-th-t-57}{57} there are therefore two distinct but associate numbers $\xi_1$, $\xi_2$ such that
\[L(\xi_1) \neq L(\xi_2).\]
The unit $\varepsilon = \frac{\xi_1}{\xi_2}$ therefore satisfies, by
\[L(\varepsilon) = \sum\limits_{k=1}^{r} \gamma_k \log\frac{|\xi_1^{(k)}|}{|\xi_2^{(k)}|} = L(\xi_1) - L(\xi_2),\]
the condition
\FA{0-68}\[L(\varepsilon) \neq 0,\tag{68}\]
which proves Theorem \Go{\Here-th-t-133}{133}.

\AtKey{\Here-th-t-134}\textbf{Theorem 134:} \emph{If $r > 0$, the field contains infinitely many units.}

\textbf{Proof:} Let $\varepsilon$ be any unit given by Theorem \Go{\Here-th-t-133}{133}. As $a$ runs through the rational integers,
\[L(\varepsilon^a) = aL(\varepsilon)\]
\Pg{49}has a different value each time by \FR{0-68}{(68)}, so all the $\varepsilon^a$ are distinct. (In other words: $\varepsilon$ is not a \Example{12}root of unity.)

\AtKey{\Here-th-t-135}\textbf{Theorem 135:} \emph{In an algebraic field there are only finitely many roots of unity (all of which are units, of course).}

\textbf{Proof:} By Theorem \Go{\Here-th-t-33}{33} every integer $\alpha$ of the field satisfies an irreducible equation of degree $m$,
\FA{0-69}\[g(x) = x^m + b_{m-1}x^{m-1} + \cdots + b_0 = 0, \tag{69}\]
with $m \leq n$ and rational integers $b$. If $\alpha$ is a root of unity (say $\alpha^q = 1$), then its conjugates are roots of unity too (since they too are roots of $x^q - 1 = 0$). Hence, since the $b$ are the elementary symmetric functions of the roots of \FR{0-69}{(69)},
\[|b_0| \leq 1, |b_1| \leq \binom{m}{1}, |b_2| \leq \binom{m}{2}, \cdots, |b_{m-1}| \leq \binom{m}{m-1}.\]
For fixed $n$, then, only finitely many equations \FR{0-69}{(69)} come into consideration.

\AtKey{\Here-th-t-136}\textbf{Theorem 136:} \emph{Let $r > 0$. Then there are $r$ units $\eta_1, \cdots, \eta_r$ in the field such that the determinant satisfies}
\FA{0-70}\[\begin{vmatrix} \log|\eta_1^{(1)}| & \cdots & \log|\eta_r^{(1)}| \\ \dots & \dots & \dots \\ \log|\eta_1^{(r)}| & \cdots & \log|\eta_r^{(r)}| \end{vmatrix} \neq 0. \tag{70}\]
\emph{(Eo ipso $\eta_1, \cdots, \eta_r$ are then distinct.)}

\textbf{Proof:} Using Theorem \Go{\Here-th-t-133}{133}, start with $\gamma_1 = 1, \gamma_2 = \cdots = \gamma_r = 0$ and choose a unit $\eta_1$ with
\[\log|\eta_1^{(1)}| \neq 0;\]
then, if $r > 1$, start with $\gamma_1 = -\log|\eta_1^{(2)}|, \gamma_2 = \log|\eta_1^{(1)}| \neq 0, \gamma_3 = \cdots = \gamma_r = 0$ and choose a unit $\eta_2$ with
\[\begin{vmatrix} \log|\eta_1^{(1)}| & \log|\eta_2^{(1)}| \\ \log|\eta_1^{(2)}| & \log|\eta_2^{(2)}| \end{vmatrix} \neq 0,\]
and so on up to \FR{0-70}{(70)}, with $\gamma_1, \cdots, \gamma_r$ finally denoting the cofactors of the last column of the determinant in \FR{0-70}{(70)}, the last of which does not vanish.

\AtKey{\Here-th-t-137}\textbf{Theorem 137:} \emph{Let $w$ denote the number of roots of unity in the field, finite by Theorem \Go{\Here-th-t-135}{135}. 1. If $r = 0$, the field contains no units other than these $w$ roots of unity. 2. If $r > 0$, there is a system of $r$ units $\varepsilon_1, \cdots, \varepsilon_r$ such that the expression}
\[\varrho\varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r},\]
\emph{where $\varrho$ independently runs through all $w$ roots of unity of the field and $a_1, \cdots, a_r$ independently run through all rational integers, represents all units $H$ of the field, each only once.}

\Pg{50}\textbf{Proof:} 1. Let $r = 0$. For the field of rational numbers everything is clear, since $\pm 1$ are the units. Let $n = 2, r_1 = 0, r_2 = 1$, then, that is, let the field be of degree two and nonreal. We have to prove that every unit is a root of unity. If $\varepsilon$ is a unit other than $\pm 1$, then $N(\varepsilon) = |\varepsilon|^2 = \pm 1$, so $|\varepsilon|^2 = 1, |\varepsilon| = 1, |S(\varepsilon)| < |\varepsilon| + |\varepsilon| = 2$; thus $\varepsilon$ satisfies one of the equations $x^2 + x + 1 = 0$, $x^2 + 1 = 0$, $x^2 - x + 1 = 0$, all of whose roots are roots of unity.

2. Let $r > 0$. Let $\eta_1, \cdots, \eta_r$ be any system of units satisfying \FR{0-70}{(70)}. Let $H$ be any unit of the field. By \FR{0-70}{(70)} there are real numbers $\mu_1, \cdots, \mu_r$ such that
\[\log|H^{(k)}| = \sum\limits_{l=1}^{r} \mu_l \log|\eta_l^{(k)}|, \qquad 1 \leq k \leq r.\]
Put $\mu_l = m_l + \tau_l$, with $m_l$ a rational integer, $0 \leq \tau_l < 1$ $(1 \leq l \leq r)$, that is, with $m_l$ equal to the greatest rational integer $\leq \mu_l$, and put
\[\sum\limits_{l=1}^{r} \tau_l \log|\eta_l^{(k)}| = \nu_k\]
$(1 \leq k \leq r)$. Then
\[|\nu_k| < \sum\limits_{l=1}^{r} \left|\log|\eta_l^{(k)}|\right| = \Omega_k,\]
so that $|\nu_k|$ is below a bound $\Omega$ independent of $H$ and $k$; further,
\FA{0-71}\[\log|H^{(k)}| = \sum\limits_{l=1}^{r} m_l \log|\eta_l^{(k)}| + \nu_k. \tag{71}\]
Now
\[E = \frac{H}{\eta_1^{m_1} \cdots \eta_r^{m_r}}\]
is a unit, and by \FR{0-71}{(71)} for $1 \leq k \leq r$ we have
\[\log|E^{(k)}| = \nu_k.\]
Hence for $1 \leq k \leq r$ we have
\[\left|\log|E^{(k)}|\right| < \Omega;\]
by Theorem \Go{\Here-th-t-132}{132},
\[\sum\limits_{k=1}^{r+1} d_k \log|E^{(k)}| = 0,\]
so
\[\begin{gathered} d_{r+1} \log|E^{(r+1)}| < \Omega \sum\limits_{k=1}^{r} d_k < n\Omega, \\ \log|E^{(r+1)}| < n\Omega.\end{gathered}\]
\Pg{51}Consequently for $1 \leq k \leq n$ we have
\[\begin{gathered} \log|E^{(k)}| < n\Omega, \\ |E^{(k)}| < e^{n\Omega} = N,\end{gathered}\]
where $N$ is independent of $H$ and $k$.

But only finitely many integers $\alpha$ of the field satisfy the condition
\[|\alpha^{(k)}| < N, \qquad 1 \leq k \leq n,\]
since the function
\[\prod\limits_{k=1}^{n} (x - \alpha^{(k)}) = x^n + b_{n-1}x^{n-1} + \cdots + b_0\]
has only finitely many possibilities, the rational $b$ being integers and satisfying
\[|b_0| < N^n, |b_1| < \binom{n}{1} N^{n-1}, \cdots, |b_{n-1}| < \binom{n}{n-1} N.\]
Thus $E$ belongs to a finite range of values.

There are therefore finitely many distinct units $H_1, \cdots, H_u$ such that every unit is of the form
\FA{0-72}\[H = H_v \eta_1^{m_1} \cdots \eta_r^{m_r} \qquad (1 \leq v \leq u). \tag{72}\]
For each $v$, the numbers $1, H_v, \cdots, H_v^u$ are units; since these are $u + 1$ numbers (distinct or not), by \FR{0-72}{(72)} at least two of them are of the form
\[H_{v_0} \eta_1^{m_1'} \cdots \eta_r^{m_r'}, \quad H_{v_0} \eta_1^{m_1''} \cdots \eta_r^{m_r''}\]
with the same $v_0$. Their quotient is of the form $\eta_1^{q_1} \cdots \eta_r^{q_r}$. Consequently for each $v$ there is a rational integer $j_v > 0$ such that
\[H_v^{j_v} = \eta_1^{q_1} \cdots \eta_r^{q_r}.\]
If $j$ denotes the least common multiple of the $j_v$ $(1 \leq v \leq u)$, then for each $v$
\FA{0-73}\[H_v^j = \eta_1^{w_1} \cdots \eta_r^{w_r}. \tag{73}\]

Thus for every unit $H$, by \FR{0-72}{(72)} and \FR{0-73}{(73)},
\[H^j = \eta_1^{t_1} \cdots \eta_r^{t_r},\]
so
\FA{0-74}\[\log|H^{(k)}| = \frac{\sum\limits_{l=1}^{r} t_l \log|\eta_l^{(k)}|}{j} \qquad (1 \leq k \leq n). \tag{74}\]

I will now find $r$ units $\varepsilon_1, \cdots, \varepsilon_r$ such that for every unit $H$
\FA{0-75}\[\log|H^{(k)}| = \sum\limits_{m=1}^{r} a_m \log|\varepsilon_m^{(k)}| \qquad (1 \leq k \leq n) \tag{75}\]
with rational integers $a_m$.

\Pg{52}For each $m$ in the range $1 \leq m \leq r$, choose $\varepsilon_m$ so that for $1 \leq k \leq n$
\[\log|\varepsilon_m^{(k)}| = \frac{\sum\limits_{l=1}^{m} t_{ml} \log|\eta_l^{(k)}|}{j},\]
with $t_{mm} > 0$ and as small as possible. There is such an $\varepsilon_m$, since
\[\log|\eta_m^{(k)}| = \frac{j \log|\eta_m^{(k)}|}{j}.\]
I claim that these $\varepsilon_m$ satisfy condition \FR{0-75}{(75)}. For let $H$ be any unit. In \FR{0-74}{(74)}, $t_r$ is divisible by $t_{rr}$; for $t_r = a_r t_{rr} + s_r$, $0 \leq s_r < t_{rr}$, gives
\[\begin{gathered} \log\left|\left(\frac{H}{\varepsilon_r^{a_r}}\right)^{(k)}\right| = \frac{\sum\limits_{l=1}^{r-1} t_l' \log|\eta_l^{(k)}| + s_r \log|\eta_r^{(k)}|}{j}. \\ s_r = 0.\end{gathered}\]
From
\[\log\left|\left(\frac{H}{\varepsilon_r^{a_r}}\right)^{(k)}\right| = \frac{\sum\limits_{l=1}^{r-1} t_l' \log|\eta_l^{(k)}|}{j}\]
it follows in the same way that $t_{r-1}' = a_{r-1}t_{r-1,r-1}$, so
\[\log\left|\left(\frac{H}{\varepsilon_r^{a_r} \varepsilon_{r-1}^{a_{r-1}}}\right)^{(k)}\right| = \frac{\sum\limits_{l=1}^{r-2} t_l'' \log|\eta_l^{(k)}|}{j},\]
and so on up to
\FA{0-76}\[\log\left|\left(\frac{H}{\varepsilon_r^{a_r} \cdots \varepsilon_1^{a_1}}\right)^{(k)}\right| = 0 \tag{76}\]
\FA{0-75b}\[\log|H^{(k)}| = \sum\limits_{m=1}^{r} a_m \log|\varepsilon_m^{(k)}|. \tag{75}\]

Finally I will show that these $\varepsilon_1, \cdots, \varepsilon_r$ meet the requirements of Theorem \Go{\Here-th-t-137}{137}. For an arbitrary unit $H$ and the $a_m$ that can be found from \FR{0-75b}{(75)}, put
\[\frac{H}{\varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r}} = \varrho.\]
Then by \FR{0-75b}{(75)}, since \FR{0-76}{(76)} follows from it,
\[\log|\varrho^{(k)}| = 0 \qquad (1 \leq k \leq n).\]
By \FR{0-72}{(72)} and \FR{0-73}{(73)},
\[\varrho^j = \eta_1^{u_1} \cdots \eta_r^{u_r},\]
\Pg{53}so
\[\sum\limits_{m=1}^{r} u_m \log |\eta_m^{(k)}| = 0 \qquad (1 \leq k \leq r),\]
hence by \FR{0-70}{(70)}
\[\begin{gathered} u_1 = \cdots = u_r = 0, \\ \varrho^j = 1,\end{gathered}\]
and $\varrho$ is a root of unity.

Thus $\Eta$ has the form
\FA{0-77}\[\Eta = \varrho \varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r}, \tag{77}\]
where $\varrho$ is a root of unity and the $a$ are rational integers.

It remains only to show that the $a$ in this expression are uniquely determined by $\Eta$; then $\varrho$ is uniquely determined too, and the $\varrho$ occurring in \FR{0-77}{(77)} are all the roots of unity of the field, since every root of unity $\varrho_0$ of the field is $= \varrho_0 \varepsilon_1^0 \cdots \varepsilon_r^0$, so that every root of unity of the field occurs on the right of \FR{0-77}{(77)} as $\varrho$.

From
\[\varrho \varepsilon_1^{a_1} \cdots \varepsilon_r^{a_r} = \varrho' \varepsilon_1^{a'_1} \cdots \varepsilon_r^{a'_r}\]
($\varrho$, $\varrho'$ roots of unity, $a$, $a'$ rational integers) it follows for $1 \leq k \leq r$ that
\[\begin{gathered} \sum\limits_{m=1}^{r} a_m \log |\varepsilon_m^{(k)}| = \sum\limits_{m=1}^{r} a'_m \log |\varepsilon_m^{(k)}|, \\ \sum\limits_{m=1}^{r} (a_m - a'_m) \log |\varepsilon_m^{(k)}| = 0,\end{gathered}\]
so it suffices to show that the determinant satisfies
\FA{0-78}\[\left| \log |\varepsilon_m^{(k)}| \right| \neq 0. \tag{78}\]
But from
\[\begin{aligned} \eta_1 &= \varrho_1 \varepsilon_1^{a_{11}} \cdots \varepsilon_r^{a_{1r}}, \\ \dots & \dots \\ \eta_r &= \varrho_r \varepsilon_1^{a_{r1}} \cdots \varepsilon_r^{a_{rr}}\end{aligned}\]
it follows that
\[\log |\eta_m^{(k)}| = \sum\limits_{l=1}^{r} a_{ml} \log |\varepsilon_l^{(k)}| \qquad (1 \leq k \leq r),\]
hence for the determinants
\FA{0-79}\[\left| \log |\eta_m^{(k)}| \right| = |a_{mk}| \left| \log |\varepsilon_m^{(k)}| \right|, \tag{79}\]
so that \FR{0-78}{(78)} does indeed follow from \FR{0-70}{(70)}.

\AtKey{\Here-th-d-39}\textbf{Definition 39:} \emph{Let $r > 0$. Every system $\varepsilon_1, \cdots, \varepsilon_r$ in the sense of Theorem \Go{\Here-th-t-137}{137} is called a \Example{41}system of \Example{23}fundamental units of the field.}

\AtKey{\Here-th-t-138}\Pg{54}\textbf{Theorem 138:} \emph{For every system of fundamental units the determinant}
\FA{0-80}\[\left| \log |\varepsilon_m^{(k)}| \right| \qquad \left(\begin{matrix} m = 1, \cdots, r \\ k = 1, \cdots, r \end{matrix}\right) \tag{80}\]
\emph{has the same absolute value.}

\textbf{Proof:} Let $\varepsilon_1, \cdots, \varepsilon_r$; $\Epsilon_1, \cdots, \Epsilon_r$ be two systems of fundamental units, and let \FR{0-78}{(78)} hold for the first. From the relations
\[\begin{aligned} \left| \log |\Epsilon_m^{(k)}| \right| &= g \left| \log |\varepsilon_m^{(k)}| \right|, \\ \left| \log |\varepsilon_m^{(k)}| \right| &= g' \left| \log |\Epsilon_m^{(k)}| \right|,\end{aligned}\]
derived as in \FR{0-79}{(79)}, where $g$, $g'$ are rational integers, we have
\[\left| \log |\varepsilon_m^{(k)}| \right| = gg' \left| \log |\varepsilon_m^{(k)}| \right|,\]
so by \FR{0-78}{(78)}
\[\begin{gathered} gg' = 1, \\ g = \pm 1, \\ \left| \log |\Epsilon_m^{(k)}| \right| = \pm \left| \log |\varepsilon_m^{(k)}| \right|.\end{gathered}\]

\AtKey{\Here-th-t-139}\textbf{Theorem 139:} \emph{The absolute value $M$ of the determinant \FR{0-80}{(80)} for any system of fundamental units is also independent of $\vartheta$, and is thus a positive number depending only on the field.}

\textbf{Proof:} If $\Theta$ is another number determining the field, then $\Theta = \psi(\vartheta)$; by Theorems \Go{\Here-th-t-33}{33} and \Go{\Here-th-t-35}{35}, the conjugates of $\Theta$ are $\Theta_1 = \psi(\vartheta_1), \cdots, \Theta_n = \psi(\vartheta_n)$. From $\varepsilon_m = g_m(\Theta) = g_m(\psi(\vartheta))$ it follows that $g_m(\Theta_k) = g_m(\psi(\vartheta_k)) = \varepsilon_m^{(k)}$ in the old sense, so that $\varepsilon_m^{(k)}$ itself is independent of $\vartheta$.

\KOpening{P2}{1}{\Pg{55}Part Two.}{Analytic ideal theory.}{Part Two. Analytic ideal theory}

\KOpening{C1}{2}{Chapter One.}{Continuation of the Dedekind zeta function.}{Chapter One. Continuation of the Dedekind zeta function}

\setcounter{footnote}{0}\PaperStart{11}{§ 10. Simplest properties of the Dedekind zeta function}
\SecTitle{§~10.}{Simplest properties of the Dedekind zeta function.}

\AtKey{\Here-th-t-140}\textbf{Theorem 140:} \emph{The series over all prime ideals $\mathfrak{p}$ of the field,}
\FA{0-81}\[\sum\limits_{\mathfrak{p}} \frac{1}{N\mathfrak{p}^s}, \tag{81}\]
\emph{converges for $s > 1$.}

\textbf{Preliminary remark:} $N\mathfrak{p}^s$ means $(N\mathfrak{p})^s$. I leave out the parentheses, since $N(\mathfrak{p}^s)$ means the same thing for rational integer $s \geq 0$ and otherwise has no meaning; likewise later for complex $s$ and $N\mathfrak{a}^s$. The order of the terms in the assertion does not matter, since they are $> 0$.

\textbf{Proof:} Every prime ideal $\mathfrak{p}$ divides exactly one prime number $p$, and by Theorem \Go{\Here-th-t-107}{107} we then have $N\mathfrak{p} = p^f$, $1 \leq f \leq n$. At most $n$ distinct prime ideals divide $p$, since from $[p] = \mathfrak{p}_1 \mathfrak{p}_2 \cdots \mathfrak{p}_q$ it follows that
\[\begin{gathered} p^n = N[p] = N\mathfrak{p}_1 \cdot N\mathfrak{p}_2 \cdots N\mathfrak{p}_q = p^{f_1} p^{f_2} \cdots p^{f_q}, \\ n = f_1 + \cdots + f_q \geq q.\end{gathered}\]
The partial sum of \FR{0-81}{(81)} over the distinct $\mathfrak{p}$ belonging to $p$ is therefore
\[\leq \sum\limits_{Q=1}^{q} \frac{1}{p^{f_Q s}} \leq \frac{n}{p^s},\]
and as is well known,
\[\sum\limits_{p} \frac{1}{p^s}\]
converges, since even
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
converges.

\AtKey{\Here-th-t-141}\Pg{56}\textbf{Theorem 141:} \emph{From now on, for $y > 0$ and complex $s = \sigma + ti$, let $y^s$ denote the \Example{18}entire function $e^{s \log y}$ of $s$, in which $\log y$ denotes the real logarithm.}

\emph{1. Then for $\sigma > 1$ the product}
\FA{0-82}\[\prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} \tag{82}\]
\emph{converges to a nonzero limit independent of the order of the factors.}

\emph{2. Further, the sum over all ideals $\mathfrak{a}$,}
\FA{0-83}\[\sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^s} = \zeta(s), \tag{83}\]
\emph{is absolutely convergent for $\sigma > 1$.}

\emph{3. Finally, for $\sigma > 1$,}
\FA{0-84}\[\prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} = \zeta(s), \tag{84}\]
\emph{so that $\zeta(s)$ does not vanish for $\sigma > 1$.}

\textbf{Proof:} 1. The convergence of the product, in any order, to a nonzero value follows from the well-known fact that every
\[\prod\limits_{m} \frac{1}{1 - u_m}\]
in which all $|u_m| \leq \frac{1}{2}$ and $\sum\limits_{m} |u_m|$ converges has this property. (Indeed,
\[\frac{1}{1 - u_m} = e^{u_m + \frac{1}{2} u_m^2 + \frac{1}{3} u_m^3 + \cdots},\]
and the absolute value of the exponent is
\[\leq |u_m| + |u_m|^2 + |u_m|^3 + \cdots = \frac{|u_m|}{1 - |u_m|} \leq 2 |u_m|.).\]
Here, for $\sigma > 1$, every $\left| \frac{1}{N\mathfrak{p}^s} \right| = \frac{1}{N\mathfrak{p}^\sigma} < \frac{1}{2^1}$, and $\sum\limits_{\mathfrak{p}} \frac{1}{N\mathfrak{p}^\sigma}$ is convergent by Theorem \Go{\Here-th-t-140}{140}.

2. I now order the $\mathfrak{p}$ in the product \FR{0-82}{(82)} by increasing norms; the order of the $\mathfrak{p}$ with the same norm does not matter. Then for $\sigma > 1$ and every $x$ greater than the least prime ideal norm, by Theorems \Go{\Here-th-t-85}{85} and \Go{\Here-th-t-97}{97},
\[\prod\limits_{N\mathfrak{p} \leq x} \frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} = \prod\limits_{N\mathfrak{p} \leq x} \left( 1 + \frac{1}{N\mathfrak{p}^s} + \frac{1}{N\mathfrak{p}^{2s}} + \frac{1}{N\mathfrak{p}^{3s}} + \cdots \right) = \sideset{}{'}\sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^s},\]
\Pg{57}where $\mathfrak{a}$ in $\Sigma'$ runs through all ideals divisible by no prime ideal of norm $> x$. But these $\mathfrak{a}$ include all ideals whose own norm is $\leq x$. Thus for $\sigma > 1$
\FA{0-85}\[\prod\limits_{N\mathfrak{p}\leq x} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}} = \sum\limits_{N\mathfrak{a}\leq x} \frac{1}{N\mathfrak{a}^s} + \sideset{}{'}\sum\limits_{N\mathfrak{a}>x} \frac{1}{N\mathfrak{a}^s}. \tag{85}\]
From \FR{0-85}{(85)} it follows for $s > 1$ that
\[\sum\limits_{N\mathfrak{a}\leq x} \frac{1}{N\mathfrak{a}^s} < \prod\limits_{N\mathfrak{p}\leq x} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}} < \prod\limits_{\mathfrak{p}} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}}\]
(since all the factors of this product are $> 1$). Thus, for $s > 1$, in a particular ordering all the partial sums of the series \FR{0-83}{(83)}, which has positive terms, are bounded. Hence \FR{0-83}{(83)} converges for $s > 1$, and so converges absolutely for $\sigma > 1$, since
\[\left|\frac{1}{N\mathfrak{a}^s}\right| = \frac{1}{N\mathfrak{a}^\sigma}.\]

3. For $\sigma > 1$, it follows from \FR{0-85}{(85)} that
\[\left|\prod\limits_{N\mathfrak{p}\leq x} \frac{1}{1-\frac{1}{N\mathfrak{p}^s}} - \sum\limits_{N\mathfrak{a}\leq x} \frac{1}{N\mathfrak{a}^s}\right| = \left|\sideset{}{'}\sum\limits_{N\mathfrak{a}>x} \frac{1}{N\mathfrak{a}^s}\right| \leq \sum\limits_{N\mathfrak{a}>x} \frac{1}{N\mathfrak{a}^\sigma},\]
where the right-hand side, as the remainder of a convergent series, tends to 0 as $x \to \infty$. This proves \FR{0-84}{(84)}.

\AtKey{\Here-th-t-142}\textbf{Theorem 142:} \emph{Let $F(m)$ denote the number of ideals of the field of norm $m$, and further, for each ideal class, let $F(m; \mathfrak{K})$ denote the number of ideals of the class $\mathfrak{K}$ of norm $m$, so that}
\[F(m) = \sum\limits_{\mathfrak{K}} F(m; \mathfrak{K}).\]
\emph{Then the series, absolutely convergent in the half-plane $\sigma > 1$ by Theorem} \Go{\Here-th-t-141}{141},
\[\sum\limits_{m=1}^{\infty} \frac{F(m)}{m^s} = \sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^s} = \zeta(s)\]
\emph{and}
\[\sum\limits_{m=1}^{\infty} \frac{F(m; \mathfrak{K})}{m^s} = \sum\limits_{\mathfrak{a} \text{\emph{ in }} \mathfrak{K}} \frac{1}{N\mathfrak{a}^s} = \zeta(s; \mathfrak{K})\]
\emph{are \Example{21}uniformly convergent for $\sigma > 1 + \delta$, $\delta > 0$, and thus define regular analytic functions for $\sigma > 1$.}

\Pg{58}\textbf{Proof:}
\[\left.\begin{array}{c} \left|\dfrac{F(m)}{m^s}\right| \\ \left|\dfrac{F(m; \mathfrak{K})}{m^s}\right| \end{array}\right\} \leq \frac{F(m)}{m^{1+\delta}}.\]

\AtKey{\Here-th-t-143}\textbf{Theorem 143:} \emph{For $\sigma > 1$, if $\mathfrak{a}$ is any ideal of the class $\mathfrak{K}^{-1}$ inverse to $\mathfrak{K}$ (see Definition} \Go{\Here-th-d-37}{37}\emph{), then}
\[N\mathfrak{a}^{-s}\zeta(s; \mathfrak{K}) = \sideset{}{'}\sum\limits_{\xi} \frac{1}{|N\xi|^s},\]
\emph{where $\xi$ runs through one number from each set of associate numbers $\neq 0$ of the ideal $\mathfrak{a}$.}

\textbf{Proof:} For $\sigma > 1$,
\[\zeta(s; \mathfrak{K}) = \sum\limits_{\mathfrak{b} \text{ in } \mathfrak{K}} \frac{1}{N\mathfrak{b}^s}.\]
If $\mathfrak{b}$ is an ideal in $\mathfrak{K}$, then $\mathfrak{a}\mathfrak{b}$ is a principal ideal $[\xi]$ divisible by $\mathfrak{a}$, and every principal ideal $[\xi]$ divisible by $\mathfrak{a}$ is such that in $[\xi] = \mathfrak{a}\mathfrak{b}$ the factor $\mathfrak{b}$ belongs to the class $\mathfrak{K}$. Since
\[|N\xi| = N[\xi] = N\mathfrak{a}N\mathfrak{b},\]
we thus have
\[\zeta(s; \mathfrak{K}) = \sideset{}{'}\sum\limits_{\xi} \left(\frac{N\mathfrak{a}}{|N\xi|}\right)^s = N\mathfrak{a}^s \sideset{}{'}\sum\limits_{\xi} \frac{1}{|N\xi|^s}.\]

\setcounter{footnote}{0}\PaperStart{12}{§ 11. Lemmas on theta functions}
\SecTitle{§~11.}{Lemmas on \Example{44}theta functions.}

\AtKey{\Here-th-d-40}\textbf{Definition 40:} \emph{Let $(\alpha_{kl})$, for $1 \leq k \leq n$, $1 \leq l \leq n$, be a real symmetric matrix $(\alpha_{kl} = \alpha_{lk})$. The corresponding quadratic form}
\[\begin{aligned} Q(x_1, \cdots, x_n) = \sum\limits_{k,l=1}^{n} \alpha_{kl}x_kx_l = \alpha_{11}x_1^2 &+ 2\alpha_{12}x_1x_2 + \cdots + 2\alpha_{1n}x_1x_n \\ &+ \alpha_{22}x_2^2 + \cdots + \alpha_{nn}x_n^2,\end{aligned}\]
\emph{or $Q(x_k)$ for short, in the $n$ real variables $x_1, \cdots, x_n$ is called positive definite, or simply definite, if $Q \geq 0$ always and $Q > 0$ everywhere except at $x_1 = x_2 = \cdots = x_n = 0$. The determinant}
\[|\alpha_{kl}| = D\]
\emph{is called the \Example{10}determinant of the form $Q$.}

\AtKey{\Here-th-t-144}\textbf{Theorem 144:} 1. \emph{For $n > 1$, a definite form $Q(x_1, \cdots, x_n)$ has the form}
\FA{0-86}\[Q(x_1, \cdots, x_n) = \frac{1}{\alpha_{11}}(\alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n)^2 + R(x_2, \ldots, x_n), \tag{86}\]
\emph{where $R$ is a definite form in the $n - 1$ variables $x_2, \cdots, x_n$.}

\Pg{59}2. \emph{If $D_1$ is the determinant of $R$, then}
\FA{0-87}\[D = \alpha_{11}D_1. \tag{87}\]

3. \emph{For all $n \geq 1$, $D > 0$.}

\textbf{Proof:} Since $Q$ is definite, $\alpha_{11} > 0$; for if $\alpha_{11} \leq 0$, then $Q \leq 0$ for the values $x_1 = 1, x_2 = \cdots = x_n = 0$. If $n = 1$, this proves the (only) assertion $D > 0$, since $D = \alpha_{11}$. Now let $n > 1$.

1. The expression
\[Q(x_1, \cdots, x_n) - \frac{1}{\alpha_{11}}\left(\alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n\right)^2\]
is independent of $x_1$, as the terms in $x_1^2$, $x_1x_2, \cdots, x_1x_n$ show, and so is of the form
\[R(x_2, \cdots, x_n) = \sum\limits_{k,l=2}^{n} \beta_{kl}x_kx_l, \qquad \beta_{kl} = \beta_{lk},\]
where, by the way,
\FA{0-88}\[\beta_{kl} = \alpha_{kl} - \frac{\alpha_{1k}\alpha_{1l}}{\alpha_{11}}. \tag{88}\]
If the quadratic form $R$ in $x_2, \cdots, x_n$ were not definite, there would be values of $x_2, \cdots, x_n$, not all zero, for which $R \leq 0$. If for these values $x_1$ were determined from
\[\alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n = 0,\]
then $Q \leq 0$ at the corresponding point $x_1, x_2, \cdots, x_n$, contrary to the hypothesis.

2. In general, if a quadratic form
\[T(y_1, \cdots, y_n) = \sum\limits_{k,l=1}^{n} \gamma_{kl}y_ky_l \qquad (\gamma_{kl} = \gamma_{lk})\]
goes over under the linear substitution
\[y_k = \sum\limits_{l=1}^{n} \mu_{kl}x_l \qquad (1 \leq k \leq n)\]
into
\[U(x_1, \cdots, x_n) = \sum\limits_{k,l} \eta_{kl}x_kx_l \qquad (\eta_{kl} = \eta_{lk}),\]
then for the matrices ($k$ the row, $l$ the column) we have
\FA{0-89}\[(\eta_{kl}) = (\mu_{lk})(\gamma_{kl})(\mu_{kl}), \tag{89}\]
as follows from
\[T(y_1, \cdots, y_n) = \sum\limits_{q,r} \gamma_{qr}y_qy_r = \sum\limits_{q,r} \gamma_{qr} \sum\limits_{k} \mu_{qk}x_k \sum\limits_{l} \mu_{rl}x_l = \sum\limits_{k,l} x_kx_l \sum\limits_{q,r} \mu_{qk}\gamma_{qr}\mu_{rl}\]
(where $\sum\limits_{q,r} \mu_{qk}\gamma_{qr}\mu_{rl} = \sum\limits_{q,r} \mu_{qk}\gamma_{rq}\mu_{rl} = \sum\limits_{q,r} \mu_{rk}\gamma_{qr}\mu_{ql} = \sum\limits_{q,r} \mu_{ql}\gamma_{qr}\mu_{rk}$).

\Pg{60}Now the form
\[T(y_1, \cdots, y_n) = \frac{1}{\alpha_{11}}y_1^2 + R(y_2, \cdots, y_n)\]
has determinant
\[\begin{vmatrix} \frac{1}{\alpha_{11}} & 0 & \cdots & 0 \\ 0 & \beta_{22} & \cdots & \beta_{2n} \\ \dots & \dots & \dots & \dots \\ 0 & \beta_{n2} & \cdots & \beta_{nn} \end{vmatrix} = \frac{1}{\alpha_{11}}D_1\]
and goes over under the substitution
\[y_1 = \alpha_{11}x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n, y_2 = x_2, \cdots, y_n = x_n\]
into $Q(x_1, \cdots, x_n)$, so by \FR{0-89}{(89)}, taking the determinants of the matrices at once,
\[D = \alpha_{11}\frac{1}{\alpha_{11}}D_1\alpha_{11} = \alpha_{11}D_1.\]

3. If the assertion $D > 0$ is already proved for $n - 1$, then $D_1 > 0$, so by \FR{0-87}{(87)}
\[D > 0.\]

\AtKey{\Here-th-t-145}\textbf{Theorem 145:} \emph{If $Q(x_1, \cdots, x_n)$ is definite and $(A_{kl})$ denotes the inverse of $(\alpha_{kl})$, eo ipso also symmetric, then the form of determinant $D' = \frac{1}{D}$,}
\[Q'(x_1, \cdots, x_n) = \sum\limits_{k,l} A_{kl}x_kx_l,\]
\emph{is also definite, and $Q'(y_1, \cdots, y_n)$ goes over under the substitution}
\FA{0-90}\[y_k = \sum\limits_{l} \alpha_{kl}x_l \tag{90}\]
\emph{into $Q(x_1, \cdots, x_n)$.}

\textbf{Proof:} The second assertion follows from \FR{0-89}{(89)}, since
\[(\alpha_{lk})(A_{kl})(\alpha_{kl}) = (\alpha_{lk}) = (\alpha_{kl}).\]
Thus except at $y_1 = \cdots = y_n = 0$ we always have $Q'(y_1, \cdots, y_n) > 0$, since otherwise \FR{0-90}{(90)} would give a point $(x_l)$ other than the origin with $Q(x_1, \cdots, x_n) \leq 0$; so $Q'(x_1, \cdots, x_n)$ is definite.

\AtKey{\Here-th-d-41}\textbf{Definition 41:} \emph{The form $Q'$ of Theorem} \Go{\Here-th-t-145}{145} \emph{is called the inverse of $Q$.}

\AtKey{\Here-th-t-146}\textbf{Theorem 146:} \emph{$Q$ is the inverse of $Q'$.}
\[(Q')' = Q.\]

\textbf{Proof:} The inverse of the matrix $(A_{kl})$ is $(\alpha_{kl})$.

\AtKey{\Here-th-t-147}\Pg{61}\textbf{Theorem 147:} \emph{If, for $n > 1$, $R(x_2, \cdots, x_n)$ has the same meaning as in Theorem \Go{\Here-th-t-144}{144} and $R'(x_2, \cdots, x_n)$ is its inverse, then}
\FA{0-91}\[Q'(x_1, \cdots, x_n) = \frac{1}{\alpha_{11}} x_1^2 + R'(x_2 - \frac{\alpha_{12}}{\alpha_{11}} x_1, \cdots, x_n - \frac{\alpha_{1n}}{\alpha_{11}} x_1). \tag{91}\]

\textbf{Proof:} If we introduce the $x_l$ into
\[\frac{1}{\alpha_{11}} y_1^2 + R'(y_2 - \frac{\alpha_{12}}{\alpha_{11}} y_1, \cdots, y_n - \frac{\alpha_{1n}}{\alpha_{11}} y_1)\]
by means of \FR{0-90}{(90)}, then, since
\[y_k - \frac{\alpha_{1k}}{\alpha_{11}} y_1 = \sum\limits_{l=1}^{n} (\alpha_{kl} - \frac{\alpha_{1k}}{\alpha_{11}} \alpha_{1l}) x_l = \sum\limits_{l=2}^{n} (\alpha_{kl} - \frac{\alpha_{1k}}{\alpha_{11}} \alpha_{1l}) x_l = \sum\limits_{l=2}^{n} \beta_{kl} x_l \qquad (2 \leq k \leq n)\]
(see \FR{0-88}{(88)}), this form goes over into
\[\frac{1}{\alpha_{11}} (\alpha_{11} x_1 + \cdots + \alpha_{1n} x_n)^2 + R' \left( \sum\limits_{l=2}^{n} \beta_{2l} x_l, \cdots, \sum\limits_{l=2}^{n} \beta_{nl} x_l \right),\]
which by Theorem \Go{\Here-th-t-145}{145} is
\[= \frac{1}{\alpha_{11}} (\alpha_{11} x_1 + \cdots + \alpha_{1n} x_n)^2 + R(x_2, \cdots, x_n) = Q(x_1, \cdots, x_n);\]
hence by Theorem \Go{\Here-th-t-145}{145} the right-hand side of \FR{0-91}{(91)} is the inverse form to $Q(x_1, \cdots, x_n)$.

\AtKey{\Here-th-t-148}\textbf{Theorem 148:} \emph{If $Q$ is definite, there is a positive quantity $\eta$ depending only on the $\alpha_{kl}$ such that always}
\[Q(x_1, \cdots, x_n) \geq \eta (x_1^2 + \cdots + x_n^2).\]

\textbf{Proof:} If this theorem (trivial for $n = 1$) is assumed proved for $n - 1$ in the case $n > 1$, then by \FR{0-86}{(86)},
\[Q(x_1, \cdots, x_n) \geq R(x_2, \cdots, x_n) \geq \eta_1 (x_2^2 + \cdots + x_n^2) \geq \eta_1 x_n^2,\]
where the positive $\eta_1$ depends only on the $\alpha_{kl}$. Since the variable $x_n$ has no precedence over the others, there is an $\eta_2 > 0$ depending only on the $\alpha_{kl}$ such that for $1 \leq k \leq n$
\[Q(x_1, \cdots, x_n) \geq \eta_2 x_k^2,\]
so
\[Q(x_1, \cdots, x_n) \geq \frac{1}{n} (\eta_2 x_1^2 + \cdots + \eta_2 x_n^2) = \frac{\eta_2}{n} (x_1^2 + \cdots + x_n^2) = \eta (x_1^2 + \cdots + x_n^2).\]

\AtKey{\Here-th-t-149}\textbf{Theorem 149:} \emph{Let $Q(x_1, \cdots, x_n)$ be definite; let $\gamma_1, \cdots, \gamma_n, \delta_1, \cdots, \delta_n$ be arbitrary complex constants. Then the series over all lattice points of $n$-dimensional space,}
\[\sum\limits_{x_1, \cdots, x_n = -\infty}^{\infty} e^{-\pi Q(x_1 + \gamma_1, \cdots, x_n + \gamma_n) + 2\pi i (\delta_1 x_1 + \cdots + \delta_n x_n)} = \vartheta(\gamma, \delta; Q),\]
\emph{is absolutely convergent.}

\Pg{62}\textbf{Proof:} We have\footnote{$\mathfrak{R} z$ denotes the real part $u$ of the complex number $z = u + vi$.} $|e^z| = e^{\mathfrak{R} z}$; the exponent of the general term of the series has the form $-\pi Q(x_1, \cdots, x_n) + \varepsilon_1 x_1 + \cdots + \varepsilon_n x_n + \varepsilon$, where $\varepsilon_1, \cdots, \varepsilon_n, \varepsilon$ depend only on the $\alpha$, $\gamma$, $\delta$, not on the $x$; its real part $-\pi Q(x_1, \cdots, x_n) + \mathfrak{R}\varepsilon_1 \cdot x_1 + \cdots + \mathfrak{R}\varepsilon_n \cdot x_n + \mathfrak{R}\varepsilon$ is by Theorem \Go{\Here-th-t-148}{148}
\[\leq -\pi \eta (x_1^2 + \cdots + x_n^2) + \mathfrak{R}\varepsilon_1 \cdot x_1 + \cdots + \mathfrak{R}\varepsilon_n \cdot x_n + \mathfrak{R}\varepsilon,\]
and the series
\[\sum\limits_{x = -\infty}^{\infty} e^{-\pi \eta x^2 + \varrho x}\]
($\varrho$ real) converges, since for all sufficiently large $|x|$ we have
\[-\pi \eta x^2 + \varrho x < -|x|,\]
and the geometric series $\sum\limits_{x=0}^{\infty} e^{-x}$ converges.

\AtKey{\Here-th-t-150}\textbf{Theorem 150:} \emph{We have}
\FA{0-92}\[\vartheta(0, \delta; Q) = \frac{1}{\sqrt{D}} \vartheta(\delta, 0; Q'), \tag{92}\]
\emph{where $D$ is the determinant of $Q$ and $Q'$ is the inverse form.}

\textbf{Preliminary remark:} I need this theorem only for $\delta_1 = \cdots = \delta_n = 0$; but introducing the $\delta$ is useful for the proof by induction.

\textbf{Proof:} 1. Let $n = 1$. I start from the formula
\FA{0-93}\[\sum\limits_{m = -\infty}^{\infty} e^{-m^2 \pi y - 2m\pi\alpha y} = \frac{1}{\sqrt{y}} e^{\pi \alpha^2 y} \sum\limits_{m = -\infty}^{\infty} e^{-m^2 \frac{\pi}{y} - 2m\pi i\alpha} \tag{93}\]
\FA{0-94}\[= \frac{1}{\sqrt{y}} \sum\limits_{m = -\infty}^{\infty} e^{\pi y \left(\alpha - \frac{mi}{y}\right)^2} \tag{94}\]
for $y > 0$, $\alpha \gtreqless 0$. For the proof of \FR{0-93}{(93)} I refer to pp. 277--280 of my \emph{Handbuch der Lehre von der Verteilung der Primzahlen}, where, following Landsberg, I gave a proof of it entirely independent of the rest of that book.

Consequently \FR{0-93}{(93)}, that is, \FR{0-94}{(94)}, also holds for complex $\alpha$ and $y > 0$; for at fixed $y > 0$ the general term of each sum in \FR{0-93}{(93)} is an entire function of $\alpha$, and both series in \FR{0-93}{(93)} are uniformly convergent in every fixed disk $|\alpha| < c$ of the $\alpha$-plane; for when $|m| > M$, where $M = M(y, c)$ is independent of $\alpha$, the real part of the exponent on the left is $< -|m|$, and on the right likewise $< -|m|$.

\Pg{63}In \FR{0-94}{(94)} I put $y = \alpha_{11}$, $\alpha = -\frac{i}{\alpha_{11}} \delta_1$, $m = x_1$. Then I get
\FA{0-95}\[\begin{aligned} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\pi \alpha_{11} x_1^2 + 2\pi i \delta_1 x_1} &= \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{\pi \alpha_{11} \left(-\frac{i}{\alpha_{11}} \delta_1 - \frac{x_1 i}{\alpha_{11}}\right)^2} \\ &= \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1)^2},\end{aligned} \tag{95}\]
that is, since $Q'(x_1) = \frac{1}{\alpha_{11}} x_1^2$, assertion \FR{0-92}{(92)}.

2. Let $n > 1$. I assume the theorem proved for $n - 1$. I sum first over $x_1$, note that by \FR{0-86}{(86)}
\[Q(0, x_2, \cdots, x_n) = \frac{1}{\alpha_{11}} (\alpha_{12} x_2 + \cdots + \alpha_{1n} x_n)^2 + R(x_2, \cdots, x_n),\]
put for short
\[\alpha_{12} x_2 + \cdots + \alpha_{1n} x_n = L,\]
and get
\FA{0-96}\[\begin{aligned} \vartheta(0, \delta; Q) &= \sum\limits_{x_1, \cdots, x_n = -\infty}^{\infty} e^{-\pi Q(x_1, \cdots, x_n) + 2\pi i (\delta_1 x_1 + \cdots + \delta_n x_n)} \\ &= \sum\limits_{x_2, \cdots, x_n = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} L^2 - \pi R(x_2, \cdots, x_n) + 2\pi i (\delta_2 x_2 + \cdots + \delta_n x_n)} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\pi \alpha_{11} x_1^2 - 2\pi L x_1 + 2\pi i \delta_1 x_1}.\end{aligned} \tag{96}\]
The inner sum (where $x_2, \cdots, x_n$ are treated as parameters) is a theta series $\vartheta(0, \delta_1 + Li; U)$ for the form $U = \alpha_{11} x_1^2$, so by \FR{0-95}{(95)} it is
\[= \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1 + Li)^2}.\]
Substituting this in \FR{0-96}{(96)} gives an absolutely convergent $n$-fold infinite series, since the real part of the quadratic terms in the exponent,
\[-\frac{\pi}{\alpha_{11}} L^2 - \pi R(x_2, \cdots, x_n) - \frac{\pi}{\alpha_{11}} x_1^2 + \frac{\pi}{\alpha_{11}} L^2 = -\pi \left( \frac{1}{\alpha_{11}} x_1^2 + R(x_2, \cdots, x_n) \right),\]
is $-1$ times a definite form in the $n$ variables. I may therefore sum first over $x_2, \cdots, x_n$, then over $x_1$, and get
\[\vartheta(0, \delta; Q) = \frac{1}{\sqrt{\alpha_{11}}} \sum\limits_{x_1 = -\infty}^{\infty} e^{-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1)^2} \sum\limits_{x_2, \cdots, x_n = -\infty}^{\infty} e^{-\pi R(x_2, \cdots, x_n) + 2\pi i (\delta_2 x_2 + \cdots + \delta_n x_n) - \frac{2\pi i}{\alpha_{11}} (x_1 + \delta_1) L}.\]
For fixed $x_1$ the inner $(n - 1)$-fold sum is now a $\vartheta$ series for the quadratic form $R$, namely
\[\vartheta \left( 0, \delta_k - \frac{x_1 + \delta_1}{\alpha_{11}} \alpha_{1k}; R \right) \qquad (k = 2, \cdots, n);\]
\Pg{64}by the theorem assumed proved, and since by \FR{0-87}{(87)} $R$ has determinant $\frac{D}{\alpha_{11}}$, the inner sum is
\[= \frac{\sqrt{\alpha_{11}}}{\sqrt{D}} \sum\limits_{x_2, \cdots, x_n = -\infty}^{\infty} e^{-\pi R' \left( x_k + \delta_k - \frac{x_1 + \delta_1}{\alpha_{11}} \alpha_{1k} \right)}.\]

To prove assertion \FR{0-92}{(92)} it therefore suffices to verify, identically in $x_1, \cdots, x_n$,
\[-\frac{\pi}{\alpha_{11}} (x_1 + \delta_1)^2 - \pi R' \left( x_k + \delta_k - \frac{x_1 + \delta_1}{\alpha_{11}} \alpha_{1k} \right) = -\pi Q'(x_k + \delta_k),\]
that is, identically in $x_1, \cdots, x_n$,
\FA{0-97}\[\frac{1}{\alpha_{11}} x_1^2 + R' \left( x_k - \frac{x_1}{\alpha_{11}} \alpha_{1k} \right) = Q'(x_k) \tag{97}\]
(where $x_k$ on the left denotes the variables $x_2, \cdots, x_n$ taken together, and on the right $x_1, \cdots, x_n$). And \FR{0-97}{(97)} is true by Theorem \Go{\Here-th-t-147}{147}.

\setcounter{footnote}{0}\PaperStart{13}{§ 12. Hecke's theta formula}
\SecTitle{§~12.}{Hecke's \Example{43}theta formula.}

\AtKey{\Here-th-d-42}\textbf{Definition 42:} \emph{Let $\alpha_1, \cdots, \alpha_n$ be a system of $n$ linearly independent numbers in our field. Put}
\[c = \frac{1}{\sqrt[n]{|\Delta(\alpha_1, \cdots, \alpha_n)|}}.\]
\emph{Let $\tau_1, \cdots, \tau_{r+1}$ be independent positive parameters (with the meaning of $r$ and the ordering of the conjugates $\vartheta_k$ familiar from \Go{\Here-10}{§ 9}), and (if $r + 1 < n$) let each of the variables $\tau_{r+2}, \cdots, \tau_n$ equal the corresponding $\tau_k$ of the “complex conjugate” $\vartheta_k$. Put}
\[\sum\limits_{x_1, \cdots, x_n = -\infty}^{\infty} e^{-\pi c \sum\limits_{k=1}^{n} \tau_k |\alpha_1^{(k)} x_1 + \cdots + \alpha_n^{(k)} x_n|^2} = \Theta(\tau; \alpha);\]
\emph{this is evidently a theta series $\vartheta(0, 0; Q)$ for the quadratic form (let $\bar{\eta}$ denote the “complex conjugate” of $\eta$)}
\[\sum\limits_{k=1}^{n} c \tau_k (\alpha_1^{(k)} x_1 + \cdots + \alpha_n^{(k)} x_n) (\overline{\alpha_1^{(k)}} x_1 + \cdots + \overline{\alpha_n^{(k)}} x_n) = Q(x_1, \cdots, x_n),\]
\emph{which is definite, since $Q \geq 0$ and from $Q = 0$ it follows that}
\[\begin{gathered} \alpha_1^{(k)} x_1 + \cdots + \alpha_n^{(k)} x_n = 0 \qquad (1 \leq k \leq n), \\ x_1 = \cdots = x_n = 0.\end{gathered}\]

\AtKey{\Here-th-t-151}\Pg{65}\textbf{Theorem 151:} \emph{If $q \gtrless 0$ is rational, then}
\[\Theta(\tau;\, q\alpha) = \Theta(\tau;\, \alpha).\]

\textbf{Proof:} For the system $q\alpha_1, \cdots, q\alpha_n$ the quantity corresponding to $c$ is
\[\frac{1}{\sqrt[n]{|\Delta(q\alpha_1, \cdots, q\alpha_n)|}} = \frac{1}{\sqrt[n]{q^{2n}\,|\Delta(\alpha_1, \cdots, \alpha_n)|}} = \frac{c}{q^2},\]
and
\[\begin{aligned} \frac{c}{q^2}\,|(q\alpha_1)^{(k)}x_1 + \cdots + (q\alpha_n)^{(k)}x_n|^2 &= \frac{c}{q^2}\,|q\alpha_1^{(k)}x_1 + \cdots + q\alpha_n^{(k)}x_n|^2 \\ &= c\,|\alpha_1^{(k)}x_1 + \cdots + \alpha_n^{(k)}x_n|^2.\end{aligned}\]

\AtKey{\Here-th-t-152}\textbf{Theorem 152:} \emph{If $\mathfrak{a}$ is an ideal and $\alpha_1, \cdots, \alpha_n$ is a basis of $\mathfrak{a}$, then $\Theta(\tau;\, \alpha)$ is independent of the basis of the ideal.}

\textbf{Proof:} Here
\[\Theta(\tau;\, \alpha) = \sum\limits_{\xi} e^{-\pi c \sum\limits_{k=1}^{n} \tau_k |\xi^{(k)}|^2},\]
where the sum is over all numbers $\xi$ of the ideal $\mathfrak{a}$, and by Theorem \Go{\Here-th-t-101}{101}, $c$ is independent of the choice of basis.

\AtKey{\Here-th-t-153}\textbf{Theorem 153:} \emph{Let $\alpha_1, \cdots, \alpha_n$ be any system of $n$ linearly independent numbers of the field and $\Alpha_1, \cdots, \Alpha_n$ the complementary system, so that the quantity appearing in the definition of $\Theta(\tau;\, \Alpha)$ is}
\[c' = \frac{1}{\sqrt[n]{|\Delta(\Alpha_1, \cdots, \Alpha_n)|}} = \sqrt[n]{|\Delta(\alpha_1, \cdots, \alpha_n)|} = \frac{1}{c}\]
\emph{by} \FR{0-55}{(55)}\emph{. Then}
\FA{0-98}\[\Theta(\tau;\, \alpha) = \frac{1}{\sqrt{\tau_1 \tau_2 \cdots \tau_n}}\, \Theta\left(\frac{1}{\tau};\, \Alpha\right). \tag{98}\]

\textbf{Proof:} By \FR{0-92}{(92)},
\FA{0-99}\[\Theta(\tau;\, \alpha) = \vartheta(0,\, 0;\, Q) = \frac{1}{\sqrt{D}}\,\vartheta(0,\, 0;\, Q'), \tag{99}\]
and I will calculate $D$ and $Q'$. We have
\[Q = \sum\limits_{k} c\tau_k \sum\limits_{l} \alpha_l^{(k)} x_l \sum\limits_{m} \overline{\alpha_m^{(k)}} x_m = \sum\limits_{l,m} \alpha_{lm} x_l x_m,\]
where
\FA{0-100}\[\alpha_{lm} = \sum\limits_{k} c\tau_k \alpha_l^{(k)} \overline{\alpha_m^{(k)}}. \tag{100}\]
(This holds also for the pairs of values $l \gtrless m$; for this we have to verify that the right-hand side of \FR{0-100}{(100)} does not change when $l$ and $m$ are interchanged. This follows because for indices corresponding to two “complex conjugate” $\vartheta_{k_1}$, $\vartheta_{k_2}$, on the one hand $\tau_{k_1} = \tau_{k_2}$ and on the other
\[\alpha_l^{(k_1)} \overline{\alpha_m^{(k_1)}} = \overline{\alpha_l^{(k_2)}} \alpha_m^{(k_2)} = \alpha_m^{(k_2)} \overline{\alpha_l^{(k_2)}}.\text{)}\]

\Pg{66}By \FR{0-100}{(100)},
\FA{0-101}\[(\alpha_{lm})=(\sum\limits_{j,k}\alpha_l^{(j)}e_{jk}c\tau_j\overline{\alpha_m^{(k)}})=(\alpha_l^{(m)})\,(e_{lm}c\tau_l)\,(\overline{\alpha_m^{(l)}}),\tag{101}\]
so
\[\begin{gathered}(A_{lm})=(\alpha_{lm})^{-1}=(\overline{\alpha_m^{(l)}})^{-1}(e_{lm}c\tau_l)^{-1}\Sic{4}(\alpha_l^{(m)})^{-1}=(\overline{A_l^{(m)}})\left(e_{lm}\frac{1}{c\tau_l}\right)(A_m^{(l)})\\ =\left(\sum\limits_{j,k}\overline{A_l^{(j)}}e_{jk}\frac{1}{c\tau_j}A_m^{(k)}\right)=\left(\sum\limits_{k}\overline{A_l^{(k)}}\frac{1}{c\tau_k}A_m^{(k)}\right)=\left(\sum\limits_{k}\frac{1}{c\tau_k}A_m^{(k)}\overline{A_l^{(k)}}\right),\\ A_{lm}=A_{ml}=\sum\limits_{k}c'\frac{1}{\tau_k}A_l^{(k)}\overline{A_m^{(k)}},\end{gathered}\]
hence by \FR{0-100}{(100)}
\FA{0-102}\[Q'=\sum\limits_{k}c'\frac{1}{\tau_k}\left|\sum\limits_{l}A_l^{(k)}x_l\right|^2.\tag{102}\]

Further, by \FR{0-101}{(101)},
\FA{0-103}\[\begin{aligned}D&=|\alpha_{lm}|=|\alpha_l^{(m)}|\cdot|e_{lm}c\tau_l|\cdot|\overline{\alpha_m^{(l)}}|=|\alpha_l^{(m)}|\cdot c^n\tau_1\cdots\tau_n\cdot|\overline{\alpha_l^{(m)}}|\\ &=c^n\tau_1\cdots\tau_n||\alpha_l^{(m)}||^2=\frac{1}{|\Delta(\alpha_1,\cdots,\alpha_n)|}\tau_1\cdots\tau_n|\Delta(\alpha_1,\cdots,\alpha_n)|=\tau_1\cdots\tau_n.\end{aligned}\tag{103}\]

Assertion \FR{0-98}{(98)} follows from \FR{0-99}{(99)}, \FR{0-102}{(102)}, and \FR{0-103}{(103)}.

\setcounter{footnote}{0}\PaperStart{14}{§ 13. Hecke's functional equation for ζ(s;K) and ζ(s)}
\SecTitle{§~13.}{Hecke's functional equation for $\zeta(s;\,\mathfrak{K})$ and $\zeta(s)$.}

\AtKey{\Here-th-t-154}\textbf{Theorem 154:} 1. \emph{For every ideal class $\mathfrak{K}$, $\zeta(s;\,\mathfrak{K})$ is regular throughout the plane except for the simple pole $s=1$.}

\emph{2. The residue $\lambda$ at this pole is independent of the class $\mathfrak{K}$; namely,}
\[\lambda=\frac{2^n\pi^{r_2}M}{w\,d_{r+1}\sqrt{|\Delta|}},\]
\emph{where $M$ and $w$ have the same meaning as in Theorems \Go{\Here-th-t-139}{139} and \Go{\Here-th-t-137}{137}.}

\emph{3. Put the positive number depending only on the field}
\[2^{-r_2}\pi^{-\frac{n}{2}}\sqrt{|\Delta|}=A\]
\emph{and put}
\FA{0-104}\[A^s\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}(\Gamma(s))^{r_2}\,\zeta(s;\,\mathfrak{K})=\Phi(s;\,\mathfrak{K}).\tag{104}\]
\emph{Then $\Phi(s;\,\mathfrak{K})$ is regular everywhere except for simple poles at $s=0$ and $s=1$, and}
\FA{0-105}\[\Phi(s;\,\mathfrak{K})=\Phi(1-s,\,\widehat{\mathfrak{K}}),\tag{105}\]
\emph{where $\widehat{\mathfrak{K}}=((\mathfrak{K}^{-1})')^{-1}$; thus, since $\Phi(s;\,\widehat{\mathfrak{K}})$ is positive for $s>1$ by definition \FR{0-104}{(104)}, and in view of the simple poles $0,\,-1,\,-2,\cdots$} \Pg{67}\emph{of $\Gamma(s)$ and $0,\,-2,\,-4,\cdots$ of $\Gamma\left(\frac{s}{2}\right)$, the function $\zeta(s;\,\mathfrak{K})$ has a \Example{34}zero of order $r_1+r_2-1=r$ at 0 (that is, no zero if $r=0$); at each of the points $-2,\,-4,\,-6,\cdots$ a zero of order $r_1+r_2=r+1$; at each of the points $-1,\,-3,\,-5,\cdots$ a zero of order $r_2$ (that is, none if $r_2=0$); and no other zero for $s<0$.}

\emph{4. In any fixed strip $\sigma_1\leq\sigma\leq\sigma_2$ the function $|\Phi(s;\,\mathfrak{K})|$ is bounded for $t\geq 1$.}

\textbf{Proof:} For $s>0$,
\[\Gamma(s)=\int\limits_0^\infty e^{-v}v^{s-1}dv,\]
so for $s>0$, $q>0$,
\[\Gamma(s)=\int\limits_0^\infty e^{-qy}(qy)^{s-1}q\,dy\]
\FA{0-106}\[\frac{\Gamma(s)}{q^s}=\int\limits_0^\infty e^{-qy}y^{s-1}dy=\int\limits_{-\infty}^\infty e^{-qe^z}e^{sz}dz.\tag{106}\]

If $\alpha_1,\cdots,\alpha_n$ is a basis of an ideal $\mathfrak{a}$ in the class $\mathfrak{K}^{-1}$, put
\FA{0-107}\[c=\frac{1}{\sqrt[n]{|\Delta(\alpha_1,\cdots,\alpha_n)|}}=\frac{1}{\sqrt[n]{N\mathfrak{a}^2|\Delta|}}.\tag{107}\]
Then by \FR{0-106}{(106)}, putting $q=2\pi cg^2$, we have for $s>0$, $g>0$
\FA{0-108}\[\frac{(2\pi c)^{-s}\,\Gamma(s)}{g^{2s}}=\int\limits_{-\infty}^\infty e^{-2\pi cg^2e^z}e^{sz}dz.\tag{108}\]
Further, by \FR{0-106}{(106)}, putting $q=\pi cg^2$ and writing $\frac{s}{2}$ for $s$, we have for $s>0$, $g>0$
\FA{0-109}\[\frac{(\pi c)^{-\frac{s}{2}}\,\Gamma\left(\frac{s}{2}\right)}{g^s}=\int\limits_{-\infty}^\infty e^{-\pi cg^2e^z}e^{\frac{s}{2}z}dz.\tag{109}\]

Now by Theorem \Go{\Here-th-t-143}{143}, for $s>1$,
\FA{0-110}\[N\mathfrak{a}^{-s}\zeta(s;\,\mathfrak{K})=\sideset{}{'}\sum\limits_{\xi}\frac{1}{|N\xi|^s},\tag{110}\]
where in $\xi=\alpha_1x_1+\cdots+\alpha_nx_n$ the $x_l$ $(1\leq l\leq n)$ run through lattice points of $n$-dimensional space, but not the origin, and exactly one from each set of points for which the $\xi$ are associates. Note that for every $\xi\neq 0$ of the ideal and every unit $\Eta$ the number $\Eta\xi$ also belongs to the ideal, so that as $\Eta$ runs through all units and $\xi$ through all numbers in $\sideset{}{'}\sum$, $\Eta\xi$ runs through all numbers of the ideal $\mathfrak{a}$ except $0$.

\Pg{68}Now apply formula \FR{0-109}{(109)} for $k=1,\cdots,r_1$ with $g=|\xi^{(k)}|$, and formula \FR{0-108}{(108)} for $k=r_1+1,\cdots,r+1$ with $g=|\xi^{(k)}|$; this gives for $s>0$, $1\leq k\leq r+1$
\FA{0-111}\[\frac{(d_k\pi c)^{-\frac{d_ks}{2}}\,\Gamma\left(\frac{d_ks}{2}\right)}{|\xi^{(k)}|^{d_ks}}=\int\limits_{-\infty}^\infty e^{-d_k\pi c|\xi^{(k)}|^2e^z}e^{\frac{d_ks}{2}z}dz.\tag{111}\]
I multiply these $r+1$ identities \FR{0-111}{(111)} for $s>0$ and use \FR{0-59}{(59)}; if we write $r+1$ integration variables $z_1,\cdots,z_{r+1}$, we get, since all the elements are positive, an $(r+1)$-fold integral over the space of $z_1,\cdots,z_{r+1}$; namely,
\[\frac{2^{-r_2s}(\pi c)^{-\frac{ns}{2}}\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}(\Gamma(s))^{r_2}}{|N\xi|^s}=\int\limits_{-\infty}^\infty\cdots\int\limits_{-\infty}^\infty e^{-\pi c\sum\limits_{k=1}^{r+1}d_k|\xi^{(k)}|^2e^{z_k}}e^{\frac{s}{2}\sum\limits_{k=1}^{r+1}d_kz_k}dz_1\cdots dz_{r+1}.\]

I sum this for $s>1$ over all $\xi$ occurring in \FR{0-110}{(110)}. Since the series on the right of \FR{0-110}{(110)} converges, the resulting sum
\[\sideset{}{'}\sum\limits_{\xi}\int\limits_{-\infty}^\infty\cdots\int\limits_{-\infty}^\infty=\sideset{}{'}\sum\limits_{\xi}\sum\limits_{j_1,\cdots,j_{r+1}=-\infty}^\infty\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_{r+1}}^{j_{r+1}+1}\]
converges, and this is
\[=\sum\limits_{j_1,\cdots,j_{r+1}}\sideset{}{'}\sum\limits_{\xi}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_{r+1}}^{j_{r+1}+1},\]
because every summand is positive. I now claim that for each fixed system $j_1,\cdots,j_{r+1}$ the summation over $\xi$ can be interchanged with the integration over the cube in $z$-space; for this it suffices to establish uniform convergence of
\[\sideset{}{'}\sum\limits_{\xi}e^{-\pi c\sum\limits_{k=1}^{r+1}d_k|\xi^{(k)}|^2e^{z_k}}\]
in that cube, and this follows because for every $q>0$ the series
\[\sideset{}{'}\sum\limits_{\xi}e^{-q\sum\limits_{k=1}^{r+1}|\xi^{(k)}|^2}\]
converges. The whole expression then becomes
\[\sum\limits_{j_1,\cdots,j_{r+1}}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_{r+1}}^{j_{r+1}+1}\sideset{}{'}\sum\limits_{\xi},\]
\Pg{69}and this equals the integral of $\sideset{}{'}\sum\limits_{\xi}$ over $z$-space, since $\sideset{}{'}\sum\limits_{\xi}$ is positive. Thus we get
\FA{0-112}\[\begin{gathered}N\mathfrak{a}^{-s}\zeta(s;\,\mathfrak{K})\,2^{-r_2s}(\pi c)^{-\frac{ns}{2}}\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}(\Gamma(s))^{r_2}\\ =\int\limits_{-\infty}^\infty\cdots\int\limits_{-\infty}^\infty e^{\frac{s}{2}\sum\limits_{k=1}^{r+1}d_kz_k}\sideset{}{'}\sum\limits_{\xi}e^{-\pi c\sum\limits_{k=1}^{r+1}d_ke^{z_k}|\xi^{(k)}|^2}dz_1\cdots dz_{r+1};\end{gathered}\tag{112}\]
at the same time the integrand in \FR{0-112}{(112)} has turned out to be a continuous function of all the variables $z$.

By \FR{0-104}{(104)} and \FR{0-107}{(107)} the left-hand side equals $\Phi(s;\,\mathfrak{K})$; for
\[N\mathfrak{a}^{-1}2^{-r_2}(\pi c)^{-\frac{n}{2}}=N\mathfrak{a}^{-1}2^{-r_2}\pi^{-\frac{n}{2}}N\mathfrak{a}|\Delta|^{\frac{1}{2}}=2^{-r_2}\pi^{-\frac{n}{2}}|\Delta|^{\frac{1}{2}}=A.\]

If $r+1<n$, I take $z_{k'}$ with $r+1<k'\leq n$ to mean the value $z_k$ where $\vartheta_k$ is the “complex conjugate” of $\vartheta_{k'}$; then $\sideset{}{'}\sum$ in \FR{0-112}{(112)} is in either case (whether $r+1<n$ or $r+1=n$)
\[=\sideset{}{'}\sum\limits_{\xi}e^{-\pi c\sum\limits_{k=1}^{n}e^{z_k}|\xi^{(k)}|^2};\]
the corresponding series over all $\xi$ of the ideal $\mathfrak{a}$ is exactly the $\Theta(e^z;\,\alpha)$ of Definition \Go{\Here-th-d-42}{42}.

In place of $z_1,\cdots,z_{r+1}$, taking $\varepsilon_1,\cdots,\varepsilon_r$ to be a system of fundamental units when $r>0$, I now introduce $r+1$ new variables $v,\,y_1,\cdots,y_r$ by the linear substitution
\FA{0-113}\[\left\{\begin{aligned}z_1&=v+2\log|\varepsilon_1^{(1)}|\,y_1+\cdots+2\log|\varepsilon_r^{(1)}|\,y_r,\\ \dots&\dots\\ z_{r+1}&=v+2\log|\varepsilon_1^{(r+1)}|\,y_1+\cdots+2\log|\varepsilon_r^{(r+1)}|\,y_r,\end{aligned}\right.\tag{113}\]
whose determinant (the Jacobian determinant for the change of variables in the integral) does not vanish, but has the value
\FA{0-114}\[\begin{gathered}\begin{vmatrix}1&2\log|\varepsilon_1^{(1)}|&\cdots&2\log|\varepsilon_r^{(1)}|\\ \dots&\dots&\dots&\dots\\ 1&2\log|\varepsilon_1^{(r)}|&\cdots&2\log|\varepsilon_r^{(r)}|\\ 1&2\log|\varepsilon_1^{(r+1)}|&\cdots&2\log|\varepsilon_r^{(r+1)}|\end{vmatrix}=\begin{vmatrix}1&2\log|\varepsilon_1^{(1)}|&\cdots&2\log|\varepsilon_r^{(1)}|\\ \dots&\dots&\dots&\dots\\ 1&2\log|\varepsilon_1^{(r)}|&\cdots&2\log|\varepsilon_r^{(r)}|\\ \frac{n}{d_{r+1}}&0&\cdots&0\end{vmatrix}\\ =\pm\frac{n2^r}{d_{r+1}}M.\end{gathered}\tag{114}\]
(I added to the last row $\frac{d_1}{d_{r+1}}$ times the first, $\cdots$, $\frac{d_r}{d_{r+1}}$ times the $r$th, and used
\FA{0-115}\[\sum\limits_{k=1}^{r+1}d_k\log|\varepsilon_l^{(k)}|=\log|N\varepsilon_l|=0\tag{115}\]
and the definition of $M$ in Theorem \Go{\Here-th-t-139}{139}.)

\Pg{70}For $r=0$ the transformation \FR{0-113}{(113)} means simply $z_1=v$, and if $M$ for $r=0$ means the value 1, the determinant has the value \FR{0-114}{(114)} in this case too.

In carrying out the transformation (in both cases $r>0$ and $r=0$), note also that
\[\sum\limits_{k=1}^{r+1}d_kz_k=nv\]
(by \FR{0-115}{(115)}) and that
\[z_k=v+\sum\limits_{l=1}^{r}2\log|\varepsilon_l^{(k)}|y_l\]
holds for $1\leq k\leq n$; if we put
\[\frac{n2^r}{d_{r+1}}M=N,\]
then, simply extending the new $(r+1)$-fold integral with positive integrand over the new $(r+1)$-dimensional space, we get
\[\Phi(s;\mathfrak{K})=N\int\limits_{-\infty}^{\infty}\int\limits_{-\infty}^{\infty}\cdots\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2y_l}}dv\,dy_1\cdots dy_r.\]
(If $r=0$, $\prod\limits_{l=1}^{r}$ in what is then a single integral means the value 1.)

If $r>0$, I will prove that for every fixed $v$ the integrand can be integrated over the $r$-dimensional $y$-space, that the resulting function of $v$ is continuous, and that it can be integrated from $-\infty$ to $\infty$ with result $\frac{\Phi}{N}$. For fixed $\omega>0$ and fixed $j$ we have
\[\begin{aligned}\Phi(s;\mathfrak{K})&\geq N\int\limits_{j-1}^{j}\int\limits_{-\omega}^{\omega}\cdots\int\limits_{-\omega}^{\omega}e^{\frac{nsv}{2}}\sideset{}{'}\sum\limits_{\xi}dv\,dy_1\cdots dy_r\\&\geq Ne^{\frac{ns(j-1)}{2}}\int\limits_{-\omega}^{\omega}\cdots\int\limits_{-\omega}^{\omega}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^j\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2y_l}}dy_1\cdots dy_r;\end{aligned}\]
hence
\[\sum\limits_{j_1,\cdots,j_r=-\infty}^{\infty}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_r}^{j_r+1}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}}dy_1\cdots dy_r\]
converges for all $v$, uniformly for $j\leq v\leq j+1$, and is therefore continuous for all $v$. Consequently for fixed $j$
\Pg{71}\[\begin{aligned}{}&\int\limits_{j}^{j+1}e^{\frac{nsv}{2}}dv\sum\limits_{j_1,\cdots,j_r=-\infty}^{\infty}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_r}^{j_r+1}\sideset{}{'}\sum\limits_{\xi}dy_1\cdots dy_r\\&=\sum\limits_{j_1,\cdots,j_r=-\infty}^{\infty}\int\limits_{j}^{j+1}\int\limits_{j_1}^{j_1+1}\cdots\int\limits_{j_r}^{j_r+1}e^{\frac{nsv}{2}}\sideset{}{'}\sum\limits_{\xi}dv\,dy_1\cdots dy_r.\end{aligned}\]
The sum of the last expression over all rational integers $j$ is $\frac{1}{N}\Phi(s;\mathfrak{K})$; hence
\[\Phi(s;\mathfrak{K})=N\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\int\limits_{-\infty}^{\infty}\cdots\int\limits_{-\infty}^{\infty}\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2y_l}}dy_1\cdots dy_r.\]
(If $r=0$, the $r$-fold inner integral is replaced simply by $\sideset{}{'}\sum$.)

Now if $r>0$, the $r$-fold inner integral has the form
\[\int\limits_{-\infty}^{\infty}\cdots\int\limits_{-\infty}^{\infty}f(y_1,\cdots,y_r)dy_1\cdots dy_r=\sum\limits_{a_1,\cdots,a_r=-\infty}^{\infty}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}f(a_1+\eta_1,\cdots,a_r+\eta_r)d\eta_1\cdots d\eta_r;\]
here
\[f(a_1+\eta_1,\cdots,a_r+\eta_r)=\sideset{}{'}\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}\left|\xi^{(k)}\prod\limits_{l=1}^{r}(\varepsilon_l^{(k)})^{a_l}\right|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2\eta_l}}.\]
The expression $\xi^{(k)}\prod\limits_{l=1}^{r}(\varepsilon_l^{(k)})^{a_l}$ is $\left(\xi\prod\limits_{l=1}^{r}\varepsilon_l^{a_l}\right)^{(k)}$, and by Theorem \Go{\Here-th-t-137}{137} and Definition \Go{\Here-th-d-39}{39}, as the $a$ run independently from $-\infty$ to $+\infty$, $\varrho$ runs through the $w$ roots of unity of the field, and $\xi$ runs through the numbers occurring in $\sideset{}{'}\sum$, the expression $\xi\varrho\prod\limits_{l=1}^{r}\varepsilon_l^{a_l}$ represents all numbers $\neq 0$ of the ideal $\mathfrak{a}$. Thus, since $|\varrho^{(k)}|=1$, we have
\[1+w\sum\limits_{a_1,\cdots,a_r}f(a_1+\eta_1,\cdots,a_r+\eta_r)=\sum\limits_{\xi}e^{-\pi ce^v\sum\limits_{k=1}^{n}|\xi^{(k)}|^2\prod\limits_{l=1}^{r}|\varepsilon_l^{(k)}|^{2\eta_l}},\]
with the sum taken over all numbers $\xi$ of the ideal, so that by Definition \Go{\Here-th-d-42}{42} it is
\[=\Theta\left(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha\right).\]
For every fixed value of $v$, then, $\sum\limits_{a_1,\cdots,a_r}f(a_1+\eta_1,\cdots,a_r+\eta_r)$ has in the $\eta$-cube a majorant $\sum\limits_{\xi}e^{-q\sum\limits_{k=1}^{n}|\xi^{(k)}|^2}$ independent of the $\eta$, so it is a continuous function of the $\eta$ and can be integrated term by term over the $\eta$-cube. \Pg{72}Hence
\[\Phi(s;\mathfrak{K})=\frac{N}{w}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)d\eta_1\cdots d\eta_r.\]

I claim that integration over $v$ can be interchanged with integration over the $\eta$-cube. For this it evidently suffices to show that
\[\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}(\Theta-1)\,dv\]
converges uniformly in the $\eta$-cube and is continuous there. Indeed, choose $e^b$ greater than each of the $2rn$ numbers $|\varepsilon_l^{(k)}|$ and $\frac{1}{|\varepsilon_l^{(k)}|}$; then $\Theta\left(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha\right)-1$ lies between $\Theta(e^{v+rb};\alpha)-1$ and $\Theta(e^{v-rb};\alpha)-1$. By the above,
\[\begin{aligned}\Phi(s;\mathfrak{K})&>\frac{N}{w}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\,(\Theta(e^{v+rb};\alpha)-1)\\&=\frac{N}{w}e^{-\frac{ns\cdot 2rb}{2}}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}dv\,(\Theta(e^{v-rb};\alpha)-1);\end{aligned}\]
so
\[\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\]
converges uniformly in the $\eta$-cube and is continuous there (as is the partial integral $\int\limits_{0}^{\infty}$, which we will need later). Thus the expression for $\Phi(s;\mathfrak{K})$ becomes
\FA{0-116}\[\Phi(s;\mathfrak{K})=\frac{N}{w}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}d\eta_1\cdots d\eta_r\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv.\tag{116}\]
(For $r=0$ this means
\[\Phi(s;\mathfrak{K})=\frac{N}{w}\int\limits_{-\infty}^{\infty}e^{\frac{nsv}{2}}(\Theta(e^v;\alpha)-1)dv.\text{)}\]

Calling the inner integral $\int\limits_{-\infty}^{\infty}$ simply $I$ for the moment, I split it into
\[I=\int\limits_{0}^{\infty}+\int\limits_{-\infty}^{0};\]
\Pg{73}here, on replacing $v$ by $-v$, we have
\[\begin{aligned}\int\limits_{-\infty}^{0}&=\int\limits_{0}^{\infty}e^{-\frac{nsv}{2}}\left(\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\\&=\int\limits_{0}^{\infty}e^{-\frac{nsv}{2}}\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)\,dv-\frac{2}{ns}\end{aligned}\]
since $s>1$.

Now by Theorem \Go{\Here-th-t-153}{153},
\[\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)=e^{\frac{nv}{2}}\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{-2\eta_l};\Alpha);\]
I write $q\Alpha$ at once in place of $\Alpha$ (by Theorem \Go{\Here-th-t-151}{151}), where $q$ is rational and chosen so that $q\Alpha_1,\cdots,q\Alpha_n$ are integers and hence by Theorem \Go{\Here-th-t-131}{131} form a basis of an ideal $\mathfrak{b}$ in the class $(\mathfrak{K}^{-1})'$; since $s>1$,
\[\begin{aligned}{}&\int\limits_{0}^{\infty}e^{-\frac{nsv}{2}}\Theta(e^{-v}\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)\,dv\\&=\int\limits_{0}^{\infty}e^{\frac{n(1-s)v}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{-2\eta_l};q\Alpha)-1\right)dv-\frac{2}{n(1-s)},\\&I=-\frac{2}{ns}-\frac{2}{n(1-s)}+\int\limits_{0}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\\&\quad+\int\limits_{0}^{\infty}e^{\frac{n(1-s)v}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{-2\eta_l};q\Alpha)-1\right)dv.\end{aligned}\]
Since the first two terms are constant with respect to the $\eta$, each of the four terms can be integrated separately over the $\eta$; from \FR{0-116}{(116)} we thus get, on then replacing $\eta_l$ by $-\eta_l$ in the integral of the fourth term,
\FA{0-117}\[\left\{\begin{aligned}{}&\Phi(s;\mathfrak{K})=-\frac{2N}{nw}\left(\frac{1}{s}+\frac{1}{1-s}\right)\\&+\frac{N}{w}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}d\eta_1\cdots d\eta_r\int\limits_{0}^{\infty}e^{\frac{nsv}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};\alpha)-1\right)dv\\&+\frac{N}{w}\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}\cdots\int\limits_{-\frac{1}{2}}^{\frac{1}{2}}d\eta_1\cdots d\eta_r\int\limits_{0}^{\infty}e^{\frac{n(1-s)v}{2}}\left(\Theta(e^v\prod\limits_{l=1}^{r}|\varepsilon_l|^{2\eta_l};q\Alpha)-1\right)dv.\end{aligned}\right.\tag{117}\]

\Pg{74}It is now easy to see that the integral expressions in the second and third lines of \FR{0-117}{(117)} converge for all complex $s$, uniformly in every strip $\sigma_1 \leq \sigma \leq \sigma_2$; that is,
\FA{0-118}\[\int\limits_{-\frac{1}{2}}^{\frac{1}{2}} \cdots \int\limits_{-\frac{1}{2}}^{\frac{1}{2}} d\eta_1 \cdots d\eta_r \int\limits_{0}^{\omega} \tag{118}\]
tends uniformly to a limit as $\omega \to \infty$; so (since \FR{0-118}{(118)} is evidently an entire function of $s$ for fixed $\omega > 0$) the expressions in the second and third lines are entire functions of $s$. For reasons of symmetry (since the $q\Alpha$ also form a basis of an ideal), these convergence assertions need be proved only for the expression in the second line; but this, as we know, converges for $s > 1$, and hence a fortiori for $s \leq 1$, since then
\[e^{\frac{nsv}{2}} \leq e^{\frac{nv}{2}} \qquad (v \geq 0);\]
further, for $\sigma_1 \leq \sigma \leq \sigma_2$,
\FA{0-119}\[\left| e^{\frac{nsv}{2}} \right| \leq e^{\frac{n\sigma_2 v}{2}} \qquad (v \geq 0), \tag{119}\]
which gives a majorant independent of $s$.

Thus $\Phi(s; \mathfrak{K})$ is regular except for the simple poles $s = 0$ and $s = 1$. The fourth assertion of Theorem \Go{\Here-th-t-154}{154} also follows at once from \FR{0-117}{(117)} and \FR{0-119}{(119)}. Further, assertion \FR{0-105}{(105)} follows from \FR{0-117}{(117)}; for since $\alpha_1, \cdots, \alpha_n$, apart from the rational factor $\frac{1}{q}$, is the complementary system to $q\Alpha_1, \cdots, q\Alpha_n$, the right-hand side of the equation that comes from writing \FR{0-117}{(117)} for $\Phi(s; \widehat{\mathfrak{K}})$ is, when $s$ is replaced by $1 - s$, exactly the function $\Phi(s; \mathfrak{K})$.

Finally, from definition \FR{0-104}{(104)} it follows that
\[\zeta(s; \mathfrak{K}) = A^{-s} \left(\Gamma\left(\frac{s}{2}\right)\right)^{-r_1} (\Gamma(s))^{-r_2} \, \Phi(s; \mathfrak{K});\]
since the pole at $s = 0$ cancels, $\zeta(s; \mathfrak{K})$ is thus regular everywhere except for the simple pole $s = 1$ with residue
\[A^{-1} (\Gamma(\tfrac{1}{2}))^{-r_1} \frac{2N}{nw} = 2^{r_2} \pi^{\frac{n}{2}} |\Delta|^{-\frac{1}{2}} \pi^{-\frac{r_1}{2}} \frac{2}{nw} \frac{n2^r}{d_{r+1}} M = \frac{2^n \pi^{r_2} M}{w d_{r+1} \sqrt{|\Delta|}} = \lambda.\]

\AtKey{\Here-th-t-155}\textbf{Theorem 155:} \emph{1. $\zeta(s)$ is regular throughout the plane except for the simple pole $s = 1$ with residue $h\lambda$, where $h$ is the class number.}

\emph{2. We have}
\FA{0-120}\[A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \zeta(s) = A^{1-s} \left(\Gamma\left(\frac{1-s}{2}\right)\right)^{r_1} (\Gamma(1-s))^{r_2} \zeta(1-s). \tag{120}\]

\Pg{75}\emph{3. At the point $s = 0$, $\zeta(s)$ has no zero if $r = 0$ and a zero of order $r$ if $r > 0$; at each negative even integer it has a zero of order $(r+1)$; at each negative odd integer it has no zero if $r_2 = 0$ and a zero of order $r_2$ if $r_2 > 0$.}

\emph{4. Any other zeros of $\zeta(s)$ belong to the strip $0 \leq \sigma \leq 1$.}

\emph{5. In any fixed strip $\sigma_1 \leq \sigma \leq \sigma_2$ the function}
\[\left| \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \, \zeta(s) \right|\]
\emph{is bounded for $t \geq 1$.}

\textbf{Proof:} 1. The first assertion of Theorem \Go{\Here-th-t-155}{155} follows from
\[\zeta(s) = \sum\limits_{\mathfrak{K}} \zeta(s; \mathfrak{K})\]
and the first two assertions of Theorem \Go{\Here-th-t-154}{154}.

2. From \FR{0-104}{(104)} and \FR{0-105}{(105)}, summing over all classes $\mathfrak{K}$ gives assertion \FR{0-120}{(120)}; for $\widehat{\mathfrak{K}}$ runs through all classes as $\mathfrak{K}$ does, since $\mathfrak{K}^{-1}$ does so, hence $(\mathfrak{K}^{-1})'$, hence $((\mathfrak{K}^{-1})')^{-1}$.

3. The asserted behavior at $0, -1, -2, \cdots$ follows from \FR{0-120}{(120)}, since the right-hand side has a simple pole for $s = 0$, and for $s = -1, -2, \cdots$ is regular and does not vanish.

4. For $\sigma > 1$, $\zeta(s)$ does not vanish by Theorem \Go{\Here-th-t-141}{141}. Hence by \FR{0-120}{(120)} every zero of the zeta function in the half-plane $\sigma < 0$ is a pole of one of the $\Gamma$ factors on the left.

5. The fifth assertion of Theorem \Go{\Here-th-t-155}{155} follows from the fourth assertion of Theorem \Go{\Here-th-t-154}{154}, since
\[\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \zeta(s) = A^{-s} \sum\limits_{\mathfrak{K}} \Phi(s; \mathfrak{K}).\]

\AtKey{\Here-th-t-156}\textbf{Theorem 156:} \emph{We have}
\FA{0-121}\[\frac{\zeta(1-s; \widehat{\mathfrak{K}})}{\zeta(s; \mathfrak{K})} = \frac{\zeta(1-s)}{\zeta(s)} = \left(\frac{2}{(2\pi)^s}\right)^n |\Delta|^{s-\frac{1}{2}} \left(\cos \frac{\pi s}{2}\right)^{r_1+r_2} \left(\sin \frac{\pi s}{2}\right)^{r_2} (\Gamma(s))^n. \tag{121}\]

\textbf{Proof:} By Theorems \Go{\Here-th-t-154}{154} and \Go{\Here-th-t-155}{155},
\[\frac{\zeta(1-s; \widehat{\mathfrak{K}})}{\zeta(s; \mathfrak{K})} = \frac{\zeta(1-s)}{\zeta(s)} = A^{2s-1} \left(\frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)}\right)^{r_1} \left(\frac{\Gamma(s)}{\Gamma(1-s)}\right)^{r_2};\]
now by known properties of the \Example{16}gamma function,
\[\frac{\Gamma(s)}{\Gamma(1-s)} = \frac{(\Gamma(s))^2}{\Gamma(s) \, \Gamma(1-s)} = \frac{\sin \pi s}{\pi} (\Gamma(s))^2 = \frac{2}{\pi} \sin \frac{\pi s}{2} \cos \frac{\pi s}{2} (\Gamma(s))^2\]
\Pg{76}\[\begin{aligned} \frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)} &= \frac{\Gamma\left(\frac{s}{2}\right) \Gamma\left(\frac{1+s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right) \Gamma\left(\frac{1+s}{2}\right)} = \frac{\sin \pi \left(\frac{1-s}{2}\right)}{\pi} \, \Gamma\left(\frac{s}{2}\right) \Gamma\left(\frac{1+s}{2}\right) \\ &= \frac{1}{\pi} \cos \frac{\pi s}{2} \, 2^{1-s} \sqrt{\pi} \, \Gamma(s) = \frac{2^{1-s}}{\sqrt{\pi}} \cos \frac{\pi s}{2} \, \Gamma(s),\end{aligned}\]
so
\[\begin{aligned}{}& A^{2s-1} \left(\frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)}\right)^{r_1} \left(\frac{\Gamma(s)}{\Gamma(1-s)}\right)^{r_2} \\ &= 2^{-r_2(2s-1)} \pi^{-\frac{n}{2}(2s-1)} |\Delta|^{\frac{1}{2}(2s-1)} \frac{1}{\pi^{\frac{r_1}{2}+r_2}} 2^{r_1-r_1s+r_2} \left(\cos \frac{\pi s}{2}\right)^{r_1+r_2} \left(\sin \frac{\pi s}{2}\right)^{r_2} (\Gamma(s))^{r_1+2r_2} \\ &= \left(\frac{2}{(2\pi)^s}\right)^n |\Delta|^{s-\frac{1}{2}} \left(\cos \frac{\pi s}{2}\right)^{r_1+r_2} \left(\sin \frac{\pi s}{2}\right)^{r_2} (\Gamma(s))^n.\end{aligned}\]

\KOpening{C2}{2}{Chapter Two.}{On the roots of the zeta function in the \Example{30}critical strip.}{Chapter Two. On the roots of the zeta function in the critical strip}

\setcounter{footnote}{0}\PaperStart{15}{§ 14. Lemmas from the theory of functions}
\SecTitle{§~14.}{Lemmas from the theory of functions.}

\AtKey{\Here-th-d-43}\textbf{Definition 43:} \emph{If $f(x)$ is a complex function defined for all sufficiently large real $x$ and $g(x)$ is a function positive for all sufficiently large real $x$, by}
\[f(x) = O(g(x))\]
\emph{I mean that from a certain point on, that is, for all $x \geq \xi$,}
\[\frac{|f(x)|}{g(x)}\]
\emph{is bounded; and by}
\[f(x) = o(g(x))\]
\emph{I mean that}
\[\lim\limits_{x=\infty} \frac{f(x)}{g(x)} = 0.\]
\emph{Both symbols $O$, $o$ are also used when $x$ goes to infinity not continuously but through the integer values or some other range of values specified in each case.}

\AtKey{\Here-th-t-157}\Pg{77}\textbf{Theorem 157:} \emph{For $s > 0$ (with all logarithms denoting the real value),}
\[\log \Gamma(s) = (s - \tfrac{1}{2}) \log s - s + c + \sum\limits_{m=0}^{\infty} \left((s + m + \tfrac{1}{2}) \log \frac{s+m+1}{s+m} - 1\right),\]
\emph{where $c$ is a constant.}

\textbf{Proof:} Let $s > 0$. As is well known,
\[\begin{gathered} \Gamma(s) = \lim\limits_{q=\infty} \frac{q^s q!}{s(s+1) \cdots (s+q)}, \\ \log \Gamma(s) = \lim\limits_{q=\infty} \left(-\sum\limits_{m=0}^{q} \log (s + m) + \log q! + s \log q\right).\end{gathered}\]

On the other hand, for integer $q > 0$ we have
\[\begin{aligned}{}& \sum\limits_{m=0}^{q} \left((s + m + \tfrac{1}{2}) \log \frac{s+m+1}{s+m} - 1\right) \\ &= \sum\limits_{m=0}^{q} (s + m + \tfrac{1}{2}) \, (\log (s + m + 1) - \log (s + m)) - q - 1 \\ &= \sum\limits_{m=0}^{q} \log (s + m) \, (-(s + m + \tfrac{1}{2}) + (s + m - 1 + \tfrac{1}{2})) \\ & - (s - \tfrac{1}{2}) \log s + (s + q + \tfrac{1}{2}) \log (s + q + 1) - q - 1 \\ &= -\sum\limits_{m=0}^{q} \log (s + m) - (s - \tfrac{1}{2}) \log s + (s + q + \tfrac{1}{2}) \log (s + q + 1) - q - 1,\end{aligned}\]
so, with the estimate referring to $q$ increasing through integer values,
\FA{0-122}\[\begin{aligned}{}&= \log \Gamma(s) - \log q! - s \log q + o(1) - (s - \tfrac{1}{2}) \log s \\ &\qquad + (q + s + \tfrac{1}{2}) \left(\log q + \frac{s+1}{q} + O\left(\frac{1}{q^2}\right)\right) - q - 1 \\ &= \log \Gamma(s) - \log q! - s \log q + o(1) - (s - \tfrac{1}{2}) \log s \\ &\qquad + q \log q + (s + \tfrac{1}{2}) \log q + s + 1 - q - 1 \\ &= \log \Gamma(s) - (s - \tfrac{1}{2}) \log s + s - \log q! + q \log q - q + \tfrac{1}{2} \log q + o(1).\end{aligned} \tag{122}\]

Now
\FA{0-123}\[\sum\limits_{m=0}^{\infty} \left((s + m + \tfrac{1}{2}) \log \frac{s+m+1}{s+m} - 1\right) \tag{123}\]
\Pg{78}converges; for the right-hand side of the power series expansion
\FA{0-124}\[(z+\tfrac{1}{2})\log\frac{z+1}{z}-1=(z+\tfrac{1}{2})\left(\frac{1}{z}-\frac{1}{2z^2}+\frac{1}{3z^3}-\cdots\right)-1=\frac{a_2}{z^2}+\frac{a_3}{z^3}+\cdots \tag{124}\]
converges for $|z|>1$ --- a fact we will also need later for complex $z$. Further, for $|z|>2$,
\FA{0-125}\[\left|\frac{a_2}{z^2}+\frac{a_3}{z^3}+\cdots\right|\leq\frac{1}{|z|^2}\left(|a_2|+\frac{|a_3|}{2}+\frac{|a_4|}{4}+\cdots\right)=\frac{a}{|z|^2}, \tag{125}\]
where $a$ is an \Example{2}absolute constant. Hence for any $s>0$ and for $m\geq 2$ the general term of \FR{0-123}{(123)} is in absolute value
\[\leq\frac{a}{(s+m)^2}<\frac{a}{m^2},\]
so \FR{0-123}{(123)} converges. Thus by \FR{0-122}{(122)}, $\log q!-q\log q+q-\frac{1}{2}\log q$ tends to a constant $c$ as $q\to\infty$, and Theorem \Go{\Here-th-t-157}{157} is proved.

\AtKey{\Here-th-t-158}\textbf{Theorem 158:} \emph{Let $\log\Gamma(s)$ and $\log s$ denote the single-valued regular branches in the plane slit from $0$ to $-\infty$ (along the real axis) that are real for $s>0$. Then as $t$ increases, uniformly in every strip $\sigma_1\leq\sigma\leq\sigma_2$,}
\[G(s)=\log\Gamma(s)-((s-\tfrac{1}{2})\log s-s+c)=O\left(\frac{1}{t}\right),\]
\emph{that is, for a suitable choice of $t_0(\sigma_1,\sigma_2)$ and $b=b(\sigma_1,\sigma_2)$, for $\sigma_1\leq\sigma\leq\sigma_2$, $t>t_0$,}
\FA{0-126}\[|G(s)|<\frac{b}{t}. \tag{126}\]

\textbf{Proof:} By Theorem \Go{\Here-th-t-157}{157} and \FR{0-124}{(124)}, for $s>1$ (since $s+m>1$),
\FA{0-127}\[G(s)=\sum\limits_{m=0}^{\infty}\sum\limits_{k=2}^{\infty}\frac{a_k}{(s+m)^k}. \tag{127}\]
I claim that in the connected region of the $s$-plane where at least one of the inequalities $t>2$, $\sigma>2$, $t<-2$ holds, the $\sum\limits_{m}$ on the right in \FR{0-127}{(127)}, whose general term is regular there since $|s+m|>1$, converges, uniformly in every bounded subregion, so that the right-hand side of \FR{0-127}{(127)} is regular in that region and represents $G(s)$. Indeed, \Pg{79}in this region, since $|s+m|>2$, it follows from \FR{0-125}{(125)} that
\FA{0-128}\[\left|\sum\limits_{k=2}^{\infty}\frac{a_k}{(s+m)^k}\right|\leq\frac{a}{|s+m|^2}, \tag{128}\]
which in every bounded subregion is $<\frac{2a}{m^2}$ from a certain point on (independent of $s$).
\Figs{\Fig{1}{A hatched region surrounds, above, on the right and below, an unhatched half-strip open to the left, whose edges are labeled $t=2$ (top), $\sigma=2$ (right) and $t=-2$ (bottom) and in which the point $0$ is marked.}}

From \FR{0-128}{(128)} it follows further that for $t>2$
\FA{0-129}\[|G(s)|\leq a\sum\limits_{m=0}^{\infty}\frac{1}{|s+m|^2}=a\sum\limits_{m=0}^{[t]}\frac{1}{(\sigma+m)^2+t^2}+a\sum\limits_{m=[t]+1}^{\infty}\frac{1}{(\sigma+m)^2+t^2}. \tag{129}\]
Now let $\sigma_1$ and $\sigma_2>\sigma_1$ be given. For\footnote{$\operatorname{Max.}(\alpha,\beta)$ (maximum of $\alpha$ and $\beta$) means the greater of the two numbers $\alpha,\beta$ or, if they are equal, their common value. Correspondingly, later I write $\operatorname{Min.}(\alpha,\beta)$ (minimum of $\alpha$ and $\beta$).} $t>\operatorname{Max.}(2,2(1-\sigma_1))$, $\sigma_1\leq\sigma\leq\sigma_2$, in the last sum of \FR{0-129}{(129)} we have $\sigma+m>\sigma_1+t>\frac{t}{2}+1$, so
\[\sum\limits_{m=[t]+1}^{\infty}\frac{1}{(\sigma+m)^2+t^2}<\sum\limits_{m=[t]+1}^{\infty}\frac{1}{(\sigma+m)^2}<\int\limits_{[t]}^{\infty}\frac{dm}{(\sigma+m)^2}=\int\limits_{\sigma+[t]}^{\infty}\frac{du}{u^2}\leq\int\limits_{\sigma_1+[t]}^{\infty}\frac{du}{u^2}<\int\limits_{\frac{t}{2}}^{\infty}\frac{du}{u^2}=\frac{2}{t};\]
further, there we have
\[\sum\limits_{m=0}^{[t]}\frac{1}{(\sigma+m)^2+t^2}<\sum\limits_{m=0}^{[t]}\frac{1}{t^2}=\frac{[t]+1}{t^2}<\frac{t+t}{t^2}=\frac{2}{t};\]
hence for $\sigma_1\leq\sigma\leq\sigma_2$, $t>\operatorname{Max.}(2,2(1-\sigma_1))=t_0$,
\[|G(s)|<\frac{4a}{t}.\]
Thus $b$ in \FR{0-126}{(126)} is even an absolute constant.

\AtKey{\Here-th-t-159}\textbf{Theorem 159:} \emph{If $\log\Gamma(s)$ has the meaning given in Theorem \textup{\Go{\Here-th-t-158}{158}}, then uniformly in every strip $\sigma_1\leq\sigma\leq\sigma_2$,}
\FA{0-130}\[\log\Gamma(s)=-\frac{\pi}{2}t+\left(\sigma-\frac{1}{2}\right)\log t+ti(\log t-1)+\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)i+c+O\left(\frac{1}{t}\right). \tag{130}\]

\textbf{Proof:} For $t>0$ the logarithm in Theorem \Go{\Here-th-t-158}{158} is given by
\[\begin{aligned}\log s=\log(ti)+\int\limits_{ti}^{\sigma+ti}\frac{dz}{z}&=\log t+\frac{\pi}{2}i+\int\limits_{0}^{\sigma}\frac{du}{u+ti}\\&=\log t+\frac{\pi}{2}i+\int\limits_{0}^{\sigma}\frac{du}{ti}+\int\limits_{0}^{\sigma}du\left(\frac{1}{u+ti}-\frac{1}{ti}\right)\\&=\log t+\frac{\pi}{2}i-\frac{\sigma}{t}i-\int\limits_{0}^{\sigma}\frac{u}{ti(u+ti)}\,du,\end{aligned}\]
\Pg{80}so that by
\[\left|\int\limits_{0}^{\sigma}\frac{u}{ti(u+ti)}\,du\right|\leq\frac{1}{t^2}\int\limits_{0}^{|\sigma|}u\,du=\frac{\sigma^2}{2t^2}\]
it follows from Theorem \Go{\Here-th-t-158}{158}, uniformly in the strip $\sigma_1\leq\sigma\leq\sigma_2$, that
\[\begin{aligned}\log\Gamma(s)&=\left(\sigma-\frac{1}{2}+ti\right)\left(\log t+\frac{\pi}{2}i-\frac{\sigma}{t}i+O\left(\frac{1}{t^2}\right)\right)-\sigma-ti+c+O\left(\frac{1}{t}\right)\\&=\left(\sigma-\frac{1}{2}\right)\log t+ti\log t+\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)i-\frac{\pi}{2}t+O\left(\frac{1}{t}\right)+\sigma-\sigma-ti+c,\end{aligned}\]
that is, the assertion.

\AtKey{\Here-th-t-160}\textbf{Theorem 160:} \emph{For $\sigma_1\leq\sigma\leq\sigma_2$ we have uniformly}
\FA{0-131}\[\Gamma(s)=b(\sigma)e^{-\frac{\pi}{2}t}t^{\sigma-\frac{1}{2}}e^{ti(\log t-1)}\left(1+O\left(\frac{1}{t}\right)\right), \tag{131}\]
\emph{where $|b(\sigma)|=e^c$ and thus is absolutely constant.}

\textbf{Proof:} We have
\[e^{O\left(\frac{1}{t}\right)}=1+O\left(\frac{1}{t}\right);\]
for when $|z|<1$,
\[|e^z-1|\leq B|z|,\]
where $B$ is absolutely constant. Thus \FR{0-131}{(131)} follows from \FR{0-130}{(130)} with $b=e^{\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)i+c}$.

\AtKey{\Here-th-t-161}\textbf{Theorem 161:} \emph{For $\sigma_1\leq\sigma\leq\sigma_2$ we have uniformly}
\[\lim\limits_{t=\infty}\frac{|\Gamma(s)|}{e^{-\frac{\pi}{2}t}t^{\sigma-\frac{1}{2}}}=e^c.\]

\textbf{Proof:} Follows immediately from Theorem \Go{\Here-th-t-160}{160}.

\AtKey{\Here-th-t-162}\textbf{Theorem 162:} \emph{For $\sigma_1\leq\sigma\leq\sigma_2$ we have uniformly}
\[\frac{1}{\Gamma(s)}=O(e^{2t}).\]

\textbf{Proof:} By Theorem \Go{\Here-th-t-161}{161}, for $t>t_1(\sigma_1,\sigma_2)$, where $t_1>1$ is to be chosen,
\[\frac{|\Gamma(s)|}{e^{-\frac{\pi}{2}t}t^{\sigma-\frac{1}{2}}}>\frac{1}{2}e^c\]
\[\left|\frac{1}{\Gamma(s)}\right|<2e^{-c}e^{\frac{\pi}{2}t}t^{\frac{1}{2}-\sigma}\leq 2e^{-c}e^{\frac{\pi}{2}t}t^{\frac{1}{2}-\sigma_1},\]
where the right-hand side is independent of $\sigma$\Sic{5} and is $O(e^{2t})$.

\AtKey{\Here-th-t-163}\textbf{Theorem 163:} \emph{For $\sigma_1\leq\sigma\leq\sigma_2$ we have uniformly}\footnote{$\mathfrak{I} z$ denotes the coefficient $v$ of $i$ in the complex number $z=u+vi$.}
\[\mathfrak{I}\log\Gamma(s)=\mathfrak{I}\int\limits_{1}^{s}\frac{\Gamma'}{\Gamma}(z)dz=\operatorname{arc}\Gamma(s)=t\log t-t+O(1).\]

\Pg{81}\textbf{Proof:} From \FR{0-130}{(130)} it follows uniformly that
\[\mathfrak{I}\log\Gamma(s)=t(\log t-1)+\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)+O\left(\frac{1}{t}\right),\]
and $\frac{\pi}{2}\left(\sigma-\frac{1}{2}\right)$ is bounded for $\sigma_1\leq\sigma\leq\sigma_2$.

\AtKey{\Here-th-t-164}\textbf{Theorem 164:} \emph{For $\sigma_1\leq\sigma\leq\sigma_2$ we have uniformly}
\[\frac{\Gamma'}{\Gamma}(s)=O(\log t).\]

\textbf{Proof:} By
\[\Gamma(s+1)=s\Gamma(s)\]
\[\frac{\Gamma'}{\Gamma}(s+1)=\frac{1}{s}+\frac{\Gamma'}{\Gamma}(s),\]
we may assume $\sigma_1=1$, $\sigma_2=2$. From
\[\frac{1}{\Gamma(s)}=e^{Cs}s\prod\limits_{m=1}^{\infty}\left(1+\frac{s}{m}\right)e^{-\frac{s}{m}}\]
\FA{0-132}\[\frac{\Gamma'}{\Gamma}(s)=-C-\frac{1}{s}-\sum\limits_{m=1}^{\infty}\left(\frac{\frac{1}{m}}{1+\frac{s}{m}}-\frac{1}{m}\right)=-C-\frac{1}{s}+s\sum\limits_{m=1}^{\infty}\frac{1}{m(s+m)} \tag{132}\]
it follows for $1\leq\sigma\leq 2$, $t\geq 2$, that
\[\begin{gathered}\left|\frac{\Gamma'}{\Gamma}(s)\right|<C+1+(2+t)\left(\sum\limits_{m=1}^{[t]}\frac{1}{mt}+\sum\limits_{m=[t]+1}^{\infty}\frac{1}{m(m+1)}\right)\\=C+1+(2+t)\left(\frac{1}{t}\sum\limits_{m=1}^{[t]}\frac{1}{m}+\frac{1}{[t]+1}\right)<C+1+2t\left(\frac{1}{t}(1+\log t)+\frac{1}{t}\right)\\=C+5+2\log t=O(\log t).\end{gathered}\]

\AtKey{\Here-th-t-165}\textbf{Theorem 165:} \emph{For $\sigma\geq 2$,}
\[\left|\frac{\Gamma'}{\Gamma}(s)\right|<c_1\log|s|,\]
\emph{where $c_1$ is an absolute constant.}

\textbf{Proof:} For $\sigma\geq 2$, by \FR{0-132}{(132)},
\[\begin{gathered}\left|\frac{\Gamma'}{\Gamma}(s)\right|\leq C+\frac{1}{2}+|s|\sum\limits_{m=1}^{\infty}\frac{1}{m|s+m|}<C+1+|s|\sum\limits_{m=1}^{[|s|]}\frac{1}{m|s|}+|s|\sum\limits_{m=[|s|]+1}^{\infty}\frac{1}{m(m+1)}\\\leq C+1+1+\log|s|+\frac{|s|}{[|s|]+1}<C+3+\log|s|<c_1\log|s|.\end{gathered}\]

\AtKey{\Here-th-t-166}\textbf{Theorem 166:} \emph{Put the reciprocal of the right-hand side of \textup{\FR{0-121}{(121)}}}
\[\left(\frac{(2\pi)^s}{2}\right)^n|\Delta|^{\frac{1}{2}-s}\left(\cos\frac{\pi s}{2}\right)^{-(r_1+r_2)}\left(\sin\frac{\pi s}{2}\right)^{-r_2}\left(\Gamma(s)\right)^{-n}=f(s).\]
\Pg{82}\emph{Then for $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly}
\FA{0-133}\[f(s) = \Lambda_0 t^{n\left(\frac{1}{2}-\sigma\right)} e^{-nti(\log t-\Lambda)} \left(1 + O\left(\frac{1}{t}\right)\right), \tag{133}\]
\emph{where the real $\Lambda$ depends only on $n$, $\Delta$, $r_1$, $r_2$ (that is, only on the field), while the complex, nonzero $\Lambda_0$ depends also on $\sigma$, but $|\Lambda_0|$ is bounded for $\sigma_1 \leq \sigma \leq \sigma_2$, so that from} \FR{0-133}{(133)} \emph{it follows a fortiori, uniformly, that}
\FA{0-134}\[f(s) = O\left(t^{n\left(\frac{1}{2}-\sigma\right)}\right). \tag{134}\]

\textbf{Proof:} From
\[\begin{aligned} \cos\frac{\pi s}{2} &= \frac{1}{2}\left(e^{\frac{\pi s}{2}i} + e^{-\frac{\pi s}{2}i}\right) = \frac{1}{2}\left(e^{-\frac{\pi}{2}t+\frac{\pi}{2}\sigma i} + e^{\frac{\pi}{2}t-\frac{\pi}{2}\sigma i}\right) \\ &= \frac{1}{2} e^{\frac{\pi}{2}t-\frac{\pi}{2}\sigma i}\left(1 + e^{-\pi t+\pi\sigma i}\right)\end{aligned}\]
it follows (uniformly for $\sigma_1 \leq \sigma \leq \sigma_2$, as is everything that follows) that
\FA{0-135}\[\cos\frac{\pi s}{2} = \frac{1}{2} e^{\frac{\pi}{2}t} e^{-\frac{\pi}{2}\sigma i}\left(1 + O\left(\frac{1}{t}\right)\right), \tag{135}\]
so
\FA{0-136}\[\begin{aligned} \sin\frac{\pi s}{2} &= -\cos\frac{\pi(1+s)}{2} = -\frac{1}{2} e^{\frac{\pi}{2}t} e^{-\frac{\pi}{2}(1+\sigma)i}\left(1 + O\left(\frac{1}{t}\right)\right) \\ &= \frac{i}{2} e^{\frac{\pi}{2}t} e^{-\frac{\pi}{2}\sigma i}\left(1 + O\left(\frac{1}{t}\right)\right).\end{aligned} \tag{136}\]

From \FR{0-131}{(131)}, \FR{0-135}{(135)}, and \FR{0-136}{(136)}, since $\left(1 + O\left(\frac{1}{t}\right)\right)^{-1} = 1 + O\left(\frac{1}{t}\right)$ and $\left(1 + O\left(\frac{1}{t}\right)\right)\left(1 + O\left(\frac{1}{t}\right)\right) = 1 + O\left(\frac{1}{t}\right)$, we get the estimate for $f(s)$
\[\begin{aligned} f(s) = {}& 2^{-n} |\Delta|^{\frac{1}{2}} e^{(n\log 2\pi-\log|\Delta|)(\sigma+ti)} \left(\frac{1}{2}\right)^{-(r_1+r_2)} \left(\frac{i}{2}\right)^{-r_2} e^{-\frac{n\pi}{2}t} e^{\frac{n\pi}{2}\sigma i} \\ & \times (b(\sigma))^{-n} e^{\frac{n\pi}{2}t} t^{-n\left(\sigma-\frac{1}{2}\right)} e^{-nti(\log t-1)} \left(1 + O\left(\frac{1}{t}\right)\right);\end{aligned}\]
thus $f(s)$ has the form of the right-hand side of \FR{0-133}{(133)} with
\[\begin{gathered} \Lambda = \log 2\pi + 1 - \frac{1}{n}\log|\Delta|, \\ \Lambda_0 = 2^{-n} |\Delta|^{\frac{1}{2}} \left(\frac{(2\pi)^n}{|\Delta|}\right)^{\sigma} \frac{i^{-r_2}}{2^{-n}} e^{\frac{n\pi}{2}\sigma i} (b(\sigma))^{-n}, \\ |\Lambda_0| = |\Delta|^{\frac{1}{2}} \left(\frac{(2\pi)^n}{|\Delta|}\right)^{\sigma} e^{-cn}.\end{gathered}\]

\AtKey{\Here-th-t-167}\Pg{83}\textbf{Theorem 167:} \emph{Let $G(s)$ be regular for $|s - s_0| \leq R$, with $\mu = |G(s_0)| \neq 0$. Let $G(s)$ have exactly $v$ zeros in the disk $|s - s_0| \leq \frac{R}{4}$ ($v \geq 0$), multiple zeros counted --- as always in analogous cases --- according to their multiplicity. Let}
\[M = \underset{|s-s_0|=R}{\text{Max.}} |G(s)| = \underset{|s-s_0|\leq R}{\text{Max.}} |G(s)|.\]
\emph{Then}
\[v \leq \log\frac{M}{\mu}.\]

\textbf{Proof:} For $v = 0$ the assertion is trivial, since $\mu \leq M$. Let $v > 0$, then, and let $s_1, \cdots, s_v$ be the zeros in the disk $|s - s_0| \leq \frac{R}{4}$. The function
\[\frac{G(s)}{(s-s_1)\cdots(s-s_v)} = g(s)\]
is regular for $|s - s_0| \leq R$; on the boundary, since the distances satisfy the inequality below, we have the bound
\[\begin{gathered} \begin{aligned} |s - s_l| = |s - s_0 + s_0 - s_l| &\geq |s - s_0| - |s_l - s_0| = R - |s_l - s_0| \\ &\geq 3|s_l - s_0| \qquad (1 \leq l \leq v), \end{aligned} \\ |g(s)| \leq \frac{M}{3|s_1-s_0|\cdots 3|s_v-s_0|},\end{gathered}\]
and at the center
\[|g(s_0)| = \frac{\mu}{|s_1-s_0|\cdots|s_v-s_0|};\]
hence
\[\begin{gathered} \frac{\mu}{|s_1-s_0|\cdots|s_v-s_0|} \leq \frac{M}{3|s_1-s_0|\cdots 3|s_v-s_0|} = \frac{M}{3^v|s_1-s_0|\cdots|s_v-s_0|}, \\ e^v < 3^v \leq \frac{M}{\mu}, \\ v < \log\frac{M}{\mu}.\end{gathered}\]

\AtKey{\Here-th-t-168}\textbf{Theorem 168:} \emph{Let $G(s)$ be regular for $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$ (region $\mathfrak{G}$). For $\sigma = \sigma_1$ and $\sigma = \sigma_2$ let}
\[G(s) = O(1)\]
\emph{as $t$ increases; for $\sigma_1 \leq \sigma \leq \sigma_2$ let}
\[G(s) = O(e^{\gamma t})\]
\emph{uniformly, where $\gamma$ is independent of $\sigma$ and $t$. Then in the interior of $\mathfrak{G}$ too we have uniformly}
\[G(s) = O(1).\]
\Figs{\Fig{2}{A hatched half-strip, open at the top, with the left side $\sigma=\sigma_1$, the right side $\sigma=\sigma_2$ and the lower side $t=t_0$.}}

\Pg{84}\textbf{Proof:} By hypothesis there is a $B$ such that on the whole boundary of the region $\mathfrak{G}$
\[|G(s)| \leq B;\]
I put further $\text{Max. }(\sigma_1^2, \sigma_2^2) = b$.

Let $\varepsilon > 0$. The function
\[g(s) = e^{\varepsilon s^2} G(s)\]
is regular in $\mathfrak{G}$; there we also have
\[|g(s)| = e^{\varepsilon(\sigma^2-t^2)} |G(s)| \leq e^{\varepsilon(b-t^2)} |G(s)|.\]
Thus on the boundary of $\mathfrak{G}$
\FA{0-137}\[|g(s)| \leq e^{\varepsilon b} B; \tag{137}\]
in the interior, by the uniform estimate
\[g(s) = O(e^{-\varepsilon t^2} e^{\gamma t}) = o(1),\]
$g(s)$ tends uniformly to $0$. Every interior point of $\mathfrak{G}$ can therefore be enclosed in a rectangle (bounded by the lines $\sigma = \sigma_1$, $\sigma = \sigma_2$, $t = t_0$, and $t = t_1$ for a suitable choice of $t_1$) on whose entire boundary \FR{0-137}{(137)} holds. Hence \FR{0-137}{(137)} holds for every point of $\mathfrak{G}$, so
\[|G(s)| = e^{\varepsilon(t^2-\sigma^2)} |g(s)| \leq e^{\varepsilon(t^2-\sigma^2+b)} B,\]
and consequently, since $\varepsilon > 0$ was arbitrary,
\[|G(s)| \leq B.\]
\Figs{\Fig{3}{A half-strip, open at the top, with the left side $\sigma=\sigma_1$, the right side $\sigma=\sigma_2$ and the lower side $t=t_0$; a horizontal segment $t=t_1$ near the upper edge cuts off a rectangle from it.}}

\setcounter{footnote}{0}\PaperStart{16}{§ 15. On the ordinates of the roots of ζ(s) in the critical strip}
\SecTitle{§~15.}{On the ordinates of the roots of $\zeta(s)$ in the critical strip.}

\AtKey{\Here-th-t-169}\textbf{Theorem 169:} \emph{In every half-plane $\sigma \geq \sigma_1$ we have uniformly}
\[\zeta(s; \mathfrak{K}) = O(t^Q)\]
\emph{and}
\[\zeta(s) = O(t^Q),\]
\emph{where $Q$ depends on $\sigma_1$. In particular, if $\sigma_1 < 0$, the number $Q = n(\frac{1}{2} - \sigma_1)$ may be chosen.}

\textbf{Proof:} Since
\[\zeta(s) = \sum\limits_{\mathfrak{K}} \zeta(s; \mathfrak{K}),\]
it suffices to prove the assertion for $\zeta(s; \mathfrak{K})$. We may assume $\sigma_1 < 0$ without loss of generality (otherwise we need only enlarge the strip), and the assertion need be proved only for the strip $\sigma_1 \leq \sigma \leq 2$, since for $\sigma \geq 2$ even $|\zeta(s; \mathfrak{K})|$ is bounded.

\Pg{85}For $\sigma = 2$ we have
\[|\zeta(s; \mathfrak{K})| \leq \zeta(2),\]
so
\FA{0-138}\[\zeta(s; \mathfrak{K}) = O(1). \tag{138}\]

For $\sigma = \sigma_1$, by Theorem \Go{\Here-th-t-166}{166}, formula \FR{0-134}{(134)},
\[\frac{\zeta(s; \mathfrak{K})}{\zeta(1-s; \widehat{\mathfrak{K}})} = f(s) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)}),\]
so, since
\[|\zeta(1 - s; \widehat{\mathfrak{K}})| \leq \zeta(1 - \sigma_1),\]
\FA{0-139}\[\zeta(s; \mathfrak{K}) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)}). \tag{139}\]

For $\sigma_1 < \sigma < 2$, by assertion 4 of Theorem \Go{\Here-th-t-154}{154} and \FR{0-104}{(104)}, we have uniformly
\[\zeta(s; \mathfrak{K}) = \frac{1}{\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1}} \frac{1}{(\Gamma(s))^{r_2}} O(1),\]
so by Theorem \Go{\Here-th-t-162}{162} we have uniformly
\FA{0-140}\[\zeta(s; \mathfrak{K}) = \left(O\left(e^{2\frac{t}{2}}\right)\right)^{r_1} (O(e^{2t}))^{r_2} O(1) = O(e^{(r_1+2r_2)t}) = O(e^{nt}). \tag{140}\]

I now apply Theorem \Go{\Here-th-t-168}{168} for $\sigma_1 \leq \sigma \leq \sigma_2 = 2$, $t \geq t_0 = 1$, to the function
\[G(s) = \frac{\zeta(s; \mathfrak{K})}{s^{n\left(\frac{1}{2}-\sigma_1\right)}},\]
where $s^{n\left(\frac{1}{2}-\sigma_1\right)}$ denotes the branch positive for $s > 0$ and regular in the plane slit from $0$ to $-\infty$. Since for $t \geq 1$
\[|s^{n\left(\frac{1}{2}-\sigma_1\right)}| = |s|^{n\left(\frac{1}{2}-\sigma_1\right)} \geq t^{n\left(\frac{1}{2}-\sigma_1\right)},\]
for $\sigma = \sigma_1$ we have by \FR{0-139}{(139)}
\[G(s) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)} t^{-n\left(\frac{1}{2}-\sigma_1\right)}) = O(1),\]
for $\sigma = \sigma_2$ by \FR{0-138}{(138)}
\[G(s) = O(t^{-n\left(\frac{1}{2}-\sigma_1\right)}) = O(1),\]
and for $\sigma_1 < \sigma < \sigma_2$ by \FR{0-140}{(140)} uniformly
\[G(s) = O(e^{nt} t^{-n\left(\frac{1}{2}-\sigma_1\right)}) = O(e^{nt});\]
hence by Theorem \Go{\Here-th-t-168}{168} for $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly
\[\begin{gathered} G(s) = O(1), \\ |\zeta(s; \mathfrak{K})| = |\sigma + ti|^{n\left(\frac{1}{2}-\sigma_1\right)} O(1) = O(t^{n\left(\frac{1}{2}-\sigma_1\right)}).\end{gathered}\]

\AtKey{\Here-th-t-170}\Pg{86}\textbf{Theorem 170:} \emph{For $\sigma > 1$,}
\[\frac{\zeta'}{\zeta}(s) = -\sum\limits_{\mathfrak{p}, m} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}},\]
\emph{where $\mathfrak{p}$ runs through the prime ideals and $m$ through the positive rational integers, in any order.}

\textbf{Proof:} For $|z| < 1$ we have
\[\frac{1}{1 - z} = e^{\sum\limits_{m=1}^{\infty} \frac{z^m}{m}};\]
hence for $\sigma > 1$ and all $\mathfrak{p}$
\[\frac{1}{1 - \frac{1}{N\mathfrak{p}^s}} = e^{\sum\limits_{m} \frac{1}{m N\mathfrak{p}^{ms}}},\]
and consequently by \FR{0-84}{(84)}
\[\zeta(s) = e^{\sum\limits_{\mathfrak{p}, m} \frac{1}{m N\mathfrak{p}^{ms}}};\]
the double series in the exponent converges absolutely, and for $\sigma > 1 + \delta$, $\delta > 0$, also uniformly, since
\[\sum\limits_{\mathfrak{p}, m} \frac{1}{N\mathfrak{p}^{m(1+\delta)}}\]
converges as a subseries of $\sum\limits_{\mathfrak{a}} \frac{1}{N\mathfrak{a}^{1+\delta}}$. Hence
\[\zeta'(s) = \zeta(s) \sum\limits_{\mathfrak{p}, m} \frac{-m \log N\mathfrak{p}}{m N\mathfrak{p}^{ms}} = -\zeta(s) \sum\limits_{\mathfrak{p}, m} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}.\]

\AtKey{\Here-th-t-171}\textbf{Theorem 171:} \emph{Let\footnote{There is no danger of confusion with the symbol $N$ for the norm, which does not occur at the same time.} $N(T)$ for $T > 0$ denote the number of zeros\footnote{Here multiple zeros, as always, are to be counted according to their multiplicity.} of $\zeta(s)$ belonging to the rectangle $0 \leq \sigma \leq 1$, $0 < t \leq T$ (or, what by Theorem \Go{\Here-th-t-155}{155} is the same thing, to the horizontal strip $0 < t \leq T$). Then as $T$ increases,}
\FA{0-141}\[N(T) = \frac{n}{2\pi} T \log T + \frac{\log |\Delta| - n - n \log 2\pi}{2\pi} T + O(\log T). \tag{141}\]
\Figs{\Fig{4}{An upright rectangle whose vertical sides are extended upward beyond the upper side; the left side is labeled $\sigma = 0$, the right side $\sigma = 1$, the lower side $t = 0$, the upper side $t = T$.}}

\emph{The function $\zeta(s)$ thus has infinitely many roots in the strip $0 \leq \sigma \leq 1$.}

\textbf{Proof:} $N(T)$ is the number of roots in the given rectangle of the function
\FA{0-142}\[\Phi(s) = A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} \zeta(s), \tag{142}\]
\Pg{87}regular throughout the plane except at $s = 0$ and $s = 1$; thus if $q > 0$ is chosen so that no ordinate of a zero is both $> 0$ and $\leq q$, then for $T > q$ it is the number of roots of $\Phi(s)$ in the rectangle $0 \leq \sigma \leq 1$, $q \leq t \leq T$.

It suffices to prove \FR{0-141}{(141)} as $T$ increases while skipping all ordinates of roots; for if for all such $T > \tau$ we have proved
\FA{0-143}\[|N(T) - A_1 T \log T - A_2 T| \leq \beta \log T, \tag{143}\]
where $\beta$, $A_1$, and $A_2$ are independent of $T$, then for a $T_0 > \tau$ that is not “root-free,” since for all sufficiently small positive $\delta$, first,
\[N(T_0 + \delta) = N(T_0),\]
and second, by \FR{0-143}{(143)},
\[|N(T_0 + \delta) - A_1(T_0 + \delta) \log (T_0 + \delta) - A_2(T_0 + \delta)| \leq \beta \log (T_0 + \delta),\]
we get \FR{0-143}{(143)} also with $T = T_0$ by letting $\delta$ tend to 0.

For “root-free” $T > q$, since $N(T)$ is also the number of roots in the rectangle $1 - a \leq \sigma \leq a$, $q \leq t \leq T$, where for now $a$ is any number $> 1$, and since the boundary of this rectangle is root-free, Cauchy's formula gives
\[2\pi i N(T) = \int \frac{\Phi'}{\Phi}(s) ds,\]
with the integral taken over the boundary of the rectangle in the positive direction. Accordingly,
\FA{0-144}\[2\pi N(T) = \mathfrak{I} \int \frac{\Phi'}{\Phi}(s) ds. \tag{144}\]
\Figs{\Fig{5}{An upright rectangle with the left side $\sigma = 1 - a$, the right side $\sigma = a$, the lower side $t = q$ and the upper side $t = T$, on which the point $\frac{1}{2} + Ti$ is marked by a heavy dot; two dashed vertical lines $\sigma = 0$ and $\sigma = 1$ pass through the rectangle, and a dashed horizontal line $t = 0$ lies below it.}}

The integral over the lower side of the rectangle, which is independent of $T$, is $O(1)$.

The imaginary part of the integral over the right side is equal to the imaginary part of the integral over the left side. For by Theorem \Go{\Here-th-t-155}{155}, 2,
\FA{0-145}\[\Phi(s) = \Phi(1 - s) \tag{145}\]
\[\Phi'(s) = -\Phi'(1 - s)\]
\FA{0-146}\[\frac{\Phi'}{\Phi}(s) = -\frac{\Phi'}{\Phi}(1 - s); \tag{146}\]
further, by \FR{0-142}{(142)}, $\Phi(s)$ is real for $s > 1$, so that $\frac{\Phi'}{\Phi}(s)$ takes complex conjugate values at complex conjugate $s$; hence by \FR{0-146}{(146)},
\[\begin{aligned} \mathfrak{I} \int\limits_{a+qi}^{a+Ti} \frac{\Phi'}{\Phi}(s) ds &= \int\limits_{q}^{T} \mathfrak{R} \frac{\Phi'}{\Phi}(a + ti) dt = -\int\limits_{q}^{T} \mathfrak{R} \frac{\Phi'}{\Phi}(1 - a - ti) dt \\ &= -\int\limits_{q}^{T} \mathfrak{R} \frac{\Phi'}{\Phi}(1 - a + ti) dt = -\mathfrak{I} \int\limits_{1-a+qi}^{1-a+Ti} \frac{\Phi'}{\Phi}(s) ds = \mathfrak{I} \int\limits_{1-a+Ti}^{1-a+qi} \frac{\Phi'}{\Phi}(s) ds.\end{aligned}\]

\Pg{88}Further, the integrals over the two halves of the upper side of the rectangle are equal; for by \FR{0-146}{(146)},
\[\begin{aligned} \mathfrak{I} \int\limits_{a+Ti}^{\frac{1}{2}+Ti} \frac{\Phi'}{\Phi}(s) ds &= \int\limits_{a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(\sigma + Ti) d\sigma = -\int\limits_{a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(1 - \sigma - Ti) d\sigma \\ &= \int\limits_{a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(1 - \sigma + Ti) d\sigma = -\int\limits_{1-a}^{\frac{1}{2}} \mathfrak{I} \frac{\Phi'}{\Phi}(\sigma + Ti) d\sigma \\ &= \int\limits_{\frac{1}{2}}^{1-a} \mathfrak{I} \frac{\Phi'}{\Phi}(\sigma + Ti) d\sigma = \mathfrak{I} \int\limits_{\frac{1}{2}+Ti}^{1-a+Ti} \frac{\Phi'}{\Phi}(s) ds.\end{aligned}\]

Thus \FR{0-144}{(144)} becomes, for now,
\FA{0-147}\[\pi N(T) = \mathfrak{I} \int\limits_{a+qi}^{\frac{1}{2}+Ti} \frac{\Phi'}{\Phi}(s) ds + O(1), \tag{147}\]
the integral taken first upward to $a + Ti$, then to the left.

Now by \FR{0-142}{(142)},
\[\frac{\Phi'}{\Phi}(s) = \log A + \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) + r_2 \frac{\Gamma'}{\Gamma}(s) + \frac{\zeta'}{\zeta}(s),\]
and the individual terms give
\[\begin{gathered} \mathfrak{I} \int\limits_{a+qi}^{\frac{1}{2}+Ti} \log A ds = \mathfrak{I}((\tfrac{1}{2} - a + (T - q)i) \log A) = (T - q) \log A = T \log A + O(1); \\ \begin{aligned} \mathfrak{I}\left(r_2 \int\limits_{a+qi}^{\frac{1}{2}+Ti} \frac{\Gamma'}{\Gamma}(s) ds\right) &= r_2(\mathfrak{I} \log \Gamma(\tfrac{1}{2} + Ti) - \mathfrak{I} \log \Gamma(a + qi)) \\ &= r_2(T \log T - T) + O(1)\end{aligned}\end{gathered}\]
by Theorem \Go{\Here-th-t-163}{163} (used only for fixed $\sigma = \frac{1}{2}$);
\[\begin{aligned} \mathfrak{I}\left(\frac{r_1}{2} \int\limits_{a+qi}^{\frac{1}{2}+Ti} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) ds\right) &= \frac{r_1}{2}\left(2 \mathfrak{I} \log \Gamma\left(\frac{1}{4} + \frac{T}{2} i\right) - 2 \mathfrak{I} \log \Gamma\left(\frac{a}{2} + \frac{q}{2} i\right)\right) \\ &= r_1\left(\frac{T}{2} \log \frac{T}{2} - \frac{T}{2}\right) + O(1),\end{aligned}\]
likewise by Theorem \Go{\Here-th-t-163}{163}; further, since by Theorem \Go{\Here-th-t-170}{170} $\frac{\zeta'}{\zeta}(s)$ is a series $\sum\limits_{m=2}^{\infty} \frac{c_m}{m^s}$ absolutely convergent \Pg{89}for $\sigma = a$,
\[\begin{gathered} \left| \mathfrak{I} \int\limits_{a+qi}^{a+Ti} \frac{\zeta'}{\zeta}(s) ds \right| = \left| \mathfrak{I} \int\limits_{a+qi}^{a+Ti} \sum\limits_{m=2}^{\infty} \frac{c_m}{m^s} ds \right| \\ = \left| -\mathfrak{I} \sum\limits_{m=2}^{\infty} \frac{c_m}{m^{a+Ti} \log m} + \mathfrak{I} \sum\limits_{m=2}^{\infty} \frac{c_m}{m^{a+qi} \log m} \right| \leq 2 \sum\limits_{m=2}^{\infty} \frac{|c_m|}{m^a \log m} = O(1).\end{gathered}\]

Accordingly, \FR{0-147}{(147)} gives
\[\begin{aligned} \pi N(T) = {} & T \log A + O(1) + \frac{r_1}{2} T \log T - \frac{r_1}{2} T \log 2 \\ & - \frac{r_1}{2} T + r_2 T \log T - r_2 T + \mathfrak{I} \int\limits_{a+Ti}^{\frac{1}{2}+Ti} \frac{\zeta'}{\zeta}(s) ds,\end{aligned}\]
so, putting
\[\mathfrak{I} \int\limits_{a+Ti}^{\frac{1}{2}+Ti} \frac{\zeta'}{\zeta}(s) ds = K(T)\]
(all for “root-free” $T$),
\[N(T) = \frac{n}{2\pi} T \log T - \frac{n}{2\pi} T + \frac{\log A}{\pi} T - \frac{r_1 \log 2}{2\pi} T + O(1) + \frac{1}{\pi} K(T).\]
Here the coefficient of $T$ is
\[\begin{aligned}{}& \frac{1}{2\pi}(-n + 2 \log A - r_1 \log 2) \\ = {} & \frac{1}{2\pi}(-n - 2r_2 \log 2 - n \log \pi + \log |\Delta| - r_1 \log 2) \\ = {} & \frac{1}{2\pi}(\log |\Delta| - n - n \log 2\pi);\end{aligned}\]
hence, if $A_1$, $A_2$ are the constants in \FR{0-141}{(141)},
\[N(T) = A_1 T \log T + A_2 T + O(1) + \frac{1}{\pi} K(T).\]

Thus \FR{0-141}{(141)} will be proved if we can establish, for some $a > 1$ and for “root-free” $T$,
\FA{0-148}\[K(T) = O(\log T). \tag{148}\]
And at the same time we note for later that from
\FA{0-149}\[\limsup\limits_{T=\infty} \frac{|K(T)|}{\log T} \leq \gamma \tag{149}\]
as $T$ increases through “root-free” values, it follows that
\FA{0-150}\[\limsup\limits_{T=\infty} \frac{|N(T) - A_1 T \log T - A_2 T|}{\log T} \leq \frac{\gamma}{\pi} \tag{150}\]
\Pg{90}as $T$ increases through “root-free” values, and therefore (by the remark on \FR{0-143}{(143)} above) also as $T$ increases continuously.

But the proof of \FR{0-148}{(148)} is the main difficulty.

The number $a$ has so far been arbitrary $> 1$; I now choose $a$ so that
\FA{0-151}\[\zeta(a) < \frac{3}{2}. \tag{151}\]
I can do this because for $a > 2$ we have
\[\zeta(a) - 1 = \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^a} = \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^2} \cdot \frac{1}{m^{a-2}} \leq \frac{1}{2^{a-2}} \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^2},\]
which therefore tends to $0$ as $a \to \infty$. From \FR{0-151}{(151)} it follows that
\FA{0-152}\[\mathfrak{R}\zeta(a + Ti) = 1 + \sum\limits_{m=2}^{\infty} \mathfrak{R}\,\frac{F(m)}{m^{a+Ti}} \geq 1 - \sum\limits_{m=2}^{\infty} \frac{F(m)}{m^a} = 2 - \zeta(a) > \frac{1}{2}. \tag{152}\]

I now take the “root-free” $T$ to be $> 4a - 2$ and apply Theorem \Go{\Here-th-t-167}{167} to
\[G(s) = \frac{1}{2}(\zeta(s + Ti) + \zeta(s - Ti)),\ s_0 = a,\ R = 4a - 2.\]
The function $G(s)$ is regular in the disk $|s - a| \leq 4a - 2$, since there $\mathfrak{I}(s + Ti) \geq T - (4a - 2) > 0$, $\mathfrak{I}(s - Ti) \leq -T + (4a - 2) < 0$. Further, by \FR{0-152}{(152)},
\[\mu = |G(a)| = |\mathfrak{R}\zeta(a + Ti)| > \frac{1}{2}.\]
Also, $M$ is at most the maximum of $|\zeta(s)|$ in the two disks about $a + Ti$ and $a - Ti$ with radius $4a - 2$; thus, since for reasons of symmetry we need consider only the upper disk, enclosing it in a square gives as an upper bound the maximum of $|\zeta(s)|$ in the square $-3a + 2 \leq \sigma \leq 5a - 2$, $T - 4a + 2 \leq t \leq T + 4a - 2$. But in the strip $-3a + 2 \leq \sigma \leq 5a - 2$ we have by Theorem \Go{\Here-th-t-169}{169}, for suitable $Q$,
\[\zeta(s) = O(t^Q);\]
hence
\[M = O((T + 4a - 2)^Q) = O(T^Q),\]
that is, for $T > T_1$,
\[M < T^{Q+1}.\]

Thus by Theorem \Go{\Here-th-t-167}{167}, for $T > T_1$ the number $v$ of roots of $G(s)$ in the disk $|s - a| \leq \frac{R}{4} = a - \frac{1}{2}$ satisfies
\[v \leq \log \frac{M}{\mu} < \log(2T^{Q+1}) = \log 2 + (Q + 1) \log T;\]
hence
\[v = O(\log T).\]
\Pg{91}A fortiori, for the number $v_1$ of roots on the real segment $\frac{1}{2} \leq s \leq a$ belonging to the disk $|s - a| \leq a - \frac{1}{2}$,
\[v_1 = O(\log T).\]

But on this segment
\[G(s) = \mathfrak{R}\zeta(s + Ti).\]
Thus $\mathfrak{R}\zeta(s)$ vanishes at at most $v_1$ geometrically distinct points on the path of integration from $a + Ti$ to $\frac{1}{2} + Ti$. Hence $\operatorname{arc} \zeta(s)$ changes by at most $(v_1 + 1)\pi$ on this segment; for the image of the segment under $\zeta(s)$ can be divided into $v_1 + 1$ pieces, each of which lies wholly in one of the two half-planes $\mathfrak{R}\zeta \geq 0$ or $\mathfrak{R}\zeta \leq 0$ (without meeting the origin), and thus $\operatorname{arc} \zeta(s)$ changes by at most $\pi$ on each piece. Hence
\[|K(T)| = |\operatorname{arc} \zeta(\frac{1}{2} + Ti) - \operatorname{arc} \zeta(a + Ti)| \leq (v_1 + 1)\,\pi = O(\log T),\]
and \FR{0-148}{(148)}, and thus Theorem \Go{\Here-th-t-171}{171}, is proved.

\AtKey{\Here-th-t-172}\textbf{Theorem 172:} \emph{The sum over all roots $\varrho$ of $\zeta(s)$ in the strip $0 \leq \sigma \leq 1$ (excluding the root $s = 0$ if there is one),}
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^{1+\delta}},\]
\emph{converges for all $\delta > 0$.}

\textbf{Proof:} For reasons of symmetry this need be proved only for the $\varrho$ in the upper half-plane (since in any event there are not infinitely many real roots between $0$ and $1$). If these roots, ordered by increasing ordinates, are called $\varrho_1 = \beta_1 + \gamma_1 i, \cdots, \varrho_k = \beta_k + \gamma_k i, \cdots$ (the order of the $\varrho$ with the same ordinate does not matter), then, since by Theorem \Go{\Here-th-t-171}{171}
\[N(T) = O(T^{1+\frac{\delta}{2}}),\]
it follows as $k$ increases that
\[\begin{gathered} k \leq N(\gamma_k) = O(\gamma_k^{1+\frac{\delta}{2}}), \\ \frac{1}{\gamma_k^{1+\frac{\delta}{2}}} = O\left(\frac{1}{k}\right), \\ \frac{1}{\gamma_k} = O\left(\frac{1}{k^{\frac{1}{1+\frac{\delta}{2}}}}\right), \\ \frac{1}{|\varrho_k|^{1+\delta}} \leq \frac{1}{\gamma_k^{1+\delta}} = O\left(\frac{1}{k^{\frac{1+\delta}{1+\frac{\delta}{2}}}}\right) = O\left(\frac{1}{k^{1+\frac{\delta}{2+\delta}}}\right),\end{gathered}\]
so that the sum over $k$ converges.

\setcounter{footnote}{0}\PaperStart{17}{§ 16. Decomposition of the entire function (s - 1)ζ(s) into a product}
\SecTitle{\Pg{92}§~16.}{Decomposition of the entire function $(s - 1)\,\zeta(s)$ into a product.}

\AtKey{\Here-th-t-173}\textbf{Theorem 173:} \emph{Given $\delta > 0$, the function $\Phi(s)$ defined by \FR{0-142}{(142)} satisfies the inequality}
\FA{0-153}\[|\Phi(s)| < e^{|s|^{1+\delta}} \tag{153}\]
\emph{for all sufficiently large $|s|$, whatever $\operatorname{arc} s$ may be.}

\textbf{Proof:} Since
\FA{0-145b}\[\Phi(s) = \Phi(1 - s), \tag{145}\]
it suffices to show \FR{0-153}{(153)} for all sufficiently large $|s|$ with $\sigma \geq \frac{1}{2}$; for then, if $\sigma < \frac{1}{2}$, provided $|s|$ is sufficiently large,
\[|\Phi(s)| < e^{|1-s|^{1+\frac{\delta}{2}}} < e^{(|s|+|s|)^{1+\frac{\delta}{2}}} = e^{2^{1+\frac{\delta}{2}} |s|^{1+\frac{\delta}{2}}} < e^{|s|^{1+\delta}}.\]

Since by Theorem \Go{\Here-th-t-155}{155}, 5, $|\Phi(s)|$ is bounded for $\frac{1}{2} \leq \sigma \leq 2$, $t \geq 1$, I need consider only the half-plane $\sigma \geq 2$. Now in
\FA{0-142b}\[\Phi(s) = A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2}\, \zeta(s), \tag{142}\]
first, for $\sigma \geq 2$ we have
\[|A^s| = A^\sigma \leq (\text{Max.}(1, A))^\sigma \leq (\text{Max.}(1, A))^{|s|},\]
so if in addition $|s|$ is sufficiently large,
\[|A^s| < e^{|s|^{1+\frac{\delta}{2}}};\]
second, for $\sigma \geq 1$,
\[\begin{gathered} |\Gamma(s)| = \left|\int\limits_0^\infty e^{-y} y^{s-1} dy\right| \leq \int\limits_0^\infty e^{-y} y^{\sigma-1} dy = \int\limits_0^1 e^{-y} y^{\sigma-1} dy + \int\limits_1^\infty e^{-y} y^{\sigma-1} dy \\ < \int\limits_0^1 e^{-y} dy + \int\limits_1^\infty e^{-y} y^{[\sigma]} dy < \int\limits_0^1 dy + \int\limits_0^\infty e^{-y} y^{[\sigma]} dy = 1 + [\sigma]! \leq 1 + [\sigma]^{[\sigma]} \\ \leq 1 + |s|^{|s|} = 1 + e^{|s| \log |s|},\end{gathered}\]
so provided $|s|$ is sufficiently large,
\[|\Gamma(s)| < e^{|s|^{1+\frac{\delta}{2}}};\]
third, by what we have just found, for $\sigma \geq 2$,
\[\left|\Gamma\left(\frac{s}{2}\right)\right| \leq 1 + e^{\left|\frac{s}{2}\right| \log \left|\frac{s}{2}\right|},\]
so for sufficiently large $|s|$,
\[\left|\Gamma\left(\frac{s}{2}\right)\right| < e^{|s|^{1+\frac{\delta}{2}}};\]
\Pg{93}fourth, for $\sigma \geq 2$,
\[|\zeta(s)| \leq \zeta(2).\]

Thus for $\sigma \geq 2$, $|s| > \omega = \omega(\delta)$,
\[|\Phi(s)| < e^{(1+r_1+r_2)\,|s|^{1+\frac{\delta}{2}}}\, \zeta(2) < e^{|s|^{1+\delta}}.\]

\AtKey{\Here-th-t-174}\textbf{Theorem 174:} \emph{In the entire function}
\[s(s - 1)\,\Phi(s) = \Psi(s),\]
\emph{which by \FR{0-145b}{(145)} satisfies the functional equation}
\[\Psi(s) = \Psi(1 - s),\]
\emph{put}
\[s = \frac{1}{2} + zi\]
\emph{(where $z$ is a complex variable); in the resulting entire function $\Omega(z)$, even since}
\[\Omega(z) = \Psi(\frac{1}{2} + zi) = \Psi(\frac{1}{2} - zi) = \Omega(-z),\]
\emph{put $z^2 = x$. The assertion is that}
\[\Omega(z) = G(x)\]
\emph{is an entire function of $x$ such that, given $\delta > 0$, for all sufficiently large $|x|$ (whatever $\operatorname{arc} x$ may be),}
\[|G(x)| < e^{|x|^{\frac{1}{2}+\delta}}.\]

\textbf{Proof:} By taking $|x|$ sufficiently large we can make $|s| = |\frac{1}{2} + zi| \geq |z| - \frac{1}{2} = \sqrt{|x|} - \frac{1}{2}$ arbitrarily large, so that by Theorem \Go{\Here-th-t-173}{173}
\[|G(x)| < (\frac{1}{2} + \sqrt{|x|})(\frac{1}{2} + \sqrt{|x|})\, e^{\left(\frac{1}{2}+\sqrt{|x|}\right)^{1+\delta}} < e^{|x|^{\frac{1}{2}+\delta}}.\]

\AtKey{\Here-th-t-175}\textbf{Theorem 175:} \emph{$G(x)$ is not a rational integral function.}

\textbf{Preliminary remark:} This already follows from Theorem \Go{\Here-th-t-171}{171} but is easily proved directly.

\textbf{Proof:} Otherwise $\Omega(z)$ would be a rational integral function of $z$, and hence $\Psi(s)$ a rational integral function of $s$, whereas for $s > 2$
\[\Psi(s) > 2 \cdot 1 \cdot \Phi(s) > 2A^s \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2},\]
so that as positive $s$ increases without bound, $\Psi(s)$ tends to infinity faster than any power of $s$; indeed, for $s > 1$,
\[\Gamma(s) > \int\limits_s^\infty e^{-u} u^{s-1} du > s^{s-1} \int\limits_s^\infty e^{-u} du = s^{s-1} e^{-s},\]
\Pg{94}so for $s > 2$,
\[\begin{gathered} \Gamma\left(\frac{s}{2}\right) > \left(\frac{s}{2}\right)^{\frac{s}{2}-1} e^{-\frac{s}{2}}, \\ \Psi(s) > 2A^s \left(\frac{s}{2}\right)^{r_1\left(\frac{s}{2}-1\right)} e^{-\frac{r_1}{2}s} s^{r_2(s-1)} e^{-r_2 s} = e^{c_1 + c_2 \log s + c_3 s + \frac{n}{2} s \log s},\end{gathered}\]
hence for $s > s_0(k)$,
\[\Psi(s) > e^{k \log s} = s^k.\]

\AtKey{\Here-th-t-176}\textbf{Theorem 176:} \emph{If $g(x)$ is an entire, nonrational function, $g(0) \neq 0$, and always}
\[|g(x)| < B e^{|x|^{\frac{3}{4}}},\]
\emph{then $g(x)$ has infinitely many zeros $\xi_1, \xi_2, \cdots$ for which}
\[\sum\limits_{k=1}^{\infty} \frac{1}{|\xi_k|}\]
\emph{converges, and moreover (with the $\xi_k$ in any order)}
\[g(x) = g(0) \prod\limits_{k=1}^{\infty} \left(1 - \frac{x}{\xi_k}\right).\]

\textbf{Proof:} A proof of this classical theorem of Hadamard is on pp. 299--310 of my \emph{Handbuch}.

\AtKey{\Here-th-t-177}\textbf{Theorem 177:} \emph{The function $G(x)$ of Theorem \Go{\Here-th-t-174}{174} has infinitely many roots. The sum over its nonzero roots $\xi_1, \xi_2, \cdots$,}
\FA{0-154}\[\sum\limits_{k=1}^{\infty} \frac{1}{|\xi_k|}, \tag{154}\]
\emph{converges, and if $l \geq 0$ is the order of the root at 0, if there is one, then}
\FA{0-155}\[G(x) = c_0 x^l \prod\limits_{k=1}^{\infty} \left(1 - \frac{x}{\xi_k}\right). \tag{155}\]

\textbf{Proof:} I apply Theorem \Go{\Here-th-t-176}{176} to $g(x) = \frac{G(x)}{x^l}$. By Theorem \Go{\Here-th-t-175}{175}, $g(x)$ is not rational; by Theorem \Go{\Here-th-t-174}{174} with $\delta = \frac{1}{4}$, for $|x| > \omega$
\[|G(x)| < e^{|x|^{\frac{3}{4}}},\]
hence for $|x| > \text{Max.}\,(\omega, 1)$
\[|g(x)| < e^{|x|^{\frac{3}{4}}},\]
hence for all $x$, with a suitable choice of $B$,
\[|g(x)| < B e^{|x|^{\frac{3}{4}}}.\]

\AtKey{\Here-th-t-178}\Pg{95}\textbf{Theorem 178:} \emph{As $\varrho$ runs through the roots of $\zeta(s)$ other than $0, -1, -2, \cdots$ (whose existence is known from Theorem \Go{\Here-th-t-171}{171} and was proved again in Theorem \Go{\Here-th-t-177}{177}),}
\FA{0-156}\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2} \tag{156}\]
\emph{is convergent (as is also known from Theorem \Go{\Here-th-t-172}{172}), and with the $\varrho$ in any order,}
\FA{0-157}\[\left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} (s-1) \zeta(s) = a e^{bs} s^{-1} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}. \tag{157}\]
\emph{Thus, by}
\[\frac{1}{\Gamma(s)} = e^{Cs} s \prod\limits_{m=1}^{\infty} \left(1 + \frac{s}{m}\right) e^{-\frac{s}{m}},\]
\emph{the entire function $(s-1)\,\zeta(s)$ has the Weierstrass decomposition into a product}
\[\begin{aligned} (s-1)\,\zeta(s) &= a_1 e^{b_1 s} s^r \left(\prod\limits_{m=1}^{\infty} \left(1 + \frac{s}{2m}\right) e^{-\frac{s}{2m}}\right)^{r_1} \left(\prod\limits_{m=1}^{\infty} \left(1 + \frac{s}{m}\right) e^{-\frac{s}{m}}\right)^{r_2} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \\ &= a_1 e^{b_1 s} s^r \prod\limits_{\tau} \left(1 - \frac{s}{\tau}\right) e^{\frac{s}{\tau}},\end{aligned}\]
\emph{where $\tau$ runs through all roots $\neq 0$ of $\zeta(s)$ in any order.}

\textbf{Proof:} Each pair of $\varrho \neq \frac{1}{2}$ corresponds to a $\xi = \xi_k$ of Theorem \Go{\Here-th-t-177}{177} by $\varrho = \frac{1}{2} \pm \sqrt{\xi_k}\, i$, and to a multiple $\xi_k$ there correspond, of course, pairs of $\varrho$ of the same multiplicity. Since \FR{0-154}{(154)} converges, \FR{0-156}{(156)} converges. Hence the product
\[\prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} = \psi(s)\]
converges independently of the order of the $\varrho$ and represents an entire function. In it I group in pairs the $\varrho \neq \frac{1}{2}$ linked by $\varrho' + \varrho'' = 1$. The root $\varrho = \frac{1}{2}$ has multiplicity $2l$, where $l$ has the same meaning as in Theorem \Go{\Here-th-t-177}{177}. Then in any order of the $\varrho'$
\FA{0-158}\[\psi(s) = (1 - 2s)^{2l} e^{4ls} \prod\limits_{\varrho'} \left(1 - \frac{s}{\varrho'}\right) \left(1 - \frac{s}{\varrho''}\right) e^{s\left(\frac{1}{\varrho'} + \frac{1}{\varrho''}\right)}; \tag{158}\]
now, first,
\[\sum\limits_{\varrho'} \left(\frac{1}{\varrho'} + \frac{1}{\varrho''}\right) = \sum\limits_{\varrho'} \left(\frac{1}{\varrho'} + \frac{1}{1 - \varrho'}\right) = \sum\limits_{\varrho'} \frac{1}{\varrho'(1 - \varrho')}\]
\Pg{96}is absolutely convergent (since \FR{0-156}{(156)} converges); second, since $\varrho' + \varrho'' = 1$, $\varrho' \varrho'' = \frac{1}{4} + \xi_k$,
\[\begin{aligned} \left(1 - \frac{s}{\varrho'}\right) \left(1 - \frac{s}{\varrho''}\right) &= 1 - \frac{s}{\frac{1}{4} + \xi_k} + \frac{s^2}{\frac{1}{4} + \xi_k} = \frac{1}{\frac{1}{4} + \xi_k} \left(\frac{1}{4} + \xi_k - s + s^2\right) \\ &= \frac{1}{\frac{1}{4} + \xi_k} \left(\xi_k + \left(s - \frac{1}{2}\right)^2\right) = \frac{1}{1 + \frac{1}{4\xi_k}} \left(1 + \frac{(s - \frac{1}{2})^2}{\xi_k}\right);\end{aligned}\]
third,
\[\prod\limits_{k=1}^{\infty} \frac{1}{1 + \frac{1}{4\xi_k}}\]
converges to a nonzero value, since $\sum\limits_{k=1}^{\infty} \frac{1}{4|\xi_k|}$ converges; thus \FR{0-158}{(158)} gives
\[\psi(s) = (1 - 2s)^{2l} e^{4ls} a_2 e^{b_2 s} \prod\limits_{k=1}^{\infty} \left(1 + \frac{(s - \frac{1}{2})^2}{\xi_k}\right).\]
Now we had
\FA{0-155b}\[G(x) = c_0 x^l \prod\limits_{k=1}^{\infty} \left(1 - \frac{x}{\xi_k}\right), \tag{155}\]
so the function of Theorem \Go{\Here-th-t-174}{174} is given by
\[\begin{gathered} \Psi(s) = G\left(-\left(s - \frac{1}{2}\right)^2\right) = c_0 (-1)^l \left(s - \frac{1}{2}\right)^{2l} \prod\limits_{k=1}^{\infty} \left(1 + \frac{(s - \frac{1}{2})^2}{\xi_k}\right) = a_3 e^{b_3 s} \psi(s), \\ \left(\Gamma\left(\frac{s}{2}\right)\right)^{r_1} (\Gamma(s))^{r_2} (s-1) \zeta(s) = (s-1) A^{-s} \Phi(s) = s^{-1} A^{-s} \Psi(s) = a e^{bs} s^{-1} \psi(s),\end{gathered}\]
which was to be proved.

\AtKey{\Here-th-t-179}\textbf{Theorem 179:} \emph{Throughout the plane,}
\[\frac{\zeta'}{\zeta}(s) = b - \frac{1}{s-1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\]
\emph{(where the series, whose general term is $\frac{s}{(s - \varrho)\varrho}$, eo ipso converges absolutely, since \FR{0-156}{(156)} converges).}

\textbf{Proof:} This follows by logarithmic differentiation of \FR{0-157}{(157)}, which, as is well known, can be done factor by factor in the Weierstrass product $\prod\limits_{\varrho}$.

\setcounter{footnote}{0}\PaperStart{18}{§ 17. N(T) once more}
\SecTitle{\Pg{97}§~17.}{$N(T)$ once more.}

\AtKey{\Here-th-t-180}\textbf{Theorem 180:} \emph{Let $N(T)$ have the meaning given in Theorem \Go{\Here-th-t-171}{171}. If $\alpha_1$, and likewise $\alpha_2, \cdots$ below, denotes a positive absolute constant, and $\lambda_1$, and likewise $\lambda_2, \cdots$ below, denotes a positive constant depending only on the field, then for $T \geq 2$ we have, first,}
\FA{0-159}\[N(T+1) - N(T-1) < \lambda_1 + n\alpha_1 \log T; \tag{159}\]
\emph{second, if $\varrho$ in $\sideset{}{'}\sum$ runs through just the roots $\beta + \gamma i$ with $|T - \gamma| \geq 1$ (thus all those in the critical strip with the rectangle of height $2$ and middle line $t = T$ removed),}
\FA{0-160}\[\sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2} < \lambda_2 + n\alpha_2 \log T. \tag{160}\]

\textbf{Proof:} By Theorem \Go{\Here-th-t-164}{164} (applied only to $\sigma = 2$ and $\sigma = 1$), for $s = 2 + Ti$, $T \geq 2$, we have
\[\left|\frac{\Gamma'}{\Gamma}(s)\right| < \alpha_3 \log T\]
and
\[\left|\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)\right| < \alpha_4 \log T;\]
further, for $s = 2 + Ti$, $T \geq 2$, by Theorem \Go{\Here-th-t-170}{170},
\[\left|\frac{\zeta'}{\zeta}(s)\right| \leq -\frac{\zeta'}{\zeta}(2) = \lambda_3.\]
There we have further
\[\left|b - \frac{1}{s-1} - \frac{1}{s}\right| < |b| + 1 + 1 = \lambda_4,\]
and hence by Theorem \Go{\Here-th-t-179}{179}
\[\begin{gathered} \left|\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\right| < \lambda_3 + \lambda_4 + \frac{r_1}{2} \alpha_4 \log T + r_2 \alpha_3 \log T < \lambda_5 + n\alpha_5 \log T, \\ \sum\limits_{\varrho} \mathfrak{R}\left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) < \lambda_5 + n\alpha_5 \log T.\end{gathered}\]

Now there, since $0 \leq \beta \leq 1$,
\[\begin{aligned} \mathfrak{R}\left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= \mathfrak{R}\left(\frac{1}{2 + Ti - \beta - \gamma i} + \frac{1}{\beta + \gamma i}\right) = \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} + \frac{\beta}{\beta^2 + \gamma^2} \\ &\geq \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} \geq \frac{1}{4 + (T - \gamma)^2} \geq \frac{1}{4 + 4(T - \gamma)^2} = \frac{1}{4} \frac{1}{1 + (T - \gamma)^2},\end{aligned}\]
so for $T \geq 2$,
\FA{0-161}\[\sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} < 4\lambda_5 + 4n\alpha_5 \log T = \lambda_6 + n\alpha_6 \log T. \tag{161}\]

\Pg{98}1. In \FR{0-161}{(161)} there are $N(T+1)-N(T-1)$ terms with $T-1<\gamma\leq T+1$. For each of them
\[\frac{1}{1+(T-\gamma)^2}\geq\frac{1}{1+1}=\frac{1}{2}.\]
Thus
\[N(T+1)-N(T-1)<2(\lambda_6+n\alpha_6\log T)=\lambda_1+n\alpha_1\log T.\]

2. For $|T-\gamma|\geq 1$,
\[\frac{1}{1+(T-\gamma)^2}\geq\frac{1}{(T-\gamma)^2+(T-\gamma)^2}=\frac{1}{2(T-\gamma)^2},\]
so
\[\sideset{}{'}\sum\limits_{\varrho}\frac{1}{(T-\gamma)^2}<2(\lambda_6+n\alpha_6\log T)=\lambda_2+n\alpha_2\log T.\]

\AtKey{\Here-th-t-181}\textbf{Theorem 181:} \emph{For $s=\sigma+Ti$, $-1\leq\sigma\leq 2$, $T\geq 2$, we have}
\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_7+n\alpha_7\log T,\]
\emph{where $\sum'$ has the same meaning as in Theorem} \Go{\Here-th-t-180}{180}.

\textbf{Proof:} By Theorem \Go{\Here-th-t-179}{179},
\[\frac{\zeta'}{\zeta}(s+3)=b-\frac{1}{s+2}-\frac{1}{s+3}-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{3}{2}+\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(3+s)+\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right);\]
by Theorem \Go{\Here-th-t-164}{164} we have for $-1\leq\sigma\leq 2$, $T\geq 2$,
\[\left|\frac{\Gamma'}{\Gamma}(3+s)\right|<\alpha_8\log T\]
and
\[\left|\frac{\Gamma'}{\Gamma}\left(\frac{3}{2}+\frac{s}{2}\right)\right|<\alpha_9\log T,\]
hence, by
\[\left|\frac{\zeta'}{\zeta}(s+3)\right|\leq-\frac{\zeta'}{\zeta}(2)=\lambda_3\]
together with the bound for the first terms,
\[\begin{gathered}\left|b-\frac{1}{s+2}-\frac{1}{s+3}\right|<|b|+1+1=\lambda_4,\\ \left|\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_5+n\alpha_{10}\log T.\end{gathered}\]

The number of terms of this sum with $|T-\gamma|<1$, that is, $T-1<\gamma<T+1$, is $\leq N(T+1)-N(T-1)$, hence $<\lambda_1+n\alpha_1\log T$ by \FR{0-159}{(159)}; each of these terms with $|T-\gamma|<1$ is, since $\mathfrak{R}(s+3-\varrho)=\sigma+3-\beta\geq-1+3-1=1$ and $\mathfrak{I}(\varrho)>T-1\geq 1$, in absolute value $<\frac{1}{1}+\frac{1}{1}=2$. Hence
\FA{0-162}\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_5+n\alpha_{10}\log T+2(\lambda_1+n\alpha_1\log T)=\lambda_8+n\alpha_{11}\log T.\tag{162}\]

\Pg{99}Now
\[\begin{aligned}{}&\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)-\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s+3-\varrho}+\frac{1}{\varrho}\right)\right|=\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}-\frac{1}{s+3-\varrho}\right)\right|\\ &\qquad=\left|\sideset{}{'}\sum\limits_{\varrho}\frac{3}{(s-\varrho)(s+3-\varrho)}\right|\leq\sideset{}{'}\sum\limits_{\varrho}\frac{3}{|(s-\varrho)(s+3-\varrho)|}\\ &\qquad\leq\sideset{}{'}\sum\limits_{\varrho}\frac{3}{|\mathfrak{I}(s-\varrho)||\mathfrak{I}(s+3-\varrho)|}=\sideset{}{'}\sum\limits_{\varrho}\frac{3}{|T-\gamma|^2},\end{aligned}\]
so by \FR{0-160}{(160)} this is
\FA{0-163}\[<3(\lambda_2+n\alpha_2\log T)=\lambda_9+n\alpha_{12}\log T.\tag{163}\]

From \FR{0-162}{(162)} and \FR{0-163}{(163)} it follows finally that
\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right|<(\lambda_8+\lambda_9)+n(\alpha_{11}+\alpha_{12})\log T=\lambda_7+n\alpha_7\log T.\]

\AtKey{\Here-th-t-182}\textbf{Theorem 182:}
\[\limsup\limits_{T=\infty}\frac{\left|N(T)-\frac{n}{2\pi}T\log T-\frac{\log|\Delta|-n-n\log 2\pi}{2\pi}T\right|}{\log T}\leq n\alpha_{13}.\]

\textbf{Proof:} By the remark above on \FR{0-149}{(149)} and \FR{0-150}{(150)}, it suffices to prove, as $T$ increases through “root-free” values,
\FA{0-164}\[\limsup\limits_{T=\infty}\frac{\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{\zeta'}{\zeta}(s)\,ds\right|}{\log T}\leq n\alpha_{14}.\tag{164}\]

I start from the formula of Theorem \Go{\Here-th-t-179}{179}, in which I also split $\sum\limits_{\varrho}$ into $\sideset{}{'}\sum\limits_{\varrho}+\sideset{}{''}\sum\limits_{\varrho}$, so that $\sideset{}{''}\sum\limits_{\varrho}$ is over the $\varrho$, if any, with $|T-\gamma|<1$:
\FA{0-165}\[\left\{\begin{aligned}{}&\frac{\zeta'}{\zeta}(s)=b-\frac{1}{s-1}-\frac{1}{s}-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(s)\\ &\qquad+\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)+\sideset{}{''}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right).\end{aligned}\right.\tag{165}\]

On the path from $2+Ti$ to $\frac{1}{2}+Ti$ we have for $T\geq 2$, first,
\[\left|b-\frac{1}{s-1}-\frac{1}{s}\right|<\lambda_{10},\]
\Pg{100}second, by Theorem \Go{\Here-th-t-164}{164},
\[\left|-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(s)\right|<n\alpha_{15}\log T,\]
third, by Theorem \Go{\Here-th-t-181}{181},
\[\left|\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right|<\lambda_7+n\alpha_7\log T;\]
hence
\FA{0-166}\[\begin{aligned}{}&\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\left(b-\frac{1}{s-1}-\frac{1}{s}-\frac{r_1}{2}\frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right)-r_2\frac{\Gamma'}{\Gamma}(s)+\sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)\right)ds\right|\\ &\qquad<\frac{3}{2}(\lambda_{10}+n\alpha_{15}\log T+\lambda_7+n\alpha_7\log T)=\lambda_{11}+n\alpha_{16}\log T.\end{aligned}\tag{166}\]

By \FR{0-159}{(159)} the sum $\sideset{}{''}\sum\limits_{\varrho}$ has fewer than $\lambda_1+n\alpha_1\log T$ terms; for each of them
\[\begin{gathered}\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{s-\varrho}\right|<\pi,\\ \left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{\varrho}\right|\leq\frac{3}{2}\frac{1}{|\varrho|}<\frac{3}{2}\frac{1}{T-1}\leq\frac{3}{2};\end{gathered}\]
hence
\FA{0-167}\[\begin{aligned}{}&\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\sideset{}{''}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)ds\right|=\left|\sideset{}{''}\sum\limits_{\varrho}\left(\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{s-\varrho}+\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{\varrho}\right)\right|\\ &\qquad\leq\sideset{}{''}\sum\limits_{\varrho}\left(\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{s-\varrho}\right|+\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{ds}{\varrho}\right|\right)\\ &\qquad<\left(\pi+\frac{3}{2}\right)(\lambda_1+n\alpha_1\log T)=\lambda_{12}+n\alpha_{17}\log T.\end{aligned}\tag{167}\]

From \FR{0-165}{(165)}, \FR{0-166}{(166)}, and \FR{0-167}{(167)} it follows for “root-free” $T\geq 2$ that
\[\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{\zeta'}{\zeta}(s)ds\right|<(\lambda_{11}+\lambda_{12})+n(\alpha_{16}+\alpha_{17})\log T=\lambda_{13}+n\alpha_{18}\log T\]
\FA{0-164b}\[\limsup\limits_{T=\infty}\frac{\left|\mathfrak{I}\int\limits_{2+Ti}^{\frac{1}{2}+Ti}\frac{\zeta'}{\zeta}(s)\,ds\right|}{\log T}\leq n\alpha_{14}.\tag{164}\]

\setcounter{footnote}{0}\PaperStart{19}{§ 18. Nonvanishing of ζ(s) in part of the critical strip}
\SecTitle{\Pg{101}§~18.}{Nonvanishing of $\zeta(s)$ in part of the critical strip.}

\AtKey{\Here-th-t-183}\textbf{Theorem 183:} \emph{$\zeta(s)$ has no zero on the line $\sigma=1$; hence by the functional equation it has none on the line $\sigma=0$ either, except possibly at $s=0$.}

\textbf{Proof:} For $\sigma>1$, by Theorem \Go{\Here-th-t-170}{170},
\[-\frac{\zeta'}{\zeta}(s)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}.\]
Thus for $\sigma>1$, $t\gtreqless 0$,
\[\begin{gathered}-\frac{\zeta'}{\zeta}(\sigma+ti)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m(\sigma+ti)}},\\ -\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+ti)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(mt\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}},\\ -\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+2ti)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(2mt\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}},\\ -\frac{\zeta'}{\zeta}(\sigma)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m\sigma}}.\end{gathered}\]

For every real $\varphi$,
\FA{0-168}\[3+4\cos\varphi+\cos 2\varphi=3+4\cos\varphi+2\cos^2\varphi-1=2(1+\cos\varphi)^2\geq 0;\tag{168}\]
hence for $\sigma>1$, $t\gtreqless 0$,
\FA{0-169}\[\begin{aligned}{}&-3\frac{\zeta'}{\zeta}(\sigma)-4\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+ti)-\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+2ti)\\ &\qquad=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\,(3+4\cos(mt\log N\mathfrak{p})+\cos(2mt\log N\mathfrak{p}))}{N\mathfrak{p}^{m\sigma}}\geq 0.\end{aligned}\tag{169}\]

Now let some $1+t_0i$, $t_0\gtrless 0$, be a zero of order $k$ ($k\geq 1$); let the corresponding $1+2t_0i$ be a zero of order $l$ ($l\geq 0$), that is, not a zero if $l=0$. From
\[\lim\limits_{s=1}(s-1)\frac{\zeta'}{\zeta}(s)=-1,\lim\limits_{s=1+t_0i}(s-(1+t_0i))\frac{\zeta'}{\zeta}(s)=k,\lim\limits_{s=1+2t_0i}(s-(1+2t_0i))\frac{\zeta'}{\zeta}(s)=l\]
it follows as $\sigma\to 1$ (from the right) that
\[\begin{gathered}(\sigma-1)\frac{\zeta'}{\zeta}(\sigma)\to-1,\ (\sigma-1)\frac{\zeta'}{\zeta}(\sigma+t_0i)\to k,\ (\sigma-1)\frac{\zeta'}{\zeta}(\sigma+2t_0i)\to l,\\ (\sigma-1)\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+t_0i)\to k,\ (\sigma-1)\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+2t_0i)\to l;\end{gathered}\]
\Pg{102}hence by \FR{0-169}{(169)}, multiplying first by $\sigma-1$ and then passing to the limit,
\[\begin{gathered} 3-4k-l\geq 0,\\ k\leq\frac{3-l}{4}\leq\frac{3}{4},\end{gathered}\]
which contradicts $k\geq 1$.

\AtKey{\Here-th-t-184}\textbf{Theorem 184:} \emph{There are a positive absolute constant $\alpha_{19}$ and a positive $\lambda_{14}$ depending only on the field such that}
\[\begin{gathered} \sigma\geq 1-\frac{1}{n\alpha_{19}\log t},\ t\geq\lambda_{14}\\ \zeta(s)\neq 0.\end{gathered}\]
\Figs{\Fig{6}{Three dashed lines, a horizontal one labeled $t=0$ and two vertical ones labeled $\sigma=0$ and $\sigma=1$; above, a hatched region, open upward and to the right, which is bounded below by the horizontal line $t=\lambda_{14}$ and on the left by a curve that approaches the line $\sigma=1$ from the left.}}

\textbf{Proof:} For $1<\sigma<2$, $t\geq 2$, by Theorem \Go{\Here-th-t-179}{179} and Theorem \Go{\Here-th-t-164}{164},
\[\begin{aligned} \mathfrak{R}\frac{\zeta'}{\zeta}(s)&>-\lambda_{15}-n\alpha_{20}\log t+\sum\limits_{\varrho}\mathfrak{R}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\\ -\mathfrak{R}\frac{\zeta'}{\zeta}(s)&<\lambda_{15}+n\alpha_{20}\log t-\sum\limits_{\varrho}\mathfrak{R}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right);\end{aligned}\]
thus, since
\[\mathfrak{R}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right)=\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}+\frac{\beta}{\beta^2+\gamma^2}>\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2},\]
\FA{0-170}\[\begin{aligned} \sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(mt\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}}&=-\mathfrak{R}\frac{\zeta'}{\zeta}(s)\\ &<\lambda_{15}+n\alpha_{20}\log t-\sum\limits_{\varrho}\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}.\end{aligned}\tag{170}\]

First, since $\sum\limits_{\varrho}>0$, it follows from \FR{0-170}{(170)} that for $1<\sigma<2$, $t\geq 2$,
\FA{0-171}\[-\mathfrak{R}\frac{\zeta'}{\zeta}(\sigma+ti)<\lambda_{15}+n\alpha_{20}\log t.\tag{171}\]

Now let $\beta_0+\gamma_0 i$ be any particular zero with $\gamma_0\geq 2$. Then, since
\[\sum\limits_{\varrho}\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}>\frac{\sigma-\beta_0}{(\sigma-\beta_0)^2+(t-\gamma_0)^2},\]
it follows from \FR{0-170}{(170)}, on putting $t=\gamma_0$ there, that for $1<\sigma<2$
\FA{0-172}\[\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(m\gamma_0\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}}<\lambda_{15}+n\alpha_{20}\log\gamma_0-\frac{1}{\sigma-\beta_0}.\tag{172}\]
\Pg{103}Also, by \FR{0-171}{(171)}, putting $t=2\gamma_0$, for $1<\sigma<2$ we have
\FA{0-173}\[\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}\cos(2m\gamma_0\log N\mathfrak{p})}{N\mathfrak{p}^{m\sigma}}<\lambda_{15}+n\alpha_{20}\log(2\gamma_0)=\lambda_{16}+n\alpha_{20}\log\gamma_0;\tag{173}\]
further (since $(s-1)\frac{\zeta'}{\zeta}(s)\to-1$ as $s\to 1$), for $1<\sigma<2$,
\FA{0-174}\[\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m\sigma}}<\lambda_{17}+\frac{1}{\sigma-1}.\tag{174}\]

From \FR{0-172}{(172)}, \FR{0-173}{(173)}, and \FR{0-174}{(174)}, multiplying by 4, 1, and 3 and adding, we have by \FR{0-168}{(168)}
\[\begin{gathered} 0<4\lambda_{15}+4n\alpha_{20}\log\gamma_0-\frac{4}{\sigma-\beta_0}+\lambda_{16}+n\alpha_{20}\log\gamma_0+3\lambda_{17}+\frac{3}{\sigma-1}\\ =\lambda_{18}+n\alpha_{21}\log\gamma_0+\frac{3}{\sigma-1}-\frac{4}{\sigma-\beta_0},\\ \frac{1}{\sigma-\beta_0}<\lambda_{18}+n\alpha_{21}\log\gamma_0+\frac{3}{4}\,\frac{1}{\sigma-1},\end{gathered}\]
hence for $\gamma_0\geq\lambda_{14}$, $1<\sigma<2$ (putting, for example, $\alpha_{22}=\alpha_{21}+1$),
\FA{0-175}\[\frac{1}{\sigma-\beta_0}<n\alpha_{22}\log\gamma_0+\frac{3}{4}\,\frac{1}{\sigma-1}.\tag{175}\]

Here we may assume $\alpha_{22}>1$, $\lambda_{14}>3$ (since otherwise we need only increase these constants). Then in \FR{0-175}{(175)} I may put
\[\sigma=1+\frac{1}{5n\alpha_{22}\log\gamma_0},\]
since this number is $>1$ and $<1+\frac{1}{5\cdot 1\cdot 1\cdot\log 3}<2$:
\[\begin{gathered} \frac{1}{1-\beta_0+\frac{1}{5n\alpha_{22}\log\gamma_0}}<n\alpha_{22}\log\gamma_0+\frac{3}{4}\cdot 5n\alpha_{22}\log\gamma_0=\frac{19}{4}n\alpha_{22}\log\gamma_0,\\ \frac{4}{19}\,\frac{1}{n\alpha_{22}\log\gamma_0}<1-\beta_0+\frac{1}{5n\alpha_{22}\log\gamma_0},\\ \beta_0<1-\left(\frac{4}{19}-\frac{1}{5}\right)\frac{1}{n\alpha_{22}\log\gamma_0}=1-\frac{1}{95n\alpha_{22}\log\gamma_0}=1-\frac{1}{n\alpha_{19}\log\gamma_0}.\end{gathered}\]

Thus for $t\geq\lambda_{14}$, $\sigma\geq 1-\frac{1}{n\alpha_{19}\log t}$,
\[\zeta(s)\neq 0.\]

\KOpening{C3}{2}{\Pg{104}Chapter Three.}{The prime ideal theorem.}{Chapter Three. The prime ideal theorem}

\setcounter{footnote}{0}\PaperStart{20}{§ 19. Further lemmas on the zeta function}
\SecTitle{§~19.}{Further lemmas on the zeta function.}

\AtKey{\Here-th-t-185}\textbf{Theorem 185:} \emph{If $F(s)$ is regular for $|s-s_0|\leq R$, $0<r<R$, and $\mathfrak{A}=\operatorname*{Max.}\limits_{|s-s_0|\leq R}\mathfrak{R} F(s)$, then for $|s-s_0|\leq r$ we have}
\[|F(s)|\leq 2|F(s_0)|\frac{R}{R-r}+2\mathfrak{A}\frac{r}{R-r}.\]

\textbf{Proof:} It is on pp. 299--301 of my \emph{Handbuch}, already cited once.

\AtKey{\Here-th-t-186}\textbf{Theorem 186:} \emph{For}
\[\sigma\geq 1-\frac{1}{n\alpha_{23}\log t},\ t\geq\lambda_{19}>1\]
\emph{we have}
\[\left|\frac{\zeta'}{\zeta}(s)\right|<\lambda_{20}\log^3 t.\]

\textbf{Proof:} The function
\[\Zeta(s)=\log\zeta(s)\]
defined for $\sigma>1$ by
\[\sum\limits_{\mathfrak{p},m}\frac{1}{mN\mathfrak{p}^{ms}}\]
is regular by Theorem \Go{\Here-th-t-184}{184} in the region
\[\sigma\geq 1-\frac{1}{n\alpha_{19}\log t},\ t\geq\lambda_{14},\]
where we may assume $\lambda_{14}>3$, $\alpha_{19}>1$.

For $t_0\geq\lambda_{19}$ the disk with center $2+t_0i$ and radius $1+\frac{1}{2n\alpha_{19}\log t_0}$ belongs to this region; for every point $s=\sigma+ti$ of the disk has ordinate
\[t\geq t_0-1-\frac{1}{2n\alpha_{19}\log t_0}>\lambda_{14}\]
for $t_0\geq\lambda_{21}$, and abscissa
\[\sigma\geq 1-\frac{1}{2n\alpha_{19}\log t_0},\]
while
\[1-\frac{1}{n\alpha_{19}\log t}\leq 1-\frac{1}{n\alpha_{19}\log\left(t_0+1+\frac{1}{2n\alpha_{19}\log t_0}\right)},\]
\Pg{105}and so, by
\[\lim\limits_{t_0=\infty}\frac{\log\left(t_0+1+\frac{1}{2n\alpha_{19}\log t_0}\right)}{\log t_0}=1,\]
is less than $1-\frac{1}{2n\alpha_{19}\log t_0}$ for $t_0\geq\lambda_{22}$.

I now apply Theorem \Go{\Here-th-t-185}{185} for $t_0\geq\lambda_{19}$ to
\[F(s)=\Zeta(s),\ s_0=2+t_0i,\ R=1+\frac{1}{2n\alpha_{19}\log t_0},\ r=1+\frac{1}{3n\alpha_{19}\log t_0}.\]
Since
\[\begin{gathered} R<2,\\ |F(s_0)|\leq\Zeta(2)=\lambda_{23},\\ \mathfrak{A}\leq\log\operatorname*{Max.}\limits_{\substack{0\leq\sigma\leq 4\\ t_0-2\leq t\leq t_0+2}}|\zeta(s)|<\lambda_{24}\log t_0\end{gathered}\]
(by Theorem \Go{\Here-th-t-169}{169}), Theorem \Go{\Here-th-t-185}{185} gives for $|s-s_0|\leq r$
\[|F(s)|<2\lambda_{23}\frac{2}{\frac{1}{6n\alpha_{19}\log t_0}}+2\lambda_{24}\log t_0\frac{2}{\frac{1}{6n\alpha_{19}\log t_0}}<\lambda_{25}\log^2 t_0,\]
hence for $|s-s_0|\leq 1+\frac{1}{4n\alpha_{19}\log t_0}$
\FA{0-176}\[\left|\frac{\zeta'}{\zeta}(s)\right|=|F'(s)|\leq\frac{\operatorname*{Max.}\limits_{|s-s_0|\leq r}|F(s)|}{\frac{1}{12n\alpha_{19}\log t_0}}<12n\alpha_{19}\log t_0\cdot\lambda_{25}\log^2 t_0=\lambda_{26}\log^3 t_0.\tag{176}\]
In particular \FR{0-176}{(176)} holds on the radius of this disk from $1-\frac{1}{4n\alpha_{19}\log t_0}+t_0i$ to $2+t_0i$ for $t_0\geq\lambda_{19}$. But for $\sigma\geq 2$, $t_0\geq\lambda_{19}$,
\[\left|\frac{\zeta'}{\zeta}(s)\right|\leq-\frac{\zeta'}{\zeta}(2)=\lambda_{3};\]
thus for $\sigma\geq 1-\frac{1}{4n\alpha_{19}\log t}$, $t\geq\lambda_{19}$,
\[\left|\frac{\zeta'}{\zeta}(s)\right|<\lambda_{20}\log^3 t,\]
which proves Theorem \Go{\Here-th-t-186}{186}.

\AtKey{\Here-th-t-187}\textbf{Theorem 187:} \emph{For $y>0$, integrating over the line $\sigma=2$, we have}
\[\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^2}\,ds=\left\{\begin{array}{cl} 2\pi i\log y,&\text{\emph{if }}y\geq 1;\\ 0\quad,&\text{\emph{if }}0<y\leq 1.\end{array}\right.\]

\textbf{Proof:} Cf. pp. 180--183 of my \emph{Handbuch}.

\AtKey{\Here-th-t-188}\Pg{106}\textbf{Theorem 188:} \emph{There are a positive absolute constant $\alpha$ and two constants $v > 1$, $k > 0$ depending on the field such that in the region}
\FA{0-177}\FA{0-178}\FA{0-179}\[\left\{\begin{aligned} t \geq v,\ \sigma &\geq 1 - \frac{1}{n\alpha \log t}, \\ -v \leq t \leq v,\ \sigma &\geq 1 - \frac{1}{n\alpha \log v} = \Theta, \\ t \leq -v,\ \sigma &\geq 1 - \frac{1}{n\alpha \log(-t)},\end{aligned}\right. \tag*{$\begin{gathered}(177)\\[8pt](178)\\[8pt](179)\end{gathered}$}\]
\emph{excluding the point $s = 1$, which is a simple pole with residue $1$, the function $K(s)$ defined for $\sigma > 1$ by the series}
\[\sum\limits_{\mathfrak{p}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^s} = K(s)\]
\emph{is regular and satisfies, in \FR{0-177}{(177)}, the inequality}
\FA{0-180}\[|K(s)| < k \log^3 t. \tag{180}\]
\Figs{\Fig{7}{A heavily drawn curve, which is curved at the top and bottom and has a straight vertical piece in the middle, to the left of a vertical dashed line; without letters or numbers.}}

\textbf{Proof:} I may take the $\lambda_{19}$ of Theorem \Go{\Here-th-t-186}{186} to be $> 3$, and $\alpha_{23}$ to be $> 2$. I put $\alpha = \alpha_{23}$ and choose $v \geq \lambda_{19}$ so that $\zeta(s)$ is nonzero for $-\lambda_{19} \leq t \leq \lambda_{19}$, $\sigma \geq 1 - \frac{1}{n\alpha \log v} = \Theta$ (which is possible by Theorem \Go{\Here-th-t-183}{183}), and thus does not vanish in the region \FR{0-177}{(177)}, \FR{0-178}{(178)}, \FR{0-179}{(179)}. In any event $\Theta > 1 - \frac{1}{1 \cdot 2 \log 3} > 1 - \frac{1}{2} = \frac{1}{2}$.

For $\sigma > 1$,
\[K(s) = -\frac{\zeta'}{\zeta}(s) - \sum\limits_{\substack{\mathfrak{p}, m \\ m > 1}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}};\]
further,
\[\sum\limits_{\substack{\mathfrak{p}, m \\ m > 1}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}\]
converges absolutely for $\sigma > \frac{1}{2}$, converges uniformly and is bounded in absolute value for $\sigma > \frac{1}{2} + \delta$, $\delta > 0$, and hence is regular for $\sigma > \frac{1}{2}$, all of which follows from the convergence of
\[\sum\limits_{\substack{\mathfrak{p}, m \\ m > 1}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{m\left(\frac{1}{2} + \delta\right)}} = \sum\limits_{\mathfrak{p}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^{\frac{1}{2} + \delta}\left(N\mathfrak{p}^{\frac{1}{2} + \delta} - 1\right)}.\]
\Figs{\Fig{8}{A vertical dashed line labeled $\sigma = 1$ and a strip open to the right, bounded on the left by the vertical segment $\sigma = \Theta$, above by the horizontal line $t = \lambda_{19}$ and below by the horizontal line $t = -\lambda_{19}$.}}

Thus $K(s)$ is regular in the region \FR{0-177}{(177)}, \FR{0-178}{(178)}, \FR{0-179}{(179)} except \Pg{107}for the simple pole $s = 1$ with residue $1$; further, since $\Theta > \frac{1}{2}$, for $\sigma \geq \Theta$ we have, by what was just said,
\[\left| K(s) + \frac{\zeta'}{\zeta}(s) \right| < \lambda_{27},\]
so in the region \FR{0-177}{(177)}, by Theorem \Go{\Here-th-t-186}{186},
\[|K(s)| < \lambda_{20} \log^3 t + \lambda_{27} < k \log^3 t.\]

\setcounter{footnote}{0}\PaperStart{21}{§ 20. Proof of the prime ideal theorem}
\SecTitle{§~20.}{Proof of the prime ideal theorem.}

\AtKey{\Here-th-t-189}\textbf{Theorem 189:} \emph{As $x$ increases,}
\[P(x) = \sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} \log \frac{x}{N\mathfrak{p}} = x + O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right).\]

\textbf{Proof:} Let $x > 1$. The integral
\[\int\limits_{2 - \infty i}^{2 + \infty i} \frac{x^s}{s^2} K(s) ds = \int\limits_{2 - \infty i}^{2 + \infty i} \frac{x^s}{s^2} \sum\limits_{\mathfrak{p}} \frac{\log N\mathfrak{p}}{N\mathfrak{p}^s} ds\]
converges, since
\[\left| \frac{x^s}{s^2} K(s) \right| \leq \frac{x^2}{4 + t^2} K(2).\]
Also
\[\int\limits_{-\infty}^{\infty} \left| \frac{x^s}{s^2} \right| \sum\limits_{\mathfrak{p}} \left| \frac{\log N\mathfrak{p}}{N\mathfrak{p}^s} \right| dt \qquad (s = 2 + ti)\]
converges, since the integrand is $= \frac{x^2}{4 + t^2} K(2)$. Thus summation and integration can be interchanged:
\[\int\limits_{2 - \infty i}^{2 + \infty i} \frac{x^s}{s^2} K(s) ds = \sum\limits_{\mathfrak{p}} \log N\mathfrak{p} \int\limits_{2 - \infty i}^{2 + \infty i} \frac{\left(\frac{x}{N\mathfrak{p}}\right)^s}{s^2} ds,\]
and by Theorem \Go{\Here-th-t-187}{187} this is
\[= 2\pi i \sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} \log \frac{x}{N\mathfrak{p}} = 2\pi i P(x).\]

Let $\omega_1 < -v$, $\omega_2 > v$, where $v$ has the meaning given in Theorem \Go{\Here-th-t-188}{188}. I apply Cauchy's theorem to
\[\int \frac{x^s}{s^2} K(s) ds\]
\Pg{108}and to the path: from $2 + \omega_1 i$ straight up to $2 + \omega_2 i$, straight left to $1 - \frac{1}{n\alpha \log \omega_2} + \omega_2 i$, along the curve of Theorem \Go{\Here-th-t-188}{188} (\Go{\Here-fig-7}{Figure 7}) through $\Theta + vi$, $\Theta - vi$ to $1 - \frac{1}{n\alpha \log(-\omega_1)} + \omega_1 i$, straight to $2 + \omega_1 i$. Then the whole integral is $= 2\pi i x$, since $x$ is the residue of the integrand at the pole $s = 1$.

Now I let $\omega_1$ tend to $-\infty$ and $\omega_2$ to $\infty$ independently. The integrals over the horizontal pieces tend to $0$, since --- for reasons of symmetry I need speak only of the upper one --- the length of the path is $< 2$ and the integrand, by \FR{0-180}{(180)}, is in absolute value
\[< \frac{x^2}{\omega_2^2} k \log^3(\omega_2).\]
Thus we get
\[2\pi i (P(x) - x) = \int \frac{x^s}{s^2} K(s) ds,\]
integrated from bottom to top over the whole curve of Theorem \Go{\Here-th-t-188}{188}.
\Figs{\Fig{9}{A closed path made up of a vertical segment on the right, two horizontal segments at the top and bottom and, on the left, the curve of Figure 7 with two curved pieces and a straight vertical piece in the middle; without letters or numbers.}}

It remains only to show that this integral is $O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right)$ as $x$ increases. For reasons of symmetry, and since for the straight part of fixed length $2v$ we evidently even have
\[\int \frac{x^s}{s^2} K(s) ds = O(x^{\Theta}),\]
it suffices to prove
\FA{0-181}\[\int\limits_{v}^{\infty} \left| \frac{x^s}{s^2} K(s) \right| \left| \frac{d\left(1 - \frac{1}{n\alpha \log t} + ti\right)}{dt} \right| dt = O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right). \tag{181}\]
Here the integrand, by \FR{0-180}{(180)}, is
\[< \frac{x^{1 - \frac{1}{n\alpha \log t}}}{t^2} k \log^3 t \left| \frac{1}{n\alpha t \log^2 t} + i \right| < \lambda_{28} x \cdot x^{-\frac{1}{n\alpha \log t}} \frac{\log^3 t}{t^2},\]
and if $x$ is so large that $e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}} > v$, we get
\[\int\limits_{v}^{\infty} x^{-\frac{1}{n\alpha \log t}} \frac{\log^3 t}{t^2} dt = \int\limits_{v}^{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}} + \int\limits_{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}}^{\infty}\]
\Pg{109}\[\begin{aligned}{}&< x^{-\frac{1}{n\alpha \log\left(e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}\right)}} \int\limits_{v}^{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}} \frac{\log^3 t}{t^2} dt + \int\limits_{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}}^{\infty} \frac{\log^3 t}{t^2} dt \\ &< e^{-\frac{\log x}{n\alpha \frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}} \int\limits_{v}^{\infty} \frac{\log^3 t}{t^2} dt + \left\{ \frac{c_3 \log^3 t + c_2 \log^2 t + c_1 \log t + c_0}{t} \right\}_{e^{\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}}^{\infty} \\ &= O\left(e^{-\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}}\right) + O\left(e^{-\frac{1}{\sqrt{n\alpha}} \sqrt{\log x}} \log^{\frac{3}{2}} x\right) = O\left(e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right),\end{aligned}\]
which proves \FR{0-181}{(181)}.

\AtKey{\Here-th-t-190}\textbf{Theorem 190:}
\[\vartheta(x) = \sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} = x + O\left(x e^{-\frac{\alpha_{25}}{\sqrt{n}} \sqrt{\log x}}\right).\]

\textbf{Proof:} For $x > 1$ put $e^{-\frac{\alpha_{24}}{2\sqrt{n}} \sqrt{\log x}} = \delta$ for short. By Theorem \Go{\Here-th-t-189}{189}, writing $x + \delta x$ for $x$, we have as $x$ increases
\FA{0-182}\[\begin{aligned} P(x + \delta x) &= \sum\limits_{N\mathfrak{p} \leq x + \delta x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}} = x + \delta x + O\left((x + \delta x) e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log(x + \delta x)}}\right) \\ &= x + \delta x + O\left(x e^{-\frac{\alpha_{24}}{\sqrt{n}} \sqrt{\log x}}\right) = x + \delta x + O(\delta^2 x).\end{aligned} \tag{182}\]

The partial sum
\[\sum\limits_{x < N\mathfrak{p} \leq x + \delta x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}}\]
has only $O(\delta x)$ terms, since each number can be represented as $N\mathfrak{p}$ at most $n$ times; each of these terms is
\[\leq \log(x + \delta x) \log \frac{x + \delta x}{x} = \log(1 + \delta) \log(x + \delta x) < \delta \log(2x) = O(\delta \log x);\]
thus
\[\sum\limits_{x < N\mathfrak{p} \leq x + \delta x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}} = O(\delta^2 x \log x),\]
so by subtraction from \FR{0-182}{(182)},
\[\sum\limits_{N\mathfrak{p} \leq x} \log N\mathfrak{p} \log \frac{x + \delta x}{N\mathfrak{p}} = x + \delta x + O(\delta^2 x \log x).\]

\Pg{110}Subtract $P(x)$ from this according to the formula of Theorem \Go{\Here-th-t-189}{189}:
\[\begin{aligned} \log(1+\delta)\vartheta(x) &= \sum\limits_{N\mathfrak{p}\leq x}\log N\mathfrak{p}\,\log\frac{x+\delta x}{x} \\ &= x+\delta x+O(\delta^2 x\log x)-x-O(\delta^2 x)=\delta x+O(\delta^2 x\log x), \\ \vartheta(x) &= \frac{\delta}{\log(1+\delta)}x+O\left(\frac{\delta^2}{\log(1+\delta)}x\log x\right)=\frac{\delta}{\log(1+\delta)}x+O(\delta x\log x).\end{aligned}\]
Since
\[\frac{\delta}{\log(1+\delta)}=1+O(\delta)\]
(as $x$ increases), we thus have
\[\begin{aligned} \vartheta(x) &= x+O(\delta x)+O(\delta x\log x)=x+O(\delta x\log x) \\ &= x+O\left(xe^{-\frac{\alpha_{24}}{2\sqrt{n}}\sqrt{\log x}}\log x\right)=x+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right).\end{aligned}\]

\AtKey{\Here-th-t-191}\textbf{Theorem 191:} \emph{For the number $\pi(x)$ of prime ideals of norm $\leq x$ we have}
\[\pi(x)=\sum\limits_{N\mathfrak{p}\leq x}1=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right).\]

\textbf{Proof:} Put
\[\vartheta(x)-x=\eta(x),\]
so that by Theorem \Go{\Here-th-t-190}{190}
\[\eta(x)=O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right).\]
Then for $x>2$,
\[\pi(x)=\sum\limits_{m=2}^{[x]}\frac{\vartheta(m)-\vartheta(m-1)}{\log m}=\sum\limits_{m=2}^{[x]}\frac{1}{\log m}+\sum\limits_{m=2}^{[x]}\frac{\eta(m)-\eta(m-1)}{\log m}.\]

Here, since $\frac{1}{\log u}$ decreases monotonically,
\[\sum\limits_{m=2}^{[x]}\frac{1}{\log m}=\int\limits_2^{[x]}\frac{du}{\log u}+O(1)=\int\limits_2^x\frac{du}{\log u}+O(1),\]
and on the other hand
\[\begin{aligned}{}&\sum\limits_{m=2}^{[x]}\frac{\eta(m)-\eta(m-1)}{\log m}=\sum\limits_{m=2}^{[x]}\eta(m)\left(\frac{1}{\log m}-\frac{1}{\log(m+1)}\right)-\frac{\eta(1)}{\log 2}+\frac{\eta([x])}{\log([x]+1)} \\ &=O\sum\limits_{m=2}^{[x]}me^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log m}}\frac{\log\left(1+\frac{1}{m}\right)}{\log m\log(m+1)}+O(1)+O\left([x]e^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log[x]}}\right)\end{aligned}\]
\Pg{111}\[\begin{aligned}{}&=O\sum\limits_{m=2}^{[x]}e^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log m}}+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right) \\ &=O\sum\limits_{m=2}^{\left[xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right]}1+O\sum\limits_{m=\left[xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right]+1}^{[x]}e^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right)}}+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right) \\ &=O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right)+O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}}\right)=O\left(xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}\right),\end{aligned}\]
since
\[\begin{aligned} \sqrt{\log x-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}} &= \sqrt{\log x}\sqrt{1-\frac{\alpha_{25}}{\sqrt{n}}\frac{1}{\sqrt{\log x}}} \\ &= \sqrt{\log x}\left(1+O\left(\frac{1}{\sqrt{\log x}}\right)\right)=\sqrt{\log x}+O(1).\end{aligned}\]

This proves Theorem \Go{\Here-th-t-191}{191}.

\AtKey{\Here-th-t-192}\textbf{Theorem 192:}
\[\pi(x)=\frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right),\]
\emph{hence a fortiori}
\FA{0-183}\[\frac{\pi(x)}{\frac{x}{\log x}}\rightarrow 1. \tag{183}\]

\textbf{Proof:} First,
\[xe^{-\frac{\alpha_{25}}{\sqrt{n}}\sqrt{\log x}}=O\left(\frac{x}{\log^2 x}\right);\]
second,
\[\begin{aligned} \int\limits_2^x\frac{du}{\log u} &= \left\{\frac{u}{\log u}+\int\frac{du}{\log^2 u}\right\}_2^x=\frac{x}{\log x}-\frac{2}{\log 2}+\int\limits_2^x\frac{du}{\log^2 u} \\ &= \frac{x}{\log x}+O(1)+O\int\limits_2^{\sqrt{x}}\frac{du}{\log^2 2}+O\int\limits_{\sqrt{x}}^x\frac{du}{\log^2(\sqrt{x})} \\ &= \frac{x}{\log x}+O(1)+O(\sqrt{x})+O\left(\frac{x}{\log^2 x}\right)=\frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right),\end{aligned}\]
so the assertion follows from Theorem \Go{\Here-th-t-191}{191}.

\AtKey{\Here-th-t-193}\textbf{Theorem 193:} \emph{For any two algebraic fields there are asymptotically equally many prime ideals, in that for the corresponding functions $\pi_1(x)$ and $\pi_2(x)$,}
\[\frac{\pi_1(x)}{\pi_2(x)}\rightarrow 1.\]

\Pg{112}\textbf{Proof:} By \FR{0-183}{(183)},
\[\frac{\pi_1(x)}{\frac{x}{\log x}}\rightarrow 1,\quad \frac{\pi_2(x)}{\frac{x}{\log x}}\rightarrow 1.\]

\KOpening{C4}{2}{Chapter Four.}{Generalization of the Riemann–von Mangoldt \Example{39}prime number formula.}{Chapter Four. Generalization of the Riemann–von Mangoldt prime number formula}

\setcounter{footnote}{0}\PaperStart{22}{§ 21. Further lemmas on the zeta function}
\SecTitle{§~21.}{Further lemmas on the zeta function.}

\AtKey{\Here-th-t-194}\textbf{Theorem 194:} \emph{There is a constant $\mu_1$ depending only on the field such that, both for $\sigma\leq -1$, $|t|\geq 1$, and for $t\gtreqless 0$, $\sigma=-q$, where $q=\frac{3}{2},\frac{5}{2},\frac{7}{2},\cdots$ ad inf., we have}
\[\left|\frac{\zeta'}{\zeta}(s)\right|<\mu_1\log|s|.\]
\Figs{\Fig{10}{Two hatched regions, open to the left, to the left of the line $\sigma=-1$, the upper one above $t=1$, the lower one below $t=-1$; between them four vertical segments, three of which are labeled $\sigma=\frac{-7}{2}$, $\sigma=\frac{-5}{2}$, $\sigma=\frac{-3}{2}$, while the one farthest to the left has no label; dashed are the horizontal line $t=0$ and the vertical line $\sigma=0$.}}

\textbf{Proof:} By Theorem \Go{\Here-th-t-156}{156}, with $s$ replaced by $1-s$, we have
\[\begin{aligned}{}&\zeta(s)=\zeta(1-s)\left(\frac{2}{(2\pi)^{1-s}}\right)^n|\Delta|^{\frac{1}{2}-s} \\ &\times\left(\sin\frac{\pi s}{2}\right)^{r_1+r_2}\left(\cos\frac{\pi s}{2}\right)^{r_2}(\Gamma(1-s))^n,\end{aligned}\]
\FA{0-184}\[\left\{\begin{aligned}{}&\frac{\zeta'}{\zeta}(s)=-\frac{\zeta'}{\zeta}(1-s)+n\log 2\pi-\log|\Delta| \\ &+(r_1+r_2)\frac{\pi}{2}\operatorname{ctg}\frac{\pi s}{2}-r_2\frac{\pi}{2}\operatorname{tg}\frac{\pi s}{2}-n\frac{\Gamma'}{\Gamma}(1-s).\end{aligned}\right. \tag{184}\]
In the region specified in the hypothesis, $\mathfrak{R}(1-s)=1-\sigma\geq 2$, so by Theorem \Go{\Here-th-t-165}{165}
\[\left|\frac{\Gamma'}{\Gamma}(1-s)\right|<c_1\log|1-s|\leq c_1\log(1+|s|)<c_2\log|s|,\]
since here $|s|\geq\sqrt{2}$. Also, since $\mathfrak{R}(1-s)\geq 2$, we have there
\[\left|-\frac{\zeta'}{\zeta}(1-s)+n\log 2\pi-\log|\Delta|\right|<\mu_2<\mu_3\log|s|,\]
where $\mu_2,\cdots$ depend on the field.

$\operatorname{ctg}\frac{\pi s}{2}$ and $\operatorname{tg}\frac{\pi s}{2}$ are bounded in the region; for 1. for $t\geq 1$ we \Pg{113}have
\FA{0-185}\[\begin{aligned} \left|\operatorname{ctg}\frac{\pi s}{2}\right|=\left|i\,\frac{e^{\pi si}+1}{e^{\pi si}-1}\right|=\left|\frac{e^{\pi i(\sigma+ti)}+1}{e^{\pi i(\sigma+ti)}-1}\right| &\leq\frac{e^{-\pi t}+1}{1-e^{-\pi t}}=\frac{e^{\pi t}+1}{e^{\pi t}-1} \\ &\leq\frac{e^{\pi}+1}{e^{\pi}-1};\end{aligned} \tag{185}\]
thus \FR{0-185}{(185)} also holds for $t\leq -1$, and consequently for $|t|\geq 1$ we have
\[\left|\operatorname{tg}\frac{\pi s}{2}\right|=\left|\operatorname{ctg}\frac{\pi(1-s)}{2}\right|\leq\frac{e^{\pi}+1}{e^{\pi}-1};\]
2. on the lines $\sigma=-q$ (which contain no pole of either of the two functions $\operatorname{ctg}\frac{\pi s}{2}$ and $\operatorname{tg}\frac{\pi s}{2}$), the values for $-1<t<1$ are uniformly bounded by the periodicity of $\left|\operatorname{ctg}\frac{\pi s}{2}\right|$ and $\left|\operatorname{tg}\frac{\pi s}{2}\right|$.

The assertion thus follows from \FR{0-184}{(184)}.

\AtKey{\Here-th-t-195}\textbf{Theorem 195:} \emph{Let $T>0$, $y>0$. Then}
\[\begin{gathered} \left.\begin{array}{r} \left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s}\,ds-2\pi i\right| \\ \left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s}\,ds\right| \end{array}\right\}\leq\frac{2}{T}\,\frac{y^2}{|\log y|}\left\{\begin{array}{l} \text{\emph{for }}y>1, \\ \text{\emph{for }}0<y<1, \end{array}\right. \\ \lim\limits_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s}\,ds=\pi i\qquad\text{\emph{for }}y=1.\end{gathered}\]

\textbf{Proof:} Cf. pp. 342--346 of my \emph{Handbuch}.

\AtKey{\Here-th-t-196}\textbf{Theorem 196:} \emph{Let}
\[G(k)=\sum\limits_{N\mathfrak{p}^m=k}\log N\mathfrak{p},\]
\emph{so that for $\sigma>1$ we have}
\[-\frac{\zeta'}{\zeta}(s)=\sum\limits_{\mathfrak{p},m}\frac{\log N\mathfrak{p}}{N\mathfrak{p}^{ms}}=\sum\limits_{k=1}^{\infty}\frac{G(k)}{k^s},\]
\emph{and set}
\[\Psi(x)=\left\{\begin{array}{ll} \sum\limits_{k<x}G(k) & \text{\emph{for nonintegral }}x>0, \\ \sum\limits_{k<x}G(k)+\frac{1}{2}\,G(x) & \text{\emph{for integral }}x>0;\end{array}\right.\]
\Pg{114}\emph{in other words:}
\[\Psi(x) = \left\{\begin{array}{ll} \sum\limits_{N\mathfrak{p}^m < x} \log N\mathfrak{p} & \text{\emph{for nonintegral }} x > 0, \\ \lim\limits_{\delta = 0} \frac{\Psi(x - \delta) + \Psi(x + \delta)}{2} & \text{\emph{for integral }} x > 0.\end{array}\right.\]
\emph{Then for $x > 0$}
\[\lim\limits_{T = \infty} \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds = - 2\pi i \Psi(x).\]

\textbf{Proof:} Let $T > 0$, $x > 0$. By uniform convergence along the path,
\[- \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds = \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \sum\limits_{k = 1}^{\infty} \frac{G(k)}{k^s} ds = \sum\limits_{k = 1}^{\infty} G(k) \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{k}\right)^s}{s} ds,\]
so, if $\varepsilon(y) = 2, 1, 0$ for $y > 1$, $y = 1$, $0 < y < 1$, we have
\FA{0-186}\[- \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds - 2\pi i \Psi(x) = \sum\limits_{k = 1}^{\infty} G(k) \left( \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{k}\right)^s}{s} ds - \pi i \varepsilon\left(\frac{x}{k}\right) \right). \tag{186}\]

Now by Theorem \Go{\Here-th-t-195}{195}
\FA{0-187}\[\begin{aligned} \left| \sum\limits_{k \gtrless x} G(k) \left( \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{k}\right)^s}{s} ds - \pi i \varepsilon\left(\frac{x}{k}\right) \right) \right| &\leq \sum\limits_{k \gtrless x} G(k) \frac{2}{T} \frac{\left(\frac{x}{k}\right)^2}{\left| \log \frac{x}{k} \right|} \\ &= \frac{2x^2}{T} \sum\limits_{k \gtrless x} \frac{G(k)}{k^2 \left| \log \frac{x}{k} \right|},\end{aligned} \tag{187}\]
which tends to $0$ as $T \to \infty$. If $x$ is an integer, the term $G(x) \left( \int\limits_{2 - Ti}^{2 + Ti} \frac{\left(\frac{x}{x}\right)^s}{s} ds - \pi i \right)$ also tends to $0$ by Theorem \Go{\Here-th-t-195}{195}. Thus the right-hand side of \FR{0-186}{(186)} tends to $0$ as $T \to \infty$, which proves the theorem.

\setcounter{footnote}{0}\PaperStart{23}{§ 22. The prime ideal formula}
\SecTitle{§~22.}{The \Example{37}prime ideal formula.}

\AtKey{\Here-th-t-197}\textbf{Theorem 197:} \emph{For $x > 1$ we have}
\FA{0-188}\[\Psi(x) = x - (r \log x + a_0) - \frac{r_1}{2} \log\left(1 - \frac{1}{x^2}\right) - r_2 \log\left(1 - \frac{1}{x}\right) - \sum\limits_{\varrho} \frac{x^{\varrho}}{\varrho}, \tag{188}\]
\Pg{115}\emph{where the $\varrho$ are ordered by increasing absolute value of their ordinates (otherwise arbitrarily); $a_0$ is a constant depending on the field.}

\textbf{Proof:} Let $T > 0$ be “root-free.” I apply Cauchy's theorem to the integral
\[\int \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \qquad (x > 1)\]
and to the rectangle with vertices $2 \pm Ti$, $- q \pm Ti$, to be traversed in the positive direction, where $q$ is one of the numbers $\frac{3}{2}, \frac{5}{2}, \frac{7}{2}, \cdots$. The boundary of the rectangle contains no singular point of the integrand. By Theorem \Go{\Here-th-t-155}{155} (1, 3, 4), the following poles lie inside the rectangle:
\Figs{\Fig{11}{A rectangle whose right side is labeled I, upper side II, left side III and lower side IV, with a dashed horizontal axis through the middle and a dashed vertical axis near the right side.}}

1. $s = 1$, with residue $- x$;

2. $s = 0$; if $r = 0$, with residue $\frac{\zeta'}{\zeta}(0)$ (which may be $0$, in which case $s = 0$ is regular); if $r > 0$, by
\[\frac{x^s}{s} \frac{\zeta'}{\zeta}(s) = \frac{1}{s} \left(1 + s \log x + \frac{s^2}{2!} \log^2 x + \cdots\right) \left(\frac{r}{s} + a_0 + a_1 s + \cdots\right),\]
with residue $r \log x + a_0$;

3. the $\varrho$ for which $|\mathfrak{I}\varrho| < T$, with residue $\frac{x^{\varrho}}{\varrho}$ (here too a multiple $\varrho$ is to be counted in the sum according to its multiplicity);

4. the negative even $m > - q$, with residue $(r + 1) \frac{x^m}{m} = (r_1 + r_2) \frac{x^m}{m}$;

5. if $r_2 > 0$, also the negative odd $m > - q$, with residue $r_2 \frac{x^m}{m}$.

Cauchy's theorem therefore gives in any case
\FA{0-189}\[\left\{\begin{aligned} \int\limits_{\mathrm{I}} = 2\pi i \Bigg( &- x + r \log x + a_0 + \sum\limits_{|\mathfrak{I}\varrho| < T} \frac{x^{\varrho}}{\varrho} + r_2 \sum\limits_{l = 1}^{[q]} \frac{x^{-l}}{-l} \\ &+ r_1 \sum\limits_{l = 1}^{\left[\frac{q}{2}\right]} \frac{x^{-2l}}{-2l} \Bigg) - \int\limits_{\mathrm{II}} - \int\limits_{\mathrm{III}} - \int\limits_{\mathrm{IV}},\end{aligned}\right. \tag{189}\]
where $\sum\limits_{l = 1}^{\left[\frac{q}{2}\right]}$ is to mean zero for $q = \frac{3}{2}$.

\Pg{116}With “root-free” $T > 1$ fixed, I now let $q$ tend to infinity in steps. By Theorem \Go{\Here-th-t-194}{194},
\[\left| \int\limits_{\mathrm{III}} \right| < 2T \frac{x^{-q}}{q} \mu_1 \log(q + T) \to 0.\]
$\int\limits_{\mathrm{II}}$ and $\int\limits_{\mathrm{IV}}$ have limits; indeed, even
\[\int\limits_{-\infty + Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds, \quad \int\limits_{-\infty - Ti}^{2 - Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds\]
converge, since by Theorem \Go{\Here-th-t-194}{194} we have along the paths for $\sigma \leq - 1$
\FA{0-190}\[\left| \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) \right| < \frac{x^{\sigma}}{|s|} \mu_1 \log |s|, \tag{190}\]
$\frac{\log |s|}{|s|}$ is bounded for $|s| \geq \sqrt{2}$, and $\int\limits_{-\infty}^{-1} x^{\sigma} d\sigma$ converges since $x > 1$.

\FR{0-189}{(189)} therefore gives, since
\[\begin{gathered} \sum\limits_{l = 1}^{\infty} \frac{x^{-l}}{-l} = \log\left(1 - \frac{1}{x}\right), \\ \sum\limits_{l = 1}^{\infty} \frac{x^{-2l}}{-2l} = \frac{1}{2} \log\left(1 - \frac{1}{x^2}\right),\end{gathered}\]
\FA{0-191}\[\left\{\begin{gathered} \int\limits_{\mathrm{I}} = 2\pi i \left( - x + r \log x + a_0 + \sum\limits_{|\mathfrak{I}\varrho| < T} \frac{x^{\varrho}}{\varrho} + r_2 \log\left(1 - \frac{1}{x}\right) + \frac{r_1}{2} \log\left(1 - \frac{1}{x^2}\right) \right) \\ - \int\limits_{2 + Ti}^{-\infty + Ti} - \int\limits_{-\infty - Ti}^{2 - Ti}.\end{gathered}\right. \tag{191}\]

I now let $T$ increase to infinity through “root-free” values. By Theorem \Go{\Here-th-t-196}{196}, $\int\limits_{\mathrm{I}}$ tends to $- 2\pi i \Psi(x)$. Theorem \Go{\Here-th-t-197}{197} will therefore be proved if I can show, first, that as $T_0$ increases continuously
\FA{0-192}\[\sum\limits_{\mathfrak{I}\varrho = \pm T_0} \left| \frac{x^{\varrho}}{\varrho} \right| \to 0, \tag{192}\]
and second, that as $T$ increases through “root-free” values
\FA{0-193}\[\int\limits_{-\infty + Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \to 0. \tag{193}\]

\Pg{117}\FR{0-192}{(192)} follows because by Theorem \Go{\Here-th-t-180}{180} the number of $\varrho$ with ordinate $T_0 \geq 2$ is less than $\mu_4 \log T_0$, so that
\FA{0-194}\[\sum\limits_{\mathfrak{I}\varrho = \pm T_0} \left| \frac{x^{\varrho}}{\varrho} \right| < 2\mu_4 x \frac{\log T_0}{T_0}, \tag{194}\]
which tends to $0$ as $T_0 \to \infty$.

\FR{0-193}{(193)} is proved as follows. Since $\frac{\log y}{y}$ decreases for $y \geq e$, \FR{0-190}{(190)} first gives, for $T \geq e$,
\FA{0-195}\[\left| \int\limits_{-\infty + Ti}^{-1 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \right| < \frac{\mu_1 \log T}{T} \int\limits_{-\infty}^{-1} x^{\sigma} d\sigma \to 0. \tag{195}\]
It remains to show that as $T$ increases through “root-free” values
\[\int\limits_{-1 + Ti}^{2 + Ti} \frac{x^s}{s} \frac{\zeta'}{\zeta}(s) ds \to 0;\]
that is the main difficulty.

I go back to \FR{0-165}{(165)}:
\[\begin{gathered} \frac{\zeta'}{\zeta}(s) = b - \frac{1}{s - 1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \\ + \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right).\end{gathered}\]
By Theorems \Go{\Here-th-t-164}{164} and \Go{\Here-th-t-181}{181} we have, uniformly along the path for $T \geq 2$,
\[\left| b - \frac{1}{s - 1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right| < \mu_5 \log T,\]
hence
\FA{0-196}\[\begin{gathered} \left| \int\limits_{-1 + Ti}^{2 + Ti} \frac{x^s}{s} \left( b - \frac{1}{s - 1} - \frac{1}{s} - \frac{r_1}{2} \frac{\Gamma'}{\Gamma}\left(\frac{s}{2}\right) - r_2 \frac{\Gamma'}{\Gamma}(s) + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right) ds \right| \\ < 3\mu_5 x^2 \frac{\log T}{T} \to 0.\end{gathered} \tag{196}\]

$\sideset{}{''}\sum\limits_{\varrho}$ has at most $\mu_6 \log T$ terms by Theorem \Go{\Here-th-t-180}{180}; hence
\FA{0-197}\[\left| \int\limits_{-1 + Ti}^{2 + Ti} \frac{x^s}{s} \sideset{}{''}\sum\limits_{\varrho} \frac{1}{\varrho} ds \right| < 3\mu_6 \log T \frac{x^2}{T} \frac{1}{T - 1} \to 0. \tag{197}\]
\Pg{118}In each of the at most $\mu_6 \log T$ integrals
\[\int\limits_{-1+Ti}^{2+Ti} \frac{x^s}{s}\, \frac{ds}{s-\varrho}, \quad |T-\mathfrak{I}\varrho|<1,\]
I replace the path of integration by the upper semicircle if $\mathfrak{I}\varrho<T$, by the lower semicircle if $\mathfrak{I}\varrho>T$; in either case, since $|s-\varrho|>1$ along the path, we get
\[\left|\int\limits_{-1+Ti}^{2+Ti} \frac{x^s}{s}\, \frac{ds}{s-\varrho}\right|<\frac{3}{2}\pi\frac{x^2}{T-\frac{3}{2}},\]
\FA{0-198}\[\left|\sideset{}{''}\sum\limits_{\varrho}\ \int\limits_{-1+Ti}^{2+Ti} \frac{x^s}{s}\, \frac{ds}{s-\varrho}\right|<\mu_6 \log T\,\frac{3}{2}\pi\frac{x^2}{T-\frac{3}{2}}\rightarrow 0, \tag{198}\]
which proves everything.

\setcounter{footnote}{0}\PaperStart{24}{§ 23. On the series Σ xϱ/ϱ}
\SecTitle{§~23.}{On the series $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$.}

\AtKey{\Here-th-t-198}\textbf{Theorem 198:} \emph{The series}
\FA{0-199}\[R(x)=\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho} \tag{199}\]
\emph{(in the order of Theorem \Go{\Here-th-t-197}{197}) converges for all $x>0$.}

\textbf{Proof:} 1. For $x>1$ this was proved in \Go{\Here-23}{§ 22}.

2. For $x=1$ this follows from $\frac{1}{\varrho}+\frac{1}{1-\varrho}=\frac{1}{\varrho(1-\varrho)}$, since
\FA{0-200}\[\sum\limits_{\varrho}\frac{1}{|\varrho(1-\varrho)|} \tag{200}\]
converges and by Theorem \Go{\Here-th-t-180}{180}
\[\lim_{T_0=\infty}\ \sum\limits_{\mathfrak{I}\varrho=\pm T_0}\left|\frac{1}{\varrho}\right|=0.\]

3. For $0<x<1$ this follows from
\FA{0-201}\[\frac{x^{\varrho}}{\varrho}=-\frac{x^{\varrho}}{1-\varrho}+\frac{x^{\varrho}}{\varrho(1-\varrho)}=-x\,\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{1-\varrho}+\frac{x^{\varrho}}{\varrho(1-\varrho)}; \tag{201}\]
for by 1.
\FA{0-202}\[\sum\limits_{\varrho}\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{1-\varrho} \tag{202}\]
\Pg{119}converges, since $1-\varrho$, as $\varrho$ varies, runs through all the roots in the strip $0<\sigma<1$, likewise in order of increasing absolute value of the ordinate, and
\FA{0-203}\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho(1-\varrho)} \tag{203}\]
even converges absolutely, since \FR{0-200}{(200)} converges.

\AtKey{\Here-th-t-199}\textbf{Theorem 199:} \emph{Let $0<x_0<x_1$. 1. If the interval $x_0\leq x\leq x_1$ contains at least one $\xi=N\mathfrak{p}^m$, with $\mathfrak{p}$ a prime ideal and $m\gtreqless 0$ a rational integer, the series $R(x)$ converges nonuniformly for $x_0\leq x\leq x_1$. 2. Otherwise it converges uniformly there.}

\textbf{Proof:} 1. Since the terms of $R(x)$ are continuous for $x>0$, to prove the first assertion it suffices to show that its sum is discontinuous both from the left and from the right at each point $\xi=N\mathfrak{p}^m$.

a) For $\xi>1$ this follows from \FR{0-188}{(188)}, where on the right all terms except $R(x)$ are continuous, and on the left $\Psi(x)$ is discontinuous both from the left and from the right.

b) For $\xi=1$ from the right, this follows because in \FR{0-188}{(188)}, as $x$ decreases to 1, the part $-\frac{r_1}{2}\log\left(1-\frac{1}{x^2}\right)-r_2\log\left(1-\frac{1}{x}\right)$ grows beyond all bounds, while $\Psi(x)$ and $x-(r\log x+a_0)$ each tend to a finite limit there.

c) For $\xi<1$, and for $\xi=1$ from the left, this follows because by \FR{0-201}{(201)}
\[R(x)+xR\left(\frac{1}{x}\right)\]
is continuous at $\xi<1$ and continuous from the left at $\xi=1$ (since \FR{0-203}{(203)} converges uniformly for $0<x\leq 1$ by $|x^{\varrho}|\leq 1$), and $R\left(\frac{1}{x}\right)$ is discontinuous from both sides at $\xi<1$ and discontinuous from the left at $\xi=1$.

2. Now let the interval $x_0\leq x\leq x_1$ be free of the $\xi$.

a) If $1<x_0<x_1$, a glance at formulas \FR{0-194}{(194)}, \FR{0-195}{(195)}, \FR{0-196}{(196)}, \FR{0-197}{(197)}, \FR{0-198}{(198)} in the proof of Theorem \Go{\Here-th-t-197}{197} shows that as $T_0\rightarrow\infty$
\[\sum\limits_{\mathfrak{I}\varrho=\pm T_0}\left|\frac{x^{\varrho}}{\varrho}\right|\]
tends uniformly to 0, and that the two integrals on the right in \FR{0-191}{(191)} tend uniformly to 0 as $T$ increases to infinity through “root-free” values. (Both would still hold in case 1.) The uniform convergence of \FR{0-199}{(199)} will therefore be proved if it is shown that
\[\lim_{T=\infty}\ \int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\,\frac{\zeta'}{\zeta}(s)\,ds=-2\pi i\,\Psi(x)\]
holds uniformly.

\Pg{120}I choose $\delta>0$ so that the larger interval $x_0-\delta\leq x\leq x_1+\delta$ is also free of the points $\xi=N\mathfrak{p}^m$. By \FR{0-186}{(186)} and \FR{0-187}{(187)}, for $x_0\leq x\leq x_1$ we have
\[\begin{aligned}{}&\left|-\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\,\frac{\zeta'}{\zeta}(s)\,ds-2\pi i\,\Psi(x)\right|\leq\frac{2x^2}{T}\sum\limits_{k\gtrless x}\frac{G(k)}{k^2\left|\log\frac{x}{k}\right|}\\&\leq\frac{2x_1^2}{T}\sum\limits_{k\leq x_0-\delta}\frac{G(k)}{k^2\log\frac{x_0}{x_0-\delta}}+\frac{2x_1^2}{T}\sum\limits_{k\geq x_1+\delta}\frac{G(k)}{k^2\log\frac{x_1+\delta}{x_1}},\end{aligned}\]
whose right-hand side is independent of $x$ and tends to 0 as $T\rightarrow\infty$.

b) If $0<x_0<x_1<1$, then (since the interval $\frac{1}{x_1}\leq x\leq\frac{1}{x_0}$ is free of the $\xi$) uniform convergence follows from \FR{0-201}{(201)}, since \FR{0-202}{(202)} converges uniformly by a) and \FR{0-203}{(203)} by $|x^{\varrho}|\leq 1$.

This proves Theorem \Go{\Here-th-t-199}{199}. The fact that
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
converges nonuniformly precisely near the norms of powers of prime ideals, and near no other point $>0$, points to an arithmetic connection between the complex roots of the zeta function and the prime ideals. I have no idea what it is.

\KOpening{C5}{2}{Chapter Five.}{The number of ideals with norm $\leq x$.}{Chapter Five. The number of ideals with norm ≤x}

\setcounter{footnote}{0}\PaperStart{25}{§ 24. Elementary estimates}
\SecTitle{§~24.}{Elementary estimates.}

\AtKey{\Here-th-t-200}\textbf{Theorem 200:} \emph{Let $\mathfrak{a}$ be an ideal, $x>0$, and $G(x;\mathfrak{a})$ the number of principal ideals $\mathfrak{h}$ divisible by $\mathfrak{a}$ and of norm $\leq x$, that is, the number of elements of norm $\leq x$ in a complete system of nonzero, nonassociate numbers in the ideal $\mathfrak{a}$.}

\emph{1. Then, if the conjugates $\vartheta_k$ are ordered as in \Go{\Here-10}{§ 9} and $w$ and $r$ have the meanings given there, $w\,G(x;\mathfrak{a})$ is exactly the number of lattice points in the region $V(x)$ bounded as follows.}

\emph{Let $\alpha_1,\cdots,\alpha_n$ be a basis of $\mathfrak{a}$; let $\xi^{(k)}$ denote (for arbitrary real $x$) the linear form}
\[\xi^{(k)}=\alpha_1^{(k)}x_1+\cdots+\alpha_n^{(k)}x_n,\]
\emph{where $\alpha_l^{(k)}$ is the number corresponding to $\alpha_l$ in $P(\vartheta_k)$.}

\Pg{121}\emph{Let $\varepsilon_1,\cdots,\varepsilon_r$ be a system of fundamental units if $r>0$; for real $x_1,\cdots,x_n$ for which all $\xi^{(k)}\neq 0$, let $e_1,\cdots,e_r$ denote the solution, which exists and is unique by\footnote{The left-hand side of \FR{0-204}{(204)} denotes a determinant.}}
\FA{0-204}\[\left|\log|\varepsilon_l^{(k)}|\right|\neq 0 \qquad (k=1,\cdots,r;\ l=1,\cdots,r), \tag{204}\]
\emph{of the equations}
\FA{0-205}\[e_1\log|\varepsilon_1^{(k)}|+\cdots+e_r\log|\varepsilon_r^{(k)}|=\log|\xi^{(k)}|-\frac{1}{n}\log\prod\limits_{m=1}^{n}|\xi^{(m)}| \qquad (1\leq k\leq r). \tag{205}\]

\emph{Then in the space of $x_1,\cdots,x_n$, $V(x)$ denotes the region}
\FA{0-206}\FA{0-207}\[\left\{\begin{aligned}{}&0<\prod\limits_{k=1}^{n}|\xi^{(k)}|\leq x,\\&0\leq e_l<1 \qquad (l=1,2,\cdots,r).\end{aligned}\right. \tag{206), (207}\]
\emph{If $r=0$, \FR{0-207}{(207)} is omitted, and $V(x)$ denotes the region \FR{0-206}{(206)}.}

\emph{2. This region $V(x)$ is bounded, and at every point of the region, for $1\leq l\leq n$, we have}
\[|x_l|<cx^{\frac{1}{n}},\]
\emph{where $c$ is independent of $l$ and $x$; so, since the span of each coordinate is less than $2cx^{\frac{1}{n}}$, as $x$ increases the number of lattice points in that region is $O(x)$, hence}
\[G(x;\mathfrak{a})=O(x).\]

\textbf{Proof:} 1. For rational integers $x_l$, $\xi=\alpha_1x_1+\cdots+\alpha_nx_n$ represents all the numbers in the ideal, each only once. $\xi\neq 0$ together with $|N\xi|\leq x$ means
\FA{0-206b}\[0<\prod\limits_{k=1}^{n}|\xi^{(k)}|\leq x. \tag{206}\]

a) For $r=0$, since there are $w$ numbers in each set of associates, there is nothing more to prove.

b) For $r>0$ let
\[\Xi=\alpha_1X_1+\cdots+\alpha_nX_n\]
be a fixed number $\neq 0$ in the ideal, so that $X_1,\cdots,X_n$ is any nonzero lattice point. All the associates $\xi$ of $\Xi$ are given by
\[\xi=\alpha_1x_1+\cdots+\alpha_nx_n=\Eta\,\Xi,\]
where $\Eta$ is an arbitrary unit. By Theorem \Go{\Here-th-t-137}{137},
\[\xi=\varrho\,\varepsilon_1^{a_1}\cdots\varepsilon_r^{a_r}\,\Xi,\]
\Pg{122}where $\varrho$ is any of the $w$ roots of unity of the field and $a_1, \cdots, a_r$ run through all rational integers. The first assertion will be proved if I show that for exactly one system $a_1, \cdots, a_r$, with arbitrary $\varrho$, $\xi$, that is, the lattice point $x_1, \cdots, x_n$, satisfies conditions \FR{0-207}{(207)}.

Indeed, let $E_1, \cdots, E_r$ be the solution of \FR{0-205}{(205)} for $x_1 = X_1, \cdots, x_n = X_n$; that is, let
\FA{0-208}\[\sum\limits_{l=1}^{r} E_l \log |\varepsilon_l^{(k)}| = \log |\Xi^{(k)}| - \frac{1}{n} \log \prod\limits_{m=1}^{n} |\Xi^{(m)}| \qquad (1 \leq k \leq r). \tag{208}\]
From
\[\xi^{(k)} = \varrho^{(k)} (\varepsilon_1^{(k)})^{a_1} \cdots (\varepsilon_r^{(k)})^{a_r} \Xi^{(k)}\]
we have
\[\log |\xi^{(k)}| = \sum\limits_{l=1}^{r} a_l \log |\varepsilon_l^{(k)}| + \log |\Xi^{(k)}|;\]
also,
\[\prod\limits_{m=1}^{n} |\xi^{(m)}| = |N\xi| = |N\Xi| = \prod\limits_{m=1}^{n} |\Xi^{(m)}|.\]
Thus subtracting \FR{0-208}{(208)} from \FR{0-205}{(205)} gives
\[\sum\limits_{l=1}^{r} (e_l - E_l) \log |\varepsilon_l^{(k)}| = \sum\limits_{l=1}^{r} a_l \log |\varepsilon_l^{(k)}|,\]
hence by \FR{0-204}{(204)}
\[e_l = E_l + a_l \qquad (1 \leq l \leq r),\]
so that relations \FR{0-207}{(207)} hold for exactly one system of integers $a_l$ with arbitrary $\varrho$.

2. First let $r > 0$. For every point $x_1, \cdots, x_n$ of the region $V(x)$, if for short we write $\prod\limits_{m=1}^{n} |\xi^{(m)}| = P(x_1, \cdots, x_n)$, or simply $P$, then by \FR{0-205}{(205)}, \FR{0-207}{(207)} we have for $1 \leq k \leq r$
\[\left| \log |\xi^{(k)}| - \frac{1}{n} \log P \right| < \sum\limits_{l=1}^{r} \left| \log |\varepsilon_l^{(k)}| \right| < c_1,\]
where $c_1 > 0$ is independent of $x$, $x_1, \cdots, x_n$, $k$ (as are $c_2, \cdots, c_7$ below). So first, for $1 \leq k \leq r$,
\[\log |\xi^{(k)}| < c_1 + \frac{1}{n} \log P \leq c_1 + \frac{1}{n} \log x,\]
\FA{0-209}\[|\xi^{(k)}| < c_2 x^{\frac{1}{n}}; \tag{209}\]
\Pg{123}second, for $1 \leq k \leq r$,
\[\log |\xi^{(k)}| > -c_1 + \frac{1}{n} \log P,\]
\FA{0-210}\[|\xi^{(k)}| > c_3 P^{\frac{1}{n}}. \tag{210}\]
Now, with $d_1, \cdots, d_{r+1}$ as in \Go{\Here-10}{§ 9}, we have
\[P = \prod\limits_{k=1}^{r+1} |\xi^{(k)}|^{d_k},\]
so by \FR{0-210}{(210)}
\[|\xi^{(r+1)}|^{d_{r+1}} = \frac{P}{\prod\limits_{k=1}^{r} |\xi^{(k)}|^{d_k}} < \frac{P}{c_4 \prod\limits_{k=1}^{r} P^{\frac{d_k}{n}}} = c_5 P^{1 - \frac{1}{n} \sum\limits_{k=1}^{r} d_k} = c_5 P^{\frac{d_{r+1}}{n}},\]
\FA{0-211}\[|\xi^{(r+1)}| < c_6 P^{\frac{1}{n}} \leq c_6 x^{\frac{1}{n}}. \tag{211}\]

For $r = 0$, \FR{0-211}{(211)} is immediately clear from \FR{0-206b}{(206)}, since then $|\xi^{(1)}|^{d_1} \leq x$ and $|\xi^{(1)}| \leq x^{\frac{1}{d_1}}$, and $d_1 = 1$ for $n = 1$, but $d_1 = 2$ for $n = 2$, $r = 0$.

From \FR{0-209}{(209)} and \FR{0-211}{(211)} (or \FR{0-211}{(211)} alone when $r = 0$) it follows that for $1 \leq k \leq n$
\[|\xi^{(k)}| < c_7 x^{\frac{1}{n}},\]
so, since by
\[\Delta(\alpha_1, \cdots, \alpha_n) = |\alpha_l^{(k)}|^2 \neq 0\]
the $x_l$ $(l = 1, 2, \cdots, n)$ are homogeneous linear functions of the $\xi^{(k)}$ $(1 \leq k \leq n)$, for $1 \leq l \leq n$ we have
\[|x_l| < c x^{\frac{1}{n}}.\]

\AtKey{\Here-th-t-201}\textbf{Theorem 201:} \emph{The number $H(x; \mathfrak{K})$ of ideals in a class $\mathfrak{K}$ with norm $\leq x$ equals $G(x N\mathfrak{a}; \mathfrak{a})$ for $x > 0$, where $\mathfrak{a}$ is an arbitrary ideal in the inverse class $\mathfrak{K}^{-1}$; so by Theorem \Go{\Here-th-t-200}{200}, as $x$ increases,}
\[H(x; \mathfrak{K}) = O(x).\]

\textbf{Proof:} 1. If $\mathfrak{b}$ is an ideal in $\mathfrak{K}$ with norm $\leq x$, then $\mathfrak{b}\mathfrak{a} = \mathfrak{h}$ is a principal ideal divisible by $\mathfrak{a}$, and $N\mathfrak{h} = N\mathfrak{b}\, N\mathfrak{a} \leq x N\mathfrak{a}$.

2. If $\mathfrak{h}$ is a principal ideal divisible by $\mathfrak{a}$ and $N\mathfrak{h} \leq x N\mathfrak{a}$, then in $\mathfrak{h} = \mathfrak{b}\mathfrak{a}$ the ideal $\mathfrak{b}$ belongs to the class $\mathfrak{K}$ and $N\mathfrak{b} \leq x$.

\AtKey{\Here-th-t-202}\textbf{Theorem 202:} \emph{The number $H(x)$ of all ideals of the field with norm $\leq x$ is $O(x)$.}

\textbf{Proof:} Follows from $H(x) = \sum\limits_{\mathfrak{K}} H(x; \mathfrak{K})$ and Theorem \Go{\Here-th-t-201}{201}.

\AtKey{\Here-th-t-203}\Pg{124}\textbf{Theorem 203:} \emph{If $F(m)$ (as in Theorem \Go{\Here-th-t-142}{142}) is the number of ideals with norm $m$, then for $0 < \vartheta < 1$ we have}
\[\sum\limits_{m=1}^{[x]} \frac{F(m)}{m^{\vartheta}} = O(x^{1-\vartheta}),\]
\emph{for $\vartheta > 1$}
\[\sum\limits_{m=[x]+1}^{\infty} \frac{F(m)}{m^{\vartheta}} = O(x^{1-\vartheta}).\]

\textbf{Proof:} By Theorem \Go{\Here-th-t-202}{202},
\[H(x) = \sum\limits_{m=1}^{[x]} F(m) = O(x).\]

1. So for $0 < \vartheta < 1$,
\[\begin{aligned} \sum\limits_{m=1}^{[x]} \frac{F(m)}{m^{\vartheta}} &= \sum\limits_{m=1}^{[x]} \frac{H(m) - H(m-1)}{m^{\vartheta}} = \sum\limits_{m=1}^{[x]} H(m) \left( \frac{1}{m^{\vartheta}} - \frac{1}{(m+1)^{\vartheta}} \right) + \frac{H(x)}{([x]+1)^{\vartheta}} \\ &= O \sum\limits_{m=1}^{[x]} m \frac{1}{m^{\vartheta}} \left( 1 - \left( 1 + \frac{1}{m} \right)^{-\vartheta} \right) + O(x^{1-\vartheta}) = O \sum\limits_{m=1}^{[x]} m \frac{1}{m^{\vartheta}} \frac{1}{m} + O(x^{1-\vartheta}) \\ &= O \sum\limits_{m=1}^{[x]} \frac{1}{m^{\vartheta}} + O(x^{1-\vartheta}) = O \int\limits_{0}^{x} \frac{dm}{m^{\vartheta}} + O(x^{1-\vartheta}) = O(x^{1-\vartheta}).\end{aligned}\]

2. For $\vartheta > 1$ we get
\[\begin{aligned} \sum\limits_{m=[x]+1}^{\infty} \frac{F(m)}{m^{\vartheta}} &= \sum\limits_{m=[x]+1}^{\infty} \frac{H(m) - H(m-1)}{m^{\vartheta}} = \sum\limits_{m=[x]+1}^{\infty} H(m) \left( \frac{1}{m^{\vartheta}} - \frac{1}{(m+1)^{\vartheta}} \right) - \frac{H(x)}{([x]+1)^{\vartheta}} \\ &\leq O \sum\limits_{m=[x]+1}^{\infty} m \frac{1}{m^{1+\vartheta}} = O \sum\limits_{m=[x]+1}^{\infty} \frac{1}{m^{\vartheta}} = O \int\limits_{[x]}^{\infty} \frac{dm}{m^{\vartheta}} = O([x]^{1-\vartheta}) = O(x^{1-\vartheta}).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{26}{§ 25. Lemmas on some integrals}
\SecTitle{§~25.}{Lemmas on some integrals.}

\AtKey{\Here-th-t-204}\textbf{Theorem 204:} \emph{There is an absolute constant $c$ such that for all $U > 0$ and all $\mu \gtreqless 0$ we have}
\[\left| \int\limits_{0}^{U} u^{-\frac{1}{2}} e^{-ui(\log u - \mu)} du \right| < c.\]
\emph{By the way, $c = 26$ will do.}

\Pg{125}\textbf{Proof:} With $\mu = 1 + 2 \log \nu$, we have to prove for all $U > 0$, $\nu > 0$ that
\[\left| \int\limits_{0}^{U} u^{-\frac{1}{2}} e^{-ui(\log u - 1 - 2 \log \nu)} du \right| < 26.\]

I. Let $0 < \nu \leq 2$. It then suffices to prove two things:

1.
\[\left| \int\limits_{0}^{\omega_1} \right| \leq 8 \quad \text{for } 0 < \omega_1 \leq 16,\]

2.
\[\left| \int\limits_{16}^{\omega_2} \right| \leq 1 \quad \text{for } 16 < \omega_2.\]
(For $8 + 1 < 26$.)

ad 1.:
\[\left| \int\limits_{0}^{\omega_1} \right| \leq \int\limits_{0}^{16} u^{-\frac{1}{2}} du = 8.\]

ad 2.: We have
\FA{0-212}\[\begin{aligned} \int u^{-\frac{1}{2}} e^{-ui(\log u - 1 - 2 \log \nu)} du &= \int \frac{1}{-i\sqrt{u}\,(\log u - 2 \log \nu)} d(e^{-ui(\log u - 1 - 2 \log \nu)}) \\ &= -\frac{1}{i} \int \frac{d \cos (u(\log u - 1 - 2 \log \nu))}{\sqrt{u}\,(\log u - 2 \log \nu)} + \int \frac{d \sin (u(\log u - 1 - 2 \log \nu))}{\sqrt{u}\,(\log u - 2 \log \nu)}.\end{aligned} \tag{212}\]
In the interval $16 \leq u \leq \omega_2$ the zero $u = \nu^2 \leq 4$ of the denominator does not occur; instead the denominator is positive and increases throughout. Since it is $\geq \sqrt{16}(\log 16 - 2 \log 2) = 8 \log 2 > 4$, the second mean value theorem, together with
\[\left| \int\limits_{16}^{U_0} d \cos (u(\log u - 1 - 2 \log \nu)) \right| \leq 2, \left| \int\limits_{16}^{U_0} d \sin (u(\log u - 1 - 2 \log \nu)) \right| \leq 2,\]
gives us
\[\left| \int\limits_{16}^{\omega_2} \right| \leq \frac{1}{4} \cdot 2 + \frac{1}{4} \cdot 2 = 1.\]

II. Let $\nu > 2$, so $\nu^2 - \nu > 2$. It then suffices to prove four things:

1.
\[\left| \int\limits_{0}^{\omega_1} \right| < 3 \quad \text{for } 0 < \omega_1 \leq 2,\]

2.
\[\left| \int\limits_{2}^{\omega_2} \right| < 12 \quad \text{for } 2 < \omega_2 \leq \nu^2 - \nu,\]

\Pg{126}3.
\[\left|\int\limits_{\nu^2-\nu}^{\omega_3}\right|<3\quad\text{for }\nu^2-\nu<\omega_3\leq\nu^2+\nu,\]

4.
\[\left|\int\limits_{\nu^2+\nu}^{\omega_4}\right|<8\quad\text{for }\nu^2+\nu<\omega_4.\]
(For $3+12+3+8=26$.)

ad 1.:
\[\left|\int\limits_0^{\omega_1}\right|\leq\int\limits_0^2u^{-\frac{1}{2}}\,du=2\sqrt{2}<3.\]

ad 2.: In each of the two integrals in \FR{0-212}{(212)}, since the denominator
\[\sqrt{u}\,(\log u-2\log\nu)\]
is negative on the interval $0<u<\nu^2$, has the value $0$ at $u=\nu^2$ and as $u\to 0$, and takes a minimum in between at $u=\frac{\nu^2}{e^2}$ (the root of
\[0=\frac{d}{du}\bigl(\sqrt{u}\log u-2\sqrt{u}\log\nu\bigr)=\frac{\log u}{2\sqrt{u}}+\frac{1}{\sqrt{u}}-\frac{\log\nu}{\sqrt{u}}\Bigr)\text{),}\] the second mean value theorem is to be applied twice or once (according as $\frac{\nu^2}{e^2}$ does or does not lie in the interval of integration). At $u=2$ we have
\[\sqrt{u}\,(\log u-2\log\nu)<\sqrt{2}\,(\log 2-2\log 2)=-\sqrt{2}\log 2<-\sqrt{2}\cdot\frac{1}{2}=-\frac{1}{\sqrt{2}},\]
at $u=\nu^2-\nu$
\[\begin{aligned}\sqrt{u}\,(\log u-2\log\nu)=\sqrt{\nu^2-\nu}\log\frac{\nu^2-\nu}{\nu^2}&<\sqrt{\frac{\nu^2}{2}}\log\left(1-\frac{1}{\nu}\right)\\&<-\sqrt{\frac{\nu^2}{2}}\,\frac{1}{\nu}=-\frac{1}{\sqrt{2}};\end{aligned}\]
thus the denominator is $<-\frac{1}{\sqrt{2}}$ throughout, and we get
\[\left|\int\limits_2^{\omega_2}\right|\leq 2\cdot 2\cdot 2\cdot\frac{1}{\frac{1}{\sqrt{2}}}=8\sqrt{2}<12.\]

ad 3.:
\[\left|\int\limits_{\nu^2-\nu}^{\omega_3}\right|\leq\int\limits_{\nu^2-\nu}^{\nu^2+\nu}u^{-\frac{1}{2}}\,du<\frac{2\nu}{\sqrt{\nu^2-\nu}}<\frac{2\nu}{\sqrt{\frac{\nu^2}{2}}}=2\sqrt{2}<3.\]

ad 4.: By \FR{0-212}{(212)}, since the denominator is positive, increases throughout, and at $u=\nu^2+\nu$ has the value
\[\sqrt{\nu^2+\nu}\log\frac{\nu^2+\nu}{\nu^2}>\nu\log\left(1+\frac{1}{\nu}\right)>\nu\,\frac{1}{2\nu}=\frac{1}{2},\]
we have
\[\left|\int\limits_{\nu^2+\nu}^{\omega_4}\right|<2\cdot 2\cdot\frac{1}{\frac{1}{2}}=8.\]

\AtKey{\Here-th-t-205}\Pg{127}\textbf{Theorem 205:} \emph{Let the degree of the field be $n>1$. With $f(s)$ the function of Theorem \Go{\Here-th-t-166}{166} and $w$ a positive variable\footnote{There is hardly any danger of confusing it with the integer $w$ from Theorem \Go{\Here-th-t-137}{137}, which no longer occurs.}, I consider the $n+2$ integrals}
\[\begin{aligned}{}&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)\,\frac{w^{s+n}}{s(s+1)\cdots(s+n)}\,ds=L_0(w)=L(w),\\&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)\,\frac{w^{s+n-1}}{s(s+1)\cdots(s+n-1)}\,ds=L_1(w),\\&\dots\\&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)\,\frac{w^s}{s}\,ds=L_n(w),\\&\int\limits_{\frac{3}{2}-\infty i}^{\frac{3}{2}+\infty i}f(s)w^{s-1}ds=L_{n+1}(w),\end{aligned}\]
\emph{each of which comes from the preceding one by formal differentiation. I assert that these integrals are absolutely convergent and, for fixed $w_0>0$, uniformly convergent for $0<w\leq w_0$, so that for $w>0$ each of these integrals is continuous and, from the second on, is the derivative of the preceding one; hence for $0\leq k\leq n+1$}
\[L_k(w)=L^{(k)}(w).\]

\textbf{Proof:} Since every pole of $f(s)$ is a positive integer, every finite point of the path of integration is regular. By \FR{0-134}{(134)}, for $\sigma=\frac{3}{2}$,
\[f(s)=O\bigl(t^{n\left(\frac{1}{2}-\frac{3}{2}\right)}\bigr)=O(t^{-n})=O(t^{-2});\]
since for $0<w\leq w_0$ and $l=n,\,n-1,\cdots,-1$ we have
\[|w^{s+l}|=w^{\frac{3}{2}+l}\leq w_0^{\frac{3}{2}+l}\]
and the denominator $s(s+1)\cdots(s+l)$, if present, is $\geq\frac{3}{2}$ in absolute value, the integrals converge absolutely and uniformly.

\AtKey{\Here-th-t-206}\textbf{Theorem 206:} \emph{We have}
\[L(w)=\int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i}f(s)\,\frac{w^{s+n}}{s(s+1)\cdots(s+n)}\,ds+2\pi iR(w),\]
\Pg{128}\emph{where $R(w)$ is the residue $w^{n+1}(A_r\log^r w+\cdots+A_0)$ of the integrand at the pole $s=1$ of order $(r+1)$.}

\textbf{Proof:} I apply Cauchy's theorem to the rectangle with vertices $\frac{3}{2}-\omega_1i$, $\frac{3}{2}+\omega_2i$, $-\frac{1}{4}+\omega_2i$, $-\frac{1}{4}-\omega_1i$, where $\omega_1>0$, $\omega_2>0$. There is no pole in it other than $s=1$, since $f(s)$ vanishes at $s=0$. The integrals over the horizontal sides tend to $0$ as $\omega_1\to\infty$, $\omega_2\to\infty$, since, for example, on the upper side the length of the path is fixed (namely $\frac{7}{4}$) and by \FR{0-134}{(134)} the integrand (with $w$ fixed) is uniformly
\[O\left(\omega_2^{n\left(\frac{1}{2}-\left(-\frac{1}{4}\right)\right)-n-1}\right)=O\left(\omega_2^{-\frac{n}{4}-1}\right)=O\left(\omega_2^{-\frac{3}{2}}\right).\]

\AtKey{\Here-th-t-207}\textbf{Theorem 207:} \emph{If we set}
\FA{0-213}\[L(w)-2\pi iR(w)=K(w),\tag{213}\]
\emph{then for $0\leq k\leq n+1$, as $w$ increases,}
\FA{0-214}\[K^{(k)}(w)=O\left(w^{-\frac{1}{2}-\frac{1}{2n}+n-k\left(1-\frac{1}{n}\right)}\right).\tag{214}\]

\textbf{Proof:} For $\omega_1>0$, $\omega_2>0$ I apply Cauchy's theorem to
\[\int f(s)\,\frac{w^{s+n-k}}{s(s+1)\cdots(s+n-k)}\,ds\]
(where if $k=n+1$ the denominator is taken to be $1$) and to the rectangle with vertices $\frac{3}{2}-\omega_1i$, $\frac{3}{2}+\omega_2i$, $-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+\omega_2i$, $-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}-\omega_1i$. We have
\[-1<-\frac{3}{4}\leq-\frac{1}{2}-\frac{1}{2n}\leq-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}\leq-\frac{1}{2}+\frac{n+\frac{1}{2}}{n}=\frac{1}{2}+\frac{1}{2n}\leq\frac{3}{4}<1.\]
Since $f(0)=0$, only the pole $s=1$ lies in the region. The residue there is $R^{(k)}(w)$, since for a sufficiently small circle about $s=1$ we have
\[\frac{d^k}{dw^k}\int f(s)\,\frac{w^{s+n}}{s\cdots(s+n)}\,ds=\int f(s)\,\frac{w^{s+n-k}}{s\cdots(s+n-k)}\,ds.\]

The integrals over the horizontal segments tend to $0$ as $\omega_1\to\infty$, $\omega_2\to\infty$, since, for example, on the upper segment the length of the path is fixed $\left(\text{namely }2-\frac{k-\frac{1}{2}}{n}\right)$ and by \FR{0-134}{(134)} the integrand (with $w$ fixed) is uniformly
\[O\left(\omega_2^{n\left(\frac{1}{2}-\left(-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}\right)\right)-(n-k+1)}\right)=O\left(\omega_2^{-\frac{1}{2}}\right).\]

\Pg{129}So by Theorem \Go{\Here-th-t-205}{205}
\[K^{(k)}(w)=L^{(k)}(w)-2\pi iR^{(k)}(w)=\int\limits_{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}-\infty i}^{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+\infty i}f(s)\,\frac{w^{s+n-k}}{s\cdots(s+n-k)}\,ds.\]

Because $-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+n-k=-\frac{1}{2}-\frac{1}{2n}+n-k\left(1-\frac{1}{n}\right)$, and for reasons of symmetry, it suffices to show that
\[\int\limits_{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}}^{-\frac{1}{2}+\frac{k-\frac{1}{2}}{n}+\infty i}f(s)\,\frac{w^{ti}}{s\cdots(s+n-k)}\,ds=O(1).\]
Along the path, as $t$ increases,
\[\frac{1}{s\cdots(s+n-k)}=\frac{1}{i^{n-k+1}}\,\frac{1}{t^{n-k+1}}\left(1+O\left(\frac{1}{t}\right)\right);\]
further, by \FR{0-133}{(133)},
\[f(s)=\Lambda_0t^{n-k+\frac{1}{2}}\,e^{-nti(\log t-\Lambda)}\left(1+O\left(\frac{1}{t}\right)\right),\]
hence
\[\begin{aligned}\frac{f(s)}{s\cdots(s+n-k)}&=\Lambda_1t^{-\frac{1}{2}}\,e^{-nti(\log t-\Lambda)}\left(1+O\left(\frac{1}{t}\right)\right)\\&=\Lambda_1t^{-\frac{1}{2}}\,e^{-nti(\log t-\Lambda)}+\eta(t),\end{aligned}\]
where $\eta(t)$ is continuous for $t>0$ and is $O\left(t^{-\frac{3}{2}}\right)$.

Since $|w^{ti}|=1$, the integral is eo ipso absolutely convergent, and
\[\int\limits_0^\infty w^{ti}\,\eta(t)\,dt=O(1).\]
So everything reduces ($\Lambda_1$ is $\neq 0$) to proving
\[\int\limits_0^\infty t^{-\frac{1}{2}}\,e^{-nti\left(\log t-\Lambda-\frac{1}{n}\log w\right)}\,dt=O(1).\]

For $\omega>0$, by Theorem \Go{\Here-th-t-204}{204}, whatever $w>0$ may be,
\[\begin{aligned}\left|\int\limits_0^\omega t^{-\frac{1}{2}}e^{-nti\left(\log t-\Lambda-\frac{1}{n}\log w\right)}\,dt\right|&=\left|\frac{1}{\sqrt{n}}\int\limits_0^{n\omega}u^{-\frac{1}{2}}e^{-ui\left(\log u-\log n-\Lambda-\frac{1}{n}\log w\right)}\,du\right|\\&<\frac{26}{\sqrt{n}},\end{aligned}\]
\Pg{130}hence for all $w > 0$
\[\left|\int\limits_0^\infty t^{-\frac{1}{2}} e^{-nti\left(\log t - \Lambda - \frac{1}{n}\log w\right)}\,dt\right| \leq \frac{26}{\sqrt{n}},\]
and Theorem \Go{\Here-th-t-207}{207} is proved.

\AtKey{\Here-th-t-208}\textbf{Theorem 208:} \emph{Let $w > 1$, $0 < v < w$, and let $\Delta_v K(w)$ be the $n$th difference with step $v$:}
\FA{0-215}\[\begin{aligned} \Delta_v K(w) &= K(w + nv) - \binom{n}{1} K(w + (n-1)v) + \cdots + (-1)^n K(w) \\ &= \sum\limits_{l=0}^{n} (-1)^{n-l} \binom{n}{l} K(w + lv).\end{aligned} \tag{215}\]
\emph{The assertion is that there is a constant $\gamma_1$ independent of $v$ and $w$ such that first}
\[|\Delta_v K(w)| < \gamma_1 w^{-\frac{1}{2} - \frac{1}{2n} + n},\]
\emph{second}
\[|\Delta_v K(w)| < \gamma_1 v^n w^{\frac{1}{2} - \frac{1}{2n}}.\]

\textbf{Proof:} By Theorem \Go{\Here-th-t-207}{207}, for $w > 1$ we have
\FA{0-216}\[|K(w)| < \gamma_2 w^{-\frac{1}{2} - \frac{1}{2n} + n} \tag{216}\]
and
\FA{0-217}\[|K^{(n)}(w)| < \gamma_3 w^{\frac{1}{2} - \frac{1}{2n}}. \tag{217}\]

1. By \FR{0-215}{(215)} and \FR{0-216}{(216)}, for $w > 1$, $0 < v < w$,
\[\begin{gathered} |\Delta_v K(w)| < \gamma_2 \sum\limits_{l=0}^{n} \binom{n}{l} (w + lv)^{-\frac{1}{2} - \frac{1}{2n} + n} < \gamma_2 \sum\limits_{l=0}^{n} \binom{n}{l} (w + nw)^{-\frac{1}{2} - \frac{1}{2n} + n} \\ = \gamma_4 w^{-\frac{1}{2} - \frac{1}{2n} + n}.\end{gathered}\]

2. Since
\[\Delta_v K(w) = \int\limits_{w}^{w+v} dy_1 \int\limits_{y_1}^{y_1+v} dy_2 \cdots \int\limits_{y_{n-1}}^{y_{n-1}+v} K^{(n)}(y_n)\,dy_n,\]
\FR{0-217}{(217)} gives, for $w > 1$, $0 < v < w$,
\[|\Delta_v K(w)| < \gamma_3 v^n (w + nw)^{\frac{1}{2} - \frac{1}{2n}} = \gamma_5 v^n w^{\frac{1}{2} - \frac{1}{2n}}.\]

\AtKey{\Here-th-t-209}\textbf{Theorem 209:} \emph{We have}
\[\frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{y^{s+n}}{s \cdots (s+n)}\,ds = \left\{ \begin{array}{cl} \frac{1}{n!}(y-1)^n & \text{\emph{for }} y \geq 1, \\ 0 & \text{\emph{for }} 0 < y \leq 1.\end{array}\right.\]

\Pg{131}\textbf{Proof:} 1. For $y \geq 1$, with $\omega > n + 2$, I apply Cauchy's theorem to
\[\int \frac{y^{s+n}}{s \cdots (s+n)}\,ds\]
and the semicircle on the left with diameter from $2 - \omega i$ to $2 + \omega i$. The sum of the residues at $s = 0, -1, \cdots, -n$ is
\[\sum\limits_{l=0}^{n} (-1)^l \frac{y^{-l+n}}{l!(n-l)!} = \frac{1}{n!} \sum\limits_{l=0}^{n} \binom{n}{l} (-1)^l y^{n-l} = \frac{1}{n!} (y-1)^n;\]
the integral over the semicircle tends to 0 as $\omega \to \infty$, since the length of the path is $\pi\omega$ and the integrand is in absolute value
\[\leq \frac{y^{2+n}}{(\omega-2)(\omega-3) \cdots (\omega-n-2)} = O\left(\frac{1}{\omega^{n+1}}\right) = o\left(\frac{1}{\omega}\right).\]
\Figs{\Fig{12}{A semicircle to the left of a vertical diameter, whose midpoint is marked as a point labeled $2$; to the left of it, on the horizontal midline in the interior, six points, from left to right $-n$, after a gap two unlabeled ones, then $-2$, $-1$, $0$.}}

2. For $0 < y \leq 1$, with $\omega > 0$, I take as the path of integration the semicircle to the right from $2 - \omega i$ to $2 + \omega i$. There is no pole inside it, and the integral over the semicircle tends to 0 as $\omega \to \infty$, since the length of the path is $\pi\omega$ and the integrand is in absolute value
\[\leq \frac{1}{\omega \cdot \omega \cdots \omega} = O\left(\frac{1}{\omega^{n+1}}\right) = o\left(\frac{1}{\omega}\right).\]
\Figs{\Fig{13}{A semicircle to the right of a vertical diameter, whose midpoint is marked as a point labeled $2$.}}

\setcounter{footnote}{0}\PaperStart{27}{§ 26. The ideal function}
\SecTitle{§~26.}{The \Example{26}ideal function.}

\AtKey{\Here-th-t-210}\textbf{Theorem 210:} \emph{For the number $H(x; \mathfrak{K})$ of ideals in a class with norm $\leq x$ (see Theorem \Go{\Here-th-t-201}{201}), with $\lambda$ as in Theorem \Go{\Here-th-t-154}{154}, we have}
\FA{0-218}\[H(x; \mathfrak{K}) = \lambda x + O\left(x^{1 - \frac{2}{n+1}}\right); \tag{218}\]
\emph{so for the number $H(x)$ of all ideals of the field with norm $\leq x$ (see Theorem \Go{\Here-th-t-202}{202}) we have}
\FA{0-219}\[H(x) = h\lambda x + O\left(x^{1 - \frac{2}{n+1}}\right). \tag{219}\]

\textbf{Preliminary remark:} Although \FR{0-219}{(219)} follows from \FR{0-218}{(218)}, I will prove both formulas at once, since for a later purpose the argument must be set up in both forms.

\textbf{Proof:} $n$ may be assumed to be $> 1$, since for $n = 1$ the assertion is trivial by $H(x; \mathfrak{K}) = H(x) = x + O(1)$. Let $x > 0$. The formulas \Pg{132}valid for $\sigma > 1$,
\[\begin{gathered} \zeta(s; \mathfrak{K}) = \sum\limits_{m=1}^{\infty} \frac{F(m; \mathfrak{K})}{m^s}, \\ \zeta(s) = \sum\limits_{m=1}^{\infty} \frac{F(m)}{m^s},\end{gathered}\]
give, on setting
\[c_m = F(m; \mathfrak{K}) \text{ or } F(m)\]
so that\footnote{Here $\sum\limits_{m=1}^{0}$ means 0.}
\[\begin{gathered} Q(x) = \sum\limits_{m=1}^{[x]} c_m = H(x; \mathfrak{K}) \text{ or } H(x), \\ \Zeta(s) = \sum\limits_{m=1}^{\infty} \frac{c_m}{m^s} = \zeta(s; \mathfrak{K}) \text{ or } \zeta(s),\end{gathered}\]
\[\begin{gathered} \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \Zeta(s)\,ds = \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \sum\limits_{m=1}^{\infty} \frac{c_m}{m^s}\,ds \\ = \sum\limits_{m=1}^{\infty} c_m m^n \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{\left(\frac{x}{m}\right)^{s+n}}{s \cdots (s+n)}\,ds,\end{gathered}\]
hence by Theorem \Go{\Here-th-t-209}{209}
\[= \sum\limits_{m=1}^{[x]} c_m m^n \frac{1}{n!} \left(\frac{x}{m} - 1\right)^n = \frac{1}{n!} \sum\limits_{m=1}^{[x]} c_m (x-m)^n.\]

On the other hand,
\FA{0-220}\[\begin{aligned}{}&\Omega(x) = \int\limits_0^x dy_1 \int\limits_0^{y_1} dy_2 \cdots \int\limits_0^{y_{n-1}} Q(y_n)\,dy_n \\ &= \int\limits_0^x dy_1 \int\limits_0^{y_1} dy_2 \cdots \int\limits_0^{y_{n-1}} \sum\limits_{m \leq y_n} c_m\,dy_n = \sum\limits_{m \leq x} c_m \int\limits_m^x dy_n \cdots \int\limits_{y_3}^x dy_2 \int\limits_{y_2}^x dy_1 \\ &= \sum\limits_{m \leq x} c_m \int\limits_m^x dy_n \cdots \int\limits_{y_3}^x (x - y_2)\,dy_2 = \sum\limits_{m \leq x} c_m \int\limits_m^x dy_n \cdots \int\limits_{y_4}^x \frac{(x - y_3)^2}{2!}\,dy_3 \\ &= \cdots = \sum\limits_{m \leq x} c_m \int\limits_m^x \frac{(x - y_n)^{n-1}}{(n-1)!}\,dy_n = \sum\limits_{m \leq x} c_m \frac{(x-m)^n}{n!};\end{aligned} \tag{220}\]
\Pg{133}so
\[\Omega(x) = \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \Zeta(s)\,ds.\]

Now for $\omega_1 > 0$, $\omega_2 > 0$ I apply Cauchy's theorem to the rectangle with vertices $2 - \omega_1 i$, $2 + \omega_2 i$, $-\frac{1}{4} + \omega_2 i$, $-\frac{1}{4} - \omega_1 i$. It contains the pole $s = 1$ with residue $\frac{x^{n+1}}{(n+1)!} h_0$, where $h_0 = \lambda$ or $h\lambda$, and, for $r = 0$, the pole $s = 0$ with residue $\frac{x^n}{n!} \Zeta(0)$.
\Figs{\Fig{14}{A rectangle whose sides are labeled $t=\omega_2$ at the top, $t=-\omega_1$ at the bottom, $\sigma=-\frac{1}{4}$ on the left and $\sigma=2$ on the right; in the interior two points labeled $0$ and $1$.}}

Now I let $\omega_1$, $\omega_2$ tend to infinity (with $x$ fixed). The integrals over the horizontal sides tend to 0, since, for example, on the upper side the length of the path is fixed (namely $\frac{9}{4}$) and by Theorem \Go{\Here-th-t-169}{169} the integrand is uniformly
\[O\left(\omega_2^{-n-1+n\left(\frac{1}{2} - \left(-\frac{1}{4}\right)\right)}\right) = O\left(\omega_2^{-\frac{n}{4}-1}\right) = O\left(\omega_2^{-\frac{3}{2}}\right).\]
So in any case we have
\[\Upsilon(x) = \Omega(x) - \frac{x^{n+1}}{(n+1)!} h_0 - \frac{x^n}{n!} \Zeta(0) = \frac{1}{2\pi i} \int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} \Zeta(s)\,ds.\]

Now by Theorem \Go{\Here-th-t-156}{156},
\[\begin{aligned} \zeta(s; \mathfrak{K}) &= f(s)\,\zeta(1-s; \widehat{\mathfrak{K}}), \\ \zeta(s) \quad &= f(s)\,\zeta(1-s),\end{aligned}\]
so, on setting
\[e_m = F(m; \widehat{\mathfrak{K}}) \text{ or } F(m),\]
for $\sigma < 0$ we have
\[\begin{gathered} \Zeta(s) = f(s) \sum\limits_{m=1}^{\infty} \frac{e_m}{m} m^s, \\ \Upsilon(x) = \frac{1}{2\pi i} \int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i} \frac{x^{s+n}}{s \cdots (s+n)} f(s) \sum\limits_{m=1}^{\infty} \frac{e_m}{m} m^s\,ds.\end{gathered}\]

We may now interchange summation and integration; for we have
\[\sum\limits_{m=1}^{\infty} \left|\frac{e_m}{m} m^s\right| = \sum\limits_{m=1}^{\infty} \frac{e_m}{m^{\frac{5}{4}}}\]
\Pg{134}and, by \FR{0-134}{(134)},
\[\frac{x^{s+n}}{s\cdots(s+n)}f(s)=O\left(t^{-n-1+n\left(\frac{1}{2}+\frac{1}{4}\right)}\right)=O\left(t^{-\frac{n}{4}-1}\right)=O\left(t^{-\frac{3}{2}}\right);\]
I get
\FA{0-221}\[\begin{aligned}\Upsilon(x)&=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}\int\limits_{-\frac{1}{4}-\infty i}^{-\frac{1}{4}+\infty i}f(s)\frac{(mx)^{s+n}}{s\cdots(s+n)}ds\\&=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}K(mx)\end{aligned}\tag{221}\]
by Theorem \Go{\Here-th-t-206}{206} and \FR{0-213}{(213)}.

I now assume $x>1$ and set $z=x^{1-\frac{2}{n+1}}=x^{\frac{n-1}{n+1}}$ for short. I also set
\[\begin{aligned}\Delta_z\Upsilon(x)&=\Upsilon(x+nz)-\binom{n}{1}\Upsilon(x+(n-1)z)+\cdots+(-1)^n\Upsilon(x)\\&=\sum\limits_{l=0}^{n}(-1)^{n-l}\binom{n}{l}\Upsilon(x+lz);\end{aligned}\]
then
\[\Delta_z\Upsilon(x)=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}\Delta_v K(w)\]
if we set $w=mx$, $v=mz$. By Theorem \Go{\Here-th-t-208}{208}, therefore,
\[\begin{aligned}\Delta_z\Upsilon(x)&=O\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}\operatorname{Min.}\left(m^{-\frac{1}{2}-\frac{1}{2n}+n}x^{-\frac{1}{2}-\frac{1}{2n}+n},m^n x^{\frac{n(n-1)}{n+1}}m^{\frac{1}{2}-\frac{1}{2n}}x^{\frac{1}{2}-\frac{1}{2n}}\right)\\&=O\left(x^{\frac{n(n-1)}{n+1}+\frac{1}{2}-\frac{1}{2n}}\sum\limits_{m=1}^{[z]}\frac{e_m}{m^{\frac{1}{2}+\frac{1}{2n}}}\right)+O\left(x^{-\frac{1}{2}-\frac{1}{2n}+n}\sum\limits_{m=[z]+1}^{\infty}\frac{e_m}{m^{\frac{3}{2}+\frac{1}{2n}}}\right),\end{aligned}\]
so, since $0\leq e_m\leq F(m)$, by Theorem \Go{\Here-th-t-203}{203} (with $\vartheta=\frac{1}{2}+\frac{1}{2n}<1$, $\vartheta=\frac{3}{2}+\frac{1}{2n}>1$),
\FA{0-222}\[\begin{aligned}\Delta_z\Upsilon(x)&=O\left(x^{\frac{n(n-1)}{n+1}+\frac{1}{2}-\frac{1}{2n}+\frac{n-1}{n+1}\left(\frac{1}{2}-\frac{1}{2n}\right)}\right)\\&\quad+O\left(x^{-\frac{1}{2}-\frac{1}{2n}+n+\frac{n-1}{n+1}\left(-\frac{1}{2}-\frac{1}{2n}\right)}\right)=O(x^{n-1})=O(z^{n+1}).\end{aligned}\tag{222}\]

Now we have
\[\begin{aligned}\Delta_z x^n&=n!\,z^n,\\\Delta_z x^{n+1}&=(n+1)!\,xz^n+O(z^{n+1}).\end{aligned}\]
\Pg{135}Thus \FR{0-222}{(222)} gives
\FA{0-223}\[\begin{aligned}\Delta_z\Omega(x)&=\Delta_z\Upsilon(x)+\frac{h_0}{(n+1)!}\Delta_z(x^{n+1})+\frac{\Zeta(0)}{n!}\Delta_z(x^n)\\&=h_0xz^n+O(z^{n+1}).\end{aligned}\tag{223}\]

Now by \FR{0-220}{(220)}
\[\Delta_z\Omega(x)=\int\limits_{x}^{x+z}dy_1\cdots\int\limits_{y_{n-1}}^{y_{n-1}+z}Q(y_n)dy_n,\]
hence (since $c_m\geq 0$)
\FA{0-224}\[z^nQ(x)\leq\Delta_z\Omega(x)\leq z^nQ(x+nz).\tag{224}\]

From \FR{0-223}{(223)} and \FR{0-224}{(224)} it follows, first, that
\FA{0-225}\[\begin{gathered}z^nQ(x)\leq h_0xz^n+O(z^{n+1}),\\Q(x)\leq h_0x+O(z)=h_0x+O\left(x^{\frac{n-1}{n+1}}\right),\end{gathered}\tag{225}\]
and second, that
\[Q\left(x+nx^{\frac{n-1}{n+1}}\right)\geq h_0x+O(z)=h_0x+O\left(x^{\frac{n-1}{n+1}}\right),\]
so, taking $x+nx^{\frac{n-1}{n+1}}=y$ as the new variable, we have as $y$ increases, since $x=y-nx^{\frac{n-1}{n+1}}=y+O\left(y^{\frac{n-1}{n+1}}\right)$,
\FA{0-226}\[Q(y)\geq h_0y+O\left(y^{\frac{n-1}{n+1}}\right).\tag{226}\]

Finally, \FR{0-225}{(225)} and \FR{0-226}{(226)} give
\[Q(x)=h_0x+O\left(x^{\frac{n-1}{n+1}}\right)=h_0x+O\left(x^{1-\frac{2}{n+1}}\right),\]
which was to be proved.

\AtKey{\Here-th-t-211}\textbf{Theorem 211:} 1. \emph{For no $\vartheta<\frac{1}{2}-\frac{1}{2n}$ and no class do we have}
\[H(x;\mathfrak{K})=\lambda x+O(x^{\vartheta}).\]

2. \emph{For no $\vartheta<\frac{1}{2}-\frac{1}{2n}$ do we have}
\[H(x)=h\lambda x+O(x^{\vartheta}).\]

\textbf{Proof:} Let $n>1$, since otherwise the assertion is trivial. In 1. it suffices to prove the assertion for $\widehat{\mathfrak{K}}$ in place of $\mathfrak{K}$, since $\widehat{\mathfrak{K}}$ too can stand for any class.

\Pg{136}To prove both assertions, I go back to formula \FR{0-221}{(221)}:
\[\Omega(x)-\frac{x^{n+1}}{(n+1)!}h_0-\frac{x^n}{n!}\Zeta(0)=\frac{1}{2\pi i}\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}K(mx),\]
where $e_m=F(m;\widehat{\mathfrak{K}})$ or $F(m)$.

Let $m_0$ be the smallest number for which $c_{m_0}\neq 0$. Then $\Omega(x)$ is not $n$ times differentiable at $x=m_0$, since for all $x>0$ by \FR{0-220}{(220)}
\[\Omega^{(n-1)}(x)=\int\limits_{0}^{x}Q(y)dy,\]
hence
\[\Omega^{(n-1)}(x)=\left\{\begin{array}{ll}0&\text{for }0<x\leq m_0,\\c_{m_0}(x-m_0)&\text{for }m_0\leq x<m_0+1,\end{array}\right.\]
so that $\Omega^{(n-1)}(x)$ at $x=m_0$ has left-hand derivative 0 and right-hand derivative $c_{m_0}\neq 0$.

Therefore the function
\[g(x)=\sum\limits_{m=1}^{\infty}\frac{e_m}{m^{n+1}}K(mx)\]
is not $n$ times differentiable at $x=m_0$.

Now for a rational integer $v>1$, with $H(x;\widehat{\mathfrak{K}})$ or $H(x)$ denoted by $\widehat{Q}(x)$, we have
\[\begin{aligned}{}&\sum\limits_{m=1}^{v}\frac{e_m}{m^{n+1}}K(mx)=\sum\limits_{m=1}^{v}\frac{\widehat{Q}(m)-\widehat{Q}(m-1)}{m^{n+1}}K(mx)\\&=\sum\limits_{m=1}^{v-1}\widehat{Q}(m)\left(\frac{K(mx)}{m^{n+1}}-\frac{K((m+1)x)}{(m+1)^{n+1}}\right)+\widehat{Q}(v)\frac{K(vx)}{v^{n+1}};\end{aligned}\]
consequently, since by \FR{0-214}{(214)} (with $k=0$), with $x$ fixed and $v$ increasing through integer values,
\[K(vx)=O\left(v^{-\frac{1}{2}-\frac{1}{2n}+n}\right),\]
so that
\[\widehat{Q}(v)\frac{K(vx)}{v^{n+1}}=O\left(v^{1-\frac{1}{2}-\frac{1}{2n}+n-n-1}\right)=O\left(v^{-\frac{1}{2}-\frac{1}{2n}}\right)\to 0,\]
we have
\[g(x)=\sum\limits_{m=1}^{\infty}\widehat{\mathrm{Q}}(m)\left(\frac{K(mx)}{m^{n+1}}-\frac{K((m+1)x)}{(m+1)^{n+1}}\right).\]
\Pg{137}Here, since $K'(w)$ exists and is continuous for $w>0$,
\[\begin{aligned}{}&\widehat{Q}(m)\left(\frac{K(mx)}{m^{n+1}}-\frac{K((m+1)x)}{(m+1)^{n+1}}\right)=-\widehat{Q}(m)\int\limits_{m}^{m+1}\frac{d}{du}\left(\frac{K(ux)}{u^{n+1}}\right)du\\&=-\int\limits_{m}^{m+1}\widehat{Q}(u)\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du.\end{aligned}\]
So
\[g(x)=-\int\limits_{1}^{\infty}\widehat{Q}(u)\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du;\]
for this integral converges, since by \FR{0-214}{(214)} (with $k=0$ and $k=1$) the integrand, with $x$ fixed and as $u$ increases, is
\[\begin{gathered}O\left(u^{1-n-2-\frac{1}{2}-\frac{1}{2n}+n}\right)+O\left(u^{1-n-1-\frac{1}{2}-\frac{1}{2n}+n-1+\frac{1}{n}}\right)=O\left(u^{-\frac{3}{2}+\frac{1}{2n}}\right)\\=O\left(u^{-\frac{5}{4}}\right).\end{gathered}\]

For the same reason the following integral converges for $x>0$:
\[\int\limits_{1}^{\infty}h_0u\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du=G(x).\]
This function $G(x)$ is $n$ times differentiable with respect to $x$; for
\[G(x)=h_0x^n\int\limits_{x}^{\infty}y\left(-\frac{n+1}{y^{n+2}}K(y)+\frac{1}{y^{n+1}}K'(y)\right)dy,\]
and the integral here has derivative
\[-x\left(-\frac{n+1}{x^{n+2}}K(x)+\frac{1}{x^{n+1}}K'(x)\right),\]
which by Theorem \Go{\Here-th-t-205}{205} and \FR{0-213}{(213)} can be differentiated another $n$ times.

Therefore the function
\[-g(x)-G(x)=\int\limits_{1}^{\infty}(\widehat{Q}(u)-h_0u)\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du\]
is not $n$ times differentiable at $x=m_0$.

The integrals
\FA{0-227}\[\int\limits_{1}^{\infty}(\widehat{Q}(u)-h_0u)\frac{d^l}{dx^l}\left(-\frac{n+1}{u^{n+2}}K(ux)+\frac{x}{u^{n+1}}K'(ux)\right)du,\qquad 1\leq l\leq n\tag{227}\]
\Pg{138}($K^{(l+1)}(u)$ is continuous for $u > 0$ by Theorem \Go{\Here-th-t-205}{205} and \FR{0-213}{(213)}) therefore cannot all converge uniformly on the interval $\frac{m_0}{2} < x < 2m_0$. On this interval, by Theorem \Go{\Here-th-t-207}{207}, uniformly as $u$ increases, we have
\[\begin{aligned}{}&\frac{d^l}{dx^l}\left(-\frac{n+1}{u^{n+2}}K(ux) + \frac{x}{u^{n+1}}K'(ux)\right) \\ &= -\frac{n+1-l}{u^{n+2-l}}K^{(l)}(ux) + \frac{x}{u^{n+1-l}}K^{(l+1)}(ux) \\ &= O\left(u^{-n-2+l-\frac{1}{2}-\frac{1}{2n}+n-l\left(1-\frac{1}{n}\right)}\right) + O\left(u^{-n-1+l-\frac{1}{2}-\frac{1}{2n}+n-(l+1)\left(1-\frac{1}{n}\right)}\right) \\ &= O\left(u^{-\frac{5}{2}+\frac{1}{2n}+\frac{l}{n}}\right) = O\left(u^{-\frac{5}{2}+\frac{1}{2n}+\frac{n}{n}}\right) = O\left(u^{-\frac{3}{2}+\frac{1}{2n}}\right).\end{aligned}\]

If now, contrary to the assertion, for some $\varepsilon > 0$ we had
\[\widehat{Q}(x) - h_0 x = O\left(x^{\frac{1}{2}-\frac{1}{2n}-\varepsilon}\right),\]
the integrand in \FR{0-227}{(227)} would be uniformly
\[O\left(u^{\frac{1}{2}-\frac{1}{2n}-\varepsilon-\frac{3}{2}+\frac{1}{2n}}\right) = O(u^{-1-\varepsilon}),\]
and the integrals \FR{0-227}{(227)} would converge uniformly after all.

\setcounter{footnote}{0}\PaperStart{28}{Historical remarks}
\FrontTitle{\Pg{139}Historical remarks.\footnote{In the discussion that follows, which for that reason I deliberately did not put first as an introduction, I use many definitions and theorems from the text.}}

The theory of ideals owes its origin to the following difficulty in factoring the integers of an algebraic number field.

An integer $\alpha$ of the field that is neither 0 nor a unit is called irreducible if in every equation $\alpha = \beta\gamma$, where $\beta$ and $\gamma$ are integers of the field, one of the factors $\beta$ or $\gamma$ is a unit. The following theorem then does \textbf{not} hold in general (for $P(1)$ it is the same as the fact that rational integers $> 1$ factor uniquely into primes): “In any two factorizations of an integer of the field other than 0 or a unit into irreducible factors, the number of factors is the same, and the factors themselves are associates when suitably ordered.”

The following example refutes the theorem. We consider the field $P(\vartheta)$, $\vartheta = i\sqrt{5}$. It has $1$, $\vartheta$ as a basis. For each of its integers has the form $a + b\vartheta$, where $a$, $b$ are rational; now the conjugate number $a - b\vartheta$ is an integer, hence so is the sum $2a$, and also the difference $2b\vartheta$, hence $(2b\vartheta)^2 = -5(2b)^2$, hence $2b$. So every integer of the field has the form $\frac{A+B\vartheta}{2}$, where $A$ and $B$ are rational integers. Since $\frac{A-B\vartheta}{2}$ is an integer, $\frac{A+B\vartheta}{2}\frac{A-B\vartheta}{2} = \frac{A^2+5B^2}{4}$ is an integer; so $A$ and $B$ are both even, since otherwise $A^2 + 5B^2$, when divided by 4, leaves remainder 1 or 2.

In the two factorizations
\[21 = 3 \cdot 7 = (1 + 2\vartheta)(1 - 2\vartheta)\]
the four numbers $3$, $7$, $1 + 2\vartheta$, $1 - 2\vartheta$ are not units, since their norms are 9, 49, 21, 21; neither of the numbers 3, 7 is an associate of either of the numbers $1 + 2\vartheta$, $1 - 2\vartheta$, for the same reason. Each of the four numbers is irreducible. For if $\alpha = \beta\gamma$, where $\alpha$ is one of the four numbers and $\beta$ and $\gamma$ are integers of the field but not units, then from $N\alpha = N\beta N\gamma$ it would follow that $N\beta = \pm 3$ or $\pm 7$. And that is impossible, because $\beta = a + b\vartheta$ with rational integers $a$, $b$, so $N\beta = a^2 + 5b^2$.

\Pg{140}After Kummer had restored uniqueness for special fields, the so-called cyclotomic fields, by introducing so-called ideal numbers, Dedekind overcame the difficulty for all fields by introducing ideals. In the example above of the field $P(\vartheta)$, $\vartheta = i\sqrt{5}$, the factorization of the principal ideal $[21]$ into prime ideals looks like this:
\[\begin{gathered} [21] = \mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\mathfrak{p}_4,\ \mathfrak{p}_1 = [3,\ 1 + 2\vartheta],\ \mathfrak{p}_2 = [3,\ 1 - 2\vartheta],\ \mathfrak{p}_3 = [7,\ 1 + 2\vartheta], \\ \mathfrak{p}_4 = [7,\ 1 - 2\vartheta].\end{gathered}\]
For first
\[\begin{aligned} \mathfrak{p}_1\mathfrak{p}_2 &= [9,\ 3 + 6\vartheta,\ 3 - 6\vartheta,\ 21] = [3]\,[3,\ 1 + 2\vartheta,\ 1 - 2\vartheta,\ 7] = [3], \\ \mathfrak{p}_3\mathfrak{p}_4 &= [49,\ 7 + 14\vartheta,\ 7 - 14\vartheta,\ 21] = [7]\,[7,\ 1 + 2\vartheta,\ 1 - 2\vartheta,\ 3] = [7], \\ \mathfrak{p}_1\mathfrak{p}_3 &= [21, 7(1+2\vartheta), 3(1+2\vartheta), (1+2\vartheta)^2] = [1+2\vartheta]\,[1-2\vartheta, 7, 3, 1+2\vartheta] \\ &= [1 + 2\vartheta], \\ \mathfrak{p}_2\mathfrak{p}_4 &= [21, 7(1-2\vartheta), 3(1-2\vartheta), (1-2\vartheta)^2] = [1-2\vartheta]\,[1+2\vartheta, 7, 3, 1-2\vartheta] \\ &= [1 - 2\vartheta];\end{aligned}\]
second, none of the ideals $\mathfrak{p}_1$, $\mathfrak{p}_2$, $\mathfrak{p}_3$, $\mathfrak{p}_4$ equals $\mathfrak{o}$, since otherwise another would equal $[3]$ or $[7]$, and so 3 or 7 would divide one of the numbers $1 \pm 2\vartheta$; since $N\mathfrak{p}_1 N\mathfrak{p}_2 = N[3] = 9$, $N\mathfrak{p}_3 N\mathfrak{p}_4 = N[7] = 49$, it follows that $N\mathfrak{p}_1 = N\mathfrak{p}_2 = 3$, $N\mathfrak{p}_3 = N\mathfrak{p}_4 = 7$, hence each of the four ideals $\mathfrak{p}_1$, $\mathfrak{p}_2$, $\mathfrak{p}_3$, $\mathfrak{p}_4$ is a prime ideal. But none of these four prime ideals is principal, since otherwise the corresponding integer 3 or 7 would be “reducible” in the old sense.

The proof of Dedekind's main theorem was first given by its discoverer in the second edition of the \emph{Vorlesungen Dirichlets über Zahlentheorie}, which he edited (Braunschweig, Vieweg, 1871); in the third (1879) and fourth (1894) editions it was arranged differently each time. Not until 1882 did Kronecker publish his theory of algebraic quantities, which reaches the same goal by another route, without Dedekind's notion of an ideal and instead by bringing in functions of indeterminates. Both routes have been simplified by several authors, and Mr. Hensel has reached the same goal by a quite different, third route. I will name only the textbooks in which the main theorem is proved for all fields:

1. Weber, \emph{Lehrbuch der Algebra}, vol. II (Braunschweig, Vieweg; 1st ed., 1896; 2nd ed., 1899).

2. König, \emph{Einleitung in die allgemeine Theorie der algebraischen Größen} (Leipzig, Teubner, 1903).

3. Gazzaniga, \emph{Gli elementi della teoria dei numeri} (Verona and Padua, Drucker, 1903).

\Pg{141}4. Bachmann, \emph{Allgemeine Arithmetik der Zahlenkörper} (Leipzig, Teubner, 1905).

5. Hensel, \emph{Theorie der algebraischen Zahlen}, vol. I (Leipzig and Berlin, Teubner, 1908).

6. Châtelet, \emph{Leçons sur la théorie des nombres. (Modules. Entiers algébriques. Réduction continuelle.)} (Paris, Gauthier-Villars, 1913). In addition, Mr. Hilbert's report \emph{Die Theorie der algebraischen Zahlkörper} [Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. IV (1897), pp. 175--546], in which most of the proofs are given in full, is almost a textbook.

\setcounter{footnote}{0}\PaperStart{29}{Remarks on the individual sections}
\FrontTitle{Remarks on the individual sections.}

In \Go{\Here-2}{§§ 1}--\Go{\Here-4}{3} (apart from the end of \Go{\Here-3}{§ 2}) I first prove the basic theorems in the usual way.

In \Go{\Here-5}{§§ 4}--\Go{\Here-6}{5} I give a proof of the main theorem that we owe to Mr. Hurwitz: \emph{Ueber die Theorie der Ideale} [Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, 1894 volume, pp. 291--298]. Its chief support is Kronecker's Theorem \Go{\Here-th-t-30}{30} at the end of \Go{\Here-3}{§ 2}; for Theorem \Go{\Here-th-t-27}{27}, from which it follows, I give a more recent proof by Mr. Steinitz (published in Mr. E. Jacobsthal's paper \emph{Zur Theorie der Funktionale} [Journal für die reine und angewandte Mathematik, vol. CXL (1911), pp. 266--276]).

\Go{\Here-7}{§ 6} gives classical theorems of Dedekind in the usual way.

\Go{\Here-8}{§ 7} gives proofs by Hurwitz (\emph{Ueber \Example{31}lineare Formen mit ganzzahligen Variabeln} [Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, 1897 volume, pp. 139--145]) of Minkowski's theorems on linear forms.

The first part of \Go{\Here-9}{§ 8} through Theorem \Go{\Here-th-t-126}{126} and \Go{\Here-10}{§ 9} follow Dedekind's classic work, with the shortenings that those theorems of Minkowski make possible. I need the rest of \Go{\Here-9}{§ 8} in the second part for the proof of Hecke's theorem. The rest also comes from Dedekind and is in his paper \emph{Über die Discriminanten endlicher Körper} [Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen, vol. XXIX (1882), 56 pp.].

The theory of units in \Go{\Here-10}{§ 9} is Dirichlet's; his sketch was first worked out by Mr. Bachmann in his Breslau habilitation thesis \emph{De unitatum complexarum theoria} (1864).

\Go{\Here-11}{§ 10} is a very simple introduction to the second part.

\Pg{142}\Go{\Here-12}{§ 11} proves a transformation formula for theta functions due to Meissel, by a direct route worked out for the present purpose, no part of which is new. In particular, the setup \FR{0-96}{(96)} and the passage from the special case $n = 1$ to the general case are contained in the specialization $q = 1$ of the transformation $T_{III(q)}$ on p. 86 of Krazer and Prym, \emph{Neue Grundlagen einer Theorie der allgemeinen Thetafunctionen} (Leipzig, Teubner, 1892).

\Go{\Here-13}{§§ 12}--\Go{\Here-14}{13} follow Mr. Hecke's paper: \emph{Über die Zetafunktion beliebiger algebraischer Zahlkörper} [Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch physikalische Klasse, 1917 volume, pp. 77--89].

\Go{\Here-15}{§ 14} first proves asymptotic theorems about the gamma function, following Mr. Jensen (\emph{Gammafunktionens Theori i elementær Fremstilling}, I [Nyt Tidsskrift for Mathematik, vol. II B (1891), pp. 33--55]). Theorem \Go{\Here-th-t-167}{167} (on general analytic functions) is due to Mr. Schou (\emph{Sur la théorie des fonctions entières} [Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. CXXV (1897), pp. 763--764]) and suffices for my purposes in place of the deeper Jacobi–Jensen theorem. Theorem \Go{\Here-th-t-168}{168} is due to Mr. Phragmén and Mr. Lindelöf (\emph{Sur une extension d’un principe classique de l’Analyse et sur quelques propriétés des fonctions monogènes dans le voisinage d’un point singulier} [Acta Mathematica, vol. XXXI (1908), pp. 381--406]).

\Go{\Here-16}{§ 15} follows the model given by Mr. Backlund (\emph{Sur les zéros de la fonction $\zeta(s)$ de Riemann} [Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. CLVIII (1914), pp. 1979--1981]; \emph{Über die Nullstellen der Riemannschen Zetafunktion} [inaugural dissertation, Helsingfors, 1916]) for the field of rational numbers, that is, Backlund's proof of the corresponding von Mangoldt formula for $N(T)$ in the case of the Riemann zeta function.

\Go{\Here-17}{§ 16} does for the Dedekind zeta function what was known, through Mr. Hadamard, for the Riemann zeta function. Mr. Hecke had already pointed this out.

\Go{\Here-18}{§ 17} --- since Backlund's method gives a less sharp estimate of the constant in the final result as a function of the degree of the field --- takes up the problem of \Go{\Here-16}{§ 15} again, using my older proof of von Mangoldt's theorem.

\Go{\Here-19}{§ 18} extends to arbitrary fields the old proofs of the \emph{Hadamard–de la Vallée Poussin} theorems on the Riemann zeta function.

\Go{\Here-20}{§§ 19}--\Go{\Here-21}{20} generalize, in the same way, my proof of the prime number theorem in Mr. de la Vallée Poussin's sharpened form;

\Go{\Here-22}{§§ 21}--\Go{\Here-23}{22} my proof of the exact formula, first proved \Pg{143}by Mr. von Mangoldt, for a finite sum depending on the primes $\leq x$;

\Go{\Here-24}{§ 23} the uniform convergence, first proved by me, of a sum over all the nontrivial roots of $\zeta(s)$.

\Go{\Here-25}{§ 24} gives a classical relation of Dedekind's between the number of ideals of the field (or of a class) with norm $\leq x$ and the number of lattice points in a certain $n$-dimensional region.

\Go{\Here-26}{§§ 25}--\Go{\Here-27}{26} prove independently a fact that I recently proved (\emph{Über die Heckesche Funktionalgleichung} [Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch physikalische Klasse, 1917 volume, pp. 102--111]) using an earlier general analytic theorem of mine (whose hypotheses alone were 4 pages long). It concerns the number of ideals of the field or of a class with norm $\leq x$. Weber's theorem, which I spoke of in the foreword, gave $h_0 x + O\left(x^{1-\frac{1}{n}}\right)$; I prove, first, $h_0 x + O\left(x^{1-\frac{2}{n+1}}\right)$, and second, that the exponent of $x$ in the $O$ term cannot be brought down below $\frac{1}{2} - \frac{1}{2n}$.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand works that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{Abschätzung}{estimate}{in common use}
\TermRow{2}{absolute Konstante}{absolute constant}{\Go{ref-6}{Titchmarsh}}
\TermRow{3}{algebraischer Zahlkörper}{algebraic number field}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{4}{algebraische Zahl}{algebraic number}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{5}{asymptotisch gleich viele}{asymptotically equally many}{prime ideals, in each class}
\TermRow{6}{Basis des Ideals}{basis of the ideal}{\Go{ref-1}{Reid}}
\TermRow{7}{Basis des Körpers}{basis of the field}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{8}{beschränkt}{bounded}{\Go{ref-6}{Titchmarsh}, \Go{ref-5}{Hardy--Riesz}}
\TermRow{9}{Dedekindsche Zetafunktion}{Dedekind zeta function}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{10}{Determinante der Form}{determinant of the form}{\Go{ref-2}{Smith}, \Go{ref-3}{Mathews}}
\TermRow{11}{Einheit}{unit}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{12}{Einheitswurzel}{root of unity}{\Go{ref-8}{Mathews 1911}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{13}{Einteilung in Klassen}{division into classes}{in common use}
\TermRow{14}{fortsetzbar}{that can be continued}{in common use}
\TermRow{15}{Funktionalgleichung}{functional equation}{\Go{ref-6}{Titchmarsh}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{16}{Gammafunktion}{gamma function}{\Go{ref-6}{Titchmarsh}, \Go{ref-4}{Whittaker--Watson}}
\TermRow{17}{ganze algebraische Zahl}{algebraic integer}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-8}{Mathews 1911}}
\TermRow{18}{ganze Funktion}{entire function}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{19}{ganze rationale Funktion}{rational integral function}{\Go{ref-1}{Reid}, \Go{ref-3}{Mathews}; now: polynomial, with any coefficients}
\TermRow{20}{ganze rationale Zahl}{rational integer}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{21}{gleichmäßig konvergent}{uniformly convergent}{\Go{ref-5}{Hardy--Riesz}, \Go{ref-4}{Whittaker--Watson}}
\TermRow{22}{größter gemeinsamer Teiler}{greatest common divisor}{\Go{ref-1}{Reid}}
\TermRow{23}{Grundeinheiten}{fundamental units}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{24}{Grundzahl}{fundamental number}{the discriminant of the field}
\TermRow{25}{Hauptideal}{principal ideal}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{26}{Idealfunktion}{ideal function}{our rendering; no established English word was found; the number of the ideals with norm $\leq x$}
\TermRow{27}{Idealklasse}{ideal class}{\Go{ref-8}{Mathews 1911}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{28}{irreduzibel}{irreducible}{\Go{ref-1}{Reid}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{29}{Klassenzahl}{class number}{\Go{ref-8}{Mathews 1911}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{30}{kritischer Streifen}{critical strip}{\Go{ref-6}{Titchmarsh}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{31}{lineare Form}{linear form}{\Go{ref-2}{Smith}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{32}{Matrizenkalkül}{calculus of matrices}{in common use}
\TermRow{33}{Norm}{norm}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{34}{Nullstelle}{zero}{\Go{ref-6}{Titchmarsh}, \Go{ref-4}{Whittaker--Watson}; of a function; Landau keeps it apart from “Wurzel”, root}
\TermRow{35}{Polynom}{polynomial}{\Go{ref-1}{Reid}, \Go{ref-4}{Whittaker--Watson}; here always with rational coefficients}
\TermRow{36}{Primideal}{prime ideal}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{37}{Primidealformel}{prime ideal formula}{our rendering; no established English word was found; the counterpart for prime ideals of the prime number formula of Riemann and von Mangoldt}
\TermRow{38}{Primidealsatz}{prime ideal theorem}{Landau's theorem of 1903 on the number of the prime ideals with norm $\leq x$}
\TermRow{39}{Primzahlformel}{prime number formula}{our rendering; no established English word was found}
\TermRow{40}{Primzahlsatz}{prime number theorem}{\Go{ref-5}{Hardy--Riesz}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{41}{System von Grundeinheiten}{system of fundamental units}{\Go{ref-1}{Reid}}
\TermRow{42}{teilerfremd}{relatively prime}{\Go{ref-6}{Titchmarsh}, \Go{ref-1}{Reid}}
\TermRow{43}{Thetaformel}{theta formula}{our rendering; no established English word was found}
\TermRow{44}{Thetafunktion}{theta function}{\Go{ref-4}{Whittaker--Watson}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{45}{Wertevorrat}{range of values}{in common use}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep Landau's notation. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas run through the whole book; they stand on the right here and on the left in the print. A number in parentheses in the text, as in “by (28)”, leads to the formula. References to definitions, theorems, sections and figures are links too. Theorems and definitions are in italics behind a bold label, as in the print. The footnotes are numbered through each section; the print starts again on every page. The fourteen figures are drawn again after the print. A small circle marks a \Go{misprints}{misprint}.\par
\Subhead{Numbers and fields}
\Sym{10}{\(P(\vartheta)\)}{The field that the algebraic number \(\vartheta\) generates, now \(\mathbb{Q}(\vartheta)\).}
\Sym{4}{\(\vartheta_1, \cdots, \vartheta_n\)}{The numbers conjugate to \(\vartheta\). The conjugates of \(\alpha\) are \(\alpha^{(1)}, \cdots, \alpha^{(n)}\).}
\Sym{5}{ganze Zahl, integer}{From Definition 10 on, an algebraic integer; \(0, \pm 1, \pm 2, \cdots\) are the rational integers.}
\Sym{13}{\(\Delta(\alpha_1, \cdots, \alpha_n)\)}{The discriminant of \(n\) numbers. \(\Delta\) alone is the discriminant of the field, which Landau also calls its fundamental number (p.~16).}
\Sym{8}{\(\alpha \mid \beta\)}{\(\alpha\) divides \(\beta\). The same sign serves for polynomials (p.~1) and for ideals (p.~20).}
\Sym{46}{\(r_1,\ r_2,\ r\)}{\(r_1\) of the conjugate fields are real, \(2r_2\) are not. \(r = r_1 + r_2 - 1\).}
\Sym{49}{\(w\)}{The number of the roots of unity in the field.}
\Subhead{Ideals}
\Sym{17}{\([\alpha_1, \cdots, \alpha_q]\)}{The ideal of all numbers \(\eta_1\alpha_1 + \cdots + \eta_q\alpha_q\). Now round brackets are usual. For a real \(y\), \([y]\) is the greatest integer \(\leq y\).}
\Sym{18}{\(\mathfrak{o}\)}{The unit ideal \([1]\).}
\Sym{27}{\(N\mathfrak{a}\)}{The norm of the ideal \(\mathfrak{a}\). \(N\mathfrak{a}^s\) means \((N\mathfrak{a})^s\).}
\Sym{34}{\((\mathrm{modd}\; f_k)\)}{Congruent with respect to all the forms \(f_1, \cdots, f_n\) together.}
\Sym{41}{\(\mathfrak{a} \sim \mathfrak{b}\)}{The two ideals are equivalent.}
\Sym{42}{\(\mathfrak{K},\ \mathfrak{K}^{-1}\)}{A class of ideals and its inverse class.}
\Sym{43}{\(\mathfrak{K}'\)}{The class that comes from the complementary systems of the bases of the ideals in \(\mathfrak{K}\).}
\Sym{66}{\(\widehat{\mathfrak{K}}\)}{The class \(((\mathfrak{K}^{-1})')^{-1}\), which takes the place of \(\mathfrak{K}\) in the functional equation.}
\Subhead{Analysis}
\Sym{56}{\(s = \sigma + ti\)}{The complex variable. \(\sigma\) is its real and \(t\) its imaginary part. \(\log\) is the natural logarithm.}
\Sym{62}{\(\mathfrak{R}z,\ \mathfrak{I}z\)}{Real and imaginary part of \(z\).}
\Sym{57}{\(F(m),\ F(m; \mathfrak{K})\)}{The number of the ideals with norm \(m\), in the whole field and in one class.}
\Sym{57}{\(\zeta(s),\ \zeta(s; \mathfrak{K})\)}{Dedekind's zeta function of the field, now often \(\zeta_K(s)\), and the part of it that belongs to one class.}
\Sym{66}{\(\Phi(s; \mathfrak{K})\)}{The product of \(\zeta(s; \mathfrak{K})\) with the gamma factors that makes the functional equation symmetrical.}
\Sym{76}{\(O(g(x)),\ o(g(x))\)}{The order of magnitude, as in Landau's \emph{Handbuch}. Where he writes \(x = \infty\) under a limit, \(x \to \infty\) is now usual.}
\Sym{86}{\(N(T)\)}{The number of the zeros of \(\zeta(s)\) with \(0 < t \leq T\) in the critical strip. This \(N\) is not the norm.}
\Sym{97}{\(\alpha_1, \alpha_2, \cdots;\ \lambda_1, \lambda_2, \cdots\)}{In the last chapter, positive constants. The \(\alpha\) are absolute; the \(\lambda\) depend only on the field.}
\Sym{104}{\(\Zeta(s)\)}{\(\log \zeta(s)\). The letter is a capital zeta.}
\Sym{110}{\(\pi(x)\)}{The number of the prime ideals with norm \(\leq x\).}
\Sym{123}{\(H(x),\ H(x; \mathfrak{K})\)}{The number of the ideals with norm \(\leq x\), in the whole field and in one class.}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.}{\Go{g-4}{4}, \Go{g-6}{6}, \Go{g-11}{11}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-28}{28}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-41}{41}, \Go{g-42}{42}}
\GRef{2}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-10}{10}, \Go{g-31}{31}}
\GRef{3}{George Ballard Mathews, \emph{Theory of Numbers}, Part~I. Cambridge: Deighton, Bell, 1892.}{\Go{g-10}{10}, \Go{g-19}{19}}
\GRef{4}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-16}{16}, \Go{g-21}{21}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-44}{44}}
\GRef{5}{Godfrey Harold Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series}. Cambridge: University Press, 1915.}{\Go{g-8}{8}, \Go{g-21}{21}, \Go{g-40}{40}}
\GRef{6}{Edward Charles Titchmarsh, \emph{The Zeta-Function of Riemann}. Cambridge: University Press, 1930.}{\Go{g-2}{2}, \Go{g-8}{8}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-30}{30}, \Go{g-34}{34}, \Go{g-42}{42}}
\GRef{7}{\emph{Encyclopedia of Mathematics}. Springer and European Mathematical Society; consulted in December 2026.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-12}{12}, \Go{g-15}{15}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-40}{40}, \Go{g-44}{44}}
\GRef{8}{George Ballard Mathews, “Number”, in \emph{The Encyclopædia Britannica}, eleventh edition, vol.~XIX. Cambridge: University Press, 1911.\enspace\href{https://en.wikisource.org/wiki/1911_Encyclop\%C3\%A6dia_Britannica/Number}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-17}{17}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-33}{33}, \Go{g-36}{36}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading.\par\par\medskip
\MisHead
\Mis{1}{11}{$x = \vartheta_n$}{$x = \vartheta_n$.}{}
\Mis{2}{11}{$= h(x)$ $k = n$}{$= h(x)$, $k = n$}{}
\Mis{3}{23}{wegen $\mathfrak{a} \mid \mathfrak{e}$ aus}{nach der Voraussetzung aus}{$\mathfrak{a} \mid \mathfrak{e}$ is what is to be proved; the assumption is meant, that every number of $\mathfrak{e}$ is a number of $\mathfrak{a}$}
\Mis{4}{66}{$c\tau\ )^{-1}$}{$c\tau_l)^{-1}$}{the index has dropped out}
\Mis{5}{80}{von $s$ frei}{von $\sigma$ frei}{the bound still contains $t$}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Edmund Landau's \emph{Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale}, published in Leipzig and Berlin by B.~G.~Teubner in 1918. The foreword is dated Göttingen, 11~June 1917. The title page names Landau as full professor of mathematics at the University of Göttingen. The table of contents is replaced by the \Go{list-1}{contents} of this reader.

\Subhead{Reading the text}
\noindent The contents give the page of each section in both languages. The letters at the head of a page open the same section in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas, sections, definitions, theorems and figures are links.\par

\Subhead{The printed text}
\noindent The German text was transcribed from \href{https://archive.org/details/einfhrungindiee00landgoog}{a black-and-white scan} made by Google. Every page was read twice, independently, by two models, and a program compared the two readings. The kinds of difference were looked at again on enlarged pictures of the print: every place of a rare kind, samples of a frequent one. A program also compared all signs of inequality with the pictures, and the doubtful ones were looked at. At the end 64 pages of the four books that were prepared together, the front matter and pages taken at random, were read a third time beside the print. That reading found all 64 changes that had been made on purpose and, in the text itself, no wrong word, letter or sign, only six stressed words that were not marked. A program then measured how every word is set, to find others. In this book there were five, all inside displayed formulas. Thin lines are sometimes lost in that scan. Doubtful places were looked at in the copy of the \href{https://goobi.tib.eu/viewer/image/101268069X/1/}{TIB in Hannover}, which is scanned in colour. Misprints that were noticed are kept and \Go{misprints}{listed}, each after a look at a second copy of the book; there are certainly more. The spelling is that of the print. Names of persons, which the print sets in spaced letters, stand in ordinary type here.\par\smallskip
\noindent The English text is an AI translation of the whole book. The displayed formulas were carried over from the German by a program, which also compared the formulas inside the sentences with the original. All of the English was read beside the German.\par

\Subhead{The figures}
\noindent The fourteen figures are drawn again after the print, with the same letters and in the same proportions. The copy in Hannover was the model wherever the other scan has lost a line. For readers who cannot see the figures, the source and the PDF hold a description of each of them in both languages.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent In December 2026 Anthropic Claude Opus 5.6 at effort low made the first reading of the print and Claude Haiku 5.5 at effort high the second (Message Batches API). Claude Opus 5.6 at effort low judged the places where they differed, and at effort max looked at the open ones on the scan, typed the front matter and corrected the text. OpenAI GPT-6.2 Sol at reasoning effort max translated the book (Batch API), with a description of Landau's way of writing. Claude Opus 5.6 at effort high read the English beside the German and found 281 of 300 changes that had been made on purpose in the four books. The same model at the same setting read the pages for the third time and compared the descriptions with the figures. Claude Opus 5.6 at effort max wrote the text on Landau's way of writing, judged the findings, corrected the translation, drew the figures again and made the glossary, the notation guide and the reader.\par\smallskip
\noindent Edmund Landau died in 1938, and the book appeared in 1918. It is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}